\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Karl Weierstrass, Papers on the Theory of Functions and on Bilinear Forms, 1856–1886. Original text with an AI translation into English},
pdfsubject={Eleven papers by Karl Weierstrass: elementary divisors of bilinear and quadratic forms, a continuous function without derivative, the approximation of continuous functions by polynomials, the transcendence of pi, and the book Abhandlungen aus der Functionenlehre of 1886 with single-valued analytic functions, primary functions, essential singularities, uniform convergence, the preparation theorem, periodic functions of several variables and the analytic factorials, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Karl Weierstrass},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Weierstrass-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Weierstrass}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Weierstrass}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsLine}{{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}}
\def\ps@contents{\let\@mkboth\@gobbletwo\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\newcommand{\ContentsFoot}{}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Bilineare und quadratische Formen}
\UnitName{or}{2}{2\enspace Functionen ohne Differentialquotienten}
\UnitName{or}{3}{3\enspace Darstellbarkeit willkürlicher Functionen}
\UnitName{or}{4}{4\enspace Zu Lindemann’s Abhandlung}
\UnitName{or}{B0}{5\enspace Vorwort}
\UnitName{or}{B1}{5.1\enspace Eindeutige analytische Functionen}
\UnitName{or}{B2}{5.2\enspace Der Satz von Mittag-Leffler}
\UnitName{or}{B3}{5.3\enspace Zur Functionenlehre}
\UnitName{or}{B4}{5.4\enspace Zur Functionenlehre, Nachtrag}
\UnitName{or}{B5}{5.5\enspace Functionen mehrerer Veränderlichen}
\UnitName{or}{B6}{5.6\enspace Periodische Functionen}
\UnitName{or}{B7}{5.7\enspace Analytische Facultäten}
\UnitName{en}{1}{1\enspace Bilinear and quadratic forms}
\UnitName{en}{2}{2\enspace Functions without a derivative}
\UnitName{en}{3}{3\enspace Representing arbitrary functions}
\UnitName{en}{4}{4\enspace On Lindemann’s paper}
\UnitName{en}{B0}{5\enspace Preface}
\UnitName{en}{B1}{5.1\enspace Single-valued analytic functions}
\UnitName{en}{B2}{5.2\enspace Mittag-Leffler’s theorem}
\UnitName{en}{B3}{5.3\enspace On the theory of functions}
\UnitName{en}{B4}{5.4\enspace Theory of functions, supplement}
\UnitName{en}{B5}{5.5\enspace Functions of several variables}
\UnitName{en}{B6}{5.6\enspace Periodic functions}
\UnitName{en}{B7}{5.7\enspace Analytic factorials}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Karl Weierstrass}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1856 to 1886}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Karl Weierstrass}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on the Theory of Functions and on Bilinear Forms\par}
\vskip 3.5mm
\noindent{\large\color{Ink}with the \emph{Abhandlungen aus der Functionenlehre} of 1886\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large A continuous function may have no derivative anywhere. Yet on a closed finite interval a polynomial can come as close to it as we please, with the same bound on the error throughout. The papers of 1872 and 1885 show how both things are possible.\par}
\vskip 3.5mm\noindent{\normalsize\color{Ink}For the paper of 1872, see the \Go{en-2}{link to the English in G.~A.~Edgar's anthology}.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{Eleven papers in German and the preface of 1886}
\ReadingChoice{en-1}{English translation}{AI translation of ten papers and the preface}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{Elementary divisors (1868)}\par\smallskip
\Go{en-f-WE86-97}{A function without a derivative}\par\smallskip
\Go{en-3}{Approximation by polynomials}\par\smallskip
\Go{en-4}{The transcendence of \(\pi\)}\par\smallskip
\Go{en-B5}{The preparation theorem}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{Four papers in the order of the years, and the book of 1886}
\THead
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{FOUR PAPERS, 1868--1885}\par}\nobreak\vskip 5pt\Rule
\URow{1}{1}{Zur Theorie der bilinearen und quadratischen Formen}{On the Theory of Bilinear and Quadratic Forms}{\emph{Monatsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1868, pp.~310--338}
\URow{2}{2}{Über continuirliche Functionen eines reellen Arguments, die für keinen Werth des letzteren einen bestimmten Differentialquotienten besitzen}{On Continuous Functions of a Real Argument That Have a Definite Differential Quotient for No Value of the Argument}{\emph{Mathematische Werke}~II (1895), pp.~71--74}
\URow{3}{3}{Über die analytische Darstellbarkeit sogenannter willkürlicher Functionen reeller Argumente}{On the Analytic Representability of So-Called Arbitrary Functions of Real Arguments}{\emph{Mathematische Werke}~III (1903), pp.~1--37; first in the \emph{Sitzungsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1885, pp.~633--639 and 789--805}
\URow{4}{4}{Zu Lindemann's Abhandlung: „Über die Ludolph'sche Zahl”}{On Lindemann's Paper ``On Ludolph's Number''}{\emph{Sitzungsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1885, pp.~1067--1085}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PAPERS FROM THE THEORY OF FUNCTIONS (1886)}\par}\nobreak\vskip 5pt\Rule
\URow{B0}{5}{Vorwort}{Preface}{Berlin: Julius Springer, 1886, p.~III}
\URow{B1}{5.1}{Zur Theorie der eindeutigen analytischen Functionen}{On the Theory of Single-Valued Analytic Functions}{Berlin: Julius Springer, 1886, pp.~1--52}
\URow{B2}{5.2}{Über einen functionentheoretischen Satz des Herrn G. Mittag-Leffler}{On a Theorem of Mr. G. Mittag-Leffler in the Theory of Functions}{Berlin: Julius Springer, 1886, pp.~53--66}
\URow{B3}{5.3}{Zur Functionenlehre}{On the Theory of Functions}{Berlin: Julius Springer, 1886, pp.~67--101}
\URow{B4}{5.4}{„Zur Functionenlehre“. Nachtrag}{``On the Theory of Functions.'' Addendum}{Berlin: Julius Springer, 1886, pp.~102--104}
\URow{B5}{5.5}{Einige auf die Theorie der analytischen Functionen mehrerer Veränderlichen sich beziehende Sätze}{Some Theorems on the Theory of Analytic Functions of Several Variables}{Berlin: Julius Springer, 1886, pp.~105--164}
\URow{B6}{5.6}{Neuer Beweis eines Hauptsatzes der Theorie der periodischen Functionen von mehreren Veränderlichen}{New Proof of a Principal Theorem in the Theory of Periodic Functions of Several Variables}{Berlin: Julius Springer, 1886, pp.~165--182}
\URow{B7}{5.7}{Über die Theorie der analytischen Facultäten}{On the Theory of Analytic Factorials}{Berlin: Julius Springer, 1886, pp.~183--260}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Weierstrass-or-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\VolumeStart{1}{Vier Abhandlungen, 1868--1885}
\UnitStart{1}{No. 1}{1. Bilineare und quadratische Formen (1868)}
\Source{\emph{Monatsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1868, pp.~310--338}
\PaperTitle{Zur Theorie der bilinearen und quadratischen Formen.\Fn{Diese Abhandlung schließt sich an eine im März 1858 in der Akademie gelesene an, und ist als eine Umarbeitung und weitere Ausführung derselben zu betrachten.}}
\NFolio{WE68}{310}\Center{18. Mai. Sitzung der physikalisch-mathematischen Klasse.}
\Center{Hr. \Sp{Weierstraß} las die nachstehende Abhandlung:}
\Head{\SecKey{1-s1}1.}
Es seien zwei bilineare Formen derselben \(2n\) Veränderlichen (\(x_1\ldots x_n\) und \(y_1\ldots y_n\)) gegeben:
\[\begin{aligned}P&=\sum_{\alpha\beta}A_{\alpha\beta}x_{\alpha}y_{\beta}\\ Q&=\sum_{\alpha\beta}B_{\alpha\beta}x_{\alpha}y_{\beta},\end{aligned}\tag{1}\]
wo \(\alpha\), \(\beta\) --- wie überhaupt in dieser Abhandlung die ersten Buchstaben des kleinen griechischen Alphabets --- Zahlen aus der Reihe \(1\), \(2\ldots n\) bezeichnen. Dann ist die Determinante der Form
\[pP+qQ,\]
wo \(p\), \(q\) unbestimmte Größen bedeuten, d. h. die Determinante des Systems
\[\EqKey{or-eq-3-2}\begin{matrix}pA_{11}+qB_{11}&\ldots&pA_{1n}+qB_{1n}\\ \hdotsfor{3}\\ pA_{n1}+qB_{n1}&\ldots&pA_{nn}+qB_{nn},\end{matrix}\tag{2}\]
welche ich, um auf ihre Beziehung zu den Formen \(P\), \(Q\) hinzuweisen, mit
\[[P, Q]\]
bezeichnen will, eine homogene ganze Function \(n\)ten Grades von \(p\), \(q\), und kann --- wenn man von dem singulären Falle, wo ihre Coefficienten sämmtlich gleich Null sind, absieht --- als Product von \(n\) Factoren, die homogene lineare Functionen von \(p\), \(q\) sind, dargestellt werden.

\NFolio{WE68}{311}Es sei \(ap+bq\) irgend einer dieser Factoren, und \(l\) der Exponent der höchsten in \([P, Q]\) aufgehenden Potenz desselben. Ferner bedeute\Fn{Die Bezeichnung \(l^{(v)}\) ist in dem Sinne zu verstehen, daß \(l^{(0)}=l\), \(l^{(1)}=l'\), \(l^{(2)}=l''\ldots\)} \(l^{(\varkappa)}\) den Exponenten der höchsten Potenz von \(ap+bq\), durch welche \Sp{alle} aus den Elementen von \([P, Q]\) gebildeten partiellen Determinanten \((n-\varkappa)\)ter Ordnung --- homogene ganze Functionen \((n-\varkappa)\)ten Grades von \(p\), \(q\), die kurz Unter-Determinanten von \([P, Q]\) genannt werden mögen --- theilbar sind.

Jede Determinante \((n-\varkappa+1)\)ter Ordnung des Systems \Go{or-eq-3-2}{(2)} kann dargestellt werden als eine Summe, in welcher jedes Glied --- abgesehen vom Zeichen --- das Product aus einer Determinante \((n-\varkappa)\)ter Ordnung und einem Elemente von \([P, Q]\) ist. Ein gemeinschaftlicher Theiler aller Determinanten \((n-\varkappa)\)ter Ordnung muß daher auch ein Theiler aller Determinanten der \((n-\varkappa+1)\)ten Ordnung, und somit überhaupt aller Determinanten von höherer als der \((n-\varkappa)\)ten Ordnung sein. Daraus folgt, daß, wenn von den Zahlen \(l\), \(l'\ldots\) irgend eine gleich Null ist, alle folgenden es ebenfalls sind. Da ferner die Ableitungen einer Determinante \((n-\varkappa+1)\)ter Ordnung nach \(p\) und \(q\) sich darstellen lassen als Summen, in denen jedes Glied das Product aus einer Determinante \((n-\varkappa)\)ter Ordnung und einem Coefficienten von \(P\) oder \(Q\) ist, so muß \(l^{(\varkappa-1)}>l^{(\varkappa)}\) sein, wofern nicht \(l^{(\varkappa)}=0\) ist. Hiernach bestehen, wenn in der Reihe der Zahlen \(l\), \(l'\ldots\) die letzte der von Null verschiedenen den Index \((r-1)\) hat, die Ungleichheiten
\[l>l'\ldots>l^{(r-1)}>0.\tag{3}\]
Setzt man daher
\[e=l-l', e'=l'-l''\ldots e^{(r-1)}=l^{(r-1)},\tag{4}\]
so sind \(e\), \(e'\ldots e^{(r-1)}\) \Sp{positive} Zahlen, und man hat
\[(ap+bq)^{l}=(ap+bq)^{e}(ap+bq)^{e'}\ldots(ap+bg\Sic{1})^{e^{(r-1)}}.\tag{5}\]
Jeder einzelne der so definirten \(r\) Factoren von
\[(ap+bq)^{l}\]
möge ein \Sp{Elementar-Theiler} der Determinante von \(pP+qQ\) heißen --- ein Name, dessen Einführung die folgenden Sätze rechtfertigen werden.

\NFolio{WE68}{312}Hiernach ist die Determinante von \(pP+qQ\) gleich dem Producte aus allen ihren Elementar-Theilern und einer von \(p\), \(q\) unabhängigen Größe. Die wesentliche Bedeutung aber, welche gerade diese Zerfällung von \([P, Q]\) in Factoren für das Formen-Paar \((P, Q)\) hat, erhellt aus folgendem Satze:

\Sp{Es werde durch die Substitutionen}
\[\EqKey{or-eq-7-6}\begin{aligned}x_1&=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\\ y_1&=\sum_{\gamma}k_{1\gamma}v_1\Sic{2}\ldots y_n=\sum_{\gamma}k_{n\gamma}u_{\gamma}\Sic{3},\end{aligned}\tag{6}\]
\Sp{wo \(u_1\ldots u_n\) und \(v_1\ldots v_n\) neue Veränderliche bedeuten, \(h_{11}\ldots h_{nn}\), \(k_{11}\ldots k_{nn}\) aber Constanten, welche keiner andern Beschränkung unterworfen sind, als daß die Determinanten}
\[H=\begin{vmatrix}h_{11}&\ldots&h_{1n}\\ \hdotsfor{3}\\ h_{n1}&\ldots&h_{nn}\end{vmatrix}, K=\begin{vmatrix}k_{11}&\ldots&k_{1n}\\ \hdotsfor{3}\\ k_{n1}&\ldots&h_{nn}\Sic{4}\end{vmatrix}\tag{7}\]
\Sp{nicht gleich Null sein dürfen, die Form}
\[P(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ \Sp{in eine andere} }P'(u_1\ldots u_n\,|\,v_1\ldots v_n),\]
\Sp{und zugleich}
\[Q(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ \Sp{in} }Q'(u_1\ldots u_n\,|\,v_1\ldots v_n)\]
\Sp{verwandelt; so stimmen die Determinanten der beiden Formen}
\[pP+qQ, pP'+qQ'\]
\Sp{in ihren Elementar-Theilern überein.}

Es sei
\[\begin{aligned}P'&=\sum_{\alpha\beta}A_{\alpha\beta}'u_{\alpha}v_{\beta}\\ Q'&=\sum_{\alpha\beta}B_{\alpha\beta}'u_{\alpha}v_{\beta},\end{aligned}\tag{8}\]
so entsteht das System der Elemente von \([P', Q']\)
\[\left\{\begin{matrix}pA_{11}'+qB_{11}'&\ldots&pA_{1n}'+qB_{1n}'\\ \hdotsfor{3}\\ pA_{n1}'+qB_{n1}'&\ldots&pA_{nn}'+qB_{nn}'\end{matrix}\right\}\tag{9}\]
durch Zusammensetzung der drei folgenden:
\[\left\{\begin{matrix}h_{11}&\ldots&h_{n1}\\ \hdotsfor{3}\\ h_{1n}&\ldots&h_{nn}\end{matrix}\right\}\tag{10}\]
\NFolio{WE68}{313}\[\left\{\begin{matrix}pA_{11}+qB_{11}&\ldots&pA_{1n}+qB_{1n}\\ \hdotsfor{3}\\ pA_{n1}+qB_{n1}&\ldots&pA_{nn}+qB_{nn}\end{matrix}\right\}\tag{11}\]
\[\left\{\begin{matrix}k_{11}&\ldots&k_{1n}\\ \hdotsfor{3}\\ k_{n1}&\ldots&k_{nn}\end{matrix}\right\}.\tag{12}\]
Demzufolge ist
\[[P', Q']=HK[P, Q],\tag{13}\]
jeder Theiler der einen Determinante also auch ein Theiler der andern. Ferner läßt sich jede Unter-Determinante \((n-\varkappa)\)ter Ordnung von \([P', Q']\) als ein Aggregat von Producten dreier Factoren, die Unter Determinanten \((n-\varkappa)\)ter Ordnung von \(H\), \(K\) und \([P, Q]\) sind, darstellen. Jeder gemeinschaftliche Theiler aller Unter-Determinanten einer bestimmten Ordnung von \([P, Q]\) ist also auch ein Theiler aller Unter-Determinanten derselben Ordnung von \([P', Q']\). Nun geht aber auch \(P'\) in \(P\), und zugleich \(Q'\) in \(Q\) über, wenn man für \(u_1\ldots u_n\) und \(v_1\ldots v_n\) die aus den Gleichungen \Go{or-eq-7-6}{(6)} sich ergebenden linearen Functionen von \(x_1\ldots x_n\) und \(y_1\ldots y_n\) setzt; es muß daher jeder gemeinschaftliche Theiler aller Unter-Determinanten einer bestimmten Ordnung von \([P', Q']\) auch ein Theiler aller Unter-Determinanten derselben Ordnung von \([P, Q]\) sein.

Hiernach ist, wenn die vorhin gebrauchten Bezeichnungen beibehalten werden,
\[(ap+bq)^{l}\]
auch die höchste in \([P', Q']\) enthaltene Potenz von \((ap+bq)\), und
\[(ap+bq)^{l^{(\varkappa)}}\]
die höchste in allen Unter-Determinanten \((n-\varkappa)\)ter Ordnung von \([P', Q']\) enthaltene. Die als Elementar-Theiler von \([P, Q]\) definirten \(r\) Factoren von \((ap+bq)^{l}\):
\[(ap+bq)^{l-l'}, (ap+bq)^{l'-l''}\ldots(ap+bq)^{l^{(r)}}\Sic{5}\tag{14}\]
sind also auch die zu demselben Theiler \((ap+k\Sic{6}q)^{l}\) gehörigen Elementar-Theiler von \([P', Q']\); w. z. b. w.

Der vorstehende Satz ist um so wichtiger, als er sich auch umkehren läßt; d. h. \Sp{wenn zwei Formen-Paare}
\NFolio{WE68}{314}\[\begin{gathered}P(x_1\ldots x_n\,|\,y_1\ldots y_n), Q(x_1\ldots x_n\,|\,y_1\ldots y_n)\\ \text{und}\\ P'(u_1\ldots u_n\,|\,v_1\ldots v_n), Q'(u_1\ldots u_n\,|\,v_1\ldots v_n)\end{gathered}\]
\Sp{gegeben sind, und es stimmen die beiden Determinanten}
\[[P, Q], [P', Q']\]
\Sp{in ihren Elementar-Theilern überein, so können auch stets \(2nn\) Constanten \((h_{11}\ldots h_{nn})\) und \((k_{11}\ldots k_{nn})\) so bestimmt worden\Sic{7}, daß durch die Substitutionen}
\[\begin{aligned}x_{\alpha}&=\sum_{\gamma}h_{\alpha\gamma}u_{\gamma}\\ y_{\alpha}&=\sum_{\gamma}k_{\alpha\gamma}v_{\gamma}\end{aligned}\quad (\alpha=1\ldots n)\tag{16}\]
\Sp{\(P\) in \(P'\) und zugleich \(Q\) in \(Q'\) übergeht.}

Der Beweis hiervon beruht auf einer eigenthümlichen Umgestaltung der Formen \(P\), \(Q\).

\Head{\SecKey{1-s2}2.}
Man setze, unter \(s\) eine unbeschränkt veränderliche Größe, und unter \(g\), \(h\), \(g'\), \(h'\) Constanten --- am einfachsten ganze Zahlen --- verstehend, die so gewählt werden müssen, daß weder \(gh'-hg'\) noch die Determinante von \(gP+hQ\) gleich Null ist,
\[p=gs-g', q=hs-h'\tag{17}\]
\[\varphi=gP+hQ, \psi=g'P+h'Q\tag{18}\]
\[a_{\alpha\beta}=gA_{\alpha\beta}+hB_{\alpha\beta}, b_{\alpha\beta}=g'A_{\alpha\beta}+h'B_{\alpha\beta}\tag{19}\]
\[S=[P, Q]=\begin{vmatrix}sa_{11}-b_{11}&\ldots&sa_{1n}-b_{1n}\\ \hdotsfor{3}\\ sa_{n1}-b_{n1}&\ldots&sa_{nn}-b_{nn}\end{vmatrix}.\tag{20}\]
Dann folgt aus den Gleichungen
\[\begin{aligned}p\frac{\partial P}{\partial x_{\alpha}}+q\frac{\partial Q}{\partial x_{\alpha}}&=s\frac{\partial\varphi}{\partial x_{\alpha}}-\frac{\partial\psi}{\partial x_{\alpha}}=\sum_{\beta}(sa_{\alpha\beta}-b_{\alpha\beta})y_{\beta}\\ p\frac{\partial P}{\partial y_{\beta}}+q\frac{\partial Q}{\partial y_{\beta}}&=s\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\psi}{\partial y_{\beta}}=\sum_{\alpha}(sa_{\alpha\beta}-b_{\alpha\beta})x_{\alpha},\end{aligned}\tag{21}\]
wenn man mit
\[(-1)^{\alpha+\beta}S_{\alpha\beta}\]
diejenige Unter-Determinante bezeichnet, deren Elementar-System \NFolio{WE68}{315}aus dem von \(S\) durch Weglassung der \(\alpha\)ten Horizontal- und der \(\beta\)ten Vertical-Reihe entsteht,
\[\EqKey{or-eq-13-22}\left\{\begin{aligned}y_{\beta}&=\sum_{\alpha}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial x_{\alpha}}-\frac{\partial\psi}{\partial x_{\alpha}}\right)\\ x_{\alpha}&=\sum_{\beta}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\psi}{\partial y_{\beta}}\right)\\ \varphi&=\sum_{\beta}\frac{\partial\varphi}{\partial y_{\beta}}y_{\beta}=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial x_{\alpha}}\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\varphi}{\partial y_{\beta}}\frac{\partial\psi}{\partial x_{\alpha}}\right)\\ \psi&=\sum_{\alpha}\frac{\partial\psi}{\partial x_{\alpha}}x_{\alpha}=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial y_{\beta}}\frac{\partial\psi}{\partial x_{\alpha}}-\frac{\partial\psi}{\partial x_{\alpha}}\frac{\partial\psi}{\partial y_{\beta}}\right)\\ s\varphi+\psi&=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\left(s^{2}\frac{\partial\varphi}{\partial x_{\alpha}}\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\psi}{\partial x_{\alpha}}\frac{\partial\psi}{\partial y_{\beta}}\right).\end{aligned}\right.\tag{22}\]
Nun ist \(S\) eine ganze Function \(n\)ten Grades von \(s\) (indem in ihr der Coefficient von \(s^{n}\) gleich der Determinante von \(gP+hQ\) ist), \(S_{\alpha\beta}\) aber eine von nicht höherm als dem \((n-1)\)ten Grade. Setzt man daher, unter
\[\xi_1\ldots\xi_n, \eta_1\ldots\eta_n\]
\(2n\) neue Veränderliche verstehend,
\[F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\eta_{\alpha}\xi_{\beta},\tag{23}\]
so kann man für alle Werthe von \(s\), die dem absoluten Betrage nach größer sind als jede Wurzel der Gleichung \(S=0\), \(F\) nach fallenden Potenzen von \(s\) entwickeln, in der Form
\[\EqKey{or-eq-13-24}\begin{aligned}F&=s^{-1}F_1(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)\\ &+s^{-2}F_2(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)+\ldots;\end{aligned}\tag{24}\]
und erhält dann aus der letzten der unter \Go{or-eq-13-22}{(22)} aufgestellten Gleichungen
\[\begin{aligned}\varphi&=gP+hQ=F_1\left(\frac{\partial\varphi}{\partial y_1}\ldots\frac{\partial\varphi}{\partial y_n}\,\bigg|\,\frac{\partial\varphi}{\partial x_1}\ldots\frac{\partial\varphi}{\partial x_n}\right)\\ \psi&=g'P+h'Q=F_2\left(\frac{\partial\varphi}{\partial y_1}\ldots\frac{\partial\varphi}{\partial y_n}\,\bigg|\,\frac{\partial\varphi}{\partial x_1}\ldots\frac{\partial\varphi}{\partial x_n}\right)\end{aligned}.\tag{25}\]

Jetzt werde mit
\[S^{(\varkappa)}\]
diejenige Determinante \((n-\varkappa)\)ter Ordnung bezeichnet, deren \NFolio{WE68}{316}Elementen-System aus dem von \(S\) durch gleichzeitige Weglassung der \(\varkappa\) ersten Horizontal- und Vertical-Reihen erhalten wird. Ferner bedeute
\[(-1)^{\alpha+\beta}S_{\alpha\beta}^{(\varkappa)}\]
unter der Voraussetzung, daß \(\alpha\), \(\beta\) beide größer als \(\varkappa\) sind, die Determinante \((n-\varkappa-1)\)ter Ordnung, deren Elementen-System aus dem von \(S^{(\varkappa)}\) durch Weglassung der \((\alpha-\varkappa)\)ten Horizontal- und der \((\beta-\varkappa)\)ten Vertical-Reihe hervorgeht --- werde aber gleich Null angenommen, wenn eine der Zahlen \(\alpha\), \(\beta\leqq\varkappa\) ist. Dann ist
\[S_{\varkappa\varkappa}^{(\varkappa-1)}=S^{(\varkappa)},\tag{26}\]
und es bestehen die Relationen
\[\EqKey{or-eq-14-27}\begin{gathered}\begin{aligned}S_{11}S_{\alpha\beta}-S_{\alpha 1}S_{1\beta}&=S S_{\alpha\beta}'\\ S_{22}'S_{\alpha\beta}'-S_{\alpha 2}'S_{2\beta}'&=S'S_{\alpha\beta}''\\ S_{33}''S_{\alpha\beta}''-S_{\alpha 3}''S_{3\beta}''&=S''S_{\alpha\beta}''\Sic{8}S_{\alpha\beta}'''\end{aligned}\\ \text{u. s. w.}\end{gathered}\tag{27}\]
Aus denselben erhält man
\[\begin{gathered}\begin{aligned}\frac{S_{\alpha\beta}}{S}&=\frac{S_{\alpha 1}S_{1\beta}}{SS'}+\frac{S_{\alpha\beta}'}{S'}\\ \frac{S_{\alpha\beta}'}{S'}&=\frac{S_{\alpha 2}'S_{2\beta}'}{S'S''}+\frac{S_{\alpha\beta}''}{S''}\\ \frac{S_{\alpha\beta}''}{S''}&=\frac{S_{\alpha 3}''S_{3\beta}''}{S''S'''}+\frac{S_{\alpha\beta}'''}{S'''}\end{aligned}\\ \text{u. s. w.}\end{gathered}\tag{28}\]
und es ist daher
\[\frac{S_{\alpha\beta}}{S}=\frac{S_{\alpha 1}S_{1\beta}}{SS'}+\frac{S_{\alpha 2}'S_{\beta 2}'}{S'S''}\Sic{9}+\frac{S_{\alpha 3}''S_{3\beta}''}{S''S'''}+\ldots\tag{29}\]
Der Ausdruck auf der Rechten besteht aus \(n\) Gliedern, deren Gesetz deutlich ist. Multiplicirt man nun auf beiden Seiten dieser Gleichung mit \(\eta_{\alpha}\xi_{\beta}\), und summirt dann in Beziehung auf \(\alpha\), \(\beta\), so ergiebt sich
\[\EqKey{or-eq-14-30}F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)=\frac{XY}{SS'}+\frac{X'Y'}{S'S''}+\frac{X''Y''}{S''S'''}+\ldots,\tag{30}\]
wo
\NFolio{WE68}{317}\[\EqKey{or-eq-14-31}\begin{gathered}\begin{aligned}X&=S_{11}\xi_1+S_{12}\xi_2\ldots+S_{1n}\xi_n\\ X'&=S_{22}'\xi_2+S_{23}'\xi_3\ldots+S_{2n}'\xi_n\\ X''&=S_{32}''\Sic{10}\xi_3+S_{34}''\xi_4\ldots+S_{3n}''\xi_n\\ \hdotsfor{2}\\ Y&=S_{11}\eta_1+S_{21}\eta_2\ldots+S_{n1}\eta_n\\ Y'&=S_{22}'\eta_2+S_{32}'\eta_3\ldots+S_{n2}'\eta_n\\ Y''&=S_{33}''\eta_3+S_{43}''\eta_4\ldots+S_{n3}''\eta_n\end{aligned}\\ \text{u. s. w.}\end{gathered}\tag{31}\]
Dieser Ausdruck von \(F\) ist nun, als Function von \(s\) betrachtet, in Partial-Brüche zu zerlegen.

Es sei wieder \(ap+bq\) irgend ein linearer Theiler von \([P, Q]\), und \(c\) der Werth von \(s\), für welchen er verschwindet. Da \(S\) aus \([P, Q]\), und ebenso jede Unter-Determinante von \(S\) aus der entsprechenden von \([P, Q]\), durch die Substitutionen \(p=gs-g'\), \(q=hs-h'\) hervorgeht, so sind die Functionen
\[S, S', S''\ldots\]
beziehlich durch
\[(s-c)^{l}, (s-c)^{l'}, (s-c)^{l''}\ldots\]
theilbar, wenn \(l\), \(l'\), \(l''\ldots\) wieder die oben festgesetzte Bedeutung haben. Ich will nun zunächst annehmen, daß in keiner dieser Functionen eine höhere Potenz von \(s-c\) als die angegebene als Factor enthalten sei.

Dies vorausgesetzt seien, in irgend einer Ordnung genommen,
\[(a_1p+b_1q)^{e_1}, (a_2p+b_2q)^{e_2}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
sämmtliche Elementar-Theiler von \([P, Q]\), und \(c_1\), \(c_2\ldots c_{\varrho}\) die Werthe von \(s\), für welche dieselben verschwinden. Man entwickle, unter \(\lambda\) irgend eine der Zahlen \(1\ldots\varrho\) verstehend, wenn \(e_{\lambda}\) in der Reihe der zu dem Theiler \((a_{\lambda}p+b_{\lambda}q)\) gehörigen Zahlen \(e\) die \(\varkappa\)te ist,
\[S^{(\varkappa-1)}, S^{(\varkappa)}, X^{(\varkappa-1)}, Y^{(\varkappa-1)}\]
nach steigenden Potenzen von \(s-c_{\lambda}\). Dann ist der Grad des Anfangsgliedes in der ersten dieser Entwicklungen um \(e_{\lambda}\) Einheiten größer als in jeder der drei andern. Man erhält also für hinlänglich kleine Werthe von \(s-c_{\lambda}\)
\NFolio{WE68}{318}\[\begin{aligned}\frac{X^{(\varkappa-1)}}{\sqrt{S^{(\varkappa-1)}S^{(\varkappa)}}}&=(s-c_{\lambda})^{-\frac{1}{2}e_{\lambda}}\sum_{(\mu=0,1\ldots\infty)}X_{\lambda\mu}(s-c_{\lambda})^{\mu}\\ \frac{Y^{(\varkappa-1)}}{\sqrt{S^{(\varkappa-1)}S^{(\varkappa)}}}&=(s-c_{\lambda})^{-\frac{1}{2}e_{\lambda}}\sum_{(\nu=0,1\ldots\infty)}Y_{\lambda\nu}(s-c_{\lambda})^{\nu}\end{aligned}\tag{32}\]
\[\frac{X^{(\varkappa-1)}Y^{(\varkappa-1)}}{S^{(\varkappa-1)}S^{(\varkappa)}}=\sum X_{\lambda\mu}Y_{\lambda\nu}(s-c_{\lambda})^{\mu+\nu-e_{\lambda}}\tag{33}\]
\[\EqKey{or-eq-16-34}\begin{aligned}X_{\lambda\mu}&=\frac{1}{\sqrt{C_{\lambda}}}(C_{\varkappa\lambda\nu}\Sic{11}\xi_{\varkappa}\ldots+C_{n\lambda\mu}\xi_n)\\ Y_{\lambda\nu}&=\frac{1}{\sqrt{C_{\lambda}}}(C_{\varkappa\lambda\nu}'\eta_{\varkappa}\ldots+C_{n\lambda\nu}'\eta_n),\end{aligned}\tag{34}\]
wo \(C_{\lambda}\) und sämmtliche Coefficienten der Größen \(\xi\), \(\eta\) ganze Functionen von \(c_{\lambda}\) und den Coefficienten der Formen \(P\), \(Q\) sind.

Ist nun \(c\) irgend eine der Größen \(c_1\ldots c_{\varrho}\), und kommt dieselbe in dieser Reihe \(r\)mal vor, so werden in dem Ausdrucke \Go{or-eq-14-30}{(30)} von \(F\) nur die \(r\) ersten Glieder unendlich groß für \(s=c\); es stimmt daher die Reihe
\[\sum_{\lambda}\sum_{\mu\nu}X_{\lambda\mu}Y_{\lambda\nu}(6\Sic{12}-c_{\lambda})^{\mu+\nu-e_{\lambda}},\]
wenn man die Summation nur auf diejenige\Sic{13} Werthe von \(\lambda\) ausdehnt, füu\Sic{14} welche \(c_{\lambda}=c\) ist, mit der Entwicklung von \(F\) nach Potenzen von \(s-c\) in allen Gliedern, die für \(s=c\) unendlich groß werden, überein. Daraus folgt sofort, wenn man zugleich beachtet, daß \(F=0\) wird für \(s=\infty\),
\[F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)=\sum_{\lambda}\sum_{(\mu+\nu<e_{\lambda})}\left[X_{\lambda\mu}Y_{\lambda\nu}(s-c_{\lambda})^{\mu+\nu-e_{\lambda}}\right].\tag{35}\]

Zur Abkürzung werde, wenn \(e\) eine beliebige ganze Zahl ist,
\[\sum_{(\mu+\nu=e-1)}X_{\lambda\mu}Y_{\lambda\nu}\text{ mit }(X_{\lambda}Y_{\lambda})_e\tag{36}\]
bezeichnet. Dann ist
\[\begin{aligned}&F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)\\ &=\sum_{\lambda}\left[\frac{(X_{\lambda}Y_{\lambda})_{e_{\lambda}}}{s-c_{\lambda}}+\frac{(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}}{(s-c_{\lambda})^{2}}+\ldots\right]\end{aligned}\tag{37}\] \NFolio{WE68}{319}Den Formeln \Go{or-eq-13-24}{(24)} zufolge ergiebt sich hieraus
\[\EqKey{or-eq-18-38}\begin{aligned}\varphi&=gP+hQ=\sum_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}\\ \psi&=g'P+h'Q=\sum_{\lambda}c_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+\sum(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1},\end{aligned}\tag{38}\]
wenn man in den vorhergehenden Ausdrücken der Größen \(X_{\lambda\mu}\), \(Y_{\lambda\nu}\)
\[\EqKey{or-eq-18-39}\begin{aligned}\xi_{\beta}&=g\frac{\partial P}{\partial y_{\beta}}+h\frac{\partial Q}{\partial y_{\beta}}=\sum_{\alpha}(gA_{\alpha\beta}+hB_{\alpha\beta})x_{\alpha}\\ \eta_{\alpha}&=g\frac{\partial P}{\partial x_{\alpha}}+h\frac{\partial Q}{\partial x_{\alpha}}=\sum_{\beta}(gA_{\alpha\beta}+hB_{\alpha\beta})y_{\beta}\end{aligned}\tag{39}\]
setzt.

Die Zahlen \(g\), \(g'\), \(h\), \(h'\) kann man so wählen, daß
\[gh'-hg'=1\tag{40}\]
ist. Da man ferner für \(a_{\lambda}\), \(b_{\lambda}\) je zwei andere ihnen proportionale Größen setzen darf, und \((ga_{\lambda}+hb_{\lambda})\) nicht gleich Null ist, so kann man \(a_{\lambda}\), \(b_{\lambda}\) so bestimmen, daß
\[ga_{\lambda}+hb_{\lambda}=1\quad (h\Sic{15}=1\ldots\varrho).\tag{41}\]

Dann hat man, wenn der Werth von \([P, Q]\) für \(p=g\), \(q=h\) mit \((g, h)\) bezeichnet wird,
\[[P, Q]=(g, h)\prod_{\lambda}(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}.\tag{42}\]
Ferner wird, wenn man \(p=gs-g'\), \(q=hs-h'\) setzt,
\[a_{\lambda}p+b_{\lambda}q=s-g'a_{\lambda}-h'b_{\lambda}=s-c_{\lambda},\text{ also }\]
\[a_{\lambda}=h'-hc_{\lambda}, b_{\lambda}=-g'+gc_{\lambda}.\tag{43}\]
\Sp{Hiernach erhält man aus den Gleichungen} \Go{or-eq-18-38}{(38)}
\[\EqKey{or-eq-20-44}\begin{aligned}P&=\sum_{\lambda}[a_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}-h(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}]\\ Q&=\sum_{\lambda}[b_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+g(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}].\end{aligned}\tag{44}\]
In diesen Formeln ist
\[(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}=0\text{ zu setzen, wenn }e_{\lambda}=1.\]

Wenn die Determinante von \(P\) nicht gleich Null ist, so kann man \(g=1\), \(h=0\), \(g'=0\), \(h'=1\) nehmen; ebenso, wenn die Determinante von \(Q\) nicht gleich Null ist,
\[g=0, h=-1, g'=1, h'=0.\]
Aus Gl. \Go{or-eq-18-38}{(38)} ergiebt sich, wenn
\NFolio{WE68}{320}\[\mu+\nu+1=e_{\lambda}\tag{45}\]
ist,
\[\EqKey{or-eq-21-46}\frac{\partial(gP+hQ)}{\partial Y_{\lambda\nu}}=X_{\lambda\mu}, \frac{\partial(gP+hQ)}{\partial C_{\lambda\mu}}\Sic{16}=Y_{\lambda\mu}\Sic{17}.\tag{46}\]
Da hiernach \(gP+hQ\), als bilineare Form der \(2n\) Größen \(X_{\lambda\mu}\), \(Y_{\lambda\nu}\) betrachtet, die Determinante Eins hat, so ist \((g, h)\) gleich dem Producte aus der Determinante der \(n\) Functionen \(X_{\lambda\mu}\) in Beziehung auf die Veränderlichen \(x\) und der Determinante der \(Y_{\lambda\mu}\) in Beziehung auf die \(y\), keine dieser beiden Determinanten also gleich Null. Man kann also die Größen \(x\) durch die \(X_{\lambda\mu}\), und die \(y\) durch die \(Y_{\lambda\mu}\) ausdrücken in der Gestalt
\[\EqKey{or-eq-21-47}\begin{aligned}x_{\alpha}&=\sum_{\lambda}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha,\lambda,\mu)X_{\lambda\mu}\\ y_{\beta}&=\sum_{\lambda}\sum_{(\nu=0\ldots e_{\lambda}-1)}(\beta,\lambda,\nu)'Y_{\lambda\nu}.\end{aligned}\tag{47}\]
Es ist aber
\[\begin{aligned}X_{\lambda\mu}&=\frac{\partial(gP+hQ)}{\partial Y_{\lambda\mu}}\Sic{18}=\sum_{\beta}\frac{\partial y_{\beta}}{\partial Y_{\lambda\nu}}\frac{\partial(gP+hQ)}{\partial y_{\beta}}\\ Y_{\lambda\nu}&=\frac{\partial(gP+hQ)}{\partial X_{\lambda\mu}}=\sum_{\alpha}\frac{\partial x_{\alpha}}{\partial X_{\lambda\mu}}\frac{\partial(gP+hQ)}{\partial x_{\alpha}},\end{aligned}\]
also
\[\EqKey{or-eq-21-48}\begin{aligned}X_{\lambda\mu}&=\sum_{\beta}(\beta,\lambda,\nu)'\frac{\partial(gP+hQ)}{\partial y_{\beta}}\\ Y_{\lambda\nu}&=\sum_{\alpha}(\alpha,\lambda,\mu)\frac{\partial(gP+hQ)}{\partial x_{\alpha}}.\end{aligned}\tag{48}\]
Die in den Formeln \Go{or-eq-21-47}{(47)} vorkommenden Constanten sind also durch die Gleichungen \Go{or-eq-16-34}{(34)} bestimmt.

Wenn die bei den vorstehenden Entwicklungen gemachte Voraussetzung, es seien \(P\), \(Q\) so beschaffen, daß die höchste Potenz eines jeden linearen Factors der Determinante \(S\), durch welche diese und alle ihre Unter-Determinanten \((n-\varkappa)\)ter Ordnung theilbar sind, zugleich die höchste in \(S^{(\varkappa)}\) enthaltene ist, nicht zutrifft, so kann man, wie ich sogleich zeigen werde, die Formen \(P\), \(Q\) durch eine simultane lineare Transformation stets in andere
\[\overline{P}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n'), \overline{Q}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n')\] \NFolio{WE68}{321}verwandeln, welche die angegebene Beschaffenheit besitzen, und zwar so, daß die Größen \(x_{\alpha}'\) lineare Functionen der \(x_{\alpha}\) mit ganzzahligen Coefficienten, und die \(y_{\beta}'\) ebensolche Functionen der \(y_{\beta}\) sind. Da nun die Determiuanten\Sic{19} \([\overline{P}, \overline{Q}]\), \([P, Q]\) in ihren Elementar-Theilern übereinstimmen, so kann man \(\overline{P}\), \(\overline{Q}\) so darstellen wie unter \Go{or-eq-20-44}{(44)} angegeben ist. Drückt man darauf die \(x_{\alpha}'\), \(y_{\beta}'\) durch die \(x_{\alpha}\), \(y_{\beta}\) aus, so gehen \(\overline{P}\), \(\overline{Q}\) in \(P\), \(Q\) über, die \(X_{\lambda\mu}\), \(Y_{\lambda\nu}\) werden homogene lineare Functionen der Größen \(\frac{\partial(gP+hQ)}{\partial y_{\beta}}\), \(\frac{\partial(gP+hQ)}{\partial x_{\alpha}}\), und es bleibt auch bestehen, was über die algebraische Zusammensetzung der Coefficienten dieser Ausdrücke gesagt worden ist. Die Umgestaltung von \(P\), \(Q\) in die unter \Go{or-eq-20-44}{(44)} angegebenen Formen ist also \Sp{stets} ausführbar. Da ferner die Gleichungen \Go{or-eq-21-46}{(46)} aus der Gl. \Go{or-eq-18-38}{(38)} sich ergeben, so gilt auch allgemein, daß von den beiden Gleichungs-Systemen (\Go{or-eq-21-47}{47}, \Go{or-eq-21-48}{48}) jedes eine Folge des andern ist.

Der angeführte Hülfssatz aber läßt sich folgendermaßen beweisen.

Es mögen, wenn die Formen \(\varphi\), \(\psi\) auf die angegebene Weise in andere
\[\overline{\varphi}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n'), \overline{\psi}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n')\]
verwandelt werden, die Coefficienten von \(\overline{\varphi}\), \(\overline{\psi}\) beziehlich mit \(\overline{a}_{\alpha\beta}\), \(\overline{b}_{\alpha\beta}\) bezeichnet, und ebenso, wenn \(\mathfrak{R}\) irgend ein aus den Coefficienten von \(\varphi\), \(\psi\) (und der Größe \(s\)) rational zusammengesetzter Ausdruck ist, der entsprechende, aus den Coefficienten von \(\overline{\varphi}\), \(\overline{\psi}\) gebildete durch \(\overline{\mathfrak{R}}\) angedeutet werden.

Dieses vorausgesetzt sei
\[R=\prod_{\lambda}(s-c_{\lambda})^{e_{\lambda}},\]
\(R^{(\varkappa)}\) der größeste gemeinschaftliche Theiler von \(R\) und allen Unter-Determinanten \((n-\varkappa)\)ter Ordnung von \(S\) --- welcher zugleich, wie oben gezeigt, der größeste ist, den alle diese Unter-Determinanten gemein haben --- und \(m\) der größeste Werth von \(\varkappa\), für den ein solcher Theiler existirt. Dann ist, wenn zugleich festgesetzt wird, daß der Coefficient der höchsten Potenz von \(s\) in \(R^{(\varkappa)}\) gleich Eins sein soll,
\NFolio{WE68}{322}\[R=\overline{R}, R^{(\varkappa)}=\overline{R}^{(\varkappa)}\quad (\text{für }\varkappa=1\ldots m),\tag{49}\]
und es handelt sich darum, die Coefficienten der \(x_{\alpha}'\), \(y_{\beta}'\) so zu bestimmen, daß keine der Functionen
\[\frac{\overline{S}'}{R'}, \frac{\overline{S}''}{R''}\ldots\frac{\overline{S}^{(m)}}{R^{(m)}}\]
für \(s=c_1\), \(c_2\ldots c_{\varrho}\) verschwindet.

Angenommen, es sei in der Reihe der Functionen
\[\frac{S}{R}, \frac{S'}{R'}\ldots\frac{S^{(m)}}{R^{(m)}}\]
\(\frac{S^{(r)}}{R^{(r)}}\) die erste, welche die in Rede stehende Beschaffenheit \Sp{nicht} besitzt, so setze man
\[\begin{aligned}x_r'&=x_r+h_{r+1}x_{r+1}\ldots+h_nx_n, x_{\alpha}'=x_{\alpha},\text{ wenn }\alpha\gtrless r,\\ y_r'&=y_r+k_{r+1}x_{r+1}\ldots+k_nx_n\Sic{20}, y_{\beta}'=y_{\beta},\text{ wenn }\beta\gtrless r,\end{aligned}\tag{50}\]
wo die \(h\), \(k\) vorläufig unbestimmte Größen bedeuten. Dann ist
\[\EqKey{or-eq-26-51}\begin{aligned}x_r&=x_r'-h_{r+1}x_{r+1}'\ldots-h_nx_n', x_{\alpha}=x_{\alpha}'\quad (\alpha\gtrless r),\\ y_r&=y_r'-k_{r+1}y_{r+1}'\ldots-k_ny_n', y_{\beta}=y_{\beta}'\quad (\beta\gtrless r).\end{aligned}\tag{51}\]
Es sind aber \(S^{(\varkappa)}\), \(\overline{S}^{(\varkappa)}\) die Determinanten derjenigen bilinearen Formen
\[\EqKey{or-eq-26-52}s\varphi^{(\varkappa)}-\psi^{(\varkappa)}, s\overline{\varphi}^{(\varkappa)}-\overline{\psi}^{(\varkappa)},\tag{52}\]
welche man aus
\[s\varphi-\psi\text{ und }s\overline{\varphi}-\overline{\psi}\]
dadurch erhält, daß man jede der Größen \(x_{\alpha}\), \(y_{\beta}\), \(x_{\alpha}'\), \(y_{\beta}'\), deren Index kleiner als \((\varkappa+1)\) ist, gleich Null setzt. Es geht also, wenn \(\varkappa<r\) angenommen wird, von den Formen \Go{or-eq-26-52}{(52)} die zweite aus der ersten durch die unter \Go{or-eq-26-51}{(51)} angegebenen Substitutionen hervor, wenn man von diesen Gleichungen diejenigen, in welchen \(\alpha\), \(\beta<r\) sind, wegläßt. Daraus folgt mit Rücksicht darauf, daß beide Substitutions-Determinanten gleich Eins sind,
\[\overline{S}^{(\varkappa)}=S^{(\varkappa)}\text{ für }\varkappa=0\ldots r-1.\tag{53}\]

Aus der oben für den Fall, daß \(\alpha>r-1\) und zugleich \(\beta>r-1\) ist, festgesetzten Bedeutung von
\NFolio{WE68}{323}\[S_{\alpha\beta}^{(r-1)}\]
ergiebt sich ferner, daß
\[\EqKey{or-eq-27-54}\sum_{(\alpha>r-1, \beta>r-1)}S_{\alpha\beta}^{(r-1)}\eta_{\alpha}\xi_{\beta}, \sum_{(\alpha>r-1, \beta>r-1)}\overline{S}_{\alpha\beta}^{(r-1)}\eta_{\alpha}'\xi_{\beta}'\tag{54}\]
den Formen
\[s\varphi^{(r-1)}-\psi^{(r-1)}, s\overline{\varphi}^{(r-1)}-\overline{\psi}^{(r-1)}\tag{55}\]
adjungirt sind. Da nun von diesen die zweite aus der ersten durch die Substitution
\[\begin{aligned}x_r&=x_r'-h_{r+1}x_{r+1}'\ldots-h_nx_n', x_{r+1}=x_{r+1}'\ldots x_n=x_n'\\ y_r&=y_r'-k_{r+1}y_{r+1}'\ldots-k_ny_n', y_{r+1}=y_{r+1}'\ldots y_n=y_n'\end{aligned}\tag{56}\]
erhalten wird, wo beide Substitutions-Determinanten wieder gleich Eins sind, so werden die beiden vorhergehenden Formen \Go{or-eq-27-54}{(54)} einander gleich, wenn man
\[\begin{aligned}\eta_r'&=\eta_r, \eta_{r+1}'=-h_{r+1}\eta_r+\eta_{r+1}\ldots\eta_n'=-h_n\eta_r+\eta_n\\ \xi_r'&=\xi_r, \xi_{r+1}'=-k_{r+1}\xi_r+\xi_{r+1}\ldots\xi_n'=-k_n\eta_r+\eta_n\Sic{21}\end{aligned}\tag{57}\]
setzt. Nimmt man namentlich
\[\begin{aligned}\eta_r&=1, \eta_{r+1}=h_{r+1}\ldots\eta_n=h_n\\ \xi_r&=1, \xi_{r+1}=k_{r+1}\ldots\xi_n=k_n,\end{aligned}\]
so findet sich
\[\overline{S}^{(r)}=\overline{S}_{rr}^{(r-1)}=\sum_{\alpha\beta}S_{\alpha\beta}^{(r-1)}h_{\alpha}k_{\beta},\tag{58}\]
wo \(h_r=k_r=1\) zu setzen ist.

Wenn man jetzt in
\[\EqKey{or-eq-28-59}\sum_{\alpha\beta}\frac{S_{\alpha\beta}^{(r)}}{R^{(r)}}\Sic{22}h_{\alpha}k_{\beta}\tag{59}\]
\(s=c_1\ldots c_{\varrho}\) setzt, so erhält man eine Reihe ganzer Functionen der Substitutions-Coefficienten \(h\), \(k\) von der Beschaffenheit, daß in keiner von ihnen sämmtliche Coefficienten verschwinden; es giebt also unendlich viele Systeme der genannten Coefficienten, mittels derer man Formen \(\overline{\varphi}\), \(\overline{\psi}\) erhält, welche die Eigenschaft haben, daß auch
\[\frac{\overline{S}^{(r)}}{R^{(r)}}\] \NFolio{WE68}{324}für \(s=c_1\ldots c_{\varrho}\) nicht verschwindet, so daß wenn in der Reihe der Functionen
\[\frac{\overline{S}}{R}, \frac{\overline{S}'}{R'}, \frac{\overline{S}''}{R''}\ldots\]
überhaupt eine vorkommt, die für irgend einen dieser Werthe von \(s\) gleich Null wird, dieselbe nothwendig eine spätere Stelle als die \((r+1)\)te einnimmt. Wendet man dann auf die erhaltenen Formen \(\overline{\varphi}\), \(\overline{\psi}\) dasselbe Verfahren nochmals an, auf die so sich ergebenden, wenn es nöthig ist, abermals u. s. w., so gelangt man schließlich zu solchen, welche der oben bei der Umgestaltung von \(P\), \(Q\) in die unter \Go{or-eq-20-44}{(44)} angegebenen Formen gemachten Voraussetzung entsprechen.

Hierbei ist noch Folgendes zu bemerken. In dem Falle, wo unter den Coefficienten von \(P\), \(Q\) die Relationen
\[A_{\alpha\beta}=A_{\beta\alpha}, B_{\alpha\beta}=B_{\beta\alpha}\]
bestehen, also auch
\[a_{\alpha\beta}=a_{\beta\alpha}, b_{\alpha\beta}=b_{\beta\alpha}, S_{\alpha\beta}^{(k)}=S_{\beta\alpha}^{(k)}\]
ist, kann man bei der Transformation von \(\varphi\), \(\psi\) durch die Substitution \Go{or-eq-26-51}{(51)} den beabsichtigten Zweck auch erreichen, wenn man
\[k_{r+1}=h_{r+1}\ldots k_n=h_n\]
annimmt; denn die alsdann aus dem Ausdrucke \Go{or-eq-28-59}{(59)} auf die angegebene Weise hervorgehenden Functionen der Größen \(h\) behalten die Eigenschaft, daß in keiner von ihnen sämmtliche Coefficienten verschwinden. Zugleich erhält man auf diese Art Formen \(\overline{\varphi}\), \(\overline{\psi}\), unter deren Coefficienten ebenfalls die Relationen
\[\overline{a}_{\alpha\beta}=\overline{a}_{\beta\alpha}, \overline{b}_{\alpha\beta}=\overline{b}_{\beta\alpha}, \overline{S}_{\alpha\beta}^{(k)}=\overline{S}_{\beta\alpha}^{(k)}\]
bestehen. Daraus folgt, daß dies auch für die schließlich an die Stelle von \(\varphi\), \(\psi\) tretenden Formen gilt, und in diesen jedes Argument \(y_{\alpha}'\) dieselbe Function von \(y_1\ldots y_n\) ist wie das gleichstellige \(x_{\alpha}'\) von \(x_1\ldots x_n\).

Ferner kann man allen Substitutions-Coefficienten auch ganzzahlige Werthe geben. Dies ist deswegen zweckmäßig, weil dann die Coefficienten aller neuen Formen ganze Functionen der ursprünglichen \((A_{\alpha\beta}, B_{\alpha\beta})\) werden.

\NFolio{WE68}{325}\Head{\SecKey{1-s3}3.}
Angenommen nun, es sei ein zweites Formen-Paar
\[P'(u_1\ldots u_n\,|\,v_1\ldots v_n), Q'(u_1\ldots u_n\,|\,v_1\ldots v_n)\]
gegeben, und es habe die Determinante von
\[pP'+qQ'\]
dieselben Elementar-Theiler wie die Determinante von
\[pP+qQ.\]
Dann lassen sich \(n\) homogene lineare Functionen
\[\begin{matrix}U_{10}&\ldots&U_{1(e_1-1)}\\ \hdotsfor{3}\\ U_{\varrho 0}&\ldots&U_{\varrho(e_{\varrho}-1)}\end{matrix}\]
der Größen \(u_1\ldots u_n\), und \(n\) andere
\[\begin{matrix}V_{10}&\ldots&V_{1(e_1-1)}\\ \hdotsfor{3}\\ V_{\varrho 0}&\ldots&V_{\varrho(e_{\varrho}-1)}\end{matrix}\]
der Größen \(v_1\ldots v_{\varrho}\Sic{23}\) dergestalt bestimmen, daß
\[\begin{aligned}P'&=\sum_{\lambda}[a_{\lambda}(U_{\lambda}V_{\lambda})_{e_{\lambda}}-h(U_{\lambda}V_{\lambda})_{e_{\lambda}-1}],\\ Q'&=\sum_{\lambda}[b_{\lambda}(U_{\lambda}V_{\lambda})_{e_{\lambda}}+g(U_{\lambda}V_{\lambda})_{e_{\lambda}-1}]\end{aligned}\tag{60}\]
wird. Wenn man daher in den obigen Ausdrücken \Go{or-eq-21-47}{(47)} der Größen \(x\), \(y\) durch die \(X\), \(Y\) folgende Substitutionen macht:
\[\begin{matrix}X_{1\mu}=Y_{1\mu}\Sic{24}&(\mu=0\ldots e_1-1)\\ X_{2\mu}=Y_{2\mu}\Sic{25}&(\mu=0\ldots e_2-1)\\ \hdotsfor{2}\\ X_{\varrho\mu}=Y_{\varrho\mu}\Sic{26}&(\mu=0\ldots e_{\varrho}-1),\end{matrix}\tag{61}\]
so verwandeln sich \(x_1\ldots x_n\) in homogene lineare Functionen von \(u_1\ldots u_n\), \(y_1\ldots y_n\) in ebensolche Functionen von \(v_1\ldots v_n\), und zugleich
\[\begin{gathered}P(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ in }P'(u_1\ldots u_n\,|\,v_1\ldots v_n)\\ Q(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ in }Q'(u_1\ldots u_n\,|\,v_1\ldots v_n).\end{gathered}\tag{62}\]
Hiermit ist der in \Go{or-1-s1}{§. 1} aufgestellte Satz vollständig bewiesen: damit es möglich sei, durch Substitutionen von der Gestalt
\NFolio{WE68}{326}\[\begin{aligned}x_1&=\sum_{\beta}h_{1\beta}u_{\beta}\ldots x_n=\sum_{\beta}h_{n\beta}u_{\beta}\\ y_1&=\sum_{\beta}k_{1\beta}v_{\beta}\ldots y_n=\sum_{\beta}k_{n\beta}v_{\beta},\end{aligned}\tag{63}\]
zwei gegebene bilineare Formen \(P\), \(Q\) der Veränderlichen \((x_1\ldots x_n\,|\,y_1\ldots y_n)\) gleichzeitig in zwei andere \(P'\), \(Q'\) der Veränderlichen \((u_1\ldots u_n\,|\,v_1\ldots v_n)\) zu verwandeln, ist \Sp{nothwendig} und \Sp{hinreichend}, daß die Determinanten der Formen
\[pP+qQ, pP'+qQ'\]
in ihren \Sp{Elementar-Theilern} übereinstimmen. In dem besonderen Falle, wo unter den Coefficienten von \(P\), \(Q\), \(P'\), \(Q'\) die Relationen
\[A_{\alpha\beta}=A_{\beta\alpha}, B_{\alpha\beta}=B_{\beta\alpha}, A_{\alpha\beta}'=A_{\beta\alpha}', B_{\alpha\beta}'=B_{\beta\alpha}'\]
bestehen, ist \(Y_{\lambda\mu}\) dieselbe Function von \(y_1\ldots y_n\) wie \(X_{\lambda\mu}\) von \(x_1\ldots x_n\); und ebenso \(V_{\lambda\mu}\) dieselbe Function von \(v_1\ldots v_n\) wie \(U_{\lambda\mu}\) von \(u_1\ldots u_n\). Dies erhellt aus den Formeln (\Go{or-eq-14-31}{31}--\Go{or-eq-18-39}{39}) und aus den am Schluße von \Go{or-1-s2}{§. 2} in Betreff der etwa erforderlichen vorläufigen Umgestaltung von \(P\), \(Q\) gemachten Bemerkungen. Die Substitutionen, durch welche \(P\), \(Q\) in \(P'\), \(Q'\) übergehn, erhalten demnach in diesem Falle die Gestalt
\[\begin{aligned}x_1&=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\\ y_1&=\sum_{\gamma}h_{1\gamma}v_{\gamma}\ldots y_n=\sum_{\gamma}h_{n\gamma}v_{\gamma}.\end{aligned}\]

Um das vorstehende Theorem, durch welches eine der Hauptfragen in der Theorie der bilinearen Formen erledigt wird, anwenden zu können, braucht man jedoch die Zerlegung der beiden Determinanten in ihre Elementar-Theiler nicht wirklich auszuführen. Es genügt vielmehr, für die Form \((pP+qQ=s\varphi-\psi)\) die im vorhergehenden §. definirten Functionen
\[R(s), R'(s)\text{ u. s. w.}\]
und für die Form \((pP'+qQ'=s\varphi'-\psi')\) die entsprechenden
\[\overline{R}(s), \overline{R}'(s)\text{ u. s. w.}\]
zu bestimmen. Jedem linearen Theiler \((ap+bq)\) von \([P, Q]\) entspricht dann ein Theiler \((s-c)\) von \(R(s)\), und wenn für den \NFolio{WE68}{327}erstern \(l\), \(l'\), \(l''\ldots\) die oben definirten Zahlen sind, so ist \(l^{(\nu)}\) auch der Exponent der höchsten in \(R^{(\nu)}(s)\) enthaltenen Potenz von \((s-c)\). Da nun, wie bereits früher bemerkt, jeder Theiler von \(R^{(\nu)}(s)\) auch einer von \(R(s)\), und der Coefficient von \(R^{(\nu)}(s)\) gleich Eins ist, so ist es nothwendig und hinreichend, daß --- für jeden Werth von \(s\) --- die Gleichungen
\[R(s)=\overline{R}(s), R'(s)=\overline{R}'(s)\text{ u. s. w.}\tag{64}\]
bestehen, wenn die Determinanten \([P, Q]\), \([P', Q']\) in ihren Elementar-Theilern übereinstimmen sollen.

\Head{\SecKey{1-s4}4.}
Die in \Go{or-1-s2}{§. 2} erhaltenen Ausdrücke
\[\begin{aligned}\overline{P}&=\sum_{\lambda}[a_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}-h(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}],\\ \overline{Q}&=\sum_{\lambda}[b_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+g(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}],\end{aligned}\tag{65}\]
welche sich in \(P\), \(Q\) verwandeln, wenn man für
\[\begin{gathered}X_{10}\ldots X_{1(e_1-1)}\ldots X_{\varrho 0}\ldots X_{\varrho(e_{\varrho}-1)}\\ Y_{10}\ldots Y_{1(e_1-1)}\ldots Y_{\varrho 0}\ldots Y_{\varrho(e_{\varrho}-1)}\end{gathered}\]
die a. a. O. (Gl. \Go{or-eq-21-48}{48}) angegebenen Functionen von \(x_1\ldots x_n\) und \(y_1\ldots y_n\) substituirt, haben das Eigenthümliche, daß sie als bilineare Formen der Größen \(X\), \(Y\) betrachtet, völlig bestimmt sind, sobald man die Elementar-Theiler von \([P, Q]\) kennt und die Zahlen \(g\), \(h\) passend gewählt hat. Es entsteht nun die Frage, ob auch umgekehrt diese Formen, wenn man in ihnen die Zahlen \(e_1\ldots e_r\Sic{27}\), und die Constanten \(a_1\), \(b_1\ldots a_{\varrho}\), \(b_{\varrho}\), \(g\), \(h\) den Bedingungen
\[\begin{gathered}e_1+\ldots+e_{\varrho}=n\\ ga_1+hb_1=1\ldots ga_{\varrho}+hb_{\varrho}=1\end{gathered}\tag{66}\]
gemäß, im Übrigen aber nach Willkür annimmt, stets so beschaffen sind, daß die Determinante
\[[\overline{P}, \overline{Q}]\]
die Elementar-Theiler
\NFolio{WE68}{328}\[(a_1p+b_1q)^{e_1}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
hat.

Es sei
\[\begin{aligned}P_{\lambda}&=a_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}-h(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}\\ Q_{\lambda}&=b_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+g(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1},\end{aligned}\tag{67}\]
so ist, wenn
\[a_{\lambda}p+b_{\lambda}q=u, gq-hp=v\]
gesetzt wird,
\[[P_{\lambda}, Q_{\lambda}]=\begin{vmatrix}0,&0&\ldots&0,&v,&u\\ 0,&0&\ldots&v,&u,&0\\ \hdotsfor{6}\\ v,&u&\ldots&0,&0,&0\\ u,&0&\ldots&0,&0,&0\end{vmatrix}=\pm u^{e_{\lambda}}.\tag{68}\]
Ferner ist diejenige Unter-Determinante von \([P_{\lambda}, Q_{\lambda}]\), deren Elementen-System man aus dem Vorstehenden durch Weglassung der letzten Horizontal- und der letzten Verticalreihe erhält, gleich \(\pm v^{e_{\lambda}-1}\), also nicht durch \(a_{\lambda}p+b_{\lambda}q\) theilbar. Folglich hat die Determinante
\[[P_{\lambda}, Q_{\lambda}]\text{ nur den \Sp{einen} Elementar-Theiler }(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}.\]
Daraus ergiebt sich zunächst
\[[\overline{P}, \overline{Q}]=\prod_{\lambda}[P_{\lambda}, Q_{\lambda}]=\prod_{\lambda}\Sic{28}(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}.\tag{69}\]
Ferner verschwinden von den Unter-Determinanten \((n-\varkappa)\)ter Ordnung von \([\overline{P}, \overline{Q}]\) nur diejenigen nicht für beliebige Werthe von \(p\), \(q\), welche sich, wenn man mit
\[[P_{\lambda}, Q_{\lambda}]^{(m)}\]
irgend eine Unter-Determinante \((e_{\lambda}-m)\)ter Ordnung von \([P_{\lambda}, Q_{\lambda}]\) oder wenn \(m=0\) diese Determinante selbst bezeichnet, in der Gestalt
\[\prod_{\lambda}[P_{\lambda}, Q_{\lambda}]^{(m_{\lambda})}\tag{70}\]
darstellen lassen, wo
\[\sum_{\lambda}m_{\lambda}=\varkappa\tag{71}\]
sein muß. Man hat also für jeden linearen Theiler von \NFolio{WE68}{329}\([\overline{P}, \overline{Q}]\) zu ermitteln, wie oft er in allen diesen Producten als Factor enthalten ist.

Es seien, wenn \(ap+bq\) irgend einer dieser Theiler ist, \(\lambda_1\ldots\lambda_r\) diejenigen Werthe von \(\lambda\), für welche \(a_{\lambda}=a\), \(b_{\lambda}=b\); und
\[e\ldots e^{(r-1)}\]
die zugehörigen Exponenten \(e_{\lambda}\), jedoch so geordnet, daß keiner von ihnen größer ist als der vorhergehende.

Wenn nun \(\varkappa\geqq r\) ist, so giebt es unter den betrachteten Unter-Determinanten wenigstens eine, in der \(m_{\lambda}\) für \(\lambda=\lambda_1\ldots\lambda_r\) den Werth \(1\) hat, und diese enthält den Factor \(ap+bq\) \Sp{nicht}. Ist aber \(\varkappa<r\), so müssen von den Zahlen \(m_1\ldots m_{\varrho}\) mindestens \(\varrho-\varkappa=\varrho-r+(r-k\Sic{29})\) den Werth Null haben, also auch unter den mit den Indices \(\lambda_1\ldots\lambda_r\) versehenen wenigstens \((r-\varkappa)\) solche sich finden. Es ist also jede Unterdeterminante \((n-\varkappa)\)ter Ordnung durch eine Potenz von \(ap+bq\) theilbar, deren Exponent die Summe von \((r-\varkappa)\) der Zahlen
\[e\ldots e^{(r-1)}\]
also sicher nicht kleiner als
\[\sum_{(k=\varkappa\ldots r-1)}e^{(k)}\]
ist. Setzt man also
\[\EqKey{or-eq-38-72}\begin{gathered}l=e+\ldots+e^{(r-1)}, l'=l-e, l''=l'-e'\\ \text{u. s. w.}\end{gathered}\tag{72}\]
so hat jede Unter-Determinante \((n-\varkappa)\)ter Ordnung von \([\overline{P}, \overline{Q}]\) den Theiler
\[(ap+bq)^{l^{(\varkappa)}},\]
wofern \(\varkappa<r\) ist. Unter ihnen giebt es aber stets eine, welche nicht durch eine höhere Potenz von \(ap+bq\) theilbar ist, und welche erhalten wird, wenn man denjenigen \(\varkappa\) Zahlen \(m_{\lambda}\), zu deren Indices die Exponenten
\[e\ldots e^{(\varkappa-1)}\]
gehören, den Werth Eins, allen übrigen aber den Werth \(0\) giebt. Hiernach ist also
\[(ap+bq)^{l}\] \NFolio{WE68}{330}die höchste Potenz von \(ap+bq\), die in \([\overline{P}, \overline{Q}]\) und
\[(ap+bq)^{l^{(\varkappa)}}\]
die höchste, welche in allen Unter-Determinanten \((n-\varkappa)\)ter Ordnung von \([\overline{P}, \overline{Q}]\) enthalten ist.\Fn{Wenn man, von den ursprünglichen Formen \(P\), \(Q\) ausgehend, für einen linearen Theiler \(ap+bq\) von \([P, Q]\) die zugehörigen Exponenten \(e\ldots e^{(r-1)}\) in der im Anfange angegebenen Weise bestimmt, so erhält man \[e=l-l', e'=l'-l''\ldots e^{(r-1)}=l^{(r-1)}.\] Dieselben Werthe von \(e\ldots e^{(r-1)}\) ergeben sich aber, da die Reihe der Zahlen \(l\), \(l'\ldots\) sich nicht ändert, wenn man \(ap+bq\) als einen Theiler von \([\overline{P}, \overline{Q}]\) ansieht, auch aus den Gleichungen \Go{or-eq-38-72}{(72)} unter der Voraussetzung, daß \[e\geqq e'\ldots\geqq e^{(r-1)}\] sei. Man kann daraus schließen, daß in dem Falle, wo \(r>1\) ist, \[\begin{aligned}&&l^{(\varkappa-1)}-l^{(\varkappa)}&\geqq l^{(\varkappa)}-l^{(\varkappa+1)}\\ &\text{oder }&2l^{(\varkappa)}&\geqq l^{(\varkappa-1)}\Sic{30}+l^{(\varkappa+1)}\end{aligned}\quad (\varkappa=1\ldots r-1)\] sein muß. Dies läßt sich mittels der obigen Relationen \Go{or-eq-14-27}{(27)} auch leicht direct nachweisen.} Hieraus folgt unmittelbar, daß die in dem vorstehenden Ausdrucke von \([\overline{P}, \overline{Q}]\) enthaltenen Factoren
\[(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}\]
\Sp{in der That sämmtlich Elementar-Theiler dieser Determinante sind}. Die aufgeworfene Frage ist also zu bejahen.

Um eine Anwendung von dem bewiesenen Satze zu geben, betrachte ich den Fall, wo die Determinante \([P, Q]\) \(n\) Elementar-Theiler hat --- unter denen jedoch auch gleiche vorkommen können --- die Exponenten \(e_1\ldots e_n\) also sämmtlich gleich Eins sind. Dann erhält man den Formeln (\Go{or-eq-20-44}{44}--\Go{or-eq-21-48}{48}) zufolge:
\NFolio{WE68}{331}\[\begin{aligned}P&=a_1X_1Y_1+a_2X_2Y_2\ldots+a_nX_nY_n,\\ Q&=b_1X_1Y_1+b_2X_2Y_2\ldots+b_nX_nY_n,\\ X_{\lambda}&=\sum_{\beta}(\beta,\lambda)'\frac{\partial(gP+hQ)}{dy_{\beta}}\Sic{31},\quad x_{\alpha}=\sum_{\lambda}(\alpha,\lambda)X_{\lambda},\\ Y_{\lambda}&=\sum_{\alpha}(\alpha,\lambda)\frac{\partial(gP+hQ)}{\partial x_{\alpha}},\quad y_{\beta}=\sum_{\lambda}(\beta,\lambda)'Y_{\lambda},\end{aligned}\tag{73}\]
wo \(X_{\lambda}\), \(Y_{\lambda}\), \((\alpha,\lambda)\), \((\beta,\lambda)'\) für \(X_{\lambda 0}\), \(Y_{\lambda 0}\), \((\alpha,\lambda,0)\), \((\beta,\lambda,0)'\) geschrieben ist. Nach dem Vorstehenden hat aber die Determinante der Form
\[p\overline{P}+q\overline{Q}=\sum_{\lambda}(a_{\lambda}p+b_{\lambda}q)X_{\lambda}Y_{\lambda}\]
die Elementar-Theiler
\[a_1p+b_1q\ldots a_np+b_nq;\]
es ist daher, wenn \(P\), \(Q\) in der angegebenen Gestalt sich sollen darstellen lassen, \Sp{nothwendig}, daß die Determinante \([P, Q]\) \(n\) Elementar-Theiler besitze. Es ist aber, wenn \([P, Q]\) einen ihrer linearen Theiler in der \(1\Sic{32}\)ten Potenz enthält, und die zugehörigen Exponenten \(e\), \(e'\ldots\) alle gleich Eins sind, \(l'=l-1\), \(l''=l-2\ldots\) u. s. w., \(r=l\), und daher jener Theiler auch ein allen Unter-Determinanten \((n-l+1)\)ter Ordnung gemeinschaftlicher. Und da auch umgekehrt ein gemeinschaftlicher linearer Theiler aller dieser Determinanten in \([P, Q]\) mindestens \(1\Sic{33}\)mal als Factor enthalten ist, so ergiebt sich der Satz:

\Sp{Damit es möglich sei, die Formen \(P\), \(Q\) durch \(n\) lineare Functionen \(X_1\ldots X_n\) von \(x_1\ldots x_n\), und \(n\) andere \(Y_1\ldots Y_n\) von \(y_1\ldots y_n\) in der Gestalt}
\[\begin{aligned}P&=a_1X_1Y_1+a_2X_2Y_2\ldots+a_nX_nY_n\\ Q&=b_1X_1Y_1+b_2X_2Y_2\ldots+b_nX_nY_n\end{aligned}\tag{74}\]
\Sp{auszudrücken, ist nothwendig und hinreichend, daß jeder lineare Theiler der Determinante \([P, Q]\), wenn er in derselben \(1\Sic{34}\)mal als Factor enthalten und \(l>1\) ist, auch ein gemeinschaftlicher Theiler aller Unter-Determinanten \((n-l+1)\)ter Ordnung von \([P, Q]\) sei.}

\NFolio{WE68}{332}\Head{\SecKey{1-s5}5.}
Aus den im Vorstehenden entwickelten Sätzen über bilineare Formen ergiebt sich nun unmittelbar eine Reihe analoger Theoreme für quadratische Formen.

\SecKey{1-i43}A. \Sp{Wenn zwei quadratische Formen \(\mathfrak{P}\), \(\mathfrak{Q}\) von \(n\) Veränderlichen \(x_1\ldots x_n\) durch Substitutionen von der Gestalt}
\[x_1=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\tag{75}\]
\Sp{gleichzeitig in zwei andere \(\mathfrak{P}'\), \(\mathfrak{Q}'\) von \(u_1\ldots u_n\) verwandelt werden, und die Substitutions-Determinante}
\[\begin{vmatrix}h_{11}&\ldots&h_{1n}\\ \hdotsfor{3}\\ h_{n1}&\ldots&h_{nn}\end{vmatrix}\]
\Sp{ist nicht gleich Null; so stimmen die Determinanten der beiden Formen}
\[p\mathfrak{P}+q\mathfrak{Q}, p\mathfrak{P}'+q\mathfrak{Q}'\]
\Sp{in ihren Elementar-Theilern überein.}

Bildet man nämlich die bilinearen Formen
\[\begin{aligned}P&=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{P}}{\partial x_{\beta}}y_{\beta},\quad Q=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{Q}}{\partial x_{\beta}}y_{\beta},\\ P'&=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{P}'}{\partial u_{\beta}}v_{\beta},\quad Q'=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{Q}'}{\partial u_{\beta}}v_{\beta},\end{aligned}\tag{76}\]
so sind die Determinanten von \(p\mathfrak{P}+q\mathfrak{Q}\), \(p\mathfrak{P}'+q\mathfrak{Q}'\) ihrer Definition nach identisch mit denen von \(pP+qQ\), \(pP'+qQ'\); die beiden letztern aber haben dieselben Elementar-Theiler, weil \(P\), \(Q\) in \(P'\), \(Q'\) übergehn, wenn man für \(x_1\ldots x_n\) die angegebenen Functionen von \(u_1\ldots u_n\), und für \(y_1\ldots y_n\) dieselben Functionen von \(v_1\ldots v_n\) setzt.

\SecKey{1-i45}\NFolio{WE68}{333}B. \Sp{Unter der Voraussetzung, daß die Determinante von \(p\mathfrak{P}+q\mathfrak{Q}\), die wieder mit \([\mathfrak{P}, \mathfrak{Q}]\) bezeichnet werden möge, nicht für beliebige Werthe der Größen \(p\), \(q\) verschwinde, seien}
\[(a_1p+b_1q)^{e_1}, \ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
\Sp{sämmtliche Elementar-Theiler derselben, und die Constanten \(a_1\), \(b_1\) u. s. w. so bestimmt, daß}
\[ga_1+hb_1=1, \ldots ga_{\varrho}+hb_{\varrho}=1,\tag{77}\]
\Sp{wo \(g\), \(h\) irgend zwei ganze Zahlen bedeuten, für welche die Determinante von \(g\mathfrak{P}+h\mathfrak{Q}\) nicht gleich Null ist. Dann lassen sich \(n\) homogene lineare Functionen von \(x_1\ldots x_n\)}
\[X_{10}\ldots X_{1(e_1-1)}\ldots X_{\varrho 0}\ldots X_{\varrho(e_{\varrho}-1)}\]
\Sp{so bestimmen, daß}
\[\EqKey{or-eq-45-78}\begin{aligned}\mathfrak{P}&=\sum_{\lambda}[a_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}-h(X_{\lambda}X_{\lambda})_{e_{\lambda}-1}]\\ \mathfrak{Q}&=\sum_{\lambda}[b_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}+g(X_{\lambda}X_{\lambda})_{e_{\lambda}-1}]\end{aligned}\tag{78}\]
\Sp{wird, in welchen Formeln}
\[(X_{\lambda}X_{\lambda})_{e_{\lambda}-1}=0\]
\Sp{zu setzen ist, wenn \(e_{\lambda}=1\).}

Da nämlich in \(P\) sowohl als in \(Q\) die Coefficienten von \(x_{\alpha}y_{\beta}\) und \(x_{\beta}y_{\alpha}\) einander gleich sind, so wird, wie schon im \Go{or-1-s3}{§. 4}\Sic{35} bemerkt worden, wenn man \(P\), \(Q\) in der unter \Go{or-eq-20-44}{(44)} angegebenen Gestalt darstellt, \(Y_{\lambda\mu}\) dieselbe Function von \(y_1\ldots y_n\) wie \(X_{\lambda\mu}\) von \(x_1\ldots x_n\), und daher \(Y_{\lambda\mu}=X_{\lambda\mu}\), wenn man \(y_1=x_1\ldots y_n=x_n\) setzt, wodurch sich zugleich \(P\), \(Q\) in \(\mathfrak{P}\), \(\mathfrak{Q}\) verwandeln.

\Sp{Setzt man}
\[X_{\lambda\mu}=\sum_{\beta}(\beta,\lambda,\mu)\left(\frac{1}{2}g\frac{\partial\mathfrak{P}}{\partial x_{\beta}}+\frac{1}{2}h\frac{\partial\mathfrak{Q}}{\partial x_{\beta}}\right),\tag{79}\] \NFolio{WE68}{334}\Sp{so hat man nach Gl.} \Go{or-eq-16-34}{(34)}
\[(\beta,\lambda,\mu)=\frac{C_{\beta\lambda\mu}}{\sqrt{C_{\lambda}}},\tag{80}\]
\Sp{wo \(C_{\lambda}\) und \(C_{\beta\lambda\mu}\) ganze Functionen von \(a_{\lambda}\), \(b_{\lambda}\) und den Coefficienten der Formen \(\mathfrak{P}\), \(\mathfrak{Q}\) sind. Zugleich ist}
\[\EqKey{or-eq-47-81}x_{\alpha}=\sum_{\lambda}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha,\lambda,\mu)X_{\lambda\mu}.\tag{81}\]

C. \Sp{Der Satz \Go{or-1-i43}{(A.)} ist auch umgekehrt richtig; d. h. wenn die Formen \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{P}'\), \(\mathfrak{Q}'\) so beschaffen sind, daß die Determinanten von}
\[p\mathfrak{P}+q\mathfrak{Q}, p\mathfrak{P}'+q\mathfrak{Q}'\]
\Sp{dieselben Elementar-Theiler}
\[(a_1p+b_1q)^{e_1}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
\Sp{haben, so können auch stets die Constanten \(h_{11}\ldots h_{nn}\) so bestimmt werden, daß durch die Substitutionen}
\[x_1=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\]
\Sp{\(\mathfrak{P}\) in \(\mathfrak{P}'\) und zugleich \(\mathfrak{Q}\) in \(\mathfrak{Q}'\) übergeht.}

Man hat zu dem Ende die \(n\) Functionen
\[U_{10}\ldots U_{1(e_1-1)}\ldots U_{\varrho 0}\ldots U_{\varrho(e_{\varrho}-1)}\]
der Größen \(u_1\ldots u_{\varrho}\Sic{36}\) zu bestimmen, durch welche sich \(\mathfrak{P}'\), \(\mathfrak{Q}'\) in der Gestalt
\[\begin{aligned}\mathfrak{P}'&=\sum_{\lambda}[a_{\lambda}(U_{\lambda}U_{\lambda})_{e_{\lambda}}-h(U_{\lambda}U_{\lambda})_{e_{\lambda}-1}]\\ \mathfrak{Q}'&=\sum_{\lambda}[b_{\lambda}(U_{\lambda}U_{\lambda})_{e_{\lambda}}+g(U_{\lambda}U_{\lambda})_{e_{\lambda}-1}]\end{aligned}\tag{82}\]
ausdrücken lassen. Dann wird nach dem vorhergehenden Satze
\[\mathfrak{P}=\mathfrak{P}', \mathfrak{Q}=\mathfrak{Q}',\tag{83}\]
wenn man
\[x_{\alpha}=\sum\Sic{37}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha,\lambda,\mu)U_{\lambda\mu}\tag{84}\]
setzt.

\NFolio{WE68}{335}D. \Sp{Auch der Satz \Go{or-1-i45}{(B)} läßt sich umkehren. Nimmt man die Zahlen \(e_1\ldots e_{\varrho}\) und die Constanten \(g\), \(h\), \(a_1\), \(b_1\ldots a_{\varrho}\), \(b_{\varrho}\) den Bedingungen}
\[\sum e_{\lambda}=n, ga_1+hb_1=1\ldots ga_{\varrho}+hb_{\varrho}=1\]
\Sp{gemäß im Übrigen aber nach Willkür an, und setzt}
\[\begin{gathered}\mathfrak{P}_{\lambda}=a_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}-h(X_{\lambda}X_{\lambda})_{e_{\lambda}-1},\\ \mathfrak{Q}_{\lambda}=b_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}+g(X_{\lambda}X_{\lambda})_{e_{\lambda}-1},\\ \overline{\mathfrak{P}}=\sum\mathfrak{P}_{\lambda},\quad \overline{\mathfrak{Q}}=\sum\mathfrak{Q}_{\lambda};\end{gathered}\]
\Sp{so hat die Determinante \([\mathfrak{P}_{\lambda}, \mathfrak{Q}_{\lambda}]\), wenn man die Form \(p\mathfrak{P}_{\lambda}+q\mathfrak{Q}_{\lambda}\) als Function der \(e_{\lambda}\) in ihr vorkommenden Größen}
\[X_{\lambda 0}\ldots X_{\lambda(e_{\lambda}-1)}\]
\Sp{betrachtet, nur den einen Elementar-Theiler}
\[(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}},\]
\Sp{und dieser ist zugleich ein Elementar-Theiler der Determinante \([\overline{\mathfrak{P}}, \overline{\mathfrak{Q}}]\).}

Wenn man daher in \(\overline{\mathfrak{P}}\), \(\overline{\mathfrak{Q}}\) für die \(n\) Größen \(X\) beliebige, jedoch von einander unabhängige homogene lineare Functionen der Veränderlichen \(x_1\ldots x_n\) substituirt, so erhält man stets quadratische Formen \(\mathfrak{P}\), \(\mathfrak{Q}\) von der Beschaffenheit, daß die Determinante \([\mathfrak{P}, \mathfrak{Q}]\) die Elementar-Theiler
\[(a_1p+b_1q)^{e_1}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
besitzt.

E. \Sp{Wenn die Anzahl der Elementar-Theiler von \([\mathfrak{P}, \mathfrak{Q}]\) gleich \(n\), jede der Zahlen \(e_{\lambda}\) also gleich Eins ist, so erhalten die Gleichungen} (\Go{or-eq-45-78}{78}--\Go{or-eq-47-81}{81}) \Sp{die Gestalt:}
\NFolio{WE68}{336}\[\left\{\begin{aligned}\mathfrak{P}&=a_1X_1^{2}+a_2X_2^{2}\ldots+a_nX_n^{2},\\ \mathfrak{Q}&=b_1X_1^{2}+b_2X_2^{2}\ldots+b_nX_n^{2},\\ X_{\alpha}&=\sum_{\beta}(\beta,\alpha)\left(\frac{1}{2}g\frac{\partial\mathfrak{P}}{\partial x_{\beta}}+\frac{1}{2}h\frac{\partial\mathfrak{Q}}{\partial x_{\beta}}\right)\\ (\beta,\alpha)&=\frac{C_{\beta\alpha}}{\sqrt{C_{\alpha}}}\\ x_{\alpha}&=\sum_{\beta}(\beta,\alpha)\Sic{38}X_{\beta},\end{aligned}\right.\tag{85}\]
\Sp{wo \(\alpha\) für \(\lambda\), und \(C_{\beta\alpha}\) für \(C_{\beta\alpha 0}\) geschrieben ist.}

Umgekehrt \Sp{müssen}, wenn sich \(\mathfrak{P}\), \(\mathfrak{Q}\) aus den Quadraten linearer Functionen der Größen \(x_1\ldots x_n\) sollen zusammensetzen lassen, die Zahlen \(e_{\lambda}\) sämmtlich gleich Eins sein. Dazu ist aber erforderlich und hinreichend, daß jeder lineare Theiler der Determinante \([\mathfrak{P}, \mathfrak{Q}]\), welcher in derselben \(l\)mal als Factor vorkommt, auch ein gemeinschaftlicher Theiler aller Unter-Determinanten \((l-1)\Sic{39}\)ter Ordnung von \([\mathfrak{P}, \mathfrak{Q}]\) sei.

F. \Sp{Diese Bedingung ist, wie ich in der oben angeführten Abhandlung} (Monatsberichte der Akademie v. J. 1858, S. 207) \Sp{gezeigt habe, stets erfüllt, wenn die Coefficienten von \(\mathfrak{P}\), \(\mathfrak{Q}\) reell sind und unter den Formen}
\[p\mathfrak{P}+q\mathfrak{Q}\]
\Sp{irgend eine sich findet, welche bei reellen Werthen von \(x_1\ldots x_n\) nur gleich Null werden kann, wenn diese Größen selbst sämmtlich verschwinden.}

Der Beweis dieses Satzes kann jetzt nach vollständiger Entwicklung der Ausdrücke von \(\mathfrak{P}\), \(\mathfrak{Q}\) durch die Größen \(X\) unmittelbar aus der Gleichung
\[g\mathfrak{P}+h\mathfrak{Q}=\sum_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}\]
abgeleitet werden. Man muß jedoch für diesen Zweck den Größen \(g\), \(h\), \(g'\), \(h'\) beliebige reelle Werthe beilegen, welche nur der Bedingung, daß \(gh'-hg'=1\) sei und die Determinante der Form \(g\mathfrak{P}+h\mathfrak{Q}\) nicht verschwinde, zu genügen brauchen. \NFolio{WE68}{337}Wenn dann für einen bestimmten Werth von \(\lambda\) der Quotient \(\frac{b_{\lambda}}{a_{\lambda}}\), und somit der Gleichung \(ga_{\lambda}+hb_{\lambda}=1\) wegen auch jede der Größen \(a_{\lambda}\), \(b_{\lambda}\) selbst reell ist, und \(\varepsilon_{\lambda}\) die positive oder die negative Einheit bedeutet, jenachdem \(C_{\lambda}\) positiv oder negativ ist, so wird, wenn man
\[X_{\lambda\mu}=\sqrt{\varepsilon_{\lambda}}\cdot\mathfrak{X}_{\lambda\mu}\]
setzt, \(\mathfrak{X}_{\lambda\mu}\) eine lineare Function von \(x_1\ldots x_n\) mit reellen Coefficienten, und man hat
\[(X_{\lambda}X_{\lambda})_{e_{\lambda}}=\varepsilon_{\lambda}(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}.\]
Ist dagegen \(\frac{b_{\lambda}}{a_{\lambda}}\) eine complexe Größe, so gesellt sich zu dem Elementar-Theiler
\[(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}\]
von \([\mathfrak{P}, \mathfrak{Q}]\) ein zweiter
\[(a_{\lambda'}p+b_{\lambda'}q)^{e_{\lambda}},\]
in welchem \(a_{\lambda'}\), \(b_{\lambda'}\) die mit \(a_{\lambda}\), \(b_{\lambda}\) conjugirten complexen Grössen sind. Giebt man dann den Wurzelgrößen \(\sqrt{C_{\lambda}}\), \(\sqrt{C_{\lambda'}}\) ebenfalls conjugirte Werthe, und setzt
\[\begin{aligned}X_{\lambda\mu}&=\mathfrak{X}_{\lambda\mu}+i\mathfrak{X}_{\lambda\mu}'\\ X_{\lambda'\mu}&=\mathfrak{X}_{\lambda\mu}-i\mathfrak{X}_{\lambda\mu}',\end{aligned}\]
so werden auch \(\mathfrak{X}_{\lambda\mu}\) und \(\mathfrak{X}_{\lambda\mu}'\) lineare Functionen von \(x_1\ldots x_n\) mit reellen Coefficienten; und man hat
\[(X_{\lambda}X_{\lambda})_{e_{\lambda}}+(X_{\lambda'}X_{\lambda'})_{e_{\lambda'}}=2(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}-2(\mathfrak{X}_{\lambda}'\mathfrak{X}_{\lambda}')_{e_{\lambda}}.\]
Hiernach kann man, wenn unter den Quotienten \(\frac{b_{\lambda}}{a_{\lambda}}\) sich \(\sigma\) reelle finden, \(g\mathfrak{P}+h\mathfrak{Q}\) in der Gestalt
\[g\mathfrak{P}+h\mathfrak{Q}=\sum_{\lambda=1\ldots\sigma}\varepsilon_{\lambda}(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}+2\sum_{\left(\lambda=\sigma+1\ldots\sigma+\frac{\varrho-\sigma}{2}\right)}\left[(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}-(\mathfrak{X}_{\lambda}'\mathfrak{X}_{\lambda}')_{e_{\lambda}}\right]\]
so darstellen, daß zu reellen Werthen der ursprünglichen Veränderlichen \(x\) auch stets reelle Werthe der neu eingeführten \(\mathfrak{X}\) gehören. Ist nun für irgend einen Werth von \(\lambda\) der Exponent \NFolio{WE68}{338}\(e_{\lambda}>1\), so wird \(g\mathfrak{P}+h\mathfrak{Q}=0\), wenn man sämmtliche Größen \(\mathfrak{X}\), \(\mathfrak{X}'\) außer \(\mathfrak{X}_{\lambda 0}\) gleich Null setzt. Ferner verschwindet, wenn \(\lambda\) eine der Zahlen \(\sigma+1\ldots\sigma+\frac{\varrho-\sigma}{2}\) ist, auch in dem Falle daß \(e_{\lambda}=1\), \(g\mathfrak{P}+h\mathfrak{Q}\) dadurch, daß man \(\mathfrak{X}_{\lambda 0}=\mathfrak{X}_{\lambda 0}'\), die übrigen \(\mathfrak{X}\), \(\mathfrak{X}'\) aber gleich Null setzt. Daraus folgt, daß wenn unter den Formen \(g\mathfrak{P}+h\mathfrak{Q}\) sich eine findet, die bei reellen Werthen der Veränderlichen \(x_1\ldots x_n\) nur gleich Null wird, wenn diese sämmtlich verschwinden, die Determinante von \(p\mathfrak{P}+q\mathfrak{Q}\) nothwendig \(n\) Elementar-Theiler besitzt und zugleich die Quotienten \(\frac{b_{\lambda}}{a_{\lambda}}\) alle reell sind. Dann aber erhält die vorstehende Gleichung die Gestalt
\[g\mathfrak{P}+h\mathfrak{Q}=\sum_{(\lambda=1\ldots\varrho)}\varepsilon_{\lambda}\mathfrak{X}_{\lambda}^{2},\]
(wo \(\mathfrak{X}_{\lambda}\) statt \(\mathfrak{X}_{\lambda 0}\) geschrieben ist) und es müssen daher die Zahlen \(\varepsilon_{\lambda}\) alle denselben Werth \((\varepsilon)\) haben. Ferner ist nach Gl. \Go{or-eq-18-38}{(38)}
\[g'\mathfrak{P}+h'\mathfrak{Q}=\sum_{\lambda}\varepsilon_{\lambda}c_{\lambda}\mathfrak{X}_{\lambda}^{2},\]
und daher
\[\begin{aligned}\mathfrak{P}&=\varepsilon\sum_{\lambda}a_{\lambda}\mathfrak{X}_{\lambda}^{2},\\ \mathfrak{Q}&=\varepsilon\sum_{\lambda}b_{\lambda}\mathfrak{X}_{\lambda}^{2},\end{aligned}\]
wo \(\varepsilon=\pm 1\) ist, \(\mathfrak{X}_1\ldots\mathfrak{X}_{\varrho}\) homogene lineare Functionen von \(x_1\ldots x_n\) mit reellen Coefficienten, und die Constanten \(a_{\lambda}\), \(b_{\lambda}\) ebenfalls sämmtlich reelle Größen sind.

\selectlanguage{german}\frenchspacing
\UnitStart{2}{No. 2}{2. Functionen ohne Differentialquotienten (1872)}
\Source{\emph{Mathematische Werke}~II (1895), pp.~71--74}
\PaperTitle{\NFolio{WE72}{71}ÜBER CONTINUIRLICHE FUNCTIONEN EINES REELLEN ARGUMENTS, DIE FÜR KEINEN WERTH DES LETZTEREN EINEN BESTIMMTEN DIFFERENTIALQUOTIENTEN BESITZEN.}
\Center{(Gelesen in der Königl. Akademie der Wissenschaften am 18. Juli 1872.)}
Bis auf die neueste Zeit hat man allgemein angenommen, dass eine eindeutige und continuirliche Function einer reellen Veränderlichen auch stets eine erste Ableitung habe, deren Werth nur an einzelnen Stellen unbestimmt oder unendlich gross werden könne. Selbst in den Schriften von \Sp{Gauss}, \Sp{Cauchy}, \Sp{Dirichlet} findet sich meines Wissens keine Äusserung, aus der unzweifelhaft hervorginge, dass diese Mathematiker, welche in ihrer Wissenschaft die strengste Kritik überall zu üben gewohnt waren, anderer Ansicht gewesen seien. Erst \Sp{Riemann} hat, wie ich von einigen seiner Zuhörer erfahren, mit Bestimmtheit ausgesprochen (i. J. 1861, oder vielleicht auch schon früher), dass jene Annahme unzulässig sei und z. B. bei der durch die unendliche Reihe
\[\sum_{n=1}^{\infty}\frac{\sin(n^{2}x)}{n^{2}}\]
dargestellten Function sich nicht bewahrheite. Leider ist der Beweis hierfür von Riemann nicht veröffentlicht worden und scheint sich auch nicht in seinen Papieren oder durch mündliche Überlieferung erhalten zu haben. Dieses ist um so mehr zu bedauern, als ich nicht einmal mit Sicherheit habe erfahren können, wie Riemann seinen Zuhörern gegenüber sich ausgedrückt hat. Die Mathematiker, welche sich, nachdem die Riemann'sche Behauptung in weiteren Kreisen bekannt geworden war, mit dem Gegenstande beschäftigt haben, scheinen (wenigstens in ihrer Mehrzahl) der Ansicht gewesen zu sein, \NFolio{WE72}{72}es genüge, die Existenz von Functionen nachzuweisen, welche in jedem noch so kleinen Intervalle ihres Arguments Stellen darbieten, wo sie nicht differentiirbar sind. Dass es Functionen dieser Art giebt, lässt sich ausserordentlich leicht nachweisen, und ich glaube daher, dass Riemann nur solche Functionen im Auge gehabt hat, die für \Sp{keinen} Werth ihres Arguments einen bestimmten Differentialquotienten besitzen. Der Beweis dafür, dass die angegebene trigonometrische Reihe eine Function dieser Art darstelle, scheint mir indessen einigermassen schwierig zu sein; man kann aber leicht continuirliche Functionen eines reellen Arguments \(x\) bilden, für welche sich mit den einfachsten Mitteln nachweisen lässt, dass sie für keinen Werth von \(x\) einen bestimmten Differentialquotienten besitzen.

Dies kann z. B. folgendermassen geschehen.

Es sei \(x\) eine reelle Veränderliche, \(a\) eine \Sp{ungrade ganze} Zahl, \(b\) eine \Sp{positive} Constante, \Sp{kleiner} als \(1\), und
\[f(x)=\sum_{n=0}^{\infty}b^{n}\cos(a^{n}x\pi);\]
so ist \(f(x)\) eine stetige Function, von der sich zeigen lässt, dass sie, sobald der Werth des Products \(ab\) eine gewisse Grenze übersteigt, an \Sp{keiner Stelle einen bestimmten Differentialquotienten besitzt.}

Es sei \(x_0\) irgend ein bestimmter Werth von \(x\), und \(m\) eine beliebig angenommene ganze positive Zahl; so giebt es eine bestimmte ganze Zahl \(\alpha_m\), für welche die Differenz
\[a^{m}x_0-\alpha_m,\]
die mit \(x_{m+1}\) bezeichnet werde, \(>-\frac{1}{2}\), aber \(\leqq\frac{1}{2}\) ist.

Setzt man dann
\[x'=\frac{\alpha_m-1}{a^{m}},\quad x''=\frac{\alpha_m+1}{a^{m}},\]
so hat man
\[x'-x_0=-\frac{1+x_{m+1}}{a^{m}},\quad x''-x_0=\frac{1-x_{m+1}}{a^{m}};\]
es ist also
\[x'<x_0<x''.\]
Man kann aber \(m\) so gross annehmen, dass \(x'\), \(x''\) beide der Grösse \(x_0\) so nahe kommen, wie man will.

\NFolio{WE72}{73}Nun ist
\[\begin{aligned}\frac{f(x')-f(x_0)}{x'-x_0}&=\sum_{n=0}^{\infty}\left(b^{n}\cdot\frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_0\pi)}{x'-x_0}\right)\\ &=\sum_{n=0}^{m-1}\left((ab)^{n}\cdot\frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_0\pi)}{a^{n}(x'-x_0)}\right)\\ &+\sum_{n=0}^{\infty}\left(b^{m+n}\cdot\frac{\cos(a^{m+n}x'\pi)-\cos(a^{m+n}x_0\pi)}{x'-x_0}\right).\end{aligned}\]
Der erste Theil dieses Ausdruckes ist, da
\[\frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_0\pi)}{a^{n}(x'-x_0)}=-\pi\sin\left(a^{n}\frac{x'+x_0}{2}\pi\right)\cdot\frac{\sin\left(a^{n}\frac{x'-x_0}{2}\pi\right)}{a^{n}\frac{x'-x_0}{2}\pi}\]
und der Werth von
\[\frac{\sin\left(a^{n}\frac{x'-x_0}{2}\pi\right)}{a^{n}\frac{x'-x_0}{2}\pi}\]
stets zwischen \(-1\) und \(+1\) liegt, dem absoluten Betrage nach kleiner als
\[\pi\sum_{n=0}^{m-1}(ab)^{n},\]
also auch kleiner als
\[\frac{\pi}{ab-1}(ab)^{m}.\]

Ferner hat man, weil \(a\) eine ungrade Zahl ist:
\[\begin{aligned}\cos(a^{m+n}x'\pi)&=\cos(a^{n}(\alpha_m-1)\pi)=-(-1)^{\alpha_m},\\ \cos(a^{m+n}x_0\pi)&=\cos(a^{n}\alpha_m\pi+a^{n}x_{m+1}\pi)=(-1)^{\alpha_m}\cos(a^{n}x_{m+1}\pi),\end{aligned}\]
also
\[\sum_{n=0}^{\infty}b^{m+n}\cdot\left(\frac{\cos(a^{m+n}x'\pi)-\cos(a^{m+n}x_0\pi)}{x'-x_0}\right)=(-1)^{\alpha_m}(ab)^{m}\sum_{n=0}^{\infty}\frac{1+\cos(a^{n}x_{m+1}\pi)}{1+x_{m+1}}b^{n}.\]
Alle Glieder der Summe
\[\sum_{n=0}^{\infty}\frac{1+\cos(a^{n}x_{m+1}\pi)}{1+x_{m+1}}b^{n}\]
sind positiv, und das erste, da \(\cos(x_{m+1}\pi)\) nicht negativ ist, \(1+x_{m+1}\) aber zwischen \(\frac{1}{2}\) und \(\frac{3}{2}\) liegt, nicht kleiner als \(\frac{2}{3}\).

\NFolio{WE72}{74}Hiernach hat man
\[\frac{f(x')-f(x_0)}{x'-x_0}=(-1)^{\alpha_m}(ab)^{m}.\eta\left(\frac{2}{3}+\varepsilon\frac{\pi}{ab-1}\right),\]
wo \(\eta\) eine positive Grösse, die \(>1\), bezeichnet, während \(\varepsilon\) zwischen \(-1\) und \(+1\) enthalten ist.

Ebenso ergiebt sich
\[\frac{f(x'')-f(x_0)}{x''-x_0}=-(-1)^{\alpha_m}(ab)^{m}.\eta_1\left(\frac{2}{3}+\varepsilon_1\frac{\pi}{ab-1}\right),\]
wo \(\eta_1\) ebenso wie \(\eta\) positiv und \(>1\) ist, \(\varepsilon_1\) aber zwischen \(-1\) und \(+1\) liegt.

Nimmt man nun \(a\), \(b\) so an, dass \(ab>1+\frac{3}{2}\pi\), also
\[\frac{2}{3}>\frac{\pi}{ab-1}\]
ist, so haben
\[\frac{f(x')-f(x_0)}{x'-x_0},\quad \frac{f(x'')-f(x_0)}{x''-x_0}\]
stets \Sp{entgegengesetzte} Zeichen, werden aber \Sp{beide}, wenn \(m\) ohne Ende wächst, \Sp{unendlich gross.}

Hieraus ergiebt sich unmittelbar, dass \(f(x)\) an der Stelle \((x=x_0)\) weder einen bestimmten endlichen, noch auch einen bestimmten unendlich grossen Differentialquotienten besitzt.

\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Darstellbarkeit willkürlicher Functionen (1885)}
\Source{\emph{Mathematische Werke}~III (1903), pp.~1--37; first in the \emph{Sitzungsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1885, pp.~633--639 and 789--805}
\PaperTitle{\NFolio{WE85w}{1}ÜBER DIE ANALYTISCHE DARSTELLBARKEIT SOGENANNTER WILLKÜRLICHER FUNCTIONEN REELLER ARGUMENTE.}
\Center{(Aus dem Sitzungsbericht der Königl. Akademie der Wissenschaften vom 9. und 30. Juli 1885.)}
\Head{\SecKey{3-s1}1.}
Das Hauptergebniss der nachstehenden Untersuchung lässt sich, wenn man sich zunächst auf Functionen \Sp{einer} Veränderlichen beschränkt, folgendermaassen aussprechen:

Es sei \(x\) eine reelle Veränderliche, welche jeden dem Intervall \((-\infty\cdots+\infty)\) angehörigen Werth annehmen kann, ferner bedeute \(f(x)\) eine reelle und durchweg continuirliche Function von \(x\), so lässt sich stets auf mannigfaltige Weise eine Reihe von ganzen Functionen \(f_{1}(x)\), \(f_{2}(x)\), \(\ldots\) der Art bilden, dass für jeden der betrachteten Werthe von \(x\)
\[f(x)=f_{1}(x)+f_{2}(x)+\cdots\]
ist. Dabei ist die Reihe \(f_{1}(x)+f_{2}(x)+\cdots\) in jedem endlichen Intervalle gleichmässig convergent.

Ist \(f(x)\) eine für jeden reellen Werth der Veränderlichen \(x\) eindeutig definirte, reelle und stetige Function, deren absoluter Betrag eine endliche obere Grenze hat, so gilt bekanntlich die nachstehende Gleichung, in der \(u\) eine zweite reelle Veränderliche bedeutet und unter \(k\) eine von \(x\) und \(u\) unabhängige positive Grösse zu verstehen ist:
\[\EqKey{or-eq-72-1}\operatorname*{Lim}_{k=0}\frac{1}{k\sqrt{\pi}}\int_{-\infty}^{+\infty}f(u)e^{-\left(\frac{u-x}{k}\right)^{2}}du=f(x).\tag{1.}\]

Der in dieser Gleichung ausgesprochene Satz lässt sich leicht verallgemeinern.

\NFolio{WE85w}{2}Es werde irgend eine Function \(\psi(x)\) von derselben Beschaffenheit wie \(f(x)\) angenommen, welche ihr Zeichen nicht ändert, der Gleichung \(\psi(-x)=\psi(x)\) genügt und überdies der Bedingung entspricht, dass das Integral
\[\int_{0}^{+\infty}\psi(x)dx\]
einen endlichen Werth haben muss, der mit \(\omega\) bezeichnet werden möge. Setzt man dann
\[F(x,k)=\frac{1}{2k\omega}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du,\tag{2.}\]
so ist
\[\EqKey{or-eq-74-3}\operatorname*{Lim}_{k=0}F(x,k)=f(x).\tag{3.}\]

In Betreff des Beweises der Gleichungen \Go{or-eq-72-1}{(1.)} und \Go{or-eq-74-3}{(3.)} möge Folgendes bemerkt werden. Es seien \(a_{1}\), \(a_{2}\), \(b_{1}\), \(b_{2}\) positive Grössen, \(b_{1}>a_{1}\), \(b_{2}>a_{2}\), so hat man
\[\begin{aligned}&\frac{1}{k}\int_{-b_{1}}^{b_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du-\frac{1}{k}\int_{-a_{1}}^{a_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du\\&\quad=\frac{1}{k}\int_{-b_{1}}^{-a_{1}}f(u)\psi\left(\frac{u-x}{k}\right)du+\frac{1}{k}\int_{a_{2}}^{b_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du\\&\quad=f(-b_{1}\cdots-a_{1})\int_{\frac{a_{1}+x}{k}}^{\frac{b_{1}+x}{k}}\psi(u)du+f(a_{2}\ldots b_{2})\int_{\frac{a_{2}-x}{k}}^{\frac{b_{2}-x}{k}}\psi(u)du.\FnM{or1}\end{aligned}\]\par\nobreak \FnT{or1}{Ich bezeichne mit \(f(x_{1}\ldots x_{2})\) einen Mittelwerth zwischen dem kleinsten und grössten derjenigen Werthe, welche \(f(x)\) in dem Intervall von \(x=x_{1}\) bis \(x=x_{2}\) annimmt.}

In Verbindung mit den in Betreff der Functionen \(f(x)\), \(\psi(x)\) gemachten Annahmen lehrt diese Gleichung, dass das Integral
\[\frac{1}{k}\int_{-a_{1}}^{a_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du,\]
wenn man den Grössen \(x\), \(k\) bestimmte Werthe giebt und dann \(a_{1}\), \(a_{2}\) unabhängig von einander unendlich gross werden lässt, sich einer bestimmten \NFolio{WE85w}{3}endlichen Grenze nähert, und somit das Integral
\[\frac{1}{k}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du\]
eine wohldefinirte Grösse ist.

Dies festgestellt, sei nun \(\delta\) eine beliebig klein anzunehmende positive Grösse, so ist
\[\begin{aligned}F(x,k)&=\frac{1}{2k\omega}\int_{-\infty}^{x-\delta}f(u)\psi\left(\frac{u-x}{k}\right)du+\frac{1}{2k\omega}\int_{x+\delta}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du\\&+\frac{1}{2k\omega}\int_{x-\delta}^{x}f(u)\psi\left(\frac{u-x}{k}\right)du+\frac{1}{2k\omega}\int_{x}^{x+\delta}f(u)\psi\left(\frac{u-x}{k}\right)du\\&=\frac{1}{2\omega}f(-\infty\ldots x-\delta)\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du+\frac{1}{2\omega}f(x+\delta\cdots+\infty)\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du\\&+\frac{1}{2\omega}\int_{0}^{\frac{\delta}{k}}(f(x-ku)+f(x+ku))\psi(u)du.\end{aligned}\]

Daraus folgt
\[\begin{aligned}F(x,k)-f(x)&=\frac{f(-\infty\cdots+\infty)-f(x)}{\omega}\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du\\&+\frac{1}{2\omega}\int_{0}^{\frac{\delta}{k}}(f(x-ku)+f(x+ku)-2f(x))\psi(u)du\\&=\frac{f(-\infty\cdots+\infty)-f(x)}{\omega}\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du\\&+\frac{1}{2}\varepsilon_{1}(f(x-\varepsilon\delta)+f(x+\varepsilon\delta)-2f(x)),\end{aligned}\]
wo \(\varepsilon\), \(\varepsilon_{1}\) positive, zwischen \(0\) und \(1\) enthaltene Grössen bedeuten.

Nun seien \(x_{1}\), \(x_{2}\) irgend zwei bestimmte Werthe von \(x\), \(G\) die obere Grenze für den absoluten Betrag von \(f(x)\), und \(g_{1}\), \(g_{2}\) zwei positive Grössen, die beliebig klein angenommen werden können. Dann kann man zunächst der Grösse \(\delta\) einen so kleinen Werth geben, dass der absolute Betrag von
\[\frac{1}{2}(f(x-u)+f(x+u)-2f(x))\] \NFolio{WE85w}{4}stets kleiner als \(g_{1}\) ist, wenn \(x\) in dem Intervall \((x_{1}\ldots x_{2})\), und zugleich \(u\) in dem Intervall \((0\ldots\delta)\) angenommen wird. Hat man einen solchen Werth von \(\delta\) fixirt, so kann man ferner eine positive Grösse \(k'\) so bestimmen, dass für jeden Werth von \(k\), der \(<k'\),
\[\frac{2G}{\omega}\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du<g_{2},\]
also vermöge der vorstehenden Gleichung die Differenz zwischen \(F(x,k)\) und \(f(x)\) ihrem absoluten Betrage nach kleiner als \(g_{1}+g_{2}\) ist, und zwar für jeden der betrachteten Werthe von \(x\).

Hiermit ist also nicht nur bewiesen, dass \(F(x,k)\) für jeden einzelnen Werth von \(x\) der Grenze \(f(x)\) sich nähert, wenn \(k\) unendlich klein wird, sondern auch, dass die Annäherung für alle einem endlichen Intervalle angehörigen Werthe von \(x\) eine gleichmässige ist.

Aus der Gleichung \Go{or-eq-74-3}{(3.)} ziehe ich nun eine bemerkenswerthe Folgerung.

Unter den Functionen \(\psi(x)\), welche den oben angegebenen Bedingungen entsprechen, giebt es unzählige, welche transcendente ganze Functionen und zugleich so beschaffen sind, dass auch die zugehörigen Functionen \(F(x,k)\) für jeden bestimmten Werth der Grösse \(k\) in beständig convergirende Potenzreihen von \(x\) entwickelt werden können. Nimmt man für \(\psi(x)\) eine derartige Function, z. B. \(\psi(x)=e^{-xx}\), so ergiebt sich der folgende Satz:

A. »Ist \(f(x)\) eine nur für reelle Werthe der Veränderlichen \(x\) eindeutig definirte und durchweg stetige Function, so lässt sich auf mannigfaltige Weise eine transcendente \Sp{ganze} Function \(F(x,k)\) herstellen, welche ausser \(x\) noch einen veränderlichen (positiven) Parameter \(k\) enthält und so beschaffen ist, dass für jeden reellen Werth von \(x\) die Gleichung
\[\operatorname*{Lim}_{k=0}F(x,k)=f(x)\]
besteht.«

Unter der Bedingung, dass die Veränderliche \(x\) auf irgend ein endliches Intervall beschränkt werde, kann man ferner, wie gezeigt worden ist, nach Annahme einer beliebig kleinen positiven Grösse \(g'\), dem Parameter \(k\) einen so kleinen Werth \(k'\) geben, dass für jeden Werth von \(x\) die Differenz zwischen \NFolio{WE85w}{5}\(F(x,k')\) und \(f(x)\) ihrem absoluten Betrage nach kleiner als \(g'\) ist. Stellt man sodann \(F(x,k')\) in der Form einer Potenzreihe
\[A_{0}+A_{1}x+A_{2}x^{2}+\cdots\]
dar und bezeichnet die Summe der \(n\) ersten Glieder dieser Reihe mit \(G(x)\), so kann man, nach Annahme einer anderen positiven Grösse \(g''\), dem \(n\) einen so grossen Werth geben, dass für jeden dem angenommenen Intervall angehörigen Werth von \(x\) der absolute Betrag von \(F(x,k')-G(x)\) kleiner als \(g''\), mithin der absolute Betrag von \(f(x)-G(x)\) kleiner als \(g'+g''\) ist.

Damit ist bewiesen:

B. »Ist \(f(x)\) eine Function von der angegebenen Beschaffenheit, und wird die Veränderliche \(x\) auf irgend ein endliches Intervall beschränkt, so lässt sich, nach Annahme einer beliebig kleinen positiven Grösse \(g\), auf mannigfaltige Weise eine \Sp{ganze rationale} Function \(G(x)\) bestimmen, welche in dem festgesetzten Intervalle sich der Function \(f(x)\) so genau anschliesst, dass die Differenz \(f(x)-G(x)\) ihrem absoluten Betrage nach beständig kleiner als \(g\) ist.«

Nun nehme man zwei unendliche Reihen positiver Grössen
\[\begin{aligned}&a_{1},a_{2},a_{3},\ldots,\\&g_{1},g_{2},g_{3},\ldots\end{aligned}\]
so an, dass \(\operatorname*{Lim}\limits_{n=\infty}a_{n}=\infty\) ist und \(\sum\limits_{\nu=1}^{\infty}g_{\nu}\) einen endlichen Werth hat; dann kann man dem Vorstehenden gemäss eine Reihe von ganzen rationalen Functionen
\[G_{1}(x),G_{2}(x),G_{3}(x),\ldots\]
so bestimmen, dass (für \(\nu=1,2,\ldots\infty\))
\[|f(x)-G_{\nu}(x)|<g_{\nu}\]
ist, wenn \(x\) in dem Intervall \((-a_{\nu}\ldots a_{\nu})\) liegt. Setzt man sodann
\[f_{0}(x)=G_{1}(x),\quad f_{\nu}(x)=G_{\nu+1}(x)-G_{\nu}(x),\]
so ist
\[\sum_{\nu=0}^{n}f_{\nu}(x)=G_{n+1}(x)\]
und für jeden bestimmten Werth von \(x\)
\[\operatorname*{Lim}_{n=\infty}G_{n+1}(x)=f(x);\] \NFolio{WE85w}{6}woraus sich
\[f(x)=\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
ergiebt.

Nun seien \(x_1\), \(x_2\) irgend zwei bestimmte, endliche Werthe von \(x\), so ergiebt sich aus den Ungleichheiten
\[\begin{aligned}&|f(x)-G_{\nu}(x)|<g_{\nu},&&(-a_{\nu}\leqq x\leqq a_{\nu})\\&|f(x)-G_{\nu+1}(x)|<g_{\nu+1},&&(-a_{\nu+1}\leqq x\leqq a_{\nu+1})\end{aligned}\]
dass für jeden dem Intervalle \((x_1\ldots x_2)\) angehörigen Werth von \(x\)
\[|f_{\nu}(x)|<g_{\nu}+g_{\nu+1}\]
ist, sobald \(\nu\) grösser ist als eine bestimmte Zahl \(\nu'\), die dadurch definirt wird, dass jedes Intervall \((-a_{\nu}\ldots a_{\nu})\), für welches \(\nu>\nu'\), die Werthe \(x_1\), \(x_2\) beide enthalten muss. Man hat also
\[\sum_{\nu=\nu'+1}^{\infty}|f_{\nu}(x)|<\sum_{\nu=\nu'+1}^{\infty}(g_{\nu}+g_{\nu+1}),\text{ wenn }x_1\leqq x\leqq x_2;\]
und es convergirt demzufolge die Reihe
\[\sum_{\nu=\nu'+1}^{\infty}f_{\nu}(x)\]
und somit auch die Reihe
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
\Sp{unbedingt} und \Sp{gleichmässig} für die dem Intervalle \((x_1\ldots x_2)\) angehörigen Werthe von \(x\). Es ist aber die Wahl der Grössen \(x_1\), \(x_2\) keiner andern Beschränkung unterworfen, als dass sie endliche reelle Werthe haben müssen, und die Functionen \(f_{\nu}(x)\) sind unabhängig von denselben; die vorstehende Reihe convergirt also unbedingt für \Sp{jeden} Werth von \(x\) und gleichmässig in jedem Intervall
\[x_1\leqq x\leqq x_2,\]
dessen Grenzen endliche Werthe haben. Es gilt also das Theorem:

C. »Jede Function \(f(x)\) von der angegebenen Beschaffenheit lässt sich auf mannigfaltige Weise darstellen in der Form einer unendlichen Reihe, deren Glieder \Sp{ganze rationale} Functionen von \(x\) sind; diese Reihe convergirt \NFolio{WE85w}{7}unbedingt für jeden endlichen Werth von \(x\), und gleichmässig in jedem Intervalle \((x_1\ldots x_2)\), dessen Grenzen endliche Grössen sind.«

In Betreff des Satzes B. ist zu bemerken, dass man zur Begründung desselben nur anzunehmen braucht, es sei \(\psi(x)\) eine transcendente ganze Function, welche für reelle Werthe von \(x\) die im Vorstehenden angegebenen Eigenschaften besitzt, nicht aber, dass auch \(F(x,k)\) eine ganze Function von \(x\) sei, was keine nothwendige Folge der ersteren Annahme ist.

Setzt man nämlich, unter \(a\), \(b\) zwei beliebig anzunehmende reelle Grössen verstehend,
\[F_1(x,k)=\frac{1}{2k\omega}\int_{a}^{b}f(u)\psi\left(\frac{u-x}{k}\right)du,\]
so hat man für reelle Werthe von \(x\)
\[F(x,k)=F_1(x,k)+\frac{1}{2\omega}\int_{\frac{x-a}{k}}^{+\infty}f(x-ku)\psi(u)du+\frac{1}{2\omega}\int_{\frac{b-x}{k}}^{+\infty}f(x+ku)\psi(u)du\]
und kann also, wenn \(a\), \(b\), \(x_1\), \(x_2\) der Bedingung
\[a<x_1<x_2<b\]
gemäss angenommen werden, und eine beliebig kleine positive Grösse \(g_1\) gegeben ist, den Werth von \(k\) so fixiren, dass für jeden dem Intervalle \((x_1\ldots x_2)\) angehörigen Werth von \(x\) der absolute Betrag der Differenz \(f(x)-F_1(x,k)\) kleiner als \(g_1\) ist. Dies vorausgesetzt, kann man ferner, da \(F_1(x,k)\) unbedingt eine (transcendente) ganze Function von \(x\) ist, nach Annahme irgend einer zweiten positiven Grösse \(g_2\), eine \Sp{ganze rationale} Function \(G(x)\) so bestimmen, dass in dem Intervall \((x_1\leqq x\leqq x_2)\)
\[|G(x)-F_1(x,k)|<g_2,\]
also
\[|f(x)-G(x)|<g_1+g_2\]
ist; was den Satz B. giebt.

Dieser Beweis des in Rede stehenden Satzes ist, wie ich glaube, vollkommen streng und reicht aus, wenn nur gezeigt werden soll, dass ganze rationale Functionen \(G(x)\), welche sich einer gegebenen Function \(f(x)\) in allen Punkten eines beliebig angenommenen Intervalls \((x_1\ldots x_2)\) so genau anschliessen, \NFolio{WE85w}{8}wie man will, existiren und auch wirklich bestimmt werden können. Dagegen leidet die im Vorstehenden angegebene Bildungsweise solcher Functionen an einem wesentlichen Mangel. Setzt man
\[F_1(x,k)=\sum_{\nu=0}^{\infty}(k)_{\nu}x^{\nu},\]
wo \((k)_{\nu}\) eine Function von \(k\) ist, für die sich der Ausdruck
\[(k)_{\nu}=\frac{(-1)^{\nu}}{2\omega k^{\nu}\nu!}\int_{\frac{a}{k}}^{\frac{b}{k}}f(ku)\frac{d^{\nu}\psi(u)}{du^{\nu}}du\]
ergiebt, und
\[G^{(n)}(x,k)=\sum_{\nu=0}^{n-1}(k)_{\nu}x^{\nu};\]
so existiren zwar, wenn irgend eine positive Grösse \(\delta\) gegeben ist, Werthe von \(k\) und \(n\), für welche in dem Intervall \((x_1\leqq x\leqq x_2)\)
\[|f(x)-G^{(n)}(x,k)|<\delta\]
ist; es wird aber, wenn \(\delta\) unendlich klein wird, \(k\) ebenfalls unendlich klein, und es tritt der Ubelstand\Sic{40} ein, dass aus dem vorstehenden Ausdruck von \((k)_{\nu}\) nicht zu ersehen ist, ob derselbe, wenn \(k\) unendlich klein wird, einer endlichen Grenze sich nähere oder doch wenigstens endlich bleibe, was unbedingt erforderlich ist, wenn auf die in Rede stehende Weise für einen beliebig kleinen Werth \(\delta\) ein brauchbarer Annäherungsausdruck der Function \(f(x)\) sich soll herstellen lassen.

Diesem Übelstande lässt sich aber folgendermaassen abhelfen.

Es bedeute \(f(x)\), wie im Vorhergehenden, eine für jeden reellen Werth der Veränderlichen \(x\) eindeutig definirte, reelle und stetige Function, deren absoluter Betrag eine endliche obere Grenze \((G)\) hat. Dagegen sei \(\psi(x)\) eine transcendente ganze Function, von der zunächst nur angenommen wird, dass sie reell sei für reelle Werthe von \(x\), und der Bedingung \(\psi(-x)=\psi(x)\) genüge. Ferner seien \(u\), \(v\) reelle, von einander unabhängige Veränderliche, und es werde
\[\sqrt{\psi(u+vi)\psi(u-vi)}=\psi(u,v)\]
gesetzt, wo der Quadratwurzel ihr positiver Werth beizulegen ist. Dann ist \NFolio{WE85w}{9}der absolute Betrag von \(\frac{\psi(u+vi)}{\psi(u,v)}\) gleich \(1\), und man hat daher, wenn \(a\), \(b\) reelle Grössen sind,
\[\EqKey{or-eq-94-4}\int_{a}^{b}f(u)\psi(u+vi)du=\int_{a}^{b}f(u)\frac{\psi(u+vi)}{\psi(u,v)}\cdot\psi(u,v)du=\varepsilon G\int_{a}^{b}\psi(u,v)du, \tag{4.}\]
wo \(\varepsilon\) eine complexe Grösse, deren absoluter Betrag kleiner als \(1\) ist, bezeichnet. Angenommen nun, es sei \(\psi(x)\) so beschaffen, dass das Integral
\[\int_{0}^{+\infty}\psi(u,v)du\]
für jeden Werth von \(v\) einen endlichen Werth hat, so erhalten, wenn \(a_1\), \(a_2\), \(b_1\), \(b_2\) positive Grössen sind, \(b_1>a_1\), \(b_2>a_2\), die Integrale
\[\int_{a_2}^{b_2}\psi(u,v)du,\quad\int_{-b_1}^{-a_1}\psi(u,v)du,\]
von denen das zweite (weil \(\psi(-u,v)=\psi(u,v)\)) gleich
\[\int_{a_1}^{b_1}\psi(u,v)du\]
ist, beide unendlich kleine Werthe, wenn \(a_1\), \(a_2\) unendlich gross werden. Dasselbe gilt also, der vorstehenden Gleichung zufolge, für die Integrale
\[\int_{-b_1}^{-a_1}f(u)\psi(u+vi)du,\quad\int_{a_2}^{b_2}f(u)\psi(u+vi)du;\]
und es hat demnach das Integral
\[\int_{-\infty}^{+\infty}f(u)\psi(u+vi)du\]
einen bestimmten endlichen Werth für jeden Werth von \(v\).

Ich will ferner annehmen, es convergire das Integral
\[\int_{a_2}^{+\infty}\psi(u,v)du,\]
wenn \(a_2\) unendlich gross wird, für alle Werthe von \(v\), deren absoluter Betrag einen beliebig festgesetzten Grenzwerth nicht übersteigt, \Sp{gleichmässig} \NFolio{WE85w}{10}gegen die Grenze Null, so gilt der Gleichung \Go{or-eq-94-4}{(4.)} zufolge dasselbe von dem Integral
\[\int_{a_2}^{+\infty}f(u)\psi(u+vi)du,\]
und ebenso, wenn \(a_1\) unendlich gross wird, von
\[\int_{-\infty}^{-a_1}f(u)\psi(u+vi)du.\]

Es lassen sich also, wenn \(V\), \(g\) gegebene positive Grössen sind, von denen \(V\) beliebig gross und \(g\) beliebig klein sein kann, immer zwei positive Grössen \(a_1\), \(a_2\) so bestimmen, dass der absolute Betrag der Differenz
\[\int_{-\infty}^{+\infty}f(u)\psi(u+vi)du-\int_{-a_1}^{a_2}f(u)\psi(u+vi)du\]
für jeden der Bedingung
\[-V\leqq v\leqq V\]
entsprechenden Werth von \(v\) kleiner als \(g\) ist.

Nun sei \(x=\xi+\xi'i\) eine complexe Veränderliche und, wie im Vorangehenden, \(k\) eine positive Constante, \(\omega=\int_{0}^{+\infty}\psi(u)du\). Dann ist also nach dem Vorstehenden das Integral
\[\EqKey{or-eq-97-5}\frac{1}{2\omega}\int_{-\infty}^{+\infty}f(\xi+ku)\psi\left(u-\frac{\xi'i}{k}\right)du=\frac{1}{2k\omega}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du \tag{5.}\]
eine für jeden endlichen Werth von \(x\) eindeutig definirte, endliche Grösse, die oben mit \(F(x,k)\) bezeichnet worden ist.

Es muss nun nachgewiesen werden, dass \(F(x,k)\) eine (transcendente) ganze Function von \(x\) ist.

Man setze für den absoluten Betrag von \(x\) eine obere Grenze \(r\) fest, so kann man, nach Annahme zweier beliebig kleinen positiven Grössen \(g'\), \(g''\), zwei andere \(a_1\), \(a_2\) bestimmen, für welche der absolute Betrag der Summe
\[\frac{1}{2\omega}\int_{-\infty}^{-\frac{a_1+\xi}{k}}f(\xi+ku)\psi\left(u-\frac{\xi'i}{k}\right)du+\frac{1}{2\omega}\int_{\frac{a_2-\xi}{k}}^{+\infty}f(\xi+ku)\psi\left(u-\frac{\xi'i}{k}\right)du\]
für alle der Bedingung
\[\xi^{2}+\xi'^{2}\leqq r^{2}\] \NFolio{WE85w}{11}entsprechenden Werthe von \(\xi\), \(\xi'\) kleiner als \(g'\) ist. Dann hat man
\[F(x,k)=\frac{1}{2k\omega}\int_{-a_1}^{a_2}f(u)\psi\left(\frac{u-x}{k}\right)du+\varepsilon'g', \tag{6.}\]
wo \(\varepsilon'\) eine Grösse, deren absoluter Betrag kleiner als \(1\) ist, bedeutet. Das Integral auf der Rechten dieser Gleichung lässt sich aber in eine beständig convergirende Potenzreihe \(\mathfrak{P}(x)\) entwickeln, und man kann, wenn die Summe der \(n\) ersten Glieder von \(\frac{1}{2k\omega}\mathfrak{P}(x)\) mit \(G^{(n)}(x)\) bezeichnet wird, \(n\) so gross annehmen, dass für jeden der Bedingung \(|x|\leqq r\) entsprechenden Werth von \(x\)
\[|F(x,k)-G^{(n)}(x)|<g'+g''\]
ist.

Dies festgestellt, kann man ferner durch das zur Begründung des Satzes C. angewandte Verfahren zeigen, dass \(F(x,k)\) sich darstellen lässt in der Form einer unendlichen Reihe, deren Glieder ganze rationale Functionen von \(x\) sind, und dass diese Reihe für alle in irgend einem endlichen Bereiche enthaltenen Werthe von \(x\) gleichmässig convergirt. Man hat zu dem Ende zwei Reihen positiver Grössen
\[\begin{aligned}&r_1,\ r_2,\ r_3,\ \ldots,\\&g_1,\ g_2,\ g_3,\ \ldots\end{aligned}\]
so anzunehmen, dass \(\operatorname*{Lim}\limits_{n=\infty}r_n=\infty\) und \(\sum\limits_{n=1}^{\infty}g_n\) einen endlichen Werth hat, sodann eine Reihe von ganzen rationalen Functionen \(G_1(x)\), \(G_2(x)\), \(G_3(x)\), \(\ldots\) so zu bestimmen, dass für jeden der Bedingung \(|x|\leqq r_{\nu}\) entsprechenden Werth von \(x\)
\[|F(x,k)-G_{\nu}(x)|<g_{\nu}\quad(\nu=1,2,\ldots\infty) \tag{7.}\]
ist, und
\[f_0(x)=G_1(x),\quad f_{\nu}(x)=G_{\nu+1}(x)-G_{\nu}(x) \tag{8.}\]
zu setzen; dann ist
\[F(x,k)=\sum_{\nu=0}^{\infty}f_{\nu}(x). \tag{9.}\]

Nach einem Satze aber, den ich früher (Monatsberichte der Akademie aus dem Jahre 1880, S. 723\Fn{[Vgl. Bd. II, S. 205 dieser Ausgabe.]}) in elementarer Weise bewiesen habe, kann man die Reihe auf der Rechten dieser Gleichung, weil sie in jedem endlichen \NFolio{WE85w}{12}Bereiche gleichmässig convergirt, in eine für jeden endlichen Werth von \(x\) convergirende Potenzreihe \(\mathfrak{P}(x)\) verwandeln.

Nimmt man
\[\psi(x)=e^{-x^{2}},\]
so ist
\[\psi(u,v)=e^{-u^{2}+v^{2}},\]
und diese Function \(\psi(u,v)\) hat die im Vorstehenden angenommene Beschaffenheit. Dasselbe ist der Fall, wenn man
\[\psi(x)=e^{-(c_1x^{2}+c_2x^{4}+\cdots+c_{\varrho}x^{2\varrho})}\]
setzt und der Constante \(c_{\varrho}\) einen positiven Werth giebt, während \(c_1\), \(\ldots\) \(c_{\varrho-1}\) beliebige reelle Werthe haben können.

Es existiren also in der That, wie bei Begründung des Satzes A. angegeben worden ist, unzählige Functionen \(\psi(x)\) von der Beschaffenheit, dass die zugehörigen Functionen \(F(x,k)\) transcendente ganze Functionen sind.

Jetzt bedeute \(F(x,k)\) irgend eine bestimmte von diesen Functionen, so lässt sich die Potenzreihe \(\mathfrak{P}(x)\), durch welche dieselbe dargestellt werden kann, in eine nach \Sp{Kugelfunctionen} fortschreitende, ebenfalls für jeden endlichen Werth von \(x\) convergirende Reihe verwandeln. Aus dem bekannten Satze des Herrn C. \Sp{Neumann}, betreffend die Entwickelung eindeutiger analytischer Functionen einer complexen Veränderlichen \(x\) nach den Kugelfunctionen erster Art, ergiebt sich nämlich unmittelbar, dass jede (transcendente oder rationale) ganze Function \(G(x)\) dargestellt werden kann durch eine für jeden endlichen Werth von \(x\) convergirende Reihe von der Form
\[G(x)=\sum_{\nu=0}^{\infty}C_{\nu}\mathrm{P}^{(\nu)}(x).\FnM{or2}\]\par\nobreak \FnT{or2}{Dies lässt sich übrigens auch folgendermaassen beweisen. Aus der Definition der Kugelfunctionen ergiebt sich: \[|\mathrm{P}^{(n)}(x)|\leqq|x+\sqrt{x^{2}-1}|^{n},\] wenn man \(\sqrt{x^{2}-1}\) so bestimmt, dass \(|x+\sqrt{x^{2}-1}|\geqq 1\) ist. Ferner ist \[x^{n}=c_{n,0}\mathrm{P}^{(n)}x\Sic{41}+c_{n,1}\mathrm{P}^{(n-2)}(x)+\cdots,\] und somit, wenn \[\sum_{n=0}^{\infty}A_nx^{n}\] eine beständig convergirende Potenzreihe von \(x\) ist, \[\sum_{n=0}^{\infty}A_nx^{n}=\sum_{n}\sum_{\nu}A_nc_{n,\nu}\mathrm{P}^{(n-2\nu)}(x).\] Es sind aber die \(c_{n,\nu}\) sämmtlich \Sp{positive} Grössen und \(\sum\limits_{\nu}c_{n,\nu}=1\); also ist \[\sum_{\nu}|c_{n,\nu}\mathrm{P}^{(n-2\nu)}(x)|\leqq|x+\sqrt{x^{2}-1}|^{n}.\] Daraus folgt, dass \(\sum\limits_{n=0}^{\infty}\sum\limits_{\nu}|A_nc_{n,\nu}\mathrm{P}^{(n-2\nu)}(x)|\) eine endliche Grösse ist, und daher, wenn (für \(\mu=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\infty\)) \[C_{\mu}=\sum_{\substack{n,\nu\\(n-2\nu=\mu)}}c_{n,\nu}A_n=\sum_{\nu=0}^{\infty}c_{\mu+2\nu,\nu}A_{\mu+2\nu}\] gesetzt wird, die Gleichung \[\sum_{n=0}^{\infty}A_nx^{n}=C_0+\sum_{\mu=1}^{\infty}C_{\mu}\mathrm{P}^{(\mu)}(x)\] besteht.}

\NFolio{WE85w}{13}Die Coefficienten dieser Reihe sind so beschaffen, dass
\[\sum_{\nu=0}^{\infty}|C_{\nu}|r^{\nu}\]
für jeden positiven Werth \(r\) einen endlichen Werth hat. Ferner ist die Reihe für alle einem endlichen Bereiche angehörigen Werthe von \(x\) gleichmässig convergent. (Vergl. die Abhandlung des Herrn \Sp{Thomé}: »Über die Reihen, welche nach Kugelfunctionen fortschreiten«, \Sp{Borchardt's} Journal, Bd. 66, S. 337.) Auf der letzteren Eigenschaft der Reihe beruht es, dass man
\[\int_{-1}^{+1}G(x')\mathrm{P}^{(\mu)}(x')dx'=\sum_{\nu=0}^{\infty}C_{\nu}\int_{-1}^{+1}\mathrm{P}^{(\mu)}(x')\mathrm{P}^{(\nu)}(x')dx'\]
hat, wo \(x'\) eine reelle Veränderliche bezeichnet; woraus sich
\[C_{\mu}=\frac{2\mu+1}{2}\int_{-1}^{+1}G(x')\mathrm{P}^{(\mu)}(x')dx'\quad(\mu=0,1,\ldots\infty)\]
ergiebt.

Für die Function \(F(x,k)\) hat man also
\[\begin{aligned}C_{\nu}&=\frac{2\nu+1}{2}\cdot\frac{1}{2k\omega}\int_{-1}^{+1}\mathrm{P}^{(\nu)}(x')dx'\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x'}{k}\right)du\\&=\frac{2\nu+1}{4\omega}\int_{-1}^{+1}\mathrm{P}^{(\nu)}(x')dx'\int_{-\infty}^{+\infty}f(x'+ku)\psi(u)du;\end{aligned}\] \NFolio{WE85w}{14}woraus man, wenn
\[\frac{2\nu+1}{2}\int_{-1}^{+1}f(x'+u)\mathrm{P}^{(\nu)}(x')dx'=f_{\nu}(u)\]
gesetzt wird,
\[C_{\nu}=\frac{1}{2\omega}\int_{-\infty}^{+\infty}f_{\nu}(ku)\psi(u)du\]
erhält.

Die Function \(f_{\nu}(u)\) ist ebenso wie \(f(u)\) eine durchweg stetige Function, deren absoluter Betrag höchstens gleich \((2\nu+1)G\) werden kann, da der absolute Betrag von \(\mathrm{P}^{(\nu)}(x')\) für die dem Intervalle \((-1\cdots+1)\) angehörigen Werthe von \(x'\) nicht grösser als \(1\) wird. Es ist aber, wenn \(a\) eine beliebige positive Grösse ist,
\[C_{\nu}=\frac{1}{2\omega}\int_{-a}^{a}f_{\nu}(ku)\psi(u)du+\frac{1}{2\omega}\int_{a}^{+\infty}f_{\nu}(ku)\psi(u)du+\frac{1}{2\omega}\int_{-\infty}^{-a}f_{\nu}(ku)\psi(u)du\]
und
\[\begin{aligned}&\left|\int_{a}^{+\infty}f_{\nu}(ku)\psi(u)du\right|\leqq(2\nu+1)G\int_{a}^{+\infty}|\psi(u)|du,\\&\left|\int_{-\infty}^{-a}f_{\nu}(ku)\psi(u)du\right|\leqq(2\nu+1)G\int_{-\infty}^{-a}|\psi(u)|du;\end{aligned}\]
wenn man daher \(k\) unendlich klein werden lässt, so bekommt man
\[\operatorname*{Lim}_{k=0}C_{\nu}=f_{\nu}(0)\cdot\frac{1}{2\omega}\int_{-a}^{+a}\psi(u)du+\cdots,\]
wo die weggelassenen Glieder auf der Rechten unendlich kleine Werthe erhalten, wenn \(a\) unendlich gross wird. Da man nun \(a\) beliebig gross annehmen darf, so ergiebt sich
\[\operatorname*{Lim}_{k=0}C_{\nu}=f_{\nu}(0)=\frac{2\nu+1}{2}\int_{-1}^{+1}f(x)\mathrm{P}^{(\nu)}(x)dx.\]

Setzt man
\[C_{\nu}=\frac{1}{2\omega}\int_{-\infty}^{+\infty}f_{\nu}(ku)\psi(u)du=\varphi_{\nu}(k),\]
und versteht unter \(\delta\) eine reelle Grösse, deren absoluter Betrag kleiner ist als \(k\), so ist
\[\varphi_{\nu}(k+\delta)-\varphi_{\nu}(k)=\frac{1}{2\omega}\int_{-a}^{+a}(f_{\nu}(ku+\delta u)-f_{\nu}(ku))\psi(u)du+\cdots,\]
wo wieder die fortgelassenen Glieder auf der Rechten beliebig kleine Werthe \NFolio{WE85w}{15}erhalten, wenn \(a\) gross genug angenommen wird. Ist daher \(\delta_1\) eine gegebene, beliebig kleine positive Grösse, so kann man dem \(a\) einen bestimmten Werth beilegen, für welchen
\[\varphi_{\nu}(k+\delta)-\varphi_{\nu}(k)-\frac{1}{2\omega}\int_{-a}^{+a}(f_{\nu}(ku+\delta u)-f_{\nu}(ku))\psi(u)du\]
dem absoluten Betrage nach kleiner als \(\delta_1\) ist, und zwar bei beliebigen Werthen von \(k\) und \(\delta\). Dann lässt sich ferner, wenn \(\delta_2\) eine zweite, beliebig anzunehmende positive Grösse ist, für den absoluten Betrag von \(\delta\) eine obere Grenze \(\delta'\) so festsetzen, dass
\[\frac{1}{2\omega}\int_{-a}^{a}(f_{\nu}(ku+\delta u)-f_{\nu}(ku))\psi(u)du\]
dem absoluten Betrage nach kleiner als \(\delta_2\), und somit
\[|\varphi_{\nu}(k+\delta)-\varphi_{\nu}(k)|<\delta_1+\delta_2\]
ist, wenn \(|\delta|<\delta'\). Es ist also \(\varphi_{\nu}(k)\) eine stetige Function von \(k\).

Hiermit ist also bewiesen:

»Ist \(\psi(x)\) eine Function von der oben angegebenen Beschaffenheit, und
\[F(x,k)=\frac{1}{2k\omega}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du,\]
so hat man für jeden endlichen complexen Werth von \(x\)
\[F(x,k)=\sum_{\nu=0}^{\infty}\varphi_{\nu}(k)\mathrm{P}^{(\nu)}(x), \tag{10.}\]
wenn
\[\left\{\begin{aligned}f_{\nu}(u)&=\frac{2\nu+1}{2}\int_{-1}^{+1}f(x'+u)\mathrm{P}^{(\nu)}(x')dx'\\\varphi_{\nu}(k)&=\frac{1}{2\omega}\int_{-\infty}^{+\infty}f_{\nu}(ku)\psi(u)du\end{aligned}\right. \tag{11.}\]
gesetzt wird; und es sind dann die \(\varphi_{\nu}(k)\) stetige Functionen von \(k\).«

Jetzt werde unter \(x\) wieder eine reelle Veränderliche verstanden, so dass
\[f(x)=\operatorname*{Lim}_{k=0}F(x,k)\]
ist. Wird dann \(x\) auf das Intervall
\[-a\leqq x\leqq a\] \NFolio{WE85w}{16}beschränkt, wo \(a\) eine beliebige positive Grösse bedeutet, so kann man, nach Annahme einer beliebig kleinen positiven Grösse \(g'\), zunächst dem Parameter \(k\) einen bestimmten Werth \(k'\) beilegen, für welchen
\[|f(x)-F(x,k')|<g'\]
ist. Bezeichnet man ferner mit \(R\) den grössten Werth, den der absolute Betrag der Grösse
\[x+\sqrt{x^{2}-1}\]
für die jetzt betrachteten Werthe von \(x\) erhalten kann, so hat man
\[R=\left\{\begin{aligned}&1,&&\text{ wenn }a\leqq 1,\\&a+\sqrt{a^{2}-1},&&\text{ wenn }a>1,\end{aligned}\right.\]
und es folgt daher aus dem oben Bemerkten
\[|P^{(\nu)}\Sic{42}(x)|\leqq R^{\nu}.\]

Da nun die Reihe
\[\sum_{\nu=0}^{\infty}|\varphi_{\nu}(k')|R^{\nu}\]
einen endlichen Werth hat, so ist es nach Annahme einer zweiten positiven Grösse \(g''\) immer möglich, eine ganze positive Zahl \(n\) zu ermitteln, für welche der absolute Betrag von
\[\sum_{\nu=n+1}^{\infty}\varphi_{\nu}(k')\mathrm{P}^{(\nu)}(x)\]
kleiner als \(g''\) ist. Setzt man also
\[\EqKey{or-eq-112-12}G^{(n)}(x,k)=\sum_{\nu=0}^{n}\varphi_{\nu}(k)\mathrm{P}^{(\nu)}(x), \tag{12.}\]
so ist
\[|f(x)-G^{(n)}(x,k')|<g'+g''.\]

Hiernach lässt sich der obige Satz B. folgendermaassen aussprechen:

»Es seien \(a\), \(g\) positive Grössen, von denen die erste beliebig gross und die andere beliebig klein angenommen werden kann, so ist es immer möglich, in dem durch die Gleichung \Go{or-eq-112-12}{(12.)} definirten Ausdruck \(G^{(n)}(x,k)\), der eine ganze rationale Function \(n^{\text{ten}}\) Grades von \(x\) ist, dem Parameter \(k\) und der Zahl \(n\) solche Werthe zu geben, dass für die dem Intervall \((-a\ldots a)\) \NFolio{WE85w}{17}angehörigen Werthe von \(x\) die Differenz zwischen
\[f(x)\text{ und }G^{(n)}(x,k)\]
ihrem absoluten Betrage nach kleiner als \(g\) ist.«

Der im Vorstehenden entwickelte Ausdruck der Function \(F(x,k)\) hat vor der Darstellung derselben in Gestalt einer Potenzreihe den wesentlichen Vorzug, dass die Coefficienten des ersteren --- die \(\varphi_{\nu}(k)\) --- in einer Form sich darstellen, welche erkennen lässt, dass dieselben stetige Functionen der Grösse \(k\) sind, und dass es für jeden einzelnen Coefficienten eine Grenze giebt, welche sein absoluter Betrag für keinen Werth von \(k\) überschreitet, während zugleich, für jeden bestimmten Werth von \(k\), \(\operatorname*{Lim}\limits_{\nu=\infty}\varphi_{\nu}(k)=0\) ist.

Damit ist der Übelstand beseitigt, welcher sich, wie vorhin hervorgehoben worden ist, herausstellt, wenn man die im Satze B. vorkommende Function \(G(x)\) so definirt, wie es bei der Ableitung dieses Satzes zuerst geschehen ist.

Es ist bisher in Betreff der Function \(f(x)\) angenommen worden, dass der absolute Betrag derselben eine endliche obere Grenze habe. Diese Annahme kann man fallen lassen, wenn es sich bloss darum handelt, eine ganze rationale Function \(G(x)\) zu bestimmen, welche sich in einem gegebenen endlichen Intervall \((x_1\ldots x_2)\) der Function \(f(x)\) so genau anschliesst, dass der absolute Betrag der Differenz \(f(x)-G(x)\) für jeden Werth von \(x\) unter einer beliebig festgesetzten Grenze \(g\) liegt.

In der That, definirt man eine Function \(f_1(x)\), indem man festsetzt, es sei
\[\begin{aligned}f_1(x)&=f(x_1)&&\text{ für }x<x_1,\\f_1(x)&=f(x)&&\text{ für }x_1\leqq x\leqq x_2,\\f_1(x)&=f(x_2)&&\text{ für }x>x_2,\end{aligned}\]
so ist \(f_1(x)\) so beschaffen, wie bisher von der Function \(f(x)\) angenommen worden ist, und man kann demnach eine Function \(G(x)\) so bestimmen, dass für jeden in dem Intervalle \((x_1\ldots x_2)\) enthaltenen Werth von \(x\)
\[|f_1(x)-G(x)|<g,\]
und somit auch
\[|f(x)-G(x)|<g\]
ist.

\NFolio{WE85w}{18}Nun ist bei dem Beweise des Satzes C. von der Function \(f(x)\) nur vorausgesetzt worden, dass es nach beliebiger Annahme zweier positiven Grössen \(a_{\nu}\), \(g_{\nu}\) möglich sei, eine ganze rationale Function \(G_{\nu}(x)\) herzustellen, für welche
\[|f(x)-G_{\nu}(x)|<g_{\nu}\text{ ist, wenn }-a_{\nu}\leqq x\leqq a_{\nu};\]
\Sp{und es gilt also der in Rede stehende Satz in unveränderter Fassung, wenn von der Function \(f(x)\) nur angenommen wird, dass sie für jeden endlichen reellen Werth von \(x\) einen bestimmten endlichen und mit \(x\) stetig sich ändernden Werth habe.}

Es bliebe jetzt noch zu untersuchen, welche Modificationen die bisher entwickelten Sätze erleiden, wenn man auch die Annahme, dass \(f(x)\) eine durchweg stetige Function sei, fallen lässt. Damit werde ich mich hier jedoch nicht beschäftigen.

\ShortRule
Ich will jetzt annehmen, es sei \(f(x)\) eine \Sp{periodische} Function, d. h. sie ändere ihren Werth nicht, wenn ihr Argument um eine bestimmte positive Grösse \(2c\) vermehrt wird. Dann lässt sich die zugehörige Function \(F(x,k)\) auch darstellen in der Form einer für jeden complexen Werth von \(x\) convergirenden \Sp{Fourier}'schen Reihe, deren Coefficienten stetige Functionen der Grösse \(k\) sind.

Aus der obigen Gleichung \Go{or-eq-97-5}{(5.)} ergiebt sich
\[F(x+2c,k)=F(x,k);\]
setzt man also, unter \(z\) eine neue complexe Veränderliche verstehend,
\[\overline{F}(z)=F\left(\frac{c}{\pi i}\log z,k\right),\]
so ist \(\overline{F}(z)\) eine eindeutige analytische Function von \(z\), für welche im ganzen Gebiete dieser Grösse nur zwei singuläre Stellen, nämlich \(0\) und \(\infty\) existiren, und die daher in eine beständig convergirende Reihe von der Form
\[\sum_{\nu=-\infty}^{\nu=+\infty}C_{\nu}z^{\nu}\] \NFolio{WE85w}{19}entwickelt werden kann. Setzt man \(z=e^{\frac{\pi x}{c}i}\), so wird \(\overline{F}(z)=F(x,k)\), und es ist demnach
\[F(x,k)=\sum_{\nu=-\infty}^{\nu=+\infty}C_{\nu}e^{\frac{\nu\pi x}{c}i}\]
für jeden endlichen Werth von \(x\).

Da diese Entwickelung von \(F(x,k)\) in jedem endlichen Bereiche der Veränderlichen \(x\) gleichmässig convergirt, so ist, wenn man mit \(x'\) wieder eine reelle Veränderliche und mit \(n\) eine ganze Zahl bezeichnet,
\[\frac{1}{2c}\int_{-c}^{c}F(x',k)e^{-\frac{nx'\pi}{c}i}dx'=\frac{1}{2c}\sum_{\nu=-\infty}^{\nu=+\infty}C_{\nu}\int_{-c}^{c}e^{\frac{(\nu-n)\pi x'}{c}i}dx'=C_n.\]

Man hat also
\[\begin{aligned}2cC_n&=\frac{1}{2k\omega}\int_{-c}^{c}e^{-\frac{n\pi x'}{c}i}dx'\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x'}{k}\right)du\\&=\frac{1}{2\omega}\int_{-c}^{c}e^{-\frac{n\pi x'}{c}i}dx'\int_{-\infty}^{+\infty}f(x'+ku)\psi(u)du\\&=\frac{1}{2\omega}\int_{-\infty}^{+\infty}\psi(u)e^{\frac{nku\pi}{c}i}du\int_{-c}^{c}f(x'+ku)e^{-\frac{n\pi}{c}(x'+ku)i}dx'.\end{aligned}\]

Nun hat man aber, wenn man
\[f_1(x')=f(x')e^{-\frac{n\pi x'}{c}i}\]
setzt und unter \(x_0\) eine von \(x'\) unabhängige Grösse versteht,
\[\begin{aligned}\int_{-c}^{c}f_1(x')dx'&=\int_{-c}^{x_0-c}f_1(x')dx'+\int_{x_0-c}^{c}f_1(x')dx'=\int_{x_0-c}^{c}f_1(x')dx'+\int_{-c}^{x_0-c}f_1(x'+2c)dx'\\&=\int_{x_0-c}^{c}f_1(x')dx'+\int_{c}^{x_0+c}f_1(x')dx'=\int_{x_0-c}^{x_0+c}f_1(x')dx'=\int_{-c}^{c}f_1(x'+x_0)dx';\end{aligned}\]
es ist also
\[\int_{-c}^{c}f(x'+ku)e^{-\frac{n\pi}{c}(x'+ku)i}dx'=\int_{-c}^{c}f(x')e^{-\frac{n\pi x'}{c}i}dx',\]
und somit, wenn man, unter \(v\) eine beliebige reelle Grösse verstehend,
\[\EqKey{or-eq-126-13}\varphi(v)=\frac{1}{2\omega}\int_{-\infty}^{+\infty}\psi(u)e^{uvi}du=\frac{1}{\omega}\int_{0}^{\infty}\psi(u)\cos(vu)du \tag{13.}\] \NFolio{WE85w}{20}setzt,
\[C_n=\varphi\left(\frac{nk\pi}{c}\right)\int_{-c}^{c}\frac{1}{2c}f(x')e^{-\frac{n\pi x'}{c}i}dx'. \tag{14.}\]

Setzt man
\[A_n=\frac{1}{2c}\int_{-c}^{c}f(x')\cos\left(\frac{n\pi}{c}x'\right)dx',\quad A_n'=\frac{1}{2c}\int_{-c}^{c}f(x')\sin\left(\frac{n\pi}{c}x'\right)dx', \tag{15.}\]
so ist
\[C_n=(A_n-iA_n')\varphi\left(\frac{nk\pi}{c}\right) \tag{16.}\]
und somit
\[\EqKey{or-eq-127-17}F(x,k)=A_0+2\sum_{n=1}^{\infty}\varphi\left(\frac{nk\pi}{c}\right)\cdot\left(A_n\cos\left(\frac{n\pi}{c}x\right)+A_n'\sin\left(\frac{n\pi}{c}x\right)\right). \tag{17.}\]

Nach der Formel \Go{or-eq-126-13}{(13.)} ist \(\varphi(v)\) eine stetige Function von \(v\), die für \(v=0\) den Werth \(1\) annimmt.

Setzt man in dem Ausdrucke auf der Rechten der vorstehenden Gleichung \(k=0\), so reducirt er sich auf
\[A_0+2\sum_{n=1}^{\infty}\left(A_n\cos\left(\frac{n\pi}{c}x\right)+A_n'\sin\left(\frac{n\pi}{c}x\right)\right),\]
d. h. er geht in die Reihe über, in welche sich die Function \(f(x)\) im Allgemeinen --- d. h. wenn man von speciellen, bisher noch nicht hinreichend charakterisirten Functionen absieht --- nach dem Fourier'schen Theorem entwickeln lässt. Da aber, wie zuerst Herr P. \Sp{du Bois-Reymond} an einem Beispiele nachgewiesen hat, in der That Functionen \(f(x)\) existiren, welche für gewisse Werthe von \(x\), die sogar in jedem noch so kleinen Intervall \((x_1\ldots x_2)\) in unendlicher Anzahl vorhanden sein können, durch die vorstehende Reihe nicht dargestellt werden, so ist damit dargethan, dass man, um die Grenze zu bestimmen, der sich die Reihe auf der Rechten der Gleichung \Go{or-eq-127-17}{(17.)} nähert, wenn \(k\) unendlich klein wird, nicht unbedingt in jedem einzelnen Gliede der Reihe \(k=0\) setzen darf.

Die Reihe \(\sum\limits_{n=-\infty}^{n=+\infty}C_nz^{n}\) convergirt, wie gezeigt worden ist, für jeden Werth von \(z\), mit Ausnahme der beiden Werthe \(0\), \(\infty\). Die Reihe
\[\sum_{n=1}^{\infty}C_nz^{n}\]
convergirt also für jeden endlichen Werth von \(z\).

\NFolio{WE85w}{21}Nimmt man nun z. B.
\[f(x)=\sum_{n=1}^{n=+\infty}\frac{2}{n^{2}}\cos\left(\frac{n\pi}{c}x\right),\]
so ist
\[A_n=\frac{1}{n^{2}},\quad A_n'=0\]
und daher
\[C_n=\frac{1}{n^{2}}\varphi\left(\frac{nk\pi}{c}\right);\]
daraus folgt, dass auch die Reihe
\[\sum_{n=1}^{\infty}\varphi\left(\frac{nk\pi}{c}\right)z^{n}\]
für jeden endlichen Werth von \(z\) convergirt.

Setzt man also
\[\chi(x;v)=\sum_{n=-\infty}^{n=+\infty}\varphi(nv)e^{nxi}, \tag{18.}\]
so ist \(\chi(x;v)\) eine für jeden endlichen complexen Werth von \(x\) und für jeden von Null verschiedenen reellen Werth von \(v\) definirte eindeutige analytische Function, für welche sich auch, da \(\varphi(-v)=\varphi(v)\) ist, der Ausdruck
\[\chi(x;v)=\sum_{n=-\infty}^{n=+\infty}\varphi(nv)\cos nx=1+2\sum_{n=1}^{\infty}\varphi(nv)\cos nx \tag{19.}\]
ergiebt; und es lässt sich dann die Function \(F(x,k)\) folgendermaassen ausdrücken:
\[F(x,k)=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi;\frac{k\pi}{c}\right)dx'. \tag{20.}\]

Jetzt seien wieder \(g'\), \(g''\) gegebene positive Grössen von beliebiger Kleinheit, und \(k'\) ein bestimmter Werth von \(k\), der so anzunehmen ist, dass
\[|f(x)-F(x,k')|\]
für jeden reellen Werth von \(x\) kleiner als \(g'\) ist. Bestimmt man dann eine ganze positive Zahl \(n\) so, dass der absolute Betrag von
\[2\sum_{\nu=n+1}^{\infty}\varphi\left(\frac{\nu k'\pi}{c}\right)\left(A_{\nu}\cos\left(\frac{\nu\pi}{c}x\right)+A_{\nu}'\sin\left(\frac{\nu\pi}{c}x\right)\right)\] \NFolio{WE85w}{22}für jeden reellen Werth von \(x\) kleiner als \(g''\) ist, und setzt
\[f(x)=A_0+2\sum_{\nu=1}^{n}\varphi\left(\frac{\nu k'\pi}{c}\right)\left(A_{\nu}\cos\left(\frac{\nu\pi}{c}x\right)+A_{\nu}'\sin\left(\frac{\nu\pi}{c}x\right)\right)+R_n, \tag{21.}\]
so ist der absolute Betrag von \(R_n\) stets kleiner als \(g'+g''\).

So ergiebt sich der Satz

D. »Ist \(f(x)\) eine für jeden reellen Werth von \(x\) eindeutig definirte, durchweg stetige und reell-periodische Function, so lässt sich, nach Annahme einer beliebig kleinen positiven Grösse \(g\), auf mannigfaltige Weise eine \Sp{endliche} Fourier'sche Reihe herstellen, welche sich der Function \(f(x)\) so genau anschliesst, dass der Unterschied zwischen beiden Functionen für keinen Werth von \(x\) mehr als \(g\) beträgt.«

Aus diesem Satze lässt sich dann durch das beim Beweise des Satzes C. angewandte Verfahren, wenn man unter den dortigen Functionen \(G_1(x)\), \(G_2(x)\) \(G_3(x)\), \(\ldots\) jetzt endliche Fourier'sche Reihen versteht, welche dieselbe primitive Periode wie \(f(x)\) haben, der folgende ableiten:

E. »Jede Function \(f(x)\) von der unter D. angegebenen Beschaffenheit lässt sich, wenn \(2c\) die primitive Periode derselben ist, darstellen in der Form einer Summe, deren Glieder sämmtlich endliche Fourier'sche Reihen mit der Periode \(2c\) sind. Diese Reihe convergirt unbedingt und gleichmässig für alle Werthe von \(x\).«

Um das Vorstehende durch ein einfaches Beispiel zu erläutern, nehme ich
\[\psi(x)=e^{-x^{2}}.\]
Dann ist \(2\omega=\sqrt{\pi}\) und
\[\varphi(v)=\frac{1}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-u^{2}+uvi}du=\frac{e^{-\frac{v^{2}}{4}}}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-\left(u-\frac{vi}{2}\right)^{2}}du=e^{-\frac{v^{2}}{4}}.\]

Daraus ergiebt sich
\[\EqKey{or-eq-139-22}\chi(x;v)=\sum_{\nu=-\infty}^{\nu=+\infty}e^{-\frac{\nu^{2}v^{2}}{4}}\cos\nu x, \tag{22.}\]
also, wenn man
\[q=e^{-\frac{v^{2}}{4}} \tag{23.}\]
setzt,
\[\chi(x;v)=\vartheta_3\left(\frac{x}{2},q\right), \tag{24.}\] \NFolio{WE85w}{23}wo \(\vartheta_3(x,q)\) die \Sp{Jacobi}'sche Function
\[1+2q\cos 2x+2q^{4}\cos 4x+2q^{9}\cos 6x+\cdots\]
ist.

Hiernach hat man für \(q=e^{-\frac{k^{2}\pi^{2}}{4c^{2}}}\)
\[F(x,k)=\frac{1}{2c}\int_{-c}^{c}f(x')\vartheta_3\left(\frac{x-x'}{2c}\pi,q\right)dx'. \tag{25.}\]

Die Formel auf der rechten Seite dieser Gleichung kommt schon bei Fourier vor (Théorie analytique de la chaleur, Chapitre X). Um den Temperaturzustand eines unendlich dünnen homogenen Ringes von der Länge \(2c\), der keine Wärme ausstrahlt, für einen beliebigen Zeitpunkt anzugeben, wenn derselbe in irgend einem Momente bekannt ist, hat man eine Function \(\varphi\) von zwei reellen Veränderlichen \(x\), \(t\) so zu bestimmen, dass dieselbe der Differentialgleichung
\[\frac{\partial\varphi}{\partial t}=\mu\frac{\partial^{2}\varphi}{\partial x^{2}}\]
genügt, wo \(\mu\) eine positive Constante bedeutet, als Function von \(x\) betrachtet die Periode \(2c\) besitzt und für \(t=0\) in dem Intervalle
\[-c\leqq x\leqq c\]
einer gegebenen willkürlichen Function \(F(x)\) gleich ist, wobei nur angenommen wird, dass \(F(x)\) stetig und \(F(-c)=F(c)\) sei.

Fourier findet für die so definirte Function \(\varphi\) den Ausdruck
\[\left\{\begin{aligned}\varphi&=\frac{1}{2c}\sum_{\nu=-\infty}^{\nu=+\infty}\int_{-c}^{c}F(x')e^{-\frac{\nu^{2}\mu\pi^{2}}{c^{2}}t}\cos\left(\nu\frac{x-x'}{c}\pi\right)dx'\\&=\frac{1}{2c}\int_{-c}^{c}F(x')\sum_{\nu=-\infty}^{\nu=+\infty}e^{-\frac{\nu^{2}\mu\pi^{2}}{c^{2}}t}\cos\left(\nu\frac{x-x'}{c}\pi\right)dx',\end{aligned}\right. \tag{26.}\]
also
\[\varphi=F(x,k), \tag{27.}\]
wenn man die Function \(f(x)\) so bestimmt, dass sie in dem Intervalle \((-c\leqq x\leqq c)\) mit \(F(x)\) übereinstimmt, und
\[k=2\sqrt{\mu t} \tag{28.}\]
nimmt. Fourier setzt, um zu beweisen, dass \(\varphi\) für \(t=0\) in dem Intervalle \NFolio{WE85w}{24}\((-c\leqq x\leqq c)\) gleich \(F(x)\) sei, in den einzelnen Gliedern seines Ausdrucks \(t=0\), wodurch derselbe in die Reihe
\[\frac{1}{2c}\sum_{\nu=-\infty}^{\nu=+\infty}\int_{-c}^{c}F(x')\cos\left(\nu\frac{x-x'}{c}\pi\right)dx'\]
übergeht, von der er annahm, dass sie stets in dem angegebenen Intervall die Function \(F(x)\) darstelle. Es verdient aber bemerkt zu werden, dass ungeachtet der Einwendungen, die gegen Fourier's Verfahren gemacht werden können, der aufgestellte Ausdruck der Function \(\varphi\) ausnahmslos richtig ist. Denn da derselbe, wie gezeigt worden ist, sich in \(F(x,2\sqrt{\mu t})\) umformen lässt, so ergiebt sich zunächst, ohne dass das Fourier'sche Theorem zu Hülfe genommen wird, dass
\[\operatorname*{Lim}_{t=0}\varphi=F(x)\]
ist. Ferner genügen die einzelnen Glieder der Differentialgleichung
\[\frac{\partial\varphi}{\partial t}=\mu\frac{\partial^{2}\varphi}{\partial x^{2}},\]
woraus folgt, dass auch \(\varphi\) selbst ihr genügt, da die in Rede stehende Reihe eine eindeutige analytische Function von \(x\) und \(t\) ist, wenn man die Grösse \(t\) der Bedingung unterwirft, dass ihr reeller Bestandtheil positiv sein soll, und weil überdies die Reihe in jedem endlichen Bereiche der Grössen \(x\), \(t\) gleichmässig convergirt. Endlich ändert die Reihe ihren Werth nicht, wenn \(x+2c\) für \(x\) gesetzt wird; es entspricht also die durch sie ausgedrückte Function vollständig den gestellten Bedingungen.

Es ist äusserst merkwürdig, dass bei einem Problem der mathematischen Physik für eine gesuchte, von zwei veränderlichen Grössen, die nach ihrer physikalischen Bedeutung nur reelle Werthe haben können, abhängige Function, welche für einen bestimmten Werth eines ihrer Argumente einer gegebenen \Sp{willkürlichen} Function des anderen gleich sein soll, ein Ausdruck sich ergiebt, der eine analytische Function der Veränderlichen ist und somit auch für complexe Werthe der letzteren eine Bedeutung hat.

Es bedeute jetzt \(n\) eine ganze positive Zahl, und es werde gesetzt
\[\chi(x;v)_n=\sum_{\nu=-n}^{\nu=+n}e^{-\frac{\nu^{2}v^{2}}{4}}\cos\nu x,\] \NFolio{WE85w}{25}so ist nach Gleichung \Go{or-eq-139-22}{(22.)}
\[\chi(x;v)=\chi(x;v)_n+2\sum_{\nu=n+1}^{\nu=\infty}e^{-\frac{\nu^{2}v^{2}}{4}}\cos\nu x.\]

Für reelle Werthe von \(x\) ist aber der absolute Betrag des zweiten Gliedes auf der Rechten dieser Gleichung, der mit \(R_n\) bezeichnet werde, niemals grösser als
\[2\sum_{\nu=n+1}^{\infty}e^{-\frac{\nu^{2}v^{2}}{4}}=2\sum_{\nu=1}^{\infty}e^{-\frac{n^{2}+2n\nu+\nu^{2}}{4}v^{2}},\]
also
\[R_n<e^{-\frac{n^{2}+2n}{4}v^{2}}.2\sum_{\nu=1}^{\infty}e^{-\frac{\nu^{2}v^{2}}{4}}.\]

Setzt man nun in der bekannten Gleichung
\[1+2\sum_{\nu=1}^{\infty}e^{-\nu^{2}\tau\pi}=\frac{1}{\sqrt{\tau}}\left(1+2\sum_{\nu=1}^{\infty}e^{-\frac{\nu^{2}\pi}{\tau}}\right),\]
wo unter \(\tau\) eine positive Grösse zu verstehen ist, \(\tau=\frac{v^{2}}{4\pi}\), so ergiebt sich, wenn \(v\) positiv ist,
\[2\sum_{\nu=1}^{\infty}e^{-\frac{\nu^{2}v^{2}}{4}}=\frac{2\sqrt{\pi}}{v}-1+\frac{4\sqrt{\pi}}{v}\sum_{\nu=1}^{\infty}e^{-\frac{4\nu^{2}\pi^{2}}{v^{2}}};\]
es ist also
\[R_n<\frac{2\sqrt{\pi}}{v}e^{-\frac{(n+1)^{2}}{4}v^{2}}\cdot\left\{1-\frac{v}{2\sqrt{\pi}}+2\sum_{\nu=1}^{\infty}e^{-\frac{4\nu^{2}\pi^{2}}{v^{2}}}\right\}e^{\frac{v^{2}}{4}}.\]

Setzt man nun, unter \(m\) eine positive Grösse verstehend,
\[v=\frac{2\sqrt{m\log(n+1)}}{n+1}, \tag{29.}\]
so ist
\[R_n<\frac{\sqrt{\pi}(n+1)^{-m+1}}{\sqrt{m\log(n+1)}}\cdot(1+[n]),\]
wo \([n]\) eine Grösse bedeutet, die für einen unendlich grossen Werth von \(n\) unendlich klein wird. Nimmt man also
\[m\geqq 1,\]
so wird
\[\operatorname*{Lim}_{n=\infty}R_n=0.\] \NFolio{WE85w}{26}Es ist aber dann
\[e^{-\frac{v^{2}}{4}}=e^{-\frac{m\log(n+1)}{(n+1)^{2}}}=(n+1)^{-\frac{m}{(n+1)^{2}}},\]
also, wenn man
\[(n+1)^{-\frac{m}{(n+1)^{2}}}=\{n\} \tag{30.}\]
und
\[\chi(x,n)=\sum_{\nu=-n}^{\nu=+n}\{n\}^{\nu\nu}\cos\nu x=1+2\sum_{\nu=1}^{n}\{n\}^{\nu\nu}\cos\nu x \tag{31.}\]
setzt,
\[\chi(x;v)_n=\chi(x,n).\]

Aus der Gleichung
\[F(x,k)=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi;\frac{k\pi}{c}\right)dx'\]
ergiebt sich dann
\[F\left(x,\frac{cv}{\pi}\right)=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi;v\right)dx'=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi,n\right)dx'+R_n',\]
wo auch \(R_n'\) eine Grösse bedeutet, die für einen unendlich grossen Werth von \(n\) unendlich klein wird. Da nun \(\operatorname*{Lim}\limits_{n=\infty}v=0\) und \(\operatorname*{Lim}\limits_{v=0}F\left(x,\frac{cv}{\pi}\right)=f(x)\) ist, so ergiebt sich
\[\EqKey{or-eq-148-32}f(x)=\operatorname*{Lim}_{n=\infty}\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi,n\right)dx'. \tag{32.}\]

Das Fourier'sche Theorem, präcise ausgedrückt, besagt, dass
\[f(x)=\operatorname*{Lim}_{n=\infty}\frac{1}{2c}\int_{-c}^{+c}f(x')\overline{\chi}\left(\frac{x-x'}{c}\pi,n\right)dx' \tag{33.}\]
sei, wenn
\[\overline{\chi}(x,n)=\sum_{\nu=-n}^{\nu=+n}\cos\nu x \tag{34.}\]
gesetzt wird. An die Stelle dieser Gleichung, die nicht unter allen Umständen richtig ist, tritt also die vorhergehende, ausnahmslos geltende, in der die Function \(\overline{\chi}(x,n)\) ersetzt ist durch eine andere, \(\chi(x,n)\), welche gleich \(\overline{\chi}(x,n)\) die Form
\[1+2(n,1)\cos x+2(n,2)\cos 2x+\cdots+2(n,n)\cos nx\]
hat, wo \((n,\nu)\) eine von \(n\) und \(\nu\) abhängende positive Grösse bedeutet, die in \NFolio{WE85w}{27}\(\overline{\chi}(x)\)\Sic{43} sich auf die Einheit reducirt. Für jede bestimmte Zahl \(\nu\) ist
\[\operatorname*{Lim}_{n=\infty}(n,\nu)=1;\]
man kann also \(n\) so gross nehmen, dass die \((\nu+1)\) ersten Glieder von \(\chi(x,n)\) mit den entsprechenden Gliedern von \(\overline{\chi}(x,n)\) so nahe übereinstimmen, wie man will.

Functionen \(\chi(x,n)\) von derselben Form und Beschaffenheit, wie die hier betrachtete, für welche die Gleichung \Go{or-eq-148-32}{(32.)} ebenfalls unbedingte Gültigkeit hat, lassen sich auch aus der obigen Function \(\chi(x;v)\), die aus einer beliebigen Function \(\psi(u)\) entspringt, ableiten. Man kann immer eine von \(n\) abhängende positive Grösse \(v_n\), welche bei unbegrenzt wachsendem \(n\) unendlich klein wird, so bestimmen, dass die Differenz
\[\chi(x;v_n)-\sum_{\nu=-n}^{\nu=+n}\varphi(\nu v_n)\cos\nu x\]
gegen Null convergirt, wenn \(n\) ohne Ende wächst, und dann ist
\[\chi(x,n)=\sum_{\nu=-n}^{\nu=+n}\varphi(\nu v_n)\cos\nu x=1+2\sum_{\nu=1}^{n}\varphi(\nu v_n)\cos\nu x \tag{35.}\]
eine Function von der angegebenen Beschaffenheit.

Selbstverständlich soll damit nicht gesagt sein, dass man auf diese Weise alle Functionen der in Rede stehenden Art erhalte.

Schliesslich möge noch bemerkt werden, dass die Gleichung \Go{or-eq-148-32}{(32.)} für die \Sp{zwischen} \(-c\) und \(c\) liegenden Werthe von \(x\), wie leicht zu beweisen ist, auch dann noch besteht, wenn unter \(f(x)\) eine Function verstanden wird, welche in dem Intervalle von \(x=-c\) bis \(x=c\) eindeutig definirt und stetig ist, ohne dass \(f(c)=f(-c)\) zu sein braucht. Für \(x=\pm c\) ist dann auf der Linken der Gleichung
\[\frac{1}{2}(f(-c)+f(c))\]
statt \(f(\pm c)\) zu setzen.

\Head{\SecKey{3-s2}2.}
Die vorstehenden Sätze lassen sich nun zum Theil auch auf Functionen von mehreren reellen Veränderlichen ausdehnen.

Im Gebiete von \(n\) unbeschränkt veränderlichen reellen Grössen \(x_1\), \(\ldots\) \(x_n\) sei irgend ein \(n\)-fach ausgedehntes, unabgeschlossenes Continuum \(S\) gegeben. \NFolio{WE85w}{28}Ferner sei \(f(x_1,\ldots x_n)\) eine beliebige, in dem Bereiche \(S\) überall eindeutig definirte, reelle und stetige Function, von der überdies angenommen wird, dass ihr absoluter Betrag eine endliche obere Grenze \(G\) habe. Endlich bedeute \(\psi(x)\) eine für jeden reellen Werth der Veränderlichen \(x\) eindeutig definirte, reelle und continuirliche Function, welche der Gleichung \(\psi(-x)=\psi(x)\) genügt, für jeden von Null verschiedenen Werth von \(x\) positiv ist und ausserdem der Bedingung entspricht, dass das Integral
\[\int_{0}^{+\infty}\psi(x)dx\]
einen endlichen Werth hat, der mit \(\omega\) bezeichnet werde.

Setzt man dann, unter \((x_1',\ldots x_n')\) eine unbestimmte, dem Bereiche \(S\) angehörige Stelle und unter \(k\) eine von \(x_1\), \(\ldots\) \(x_n\) und \(x_1'\), \(\ldots\) \(x_n'\) unabhängige \Sp{positive} Veränderliche verstehend,
\[\EqKey{or-eq-156-1}F(x_1,\ldots x_n;k)=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S)}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n', \tag{1.}\]
wo die Integration über den ganzen Bereich \(S\) zu erstrecken ist, so gelten die folgenden Sätze:

A. Für jedes dem Bereiche \(S\) angehörende Werthsystem \((x_1,\ldots x_n)\) ist
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=f(x_1,\ldots x_n).\]

B. Dagegen ist
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=0,\]
wenn die Stelle \((x_1,\ldots x_n)\) weder dem Bereiche \(S\) noch dessen Begrenzung angehört.

Das Integral auf der Rechten der Gleichung \Go{or-eq-156-1}{(1.)} hat unter den gemachten Voraussetzungen stets einen bestimmten endlichen Werth. Dies ist unmittelbar klar, wenn der Bereich \(S\) ganz im Endlichen liegt. Wenn das Letztere aber nicht der Fall ist, so sei \(S'\) irgend ein ganz im Endlichen liegender Theil von \(S\); dann ist, da die Grössen
\[\psi\left(\frac{x_1'-x_1}{k}\right),\ldots\psi\left(\frac{x_n'-x_n}{k}\right)\] \NFolio{WE85w}{29}ihr Zeichen nicht ändern, das Integral
\[F'=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S')}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\]
seinem absoluten Betrage nach nicht grösser als das Product aus \(G\) und dem Integral
\[\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S')}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n';\]
dieses aber ist kleiner als
\[\begin{aligned}&\frac{1}{2^{n}k^{n}\omega^{n}}\int_{-\infty}^{+\infty}\cdots\int_{-\infty}^{+\infty}\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\\&\quad=\frac{1}{2^{n}\omega^{n}}\int_{-\infty}^{+\infty}\cdots\int_{-\infty}^{+\infty}\psi(u_1)\ldots\psi(u_n)du_1\ldots du_n=1.\end{aligned}\]
Es ist also
\[|F'|<G,\]
wie man auch den Bereich \(S'\) annehmen möge. Dies genügt zu dem Beweise, dass auch in dem Falle, wo der Bereich \(S\) von unendlicher Ausdehnung ist, der Ausdruck \(F(x_1,\ldots x_n;k)\) für jedes System endlicher Werthe der Grössen \(x_1\), \(\ldots\) \(x_n\) und jeden positiven Werth von \(k\) einen bestimmten endlichen Werth hat.

Man denke sich nun in \(S\) eine Stelle \((x_1,\ldots x_n)\) fixirt und verstehe unter \(\delta\) eine positive Grösse, die so klein anzunehmen ist, dass alle durch die folgenden Formeln:
\[x_1'=x_1+u_1\delta,\ldots x_n'=x_n+u_n\delta\quad(-1\leqq u_1\leqq 1,\ldots-1\leqq u_n<1\Sic{44})\]
definirten Stellen \((x_1',\ldots x_n')\) in \(S\) liegen. Die Gesammtheit dieser Stellen werde mit \(S_1\) bezeichnet und die Gesammtheit aller übrigen Stellen von \(S\) mit \(S_2\). Dann hat man, wenn
\[\begin{aligned}F_1&=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_1)}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n',\\F_2&=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_2)}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\end{aligned}\] \NFolio{WE85w}{30}gesetzt wird,
\[F(x_1,\ldots x_n;k)=F_1+F_2.\]
Nun ist \(F_2\) dem absoluten Betrage nach nicht grösser als das Product aus \(G\) und
\[\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_2)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n',\]
also
\[\begin{aligned}F_2&=\frac{\varepsilon G}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_2)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\\&=\frac{\varepsilon G}{2^{n}k^{n}\omega^{n}}\left\{\int_{-\infty}^{+\infty}\cdots\int_{-\infty}^{+\infty}\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\right.\\&\quad\left.-\int_{x_1-\delta}^{x_1+\delta}\cdots\int_{x_n-\delta}^{x_n+\delta}\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\right\}\\&=\varepsilon G\left\{1-\frac{1}{2^{n}\omega^{n}}\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_1)du_1\ldots\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_n)du_n\right\},\end{aligned}\]
wo \(\varepsilon\) eine Grösse bedeutet, die dem absoluten Betrage nach kleiner als \(1\) ist. Ferner hat man
\[\begin{aligned}F_1&=\frac{1}{2^{n}\omega^{n}}\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\cdots\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}f(x_1+ku_1,\ldots x_n+ku_n)\psi(u_1)\ldots\psi(u_n)du_1\ldots du_n\\&=\frac{1}{2^{n}\omega^{n}}f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_1)du_1\ldots\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_n)du_n\\&=f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)\cdot\frac{1}{\omega}\int_{0}^{\frac{\delta}{k}}\psi(u_1)du_1\cdots\frac{1}{\omega}\int_{0}^{\frac{\delta}{k}}\psi(u_n)du_n,\end{aligned}\]
wo \(\varepsilon_1\), \(\ldots\) \(\varepsilon_n\) Grössen bedeuten, von denen jede zwischen \(-1\) und \(+1\) liegt.

Setzt man nun
\[\frac{1}{\omega}\int_{u}^{+\infty}\psi(u)du=\chi(u),\] \NFolio{WE85w}{31}so hat man nach dem Vorstehenden
\[\begin{aligned}F_2&=\varepsilon G\left\{1-\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\right\},\\F_1&=f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta).\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\\&=f(x_1,\ldots x_n).\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}+(f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)-f(x_1,\ldots x_n))\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\\&=f(x_1,\ldots x_n)+\left[\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}-1\right]f(x_1,\ldots x_n)\\&\quad+(f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)-f(x_1,\ldots x_n)).\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}.\end{aligned}\]

Jetzt nehme man für \(\delta\) eine stetige Function von \(k\) an, die gleichzeitig mit \(k\) unendlich klein wird, jedoch so, dass dies auch noch für \(\frac{k}{\delta}\) gilt, z. B. man setze \(\delta=\sqrt{k}\), so ist
\[\operatorname*{Lim}_{k=0}F_2=0,\quad\operatorname*{Lim}_{k=0}F_1=f(x_1,\ldots x_n).\]
Denn es ist \(\frac{d\chi(u)}{du}=-\frac{1}{\omega}\psi(u)\), es nimmt also \(\chi(u)\) beständig ab, wenn \(u\) zunimmt, und es ist
\[\operatorname*{Lim}_{u=+\infty}\chi(u)=0.\]
Ferner wird
\[f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)-f(x_1,\ldots x_n)\]
gleichzeitig mit \(\delta\) unendlich klein. So ergiebt sich
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=f(x_1,\ldots x_n)\]
für jedes dem Bereiche \(S\) angehörende Werthsystem \((x_1,\ldots x_n)\).

Damit ist der oben ausgesprochene Satz A. erwiesen; und zwar ergiebt sich zugleich, dass die Function \(F(x_1,\ldots x_n;k)\) sich für alle Werthsysteme \(x_1\), \(\ldots\) \(x_n\), welche einem ganz im Endlichen liegenden, abgeschlossenen Theile des Bereiches \(S\) angehören, \Sp{gleichmässig} der Function \(f(x_1,\ldots x_n)\) nähert, wenn \(k\) gegen Null convergirt.

Um nun die Behauptung B. zu erhärten, nehme man die Stelle \((x_1,\ldots x_n)\) ausserhalb des Integrationsgebietes \(S\) an und wähle um \((x_1,\ldots x_n)\) einen Bereich \(S_1\) der Art, dass die in ihm liegenden Stellen \((x_1',\ldots x_n')\) durch die Ungleichungen
\[x_{\lambda}-\delta\leqq x_{\lambda}'\leqq x_{\lambda}+\delta\quad(\lambda=1,2,\ldots n)\] \NFolio{WE85w}{32}definirt werden, und zwar so, dass alle diese Stellen noch ausserhalb des Gebietes \(S\) liegen, was sich durch passende Wahl von \(\delta\) immer erreichen lässt.

Es ist
\[F(x_1,\ldots x_n;k)=\frac{\varepsilon G}{2^{n}k^{n}\omega^{n}}\int\limits_{(S)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'.\]
Bezeichnet nun \(S_3\) den nach Ausschluss von \(S_1\) von dem ganzen Gebiete \(\Sigma\) der Veränderlichen \((x_1',\ldots x_n')\) übrig bleibenden Theil, so ist \(S\) ein Theil von \(S_3\), also ist, wenn \(\varepsilon'\) eine Grösse bezeichnet, die absolut genommen kleiner ist als \(1\) und als \(\varepsilon\),
\[\begin{aligned}F(x_1,\ldots x_n;k)&=\frac{\varepsilon'G}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_3)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\\&=\varepsilon'G\left\{1-\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\right\}.\end{aligned}\]
Hieraus ergiebt sich, wenn man \(\delta=\sqrt{k}\) nimmt,
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=0,\]
wenn \((x_1,\ldots x_n)\) ausserhalb des Gebietes \(S\) angenommen wird; zugleich erkennt man, dass die Annäherung an den Werth Null eine gleichmässige ist.

Für Punkte \((x_1,\ldots x_n)\), welche auf der Grenze des Integrationsgebietes \(S\) liegen, lässt sich die Bestimmung des Grenzwerthes von \(F(x_1,\ldots x_n;k)\) für \(k=0\) nicht in voller Allgemeinheit durchführen.

Nimmt man nun innerhalb des Bereiches \(S\), der sich auch in's Unendliche erstrecken kann, ein ganz im Endlichen liegendes, abgeschlossenes Continuum \(S'\) an, so lässt sich zeigen, dass es, wenn man \((x_1,\ldots x_n)\) auf \(S'\) beschränkt, stets möglich ist, nach Annahme einer beliebig kleinen Grösse \(\delta\) eine ganze rationale Function \(G(x_1,\ldots x_n)\) herzustellen, welche innerhalb \(S'\) von der Function \(f(x_1,\ldots x_n)\) um weniger als \(\delta\) abweicht, dass also
\[|f(x_1,\ldots x_n)-G(x_1,\ldots x_n)|<\delta\]
ist für alle in \(S'\) gelegenen Stellen \((x_1,\ldots x_n)\).

Zunächst werde \(S\) in zwei Theile, \(S_1\) und \(S_2\), zerlegt, von denen der erstere die Gesammtheit aller Stellen \((x_1,\ldots x_n)\) von \(S\) enthält, welche z. B. vom Coordinatenanfangspunkt (d. h. der Stelle \(x_1=0\), \(\ldots\) \(x_n=0\)) um weniger als \(R\) entfernt sind, während \(S_2\) den übrigen Theil von \(S\) enthalten möge. Offenbar \NFolio{WE85w}{33}kann durch passende Wahl von \(R\) immer erreicht werden, dass \(S_1\) den Bereich \(S'\) ganz in sich enthält. Dieser Theilung entsprechend zerlegt sich dann \(F(k)\) in zwei Theile \(F_1(k)\) und \(F_2(k)\), von denen der letztere gleichmässig gegen Null convergirt, wenn \(k\) sich dieser Grenze nähert, weil alle Punkte von \(S_2\) ausserhalb \(S'\) liegen. Dagegen convergirt für alle Punkte in \(S_1\), also auch in \(S'\), \(F_1(k)\) gleichmässig gegen \(f(x_1,\ldots x_n)\); d. h. nach Annahme einer beliebig kleinen Grösse \(\delta_1\) ist es möglich, für \(k\) eine obere Grenze \(k'\) so festzustellen, dass für alle Werthe von \(k\), welche kleiner als \(k'\) sind,
\[|F_1(k)-f(x_1,\ldots x_n)|<\delta_1\]
ist, wenn \((x_1,\ldots x_n)\) irgendwo in \(S'\) liegt.

Nimmt man nun an, dass \(\psi(x)\) eine ganze transcendente Function ist, z. B. \(\psi(x)=e^{-x^{2}}\), so können die Grössen \(\psi\left(\frac{x_{\lambda}'-x_{\lambda}}{k}\right)\) nach ganzen positiven Potenzen von \(x_1\), \(\ldots\) \(x_n\) entwickelt werden, da die \(x_{\lambda}'\) sowohl als auch die \(x_{\lambda}\) auf einen endlichen Bereich beschränkt sind, nämlich die ersteren auf \(S_1\), die letzteren auf \(S'\). Das Product der \(n\) Functionen \(\psi\) ist also ebenfalls in eine Potenzreihe von \(x_1\), \(\ldots\) \(x_n\) zu entwickeln, welche, da sie gleichmässig convergirt, gliedweise integrirt werden kann; es ergiebt sich also auch für \(F_1(k)\) eine beständig convergente Potenzreihe von \(x_1\), \(\ldots\) \(x_n\). Man kann also nach Annahme einer beliebig kleinen Grösse \(\delta_2\) eine ganze rationale Function \(G(x_1,\ldots x_n)\) derart von \(F_1(k)\) abtrennen, dass
\[|F_1(k)-G(x_1,\ldots x_n)|<\delta_2\]
ist. Combinirt man diese Ungleichung mit der vorhergehenden und wählt \(\delta_1\), \(\delta_2\) so, dass ihre Summe gleich der vorgeschriebenen Grösse \(\delta\) ist, so erhält man
\[|f(x_1,\ldots x_n)-G(x_1,\ldots x_n)|<\delta,\]
wie verlangt wurde.

Es war bisher von der Function \(f(x_1,\ldots x_n)\) angenommen worden, dass ihr absoluter Betrag eine endliche obere Grenze besitze. Diese Annahme kann man aber fallen lassen, wenn es sich nur darum handelt, eine ganze rationale Function \(G(x_1,\ldots x_n)\) herzustellen, welche sich in einem gegebenen endlichen Bereiche \(S'\), der sammt seiner Begrenzung ganz im Innern von \(S\) enthalten ist, der Function \(f(x_1,\ldots x_n)\) so genau anschliesst, dass der absolute \NFolio{WE85w}{34}Betrag der Differenz \(f(x_1,\ldots x_n)-G(x_1,\ldots x_n)\) für jede dem Bereiche \(S'\) angehörende Stelle \((x_1,\ldots x_n)\) unter einer beliebig festgesetzten Grenze \(\delta\) liegt.

Man kann nämlich offenbar innerhalb \(S\) einen ganz im Endlichen gelegenen Bereich \(S_1\) annehmen, für welchen die Bedingung, dass für alle Stellen desselben \(|f(x_1,\ldots x_n)|\) unterhalb einer bestimmten Grenze liegt, erfüllt ist, und man kann diesen Bereich \(S_1\) so wählen, dass er den gegebenen Bereich \(S'\) ganz umschliesst. Zu dem Zwecke nehme man um jeden im Endlichen liegenden Punkt der Begrenzung von \(S\) eine Umgebung derartig an, dass kein Punkt irgend einer solchen Umgebung in \(S'\) liegt, und schliesse alle Punkte dieser Umgebungen aus sowie alle Punkte, welche z. B. vom Coordinatenanfangspunkte um weiter als \(R\) entfernt sind. Durch passende Wahl der Grösse \(R\) und der Radien der genannten Umgebungen kann man es dann stets erreichen, dass das entstehende Continuum \(S_1\) allen angegebenen Bedingungen genügt. Ersetzt man dann \(S\) durch \(S_1\), so findet man durch Anwendung des obigen Satzes die Richtigkeit der ausgesprochenen Behauptung bestätigt.

Nach diesen Vorbereitungen ist man nunmehr im Stande, den Hauptsatz zu beweisen, dass nämlich die Function \(f(x_1,\ldots x_n)\) darstellbar ist in Form einer beständig convergenten Reihe, deren einzelne Glieder ganze rationale Functionen von \(x_1\), \(\ldots\) \(x_n\) sind.

Zu dem Zwecke denke man sich um jeden im Endlichen liegenden Punkt der Grenze von \(S\) eine Kugel mit dem Radius \(\varrho_1\) und ferner um den Nullpunkt eine Kugel mit dem Radius \(R_1\) beschrieben. Schliesst man dann alle Punkte aus, welche innerhalb der ersten Kugeln und ausserhalb der letzten Kugel liegen, so bleibt bei geeigneter Wahl der Radien \(\varrho_1\) und \(R_1\) von \(S\) noch ein Continuum übrig, welches mit \(S_1\) bezeichnet werde. Ferner seien \(\varrho_2\), \(\varrho_3\), \(\ldots\) und \(R_2\), \(R_3\), \(\ldots\) Grössen, welche die Bedingungen
\[\begin{aligned}&\varrho_1>\varrho_2>\varrho_3>\cdots,&&\operatorname*{Lim}_{m=\infty}\varrho_m=0,\\&R_1<R_2<R_3<\cdots,&&\operatorname*{Lim}_{m=\infty}R_m=\infty\end{aligned}\]
befriedigen, und \(S_2\), \(S_3\), \(\ldots\) diejenigen Bereiche, welche aus \(S\) genau so entstehen wie \(S_1\), wenn man \(\varrho_1\), \(R_1\) durch \(\varrho_2\), \(R_2\); \(\varrho_3\), \(R_3\); \(\ldots\) ersetzt. Wenn alsdann ein bestimmter Punkt \(P=(x_1,\ldots x_n)\) gegeben ist, so giebt es offenbar stets eine Zahl \(r\) von der Beschaffenheit, dass alle Bereiche \(S_{r+1}\), \(S_{r+2}\), \(\ldots\) den Punkt \(P\) enthalten.

\NFolio{WE85w}{35}Ferner nehme man eine unendliche Reihe beliebig kleiner positiver Grössen \(\delta_1\), \(\delta_2\), \(\ldots\) derart an, dass \(\operatorname*{Lim}\limits_{m=\infty}\delta_m=0\) ist und ausserdem
\[\sum_{m=1}^{\infty}\delta_m\]
einen endlichen bestimmten Werth hat.

Nun kann man den verschiedenen Bereichen \(S_{\nu}\) entsprechend eine Reihe von ganzen rationalen Functionen
\[G_1(x_1,\ldots x_n),\ G_2(x_1,\ldots x_n),\ G_3(x_1,\ldots x_n),\ \ldots\]
derart herstellen, dass
\[|f(x_1,\ldots x_n)-G_{\nu}(x_1,\ldots x_n)|<\delta_{\nu}\quad(\nu=1,2,\ldots\infty)\]
ist, wenn die Stelle \((x_1,\ldots x_n)\) dem Bereich \(S_{\nu}\) angehört. Bildet man alsdann die Grössen
\[\begin{array}{rcl}f_0(x_1,\ldots x_n)&=&G_1(x_1,\ldots x_n)\\f_1(x_1,\ldots x_n)&=&G_2(x_1,\ldots x_n)-G_1(x_1,\ldots x_n)\\\hdotsfor{3}\\f_m(x_1,\ldots x_n)&=&G_{m+1}(x_1,\ldots x_n)-G_m(x_1,\ldots x_n)\\\hdotsfor{3}\end{array},\]
so sind auch \(f_0\), \(f_1\), \(\ldots\) ganze rationale Functionen, und es ist
\[\sum_{\mu=0}^{m}f_{\mu}(x_1,\ldots x_n)=G_{m+1}(x_1,\ldots x_n).\]
Wählt man nun \(m\) hinreichend gross, so wird der Bereich \(S_m\) sowie alle folgenden Bereiche den Punkt \((x_1,\ldots x_n)\) enthalten, und daher ist
\[\begin{aligned}|f(x_1,\ldots x_n)-G_m(x_1,\ldots x_n)|&<\delta_m,\\|f(x_1,\ldots x_n)-G_{m+1}(x_1,\ldots x_n)|&<\delta_{m+1},\end{aligned}\]
also
\[|G_{m+1}(x_1,\ldots x_n)-G_m(x_1,\ldots x_n)|<\delta_m+\delta_{m+1}\]
oder
\[|f_m(x_1,\ldots x_n)|<\delta_m+\delta_{m+1},\]
sobald \(m\) grösser ist als eine bestimmte Zahl \(r\). Daraus folgt also
\[\sum_{\mu=r+1}^{\infty}|f_{u}\Sic{45}|<\sum_{\mu=r+1}^{\infty}\delta_{\mu}+\sum_{\mu=r+1}^{\infty}\delta_{\mu+1}.\] \NFolio{WE85w}{36}Der Betrag der rechten Seite dieser Ungleichung hat nun aber wegen der Convergenz der Reihe \(\sum\limits_{m=1}^{\infty}\delta_m\) einen endlichen Werth; es ist also die Reihe
\[\sum_{\mu=0}^{\infty}f_{\mu}(x_1,\ldots x_n)\]
unbedingt convergent für jeden bestimmten Punkt \((x_1,\ldots x_n)\).

Nunmehr kann auch der Werth dieser Reihe bestimmt werden; es ist
\[\sum_{\mu=0}^{\infty}f_{\mu}=\operatorname*{Lim}_{m=\infty}\sum_{\mu=0}^{m}f_{\mu}=\operatorname*{Lim}_{m=\infty}G_{m+1}=f(x_1,\ldots x_n),\]
da der Annahme gemäss \(\operatorname*{Lim}\limits_{m=\infty}\delta_m=0\) ist. Es ist also die Function \(f(x_1,\ldots x_n)\) als eine für jeden bestimmten Punkt \((x_1,\ldots x_n)\) unbedingt convergente Reihe von ganzen rationalen Functionen \(f_{\mu}(x_1,\ldots x_n)\) dargestellt.

Ist nun ein ganz im Endlichen liegender Bereich \(S'\) gegeben, der sammt seiner Begrenzung ganz im Innern von \(S\) enthalten ist, so kann \(r\) so gewählt werden, dass alle Bereiche \(S_{r+1}\), \(S_{r+2}\), \(\ldots\) den Bereich \(S'\) ganz umschliessen; dann werden also die obigen Ungleichungen für alle dem Bereich \(S'\) angehörigen Werthsysteme \((x_1,\ldots x_n)\) gelten, d. h. die Reihe
\[\sum_{\mu=0}^{\infty}f_{\mu}(x_1,\ldots x_n)\]
ist innerhalb des Bereiches \(S'\) auch gleichmässig convergent. Es gilt also das Theorem:

\Sp{Jede Function \(f(x_1,\ldots x_n)\) von der angegebenen Beschaffenheit lässt sich auf mannigfaltige Weise in der Form einer unendlichen Reihe darstellen, deren Glieder ganze rationale Functionen von \(x_1\), \(\ldots\) \(x_n\) sind; diese Reihe convergirt unbedingt für jedes endliche, in dem Bereiche \(S\) gelegene Werthsystem \((x_1,\ldots x_n)\) und gleichmässig für jeden ganz im Endlichen liegenden abgeschlossenen Theil von \(S\).}

Hieran knüpfe ich noch einige Bemerkungen, die den oben in Beziehung auf Functionen von einer Veränderlichen gemachten ganz analog sind.

Man kann es so einrichten, dass die Coefficienten der Functionen \(f_{\mu}(x_1,\ldots x_n)\) rationale Zahlen werden; ferner braucht man wegen der gleichmässigen Convergenz der Reihen jedes Werthsystem \((x_1,\ldots x_n)\), für das der zugehörige Functionswerth berechnet werden soll, nicht absolut genau, sondern \NFolio{WE85w}{37}nur mit einer gewissen, in jedem besonderen Falle zu bestimmenden Sicherheit zu kennen, um den gesuchten Functionswerth mit einer vorgeschriebenen Genauigkeit zu berechnen, und zwar wird sich derselbe, da man zu dem Zwecke nur eine endliche Anzahl von Gliedern zu summiren hat, stets als eine rationale Zahl ergeben.

Doch ist dies theoretisch von geringerer Wichtigkeit; die Hauptsache liegt in der gewonnenen Erkenntniss, dass für jede Function von der angenommenen Beschaffenheit stets eine arithmetische Darstellung existirt, und zwar in der Form einer unendlichen Reihe, deren Glieder sämmtlich ganze rationale Functionen der Argumente der Function sind, wenn auch durch das Bisherige freilich noch nicht festgestellt ist, wie man die Entwickelung der Function in eine solche unendliche Reihe wirklich herstellen könne.

Wird ferner angenommen, dass der Bereich \(S\), innerhalb dessen die Function \(f(x_1,\ldots x_n)\) definirt ist, nur \Sp{eine} singuläre Stelle, die dann auch im Unendlichen liegen kann, enthalte, so kann man an die Stelle der Veränderlichen \(x_1\), \(\ldots\) \(x_n\) \(n\) andere \(x_1'\), \(\ldots\) \(x_n'\) so einführen, dass die letzteren rationale Functionen der ursprünglichen, und umgekehrt diese rationale Functionen von \(x_1\), \(\ldots\) \(x_n\)\Sic{46} werden, und zugleich die Function, in welche \(f(x_1,\ldots x_n)\) durch diese Substitution übergeht, \Sp{nur eine} und zwar im Unendlichen liegende singuläre Stelle besitzt.

Nach dem vorhergehenden Satze kann demnach \(f(x_1,\ldots x_n)\) in eine Reihe, in welcher jedes einzelne Glied eine \Sp{ganze} rationale Function von \(x_1'\), \(\ldots\) \(x_n'\), also eine rationale Function von \(x_1\), \(\ldots\) \(x_n\) ist, verwandelt werden.

Auf Grund dieses Satzes lassen sich nun leicht zusammengesetztere zur Darstellung von Functionen der betrachteten Art geeignete Reihen bilden; worauf ich jedoch hier nicht näher eingehe.

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Zu Lindemann’s Abhandlung (1885)}
\Source{\emph{Sitzungsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1885, pp.~1067--1085}
\PaperTitle{\NFolio{WE85b}{1067}Zu Lindemann's Abhandlung: „Über die Ludolph'sche Zahl”.}
\Center{Von K. Weierstrass.}
\Center{(Vorgetragen am 22. October [s. oben S. 919].)}
\noindent Für die Ergebnisse der in der genannten Abhandlung\Fn{Diese Abhandlung, deren Inhalt durch die Überschrift nur unvollständig angegeben wird, ist von mir am 22. Juni 1882 der Akademie vorgelegt worden und bald darauf etwas weiter ausgeführt auch in den »Mathematischen Annalen« (Bd. XX) erschienen.} mitgetheilten Untersuchungen des Hrn. \Name{Lindemann}, namentlich für den darin enthaltenen, bis dahin vergebens erstrebten Beweis, dass die Zahl \(\pi\) keine algebraische Zahl und somit die Quadratur des Kreises auf constructivem Wege unausführbar ist, hat sich in den weitesten Kreisen ein so lebhaftes Interesse kundgegeben, dass ich glaube, es werde eine möglichst elementar gehaltene, nur auf allbekannte Sätze sich stützende Begründung der \Name{Lindemann}'schen Theoreme, wie ich sie im Nachstehenden zu geben versuche, zahlreichen Mathematikern willkommen sein.\Fn{Ich bemerke ausdrücklich, dass die Veröffentlichung dieses im Sommer 1882 entstandenen und seinem wesentlichen Inhalte nach am 26. October desselben Jahres in der Akademie vorgetragenen Aufsatzes im Einverständnisse mit Hrn. \Name{Lindemann} erfolgt, und dass ich damit nur bezwecke, die von demselben gegebenen oder angedeuteten Beweise seiner Sätze ohne wesentliche Modification der leitenden Grundgedanken zu vereinfachen und zu vervollständigen. Das erstere erreiche ich hauptsächlich dadurch, dass ich nicht, wie Hr. \Name{Lindemann} es thut, bei dem Leser die vollständige Kenntniss des Inhalts der berühmten \Name{Hermite}'schen Abhandlung »Sur la fonction exponentielle« (Compt. rend. 1873) voraussetze, sondern aus derselben nur die Methode zur Herleitung des in \Go{or-4-s1}{§. 1} unter \Go{or-4-i205}{Nr. VI} aufgestellten Hülfssatzes entnehme. \NPar Der Aufsatz ist übrigens im Manuscript mehreren befreundeten Mathematikern mitgetheilt und dann unter Benutzung der Bemerkungen, die mir einige von ihnen haben zukommen lassen, umgearbeitet worden. Namentlich hat mir Hr. H. A. \Name{Schwarz} verschiedene redactionelle Änderungen vorgeschlagen, auf die ich gern eingegangen bin. Besonderen Dank schulde ich ferner Hrn. \Name{Dedekind} für eine auf den Beweis des im Anfange des \Go{or-4-s3}{§. 3} aufgestellten Hülfssatzes sich beziehende Mittheilung, durch welche es mir möglich geworden ist, diesen Beweis wesentlich zu vereinfachen.}

\NFolio{WE85b}{1068}\Head{\SecKey{4-s1}\HeadMark{4-h188}{§. 1. Hülfssätze aus der Theorie der Exponentialfunction}§. 1.\NL Hülfssätze aus der Theorie der Exponentialfunction.}
\SecKey{4-i189}I. Es bedeute \([z,\lambda]\) für jeden ganzzahligen, nicht negativen Werth von \(\lambda\) die durch die Gleichung
\[\EqKey{or-eq-189-1}\frac{[z,\lambda]}{\lambda!}=\sum_{\varkappa=0}^{\lambda}\frac{z^{\varkappa}}{\varkappa!} \tag{1}\]
definirte ganze Function \(\lambda\)ten Grades des Arguments \(z\), ferner sei
\[g(z)=\sum_{\lambda=0}^{l}b_{\lambda}z^{\lambda} \tag{2}\]
eine beliebige ganze Function von \(z\), und es werde gesetzt:
\[\EqKey{or-eq-189-3}G(z)=\sum_{\lambda=0}^{l}b_{\lambda}[z,\lambda]; \tag{3}\]
dann besteht die Gleichung
\[\EqKey{or-eq-189-4}g(z)e^{-z}dz=d\left(-G(z)e^{-z}\right), \tag{4}\]
und es ist \(G(z)\) eine ganze Function der Veränderlichen \(z\) von demselben Grade wie die Function \(g(z)\).

Dabei ist zu bemerken, dass durch die vorstehende Gleichung die Function \(G(z)\) eindeutig definirt wird.

\SecKey{4-i191}II. Es seien
\[\left\{\begin{aligned}f(z)&=\sum_{\nu=0}^{n+1}a_{\nu}z^{n+1-\nu},\\h(z)&=\sum_{\nu=0}^{n}c_{\nu}z^{\nu}\end{aligned}\right. \tag{5}\]
zwei ganze Functionen von \(z\), beziehlich vom \((n+1)\)ten und vom \(n\)ten Grade; die Coefficienten der zweiten sollen willkürlich anzunehmende Grössen und die Coefficienten der ersten nur der Beschränkung unterworfen sein, dass \(a_0\) nicht gleich Null sein und die Function \(f(z)\) mit ihrer ersten Ableitung \(f'(z)\) keinen gemeinschaftlichen Theiler besitzen darf. Man bestimme, unter \(m\) eine beliebig anzunehmende positive ganze Zahl verstehend, auf die in \Go{or-4-i189}{(I.)} angegebene Weise eine Reihe von ganzen Functionen
\[H_0(z),\ H_1(z),\ \ldots\ H_m(z), \tag{6}\]
welche den Gleichungen
\[\EqKey{or-eq-191-7}\left\{\begin{aligned}h(z)e^{-z}dz&=d\left(-H_0(z)e^{-z}\right)\\f'(z)H_{\mu-1}(z)e^{-z}dz&=d\left(-H_{\mu}(z)e^{-z}\right)\end{aligned}\right.\quad(\mu=1,2,\ldots m) \tag{7}\]
genügen; dann hat man, wenn
\NFolio{WE85b}{1069}\[h_0(z)=h(z),\quad h_{\mu}(z)=f'(z)H_{\mu-1}(z)\quad(\mu=1,2,\ldots m) \tag{8}\]
gesetzt wird, für \(\mu=0,1,\ldots m-1\),
\[d\left(-\frac{H_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}e^{-z}\right)=\frac{h_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}e^{-z}dz-\frac{h_{\mu+1}(z)}{(m-\mu-1)!}\overset{m-\mu-1}{f(z)}e^{-z}dz, \tag{9}\]
und (für \(\mu=m\))
\[d\left(-H_m(z)e^{-z}\right)=h_m(z)e^{-z}\Sic{47}. \tag{10}\]

Aus diesen \((m+1)\) Gleichungen ergiebt sich, wenn man sie durch Addition mit einander vereinigt:
\[\EqKey{or-eq-192-11}\frac{h(z)}{m!}\overset{m}{f(z)}e^{-z}dz=d\sum_{\mu=0}^{m}\left\{-\frac{H_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}e^{-z}\right\}. \tag{11}\]

Die Coefficienten der Functionen \([z,\lambda]\) sind, wie aus der Formel \Go{or-eq-189-1}{(1)} unmittelbar erhellt, ganze Zahlen; die Coefficienten der durch die Gleichung \Go{or-eq-189-3}{(3)} definirten Function \(G(z)\) also ganze lineare Functionen der Grössen \(b_0\), \(b_1\), \(\ldots\) \(b_l\) mit ganzzahligen Coefficienten. Demgemäss lehren die Formeln \Go{or-eq-191-7}{(7)}, dass jede der Functionen \(H_0(z)\), \(H_1(z)\), \(\ldots\) \(H_m(z)\) eine ganze Function der Grössen
\[z,\ a_0,\ a_1,\ \ldots\ a_{n+1},\ c_0,\ c_1,\ \ldots\ c_n\]
mit ganzzahligen Coefficienten ist.

\SecKey{4-i194}III. \Sp{Die im Vorstehenden definirte Function \(H_m(z)\) ist niemals durch die Function \(f(z)\) theilbar, ausgenommen in dem Falle, wo die Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\) sämmtlich den Werth Null haben und somit jede der Functionen \(H_0(z)\), \(H_1(z)\), \(\ldots\) \(H_m(z)\) sich für jeden Werth von \(z\) auf Null reducirt.}

Es werde gesetzt
\[\EqKey{or-eq-195-12}\overline{H}_m(z)=\sum_{\mu=0}^{m}\left\{\frac{H_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}\right\}, \tag{12}\]
so ist [nach Gleichung \Go{or-eq-192-11}{(11)}]
\[\overline{H}_m(z)-\frac{d\overline{H}_m(z)}{dz}=\frac{h(z)}{m!}\overset{m}{f(z)}.\]

Wenn daher die Coefficienten der Function \(h(z)\) nicht sämmtlich den Werth Null haben, so ist \(\overline{H}_m(z)\) eine ganze Function von \(z\), die nicht für jeden Werth dieser Grösse verschwindet und deren Grad (nach \Go{or-4-i189}{I.}) nicht grösser ist als \(m(n+1)+n=(m+1)(n+1)-1\). Bezeichnet man also mit \(\rho+1\) die kleinste positive ganze Zahl, für welche \(\overline{H}_m(z)\) nicht durch \(\overset{\varrho+1}{f(z)}\) theilbar ist, und setzt
\[\overline{H}_m(z)=H_m^{*}(z)\overset{\varrho}{f(z)},\] \NFolio{WE85b}{1070}so ist \(H_m^{*}(z)\) eine ganze Function von \(z\), die nicht für jeden Werth dieser Grösse verschwindet, und \(\rho\leqq m\). Man hat dann
\[\left(H_m^{*}(z)-\frac{dH_m^{*}(z)}{dz}\right)f(z)-\rho H_m^{*}(z)f'(z)=\frac{h(z)}{m!}\overset{m-\varrho+1}{f(z)},\]
und es ist daher \(\rho H_m^{*}(z)f'(z)\) durch \(f(z)\) theilbar. Dies aber ist, da die Functionen \(f(z)\), \(f'(z)\) keinen gemeinschaftlichen Theiler besitzen und die Function \(H_m^{*}(z)\) nicht durch \(f(z)\) theilbar ist, nur der Fall für \(\rho=0\); es ist also \(f(z)\) kein Theiler von \(\overline{H}_m(z)\) und somit, der Gleichung \Go{or-eq-195-12}{(12)} zufolge, auch kein Theiler der Function \(H_m(z)\).

\SecKey{4-i197}IV. Bezeichnet man (unter der Annahme, dass \(n>1\) sei) mit \(z'\), \(z''\) irgend zwei derjenigen Werthe von \(z\), für welche \(f(z)=0\) wird, so ergiebt sich aus der Gleichung \Go{or-eq-192-11}{(11)}:
\[\EqKey{or-eq-197-13}H_m(z'')e^{-z''}-H_m(z')e^{-z'}=-\int\limits_{z'}^{z''}\frac{h(z)}{m!}\overset{m}{f(z)}e^{-z}dz. \tag{13}\]

Aus den Gleichungen (\Go{or-eq-191-7}{7} und \Go{or-eq-189-1}{1}--\Go{or-eq-189-4}{4}) erhellt, dass die Function \(H_m(z)\), bei unbestimmten Werthen der Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\), vom \((mn+n)\)ten Grade ist und dass in derselben die Coefficienten von
\[z^{mn+n},\ z^{mn+n-1},\ \ldots\ z^{mn+n-(m-1)}\]
beziehlich durch
\[a_0^{m},\ a_0^{m-1},\ \ldots\ a_0\]
theilbar sind. Daraus folgt, dass die Function \(a_0^{m(n-1)}H_m(z)\) sich auf die Form
\[a_0^{m(n-1)}H_m(z)=G(z,m)f(z)+g(z,m) \tag{14}\]
bringen lässt, in der Art, dass \(G(z,m)\), \(g(z,m)\) beide ganze Functionen der Grössen \(z\), \(a_0\), \(a_1\), \(\ldots\) \(a_{n+1}\), \(c_0\), \(c_1\), \(\ldots\) \(c_n\) mit ganzzahligen Coefficienten werden und \(g(z,m)\) in Beziehung auf \(z\) von nicht höherem als dem \(n\)ten Grade ist. Die Gleichung \Go{or-eq-197-13}{(13)} kann also in die folgende verwandelt werden:
\[\EqKey{or-eq-198-15}g(z'',m)e^{-z''}-g(z',m)e^{-z'}=-\int\limits_{z'}^{z''}\frac{h(z)\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}dz. \tag{15}\]

Die Coefficienten der Functionen \(H_m(z)\), \(G(z,m)\), \(g(z,m)\) sind, wie für die erste aus ihrer oben angegebenen Bildungsweise, für die beiden anderen aber aus der vorstehenden Definition derselben hervorgeht, homogene ganze lineare Funtionen\Sic{48} der willkürlich anzunehmenden Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\). Wenn man daher, unter \(\nu\) irgend eine der Zahlen \(0\), \(1\), \(\ldots\) \(n\) verstehend, mit \(g_{\nu}(z,m)\) die Function bezeichnet, in welche \(g(z,m)\) dadurch übergeht, dass man \(c_{\nu}=1\) \NFolio{WE85b}{1071}und die übrigen der Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\) sämmtlich gleich Null annimmt, so hat man
\[g(z,m)=\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m), \tag{16}\]
und es gehen aus der Gleichung \Go{or-eq-198-15}{(15)} die folgenden \((n+1)\) Gleichungen hervor:
\[\EqKey{or-eq-199-17}g_{\nu}(z'',m)e^{-z''}-g_{\nu}(z',m)e^{-z'}=-\int\limits_{z'}^{z''}\frac{z^{\nu}\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}dz.\quad(\nu=0,1,\ldots n) \tag{17}\]

Die Functionen \(g_{\nu}(z,m)\) sind ganze Functionen der Grössen \(z\), \(a_0\), \(a_1\), \(\ldots\) \(a_{n+1}\) mit ganzzahligen Coefficienten. Bezeichnet man ferner mit \(G_{\nu}(z,m)\) die Function, in welche \(G(z,m)\) durch die Annahme
\[h(z)=z^{\nu}\]
übergeht, so ist
\[\left\{\begin{aligned}G(z,m)&=\sum_{\nu=0}^{n}c_{\nu}G_{\nu}(z,m),\\a_0^{m(n-1)}H_m(z)&=f(z)\sum_{\nu=0}^{n}c_{\nu}G_{\nu}(z,m)+\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m),\end{aligned}\right. \tag{18}\]
und es ergiebt sich aus der letzten Gleichung, da \(H_m(z)\) (nach \Go{or-4-i194}{III.}) nur dann durch \(f(z)\) theilbar ist, wenn die Grössen \(c_{\nu}\) sämmtlich verschwinden, dass der Ausdruck
\[\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m)\]
nur dann für jeden Werth von \(z\) gleich Null ist, wenn jede der Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\) den Werth Null hat --- mit anderen Worten, \Sp{dass unter den in den Gleichungen \Go{or-eq-199-17}{(17)} vorkommenden \((n+1)\) ganzen Functionen von \(z\)}
\[g_0(z,m),\ g_1(z,m),\ \ldots\ g_n(z,m)\]
\Sp{für keinen Werth von \(m\) eine lineare Abhängigkeit stattfindet.}

Aus dieser Eigenschaft der Functionen \(g_{\nu}(z,m)\) ergiebt sich ferner:

\Sp{Giebt man der Grösse \(z\) irgend \((n+1)\) bestimmte Werthe}
\[z_0,\ z_1,\ \ldots\ z_n,\]
\Sp{unter denen keine zwei gleiche sich finden, so hat die Determinante}
\[|g_{\nu}(z_{\lambda},m)|(\lambda,\nu=0,1,\ldots n)\]
\Sp{stets einen von Null verschiedenen Werth.}

Wäre nämlich diese Determinante gleich Null, so würden sich \((n+1)\) Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\) so bestimmen lassen, dass die \((n+1)\) Gleichungen
\[\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z_{\lambda},m)=0\quad(\lambda=0,1,\ldots n)\] \NFolio{WE85b}{1072}beständen, ohne dass sämmtliche Grössen \(c_0\), \(c_1\), \(\ldots\) \(c_n\) den Werth Null hätten. Dann würde aber der Ausdruck
\[\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,n\Sic{49}),\]
der eine ganze Function der Veränderlichen \(z\) von nicht höherem als dem \(n\)ten Grade ist, für \Sp{jeden} Werth von \(z\) verschwinden, was nach dem Vorhergehenden nicht stattfinden kann.

V. Da
\[\frac{z^{\nu}\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}\]
eine (transcendente) \Sp{ganze} Function von \(z\) ist, so hat das Integral auf der Rechten der Gleichung \Go{or-eq-199-17}{(17)} bei gegebenen Werthen von \(m\), \(\nu\), \(z'\), \(z''\) einen von dem Integrationswege unabhängigen, eindeutig bestimmten Werth, den man, unter \(\tau\) eine auf das Intervall \((0\ldots 1)\) beschränkte \Sp{reelle} Veränderliche verstehend, in der Form
\[\int\limits_{0}^{1}\frac{(z''-z')(z'+(z''-z')\tau)^{\nu}\left(a_0^{n-1}f(z'+(z''-z')\tau)\right)^{m}}{m!}e^{-z'-(z''-z')\tau}d\tau\]
darstellen kann. Es lässt sich aber, nach Annahme einer beliebig kleinen positiven Grösse \(\delta\), eine ganze Zahl \(M\) so bestimmen, dass für jeden Werth von \(m\), der grösser als \(M\) ist, und für jeden der betrachteten Werthe von \(\tau\)
\[\left|\frac{(z''-z')(z'+(z''-z')\tau)^{\nu}\left(a_0^{n-1}f(z'+(z''-z')\tau)\right)^{m}}{m!}e^{-z'-(z''-z')\tau}\right|<\delta\]
und somit auch, nach einem bekannten Satze, der absolute Betrag des Integrals
\[\int\limits_{z'}^{z''}\frac{z^{\nu}\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}dz\]
kleiner als \(\delta\) ist. Aus der Gleichung \Go{or-eq-199-17}{(17)} ergiebt sich also, wenn man beide Seiten derselben mit
\[e^{z''+z'}\]
multiplicirt
\[\EqKey{or-eq-204-19}\operatorname*{Lim.}_{m=\infty}\{g_{\nu}(z',m)e^{z''}-g_{\nu}(z'',m)e^{z'}\}=0.\quad(\nu=0,1,\ldots n) \tag{19}\]

\SecKey{4-i205}VI. Bis jetzt sind die Coefficienten der Function \(f(z)\) keiner anderen Beschränkung als der oben (unter \Go{or-4-i191}{II.}) angegebenen unterworfen worden. Setzt man aber nunmehr noch fest, dass dieselben sämmtlich gegebene \Sp{ganze} Zahlen sein sollen, so werden, nach dem \NFolio{WE85b}{1073}oben \Go{or-4-i197}{(IV.)} Bemerkten, für jeden Werth der Zahl \(m\) auch die Coefficienten der Functionen \(g_{\nu}(z,m)\) sämmtlich ganze Zahlen. Man kann ferner, wenn \(z_0\), \(z_1\), \(\ldots\) \(z_n\) die Wurzeln der Gleichung \(f(z)=0\) sind, den Gleichungen \Go{or-eq-204-19}{(19)} gemäss \(m\) so gross annehmen, dass jede der Differenzen
\[g_{\nu}(z_0,m)e^{z_{\lambda}}-g_{\nu}(z_{\lambda},m)e^{z_0}\quad\left(\begin{aligned}\lambda&=0,1,\ldots n\\\nu&=0,1,\ldots n\end{aligned}\right)\]
ihrem absoluten Betrage nach kleiner ist, als eine beliebig klein angenommene positive Grösse \(\delta\). Zugleich hat dann die Determinante
\[|g_{\nu}(z_{\lambda},m)|\quad(\lambda,\nu=0,1\ldots n)\]
einen von Null verschiedenen Werth, indem unter den Grössen \(z_0\), \(z_1\), \(\ldots\) \(z_n\) keine zwei gleiche sich finden.

Damit ist ein Satz bewiesen, der im Folgenden hauptsächlich zur Begründung der \Name{Lindemann}'schen Theoreme dienen wird und sich so ausprechen\Sic{50} lässt:

»Es sei \(f(z)\) eine ganze Function \((n+1)\)\Sic{51} Grades der Veränderlichen \(z\) mit gegebenen \Sp{ganzzahligen} Coefficienten, die so beschaffen sind, dass die Gleichung
\[f(z)=0\]
\((n+1)\) \Sp{von einander verschiedene} Wurzeln hat, welche mit
\[z_0,\ z_1,\ \ldots\ z_n\]
bezeichnet werden mögen. Alsdann lässt sich, nach Annahme einer beliebig kleinen positiven Grösse \(\delta\), auf manigfaltige Weise ein System von \((n+1)\) ganzen Functionen
\[g_0(z),\ g_1(z),\ \ldots\ g_n(z)\]
des Arguments \(z\) von nicht höherem als dem \(n\)ten Grade, deren Coefficienten sämmtlich \Sp{ganze} Zahlen sind, so bestimmen, dass \Sp{erstens} jede der Differenzen
\[g_{\nu}(z_0)e^{z_{\lambda}}-g_{\nu}(z_{\lambda})e^{z_0}\quad\left(\begin{aligned}\lambda&=0,1,\ldots n\\\nu&=0,1,\ldots n\end{aligned}\right)\]
ihrem absoluten Betrage nach kleiner als \(\delta\) ist, und \Sp{zweitens} die Determinante
\[\Sic{52}g_{\nu}(z_{\lambda})|\quad(\lambda,\nu=0,1,\ldots n)\]
einen von Null verschiedenen Werth hat.«

\Head{\SecKey{4-s2}\HeadMark{4-h208}{§. 2. Beweis, dass die Ludolph’sche Zahl π eine transcendente Zahl ist}§. 2.\NL Beweis, dass die Ludolph'sche Zahl \(\pi\) eine transcendente Zahl ist.}
Da \(e^{\pi i}=-1\) ist und die Function \(e^{x}\) nur für solche Werthe ihres Arguments, welche (ungrade) Vielfache von \(\pi i\) sind, den Werth \(-1\) annimmt, so kann dem zu beweisenden Satze der folgende substituirt werden:

\NFolio{WE85b}{1074}»Die Grösse \(e^{x}+1\) hat, wenn \(x\) eine \Sp{algebraische} Zahl ist, stets einen von Null verschiedenen Werth.«

Es bedeute \(x_1\) irgend eine gegebene algebraische Zahl. Dieselbe sei Wurzel einer Gleichung \(r\)ten Grades:
\[x^{r}+c_1x^{r-1}+\ldots+c_r=0,\]
deren Coefficienten sämmtlich \Sp{rationale} Zahlen sind --- wobei angenommen werden darf, dass \(r>1\) sei, weil für \(r=1\) \(e^{x_1}=e^{-c_1}\) und somit eine positive Grösse ist. Die vorstehende Gleichung hat dann ausser \(x_1\) noch \((r-1)\) andere Wurzeln; werden diese mit \(x_2\), \(\ldots\) \(x_r\) bezeichnet, so ist es, damit der aufgestellte Satz bestehe, nothwendig und hinreichend, dass die Grösse
\[\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)\]
einen von Null verschiedenen Werth habe. Dies aber lässt sich folgendermaassen zeigen:

Es seien \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) von einander unabhängige Veränderliche, so hat man
\[\prod_{\lambda=1}^{r}(e^{\xi_{\lambda}}+1)=\sum_{\varepsilon_1,\varepsilon_2,\ldots\varepsilon_r}e^{\varepsilon_1\xi_1+\varepsilon_2\xi_2+\ldots+\varepsilon_r\xi_r},\quad(\varepsilon_1,\varepsilon_2,\ldots\varepsilon_r=0,1)\]
oder, wenn man \(2^{r}=p\) setzt und die \(p\) Functionen
\[\varepsilon_1\xi_1+\varepsilon_2\xi_2+\ldots+\varepsilon_r\xi_r,\quad(\varepsilon_1,\varepsilon_2,\ldots\varepsilon_r=0,1)\]
in irgend einer Ordnung genommen, mit \(\zeta_0\), \(\zeta_1\), \(\ldots\) \(\zeta_{p-1}\) bezeichnet,
\[\prod_{\lambda=1}^{r}(e^{\xi_{\lambda}}+1)=\sum_{\mu=0}^{p-1}e^{\zeta_{\mu}}.\]

Sind also
\[z_0,\ z_1,\ \ldots\ z_{p-1}\]
die Werthe, welche
\[\zeta_0,\ \zeta_1,\ \ldots\ \zeta_{p-1}\]
dadurch annehmen, dass man
\[\xi_1=x_1,\ \xi_2=x_2,\ \ldots\ \xi_r=x_r\]
setzt, so ist
\[\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)=\sum_{\mu=0}^{p-1}e^{z_{\mu}}.\]

Die Anzahl der \Sp{von einander verschiedenen} Werthe, welche in der Reihe \(z_0\), \(z_1\), \(\ldots\) \(z_{p-1}\) vorhanden sind, sei \(n+1\), und es mögen die Ausdrücke \(\zeta_0\), \(\zeta_1\), \(\ldots\) \(\zeta_{p-1}\) so geordnet sein, dass unter den \((n+1)\) Grössen \(z_0\), \(z_1\), \(\ldots\) \(z_n\) keine zwei gleiche sich finden, und \(z_0=0\) ist; wobei zu bemerken, dass \(n+1>1\) ist, weil in der Reihe \(z_0\), \(z_1\), \(\ldots\) \(z_{p-1}\) auch die Grössen \(x_1\), \(\ldots\) \(x_r\) enthalten sind. Dann \NFolio{WE85b}{1075}kann man, unter \(z\) eine unbestimmte Grösse verstehend, eine ganze Function \(f(z)\) vom Grade \(n+1\) herstellen, welche nur ganzzahlige Coefficienten hat und für \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\) verschwindet. Es kann nämlich das Product
\[\prod_{\mu=0}^{p-1}(z-\zeta_{\mu})\]
dargestellt werden als ganze Function der Grössen \(z\), \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) mit ganzzahligen Coefficienten, welche sich nicht ändert, wenn die Grössen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) in beliebiger Weise permutirt werden, und sich somit, wenn man für \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) die Wurzeln einer Gleichung \(r\)ten Grades mit lauter rationalen Zahlcoefficienten einsetzt, in eine ganze Function \(p\)ten Grades von \(z\) mit eben solchen Coefficienten verwandelt. Es lässt sich also \(\prod\limits_{\mu=0}^{p-1}(z-z_{\mu})\) als ganze Function von \(z\) mit lauter rationalen Zahlcoefficienten darstellen; dividirt man diese Function dann durch den grössten Theiler, den sie mit ihrer ersten Ableitung gemein hat, so ist der Quotient eine ganze Function \((n+1)\)ten Grades von \(z\), aus der man, indem man sie mit einer passenden ganzen Zahl multiplicirt, eine Function
\[f(z)=a_0z^{n+1}+a_1z^{n}+\ldots+a_{n+1}\]
erhält, welche lauter ganzzahlige Coefficienten hat und für \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\) verschwindet.

Nachdem diese Function \(f(z)\) hergestellt worden, kann man aus ihr, nach Annahme einer beliebig kleinen positiven Grösse \(\delta\), ein System von \(n+1\) ganzen Functionen
\[g_0(z),\ g_1(z),\ \ldots\ g_n(z)\]
von der im Schlusssatz \Go{or-4-i205}{(VI.)} des vorigen Paragraphen angegebenen Beschaffenheit ableiten, so dass, wenn man
\[g_{\nu}(0)e^{z_{\lambda}}-g_{\nu}(z_{\lambda})=\varepsilon_{\lambda,\nu}\delta\quad\left(\begin{aligned}\lambda&=0,1,\ldots n\\\nu&=0,1,\ldots n\end{aligned}\right)\]
setzt, jede der Grössen \(\varepsilon_{\lambda,\nu}\) ihrem absoluten Betrage nach kleiner als \(1\) ist.

Die Grössen \(g_{\nu}(z_{\lambda})\) sind sämmtlich algebraische Zahlen; multiplicirt man jede derselben mit \(a_0^{n}\), so verwandeln sie sich alle in \Sp{ganze} algebraische Zahlen.\Fn{Nach der von Hrn. \Name{Kronecker} eingeführten Terminologie heisst eine Grösse \(x\) eine \Sp{algebraische} Zahl, wenn sie einer algebraischen Gleichung von der Form \[x^{\nu}+A_1x^{\nu-1}+\ldots+A_{\nu}=0,\] in der die Coefficienten \(A_1\), \(\ldots\) \(A_{\nu}\) sämmtlich \Sp{rationale} Zahlen sind, genügt. Sind insbesondere diese Coefficienten sämmtlich ganze Zahlen, so wird \(x\) eine \Sp{ganze} algebraische Zahl genannt, und es ist in diesem Falle auch jede ganze rationale Function von \(x\) mit lauter ganzzahligen Coefficienten eine ganze algebraische Zahl. \NPar Hiernach sind, da \[a_0^{n}f(z)=(a_0z)^{n+1}+a_1(a_0z)^{n}+\ldots+a_na_0^{n-1}(a_0z)+a_{n+1}a_0^{n}\] ist, \(a_0z_0\), \(a_0z_1\), \(\ldots\) \(a_0z_n\) sämmtlich ganze algebraische Zahlen, und dasselbe gilt also auch, da der Grad der Function \(g_{\nu}(z)\) nicht grösser als \(n\) ist, von jeder der Grössen \(a_0^{n}g_{\nu}(z_{\lambda})\).}

\NFolio{WE85b}{1076}Nimmt man nun \(\delta\) so klein an, dass \(|(p-1)a_0^{n}\delta|<1\) ist, so ergiebt sich aus der vorstehenden Gleichung
\[a_0^{n}g_{\nu}(0)\sum_{\mu=0}^{p-1}e^{z_{\mu}}=\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})+\varepsilon_{\nu},\quad(\nu=0,1\ldots n)\]
wo jede der Grössen \(\varepsilon_{\nu}\) dem absoluten Betrage nach kleiner als \(1\) ist.

Es ist aber
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(\zeta_{\mu})\]
für jeden Werth von \(\nu\) eine \Sp{symmetrische} ganze Function der Grössen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) mit ganzzahligen Coefficienten; also ist die ganze algebraische Zahl
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})\]
zugleich eine \Sp{rationale} Zahl, d. h. sie ist eine ganze Zahl im gewöhnlichen Sinne. Ferner lässt sich zeigen, dass die \(n+1\) Zahlen
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})\quad(\nu=0,1,\ldots n)\]
nicht sämmtlich den Werth Null haben. Man hat nämlich
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})=\sum_{\lambda=0}^{n}N_{\lambda}g_{\nu}(z_{\lambda}),\]
wo \(N_0\), \(N_1\), \(\ldots\) \(N_n\) sämmtlich \Sp{positive} ganze Zahlen sind; es müsste also, wenn die in Rede stehenden Zahlen alle den Werth Null haben sollten, die Determinante
\[|g_{\nu}(z_{\lambda})|\quad(\lambda,\nu=0,1,\ldots n)\]
gleich Null sein, was nicht der Fall ist.

Es giebt also mindestens \Sp{einen} bestimmten Werth von \(\nu\), für welchen
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})\]
\Sp{eine von Null verschiedene ganze rationale Zahl, und somit}
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})+\varepsilon_{\nu}=a_0^{n}g_{\nu}(0)\sum_{\mu=0}^{p-1}e^{z_{\mu}}=a_0^{n}g_{\nu}(0)\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)\]
\Sp{nicht gleich Null ist.}

\NFolio{WE85b}{1077}Daraus folgt unmittelbar, dass das Product
\[\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)\]
und somit auch jeder einzelne Factor desselben einen von Null verschiedenen Werth hat; w. z. b. w.

Damit ist, dem oben Bemerkten gemäss, dargethan, \Sp{dass die Zahl \(\pi i\) und daher auch \(\pi\) selbst eine transcendente Zahl ist.}

Als ein Corollar zu diesem Satze ergiebt sich, \Sp{dass die »Quadratur des Kreises« eine unlösbare Aufgabe ist, wenn verlangt wird, dass sie durch eine geometrische Construction, bei der nur algebraische Curven und Flächen zur Anwendung kommen, bewerkstelligt werde.} (Vergl. den Schlusssatz des \Go{or-4-s3}{§. 3})

\Head{\SecKey{4-s3}\HeadMark{4-h223}{§. 3. Allgemeinere, auf die Exponentialfunction sich beziehende Sätze}§. 3.\NL Allgemeinere, auf die Exponentialfunction sich beziehende Sätze.}
\SecKey{4-i224}I. Zunächt\Sic{53} ist der folgende Hülfssatz zu beweisen. Es seien gegeben \(k+1\) Reihen von je \(r\) Grössen:
\[\begin{array}{lllll}(1)&A_1',&A_2',&\ldots&A_r'\\(2)&A_1'',&A_2'',&\ldots&A_r''\\\vdots&\hdotsfor{4}\\(k)&A_1^{(k)},&A_2^{(k)},&\ldots&A_r^{(k)}\\(k+1)&x_1,&x_2,&\ldots&x_r,\end{array}\]
wobei angenommen werde, dass in jeder der \(k\) ersten Reihen wenigstens \Sp{eine} Grösse vorkomme, die einen von Null verschiedenen Werth hat, und in der letzten Reihe keine zwei gleiche Grössen sich finden. Man bilde das Product
\[\sum_{\mathfrak{a}=1}^{r}A_{\mathfrak{a}}'e^{x_{\mathfrak{a}}}\cdot\sum_{\mathfrak{b}=1}^{r}A_{\mathfrak{b}}''e^{x_{\mathfrak{b}}}\ldots\sum_{\mathfrak{k}=1}^{r}A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{k}}}\]
und bringe dasselbe, welches mit \(P\) bezeichnet werde, auf die Form\Fn{Es ist nothwendig, dass bei dieser Umformung von \(P\) das Argument der Exponentialgrösse, durch welche das Product aus den Factoren \[e^{x_{\mathfrak{a}}},\ e^{x_{\mathfrak{b}}},\ \ldots\ e^{x_{\mathfrak{k}}}\] dargestellt wird, gleich \(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}\) genommen werde, und nicht etwa, was an sich gestattet wäre, gleich dieser Summe plus einem Vielfachen von \(2\pi i\). Ohne diese Festsetzung würden die im Folgenden einzuführenden Grössen \(C_{\lambda}\) nicht gehörig bestimmt sein.}
\[P=\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots x_{\mathfrak{k}}}\Sic{54}.\quad(\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]

\NFolio{WE85b}{1078}Aus der Gesammtheit der Werthe, welche die aus \(k\) Gliedern bestehende Summe
\[x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}\]
annimmt, wenn man für \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) \(\mathfrak{k}\) alle möglichen Systeme von \(k\) der Reihe \(1\), \(2\), \(\ldots\) \(r\) entnommenen Zahlen setzt, hebe man die \Sp{von einander verschiedenen}, deren Anzahl \(n+1\) sein möge, heraus; bezeichnet man dieselben mit \(z_0\), \(z_1\), \(\ldots\) \(z_n\), so ergiebt sich
\[P=\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}},\]
wo für jeden bestimmten Werth von \(\lambda\)
\[C_{\lambda}=\sum'_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}\]
ist, unter der Bedingung, dass die Summation sich über diejenigen Werthsysteme \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) \(\mathfrak{k}\), für welche \(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}=z_{\lambda}\) ist, erstrecke. Es ist nun zu beweisen, \Sp{dass unter den so definirten Grössen \(C_{\lambda}\) mindestens eine sich findet, die nicht gleich Null ist.}

Die Grössen \(x_1\), \(\ldots\) \(x_r\) können sowohl complexe als reelle Werthe haben. Man betrachte eine complexe Grösse \(t+t'i\) (wo \(t\), \(t'\) reelle Grössen bezeichnen) als \Sp{positiv}, wenn \(t>0\) oder auch \(t=0\), \(t'>0\), dagegen als \Sp{negativ}, wenn \(t<0\) oder auch \(t=0\), \(t'<0\) ist; dann darf man, da das Product \(P\) seinen Werth nicht ändert, wenn in dem gegebenen Grössensysteme irgend zwei Colonnen unter einander vertauscht werden, voraussetzen, es seien die Grössen \(x_1\), \(x_2\), \(\ldots\) \(x_r\) so geordnet, dass die Differenzen
\[x_1-x_2,\ x_2-x_3,\ \ldots\ x_{r-1}-x_r\]
sämmtlich \Sp{positive} Grössen sind.

Dies vorausgesetzt, nehme man aus jeder der obigen Reihen (1), (2), \(\ldots\) (\(k\)) die erste Grösse, welche nicht den Werth Null hat, heraus; diese sei \(A_{\alpha}'\) in der ersten Reihe, \(A_{\beta}''\) in der zweiten, \(\ldots\), \(A_{\varkappa}^{(k)}\) in der \(k\)ten, so ist
\[A_{\alpha}'A_{\beta}''\ldots A_{\varkappa}^{(k)}e^{x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa}}\]
eines der Glieder, aus denen \(P\) zusammengesetzt wird. Irgend ein anderes Glied, dessen Coefficient nicht den Werth Null hat, sei
\[A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}},\]
so ist
\[\mathfrak{a}\geqq\alpha,\ \mathfrak{b}\geqq\beta,\ \ldots\ \mathfrak{k}\geqq\varkappa,\]
und es giebt unter den Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) \(\mathfrak{k}\) mindestens \Sp{eine}, welche grösser ist, als die entsprechende der Zahlen \(\alpha\), \(\beta\), \(\ldots\) \(\varkappa\). Folglich ist \NFolio{WE85b}{1079}\((x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}})-(x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa})=(x_{\mathfrak{a}}-x_{\alpha})+(x_{\mathfrak{b}}-x_{\beta})+\ldots+(x_{\mathfrak{k}}-x_{\varkappa})\) eine \Sp{positive\Sic{55}} Grösse und somit \((x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}})\) nicht gleich \((x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa})\). Es findet sich also unter den Gliedern
\[A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}}\]
keines, in welchem das Argument der Exponentialgrösse denselben Werth hätte, wie in dem Gliede
\[A_{\alpha}'A_{\beta}''\ldots A_{\varkappa}^{(k)}e^{x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa}};\]
\Sp{der Coefficient des letzteren ist also eine der Grössen \(C_{\lambda}\), unter denen sich hiernach unter allen Umständen eine findet, welche nicht gleich Null ist.}\Fn{Dass man in der Reihe der Grösse\Sic{56} \(C_0\), \(C_1\), \(\ldots\) \(C_n\) eine, die nicht gleich Null ist, ohne Weiteres auf die angegebene Weise ermitteln könne, wenn man die Grössen \(x_1\), \(\ldots\) \(x_r\) so auf einander folgen lässt, dass die Differenzen \(x_1-x_2\), \(x_2-x_3\), \(\ldots\) \(x_{n-1}-x_n\Sic{57}\) sämmtlich positive Werthe (in dem festgesetzten Sinne) erhalten, ist eine Bemerkung, die ich Hrn. \Name{Dedekind} verdanke.}

\SecKey{4-i228}II. Nunmehr seien, wie in \Go{or-4-s2}{§. 2}, \(x_1\), \(x_2\), \(\ldots\) \(x_r\) die Wurzeln einer Gleichung \(r\)ten Grades
\[x^{r}+c_1x^{r-1}+\ldots+c_r=0,\]
deren Coefficienten sämmtlich gegebene rationale Zahlen sind, und deren Discriminante einen von Null verschiedenen Werth hat. Ferner seien \(N_1\), \(N_2\), \(\ldots\) \(N_r\) gegebene \Sp{ganze} Zahlen, unter denen wenigstens \Sp{eine} nicht gleich Null ist. Dann lässt sich beweisen, \Sp{dass die Summe}
\[\sum_{\varrho=1}^{r}N_{\varrho}e^{x_{\varrho}}\]
\Sp{niemals den Werth Null hat.}

Man bezeichne die Grössen, welche aus der vorstehenden Summe dadurch hervorgehen, dass man in derselben die Grössen \(x_1\), \(\ldots\) \(x_r\) auf jede mögliche Weise permutirt, mit
\[X', X'', \ldots X^{(k)},\]
wo \(k=r!\) ist, so hat, wenn \(\mathfrak{n}\) irgend eine der Zahlen \(1\), \(2\), \(\ldots\) \(k\) bedeutet, \(X^{(\mathfrak{n})}\) die Form
\[X^{(\mathfrak{n})}=\sum_{\varrho=1}^{r}N_{\varrho}^{(\mathfrak{n})}e^{x_{\varrho}},\]
wo die Reihe der Zahlen \(N_1^{(\mathfrak{n})}\), \(N_2^{(\mathfrak{n})}\), \(\ldots\) \(N_r^{(\mathfrak{n})}\) aus der Reihe \(N_1\), \(N_2\), \(\ldots\) \(N_r\) durch eine bestimmte Permutation der Glieder der letzteren hervorgeht. Setzt man dann
\[P=\prod_{n=1}^{k}\Sic{58}X^{(\mathfrak{n})},\] \NFolio{WE85b}{1080}so ist
\[P=\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}},\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,2,\ldots r)\tag{1}\]
woraus sich, wenn man die \Sp{von einander verschiedenen} Werthe der Grössen
\[x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}},\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
wie in \Go{or-4-i224}{(I.)}, mit \(z_0\), \(z_1\), \(\ldots\) \(z_n\) bezeichnet,
\[P=\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}}\tag{2}\]
ergiebt, wo jetzt die Grössen \(C_{\lambda}\) sämmtlich \Sp{ganze} Zahlen sind, von denen, dem in \Go{or-4-i224}{(I.)} Bewiesenen gemäss, wenigstens \Sp{eine} nicht gleich Null ist.

Mittels der gegebenen Gleichung, deren Wurzeln \(x_1\), \(x_2\), \(\ldots\) \(x_r\) sind, kann man nun eine Gleichung \((n+1)\)ten Grades mit lauter ganzzahligen Coefficienten herstellen, deren Wurzeln die Grössen \(z_0\), \(z_1\), \(\ldots\) \(z_n\) sind. Bildet man nämlich, unter \(z\), \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) von einander unabhängige Veränderliche verstehend, aus den durch die Formel
\[z-(\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}})\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
repräsentirten Grössen ein Product, so ist dasselbe eine ganze Function von \(z\), \(\xi_1\), \(\ldots\) \(\xi_r\) mit lauter ganzzahligen Coefficienten, und zugleich eine symmetrische Function von \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\), verwandelt sich also, wenn man \(\xi_1=x_1\), \(\xi_2=x_2\), \(\ldots\) \(\xi_r=x_r\) setzt, in eine ganze Function von \(z\) mit lauter rationalen Zahlcoefficienten, welche für \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\), und zwar \Sp{nur} für diese Werthe von \(z\), verschwindet. Dividirt man dann diese Function durch den grössten Theiler, den sie mit ihrer ersten Ableitung gemein hat, so ist der Quotient eine ganze Function \((n+1)\)ten Grades, aus der man, indem man sie mit einer passenden ganzen Zahl multiplicirt, eine ganze Function
\[f(z)=a_0z^{n+1}+a_1z^{n}+\ldots+a_{n+1}\tag{3}\]
erhält, welche lauter ganzzahlige Coefficienten hat und für \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\) verschwindet.

Aus dieser Function \(f(z)\) kann man nun, nach Annahme einer beliebig kleinen positiven Grösse \(\delta\), ein System von \((n+1)\) ganzen Functionen
\[g_0(z), g_1(z), \ldots g_n(z)\]
von der im Schlusssatze \Go{or-4-i205}{(VI.)} des \Go{or-4-s1}{§. 1} angegebenen Beschaffenheit ableiten, so dass, wenn
\[g_{\nu}(z_0)e^{z_{\lambda}}-g_{\nu}(z_{\lambda})e^{z_0}=\varepsilon_{\lambda,\nu}\delta\quad \left(\begin{matrix}\lambda=0,1,\ldots n\\ \nu=0,1,\ldots n\end{matrix}\right)\tag{4}\] \NFolio{WE85b}{1081}gesetzt wird, jede der Grössen \(\varepsilon_{\lambda,\nu}\) ihrem absoluten Betrage nach kleiner als \(1\) ist. Dann ergiebt sich aus dem obigen Ausdrucke der Grösse \(P\)
\[\EqKey{or-eq-231-5}a_0^{n}g_{\nu}(z_0)e^{-z_0}P=\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})+a_0^{n}e^{-z_0}\delta\sum_{\lambda=0}^{n}\varepsilon_{\lambda,\nu}C_{\lambda}.\quad (\nu=0,1\ldots n)\tag{5}\]

Hier ist nun jede der Grössen \(a_0^{n}g_{\nu}(z_{\lambda})\) eine ganze algebraische Zahl; es lässt sich aber zeigen, dass jede der \((n+1)\) Summen
\[\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})\]
eine ganze \Sp{rationale} Zahl, d. h. also eine ganze Zahl im gewöhnlichen Sinne ist.

Versteht man wieder unter \(z\), \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) von einander unabhängige Veränderliche, so ist das Product
\[\sum_{\mathfrak{a}=1}^{r}N_{\mathfrak{a}}'e^{\xi_{\mathfrak{a}}}.\sum_{\mathfrak{b}=1}^{r}N_{\mathfrak{b}}''e^{\xi_{\mathfrak{b}}}\ldots\sum_{\mathfrak{k}=1}^{r}N_{\mathfrak{k}}^{(k)}e^{\xi_{\mathfrak{k}}}\]
und somit auch die Summe
\[\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}e^{\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}}}\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
eine \Sp{symmetrische} Function von \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\). Entwickelt man dieselbe in eine Potenzreihe von \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\), so ist die Summe der Glieder \(\mathfrak{m}\)ter Dimension dieser Reihe, nämlich
\[\frac{1}{\mathfrak{m}!}\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}(\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}})^{\mathfrak{m}},\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
und daher auch, wenn \(g(z)\) eine beliebige ganze Function von \(z\) ist,
\[\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}g(\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}})\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
eine symmetrische ganze rationale Function der Grössen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\). Die letztere erhält also, wenn man (für \(\nu=0\), \(1\), \(\ldots\) \(n\)) \(g(z)=g_{\nu}(z)\) annimmt und \(\xi_1=x_1\), \(\xi_2=x_2\), \(\ldots\) \(\xi_r=x_r\) setzt, einen rationalen Werth, der sich durch Multiplication mit \(a_0^{n}\) in eine ganze Zahl verwandelt. Es ist aber nach dem Obigen, für jeden bestimmten Werth von \(\lambda\)
\[C_{\lambda}=\sum'_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)},\tag{6}\]
wenn die Summation über diejenigen Zahlensysteme, für welche \(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}=z_{\lambda}\) ist, erstreckt wird, und daher
\[\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})=\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}a_0^{n}g_{\nu}(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}),\tag{7}\]
\Sp{also auch \(\sum\limits_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})\) eine ganze rationale Zahl.}

Es lässt sich aber auch zeigen, dass diese Zahl wenigstens für \Sp{einen} Werth von \(\nu\) einen von Null verschiedenen Werth hat. Da \NFolio{WE85b}{1082}nämlich die Grössen \(C_{\lambda}\) (nach \Go{or-4-i224}{I.}) nicht sämmtlich gleich Null sind, so müsste, wenn alle \((n+1)\) Zahlen
\[\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})\quad (\nu=0,1,\ldots n)\]
den Werth Null hätten, die Determinante
\[|g_{\nu}(z_{\lambda})|\quad (\lambda,\nu=0,1,\ldots n)\]
gleich Null sein, was nicht der Fall ist.

Nimmt man also die Grösse \(\delta\) so klein an, dass jede der Grössen
\[a_0^{n}e^{-z_0}\delta\sum_{\lambda=0}^{n}\varepsilon_{\lambda,\nu}C_{\lambda}\quad (\nu=0,1,\ldots n)\]
dem absoluten Betrage nach kleiner als \(1\) ist, so findet sich unter den Grössen auf der Rechten der Gleichungen \Go{or-eq-231-5}{(5)} wenigstens \Sp{eine}, die nicht gleich Null ist; woraus sich unmittelbar ergiebt, dass das Product \(P\), \Sp{und somit auch die Grösse}
\[\sum_{\varrho=1}^{r}N_{\varrho}e^{x_{\varrho}},\]
\Sp{welche ein Factor dieses Productes ist, einen von Null verschiedenen Werth hat}; was zu beweisen war.

Selbstverständlich gilt dieser Satz auch, wenn unter \(N_1\), \(N_2\), \(\ldots\) \(N_r\) \Sp{rationale} Zahlen verstanden werden.

Nimmt man für \(x_1\), \(x_2\), \(\ldots\) \(x_r\) irgend \(r\) von einander verschiedene \Sp{ganze} Zahlen an, so ergiebt sich als ein besonderer Fall des vorstehenden Theorems der von \Name{Hermite} bewiesene Satz, \Sp{dass die Zahl \(e\) keine algebraische Zahl ist.}

Eine naheliegende Verallgemeinerung des Theorems ergiebt sich folgendermaassen:

Sind \(x_1\), \(x_2\), \(\ldots\) \(x_r\) irgend \(r\) gegebene, von einander verschiedene algebraische Zahlen, so lässt sich stets eine algebraische Gleichung --- im Allgemeinen von höherem als dem \(r\)ten Grade --- mit lauter rationalen Zahlcoefficienten und nicht verschwindender Determinante\Sic{59} herstellen, unter deren Wurzeln die gegebenen Grössen \(x_1\), \(x_2\), \(\ldots\) \(x_r\) sich finden. Ist der Grad dieser Gleichung gleich \(r\), so sind \(x_1\), \(x_2\), \(\ldots\) \(x_r\) solche \(r\) Grössen, für welche das bewiesene Theorem unmittelbar gilt. Hat die Gleichung aber ausser \(x_1\), \(x_2\), \(\ldots\) \(x_r\) noch \(l\) andere Wurzeln:
\[x_{r+1}, \ldots x_{r+l},\]
und werden unter \(N_1\), \(N_2\), \(\ldots\) \(N_{r+l}\) rationale Zahlen verstanden, so ist
\[\sum_{\varrho=1}^{r+l}N_{\varrho}e^{x_{\varrho}}\]
nur in dem Falle gleich Null, wo \(N_1\), \(N_2\), \(\ldots\) \(N_{r+l}\) sämmtlich den \NFolio{WE85b}{1083}Werth Null haben. Nimmt man also für jeden Werth von \(\rho\), der grösser als \(r\) ist, \(N_{\varrho}=0\) an, so ergiebt sich:

\Sp{Werden unter \(x_1\), \(x_2\), \(\ldots\) \(x_r\) irgend \(r\) von einander verschiedene algebraische Zahlen, unter \(N_1\), \(N_2\), \(\ldots\) \(N_r\) aber beliebige rationale Zahlen verstanden, so kann die Gleichung}
\[\sum_{\varrho=1}^{r}N_{\varrho}e^{x_{\varrho}}=0\]
\Sp{nur dadurch befriedigt werden, dass man jeder der Zahlen \(N_{\varrho}\) den Werth Null giebt.}

III. Jetzt seien
\[\begin{gathered}X_1, X_2, \ldots X_r\\ x_1, x_2, \ldots x_r\end{gathered}\]
zwei Systeme von je \(r\) gegebenen algebraischen Zahlen, wobei angenommen werde, dass die Grössen \(X_1\), \(X_2\), \(\ldots\) \(X_r\) nicht sämmtlich gleich Null seien, und unter den \(x_1\), \(x_2\), \(\ldots\) \(x_r\) keine zwei gleiche sich finden.

Die Grössen \(X_1\), \(X_2\), \(\ldots\) \(X_r\) lassen sich durch eine Grösse \(\xi\), welche eine der Wurzeln einer bestimmten irreductibelen algebraischen Gleichung mit lauter rationalen Zahlcoefficienten ist, in der Form
\[X_1=G_1(\xi), X_2=G_2(\xi), \ldots X_r=G_r(\xi)\]
ausdrücken, wo \(G_1(\xi)\), \(G_2(\xi)\), \(\ldots\) \(G_r(\xi)\) ganze Funtionen\Sic{60} von \(\xi\), deren Coefficienten sämmtlich rationale Zahlen sind, bedeuten. Bezeichnet man mit \(\xi'\) irgend eine andere Wurzel der genannten Gleichung, so sind die Grössen
\[G_1(\xi'), G_2(\xi'), \ldots G_r(\xi')\]
nicht alle gleich Null, weil der bekannten Eigenschaft einer irreductibelen Gleichung gemäss \(G_{\varrho}(\xi')\) nicht gleich Null sein kann, wenn nicht (für denselben Werth von \(\rho\)) auch \(G_{\varrho}(\xi)=0\) ist. Nun seien \(\xi\), \(\xi'\), \(\ldots\) \(\xi^{(k-1)}\) sämmtliche Wurzeln der in Rede stehenden Gleichung, so bringe man das Product
\[P=\sum_{\mathfrak{a}=1}^{r}G_{\mathfrak{a}}(\xi)e^{x_{\mathfrak{a}}}.\sum_{\mathfrak{b}=1}^{r}G_{\mathfrak{b}}(\xi')e^{x_{\mathfrak{b}}}\ldots\sum_{\mathfrak{k}=1}^{r}G_{\mathfrak{k}}^{(k-1)}\Sic{61}(\xi^{(k-1)})e^{x_{\mathfrak{k}}}\]
auf die in \Go{or-4-i224}{(I.)} beschriebene Weise, indem man für die dort mit
\[A_{\varrho}', A_{\varrho}'', \ldots A_{\varrho}^{(k)}\quad (\rho=1,2,\ldots n\Sic{62})\]
bezeichneten unbestimmten Grössen beziehlich
\[G_{\varrho}(\xi), G_{\varrho}(\xi'), \ldots G_{\varrho}(\xi^{(k-1)})\]
substituirt, auf die Form
\[\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}},\] \NFolio{WE85b}{1084}wo die Grössen \(z_0\), \(z_1\), \(\ldots\) \(z_n\) also von einander verschiedene algebraische Zahlen sind, die \(C_0\), \(C_1\), \(\ldots\) \(C_n\) aber zunächst als symmetrische ganze Functionen von \(\xi\), \(\xi'\), \(\ldots\) \(\xi^{(k-1)}\) mit lauter rationalen Zahlcoefficienten und sodann sämmtlich als \Sp{rationale} Zahlen dargestellt werden können. Da nun \(C_0\), \(C_1\), \(\ldots\) \(C_n\) nicht sämmtlich gleich Null sind, so hat nach dem Schlusssatze von \Go{or-4-i228}{(II.)} die Grösse
\[\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}}\]
unter den in Betreff der Grössen \(X_1\), \(X_2\), \(\ldots\) \(X_r\), \(x_1\), \(x_2\), \(\ldots\) \(x_r\) gemachten Voraussetzungen einen von Null verschiedenen Werth. Dasselbe gilt also auch von dem Producte \(P\) und somit auch von dem Ausdrucke
\[\sum_{\varrho=1}^{r}X_{\varrho}e^{x_{\varrho}}=\sum_{\varrho=1}^{r}G_{\varrho}(\xi)e^{x_{\varrho}},\]
der ein Factor des Productes ist.

Damit ist bewiesen:

»\Sp{Werden unter \(x_1\), \(x_2\), \(\ldots\) \(x_r\) irgend \(r\) von einander verschiedene, unter \(X_1\), \(X_2\), \(\ldots\) \(X_r\) aber beliebige} \textbf{algebraische} \Sp{Zahlen verstanden, so kann die Gleichung}
\[\sum_{\varrho=1}^{r}X_{\varrho}e^{x_{\varrho}}=0\]
\Sp{nur in dem Falle, wo \(X_1\), \(X_2\), \(\ldots\) \(X_r\) sämmtlich den Werth Null haben, bestehen.}«

In diesem von \Name{Lindemann} ohne ausgeführten Beweis aufgestellten allgemeinen Satze finden die von \Name{Hermite} begonnenen Untersuchungen über die Exponentialfunction ihren Abschluss.

IV. Schliesslich mögen noch einige, aus dem vorstehenden Theorem unmittelbar sich ergebende specielle Sätze angeführt werden.

Nimmt man \(r=2\), \(X_1=-1\), \(x_2=0\) an und setzt \(x\) für \(x_1\), \(X\) für \(X_2\), so ergiebt sich, dass die Gleichung \(e^{x}=X\) nicht bestehen kann, wenn \(x\), \(X\) beide algebraische Zahlen sind und zugleich \(x\) einen von Null verschiedenen Werth hat. Daraus folgt:

»Die Exponentialgrösse \(e^{x}\) ist stets eine \Sp{transcendente} Zahl, wenn \(x\) eine von Null verschiedene \Sp{algebraische} Zahl ist.«

»Der natürliche Logarithmus einer algebraischen Zahl \(X\) ist immer eine transcendente Zahl, wenn \(X\) nicht den Werth \(1\) hat.«

Diese beiden, von \Name{Lindemann} besonders hervorgehobenen Sätze scheinen mir zu den schönsten Sätzen der Arithmetik zu gehören.

Nimmt man ferner
\[r=3, X_1=i, X_2=-i, x_2=-x_1, x_3=0\] \NFolio{WE85b}{1085}an und setzt \(\frac{xi}{2}\) für \(x_1\), \(X\) für \(X_3\), so ergiebt sich, dass die Gleichung
\[2\sin\frac{x}{2}=X\]
nicht bestehen kann, wenn \(x\), \(X\) beide algebraische Zahlen sind und \(x\) einen von Null verschiedenen Werth hat. Daraus folgt:

\Sp{Ein Kreisbogen, dessen Sehne, durch den Halbmesser des Kreises gemessen, eine algebraisch ausdrückbare Länge hat, kann nicht durch eine geometrische Construction, bei der nur algebraische Curven und Flächen zur Anwendung kommen, rectificirt werden; eben so wenig ist der zu einem solchen Bogen gehörige Kreissector durch eine derartige Construction quadrirbar.}

Hat nämlich in einem Kreise, dessen Halbmesser als Längeneinheit angenommen wird, ein Bogen die Länge \(x\), seine Sehne also die Länge \(2\sin\frac{x}{2}\) und der zugehörige Kreissector den Inhalt \(\frac{1}{2}x\), so würde, wenn durch eine Construction der angegebenen Art der Bogen rectificirbar oder der Sector quadrirbar wäre, daraus eine algebraische Gleichung zwischen \(x\) und \(2\sin\frac{x}{2}\) sich ergeben. Eine solche Gleichung existirt aber nicht, wenn \(2\sin\frac{x}{2}\), wie angenommen, eine algebraische Zahl ist.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{B0}{Abhandlungen aus der Functionenlehre, 1886}
\UnitStart{B0}{PREFACE}{Vorwort}
\Source{Berlin: Julius Springer, 1886, p.~III}
\PaperTitle{\NFolio{WE86}{III}Vorwort.}
\noindent Von den im vorliegenden Bande vereinigten Abhandlungen sind die vier ersten, welche sich auf die \Sp{Theorie der eindeutigen Functionen einer Veränderlichen} beziehen, in den Jahren 1876, 1880, 1881 geschrieben und aus den Denkschriften und den Monatsberichten der Berliner Akademie ohne wesentliche Veränderungen abgedruckt worden. Die fünfte Abhandlung, welche eine Reihe von \Sp{Sätzen über die eindeutigen Functionen mehrerer Argumente} enthält, von denen ich in meinen Vorlesungen über die \Sp{Abel'schen Transcendenten} Gebrauch mache, habe ich im Jahre 1879 für meine Zuhörer lithographiren lassen, ohne sie in den Buchhandel zu geben. Die darauf folgende, den Monatsberichten aus dem Jahre 1876 entnommene Abhandlung „\Sp{Neuer Beweis eines Hauptsatzes der Theorie der periodischen Functionen von mehreren Veränderlichen}“ hat beim Neudrucke verschiedene redactionelle Aenderungen erfahren. Die letzte Abhandlung endlich „\Sp{Über die Theorie der analytischen Facultäten}“, welche ich aus dem in der Einleitung angegebenen Grunde aufgenommen habe, ist im Ganzen so geblieben, wie sie (im Jahre 1854) in dem 51. Bande des \Sp{Crelle}'schen Journals erschienen; ich überzeugte mich aber während des Druckes von der Nothwendigkeit, an vielen Stellen, namentlich in der Einleitung und in den \Go{or-B7-s7}{§§ 7}, \Go{or-B7-s8}{8} Berichtigungen und Verbesserungen anzubringen. Eine gänzliche Umgestaltung der Arbeit mit den gegenwärtig von der Functionenlehre dargebotenen Hülfsmitteln vorzunehmen, konnte ich mich nicht entschliessen.

\Right{Weierstrass.}
\selectlanguage{german}\frenchspacing
\UnitStart{B1}{No. 5.1}{5.1. Eindeutige analytische Functionen (1876)}
\Source{Berlin: Julius Springer, 1886, pp.~1--52}
\PaperTitle{\NFolio{WE86}{1}Zur Theorie der eindeutigen analytischen Functionen.}
\Head{\SecKey{B1-s1}\HeadMark{B1-h256}{1. Einleitung}1. Einleitung.}
\noindent Unter den eindeutigen analytischen Functionen \Sp{einer} Veränderlichen zeichnen sich die \Sp{rationalen} durch eine charakteristische Eigenthümlichkeit aus, die zunächst festgestellt werden soll.

Ich will von einer eindeutigen analytischen Function \(f(x)\) der complexen Veränderlichen \(x\) sagen, sie verhalte sich \Sp{regulär} in der Umgebung einer bestimmten Stelle \((x=a)\), wenn sie innerhalb eines gewissen Bezirks, dessen Mittelpunkt \(a\) ist, überall einen endlichen und mit \(x\) stetig sich ändernden Werth hat. Nach einem bekannten Satze existirt dann eine Potenzreihe \(\mathfrak{P}(x\,|\,a)\), welche innerhalb des genannten Bezirks die Function darstellt. Dies gilt auch, wenn \(a=\infty\) ist, indem unter \(\mathfrak{P}(x\,|\,\infty)\) eine Potenzreihe von \(\frac{1}{x}\) zu verstehen ist.\Fn{Ich bediene mich zur Bezeichnung einer Reihe von der Form \[\sum_{\nu} A_{\nu}x^{\nu} \quad (\nu=0, 1, 2, \ldots \infty)\] in Fällen, wo es auf die Werthe der von \(x\) unabhängigen Coëfficienten \(A_0\), \(A_1\), \(A_2\), \(\ldots\) nicht ankommt, des Zeichens \(\mathfrak{P}(x)\), auszusprechen „Potenzreihe von \(x\).“ Ist ferner \(a\) ein bestimmter Werth von \(x\), so schreibe ich \(\mathfrak{P}(x\,|\,a)\) für \(\mathfrak{P}(x-a)\), um hervorzuheben, dass \(a\) der Mittelpunkt des Convergenzbezirks der Reihe ist. Diese Bezeichnungsweise behalte ich auch bei, wenn \(a=\infty\) ist, indem ich in diesem Falle der Formel \[x-\infty\] die Bedeutung \(\frac{1}{x}\) gebe.}

Die Gesammtheit der Stellen, an denen \(f(x)\) diese beiden Eigenschaften besitzt, nenne ich den \Sp{Stetigkeitsbereich} der Function.

Dieser Bereich ist --- wenn man von dem Fall absieht, wo \(f(x)\) sich auf eine Constante reducirt --- stets ein begrenzter, wie sich folgendermassen beweisen lässt.

\NFolio{WE86}{2}Es sei \(a\) irgend eine im Endlichen liegende Stelle und \(r\) der Radius des Convergenzbezirkes der Reihe \(\mathfrak{P}(x\,|\,a)\), welche die Function \(f(x)\) in einer gewissen Umgebung von \(a\) darstellt.

Hat \(r\) einen endlichen Werth, so giebt es unter denjenigen Werthen von \(x\), für welche \(|x-a|\geqq r\) ist\Fn{Ich bezeichne den absoluten Betrag einer complexen Grösse \(x\) mit \(|x|\).}, mindestens \Sp{einen} \((x')\), der dem in Rede stehenden Bereich nicht angehört. Dann ist entweder \(x'\) selbst eine Grenzstelle des Bereichs, oder es findet sich eine solche in der Strecke \((x'\ldots a)\) zwischen \(x'\) und \(a\).

Ist dagegen \(r=\infty\), so giebt es unendlich grosse Werthe von \(x\), denen auch unendlich grosse Werthe von \(f(x)\) entsprechen; in diesem Falle ist also die Stelle \((x=\infty)\) --- und zwar diese allein --- vom Stetigkeitsbereich der betrachteten Function ausgeschlossen und bildet die Begrenzung desselben.

Hiermit ist festgestellt, dass für jede Function \(f(x)\) im Gebiete der Veränderlichen \(x\) nothwendig \Sp{singuläre} Stellen, wie ich sie nennen will, existiren, welche Grenzstellen des Stetigkeitsbereichs der Function sind, ohne diesem selbst anzugehören. (Das Letztere ergiebt sich unmittelbar aus der Definition des Stetigkeitsbereichs.)

Ist \(a'\) irgend eine solche singuläre Stelle, so giebt es innerhalb eines beliebigen Bezirks, dessen Mittelpunkt \(a'\) ist, unendlich viele Stellen, die dem Stetigkeitsbereich von \(f(x)\) angehören. Möglicherweise gilt dies, wenn der Radius des Bezirks hinlänglich klein angenommen wird, von \Sp{allen} Stellen des letzteren, und dann kann es vorkommen, dass sich \(f(x)\) durch Multiplication mit einer ganzen Potenz von \(x-a'\) in eine in der Umgebung von \(a'\) regulär sich verhaltende Function verwandeln lässt. Jenachdem dies der Fall ist oder nicht, nenne ich \(a'\) in Beziehung auf die Function \(f(x)\) eine \Sp{ausserwesentliche} oder eine \Sp{wesentliche} singuläre Stelle.

Hierzu ist noch Folgendes zu bemerken. Eine Function \(f(x)\) kann so beschaffen sein, dass es im Gebiete von \(x\) Stellen giebt, die weder dem Stetigkeitsbereiche der Function \((A)\) angehören, noch Grenzstellen desselben sind. An diesen Stellen, deren Gesammtheit mit \(A''\) bezeichnet werden möge, ist dann die Function nicht definirt. Es ist aber \(A''\) ein Bereich von derselben Beschaffenheit wie \(A\); nimmt man in demselben eine Stelle \(a''\) beliebig an, so liegen auch alle einer gewissen Umgebung von \(a''\) angehörigen Stellen in \(A''\). Daraus folgt, dass der Bereich \(A''\) ein begrenzter ist, seine Grenzstellen aber nicht zu ihm gehören, \NFolio{WE86}{3}also, da sie auch nicht in \(A\) liegen, nothwendig mit Grenzstellen des letzteren Bereichs zusammenfallen, und zwar mit solchen, die wesentliche singuläre Stellen für die betrachtete Function sind. Nun liegt aber in jeder Strecke, die einen Punkt von \(A''\) mit einem Punkte von \(A\) verbindet, mindestens eine Grenzstelle des Bereichs \(A''\); es hat also die Function \(f(x)\) in dem angenommenen Falle \Sp{unendlich viele wesentliche singuläre Stellen}.

Nach diesen Auseinandersetzungen lässt sich nun die Klasse der rationalen Functionen \Sp{einer} Veränderlichen \((x)\) definiren als die \Sp{Gesammtheit derjenigen eindeutigen Functionen von \(x\), für die es im Gebiete dieser Grösse nur ausserwesentliche singuläre Stellen giebt}.

Ist nämlich erstens \(f(x)\) eine rationale Function --- im gewöhnlichen Sinne --- und \(a\) irgend ein bestimmter Werth von \(x\), so kann man \(f(x)\) zunächst als Quotienten zweier ganzen Functionen von \((x-a)\), die für \(x=a\) nicht beide gleich Null sind, darstellen und sodann, wenn von den nicht verschwindenden Gliedern des Divisors das niedrigste von der \(m\)ten Ordnung ist, bei hinlänglich kleinen Werthen von \((x-a)\)
\[(x-a)^{m}f(x)\]
in eine Reihe \(\mathfrak{P}(x\,|\,a)\) entwickeln; d. h. es existiren für die Function \(f(x)\) nur ausserwesentliche singuläre Stellen.

Angenommen zweitens, es sei \(f(x)\) eine irgendwie definirte eindeutige Function, von der sich feststellen lässt, dass für sie wesentliche singuläre Stellen im ganzen Gebiete von \(x\) nicht existiren, so dass in der Umgebung jeder beliebig angenommenen Stelle \(a\) die Function in der Form
\[(x-a)^{-m}\mathfrak{P}(x\,|\,a)\]
darstellbar ist, wo \(m\) eine ganze, nicht negative Zahl bedeutet. Nimmt man zunächst \(a=\infty\), so giebt es nach dem Obigen im Innern des Convergenzbezirkes der Reihe \(\mathfrak{P}(x\,|\,a)\), jenachdem \(m\mathrel{\overset{=}{>}}0\) ist, entweder gar keine singuläre Stelle, oder nur die \Sp{eine} \(\infty\). Sämmtliche singuläre Stellen --- ausser \(\infty\) --- sind also in einem ganz im Endlichen liegenden Bereiche zu suchen. In demselben kann es aber nur eine \Sp{endliche} Anzahl solcher Stellen geben. Existiren nämlich für irgend eine eindeutige Function im Innern eines begrenzten Bereichs unendlich viele ausserwesentliche singuläre Stellen, so giebt es im Innern oder an der Grenze des Bereichs wenigstens \Sp{eine} Stelle, welche sich dadurch \NFolio{WE86}{4}auszeichnet, dass in jeder Umgebung derselben von ihr verschiedene singuläre Stellen vorhanden sind, und die deshalb nothwendig eine \Sp{wesentliche} singuläre Stelle für die Function ist. Es ergiebt sich also aus der angenommenen Beschaffenheit der betrachteten Function \(f(x)\) mit Nothwendigkeit, dass es für sie nur eine endliche Anzahl singulärer Stellen geben kann.

Es ist nun zunächst der Fall möglich, dass \(f(x)\) in der Umgebung jeder im Endlichen liegenden Stelle sich regulär verhält, also durch eine für jeden endlichen Werth von \(x\) convergirende Reihe von der Form
\[A_0+A_1x+A_2x^2+\cdots\]
dargestellt werden kann. Dann hat die Function nur die \Sp{eine} singuläre Stelle \(\infty\), und da diese der Voraussetzung nach eine ausserwesentliche ist, so muss sich eine ganze, nicht negative Zahl \(m\) so bestimmen lassen, dass
\[\left(\frac{1}{x}\right)^{m+1}f(x)\]
für jeden unendlich grossen Werth von \(x\) unendlich klein ist. Dies aber ist nach einem bekannten Satze nur möglich, wenn in der vorstehenden Reihe jeder Coefficient, dessen Index grösser als \(m\) ist, verschwindet. Es ist also in dem betrachteten Falle \(f(x)\) eine \Sp{ganze rationale} Function.

In dem Falle ferner, dass \(f(x)\) im Endlichen singuläre Stellen besitzt, mögen dieselben mit
\[a_1, \ldots a_r\]
bezeichnet werden, und es sei \(m_k\) die kleinste ganze Zahl, durch welche bewirkt werden kann, dass die Function
\[(x-a_k)^{m_k}f(x)\]
in der Umgebung der Stelle \(a_k\) sich regulär verhält. Dann ist
\[(x-a_1)^{m_1}\ldots(x-a_r)^{m_r}f(x)\]
eine Function, welche in der Umgebung jeder im Endlichen liegenden Stelle sich regulär verhält, woraus nach dem Bewiesenen folgt, dass \(f(x)\) in der Form
\[\frac{G(x)}{(x-a_1)^{m_1}\ldots(x-a_r)^{m_r}}\] \NFolio{WE86}{5}dargestellt werden kann, wo \(G(x)\) eine ganze rationale Function von \(x\) bedeutet.

Hiermit ist bewiesen, dass durch die gegebene Definition wirklich die charakteristische Eigenthümlichkeit der rationalen Functionen einer Veränderlichen ausgesprochen wird.

Durch die vorstehenden Erörterungen ist aber auch für die Untersuchung und Classification der \Sp{transcendenten} eindeutigen Functionen \Sp{eines} Arguments ein Fingerzeig gegeben.

Werden dem Stetigkeitsbereich einer Function diejenigen von seinen Grenzstellen, welche \Sp{ausserwesentliche} singuläre Stellen für die Function sind, hinzugefügt, so entsteht ein Bereich \(A'\), von welchem man, dem soeben Festgestellten gemäss, sagen kann, dass in ihm \(f(x)\) überall wie eine rationale Function sich verhalte. Dieser Bereich ist ein unbegrenzter oder ein begrenzter, je nachdem \(f(x)\) eine \Sp{rationale} oder eine \Sp{transcendente} Function ist, und wird im letztern Falle seine Begrenzung von den \Sp{wesentlichen} singulären Stellen der Function gebildet, deren Anzahl endlich oder auch unendlich gross sein kann.

Betrachtet man nun als \Sp{einer} Klasse angehörend alle Functionen \(f(x)\), für welche der definirte Bereich \(A'\) ein und derselbe ist, so bildet nach dem Vorhergehenden die Gesammtheit der rationalen Functionen von \(x\) \Sp{eine} solche Klasse. Dagegen existiren unzählige Klassen von transcendenten Functionen \(f(x)\); um für die Eintheilung derselben in Gattungen ein sachgemässes Princip zu gewinnen, wird man zu untersuchen haben, welche wesentliche Verschiedenheiten in der Begrenzungsweise eines Bereichs \(A'\), der für eine Klasse eindeutiger Functionen von \(x\) die angegebene Bedeutung hat, möglich sind. Aber auch ohne auf diese Untersuchung näher einzugehen, wird man in den eindeutigen Functionen mit einer \Sp{endlichen} Anzahl wesentlicher singulärer Stellen die den rationalen Functionen am nächsten stehenden erkennen, und als \Sp{einer} Gattung angehörend alle diejenigen betrachten, für welche die Zahl solcher Stellen dieselbe ist.

Man überzeugt sich leicht, dass es Functionen dieser Art mit \Sp{beliebig vielen}, und zwar \Sp{vorgeschriebenen} wesentlichen singulären Stellen wirklich giebt.

Wie oben bemerkt worden, wird durch jede unendliche Reihe
\[A_0+A_1x+A_2x^2+\cdots,\]
deren Coëfficienten gegebene Constanten und so beschaffen sind, dass die Reihe für alle endlichen Werthe der Veränderlichen \(x\) convergirt, eine \NFolio{WE86}{6}Function mit der \Sp{einen} wesentlichen singulären Stelle \(\infty\) dargestellt. Dasselbe gilt, wie in ganz ähnlicher Weise gezeigt werden kann, wenn \(G_1(x)\), \(G_2(x)\) zwei solche Functionen sind --- wobei jedoch eine von ihnen auch eine ganze rationale sein darf --- für den Quotienten
\[\frac{G_1(x)}{G_2(x)}\]
in jedem Falle, wo derselbe nicht auf eine rationale Function reducirt werden kann.

Dies vorausgesetzt seien nun
\[G_1(x_1), G_2(x_1), \ldots G_{2n-1}(x_n), G_{2n}(x_n)\]
irgend \(n\) Paare solcher Functionen, \(x_1\), \(\ldots\) \(x_n\) aber lineare Functionen von \(x\), welche an \(n\) verschiedenen, im Übrigen willkürlich anzunehmenden Stellen
\[c_1, \ldots c_n\]
unendlich gross werden; dann ist
\[f(x)=\prod_{\nu=1}^{n}\frac{G_{2\nu-1}(x_\nu)}{G_{2\nu}(x_\nu)}\]
eine eindeutige Function von \(x\), für welche
\[c_1, \ldots c_n\]
wesentliche singuläre Stellen sind, während sie in der Umgebung jeder andern Stelle sich wie eine rationale Function verhält.

Zusammengesetztere Ausdrücke solcher Functionen kann man bilden, indem man in einer beständig convergirenden unendlichen Reihe von der Form
\[\begin{gathered}\sum\left\{A_{\nu_1, \nu_2, \ldots \nu_n}x_1^{\nu_1}x_2^{\nu_2}\ldots x_n^{\nu_n}\right\}, \\ (\nu_1=0\ldots\infty, \nu_2=0\ldots\infty, \ldots \nu_n=0\ldots\infty)\end{gathered}\]
oder auch in dem Quotienten zweier solcher Reihen für \(x_1\), \(x_2\), \(\ldots\) \(x_n\) beliebige rationale Functionen der Veränderlichen \(x\) substituirt: die so \NFolio{WE86}{7}gebildete Function von \(x\) hat dann keine anderen wesentlichen singulären Stellen als diejenigen, an denen eine der Grössen \(x_1\), \(\ldots\) \(x_n\) unendlich wird.

Nun ist im Vorhergehenden gezeigt worden, dass man von einer Function \(f(x)\) nur zu wissen braucht, sie sei eine eindeutige Function \Sp{ohne} eine wesentliche singuläre Stelle, um sicher zu sein, dass sie als Quotient zweier ganzen rationalen Functionen von \(x\) (von denen sich eine auch auf eine Constante reduciren kann) darstellbar ist; mit anderen Worten, es ist nachgewiesen worden, dass durch die beiden angenommenen Eigenschaften der Function auch die Art der arithmetischen Abhängigkeit ihres Werthes von dem Werthe der unabhängigen Veränderlichen bedingt und bestimmt ist. Dadurch ist die Frage nahe gelegt, ob für die eindeutigen Functionen mit einer endlichen Anzahl wesentlicher singulärer Stellen etwas Ähnliches gelte --- \Sp{ob es möglich sei, arithmetische, aus der Veränderlichen \(x\) und aus unbestimmten Constanten zusammengesetzte Ausdrücke zu bilden, welche sämmtliche Functionen einer bestimmten Klasse --- und nur diese --- darstellen.}

In der vorliegenden Arbeit findet diese Frage, in der ein den Elementen der Functionenlehre angehöriges, allgemeines und zugleich wohlbegrenztes Problem ausgesprochen ist, ihre vollständige Erledigung. Das Resultat ist einfacher als die Mannigfaltigkeit der Formen, in denen, wie die gegebenen Beispiele lehren, Functionen der in Rede stehenden Art auftreten können, es erwarten liess.

Unter den Functionen, um welche es sich handelt --- die rationalen jetzt eingeschlossen --- sind die einfachsten diejenigen, für welche es im ganzen Gebiete der unabhängigen Veränderlichen nur \Sp{eine} (wesentliche oder ausserwesentliche) singuläre Stelle giebt. Liegt diese Stelle im Unendlichen, so kann, wie oben bemerkt, eine solche Function stets dargestellt werden durch eine Reihe von der Form
\[A_0+A_1x+A_2x^2+\cdots,\]
in der \(x\) das Argument der Function, die Coëfficienten \(A_0\), \(A_1\), \(A_2\), \(\ldots\) aber von \(x\) unabhängige, bestimmte Grössen bedeuten; so wie anderseits jede Reihe von dieser Form, wenn sie für jeden endlichen Werth von \(x\) convergirt, der Ausdruck einer eindeutigen Function von \(x\) mit der \Sp{einen} singulären Stelle \(\infty\) ist. Eine solche Function will ich eine \Sp{ganze} eindeutige Function von \(x\) nennen --- oder auch bloss, \NFolio{WE86}{8}wo keine Zweideutigkeit dadurch entsteht, ganze Function ---; man hat also zu unterscheiden zwischen \Sp{rationalen} ganzen Functionen, für welche die Stelle \(\infty\) eine ausserwesentliche singuläre ist und die angegebene Reihe aus einer endlichen Anzahl von Gliedern besteht, und \Sp{transcendenten} ganzen Functionen, für welche \(\infty\) eine wesentliche singuläre Stelle ist und die Reihe unendlich viele Glieder hat. Als Functionszeichen für eine unbestimmte, in der in Rede stehenden Form ausgedrückt gedachte Function verwende ich auch im Folgenden den Buchstaben \(G\) und unterscheide, wenn mehrere solche Functionen zu bezeichnen sind, die einzelnen durch hinzugefügte Indices.

Dies vorausgesetzt, ist nun die Beantwortung der gestellten Frage in folgenden Sätzen enthalten.

\SecKey{B1-i284}A. Der allgemeine Ausdruck einer eindeutigen Function von \(x\) mit nur \Sp{einer} (wesentlichen oder ausserwesentlichen) singulären Stelle \((c)\) ist
\[G\left(\frac{1}{x-c}\right),\]
wo der obigen Festsetzung gemäss, wenn \(c=\infty\), \(\frac{1}{x-c}\) durch \(x\) zu ersetzen ist. Die singuläre Stelle ist eine wesentliche oder ausserwesentliche, jenachdem \(G\) eine transcendente oder eine rationale ganze Function von \(\frac{1}{x-c}\) ist.

\SecKey{B1-i285}B. Der allgemeine Ausdruck einer eindeutigen Function von \(x\) mit \(n\) (wesentlichen oder ausserwesentlichen) singulären Stellen \((c_1, \ldots c_n)\) kann in mannigfaltiger Weise aus \(n\) Functionen mit je \Sp{einer} singulären Stelle zusammengesetzt, am einfachsten aber in den nachstehenden Formen aufgestellt werden:
\[\text{1)}\quad \sum_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right); \qquad \text{2)}\quad \prod_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right).R^*(x),\]
wo \(R^*(x)\) eine \Sp{rationale} Function bedeutet, welche nur an den wesentlichen singulären Stellen der darzustellenden Function Null und unendlich gross wird.

\SecKey{B1-i286}C. Jede eindeutige Function von \(x\), welche \(n\) \Sp{wesentliche} singuläre Stellen \((c_1, \ldots c_n)\) und ausser diesen noch beliebig viele \NFolio{WE86}{9}(auch unendlich viele) ausserwesentliche hat, kann in jeder der beiden nachstehenden Formen:
\[\begin{aligned} &\text{1)}\quad \frac{\sum\limits_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)}{\sum\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_\nu}\right)}, \\ &\text{2)}\quad \frac{\prod\limits_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)}{\prod\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_\nu}\right)}.R^*(x) \end{aligned}\]
ausgedrückt werden, und zwar dergestalt, dass Zähler und Nenner für keinen Werth von \(x\) beide verschwinden.

Umgekehrt stellt jeder dieser Ausdrücke, wenn die Functionen \(G_1\), \(\ldots\) \(G_{2n}\) willkürlich angenommen werden, eine eindeutige Function von \(x\) dar, welche im Allgemeinen \(n\), in speciellen Fällen auch weniger als \(n\) wesentliche singuläre Stellen hat, während die Anzahl der ausserwesentlichen singulären Stellen, an denen die Function unendlich wird, unbeschränkt ist.

Von diesen Sätzen war bisher nur der unter \Go{or-B1-i284}{(A)} angeführte bekannt, und der unter \Go{or-B1-i285}{(B, 1)} aufgestellte aus bekannten Sätzen leicht abzuleiten. Die übrigen aufzufinden war nicht schwer, nachdem einmal die Aufgabe, um die es sich handelt, gehörig präcisirt war. Um sie allgemein beweisen zu können, hatte ich jedoch, wie sich alsbald ergab, zuvor eine in der Theorie der transcendenten ganzen Functionen bestehende, sogleich anzugebende Lücke auszufüllen, was mir erst nach manchen vergeblichen Versuchen vor nicht langer Zeit in befriedigender Weise gelungen ist.

Für jede eindeutige Function \(f(x)\) gilt, dass in einem Theile des Gebiets von \(x\), der weder im Innern noch an der Grenze eine wesentliche singuläre Stelle enthält, Werthe, für die \(f(x)=\infty\), und ebenso Werthe, für die \(f(x)=0\) ist, stets nur in endlicher Anzahl vorhanden sind. Das Erstere ergiebt sich unmittelbar aus dem oben (S. 3) Bemerkten, und das Letztere ebenfalls, wenn man beachtet, dass die Function
\[\frac{1}{f(x)}\]
dieselben wesentlichen singulären Stellen hat wie \(f(x)\) selbst.

\NFolio{WE86}{10}Ist insbesondere \(f(x)\) eine ganze eindeutige Function, so giebt es also unter den Werthen von \(x\), deren absoluter Betrag eine willkürlich angenommene Grenze nicht übersteigt, stets nur eine endliche Anzahl solcher, für die \(f(x)\) gleich Null ist. Dies gilt auch noch, wenn in Übereinstimmung mit dem bei ganzen rationalen Functionen Gebräuchlichen festgesetzt wird, dass bei Bestimmung der in Rede stehenden Zahl jeder Werth, für welchen ausser der Function \(f(x)\) selbst auch die \((\mu-1)\) ersten Ableitungen derselben verschwinden, die \(\mu\)te aber nicht, als ein \(\mu\)-mal zu zählender betrachtet werden soll.

Hieraus folgt, dass es stets möglich ist, aus denjenigen Werthen von \(x\), für die eine bestimmte eindeutige ganze Function dieser Grösse verschwindet, eine Reihe
\[a_1, a_2, a_3, \ldots\]
zu bilden, welche jeden Werth so oft enthält, als er nach der gemachten Festsetzung zu zählen ist, und zugleich, falls die Anzahl ihrer Glieder unendlich gross ist, der Bedingung
\[\operatorname*{Lim.}_{n=\infty}|a_n|=\infty\]
genügt. Die so gebildete Reihe \((a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \ldots)\) möge die Reihe der „Null-Stellen“ der betreffenden Function heissen.

Dies festgestellt, ergeben sich nun zwei Fragen:

1) In wie weit ist eine Function \(G(x)\) durch die Reihe ihrer Null-Stellen bestimmt?

2) Existirt, wenn eine unendliche Reihe bestimmter Grössen \(a_1\), \(a_2\), \(a_3\), \(\ldots\), die der Bedingung \(\operatorname*{Lim.}\limits_{n=\infty}|a_n|=\infty\) genügt, gegeben ist, stets eine Function \(G(x)\), für welche diese Reihe in dem festgestellten Sinne die Reihe der Null-Stellen bildet?

Die erste Frage beantwortet sich leicht. Es giebt unendlich viele ganze Functionen, welche dieselben Null-Stellen haben wie eine gegebene \(G(x)\); sie sind sämmtlich enthalten in dem Ausdruck
\[G(x)e^{\overline{G}(x)},\]
wo unter \(\overline{G}(x)\) eine willkürlich anzunehmende ganze Function zu verstehen ist.

Was dagegen die zweite, bis jetzt unerledigt gebliebene Frage angeht, so werde ich im folgenden Paragraphen nachweisen, \Sp{dass dieselbe unbedingt zu bejahen ist.}

\NFolio{WE86}{11}Mit Hülfe des so gewonnenen fundamentalen Satzes lassen sich dann von den im Vorstehenden unter (A, B, C) aufgestellten Theoremen zunächst diejenigen leicht beweisen, welche auf Functionen mit \Sp{einer} wesentlichen singulären Stelle sich beziehen.

Sodann wird der nachstehende Hülfssatz eingeschaltet:

Es sei
\[\varphi(x)=k_0+\frac{k_1}{x-c_1}+\cdots+\frac{k_n}{x-c_n},\]
wo die \((c, k)\) Constanten bedeuten, welche nur der Beschränkung unterworfen sind, dass von den Grössen \(k_1\), \(\ldots\) \(k_n\) keine gleich Null, und von den Grössen \(c_1\), \(\ldots\) \(c_n\) nicht zwei einander gleich sein sollen. Ferner seien \(F_0(y)\), \(F_1(y)\), \(\ldots\) \(F_{n-1}(y)\) eindeutige Functionen der Veränderlichen \(y\) mit der einen wesentlichen singulären Stelle \(\infty\). Alsdann stellt nicht nur der Ausdruck
\[\sum_{\nu=0}^{n-1}F_\nu(y)\cdot\left(\frac{1}{x-c}\right)^{\nu},\]
wo \(c\) eine beliebige der Grössen \(c_1\), \(\ldots\) \(c_n\) bedeutet, wenn man in demselben
\[y=\varphi(x)\]
setzt, stets eine eindeutige Function mit den wesentlichen singulären Stellen \(c_1\), \(\ldots\) \(c_n\) dar, sondern es lassen sich auch für \Sp{jede} gegebene Function \(f(x)\) dieser Art die Functionen \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) so bestimmen, dass
\[f(x)=\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))\cdot\left(\frac{1}{x-c}\right)^{\nu}\]
ist. Dabei werden \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) sämmtlich \Sp{ganze} Functionen von \(y\), wenn die Function \(f(x)\) keine ausserwesentliche singuläre Stelle hat.

Dieser Satz dient zur Begründung des unter \Go{or-B1-i285}{(B, 1)} gegebenen Ausdrucks einer Function mit \(n\) (wesentlichen oder ausserwesentlichen) singulären Stellen.

Eine solche Function kann so beschaffen sein, dass sie an keiner Stelle, welche von den Stellen \(c_1\), \(\ldots\) \(c_n\) verschieden ist, verschwindet; in diesem Falle ergiebt sich für sie der Ausdruck
\[R^*(x)\prod_{\nu=1}^{n}e^{\overline{G}_\nu\left(\frac{1}{x-c_\nu}\right)}.\]

\NFolio{WE86}{12}Ist nun \(f(x)\) eine beliebige eindeutige Function mit den \(n\) wesentlichen singulären Stellen \(c_1\), \(\ldots\) \(c_n\), so hat man das Gebiet der Veränderlichen \(x\) in \(n\) Theile dergestalt zu zerlegen, dass im Innern eines jeden Theiles eine der genannten Stellen liegt, und dass zugleich die Function \(f(x)\) an der Grenze zwischen je zwei Theilen überall einen endlichen und von Null verschiedenen Werth hat; dies kann auf unendlich viele Arten geschehen. Dann giebt es, wenn mit \(c\) irgend eine der Stellen \(c_1\), \(\ldots\) \(c_n\) und mit \(C\) der zugehörige Theil bezeichnet wird, unter den zu \(C\) gehörenden Werthen von \(x\), für welche
\[|x-c|>\rho\]
ist, wo \(\rho\) eine beliebig klein anzunehmende positive Grösse bedeutet, nur eine endliche Anzahl solcher, für die \(f(x)\) verschwindet; dasselbe gilt auch noch, wenn auch jetzt festgesetzt wird, dass bei der Zählung dieser Werthe so verfahren werde, wie vorhin für eine ganze Function angegeben worden ist. Es kann demnach, wenn es überhaupt in \(C\) Werthe giebt, für die \(f(x)=0\) ist, aus der Gesammtheit derselben eine Reihe
\[a_1, a_2, a_3, \ldots\]
in der Art gebildet werden, dass in derselben jeder einzelne Werth so oft vorkommt, als er der Festsetzung gemäss zu zählen ist, und zugleich, falls die Reihe nicht abbricht,
\[\operatorname*{Lim.}_{n=\infty}|a_n-c|=0\]
ist. Dann ist die Reihe
\[\frac{1}{a_1-c}, \frac{1}{a_2-c}, \ldots, \frac{1}{a_n-c}, \ldots\]
so beschaffen, dass eine Function \(G(x')\) existirt, für welche sie die Reihe der Null-Stellen bildet; und wenn man in dieser \(x'=\frac{1}{x-c}\) setzt, so ist
\[G\left(\frac{1}{x-c}\right)\]
eine Function von \(x\), welche nur die eine wesentliche singuläre Stelle \(c\) hat und zu der Function \(f(x)\) in der Beziehung steht, dass die vollständige \NFolio{WE86}{13}Reihe ihrer Null-Stellen identisch ist mit der Reihe der dem betrachteten Theile \(C\) angehörenden Null-Stellen von \(f(x)\). (Sind Werthe von \(x\), für die \(f(x)\) verschwindet, in \(C\) nicht vorhanden, so ist die definirte Function \(G\) in den folgenden Formeln durch die Zahl 1 zu ersetzen.) Ebenso giebt es, da die Function \(\frac{1}{f(x)}\) dieselben wesentlichen singulären Stellen wie \(f(x)\) hat, eine Function \(G'\left(\frac{1}{x-c}\right)\), welche zu \(\frac{1}{f(x)}\) in derselben Beziehung steht wie \(G\left(\frac{1}{x-c}\right)\) zu \(f(x)\).

Bezeichnet man nun diese beiden Functionen für die Stelle \(c_\nu\) mit
\[G^{(\nu)}\left(\frac{1}{x-c_\nu}\right), \quad G^{(n+\nu)}\left(\frac{1}{x-c_\nu}\right),\]
und setzt
\[f(x)=\prod_{\nu=1}^{n}\left\{\frac{G^{(\nu)}\left(\frac{1}{x-c_\nu}\right)}{G^{(n+\nu)}\left(\frac{1}{x-c_\nu}\right)}\right\}.f_1(x),\]
\Sp{so ist \(f_1(x)\) eine Function, welche an allen Stellen des Gebiets von \(x\), mit Ausnahme der Stellen \(c_1\), \(\ldots\) \(c_n\), einen endlichen und von Null verschiedenen Werth hat.}

Drückt man sodann diese Function \(f_1(x)\) in der vorhin angegebenen Weise aus, so ergeben sich die unter \Go{or-B1-i285}{(B, 2)} und \Go{or-B1-i286}{(C, 2)} aufgestellten Formen von \(f(x)\). Aus der letztern erhält man dann schliesslich mit Hülfe des Theorems \Go{or-B1-i285}{(B, 1)} den unter \Go{or-B1-i286}{(C, 1)} gegebenen Ausdruck derselben Function.

Die im Vorstehenden zusammengestellten Ausdrücke einer eindeutigen Function mit einer endlichen Anzahl wesentlicher singulärer Stellen können nun noch weiter entwickelt werden, so dass die arithmetische Abhängigkeit des Werthes der Function von dem Werthe ihres Arguments unmittelbar in Evidenz tritt. In den Formeln \Go{or-B1-i285}{(B, 1)} und \Go{or-B1-i286}{(C, 1)} ist es für diesen Zweck am angemessensten, jede Function \(G\left(\frac{1}{x-c}\right)\) in der Form einer Potenzreihe von \(\frac{1}{x-c}\) darzustellen. Es lässt sich aber, wie in \Go{or-B1-s2}{§ 2} nachgewiesen wird, jede Function \(G(x)\) auch darstellen als Product unendlich vieler Factoren, welche ebenso wie die Potenzen von \(x\) bestimmt \NFolio{WE86}{14}charakterisirte Functionen sind; diese Ausdrucksform der Functionen \(G\left(\frac{1}{x-c}\right)\) wird man am zweckmässigsten zur weitern Entwicklung der Formeln \Go{or-B1-i285}{(B, 2)} und \Go{or-B1-i286}{(C, 2)} verwenden.

Ist
\[a_1, a_2, \ldots a_r\]
die Reihe der Null-Stellen einer ganzen rationalen Function \(G(x)\), und \(x_0\) irgend ein in dieser Reihe nicht enthaltener Werth, so hat man
\[\frac{G(x)}{G(x_0)}=\prod_{n=1}^{r}\left(\frac{x-a_n}{x_0-a_n}\right).\]
Man hat schon früh versucht, diesen Satz auf transcendente ganze Functionen auszudehnen, wobei sich jedoch erhebliche Schwierigkeiten darboten. Man erkannte, dass es im Allgemeinen nöthig sei, dem Ausdruck rechts noch einen Factor von der Form
\[e^{\overline{G}(x)}\]
hinzuzufügen (\Sp{Cauchy}, Exercices de Mathématiques, III.); aber dies reicht, wenn von dem Falle, wo Null-Stellen der Function nur in endlicher Anzahl vorhanden sind, abgesehen wird, nur aus, wenn die Reihe
\[\sum_{n=1}^{\infty}\frac{1}{a_n-x},\]
und mit ihr das Product
\[\prod_{n=1}^{\infty}\left(\frac{x-a_n}{x_0-a_n}\right)\]
convergirt, was im Allgemeinen nicht der Fall ist.

Bei manchen Functionen gelingt es zwar, durch Festsetzung einer bestimmten Aufeinanderfolge der Factoren, oder überhaupt durch Vorschrift einer bestimmten Ausführungsweise der unendlich vielen Multiplicationen das Product zu einem bedingt convergenten zu machen; im Allgemeinen indess ist auch dies nicht möglich, wie unter andern das Beispiel der Function
\[\frac{1}{\Pi(x)}\] \NFolio{WE86}{15}zeigt, bei welcher das in Rede stehende, aus den Factoren
\[1+x, \quad 1+\frac{x}{2}, \quad 1+\frac{x}{3}, \ldots\]
zu bildende Product unter allen Umständen divergirt.

Aber eben diese Function weist auf den Weg hin, der zum Ziele führt. Nach der von \Sp{Gauss} gegebenen Definition ist der Ausdruck derselben das beständig convergirende unendliche Product
\[\prod_{n=1}^{\infty}\left\{\left(1+\frac{x}{n}\right)\cdot\left(\frac{n+1}{n}\right)^{-x}\right\},\]
oder
\[\prod_{n=1}^{\infty}\left\{\left(1+\frac{x}{n}\right)e^{-x\log\left(\frac{n+1}{n}\right)}\right\};\]
d. h. die Function ist darstellbar als Product unendlich vieler Factoren, welche zwar nicht ganze lineare Functionen von \(x\), aber doch gleich diesen \Sp{eindeutige Functionen mit nur Einer singulären Stelle \((\infty)\) und auch nur Einer Null-Stelle sind.}

Von dieser Bemerkung ausgehend legte ich mir die Frage vor, ob sich nicht jede Function \(G(x)\) aus Factoren von der Form
\[(kx+l)e^{\overline{G}(x)}\]
möge zusammensetzen lassen, und gelangte, indem ich diesen Gedanken verfolgte, schliesslich zu einem Ergebnisse, durch welches die Theorie der eindeutigen Functionen mit einer endlichen Anzahl wesentlicher singulärer Stellen einen befriedigenden Abschluss erhält.

Ich nenne „\Sp{Primfunction}“ von \(x\) jede eindeutige Function dieser Grösse, welche nur Eine (wesentliche oder ausserwesentliche) singuläre Stelle und entweder nur Eine oder gar keine Null-Stelle hat. Der allgemeinste Ausdruck einer solchen Function ist, wenn die singuläre Stelle mit \(c\) bezeichnet wird,
\[\left(\frac{k}{x-c}+l\right)e^{G\left(\frac{1}{x-c}\right)},\]
wo \(k\), \(l\) Constanten bedeuten, und zu beachten ist, dass \(k\) auch gleich Null und \(G\left(\frac{1}{x-c}\right)\) eine Constante sein kann. Es erweist sich aber für \NFolio{WE86}{16}den in's Auge gefassten Zweck als ausreichend und zweckmässig, ausschliesslich solche Primfunctionen einzuführen, bei denen \(G\left(\frac{1}{x-c}\right)\) eine \Sp{rationale} ganze Function von \(\frac{1}{x-c}\) ist; dies soll also im Folgenden überall, wo von Primfunctionen die Rede ist, stillschweigend angenommen werden.

Dies festgestellt, ergiebt sich zunächst, dass jede eindeutige Function \(f(x)\) mit Einer (wesentlichen oder ausserwesentlichen) singulären Stelle \Sp{entweder selbst eine Primfunction ist oder ein Product von Primfunctionen mit derselben singulären Stelle}; und lassen dann die unter \Go{or-B1-i285}{(B, 2)} und \Go{or-B1-i286}{(C, 2)} angegebenen Ausdrücke unmittelbar erkennen, dass und wie eine beliebige Function der hier betrachteten Art \Sp{aus Primfunctionen durch Multiplication und Division zusammengesetzt werden kann.}

Ich lasse dieser Analyse des wesentlichen Inhalts meiner Arbeit und der Darlegung der leitenden Gesichtspunkte nunmehr die erforderlichen Entwickelungen in mehr synthetischer Form folgen, wobei ich bemerke, dass ich bei denselben mit Vorbedacht nur einige elementare Sätze der Reihen-Theorie und die Eigenschaften der Exponentialfunction als bekannt voraussetze.

\Head{\SecKey{B1-s2}\HeadMark{B1-h313}{2. Zur Theorie der ganzen eindeutigen Functionen Einer Veränderlichen}2. Zur Theorie der ganzen eindeutigen Functionen Einer Veränderlichen.}
Ist eine unendliche Reihe gegebener Grössen
\[a_1, a_2, a_3, \ldots,\]
von denen keine den Werth Null hat, so beschaffen, dass
\[\operatorname*{Lim.}_{n=\infty}|a_n|=\infty,\]
so kann man derselben auf mannigfaltige Weise eine Reihe ganzer Zahlen
\[m_1, m_2, m_3, \ldots,\]
von denen jede \(\geqq 0\) ist, so zuordnen, dass die Summe
\[\sum_{\nu=1}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|\]
für jeden Werth der Veränderlichen \(x\) einen endlichen Werth hat.

\NFolio{WE86}{17}Man braucht zu dem Ende nur irgend eine unendliche Reihe positiver Grössen
\[\varepsilon, \varepsilon_1, \varepsilon_2, \varepsilon_3, \ldots,\]
so anzunehmen, dass \(\varepsilon<1\) ist und dass
\[\sum_{\nu=1}^{\infty}\varepsilon_\nu\]
einen endlichen Werth hat, und dann die Zahlen \(m_1\), \(m_2\), \(m_3\), \(\ldots\) so zu bestimmen, dass (für \(\nu=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\infty\))
\[\varepsilon^{m_\nu+1}\leqq\varepsilon_\nu\]
wird.

Setzt man hierauf
\[F(x)=\sum_{\nu=1}^{\infty}\frac{1}{x-a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu},\]
so ist \(F(x)\) eine für jeden endlichen Werth von \(x\) definirte eindeutige Function von der Beschaffenheit, dass sich \(F(a+k)\), wenn \(a\) irgend ein bestimmter Werth von \(x\) ist, bei hinlänglich kleinem Werthe der Veränderlichen \(k\) in der Form
\[\frac{m}{k}+\mathfrak{P}(k)\]
darstellen lässt, wo \(m\) eine ganze (nicht negative) Zahl ist, welche angiebt, wie oft der Werth \(a\) in der Reihe \(a_1\), \(a_2\), \(a_3\), \(\ldots\) vorkommt. Nach einem früher (\Sp{Crelle's} Journal, Bd. 52, S. 333) von mir bewiesenen Satze existirt also eine Function \(G(x)\), welche der Gleichung
\[\frac{dG(x)}{dx}=F(x)\cdot G(x)\]
genügt und die Eigenschaft besitzt, dass für sie die Reihe
\[a_1, a_2, a_3, \ldots\]
in dem oben angegebenen Sinne die Reihe der Null-Stellen bildet.

Dies lässt sich aber noch einfacher als a. a. O. folgendermassen beweisen.

\NFolio{WE86}{18}Für diejenigen Werthe von \(x\), deren absoluter Betrag kleiner als Eins ist, hat man
\[\frac{1}{1-x}=\sum_{r=0}^{\infty}x^r=\frac{d}{dx}\sum_{r=0}^{\infty}\frac{x^{r+1}}{r+1},\]
woraus
\[1-x=e^{-\sum\limits_{r=0}^{\infty}\left(\frac{x^{r+1}}{r+1}\right)}\]
folgt. Man setze nun
\[\begin{array}{l} E(x, 0)=1-x, \\ E(x, 1)=(1-x)e^{x}, \\ E(x, 2)=(1-x)e^{x+\frac{1}{2}x^2}, \\[7pt] \hdotsfor{1} \\ E(x, m)=(1-x)e^{\sum\limits_{r=1}^{m}\left(\frac{x^r}{r}\right)}, \end{array}\]
so ist, unter der Bedingung, dass \(|x|<1\),
\[E(x, m)=e^{-\sum\limits_{r=1}^{\infty}\left(\frac{x^{m+r}}{m+r}\right)}.\]
Fasst man nun die Gesammtheit der Grössen ins Auge, welche aus der Formel
\[\frac{1}{r+m_\nu}\left|\frac{x}{a_\nu}\right|^{r+m_\nu}\]
dadurch hervorgehen, dass man \(r=1, 2, \ldots\infty\); \(\nu=n, n+1, \ldots\infty\) setzt, so ist ersichtlich, dass die Summe dieser Grössen einen endlichen Werth hat, wenn der Veränderlichen \(x\) nur solche Werthe gegeben werden, die dem absoluten Betrage nach kleiner sind als jede der Grössen
\[a_n, a_{n+1}, \ldots;\]
denn dann ist sie kleiner als
\[\sum_{\nu=n}^{\infty}\sum_{r=1}^{\infty}\left|\frac{x}{a_\nu}\right|^{r+m_\nu}=\sum_{\nu=n}^{\infty}\frac{1}{1-\left|\frac{x}{a_\nu}\right|}\cdot\left|\frac{x}{a_\nu}\right|^{m_\nu+1},\] \NFolio{WE86}{19}also, wenn man mit \(k\) den kleinsten der Werthe
\[1-\left|\frac{x}{a_n}\right|, \quad 1-\left|\frac{x}{a_{n+1}}\right|, \ldots\]
bezeichnet, kleiner als das Product aus \(\left|\frac{x}{k}\right|\) und der Summe
\[\sum_{\nu=n}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|,\]
welche der Voraussetzung nach einen endlichen Werth hat. Daraus folgt, dass die Doppelsumme
\[\sum_{\nu=n}^{\infty}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu}\]
für die angegebenen Werthe von \(x\) nicht nur unbedingt convergirt, sondern auch dadurch, dass man alle Glieder, welche dieselbe Potenz von \(x\) enthalten,\Sic{63} in eine Potenzreihe
\[\mathfrak{P}(x, n)\]
verwandelt werden kann.

Nimmt man nun zunächst \(x\) dem absoluten Betrage nach kleiner als jede der Grössen \(a_1\), \(a_2\), \(\ldots\) an, so convergiren sämmtliche Reihen
\[\mathfrak{P}(x, 1), \mathfrak{P}(x, 2), \ldots,\]
und man hat
\[\mathfrak{P}(x, 1)-\mathfrak{P}(x, n+1)=\sum_{\nu=1}^{n}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu},\]
woraus sich
\[e^{-\mathfrak{P}(x, 1)}=\prod_{\nu=1}^{n}E\left(\frac{x}{a_\nu}, m_\nu\right).e^{-\mathfrak{P}(x, n+1)}\]
ergiebt.

Es lässt sich aber jede der Functionen
\[E\left(\frac{x}{a_\nu}, m_\nu\right)\] \NFolio{WE86}{20}in eine für jeden endlichen Werth von \(x\) convergirende Reihe von der Form
\[1+A_1^{(\nu)}x+A_2^{(\nu)}x^2+\cdots\]
entwickeln, und
\[e^{-\mathfrak{P}(x, n+1)}\]
in eine Reihe von derselben Form
\[1+B_1^{(n)}x+B_2^{(n)}x^2+\cdots,\]
welche jedenfalls convergirt, wenn \(x\) dem absoluten Betrage nach kleiner als jede der Grössen \(a_{n+1}\), \(a_{n+2}\), \(\ldots\) ist. Nimmt man daher eine positive Grösse \(g\) beliebig, \(n\) aber so an, dass
\[|a_\nu|>g\text{ ist, wenn }\nu>n,\]
so geht aus der Entwickelung des Products
\[(1+B_1^{(n)}x+B_2^{(n)}x^2+\cdots)\prod_{\nu=1}^{n}(1+A_1^{(\nu)}x+A_2^{(\nu)}x^2+\cdots)\]
eine Reihe
\[1+A_1x+A_2x^2+\cdots\]
hervor, welche sicher für diejenigen Werthe von \(x\), deren absoluter Betrag nicht grösser als \(g\) ist, convergirt. Die Coefficienten dieser Reihe sind aber, da der vorstehenden Gleichung gemäss für hinlänglich kleine Werthe von \(x\)
\[1+A_1x+A_2x^2+\cdots=e^{-\mathfrak{P}(x, 1)}\]
ist, unabhängig von der willkürlich anzunehmenden Grösse \(g\); es folgt also aus dem Bewiesenen, \Sp{dass die Reihe für jeden endlichen Werth von \(x\) convergirt und somit eine ganze eindeutige Function \(G(x)\) darstellt.}

Diese Function verschwindet nun für einen bestimmten Werth \(a\) von \(x\) nur in dem Falle, wo \(a\) in der Reihe \(a_1\), \(a_2\), \(\ldots\) enthalten ist, wie aus der Gleichung
\[G(x)=\prod_{\nu=1}^{n}E\left(\frac{x}{a_\nu}, m_\nu\right)e^{-\mathfrak{P}(x, n+1)}\] \NFolio{WE86}{21}ohne Weiteres erhellt, wenn man \(n\) so gross annimmt, dass \(a\) innerhalb des Convergenzbezirks der Reihe
\[\mathfrak{P}(x, n+1)\]
liegt, und beachtet, dass die Exponentialfunction für keinen endlichen Werth ihres Arguments verschwindet. Man sieht aber auch, dass, wenn \(a\) in der Reihe \(a_1\), \(a_2\), \(\ldots\) \(\mu\)-mal vorkommt,
\[G(x)\text{ auf die Form }(x-a)^{\mu}f(x)\]
in der Art gebracht werden kann, dass \(f(x)\) für \(x=a\) einen von Null verschiedenen endlichen Werth hat. Die gegebene Reihe
\[a_1, a_2, a_3, \ldots\]
ist also die Reihe der Null-Stellen für die Function \(G(x)\), welche nach dem Vorstehenden dadurch hergestellt werden kann, dass zunächst die Summe
\[\sum_{\nu=1}^{\infty}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu},\]
in welcher die Zahlen \(m_\nu\) die oben angegebene Bedeutung haben, auf die Form \(\mathfrak{P}(x, 1)\) gebracht, und dann
\[e^{-\mathfrak{P}(x, 1)}\]
nach Potenzen von \(x\) entwickelt wird.

Multiplicirt man \(G(x)\) noch mit \(x^{\lambda}\), wo \(\lambda\) eine ganze positive Zahl bedeutet, so erhält man eine Function, für welche die Reihe der Null-Stellen ausser den Grössen \(a_1\), \(a_2\), \(a_3\), \(\ldots\) noch \(\lambda\) Glieder, die gleich Null sind, enthält.

Es ist also stets möglich, eine ganze eindeutige Function \(G(x)\) mit vorgeschriebenen Null-Stellen
\[a_1, a_2, a_3, \ldots\]
zu bilden, wofern nur die nothwendige Bedingung
\[\operatorname*{Lim.}_{n=\infty}|a_n|=\infty\]
erfüllt ist.

\NFolio{WE86}{22}Es giebt aber nicht bloss \Sp{eine} solche Function, sondern \Sp{unendlich viele}.

Setzt man nämlich
\[G_1(x)=G(x)e^{\overline{G}(x)},\]
so hat offenbar die Function \(G_1(x)\) dieselben Null-Stellen wie \(G(x)\), wie auch die Function \(\overline{G}(x)\) angenommen werden möge. Umgekehrt ist, wenn zwei Functionen \(G(x)\), \(G_1(x)\) dieselben Null-Stellen haben, der Quotient
\[\frac{G_1(x)}{G(x)},\]
der mit \(G_2(x)\) bezeichnet werde, eine Function, die für jeden endlichen Werth von \(x\) einen von Null verschiedenen endlichen Werth hat. Es lässt sich deshalb
\[\frac{1}{G_2(x)}\frac{dG_2(x)}{dx}\]
in eine beständig convergirende Reihe
\[C_1+C_2x+C_3x^2+\cdots\]
entwickeln, und man erhält, wenn man
\[\overline{G}(x)=C_0+C_1x+\frac{1}{2}C_2x^2+\frac{1}{3}C_3x^3+\cdots\]
setzt, und die Constante \(C_0\) so annimmt, dass
\[G_2(0)=e^{C_0}\]
ist,
\[\begin{aligned} \frac{1}{G_2(x)}\frac{dG_2(x)}{dx}&=\frac{d\overline{G}(x)}{dx}, \\ G_2(x)&=e^{\overline{G}(x)}. \end{aligned}\]
Die Formel
\[G(x)e^{\overline{G}(x)}\]
giebt also \Sp{alle} ganzen eindeutigen Functionen von \(x\), welche dieselben Null-Stellen wie \(G(x)\) haben.

\NFolio{WE86}{23}Jetzt bedeute \(G(x)\) irgend eine \Sp{gegebene} ganze Function von \(x\), so können drei Fälle eintreten:

1) sie hat \Sp{keine} Null-Stellen --- dann ist sie eine Function wie die eben mit \(G_2(x)\) bezeichnete, und kann in der Form
\[e^{\overline{G}(x)}\]
ausgedrückt werden;

2) sie hat Null-Stellen in \Sp{endlicher} Anzahl --- dann ist sie in der Form
\[G_0(x)e^{\overline{G}(x)}\]
darstellbar, wo \(G_0(x)\) eine rationale ganze Function bedeutet;

3) sie hat \Sp{unendlich viele} Null-Stellen --- in diesem Falle kann sie auf die Form
\[x^{\lambda}G_0(x)e^{\overline{G}(x)}\]
gebracht werden, wo \(\lambda\) Null oder eine ganze positive Zahl, \(G_0(x)\) aber in der beschriebenen Weise aus den von Null verschiedenen Null-Stellen \((a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \ldots)\) der Function, einer Reihe ganzer Zahlen \((m_1,\penalty300  m_2,\penalty300  m_3,\penalty300  \ldots)\) und der Veränderlichen \(x\) zusammenzusetzen ist.

Dieser Function \(G_0(x)\) kann man nun nach dem Vorstehenden für einen bestimmten Werth von \(x\) die Gestalt
\[\prod_{\nu=1}^{n}E\left(\frac{x}{a_\nu}, m_\nu\right)e^{-\mathfrak{P}(x, n+1)}\]
geben, wenn man \(n\) so gross annimmt, dass \(x\) dem absoluten Betrage nach kleiner ist als jede der Grössen \(a_{n+1}\), \(a_{n+2}\), \(\ldots\) Aus dem oben bestimmten Ausdruck der Grenze, unterhalb welcher der absolute Betrag von
\[\mathfrak{P}(x, n)\]
stets liegt, ergiebt sich aber
\[\operatorname*{Lim.}_{n=\infty}\mathfrak{P}(x, n+1)=0,\]
indem
\[\operatorname*{Lim.}_{n=\infty}\sum_{\nu=n}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|=0\] \NFolio{WE86}{24}ist, wenn die Zahlen \(m_\nu\), wie angenommen worden, so bestimmt sind, dass
\[\sum_{\nu=1}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|\]
einen endlichen Werth hat. Folglich ist --- für jeden Werth von \(x\) ---
\[G_0(x)=\prod_{\nu=1}^{\infty}E\left(\frac{x}{a_\nu}, m_\nu\right).\]
Der Function \(\overline{G}(x)\) kann man ferner in mannigfaltiger Weise die Gestalt
\[\overline{G}(0)+\sum_{\nu=1}^{\infty}\overline{g}_\nu(x)\]
geben, in der Art, dass die \(\overline{g}_\nu(x)\) sämmtlich rationale, für \(x=0\) verschwindende ganze Functionen werden. Setzt man dann
\[g_\nu(x)=\overline{g}_\nu(x)+\sum_{r=1}^{m_\nu}\frac{1}{r}\left(\frac{x}{a_\nu}\right)^{r},\]
so ergiebt sich
\[G(x)=C.x^{\lambda}\prod_{\nu=1}^{\infty}\left\{\left(1-\frac{x}{a_\nu}\right)e^{g_\nu(x)}\right\},\]
wo \(C\) eine Constante bedeutet. Da man nun auch im Falle (1)
\[G(x)=C\prod_{\nu=1}^{\infty}e^{\overline{g}_\nu(x)},\]
und im Falle (2), wenn \(a_1\), \(a_2\), \(\ldots\) \(a_m\) die von Null verschiedenen Null-Stellen der Function \(G_0(x)\) sind,
\[G(x)=Cx^{\lambda}\prod_{\nu=1}^{m}\left\{\left(1-\frac{x}{a_\nu}\right)e^{\overline{g}_\nu(x)}\right\}\cdot\prod_{\nu=m+1}^{\infty}e^{\overline{g}_\nu(x)}\]
hat, so ist hiermit der Satz begründet:

\Sp{Jede ganze eindeutige Function von \(x\) kann dargestellt werden in der Gestalt eines Products, dessen Factoren sämmtlich Primfunctionen von der Form}
\[(kx+l)e^{g(x)}\] \NFolio{WE86}{25}\Sp{sind, wo \(g(x)\) eine rationale, für \(x=0\) verschwindende ganze Function ist und \(k\), \(l\) Constanten bedeuten.} (Dabei ist zu beachten, dass \(g(x)\) und ebenso eine der Grössen \(k\), \(l\) auch den Werth Null haben kann, also auch eine Constante als Primfunction zu betrachten ist.)

\noindent Hierzu ist noch Folgendes zu bemerken.

Das Product, durch welches \(G(x)\) dargestellt wird, convergirt --- wenn es aus unendlich vielen Factoren besteht --- \Sp{unbedingt} und zugleich für alle Werthe von \(x\), deren absoluter Betrag eine willkürlich anzunehmende Grenze nicht übersteigt, \Sp{gleichmässig}, vorausgesetzt, dass bei der angegebenen Zerlegung der Function \(\overline{G}(x)\) so verfahren wird, dass die Reihe
\[\sum_{\nu=1}^{\infty}\overline{g}_\nu(x)\]
unbedingt und für die in Rede stehenden Werthe von \(x\) gleichmässig convergirt; was unter allen Umständen möglich ist. Denn unter dieser Voraussetzung braucht man nur nachzuweisen, dass das Product
\[\prod_{\nu=1}^{\infty}E\left(\frac{x}{a_\nu}, m_\nu\right)\]
die angegebene Beschaffenheit besitzt, was der Fall ist, wenn die folgende Bedingung erfüllt ist: Nach Annahme zweier positiven Grössen \(\xi\), \(\delta\), von denen die erste beliebig gross, die andere beliebig klein sein kann, muss es möglich sein, eine Zahl \(n\) so zu bestimmen, dass das Product aus beliebig vielen derjenigen Functionen
\[E\left(\frac{x}{a_\nu}, m_\nu\right),\]
in denen \(\nu>n\), für jeden Werth von \(x\), dessen absoluter Betrag kleiner als \(\xi\) ist, von der Einheit um eine Grösse abweicht, die ihrem absoluten Betrage nach kleiner als \(\delta\) ist. Dies ist aber in der That möglich. Nimmt man nämlich \(n\) so gross an, dass \(|a_\nu|>\xi\) ist, sobald \(\nu>n\), so hat man für jeden Werth von \(\nu\), der grösser als \(n\), und jeden Werth von \(x\), dessen absoluter Betrag nicht grösser als \(\xi\) ist,
\[E\left(\frac{x}{a_\nu}, m_\nu\right)=e^{-\sum\limits_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu}},\] \NFolio{WE86}{26}und es ist daher, wenn man von diesen Functionen \(E\left(\frac{x}{a_\nu}, m_\nu\right)\) beliebig viele auswählt und das Product derselben gleich
\[e^{-f(x)}\]
setzt, \(|f(x)|\) stets kleiner als
\[\sum_{\nu=n+1}^{\infty}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left|\frac{\xi}{a_\nu}\right|^{r+m_\nu},\]
von welcher Grösse gezeigt worden ist, dass sie für einen unendlich grossen Werth von \(n\) unendlich klein wird; woraus sich das Behauptete sofort ergiebt.

Es ist ferner zu beachten, dass die in den Primfactoren der Function \(G(x)\) vorkommenden Exponentialgrössen nicht vollständig bestimmt sind. Nimmt man nämlich eine Reihe rationaler ganzer Functionen \(g_\nu'(x)\) so an, dass für jeden Werth von \(x\)
\[\sum_{\nu=1}^{\infty}g_\nu'(x)=0\]
ist --- was auf unendlich viele Arten geschehen kann --- so ändert der Ausdruck von \(G(x)\) seinen Werth nicht, wenn man in jedem seiner Factoren
\[g_\nu(x)+g_\nu'(x)\text{ für }g_\nu(x)\]
setzt. Umgekehrt erhellt, dass man auf diese Weise alle möglichen Darstellungen von \(G(x)\) in der Form eines aus Primfunctionen gebildeten Products erhält.

Endlich möge noch bemerkt werden, dass in dem häufig vorkommenden Falle, wo für eine bestimmte ganze und positive Zahl \(\mu\)
\[\sum_{\nu=1}^{\infty}\left|\frac{1}{a_\nu}\right|^{\mu}\]
einen endlichen Werth hat, die in den Functionen \(E\left(\frac{x}{a_\nu}, m_\nu\right)\) vorkommenden Zahlen \(m_1\), \(m_2\), \(\ldots\) alle gleich \((\mu-1)\) gesetzt werden können.\Fn{Die in diesem und dem folgenden § enthaltenen Sätze habe ich bereits im Herbst 1874 in meinen Universitäts-Vorlesungen ausführlich vorgetragen.}

\NFolio{WE86}{27}\Head{\SecKey{B1-s3}\HeadMark{B1-h336}{3. Eindeutige Functionen von x mit Einer wesentlichen singulären Stelle}3. Eindeutige Functionen von \(x\) mit Einer wesentlichen singulären Stelle.}
Ist \(f(x)\) eine eindeutige Function von \(x\) mit der \Sp{einen} wesentlichen singulären Stelle \(\infty\), so lässt sich in dem Falle, wo sie ausserdem beliebig viele (auch unendlich viele) ausserwesentliche singuläre Stellen hat, eine Function \(G_2(x)\) herstellen, für welche die Reihe der Null-Stellen identisch ist mit der Reihe der Null-Stellen der Function
\[\frac{1}{f(x)}.\]
Dann ist \(G_2(x).f(x)\) ebenfalls eine ganze Function von \(x\), und man hat, wenn diese mit \(G_1(x)\) bezeichnet wird,
\[f(x)=\frac{G_1(x)}{G_2(x)}.\]
Zugleich sind diese Functionen \(G_1(x)\), \(G_2(x)\) so beschaffen, dass sie für denselben Werth von \(x\) nicht beide verschwinden. Und umgekehrt, wenn man zwei ganze Functionen von dieser Beschaffenheit willkürlich annimmt, und wenigstens eine von ihnen transcendent ist, so stellt der Quotient
\[\frac{G_1(x)}{G_2(x)}\]
eine eindeutige Function von \(x\) mit der einen wesentlichen singulären Stelle \(\infty\) dar.

Ist ferner \(f(x)\) eine eindeutige Function mit \Sp{einer} (wesentlichen oder ausserwesentlichen) singulären Stelle \(c\), so verwandelt sich, wenn man
\[x'=\frac{1}{x-c}\]
setzt, \(f(x)\) in eine Function von \(x'\) mit der einen singulären Stelle \(\infty\), woraus sich
\[f(x)=G\left(\frac{1}{x-c}\right)\] \NFolio{WE86}{28}ergiebt. Dabei ist \(G\) eine transcendente oder rationale Function, jenachdem die singuläre Stelle \(c\) eine wesentliche oder ausserwesentliche ist.

Ebenso ergiebt sich als allgemeiner Ausdruck einer eindeutigen Function von \(x\), welche ausser einer wesentlichen singulären Stelle \(c\) beliebig viele ausserwesentliche hat, der Quotient
\[\frac{G_1\left(\frac{1}{x-c}\right)}{G_2\left(\frac{1}{x-c}\right)},\]
wo die Functionen \(G_1\), \(G_2\) nicht beide für einen und denselben Werth von \(x\) verschwinden, und wenigstens eine von ihnen transcendent ist.

\Head{\SecKey{B1-s4}\HeadMark{B1-h340}{4. Ein Hülfssatz}4. Ein Hülfssatz.}
Ist \(F(y)\) eine eindeutige Function, welche nur die \Sp{eine} wesentliche singuläre Stelle \(\infty\) hat, und \(\varphi(x)\) eine \Sp{rationale} Function \(n\)ten Grades, welche an \(n\) verschiedenen Stellen \((c_1, \ldots c_n)\) gleich \(\infty\) wird, so verwandelt sich \(F(y)\), wenn man \(y=\varphi(x)\) setzt, in eine eindeutige Function von \(x\) mit den \(n\) wesentlichen singulären Stellen \((c_1, \ldots c_n)\). Man überzeugt sich indessen leicht, dass man auf diese Weise nur besondere Functionen dieser Art erhält. Wohl aber ist es möglich, wie bereits in \Go{or-B1-s1}{§ 1} angegeben worden und jetzt bewiesen werden soll, jede eindeutige Function \(f(x)\), deren wesentliche singuläre Stellen \((c_1, \ldots c_n)\) sind, in der Form
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x)).\left(\frac{1}{x-c}\right)^{\nu}\]
darzustellen, wo \(c\) irgend eine der Grössen \(c_1\), \(\ldots\) \(c_n\) bedeutet.

Ich will zuerst annehmen, dass eine der wesentlichen singulären Stellen von \(f(x)\), z. B. \(c_1\), den Werth \(\infty\) habe, so dass
\[\varphi(x)=k_0+k_1x+\frac{k_2}{x-c_2}+\cdots+\frac{k_n}{x-c_n}\]
ist, wo von den Constanten \(k_1\), \(\ldots\) \(k_n\) keine den Werth Null hat. Nimmt man dann zwischen \(x\) und einer andern Veränderlichen \(y\) die Gleichung
\[\varphi(x)=y\] \NFolio{WE86}{29}an, so gehören zu jedem endlichen Werthe von \(y\) im allgemeinen \(n\) ebenfalls endliche und zugleich von den \(c_2\), \(\ldots\) \(c_n\) verschiedene Werthe von \(x\), welche mit \(x_1\), \(\ldots\) \(x_n\) bezeichnet werden mögen; und man kann, wenn von denjenigen speciellen, nur in endlicher Anzahl vorhandenen Werthen von \(y\) für die unter den Grössen \(x_1\), \(\ldots\) \(x_n\) sich gleiche finden, vorläufig abgesehen wird, \(n\) von \(y\) abhängige Grössen \(F_0\), \(F_1\), \(\ldots\) \(F_{n-1}\) dergestalt bestimmen, dass
\[\sum_{\nu=0}^{n-1}F_\nu x^{\nu}=f(x)\text{ ist für }x=x_1, \ldots x_n.\]
Setzt man
\[\Pi(x)=(x-x_1)\ldots(x-x_n), \quad \Pi'(x)=\frac{d\Pi(x)}{dx},\]
so ist
\[\sum_{\nu=0}^{n-1}F_\nu x^{\nu}=\sum_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\frac{\Pi(x)}{x-x_\nu};\]
woraus sich --- wenn
\[\Pi(x)=x^{n}+X_1x^{n-1}+X_2x^{n-2}+\cdots+X_n\]
gesetzt wird, so dass also
\[\frac{\Pi(x)}{x-x_\nu}=x^{n-1}+(x_\nu+X_1)x^{n-2}+(x_\nu^{2}+X_1x_\nu+X_2)x^{n-3}+\cdots+(x_\nu^{n-1}+X_1x_\nu^{n-2}\Sic{64}\cdots+X_{n-1})\]
ist --- die folgenden Formeln ergeben:
\[\begin{array}{lllll} F_{n-1} & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}, & & & \\[9pt] F_{n-2} & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\cdot X_1 & +\sum\limits_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}, & & \\[9pt] F_{n-3} & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\cdot X_2 & +\sum\limits_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}\cdot X_1 & +\sum\limits_{\nu=1}^{n}\frac{x_\nu^{2}f(x_\nu)}{\Pi'(x_\nu)}, & \\[9pt] \hdotsfor{5} \\ F_0 & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\cdot X_{n-1} & +\sum\limits_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}\cdot X_{n-2} & +\cdots & +\sum\limits_{\nu=1}^{n}\frac{x_\nu^{n-1}f(x_\nu)}{\Pi'(x_\nu)}. \end{array}\] \NFolio{WE86}{30}Von diesen Ausdrücken \(F_0\), \(F_1\), \(\ldots\) \(F_{n-1}\) ist nun zu zeigen, dass sie eindeutige Functionen von \(y\) mit der \Sp{einen} wesentlichen singulären Stelle \(\infty\) sind.

Setzt man
\[(x-c_2)\ldots(x-c_n)=\psi(x),\]
so ist
\[\psi(x)(\varphi(x)-y)=k_1\Pi(x),\]
und es sind demnach \(X_1\), \(\ldots\) \(X_{n-1}\) sämmtlich ganze lineare Functionen von \(y\). Die Ausdrücke
\[\sum_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}, \quad \sum_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}, \quad \ldots \sum_{\nu=1}^{n}\frac{x_\nu^{n-1}f(x_\nu)}{\Pi'(x_\nu)}\]
ferner, in denen die Grössen \(x_1\), \(\ldots\) \(x_n\) ebenso wie in \(X_1\), \(\ldots\) \(X_n\) symmetrisch vorkommen, haben gleichfalls eindeutig bestimmte Werthe für jeden Werth von \(y\), der nicht zu den vorläufig ausgeschlossenen gehört; es reicht dies aber nicht aus zu dem Nachweise, dass sie --- und mit ihnen \(F_0\), \(\ldots\) \(F_{n-1}\) --- Functionen der angegebenen Art von \(y\) sind, sondern es muss auch gezeigt werden, dass sich dieselben, wenn \(y\) in der Umgebung irgend eines bestimmten endlichen Werthes \(b\) angenommen wird, entweder unmittelbar oder doch, nachdem sie mit einer gewissen ganzen positiven Potenz von \((y-b)\) multiplicirt worden, in der Form
\[\mathfrak{P}(y-b)\]
darstellen lassen.

Wird zunächst \(b\) so angenommen, dass unter den Wurzeln der Gleichung \(\varphi(x)=b\), welche mit \(a_1\), \(\ldots\) \(a_n\) bezeichnet werden mögen, keine zwei gleiche sich finden, so ist
\[\varphi'(a_\nu) \quad (\nu=1, \ldots n)\]
nicht gleich Null, und es hat also die Gleichung
\[\varphi(x)=y,\]
welche, wenn \(x\) in der Umgebung von \(a_\nu\) angenommen wird, auf die Form
\[\varphi'(a_\nu).(x-a_\nu)+\frac{1}{2}\varphi''(a_\nu).(x-a_\nu)^{2}+\cdots=y-b\] \NFolio{WE86}{31}gebracht werden kann, für hinlänglich kleine Werthe von \((y-b)\) eine in der Form
\[a_\nu+(y-b)\mathfrak{P}_\nu(y-b)\]
darstellbare Wurzel. Wird diese mit \(x_\nu\) bezeichnet, so hat man, da \(\Pi'(a_\nu)\) nicht gleich Null, und \(a_\nu\) nicht eine der wesentlichen singulären Stellen der Function \(f(x)\) ist, für \(\lambda=1, \ldots n\),
\[\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=(x_\nu-a_\nu)^{-m_\nu}\overline{\mathfrak{P}}_\nu(x_\nu-a_\nu),\]
wo \(m_\nu\) Null oder eine ganze positive Zahl ist, jenachdem \(f(x)\) in der Umgebung von \(a_\nu\) sich regulär verhält oder nicht. Bedeutet also \(m\) die grösste der Zahlen \(m_1\), \(\ldots\) \(m_n\), so ist
\[(y-b)^{m}\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\mathfrak{P}^{(\lambda)}(y-b).\]
Hat aber \(b\) einen solchen Werth, dass die Gleichung
\[\varphi(x)=b\]
weniger als \(n\) von einander verschiedene Wurzeln besitzt, so sei \(a\) eine derselben, und \(\mu\) die Ordnungszahl der niedrigsten Ableitung von \(\varphi(x)\), welche für \(x=a\) nicht verschwindet. Dann lässt sich die Gleichung
\[\varphi(x)=y,\]
wenn \(x\) in der Umgebung von \(a\) angenommen wird, auf die Form
\[\frac{1}{\mu!}\varphi^{(\mu)}(a).(x-a)^{\mu}+\frac{1}{(\mu+1)!}\varphi^{(\mu+1)}(a).(x-a)^{\mu+1}+\cdots=y-b\]
bringen, und es giebt, wenn man
\[\left[\frac{\mu!(y-b)}{\varphi^{(\mu)}(a)}\right]^{\frac{1}{\mu}}=\eta\]
setzt, eine Reihe von der Form
\[a+\eta\mathfrak{P}(\eta),\] \NFolio{WE86}{32}welche, für \(x\) gesetzt, bei hinlänglich kleinen Werthen von \((y-b)\) die Gleichung
\[\varphi(x)=y\]
befriedigt; wobei zu beachten ist, dass \(\mathfrak{P}(\eta)\) für \(\eta=0\) nicht verschwindet. Fixirt man also einen der \(\mu\) Werthe von \(\eta\) und setzt
\[\begin{gathered} \varepsilon=c^{\frac{2\pi i}{\mu}}\Sic{65}, \\ x_1=a+\eta\mathfrak{P}(\eta), x_2=a+\varepsilon\eta\mathfrak{P}(\varepsilon\eta), \ldots x_\mu=a+\varepsilon^{\mu-1}\eta\mathfrak{P}(\varepsilon^{\mu-1}\eta), \end{gathered}\]
so sind \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) diejenigen \(\mu\) Wurzeln der Gleichung, welche für \(y=b\) den Werth \(a\) annehmen. Man hat dann, da die niedrigste Ableitung von \(\Pi(x)\), welche für \(y=b\), \(x=a\) nicht verschwindet, die \(\mu\)te ist, für \(\nu=1, \ldots\mu\)
\[\Pi'(x_\nu)=nx_\nu^{n-1}+(n-1)X_1x_\nu^{n-2}+\cdots+X_{n-1}=(\varepsilon^{\nu-1}\eta)^{\mu-1}\overline{\mathfrak{P}}(\varepsilon^{\nu-1}\eta),\]
wo \(\overline{\mathfrak{P}}(\varepsilon^{\nu-1}\eta)\) für \(\eta=0\) nicht verschwindet, und, wenn für Werthe von \(x\) in der Umgebung der Stelle \(a\)
\[f(x)=(x-a)^{-m}[A_0+A_1(x-a)+\cdots],\]
so ist
\[\sum_{\nu=1}^{\mu}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\eta^{-m\mu-\mu}\cdot\sum_{\nu=1}^{\mu}\varepsilon^{\nu-1}\eta\mathfrak{P}^{(\lambda)}(\varepsilon^{\nu-1}\eta).\]
Aus der Reihe auf der rechten Seite dieser Gleichung müssen nun, da
\[\sum_{\nu=1}^{\mu}\varepsilon^{(\nu-1)\rho}\]
nur für solche ganzzahlige Werthe von \(\rho\), die durch \(\mu\) theilbar sind, einen von Null verschiedenen Werth hat, alle Potenzen von \(\eta\), deren Exponent nicht ein Vielfaches von \(\mu\) ist, fortfallen; und es ist daher
\[\sum_{\nu=1}^{\mu}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=(y-b)^{-m}\mathfrak{P}^{(\lambda)}(y-b).\]
Hat also die Gleichung
\[\varphi(x)=b\] \NFolio{WE86}{33}\(r\) von einander verschiedene Wurzeln \(a_1\), \(\ldots\) \(a_r\), und haben \(\mu_\varkappa\), \(m_\varkappa\) für \(a_\varkappa\) dieselbe Bedeutung wie im Vorstehenden \(\mu\), \(m\) für \(a\), so ergiebt sich für hinlänglich kleine Werthe von \((y-b)\)
\[\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\sum_{\varkappa=1}^{n}\Sic{66}(y-b)^{-m_\varkappa}\mathfrak{P}_\varkappa^{(\lambda)}(y-b),\]
und somit, wenn jetzt \(m\) die grösste der Zahlen \(m_\varkappa\) bedeutet, ganz so wie in dem Falle, wo unter den Wurzeln der Gleichung \(\varphi(x)=b\) sich keine zwei gleiche finden,
\[(y-b)^{m}\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\mathfrak{P}^{(\lambda)}(y-b).\]
Hiermit ist bewiesen, dass die Ausdrücke
\[\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)} \quad (\lambda=1, \ldots n)\]
und daher auch die Grössen \(F_0\), \(\ldots\) \(F_{n-1}\), welche jetzt mit
\[F_0(y), \ldots F_{n-1}(y)\]
bezeichnet werden mögen, eindeutige Functionen der Veränderlichen \(y\) mit der einen wesentlichen singulären Stelle \(\infty\) sind. Zugleich folgt aus dem Vorstehenden, dass \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) in dem Falle, wo es für die Function \(f(x)\) ausserwesentliche singuläre Stellen nicht giebt --- die Zahl \(m\) also stets gleich Null ist --- sämmtlich \Sp{ganze} Functionen von \(y\) sind.

Der Definition dieser Functionen \(F_\nu(y)\) gemäss besteht nun die Gleichung
\[\sum_{\nu=0}^{n-1}x^{\nu}F_\nu(y)=f(x),\]
wenn für irgend einen endlichen Werth von \(y\) die Grösse \(x\) der Gleichung \(\varphi(x)=y\) genügt. Versteht man also unter \(x'\) irgend einen endlichen, von den \(c_2\), \(\ldots\) \(c_n\) verschiedenen Werth und setzt \(y=\varphi(x')\), so kann man \(x=x'\) nehmen, und erhält dann
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x'))x'^{\nu}=f(x');\] \NFolio{WE86}{34}d. h. es gilt für jeden Werth von \(x\), der nicht in der Reihe \((\infty, c_2, \ldots c_n)\) enthalten ist, die Gleichung
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))x^{\nu}=f(x).\]

Es ist angenommen worden, dass \(c_1\) gleich \(\infty\) sei, weil dann einem endlichen Werthe von \(y\) stets endliche Werthe der Grössen \(x_1\), \(\ldots\) \(x_n\) entsprechen, und somit bei dem Beweise des vorstehenden Satzes das Verhalten der Functionen \(F_\nu(y)\) in der Umgebung der Stelle \(\infty\) nicht besonders untersucht zu werden braucht. Sind aber \(c_1\), \(\ldots\) \(c_n\) sämmtlich endliche Grössen, so setze man
\[x=c_1+\frac{1}{z},\]
und bezeichne mit \(\overline{\varphi}(z)\), \(\overline{f}(z)\) die Functionen, in welche sich \(\varphi(x)\), \(f(x)\) dadurch verwandeln. Dann hat man
\[\overline{\varphi}(z)=k_0\Sic{67}+k_1'z+\frac{k_2'}{z-c_2'}\Sic{68}\cdots+\frac{k_n'}{z-c_n'},\]
--- wo die \((k', c')\) wieder Constanten bedeuten --- und es sind \((\infty, c_2', \ldots c_n')\) die wesentlichen singulären Stellen für die Function \(\overline{f}(z)\). Man hat also, wenn man jetzt die Functionen \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) für die Function \(\overline{f}(z)\) ebenso bestimmt wie im Vorhergehenden für \(f(x)\),
\[\sum_{\nu=0}^{n-1}F_\nu(\overline{\varphi}(z))z^{\nu}=\overline{f}(z),\]
oder
\[\sum_{\nu=1}^{n-1}\Sic{69}F_\nu(\varphi(x)).\left(\frac{1}{x-c_1}\right)^{\nu}=f(x).\]

In dieser Form, welche in die vorher aufgestellte übergeht, wenn man \(c_1=\infty\) setzt, kann also die Function \(f(x)\) stets dargestellt werden, wenn \(\varphi(x)\) eine beliebige rationale Function \(n\)ten Grades ist, welche an jeder der \(n\) wesentlichen singulären Stellen der ersteren unendlich gross wird.\Fn{Es lassen sich leicht auch ähnliche Ausdrücke von \(f(x)\), in denen die Grössen \(c_1\), \(\ldots\) \(c_n\) symmetrisch vorkommen, aufstellen; es genügt aber der vorstehende für den zunächst ins Auge gefassten Zweck.}

\NFolio{WE86}{35}\Head{\SecKey{B1-s5}\HeadMark{B1-h348}{5. Eindeutige Functionen von x mit einer endlichen Anzahl (wesentlicher oder ausserwesentlicher) singulärer Stellen}5. Eindeutige Functionen von \(x\) mit einer endlichen Anzahl (wesentlicher oder ausserwesentlicher) singulärer Stellen.}
Eine \Sp{rationale} Function \(f(x)\) mit den singulären (ausserwesentlichen) Stellen \(c_1\), \(\ldots\) \(c_n\) lässt sich bekanntlich in der Form
\[\sum_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)\]
darstellen, wo \(G_1\), \(\ldots\) \(G_n\) rationale ganze Functionen bedeuten.

Es soll nun gezeigt werden, dass \Sp{jede eindeutige} Function \(f(x)\) mit einer \Sp{endlichen} Anzahl (wesentlicher oder ausserwesentlicher) singulärer Stellen \((c_1, \ldots c_n)\) in derselben Form ausgedrückt werden kann, und zwar dergestalt, dass unter den Functionen
\[G_\nu\left(\frac{1}{x-c_\nu}\right)\]
so viel transcendente vorkommen, als \(f(x)\) wesentliche singuläre Stellen hat.

Es möge zunächst \(f(x)\) nur wesentliche singuläre Stellen haben. Dann sind, wenn man \(f(x)\) auf die im vorhergehenden § auseinandergesetzte Weise in der Form
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x)).\left(\frac{1}{x-c_1}\right)^{\nu}\]
darstellt, die Functionen \(F_\nu(y)\), wie nachgewiesen worden ist, sämmtlich ganze Functionen von \(y\), so dass man
\[F_\nu(\varphi(x))=\sum_{\lambda=0}^{\infty}(F_{\nu, \lambda}.\varphi^{\lambda}(x))\]
hat, wo die \(F_{\nu, \lambda}\) von \(x\) unabhängige Grössen sind.

\NFolio{WE86}{36}Für alle Werthe von \(x\), bei denen der absolute Betrag von \((x-c_1)\) unterhalb einer bestimmten Grenze bleibt, ist nun
\[\begin{aligned} \varphi(x)&=\frac{1}{x-c_1}\mathfrak{P}(x-c_1), \\ F_\nu(\varphi(x))&=\sum_{\lambda=0}^{\infty}(F_{\nu, \lambda}.(x-c_1)^{-\lambda}\mathfrak{P}^{\lambda}(x-c_1)); \end{aligned}\]
und somit, wenn man
\[\mathfrak{P}^{\lambda}(x-c_1)=\sum_{\mu=0}^{\infty}A_{\lambda, \mu}(x-c_1)^{\mu}\]
setzt,
\[F_\nu(\varphi(x))=\sum_{\lambda=0}^{\infty}\left\{\sum_{\mu=0}^{\infty}F_{\nu, \lambda}.A_{\lambda, \mu}(x-c_1)^{-\lambda+\mu}\right\}.\]

Die Doppelsumme auf der Rechten dieser Gleichung hat aber die Eigenschaft, dass sie convergent bleibt, wenn man jedes ihrer Glieder durch dessen absoluten Betrag ersetzt. Convergirt nämlich die Reihe \(\mathfrak{P}(x-c_1)\), wenn der absolute Betrag von \((x-c_1)\) kleiner als \(\rho\) ist, so lässt sich eine positive Grösse \(g\) so bestimmen, dass jeder Coëfficient von \(\mathfrak{P}(x-c\Sic{70})\) dem absoluten Betrage nach kleiner ist als der entsprechende Coëfficient in der Entwickelung der Function
\[\frac{g}{1-\frac{x-c_1}{\rho}};\]
und dann ist, wenn \(|x-c_1|=\xi\) gesetzt und \(\xi<\rho\) angenommen wird,
\[\sum_{\mu=0}^{\infty}\left|A_{\lambda, \mu}(x-c_1)^{-\lambda+\mu}\right|<g^{\lambda}\xi^{-\lambda}\left(1-\frac{\xi}{\rho}\right)^{-\lambda},\]
also
\[\sum_{\lambda=0}^{\infty}\sum_{\mu=0}^{\infty}\left|(F_{\nu, \lambda}.A_{\lambda, \mu}(x-c_1)^{-\lambda+\mu})\right|<\sum_{\lambda=0}^{\infty}\left(|F_{\nu, \lambda}|.g^{\lambda}\xi^{-\lambda}\left(1-\frac{\xi}{\rho}\right)^{-\lambda}\right),\] \NFolio{WE86}{37}woraus sich das Behauptete sofort ergiebt, indem die Summe
\[\sum_{\lambda=0}^{\infty}\left(|F_{\nu,\lambda}|.y^{\lambda}\right)\]
für jeden endlichen Werth von \(y\) einen ebenfalls endlichen Werth hat.

Die Doppelsumme, durch welche \(F_{\nu}(\varphi(x))\) ausgedrückt worden, convergirt also unbedingt, und es ist daher gestattet, in ihr alle Glieder, welche dieselbe Potenz von \((x-c_1)\) enthalten, in eines zusammenzuziehen. Geschieht dies in den Ausdrücken sämmtlicher Functionen
\[F_{\nu}(\varphi(x)),\]
so ergiebt sich
\[f(x)=\sum_{\varkappa=1}^{\infty}C_{\varkappa}^{(1)}\left(\frac{1}{x-c_1}\right)^{\varkappa}+\mathfrak{P}^{(1)}(x-c_1)\]
für alle Werthe von \(x\), bei denen der absolute Betrag von \((x-c_1)\) kleiner als \(\rho\) ist.

Die Reihe
\[\sum_{\varkappa=1}^{\infty}C_{\varkappa}^{(1)}\left(\frac{1}{x-c_1}\right)^{\varkappa}\]
convergirt hiernach für beliebig grosse Werthe von \(\frac{1}{x-c_1}\), und ist also eine \Sp{ganze} Function dieser Grösse, welche mit \(G_1\left(\frac{1}{x-c_1}\right)\) bezeichnet werden möge.

\Sp{Man hat dann}
\[f(x)-G_1\left(\frac{1}{x-c_1}\right)=\mathfrak{P}^{(1)}(x-c_1);\]
d. h. \Sp{die Differenz}
\[f(x)-G_1\left(\frac{1}{x-c_1}\right)\]
\Sp{verhält sich in der Umgebung der Stelle \(c_1\) regulär.}

\NFolio{WE86}{38}Versteht man nun unter \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) die Function, welche in Beziehung auf die singuläre Stelle \(c_{\nu}\) dieselbe Bedeutung hat wie \(G_1\left(\frac{1}{x-c_1}\right)\) in Beziehung auf die Stelle \(c_1\), so ist
\[f(x)-\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
eine eindeutige Function von \(x\), welche sich in der Umgebung jeder beliebig angenommenen Stelle regulär verhält. Denn die Function \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) verhält sich regulär in der Umgebung jeder von \(c_{\nu}\) verschiedenen Stelle; es könnte also jene nur die singulären Stellen \(c_1,\ldots c_n\) haben, was nach dem eben Bewiesenen nicht der Fall ist --- und hieraus folgt, wie schon in \Go{or-B1-s1}{§ 1} gezeigt worden, dass sie einen constanten Werth hat, der mit \(C\) bezeichnet werden möge.

\Sp{Es ist also}
\[f(x)=C+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
\Sp{oder auch, wenn man zu den Functionen \(G_1,\ldots G_n\) constante Glieder, deren Summe gleich \(C\) ist, hinzufügt}
\[f(x)=\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right).\]

Wenn nun ferner \(f(x)\) die \(m\) wesentlichen singulären Stellen \((c_1,\ldots c_m)\), und die \((n-m)\) ausserwesentlichen \((c_{m+1},\ldots c_n)\) hat, so lässt sich, wenn \(\nu\) eine der Zahlen \((m+1)\ldots n\) ist, und \(x\) in der Umgebung von \(c_{\nu}\) angenommen wird,
\[f(x)\text{ in der Form }(x-c_{\nu})^{-m_{\nu}}.\left\{C_0^{(\nu)}+C_1^{(\nu)}(x-c_{\nu})+\cdots\right\}\]
darstellen. Setzt man also
\[\sum_{\varkappa=0}^{m_{\nu}-1}C_{\varkappa}^{(\nu)}(x-c_{\nu})^{-m_{\nu}+\varkappa}=G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
\[f(x)-\sum_{\nu=m+1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=f_1(x),\] \NFolio{WE86}{39}so ist \(f_1(x)\) eine eindeutige Function, welche \(m\) wesentliche singuläre Stellen \((c_1,\ldots c_m)\), aber keine ausserwesentliche hat, und deshalb nach dem Vorhergehenden in der Form
\[\sum_{\nu=1}^{m}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
dargestellt werden kann.

\Sp{Man hat also auch in diesem Falle}
\[f(x)=\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
\Sp{mit dem Unterschiede, dass jetzt unter den Functionen \(G_{\nu}\) nur \(m\) transcendente sich finden.}

Hiermit ist der in \Go{or-B1-s1}{§ 1} unter \Go{or-B1-i285}{(B, 1)} angegebene Satz vollständig bewiesen.\Fn{Es bedarf kaum der Erinnerung, dass unter Voraussetzung einiger Sätze, die nicht den ersten Elementen der Functionenlehre angehören, der im Vorstehenden entwickelte Ausdruck von \(f(x)\) auf kürzerem Wege ohne den im vorhergehenden § bewiesenen Hülfssatz hätte hergeleitet werden können. Indess giebt dieser Hülfssatz, auch abgesehen von dem Gebrauch, der von ihm gemacht worden ist, einen an sich bemerkenswerthen allgemeinen Ausdruck der untersuchten Functionen, den ich nicht übergehen mochte.}

\Head{\SecKey{B1-s6}\HeadMark{B1-h362}{6. Eindeutige Functionen von x, welche n wesentliche singuläre Stellen besitzen, an jeder andern Stelle aber einen endlichen und von Null verschiedenen Werth haben}6. Eindeutige Functionen von \(x\), welche \(n\) wesentliche singuläre Stellen besitzen, an jeder andern Stelle aber einen endlichen und von Null verschiedenen Werth haben.}
Ist \(f(x)\) eine Function dieser Art, so hat man, wenn \(x\) in der Umgebung irgend einer nicht singulären Stelle \(a\) angenommen wird,
\[f(x)=A_0+A_1(x-a)+A_2(x-a)^2+\cdots,\]
wo \(A_0\) nicht gleich Null ist. Daraus folgt, wenn \(a\) nicht \(\infty\) ist,
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\mathfrak{P}(x-a);\] \NFolio{WE86}{40}dagegen, wenn in dem Falle, wo die singulären Stellen \((c_1,\ldots c_m\Sic{71})\) von \(f(x)\) alle im Endlichen liegen, \(a=\infty\) genommen wird, also \(x-a=\frac{1}{x}\) zu setzen ist,
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\frac{1}{x^2}\mathfrak{P}\left(\frac{1}{x}\right).\]
Die Function
\[\frac{1}{f(x)}\frac{df(x)}{dx}\]
hat also nur die \(n\) singulären Stellen \(c_1,\ldots c_n\), und kann daher wie im vorhergehenden § gezeigt worden, in der Form
\[C+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
dargestellt werden, so dass in den Functionen \(G_{\nu}\) kein constantes Glied vorkommt.

Ist \(c_{\nu}\) nicht \(\infty\), und \(k_{\nu}\) der Coëfficient von \(\frac{1}{x-c_{\nu}}\) in \(G_{\nu}\), so lässt sich
\[G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\text{ auf die Form }\frac{k_{\nu}}{x-c_{\nu}}+\frac{d}{dx}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
bringen, wo auch \(\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) eine ganze Function von \(\frac{1}{x-c_{\nu}}\) ohne constantes Glied ist. In dem Falle, wo die \(c_{\nu}\) sämmtlich endliche Werthe haben, ist ferner, wenn \(x\) dem absoluten Betrage nach grösser als jeder dieser Werthe ist,
\[C+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=C+\frac{1}{x}\sum_{\nu=1}^{n}k_{\nu}+\frac{1}{x^2}\mathfrak{P}\left(\frac{1}{x}\right);\]
es muss also
\[C=0,\quad \sum_{\nu=1}^{n}k_{\nu}=0\]
sein, und man hat
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\frac{d}{dx}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)+\sum_{\nu=1}^{n}\frac{k_{\nu}}{x-c_{\nu}}.\] \NFolio{WE86}{41}Wenn dagegen eine der Grössen \(c_{\nu}\) den Werth \(\infty\) hat, so möge \(c_n\) diese sein; dann ist
\[C+G_n\left(\frac{1}{x-c_n}\right)=C+G_n(x)=\frac{d}{dx}\overline{G}_n(x),\]
wobei man \(\overline{G}_n(0)=0\) annehmen kann; man hat also in diesem Falle
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\frac{d}{dx}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)+\sum_{\nu=1}^{n-1}\frac{k_{\nu}}{x-c_{\nu}}.\]
Es ist nun zunächst zu zeigen, dass in beiden Fällen die \(k_{\nu}\) sämmtlich \Sp{ganze} Zahlen sind.

Man setze, unter \(\rho\) eine constante, und unter \(\tau\) eine veränderliche reelle Grösse verstehend,
\[x_{\tau}=c_{\lambda}+\rho e^{\tau i},\]
wo \(\lambda\) im ersten Falle eine der Zahlen \(1,\ldots n\) und im zweiten eine der Zahlen \(1,\ldots(n-1)\) bedeutet. Dann lässt sich, wenn man \(\rho\) hinreichend klein annimmt, in beiden Fällen die Summe der Grössen
\[\frac{k_{\nu}dx_{\tau}}{x_{\tau}-c_{\nu}}\]
auf die Form
\[k_{\lambda}id\tau+d\mathfrak{P}(x_{\tau}-c_{\lambda})\]
bringen; und es ist
\[\frac{1}{f(x_{\tau})}\frac{df(x_{\tau})}{d\tau}=\frac{d}{d\tau}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x_{\tau}-c_{\nu}}\right)+\frac{d}{d\tau}\mathfrak{P}(x_{\tau}-c_{\lambda})+k_{\lambda}i.\]
Daraus folgt, wenn man
\[F(x)=e^{\sum\limits_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)+\mathfrak{P}(x-c_{\lambda})}\]
setzt:
\[f(x_{\tau})=\overline{C}F(x_{\tau}).e^{k_{\lambda}\tau i},\]
wo \(\overline{C}\) eine von \(\tau\) unabhängige Grösse bedeutet.

\NFolio{WE86}{42}Vermehrt man in dieser Gleichung \(\tau\) um \(2\pi\), so bleibt \(x_{\tau}\) ungeändert; es muss also
\[e^{2k_{\lambda}\pi i}=1\]
und somit \(k_{\nu}\Sic{72}\) eine \Sp{ganze} Zahl sein.

Setzt man jetzt, unter \(C_0\) eine Constante verstehend,
\[R^{*}(x)=C_0\prod_{\nu=1}^{n-\varepsilon}(x-c_{\nu})^{k_{\nu}},\]
wo \(\varepsilon=0\) oder \(1\) zu nehmen ist, jenachdem \(c_n\) einen endlichen Werth hat oder nicht, so ist
\[\frac{1}{R^{*}(x)}\frac{dR^{*}(x)}{dx}=\sum_{\nu=1}^{n-\varepsilon}\frac{k_{\nu}}{x-c_{\nu}},\]
\Sp{und es ergiebt sich bei gehöriger Bestimmung der Constante \(C_0\)}
\[f(x)=R^{*}(x).\prod_{\nu=1}^{n}e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}.\]
Da nun in dem Falle, wo die Grössen \(c_{\nu}\) sämmtlich endliche Werthe haben,
\[\sum_{\nu=1}^{n}k_{\nu}=0\]
ist, so ist für \(x=\infty\) die Function \(R^{*}(x)\) weder Null noch unendlich gross; sie ist also eine rationale Function von \(x\), welche an jeder Stelle, die nicht zu den singulären Stellen von \(f(x)\) gehört, einen endlichen und von Null verschiedenen Werth hat. Für \(n=1\) reducirt sich dieselbe auf eine Constante.

Es lässt sich also jede Function \(f(x)\) von der oben angegebenen Beschaffenheit in der bereits in \Go{or-B1-s1}{§ 1} aufgestellten Form ausdrücken.

Umgekehrt stellen die vorstehenden Formeln stets eine Function dieser Beschaffenheit dar, wenn man die Grössen \(c_1,\ldots c_n\) und die Function \(G_{\nu}\Sic{73}\left(\frac{1}{x-c_{\nu}}\right)\) willkürlich, die Function \(R^{*}(x)\) aber so annimmt, dass sie die angegebene Eigenschaft besitzt.

\NFolio{WE86}{43}Hierzu ist noch Folgendes zu bemerken. Wenn von einer eindeutigen Function \(f(x)\) feststeht, dass nicht nur sie selbst, sonderen\Sic{74} auch \(\frac{1}{f(x)}\) in der Umgebung jeder Stelle, welche nicht zu einer Reihe gegebener Stellen \((c_1,\ldots c_n)\) gehört, sich regulär verhält, während über ihr Verhalten in der Umgebung einer der letzteren Stellen nichts bekannt ist, so ergiebt sich ebenso wie im Vorstehenden
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\overline{C}+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=\sum_{\nu=1}^{n-\varepsilon}\frac{k_{\nu}}{x-c_{\nu}}+\frac{d}{dx}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
\[f(x)=R^{*}(x)\prod_{\nu=1}^{n}e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)},\text{ wo }R^{*}(x)=C\prod_{\nu=1}^{n-\varepsilon}(x-c_{\nu})^{k_{\nu}},\]
mit dem Unterschiede, dass jetzt die Functionen \(\overline{G}_{\nu}\) zum Theil oder auch alle gleich Null sein können.

\Head{\SecKey{B1-s7}\HeadMark{B1-h371}{7. Eindeutige Functionen von x mit n wesentlichen und beliebig vielen ausserwesentlichen singulären Stellen}7. Eindeutige Functionen von \(x\) mit \(n\) wesentlichen und beliebig vielen ausserwesentlichen singulären Stellen.}
Das Verfahren, durch welches man mit Hülfe der in den §§ (\Go{or-B1-s2}{2}--\Go{or-B1-s6}{6}) entwickelten Sätze zu den in der Einleitung unter \Go{or-B1-i285}{(B, 2)} und \Go{or-B1-i286}{(C, 1 u. 2)} aufgestellten Ausdrücken einer eindeutigen Function \(f(x)\) mit einer \Sp{endlichen} Anzahl \Sp{wesentlicher} singulärer Stellen gelangt, ist der Hauptsache nach bereits in \Go{or-B1-s1}{§ 1} so vollständig auseinander gesetzt worden, dass nur Weniges hinzuzufügen bleibt.

Hat die darzustellende Function \Sp{keine} Null-Stellen, so sind die a. a. O. mit \(G^{(\nu)}\) bezeichneten Functionen sämmtlich durch die Zahl \(1\) zu ersetzen.

Hat sie Null-Stellen in \Sp{endlicher} Anzahl, so kann man dieselben in beliebiger Weise den wesentlichen singulären Stellen zuordnen; es werden dann die \(G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)\) rationale Functionen, welche zusammengenommen dieselben Null-Stellen wie \(f(x)\) haben. Am einfachsten ist es in diesem Falle, eine der Functionen \(G^{(\nu)}\) so zu bestimmen, dass die Reihe ihrer Null-Stellen mit der von \(f(x)\) übereinstimmt, und die übrigen dann durch die Zahl \(1\) zu ersetzen.

\NFolio{WE86}{44}In dem Falle endlich, wo \(f(x)\) \Sp{unendlich viele} Null-Stellen hat, giebt es unter den wesentlichen singulären Stellen mindestens \Sp{eine} --- sie möge mit \(c_1\) bezeichnet werden --- die so liegt, dass in jeder Umgebung derselben unendlich viele Null-Stellen von \(f(x)\) vorhanden sind. Ist dann \(c_{\lambda}\) irgend eine der übrigen wesentlichen singulären Stellen, und versteht man unter \(C_{\lambda}\) diejenige Umgebung derselben, in welcher
\[\left|x-c_{\lambda}\right|\leqq\rho\]
ist, so kann man \(\rho\) so klein annehmen, dass \(C_{\lambda}\) nur die eine wesentliche singuläre Stelle \(c_{\lambda}\), und Null-Stellen nur in dem Falle enthält, wo in jeder Umgebung von \(c_{\lambda}\) sich solche finden. Wenn man dabei \(\rho\) auch so annimmt, dass an der Grenze von \(C_{\lambda}\) keine Null-Stellen liegen, und dann unter \(C_1\) denjenigen Theil des Gebietes von \(x\) versteht, der nach Ausscheidung von \(C_2\), \(C_3\), \(\ldots\) übrig bleibt, so ist das ganze Gebiet dergestalt in Theile \(C_1\), \(C_2\), \(\ldots\) zerlegt, dass sich in der a. a. O. beschriebenen Weise Functionen
\[G^{(1)}\left(\frac{1}{x-c_1}\right),\quad G^{(2)}\left(\frac{1}{x-c_2}\right),\ldots\]
bilden lassen, deren Null-Stellen beziehlich die in \(C_1\), \(C_2\), \(\ldots\) enthaltenen Null-Stellen von \(f(x)\) sind. Dabei ist, wenn es in einem dieser Theile keine Null-Stellen von \(f(x)\) giebt, die entsprechende Function \(G^{(\nu)}\) durch \(1\) zu ersetzen; woraus erhellt, dass man auf die angegebene Weise verfahrend die geringste Zahl von Functionen \(G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)\) erhält, für welche die Gesammtheit ihrer Null-Stellen identisch ist mit der Reihe der Null-Stellen der Function \(f(x)\).

Wenn nun ferner \(f(x)\) --- wie in \Go{or-B1-s5}{§ 5} angenommen worden --- \(n\) (wesentliche oder ausserwesentliche) singuläre Stellen \((c_1,\ldots c_n)\) hat, so sind wieder drei Fälle zu unterscheiden.

Die singulären Stellen können sämmtlich wesentliche sein --- dann ist, wenn man
\[f(x)=\prod_{\nu=1}^{n}G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right).f_1(x)\]
setzt, \(f\Sic{75}(x)\) eine Function von der im vorhergehenden § vorausgesetzten Beschaffenheit, so dass sie sich, da jede ihrer wesentlichen singulären \NFolio{WE86}{45}Stellen in der Reihe \(c_1,\ldots c_n\) enthalten ist, in der Form
\[R^{*}(x)\prod_{\nu=1}^{n}e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}\]
darstellen lässt --- wobei zu beachten ist, dass nach dem am Schluss d. a. § Bemerkten die Functionen \(\overline{G}_{\nu}\) zum Theil oder auch alle gleich Null sein können. Setzt man also
\[G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}=G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
so ergiebt sich
\[f(x)=\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right).R^{*}(x).\]

Hat ferner \(f(x)\) \(m\) wesentliche singuläre Stellen \((c_1,\ldots c_m)\) und \((n-m)\) ausserwesentliche \((c_{m+1},\ldots c_n)\), so möge, wenn \(\nu\) eine der Zahlen \(m+1,\ldots n\) ist, \(m_{\nu}\) die kleinste positive ganze Zahl sein, durch welche bewirkt wird, dass
\[(x-c\Sic{76})^{m_{\nu}}f(x)\]
für \(x=c_{\nu}\) einen endlichen Werth erhält. Setzt man dann
\[G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=\left(\frac{1}{x-c_{\nu}}\right)^{m_{\nu}},\quad (\nu=m+1,\ldots n)\]
und
\[f(x)=\overline{f}(x).\prod_{\nu=m+1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
so ist \(\overline{f}(x)\) eine Function, welche die \(m\) wesentlichen siugulären\Sic{77} Stellen \((c_1,\ldots c_m)\), aber keine ausserwesentliche hat, mithin in der Form
\[\prod_{\nu=1}^{m}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right).R^{*}(x)\]
ausgedrückt werden kann.

Sind endlich \(c_1,\ldots c_n\) sämmtlich ausserwesentliche singuläre Stellen für die Function, und hat \(m_{\nu}\) dieselbe Bedeutung wie oben, so ist, wenn \NFolio{WE86}{46}von den Grössen \(c_1,\ldots c_n\) keine den Werth \(\infty\) hat,
\[f(x)=\frac{G(x)}{(x-c_1)^{m_1}\ldots(x-c_n)^{m_n}},\]
wo \(G(x)\) eine ganze rationale Function von nicht höherem als dem \((m_1+\cdots+m_n)\)ten Grade bezeichnet --- dagegen, wenn \(c_n=\infty\),
\[f(x)=\frac{G(x)}{(x-c_1)^{m_1}\ldots(x-c_{n-1})^{m_{n-1}}},\]
wo der Grad von \(G(x)\) den des Nenners um \(m_n\) Einheiten übertrifft. Man kann daher in beiden Fällen \(f(x)\) auf die Form
\[\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
bringen, in der Art, dass \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) eine ganze rationale Function \(m_{\nu}\)ten Grades von \(\frac{1}{x-c_{\nu}}\) ist.

Hiernach kann also jede eindeutige Function von \(x\) mit \(n\) singulären Stellen in der in \Go{or-B1-s1}{§ 1} unter \Go{or-B1-i285}{(B, 2)} aufgestellten Form
\[\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right).R^{*}(x)\]
ausgedrückt werden. Dabei ist zu beachten, dass \(R^{*}(x)\) --- wie a. a. O. angegeben worden --- nur an solchen Stellen, welche sich unter den \Sp{wesentlichen} singulären Stellen der darzustellenden Function finden, Null und unendlich gross wird; so wie auch, dass keine der Functionen \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\), wenn dieselben in der beschriebenen Weise gebildet werden, an einer der Stellen \(c_1,\ldots c_n\) verschwindet und sich auch nicht auf eine Constante reducirt. Zugleich erhellt, dass, wenn die Functionen \(G_{\nu}\), \(R^{*}\) diesen Bedingungen gemäss, im Übrigen aber willkürlich angenommen werden, die vorstehende Formel auch stets eine eindeutige Function von \(x\) mit \(n\) singulären Stellen dargestellt\Sic{78}.

\NFolio{WE86}{47}Jetzt sei \(f(x)\) eine beliebige eindeutige Function mit den \(n\) \Sp{wesentlichen} singulären Stellen \((c_1,\ldots c_n)\). Dann ist wieder, wenn man unter
\[G_{n+1}\left(\frac{1}{x-c_1}\right),\ldots G_{2n}\left(\frac{1}{x-c_n}\right)\]
die Functionen versteht, welche zur Function \(\frac{1}{f(x)}\) in derselben Beziehung stehen wie
\[G^{(1)}\left(\frac{1}{x-c_1}\right),\ldots G^{(n)}\left(\frac{1}{x-c_n}\right)\]
zu \(f(x)\)\Fn{Es ist zu beachten, dass die zur Definition der Functionen \(G_{n+\nu}\) erforderliche Zerlegung des Gebietes von \(x\) in \(n\) Theile den in Beziehung auf die Function \(f(x)\) gegebenen Bestimmungen gemäss auszuführen ist, so dass diese Theile nicht nothwendig dieselben werden wie die vorhin mit \(C_1\), \(C_2\), \(\ldots\) bezeichneten.} --- so dass die Gesammtheit ihrer Null-Stellen identisch ist mit der Reihe der Null-Stellen von \(\frac{1}{f(x)}\) --- und
\[f(x)=\prod_{\nu=1}^{n}\left\{\frac{G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)}{G_{n+\nu}\left(\frac{1}{x-c_{\nu}}\right)}\right\}.f_1(x)\]
setzt, \(f_1(x)\) eine Function von derselben Beschaffenheit wie die im Vorstehenden so bezeichnete. Man erhält also, wenn man für dieselbe den angegebenen Ausdruck setzt und
\[G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right).e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}\text{ mit }G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
bezeichnet
\[f(x)=\frac{\prod\limits_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}{\prod\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_{\nu}}\right)}.R^{*}(x).\]

Dies ist der in \Go{or-B1-s1}{§ 1} unter \Go{or-B1-i286}{(C, 2)} gegebene Ausdruck von \(f(x)\).

\NFolio{WE86}{48}Die in diesem Ausdrucke vorkommenden Functionen \(G_1,\ldots G_{2n}\) sind so beschaffen, dass nicht zwei derselben eine gemeinschaftliche Null-Stelle haben, und auch keine von ihnen an einer der Stellen \(c_1,\ldots c_n\) verschwindet. Ferner ist von den Factoren des Nenners jeder, welcher nicht unendlich viele Null-Stellen hat, eine rationale Function, und der entsprechende des Zählers dann nothwendig eine transcendente. Dabei darf angenommen werden, dass die Anzahl derjenigen Factoren des Nenners, welche nicht gleich \(1\) sind, ein Minimum sei; dann ist in dem Falle, wo \(f(x)\) unendlich viele ausserwesentliche singuläre Stellen hat, jeder dieser Factoren eine Function mit unendlich vielen Null-Stellen, während im entgegengesetzten Falle der Nenner sich auf eine rationale Function von \(x\) mit Einer --- in der Reihe \(c_1,\ldots c_n\) enthaltenen --- singulären Stelle, oder auch auf eine Constante reducirt. \(R^{*}(x)\) hat dieselbe Bedeutung wie im vorher betrachteten Falle.

Zugleich ist klar, dass der vorstehende Ausdruck stets eine eindeutige Function von \(x\) mit den \(n\) wesentlichen singulären Stellen \((c_1,\ldots c_n)\) darstellt, wenn die Functionen
\[G_1\left(\frac{1}{x-c_1}\right),\ldots G_n\left(\frac{1}{x-c_n}\right),\quad G_{n+1}\left(\frac{1}{x-c_1}\right),\ldots G_{2n}\left(\frac{1}{x-c_n}\right),\quad R^{*}(x)\]
so angenommen werden, dass sie die angegebene Beschaffenheit haben, im Übrigen aber willkürlich gewählt sind.

Die Function \(R^{*}(x)\) kann in der Form
\[\frac{G_1^{*}\left(\frac{1}{x-c_{\lambda}}\right)}{G_2^{*}\left(\frac{1}{x-c_{\lambda}}\right)},\]
wo \(c_{\lambda}\) eine beliebige der Grössen \(c_1,\ldots c_n\) bedeutet, dergestalt ausgedrückt werden, dass \(G_1^{*}\), \(G_2^{*}\) rationale ganze Functionen von \(\frac{1}{x-c_{\lambda}}\) ohne gemeinschaftlichen Theiler sind.

\Sp{Es lässt sich also der allgemeinste Ausdruck einer eindeutigen Function von \(x\) mit den \(n\) wesentlichen singulären Stellen \(c_1,\ldots c_n\) auch in der Form}
\[\frac{\prod\limits_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}{\prod\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_{\nu}}\right)}\] \NFolio{WE86}{49}\Sp{darstellen, wo die Functionen \(G_1,\ldots G_{2n}\) dieselbe Beschaffenheit wie in dem vorhergehenden Ausdruck haben, mit der Modification, dass jetzt auch ein Factor des Zählers und der entsprechende des Nenners an einigen der Stellen \(c_1,\ldots c_n\) beide verschwinden können.}

Übrigens erhellt, dass beide Ausdrücke, wie auch die Functionen \(G_1,\ldots G_{2n}\) angenommen werden mögen, stets eine eindeutige Function von \(x\) darstellen, deren wesentliche singuläre Stellen sich sämmtlich in der Reihe \(c_1,\ldots c_n\) finden; so wie auch, dass \(c_{\lambda}\) wirklich eine wesentliche singuläre Stelle dieser Function ist, wenn unter den übrigen Grössen \(c_{\nu}\) keine ihr gleiche sich findet und der Quotient
\[\frac{G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}{G_{n+\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}\]
sich nicht auf eine rationale Function reducirt.

Der zweite Ausdruck von \(f(x)\) kann nun auf doppelte Weise noch weiter entwickelt werden.

Setzt man
\[f(x)=\frac{f_1(x)}{f_2(x)},\]
\[f_1(x)=\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
\[f_2(x)=\prod_{\nu=1}^{n}G_{\nu+1}\Sic{79}\left(\frac{1}{x-c_{\nu}}\right),\]
so sind \(f_1(x)\), \(f_2(x)\) Functionen von \(x\), welche sich in der Umgebung jeder von \(c_1,\ldots c_n\) verschiedenen Stelle regulär verhalten, und deshalb nach \Go{or-B1-s5}{§ 5} in der Form
\[f_1(x)=A+\sum_{\nu=1}^{n}\sum_{\mu=1}^{\infty}A_{\mu,\nu}(x-c_{\nu})^{-\mu},\]
\[f_2(x)=B+\sum_{\nu=1}^{n}\sum_{\mu=1}^{\infty}A_{\mu,\nu}\Sic{80}(x-c_{\nu})^{-\mu}\] \NFolio{WE86}{50}dargestellt werden können, wo die Coëfficienten
\[A,B,A_{\mu,\nu},B_{\mu,\nu}\]
Constanten und so beschaffen sind, dass die Reihen für jeden von \(c_1,\ldots c_n\) verschiedenen Werth der Veränderlichen \(x\) unbedingt convergiren. So ergiebt sich der in \Go{or-B1-s1}{§ 1} unter \Go{or-B1-i286}{(C, 1)} aufgestellte Ausdruck von \(f(x)\).

Wenn man ferner das in \Go{or-B1-s2}{§ 2} auseinander gesetzte Verfahren zur Zerlegung einer ganzen eindeutigen Function in Primfactoren auf die Functionen \(G_1,\ldots G_{2n}\) anwendet, so erhält man jededer\Sic{81} Functionen \(f_1(x)\), \(f_2(x)\), wofern sie nicht selbst eine Primfunction ist, als Product von (rationalen oder transcendenten) Primfactoren dargestellt, und zwar so, dass die singuläre Stelle jedes einzelnen eine der wesentlichen singulären Stellen von \(f(x)\) ist, und das Product, falls es aus unendlich vielen Factoren besteht, in jedem Theile des Gebiets von \(x\), der weder im Innern noch an der Grenze eine der Stellen \(c_1,\ldots c_n\) enthält, \Sp{unbedingt} und \Sp{gleichmässig} convergirt.

Hiermit ist vollständig nachgewiesen, wie sich jede eindeutige Function \(f(x)\) mit einer endlichen Anzahl wesentlicher singulärer Stellen aus den einfachsten Functionen mit Einer (wesentlichen oder ausserwesentlichen) singulären Stelle durch arithmetische Operationen zusammensetzen lässt.

Es bleibt aber noch übrig zu ermitteln, wie eine solche Function sich in der Umgebung einer ihrer \Sp{wesentlichen} singulären Stellen verhält.

\Head{\SecKey{B1-s8}\HeadMark{B1-h393}{8. Verhalten der untersuchten Functionen in der Umgebung einer ihrer wesentlichen singulären Stellen}8. Verhalten der untersuchten Functionen in der Umgebung einer ihrer wesentlichen singulären Stellen.}
Ist \(f(x)\) eine ganze eindeutige Function, so weiss man, dass es unendlich grosse Werthe von \(x\) giebt, für welche der Werth von \(f(x)\) ebenfalls unendlich gross ist --- mit andern Worten, dass sich, wenn \(a\), \(b\) zwei willkürlich angenommene positive Grössen sind, unter den Werthen von \(x\), die ihrem absoluten Betrage nach grösser als \(a\) sind, stets solche finden, für die der absolute Betrag von \(f(x)\) grösser als \(b\) ist.

Dasselbe gilt für jede eindeutige Function von \(x\) mit der einen wesentlichen singulären Stelle \(\infty\). Man denke sich nämlich eine solche Function \NFolio{WE86}{51}so, wie in \Go{or-B1-s3}{§ 3} angegeben worden, in der Form
\[\frac{G_1(x)}{G_2(x)}\]
ausgedrückt, so hat man zwei Fälle zu unterscheiden. Ist der Nenner eine transcendente Function, so verschwindet derselbe für unendlich viele Werthe von \(x\); unter diesen giebt es also nothwendig unendlich grosse, und in einer unendlich kleinen Umgebung eines solchen Werthes ist der Werth von \(f(x)\) unendlich gross. Ist aber \(G_2(x)\) eine rationale Function, so kann
\[\frac{G_1(x)}{G_2(x)}\text{ auf die Form }\frac{G_3(x)}{G_2(x)}+G_4(x)\]
in der Art gebracht werden, dass \(G_3(x)\) eine rationale ganze Function von niedrigerem Grade als \(G_2(x)\), und \(G_4(x)\) eine transcendente ganze Function ist; woraus sich, da der Quotient
\[\frac{\mathrm{G}_3(x)}{G_2(x)}\Sic{82}\]
für jeden unendlich grossen Werth unendlich klein ist, die Richtigkeit des Behaupteten auch in diesem Falle ergiebt.

Dies vorausgeschickt bedeute jetzt \(f(x)\) wieder eine beliebige eindeutige Function mit einer endlichen Anzahl wesentlicher singulärer Stellen, so kann dieselbe, wenn \(c\) irgend eine dieser Stellen ist, nach dem vorhergehenden § in der Form
\[\frac{G_1\left(\frac{1}{x-c}\right)}{G_{n+1}\left(\frac{1}{x-c}\right)}.F(x)\]
dergestalt ausgedrückt werden, dass \(F(x)\) in der Umgebung der Stelle \(c\) sich regulär verhält, aber für \(x=c\) nicht verschwindet. Es giebt also, wenn \(\rho\), \(R\) positive Grössen sind, von denen die erste beliebig klein \NFolio{WE86}{52}und die andere beliebig gross angenommen werden kann, Werthe von \(x\), für die
\[|x-c|<\rho,\quad |f(x)|>R\]
ist.

Nun hat aber, wenn \(C\) eine willkürlich anzunehmende Grösse bedeutet, die Function
\[\frac{1}{f(x)-C}\]
dieselben wesentlichen singulären Stellen wie \(f(x)\); es existiren also auch Werthe von \(x\), für die
\[|x-c|<\rho,\quad \left|\frac{1}{f(x)-C}\right|>R,\quad |f(x)-C|<\frac{1}{R}\]
ist.

\Sp{Hiernach ändert sich die Function \(f(x)\) in einer unendlich kleinen Umgebung der Stelle \(c\) in der Art discontinuirlich, dass sie jedem willkürlich angenommenen Werthe beliebig nahe kommen kann, für \(x=c\) also einen bestimmten Werth nicht besitzt; was sich in den entwickelten Ausdrücken der Function dadurch zu erkennen giebt, dass dieselben für \(x=c\) aufhören, eine Bedeutung zu haben.}

\selectlanguage{german}\frenchspacing
\UnitStart{B2}{No. 5.2}{5.2. Der Satz von Mittag-Leffler (1880)}
\Source{Berlin: Julius Springer, 1886, pp.~53--66}
\PaperTitle{\NFolio{WE86}{55}Über einen functionentheoretischen Satz des Herrn G. Mittag-Leffler.}
\Center{Aus dem Monatsbericht der Königl. Akademie der Wissenschaften zu Berlin vom August 1880.}
\noindent \SecKey{B2-s1}In den Berichten der Akademie der Wissenschaften zu \Sp{Stockholm}\Fn{Öfversigt af Kongl. Wetenskaps-Akademiens Förhandlingar, 1877.} a. d. J. 1877 hat Herr \Sp{Mittag-Leffler} im Anschluss an meine in den Denkschriften unserer Akademie a. d. J. 1876 veröffentlichten Untersuchungen über die eindeutigen analytischen Functionen einer Veränderlichen einige sehr beachtenswerthe Theoreme entwickelt. Unter denselben ist von besonderer Wichtigkeit das nachstehende, auf welches näher einzugehen ich aus dem Grunde Veranlassung habe, weil es mir dazu gedient hat, die Ergebnisse meiner Arbeit in mehreren wesentlichen Punkten zu vervollständigen:

„Es seien gegeben

1) eine unendliche Reihe bestimmter endlicher Grössen:
\[a_1,a_2,a_3,\ldots,\]
unter denen keine zwei gleiche sich finden, und die der Bedingung
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}=\infty\]
genügen; und

2) eine unendliche Reihe rationaler Functionen einer Veränderlichen \(x\):
\[f_1(x),f_2(x),f_3(x),\ldots,\]
von denen \(f_{\nu}(x)\) nur an der Stelle \((x=a_{\nu})\) unendlich gross wird, und für \(x=\infty\) verschwindet.

\NFolio{WE86}{56}Dann lässt sich stets eine eindeutige analytische Function \(F(x)\) mit der einen wesentlichen singulären Stelle \(\infty\) bilden, welche nur an den Stellen \(a_1\), \(a_2\), \(a_3\), \(\ldots\) unendlich gross wird, und zwar so, dass --- für jeden bestimmten Werth von \(\nu\) --- die Differenz
\[F(x)-f_{\nu}(x)\]
an der Stelle \((x=a_{\nu})\) einen endlichen Werth hat, und daher innerhalb einer gewissen Umgebung dieser Stelle
\[F(x)\text{ in der Form }f_{\nu}(x)+\mathfrak{P}(x-a_{\nu})\]
dargestellt werden kann.“

Herr \Sp{Mittag-Leffler} beweist diesen Satz, indem er zeigt, dass sich aus den gegebenen Functionen
\[f_1(x),f_2(x),f_3(x),\ldots\]
eine Reihe anderer rationalen Functionen:
\[F_1(x),F_2(x),F_3(x),\ldots\]
dergestalt ableiten lässt, dass jede der Differenzen
\[F_1(x)-f_1(x),F_2(x)-f_2(x),F_3(x)-f_3(x),\ldots\]
eine ganze Function von \(x\) oder eine Constante ist, und zugleich die unendliche Reihe
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\]
innerhalb jedes Bereichs, der keine der Stellen \(a_1\), \(a_2\), \(a_3\), \(\ldots\) enthält, gleichmässig convergirt, woraus sich folgern lässt, dass dieselbe eine Function \(F(x)\) von der angegebenen Beschaffenheit darstellt.

Man kann indess für die Functionen \(F_{\nu}(x)\) eine einfachere Bildungsweise als die von Herrn \Sp{Mittag-Leffler} auseinandergesetzte angeben und dadurch den Beweis des Satzes erheblich vereinfachen.

Man nehme eine unendliche Reihe positiver Grössen:
\[\varepsilon_1,\varepsilon_2,\varepsilon_3,\ldots,\] \NFolio{WE86}{57}deren Summe einen endlichen Werth hat, und ausserdem eine ebenfalls positive Grösse \(\varepsilon\), die \(<1\) ist, willkürlich an.

Ist nun, für einen bestimmten Werth von \(\nu\), \(a_{\nu}=0\), so nehme man
\[F_{\nu}(x)=f_{\nu}(x).\]
Wenn aber \(a_{\nu}\) einen von Null verschiedenen Werth hat, so entwickele man \(f_{\nu}(x)\) in eine Potenzreihe
\[\sum_{\mu=0}^{\infty}A_{\mu}^{(\nu)}x^{\mu},\]
welche für jeden der Bedingung
\[\left|\frac{x}{a_{\nu}}\right|<1\]
genügenden Werth von \(x\) convergirt. Dann kann man eine ganze Zahl \(m\Sic{83}\) so bestimmen, dass für jeden der Bedingung
\[\left|\frac{x}{a_{\nu}}\right|\leqq\varepsilon\]
entsprechenden Werth von \(x\) der absolute Betrag von
\[\sum_{\mu=m}^{\infty}\Sic{84}A_{\mu}^{(\nu)}x^{\mu}\]
kleiner als \(\varepsilon_{\nu}\) ist.\Fn{Nach Annahme einer positiven Grösse \(\varepsilon_0\), die kleiner als \(1\), aber grösser als \(\varepsilon\) ist, bestimme man eine Grösse \(g\) so, dass für jeden Werth von \(x\), der den absoluten Betrag \(\varepsilon_0|a_{\nu}|\) hat, \[\left|A_{\mu}^{(\nu)}x^{\mu}\right|\leqq g\] ist. Dann hat man \[\left|A_{\mu}^{(\nu)}\right|\leqq g.\left|\varepsilon_0a_{\nu}\right|^{-\mu},\] und es ist somit, wenn \(\left|\frac{x}{a_{\nu}}\right|\leqq\varepsilon\), \[\left|\sum_{\mu=m_{\nu}}^{\infty}\Sic{85}A_{\mu}^{(\nu)}x^{\mu}\right|\leqq g\sum_{\mu=m_{\nu}}^{\infty}\Sic{86}\left(\frac{\varepsilon}{\varepsilon_0}\right)^{\mu}=\frac{g}{1-\frac{\varepsilon}{\varepsilon_0}}\cdot\left(\frac{\varepsilon}{\varepsilon_0}\right)^{m_{\nu}}\Sic{87}.\] Man kann nun unter den \(m_{\nu}\) den kleinsten Werth mit \(m\) bezeichnen und so wählen\Sic{88}, dass \(\frac{g}{1-\frac{\varepsilon}{\varepsilon_0}}\cdot\left(\frac{\varepsilon}{\varepsilon_0}\right)^{m}<\varepsilon_{\nu}\) ist.} Nach Ermittelung dieser Zahl \(m\Sic{89}\) nehme man
\[F_{\nu}(x)=f_{\nu}(x)-\sum_{\mu=0}^{m-1}\Sic{90}A_{\mu}^{(\nu)}x^{\mu},\] \NFolio{WE86}{58}wobei zu bemerken, dass \(F_{\nu}(x)=f_{\nu}(x)\) zu setzen ist, wenn \(m\Sic{91}=0\), und dass man
\[F_{\nu}(x)=x^{m}\Sic{92}\varphi_{\nu}(x)\]
hat, wo \(\varphi_{\nu}(x)\) eine rationale Function ist, die ebenso wie \(f_{\nu}(x)\) nur für \(x=a_{\nu}\) unendlich gross wird, und für \(x=\infty\) verschwindet.

Nun sei \(x_0\) irgend ein bestimmter endlicher Werth von \(x\), der nicht in der Reihe
\[a_1,a_2,a_3,\ldots\]
enthalten ist, und \(\rho\) eine positive Grösse, die man so klein anzunehmen hat, dass auch unter denjenigen Werthen von \(x\), für die
\[|x-x_0|\leqq\rho,\]
keine der Grössen \(a_1\), \(a_2\), \(a_3\), \(\ldots\) sich findet. Dann kann, wenn \(\delta\) irgend eine gegebene, beliebig kleine\Sic{93} Grösse ist, eine ganze Zahl \(r\) so angenommen werden, dass für jeden der eben angegebenen Werthe von \(x\), sobald \(\nu\geqq r\),
\[\left|\frac{x}{a_{\nu}}\right|\leqq\varepsilon\Sic{94}\]
und somit
\[|F_{\nu}(x)|<\varepsilon_{\nu},\]
\[\left|\sum_{\nu=r}^{\infty}F_{\nu}(x)\right|<\delta\]
ist. Die Reihe
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\] \NFolio{WE86}{59}convergirt also, und zwar gleichmässig, für alle der Bedingung
\[|x-x_0|\leqq\rho\]
entsprechenden Werthe von \(x\), und kann daher, nach einem bekannten Satz, für diese auch in der Form einer gewöhnlichen Potenzreihe von \((x-x_0)\) dargestellt werden.

Ist ferner \(a_{\lambda}\) irgend eine der Grössen \(a_1\), \(a_2\), \(a_3\), \(\ldots\), und nimmt man \(\rho\) so klein an, dass sich unter denjenigen Werthen von \(x\), für die
\[|x-a_{\lambda}|\leqq\rho,\]
ausser \(a_{\lambda}\) keine der genannten Grössen findet, so ist nach dem Vorstehenden die Reihe
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)-F_{\lambda}(x)\]
für die in Rede stehenden Werthe von \(x\) gleichmässig convergent und in der Form
\[\mathfrak{P}(x-a_{\lambda})\]
darstellbar, so dass man
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)=F_{\lambda}(x)+\mathfrak{P}(x-a_{\lambda})=f_{\lambda}(x)+\mathfrak{P}_1(x-a_{\lambda})\]
hat. Damit ist bewiesen, dass die Reihe
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\]
eine Function \(F(x)\) von der in dem angeführten Satze angegebenen Beschaffenheit darstellt.

Hierzu ist noch Folgendes zu bemerken. Ist \(G(x)\) eine beliebige (rationale oder transcendente) ganze Function von \(x\), und setzt man
\[\overline{F}(x)=F(x)+G(x),\]
so ist auch \(\overline{F}(x)\) eine Function von der in Rede stehenden Beschaffenheit. Und umgekehrt, wenn \(F(x)\), \(\overline{F}(x)\) irgend zwei solche Functionen sind, so ist die Differenz
\[\overline{F}(x)-F(x)\]
nothwendig eine ganze Function von \(x\).

\NFolio{WE86}{60}\Head{\SecKey{B2-s2}2.}
Nunmehr sei \(f(x)\) irgend eine gegebene eindeutige analytische Function von \(x\), welche nur die eine wesentliche singuläre Stelle \(\infty\) besitzt, und an beliebig vielen andern Stellen
\[a_1,a_2,a_3,\ldots\]
gleich \(\infty\) wird, wobei in dem Falle, wo die Anzahl dieser Stellen unendlich gross ist, angenommen werden darf, es seien dieselben so geordnet, dass
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}=\infty.\]
Dann lässt sich, wenn \(a_{\nu}\) eine \(l_{\nu}\) mal zu zählende \(\infty\)-Stelle der Function \(f(x)\) ist, für die einer bestimmten Umgebung dieser Stelle angehörigen Werthe von \(x\)
\[(x-a_{\nu})^{l}\Sic{95}f(x)\text{ in der Form }\sum_{\mu=0}^{\infty}C_{\mu}^{(\nu)}(x-a_{\nu})^{\mu}\]
darstellen; man hat also, wenn
\[f_{\nu}(x)=\sum_{\mu=0}^{l-1}\Sic{96}C_{\mu}^{(\nu)}(x-a_{\nu})^{-l+\mu}\Sic{97}\]
gesetzt wird,
\[f(x)=f_{\nu}(x)+\mathfrak{P}(x-a_{\nu}),\]
und es ist \(f_{\nu}(x)\) eine rationale Function von \(x\), die nur für \(x=a_{\nu}\) unendlich gross wird, und für \(x=\infty\) verschwindet.

Leitet man nun aus den Functionen
\[f_1(x),f_2(x),f_3(x),\ldots\]
auf die in \Go{or-B2-s1}{(1)} beschriebene Weise die Functionen
\[F_1(x),F_2(x),F_3(x),\ldots\]
ab --- wobei man, wenn die Anzahl der \(\infty\)-Stellen von \(f(x)\) endlich ist, \(F_{\nu}(x)=f_{\nu}(x)\) setzen kann, es\Sic{98} wird die Differenz
\[f(x)-\sum_{\nu}F_{\nu}(x)\] \NFolio{WE86}{61}für keinen endlichen Werth von \(x\) unendlich gross, und es ist also
\[f(x)=\sum_{\nu}F_{\nu}(x)+G(x),\]
wo \(G(x)\) wieder eine ganze Function von \(x\) bedeutet.

Bringt man
\[G(x)\text{ auf die Form }\sum_{\nu}g_{\nu}(x),\]
in der Art, dass \(g_1(x)\), \(g_2(x)\), \(\ldots\) ganze und rationale Functionen von \(x\) sind, so hat man
\[f(x)=\sum_{\nu}\left(F_{\nu}(x)+g_{\nu}(x)\right).\]

\Sp{Es lässt sich also jede eindeutige analytische Function \(f(x)\), für die im Endlichen keine wesentliche singuläre Stelle existirt, als eine Summe von rationalen Functionen der Veränderlichen \(x\) dergestalt ausdrücken, dass jede dieser Functionen im Endlichen nur eine \(\infty\)-Stelle hat.}

Dies war bisher nur für die rationalen und für einige bestimmte transcendente Functionen einer Veränderlichen bekannt.

\Head{\SecKey{B2-s3}3.}
Aus den beiden in (\Go{or-B2-s1}{1}, \Go{or-B2-s2}{2}) entwickelten Sätzen leitet man leicht die folgenden ab.

\SecKey{B2-i420}A. Es seien gegeben

1) eine bestimmte Grösse \(c\) und eine unendliche Reihe von \(c\) verschiedener Grössen:
\[a_1,a_2,a_3,\ldots,\]
unter denen keine zwei gleiche sich finden, und die der Bedingung
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}=c\]
genügen; und

2) eine unendliche Reihe rationaler Functionen:
\[f_1(x),f_2(x),f_3(x),\ldots,\] \NFolio{WE86}{62}von denen \(f_{\nu}(x)\) nur an der Stelle \((x=a_{\nu})\) unendlich gross wird, und für \(x=c\) verschwindet.

Dann lässt sich stets eine eindeutige analytische Function \(F(x)\) mit der einen wesentlichen singulären Stelle \(c\) bilden, welche nur an den Stellen \(a_1\), \(a_2\), \(a_3\), \(\ldots\) gleich \(\infty\) wird, und zwar so, dass
\[F(x)-f_{\nu}(x)\]
an der Stelle \((x=a_{\nu})\) einen endlichen Werth hat.

Diese Function \(F(x)\) kann dargestellt werden in der Form
\[\sum_{\nu=1}^{\infty}F_{\nu}(x),\]
wo \(F_{\nu}(x)\) eine in der Form
\[f_{\nu}(x)+G_{\nu}\left(\frac{1}{x-c_{\nu}}\Sic{99}\right)\]
ausdrückbare rationale Function bezeichnet.

\SecKey{B2-i425}B. \Sp{Jede eindeutige analytische Function \(f(x)\) mit nur einer wesentlich singulären Stelle \(c\) lässt sich als eine Summe von rationalen Functionen der Veränderlichen \(x\) dergestalt ausdrücken, dass jede dieser Functionen nicht mehr als eine von \(c\) verschiedene \(\infty\)-Stelle hat.}

Diese Sätze ergeben sich aus den in (\Go{or-B2-s1}{1}, \Go{or-B2-s2}{2}) bewiesenen, wenn man
\[\frac{1}{x-c}=x'\]
setzt, und dann \(f(x)\) als Function von \(x'\) betrachtet.

Der Satz B reiht sich den in \Go{or-B1-s2}{§§ 2}, \Go{or-B1-s3}{3} meiner oben angeführten Abhandlung entwickelten Sätzen an.

\NFolio{WE86}{63}\Head{\SecKey{B2-s4}4.}
In der genannten Abhandlung habe ich (\Go{or-B1-s7}{§ 7}) für eine eindeutige analytische Function einer Veränderlichen \(x\) mit \(n\) wesentlichen singulären Stellen \((c_1,\ldots c_n)\) zwei allgemeine Ausdrücke aufgestellt, nämlich
\[\frac{\sum\limits_{\lambda=1}^{n}G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}{\sum\limits_{\lambda=1}^{n}G_{n+\lambda}\left(\frac{1}{x-c_{\lambda}}\right)},\tag*{1)}\]
\[\EqKey{or-eq-429-2}\frac{\prod\limits_{\lambda=1}^{n}G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}{\prod\limits_{\lambda=1}^{n}G_{n+\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}.R^{*}(x),\tag*{2)}\]
wo \(R^{*}(x)\) eine rationale Function von \(x\), die nur an den Stellen \(c_1,\ldots c_n\) Null und unendlich gross wird, bedeutet.

Bezeichnet man mit \(F(x;c)\) eine eindeutige analytische Function von \(x\) mit der einen wesentlichen singulären Stelle \(c\), so lässt sich der Ausdruck \Go{or-eq-429-2}{(2)} auf die Form
\[\prod_{\lambda=1}^{n}F_{\lambda}(x;c_{\lambda})\tag*{2a)}\]
bringen.

Nun stellt aber auch der Ausdruck
\[\EqKey{or-eq-431-3}\sum_{\lambda=1}^{n}F_{\lambda}(x;c\Sic{100})\tag*{3)}\]
eine eindeutige Function mit \(n\) wesentlichen singulären Stellen \((c_1,\ldots c_n)\) dar; es konnte aber mit den in der genannten Abhandlung angewandten Hülfsmitteln nicht bewiesen werden, dass \Sp{jede} solche Function, wie ich jetzt mit Hülfe des Satzes \Go{or-B2-i420}{(3, A)} zeigen will, in der vorstehenden Form \Go{or-eq-431-3}{(3)} ausgedrückt werden kann.

Es sei \(f(x)\) irgend eine Function von der in Rede stehenden Beschaffenheit, so zerlege man das Gebiet der Veränderlichen \(x\) dergestalt \NFolio{WE86}{64}in \(n\) Theile, dass im Innern eines jeden eine der Stellen \(c_1,\ldots c_n\) liegt, und zugleich an der Grenze zwischen zwei Theilen \(F\Sic{101}(x)\) überall einen endlichen Werth hat. Derjenige Theil, in welchem \(c_{\lambda}\) liegt, werde mit \(C_{\lambda}\) bezeichnet. Angenommen nun, es enthalte, für einen bestimmten Werth von \(\lambda\), \(C_{\lambda}\) unendlich viele ausserwesentliche singuläre Stellen der betrachteten Function:
\[a_1^{(\lambda)},a_2^{(\lambda)},a_3^{(\lambda)},\ldots,\]
so darf vorausgesetzt werden, es seien dieselben so geordnet, dass
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}^{(\lambda)}=c_{\lambda}.\]

Bestimmt man dann eine Reihe rationaler Functionen
\[f_1^{(\lambda)}(x),f_2^{(\lambda)}(x),f_3^{(\lambda)}(x),\ldots\]
dergestalt, dass \(f_{\nu}^{(\lambda)}(x)\) nur an der Stelle \((x=a_{\nu}^{(\lambda)})\) unendlich gross wird, die Differenz
\[f(x)-f_{\nu}^{(\lambda)}(x)\]
aber an derselben Stelle einen endlichen Werth hat, und überdies \(f_{\nu}^{(\lambda)}(x)\) für \(x=c\Sic{102}\) verschwindet; so lässt sich nach \Go{or-B2-i420}{(3, A)} eine eindeutige Function \(F^{(\lambda)}(x)\) mit der einen wesentlichen singulären Stelle \(c_{\lambda}\) herstellen, welche nur an den Stellen \(a_1^{(\lambda)}\), \(a_2^{(\lambda)}\), \(a_3^{(\lambda)}\), \(\ldots\) unendlich gross wird, und zwar so, dass die Differenz
\[F^{(\lambda)}(x)-f_{\nu}^{(\lambda)}(x)\]
an der Stelle \((x=a_{\nu}^{(\lambda)})\) einen endlichen Werth hat. Daraus folgt dann, dass die Function
\[f(x)-F^{(\lambda)}(x)\]
im Innern und an der Grenze von \(C_{\lambda}\) ausser \(c_{\lambda}\) keine singuläre Stelle besitzt.

Enthält ferner \(C_{\lambda}\) nur eine endliche Anzahl ausserwesentlicher singulärer Stellen der Function \(F\Sic{103}(x)\):
\[a_1^{(\lambda)},a_2^{(\lambda)},\ldots\] \NFolio{WE86}{65}so setze man
\[F^{(\lambda)}(x)=f_1^{(\lambda)}(x)+f_2^{(\lambda)}(x)+\cdots,\]
wo die Functionen \(f_1^{(\lambda)}(x)\), \(f_2^{(\lambda)}(x)\), \(\ldots\) dieselbe Bedeutung haben wie vorhin, so wird \(F^{(\lambda)}(x)\) nur an den Stellen \(a_1^{(\lambda)}\), \(a_2^{(\lambda)}\), \(\ldots\) unendlich gross, und es besitzt auch in diesem Falle die Function
\[f(x)-F^{(\lambda)}(x)\]
im Innern und an der Grenze von \(C_{\lambda}\) ausser \(c_{\lambda}\) keine singuläre Stelle.

In dem Falle endlich, wo \(C_{\lambda}\) keine ausserwesentliche Stelle der Function \(f(x)\) enthält, setze man
\[F^{(\lambda)}(x)=0.\]
Sind auf diese Weise die Functionen \(F^{(1)}(x),\ldots F^{(n)}(x)\) bestimmt, so ist der Ausdruck
\[f(x)-\sum_{\lambda=1}^{n}F^{(\lambda)}(x)\]
eine eindeutige Function von \(x\), die keine anderen (wesentlichen oder ausserwesentlichen) singulären Stellen als \(c_1,\ldots c_n\) besitzt, und somit (nach \Go{or-B1-s5}{§ 5} der g. Abhdlg.) in der Form
\[\sum_{\lambda=1}^{n}G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\]
dargestellt werden kann, wo \(G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\) eine ganze Function von \(\frac{1}{x-c_{\lambda}}\) bezeichnet.

Setzt man nun
\[f_{\lambda}^{(x;c_{\lambda})}\Sic{104}=F^{(\lambda)}(x)+G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right),\]
so ist
\[f(x)=\sum_{\lambda=1}^{n}f_{\lambda}^{(x;c_{\lambda})}\Sic{105}.\] \NFolio{WE86}{66}Da die Functionen \(F^{(\lambda)}(x)\), \(G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\) im Gebiete der Veränderlichen \(x\) keine von \(c_{\lambda}\) verschiedene wesentliche singuläre Stelle besitzen, so gilt dies auch von der Function \(f_{\lambda}(x;c_{\lambda})\); für diese aber ist in Folge der Voraussetzung, dass \(F\Sic{106}(x)\) \(n\) wesentliche singuläre Stellen besitze, \(c_{\lambda}\) nothwendig eine solche Stelle.

Zu bemerken ist, dass nicht zwei der Functionen
\[f_1(x;c_1),\ldots f_n(x;c_n)\]
eine gemeinschaftliche \(\infty\)-Stelle haben.

Der im Vorstehenden mit Hülfe des in \Go{or-B2-s1}{(1)} mitgetheilten \Sp{Mittag-Leffler}'schen Theorems begründete Satz ist in meiner Abhandlung bloss für den Fall bewiesen worden, wo die Function \(F\Sic{107}(x)\) ausserwesentliche singuläre Stellen entweder gar nicht oder nur in endlicher Anzahl besitzt. (S. \Go{or-B1-s5}{§ 5} d. g. Abhdl.)

Stellt man jede der Functionen \(f_{\lambda}(x;c_{\lambda})\) in der oben \Go{or-B2-i425}{(3, B)} angegebenen Gestalt dar, so ergiebt sich ein neuer allgemeiner Ausdruck einer eindeutigen analytischen Function \(f(x)\) mit einer endlichen Anzahl\Sic{108} singulärer Stellen in der Form einer unendlichen Reihe, deren Glieder sämmtlich rationale Functionen der Veränderlichen \(x\) sind. Diese Reihe convergirt gleichmässig für alle Werthe von \(x\), welche einem Bereiche angehören, der weder im Innern noch an der Grenze eine der singulären Stellen der Function \(f(x)\) enthält.

\selectlanguage{german}\frenchspacing
\UnitStart{B3}{No. 5.3}{5.3. Zur Functionenlehre (1880)}
\Source{Berlin: Julius Springer, 1886, pp.~67--101}
\PaperTitle{\NFolio{WE86}{69}Zur Functionenlehre.}
\Center{Aus dem Monatsbericht der Königl. Akademie der Wissenschaften zu Berlin vom August 1880.}
\noindent Im Nachstehenden theile ich einige auf unendliche Reihen, deren Glieder rationale Functionen einer Veränderlichen sind, sich beziehende Untersuchungen mit, welche hauptsächlich den Zweck haben, gewisse, bisher --- so viel ich weiss --- nicht beachtete Eigenthümlichkeiten, die solche Reihen darbieten können und deren Kenntniss für die Functionenlehre von Wichtigkeit ist, klar zu stellen.

\Head{\SecKey{B3-s1}1.}
Es seien unendlich viele rationale Functionen einer Veränderlichen \(x\) in bestimmter Aufeinanderfolge gegeben:
\[f_0(x),f_1(x),f_2(x),\ldots\]
Die Gesammtheit derjenigen Werthe von \(x\), für welche die Reihe
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
einen endlichen Werth hat, nenne ich den Convergenzbereich dieser Reihe. Lässt sich ferner für eine bestimmte Stelle \(a\) dieses Bereichs eine positive Grösse \(\rho\) so annehmen, dass die Reihe für die der Bedingung
\[|x-a|\leqq\rho\] \NFolio{WE86}{70}entsprechenden Werthe von \(x\) gleichmässig\Fn{Eine unendliche Reihe \[\sum_{\nu=0}^{\infty}f_{\nu},\] deren Glieder Functionen beliebig vieler Veränderlichen sind, convergirt in einem gegebenen Theile (\(\mathrm{B}\)) ihres Convergenzbereichs gleichmässig, wenn sich nach Annahme einer beliebig kleinen positiven Grösse \(\delta\) stets eine ganze Zahl \(m\) so bestimmen lässt, dass der absolute Betrag der Summe \[\sum_{\nu=n}^{\infty}f_{\nu},\] für jeden Werth von \(n\), der \(\geqq m\), und für jedes dem Bereiche \(\mathrm{B}\) angehörige Werthsystem der Veränderlichen kleiner als \(\delta\) ist. Soll die Reihe in demselben Bereiche zugleich unbedingt convergent sein, d. h. bei jeder Anordnung ihrer Glieder denselben Werth haben, so muss es, wie man auch \(\delta\) annehmen möge, stets möglich sein, aus der Reihe eine endliche Anzahl von Gliedern so auszusondern, dass die Summe von beliebig vielen der übrigbleibenden für jedes der betrachteten Werthsysteme der Veränderlichen kleiner als \(\delta\) ist. Diese Bedingung ist sicher erfüllt, wenn es eine Reihe bestimmter positiver Grössen \[g_0,g_1,g_2,\cdots\] giebt, für die sich feststellen lässt, dass an jeder Stelle des Bereichs \(\mathrm{B}\) \[|f_{\nu}|\leqq g_{\nu},\quad (\nu=0,\ldots\infty)\] und die Summe \[\sum_{\nu=0}^{\infty}g_{\nu}\] einen endlichen Werth hat. --- Aus der gegebenen Definition der gleichmässigen Convergenz folgt u. A. unmittelbar, dass, wenn die betrachtete Reihe in mehreren Theilen ihres Convergenzbereichs gleichmässig convergirt, dasselbe auch für den aus diesen Theilen zusammengesetzten Bereich gilt.} convergirt, so will ich sagen, die Reihe convergire gleichmässig in der Nähe der Stelle \(a\). Die Grösse \(\rho\) hat dann eine obere Grenze; ist diese \(R\), so möge --- in Beziehung auf die betrachtete Reihe --- die Gesammtheit derjenigen Werthe von \(x\), für welche
\[|x-a|<R\]
ist, die Umgebung von \(a\), und \(R\) deren Halbmesser genannt werden. Nimmt man in dieser Umgebung eine Stelle beliebig an, so ist klar, dass auch in der Nähe der letzteren die Reihe gleichmässig convergirt. Daraus ergiebt sich, dass die Gesammtheit der Stellen, in deren Nähe die Reihe gleichmässig convergirt, in der Ebene der Veränderlichen \(x\) \NFolio{WE86}{71}durch eine einfache\Fn{d. h. eine Fläche, die durch keinen Punkt mehr als einmal hindurchgeht.} Fläche repräsentirt wird, welche aber aus mehreren, von einander getrennten Stücken bestehen kann.

Angenommen nämlich, es gebe überhaupt Stellen der in Rede stehenden Art, deren Gesammtheit mit \(A\) bezeichnet werde, so denke man sich eine von ihnen willkürlich angenommen, in der Umgebung derselben eine beliebige zweite, in der Umgebung dieser eine dritte, u. s. w. Die Gesammtheit der Stellen von \(A\), zu denen man auf diese Weise gelangen kann, ist dann ein in der Ebene der Grösse \(x\) durch ein zusammenhangendes Stück derselben repräsentirtes Continuum (\(A_1\)), dessen Begrenzung aus einzelnen Punkten, aus einer oder aus mehreren Linien, und auch aus einzelnen Punkten und Linien zugleich bestehen kann. Möglicherweise existiren nun ausserhalb \(A_1\) noch Stellen von \(A\), dann giebt es mindestens noch ein zweites Continuum (\(A_2\)) von derselben Beschaffenheit wie \(A_1\), das ebenfalls ein Bestandtheil von \(A\) ist und mit \(A_1\) keine Stelle gemeinschaftlich hat --- was jedoch nicht ausschliesst, dass die Begrenzungen von \(A_1\) und \(A_2\) theilweise oder ganz zusammenfallen. Existiren ferner noch Stellen von \(A\), die weder in \(A_1\) noch in \(A_2\) liegen, so giebt es mindestens noch ein drittes Continuum (\(A_3\)) von derselben Beschaffenheit wie \(A_1\), \(A_2\), das gleichfalls ein Bestandtheil von \(A\) ist und mit den beiden ersten keine Stelle gemein hat. U. s. w.

Nachdem so festgestellt ist, wie der Bereich \(A\) möglicherweise gestaltet ist, kann leicht an Beispielen gezeigt werden, dass die angegebenen verschiedenen Fälle auch wirklich vorkommen. Es genügt hier die beiden Reihen
\[\sum_{\nu=0}^{\infty}x^{\nu},\quad \sum_{\nu=0}^{\infty}\left(\frac{1}{x^{\nu}+x^{-\nu}}\right)\]
anzuführen. Für die erstere bilden den Bereich \(A\) alle diejenigen Werthe von \(x\), die ihrem absoluten Betrage nach kleiner als \(1\) sind, für die anderen\Sic{109} ausser denselben Werthen auch alle diejenigen, die ihrem absoluten Betrage nach grösser als \(1\) sind; es besteht also \(A\) in dem ersten Falle aus einem zusammenhangenden Stücke, in dem anderen aus zwei solchen Stücken, die keine Stelle gemein haben. Beispiele von Reihen der hier betrachteten Art, für welche der Bereich \(A\) aus mehr als zwei Stücken besteht, werden später vorkommen.

Es ist ferner noch Folgendes nachzuweisen.

Angenommen, es convergire die betrachtete Reihe gleichmässig in der Nähe jeder Stelle, die im Innern oder an der Grenze eines gegebenen \NFolio{WE86}{72}zusammenhangenden Bereichs (\(\mathrm{B}\)) liegt, so convergirt sie auch in dem ganzen Bereiche gleichmässig.

Sind \(a\), \(a'\) irgend zwei Stellen des Bereichs \(A\), von denen \(a'\) in der Umgebung von \(a\) liegt, und ist \(R\) der Halbmesser der letzteren, \(D=|a'-a|\) der Abstand der beiden Stellen, so folgt aus den gegebenen Definitionen unmittelbar, dass der Halbmesser (\(R'\)) der Umgebung von \(a'\) nicht kleiner als \(R-D\) sein kann. Ist \(D<\frac{1}{2}R\), so ist also \(R'>\frac{1}{2}R\), und es liegt \(a\) in der Umgebung von \(a'\); mithin muss \(R\geqq R'-D\) sein, \(R'\) also zwischen
\[R-D\text{ und }R+D\]
liegen. Wenn daher die Stelle \(a\) in \(A\) ihre Lage stetig ändert, so ändert sich auch der zugehörige Werth von \(R\) stetig. Daraus folgt weiter, dass die untere Grenze \(R_0\) derjenigen Werthe von \(R\), die diese Grösse im Bereiche \(B\) annehmen kann, mindestens an \Sp{einer} im Innern oder an der Grenze dieses Bereiches liegenden Stelle wirklich erreicht wird, und dass daher \(R_0\) nicht gleich Null ist. Deshalb kann \(B\) in eine endliche Anzahl von Theilen dergestalt zerlegt werden, dass in jedem einzelnen Theile der grösste Abstand zweier Stellen kleiner als \(R_0\) ist. Jeder solcher Theil liegt dann ganz in der Umgebung einer in ihm willkürlich angenommenen Stelle; für die demselben angehörigen Werthe von \(x\) convergirt also die betrachtete Reihe gleichmässig, woraus nach dem oben Bemerkten die Richtigkeit des ausgesprochenen Satzes sich unmittelbar ergiebt.

Eine Reihe der in Rede stehenden Art kann so beschaffen sein, dass sie in der Nähe \Sp{jeder} im \Sp{Innern} ihres Convergenzbereichs liegenden Stelle gleichmässig convergirt. Im Folgenden werde ich ausschliesslich Reihen von dieser Beschaffenheit untersuchen. Wenn man nämlich von der Reihe
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
nur weiss, dass es im Gebiete der Veränderlichen \(x\) einen zusammenhangenden Bereich giebt, in welchem die Reihe convergirt, so lässt sich daraus allein nicht einmal folgern, dass ihr Werth in demselben Bereiche eine stetige Function von \(x\) sei. Macht man aber die angegebene Voraussetzung, so lässt sich zeigen, \Sp{dass die Reihe in jedem der im Vorstehenden definirten Stücke \((A_1,\ldots)\) ihres Convergenzbereiches \NFolio{WE86}{73}im Allgemeinen einen eindeutigen Zweig einer monogenen analytischen Function von \(x\), und in besondern Fällen eine solche Function vollständig darstellt.}

Hierzu ist ein Hülfssatz erforderlich, den ich zunächst anführen und beweisen will.

\Head{\SecKey{B3-s2}2.}
„Es seien unendlich viele Potenzreihen einer Veränderlichen \(x\), welche Potenzen dieser Grösse mit ganzen, positiven und negativen Exponenten in beliebiger Anzahl enthalten, in bestimmter Aufeinanderfolge gegeben:
\[P_0(x),P_1(x),P_2(x),\ldots;\]
und es sei möglich, zwei reelle Grössen \(R\), \(R'\), von denen \(R'>R\), \(R\geqq 0\) ist, so anzunehmen, dass für die der Bedingung
\[R<|x|<R'\]
entsprechenden Werthe von \(x\) nicht nur jede einzelne der gegebenen Reihen, sondern auch die Summe
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)\]
convergirt, und zwar die letztere für alle diejenigen Werthe der Veränderlichen, die denselben absoluten Betrag haben, gleichmässig. Dann hat, wenn
\[A_{\mu}^{(\nu)}\]
der Coëfficient von \(x^{\mu}\) in \(P_{\nu}(x)\) ist, die Summe
\[\sum_{\nu=0}^{\infty}A_{\mu}^{(\nu)}\]
für jeden Werth von \(\mu\) einen bestimmten endlichen Werth, der mit \(A_{\mu}\) bezeichnet werde, und es lässt sich zeigen, dass für jeden Werth von \(x\), dessen absoluter Betrag grösser als \(R\) und kleiner als \(R'\) ist, die Reihe
\[\sum_{\mu}A_{\mu}x^{\mu}\] \NFolio{WE86}{74}convergirt und die Gleichung
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)=\sum_{\mu}A_{\mu}x^{\mu}\]
besteht.“

Es sei \(r\) irgend eine bestimmte, zwischen \(R\) und \(R'\) enthaltene positive Grösse, und \(k\) eine beliebige andere, so kann in Folge der hinsichtlich der Convergenz der Reihe
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)\]
gemachten Voraussetzung eine ganze positive Zahl \(m\) so angenommen werden, dass für jeden Werth von \(x\), dessen absoluter Betrag gleich \(r\) ist, und für jede ganze Zahl \(n\), die \(\geqq m\), der absolute Betrag der Summe
\[\sum_{\nu=n}^{\infty}P_{\nu}(x)\]
kleiner als \(\frac{1}{2}k\), und deshalb für jede Zahl \(n'\), die \(\geqq n\),
\[\left|\sum_{\nu=n}^{n'}P_{\nu}(x)\right|<k\]
ist. Man hat aber
\[\sum_{\nu=n}^{n'}P_{\nu}(x)=\sum_{\mu}\left\{\sum_{\nu=n}^{n'}A_{\mu}^{(\nu)}.x^{\mu}\right\},\]
und es ist deshalb nach einem bekannten Satze für jeden ganzzahligen Werth von \(\mu\)
\[\left|\sum_{\nu=n}^{n'}A_{\mu}^{(\nu)}\right|<kr^{-\mu}.\]
Demgemäss hat die Summe
\[\sum_{\nu=0}^{\infty}A_{\mu}^{(\nu)}\]
einen bestimmten endlichen Werth, der mit \(A_{\mu}\) bezeichnet werde.

Nun nehme man zwei positive Grössen \(r_1\), \(r_2\) so an, dass
\[R<r_1<r<r_2<R',\] \NFolio{WE86}{75}so kann man der Zahl \(n\) einen solchen Werth geben, dass
\[\left|\sum_{\nu=n}^{n'}A_{\mu}^{(\nu)}\right|\]
auch kleiner als jede der beiden Grössen
\[kr_1^{-\mu},\quad kr_2^{-\mu}\]
ist; woraus folgt:
\[\left|\sum_{\nu=n}^{\infty}A_{\mu}^{(\nu)}\right|\leqq kr_1^{-\mu},\]
\[\left|\sum_{\nu=n}^{\infty}A_{\mu}^{(\nu)}\right|\leqq kr_2^{-\mu}.\]
Hiernach hat man, wenn
\[\sum_{\nu=0}^{n-1}A_{\mu}^{(\nu)}=A_{\mu}',\quad \sum_{\nu=n}^{\infty}A_{\mu}^{(\nu)}=A_{\mu}''\]
gesetzt, und der Veränderlichen \(x\) ein Werth, dessen absoluter Betrag gleich \(r\) ist, beigelegt wird,
\[\sum_{\mu=-1}^{-\infty}\left|A_{\mu}''x^{\mu}\right|\leqq k\sum_{\mu=-1}^{-\infty}\left(\frac{r}{r_1}\right)^{\mu},\]
\[\sum_{\mu=0}^{+\infty}\left|A_{\mu}''x^{\mu}\right|\leqq k\sum_{\mu=0}^{+\infty}\left(\frac{r}{r_2}\right)^{\mu},\]
und somit
\[\sum_{\mu=-\infty}^{+\infty}\left|A_{\mu}''x^{\mu}\right|\leqq k\left(\frac{r_1}{r-r_1}+\frac{r_2}{r_2-r}\right).\]
Die Reihe
\[\sum_{\mu}A_{\mu}''x^{\mu}\]
ist also unbedingt convergent, und da
\[\sum_{\nu=0}^{n-1}P_{\nu}(x)=\sum_{\mu}A_{\mu}'x^{\mu},\] \NFolio{WE86}{76}so gilt dasselbe auch von der Reihe
\[\sum_{\mu}A_{\mu}x^{\mu}.\]
Man hat ferner
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)-\sum_{\mu}A_{\mu}x^{\mu}=\sum_{\nu=n}^{\infty}P_{\nu}(x)-\sum_{\mu}A_{\mu}''x^{\mu},\]
und somit
\[\left|\sum_{\nu=0}^{\infty}P_{\nu}(x)-\sum_{\mu}A_{\mu}x^{\mu}\right|\leqq k+k\left(\frac{r_1}{r-r_1}+\frac{r_2}{r_2-r}\right).\]
Da man nun für jeden bestimmten Werth von \(x\), dessen absoluter Betrag (\(r\)) zwischen \(R\) und \(R'\) enthalten ist, zunächst \(r_1\), \(r_2\) der angegebenen Bedingung gemäss, und dann \(k\) so annehmen kann, dass
\[k+k\left(\frac{r_1}{r-r_1}+\frac{r_2}{r_2-r}\right)\]
kleiner ist als eine beliebige gegebene Grösse, so folgt, dass für jeden der Bedingung
\[R<|x|<R'\]
entsprechenden Werth von \(x\) nicht nur die Reihe
\[\sum_{\mu}A_{\mu}x^{\mu}\]
convergirt, sondern auch die Gleichung
\[\sum_{\mu}A_{\mu}x^{\mu}=\sum_{\nu=0}^{\infty}P_{\nu}(x)\]
besteht; w. z. b. w.

\SecKey{B3-s3}\Sic{110} Es sei jetzt
\[F(x)=\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
irgend eine Reihe von der am Schlusse des \Go{or-B3-s1}{§ 1} angegebenen Beschaffenheit, und es werde mit \(A'\) eines der Stücke bezeichnet, aus denen nach der vorangegangenen Auseinandersetzung der Convergenzbereich der Reihe besteht.

\NFolio{WE86}{77}Nimmt man dann in \(A'\) eine Stelle \(a_0\) willkürlich an, und beschränkt die Veränderliche \(x\) auf die Umgebung von \(a_0\), so lässt sich nicht nur jede der Functionen \(f_{\nu}(x)\), sondern nach dem vorhergehenden Satze auch die Summe derselben durch eine gewöhnliche Potenzreihe von \(x-a_0\), die mit
\[\mathfrak{P}_0(x-a_0)\]
bezeichnet werde, und die ich ein „Element“ der Function \(F(x)\) nenne, ausdrücken.“\Fn{Hierzu bemerke ich, dass nach dem Satze des v. § der Coëfficient von \((x-a_0)^{\mu}\) gleich \[\frac{1}{\mu!}\sum_{\nu=0}^{\infty}\left[\frac{d^{\mu}f_{\nu}(x)}{dx^{\mu}}\right]_{(x=a_0)}\] ist. Die Function \(F(x)\) hat also in \(A'\) Ableitungen jeder Ordnung, und es ist \[\frac{d^{\mu}F(x)}{dx^{\mu}}=\sum_{\nu=0}^{\infty}\frac{d^{\mu}f_{\nu}(x)}{dx^{\mu}}.\] Es ist ferner leicht zu zeigen, dass auch die Reihe auf der rechten Seite dieser Gleichung in der Nähe jeder Stelle von \(A'\) gleichmässig convergirt, und somit dieselbe Beschaffenheit wie die gegebene hat.}

Nimmt man ferner in der Umgebung von \(a_0\) eine zweite Stelle (\(a_1\)) an, und ist \(\mathfrak{P}_1(x-a_1)\) das zu dieser gehörige Element von \(F(x)\), so hat man für diejenigen Werthe von \(x\), die in der Umgebung von \(a_0\) sowohl als von \(a_1\) liegen,
\[\mathfrak{P}_1(x-a_1)=\mathfrak{P}_0(x-a_0),\quad \mathfrak{P}_0(x-a_0)=\sum_{\mu=0}^{\infty}\mathfrak{P}_0^{(\mu)}(a_1-a_0)\frac{(x-a_1)^{\mu}}{\mu!},\]
wo
\[\mathfrak{P}_0^{(\mu)}(x-a_0)=\frac{d^{\mu}\mathfrak{P}_0(x-a_0)}{dx^{\mu}}.\]
Daraus folgt, dass der Coëfficient von \((x-a_1)^{\mu}\) in \(\mathfrak{P}_1(x-a_1)\) mit dem entsprechenden Coëfficienten der Entwicklung von \(\mathfrak{P}_0(x-a_0)\) nach Potenzen von \((x-a_1)\) übereinstimmen muss.

Nun kann man, wenn \(a\) eine beliebige Stelle in \(A'\) ist, zwischen \(a_0\) und \(a\) eine Reihe von Stellen
\[a_1,a_2,\ldots a_n\] \NFolio{WE86}{78}so einschalten, dass \(a_1\) in der Umgebung von \(a_0\), \(a_2\) in der Umgebung von \(a_1\), u. s. w. und schliesslich \(a\) in der Umgebung von \(a_n\) liegt.

Dann hat man, wenn
\[\mathfrak{P}_1(x-a_1),\mathfrak{P}_2(x-a_2),\ldots\mathfrak{P}_n(x-a_n),\mathfrak{P}(x-a)\]
die zu den Stellen \(a_1\), \(a_2\), \(\ldots\) \(a_n\), \(a\) gehörigen Elemente der Function \(F(x)\) sind,
\[\begin{aligned}\mathfrak{P}_1(x-a_1)&=\sum_{\mu=0}^{\infty}\mathfrak{P}_0^{(\mu)}(a_1-a_0)\frac{(x-a_1)^{\mu}}{\mu!}\\ \mathfrak{P}_2(x-a_2)&=\sum_{\mu=0}^{\infty}\mathfrak{P}_1^{(\mu)}(a_2-a_1)\frac{(x-a_2)^{\mu}}{\mu!}\\ &\text{u. s. w.}\\ \mathfrak{P}(x-a)&=\sum_{\mu=0}^{\infty}\mathfrak{P}_n^{(\mu)}(a-a_n)\frac{(x-a)^{\mu}}{\mu!}.\end{aligned}\]

Es besteht also in dem Bereich \(A'\) zwischen den Elementen der betrachteten Function ein solcher Zusammenhang, dass aus \Sp{einem} beliebig angenommenen Elemente jedes andere durch ein bestimmtes Rechnungsverfahren abgeleitet werden kann. Für die dem genannten Bereich angehörigen Werthe von \(x\) ist also die Function völlig bestimmt, sobald irgend eines ihrer Elemente gegeben ist.

Möglicherweise erstreckt sich, wenn die Stelle \(a\) der Begrenzung von \(A'\) hinlänglich nahe angenommen wird, der Convergenzbezirk der Reihe \(\mathfrak{P}(x-a)\) über \(A'\) hinaus. In diesem Falle (der sogar der gewöhnliche ist) existiren unendlich viele, aus \(\mathfrak{P}_0(x-a_0)\) durch das beschriebene Verfahren ableitbare Potenzreihen \(\mathfrak{P}'(x-a')\), deren Convergenzbezirke ganz oder theilweise ausserhalb \(A'\) liegen, und aus diesen können dann möglicherweise durch dasselbe Verfahren wieder andere sich ergeben, welche in ihrem Convergenzbezirk auch Stellen von \(A'\) enthalten, aber an diesen andere Werthe wie \(F(x)\) haben. Alle diese Reihen stellen Fortsetzungen der durch die gegebene Reihe \(F(x)\) zunächst für die dem Bezirk \(A'\) angehörigen Werthe von \(x\) definirten Function dar; sie sind, nach der in meinen Vorlesungen über die Anfangsgründe der allgemeinen Functionenlehre eingeführten Terminologie, sämmtlich Elemente einer \Sp{monogenen} analytischen Function, die eindeutig oder mehrdeutig sein kann, aber als vollständig definirt zu betrachten ist, sobald irgend eines ihrer Elemente gegeben ist.

\NFolio{WE86}{79}Wenn der Convergenzbereich der Reihe \(\mathfrak{P}(x-a)\), wie man auch \(a\) annehmen möge, stets ganz in \(A'\) enthalten ist, so kann die durch den Ausdruck \(F(x)\) für den Bereich \(A'\) definirte Function über die Grenzen dieses Bereichs nicht fortgesetzt werden. Es stellt also in diesem Falle --- der wirklich vorkommt, wie weiter unten wird gezeigt werden --- die Reihe, wenn die Veränderliche \(x\) auf den Bereich \(A'\) beschränkt wird, eine eindeutige monogene Function von \(x\) vollständig dar.

Hiernach lässt sich das im Vorstehenden Auseinandergesetzte kurz so, wie am Schlusse von \Go{or-B3-s1}{§ 1} geschehen ist, zusammenfassen.

Hieran knüpft sich nun eine für die Functionenlehre wichtige Frage.

Angenommen, der Convergenzbereich der betrachteten Reihe bestehe aus mehreren Stücken \((A_1,A_2,\ldots)\), so ist es möglich, dass sie in denselben Zweige einer und derselben monogenen Function darstellt. Es fragt sich nun, ob sich dies in allen Fällen so verhält. Muss diese Frage verneint werden, wie dies wirklich der Fall ist, so ist damit bewiesen, \Sp{dass der Begriff einer monogenen Function einer complexen Veränderlichen mit dem Begriff einer durch (arithmetische) Grössenoperationen ausdrückbaren Abhängigkeit sich nicht vollständig deckt.}\Fn{Das Gegentheil ist von \Sp{Riemann} ausgesprochen worden (Grundlagen für die allgemeine Theorie der Functionen einer complexen Grösse, § 19, am Schluss), wobei ich bemerke, dass eine Function eines complexen Arguments, wie sie \Sp{Riemann} definirt, stets auch eine monogene Function ist.} Daraus aber folgt dann, dass mehrere der wichtigsten Sätze der neueren Functionenlehre nicht ohne Weiteres auf Ausdrücke, welche im Sinne der älteren Analysten (\Sp{Euler}, \Sp{Lagrange} u. A.) Functionen einer complexen Veränderlichen sind, dürfen angewandt werden\Fn{Wenn z. B. zwei Ausdrücke \[\sum_{\nu=0}^{\infty}f_{\nu}(x),\quad \sum_{\nu=0}^{\infty}\overline{f}_{\nu}(x)\] der hier betrachteten Art gegeben sind, und es lässt sich zeigen, dass es in der Nähe einer bestimmten, im Innern des Convergenzbereichs sowohl des einen als des andern liegenden Stelle unendlich viele Werthe von \(x\) giebt, für welche die Ausdrücke gleiche Werthe haben, so ist damit festgestellt, dass innerhalb eines bestimmten zusammenhangenden Bereichs der Veränderlichen \(x\) die Gleichung \[\sum_{\nu=0}^{\infty}f_{\nu}(x)=\sum_{\nu=0}^{\infty}\overline{f}_{\nu}(x)\] besteht; es lässt sich aber nicht behaupten, dass dieselbe an allen Stellen des gemeinschaftlichen Convergenzbereichs der beiden Reihen gelte, wofern nicht der Nachweis geführt werden kann, dass beide Ausdrücke in dem genannten Bereich monogene Functionen sind.}.

\NFolio{WE86}{80}Ich habe bereits vor Jahren gefunden --- und in meinen Vorlesungen mitgetheilt --- dass die oben angeführte Reihe
\[F(x)=\sum_{\nu=0}^{\infty}\left(\frac{1}{x^{\nu}+x^{-\nu}}\right),\]
deren Convergenzbereich aus zwei Stücken besteht, zwei verschieden\Sic{111} monogene Functionen, und zwar eine jede vollständig darstellt.

Ist nämlich \(x_0\) irgend ein Werth von \(x\), der den absoluten Betrag \(1\) hat, so lässt sich --- mit Hülfe von Sätzen, welche die Theorie der linearen Transformation der elliptischen \(\vartheta\)-Functionen liefert --- zeigen, dass sich sowohl unter denjenigen Werthen von \(x\), für die \(|x|<1\), als auch unter denen, für die \(|x|>1\), in jeder noch so kleinen Umgebung von \(x_0\) solche finden, für die der absolute Betrag von \(F(x)\) jede beliebig angenommene Grösse übertrifft. Daraus folgt sofort, dass die Reihe in jedem der beiden Stücke ihres Convergenzbereichs eine Function darstellt, die über die Begrenzung des Stückes hinaus nicht fortgesetzt werden kann.

Es blieb indessen, obwohl dies eine Beispiel zur Erledigung der in Rede stehenden Frage ausreichte, noch ein Bedenken übrig.

Die beiden durch die angeführte Reihe ausgedrückten Functionen stehen in einer sehr einfachen Beziehung zu einander, indem
\[F(x^{-1})=F(x)\]
ist. Es war daher der Gedanke nicht abzuweisen, ob nicht überhaupt in dem Falle, wo ein arithmetischer Ausdruck \(F(x)\) in verschiedenen Theilen seines Geltungsbereichs verschiedene monogene Functionen der complexen Veränderlichen \(x\) darstellt, unter diesen ein nothwendiger Zusammenhang bestehe, der bewirke, dass durch die Eigenschaften der einen auch die Eigenschaften der andern bestimmt seien. Wäre dies der Fall, so würde daraus folgen, dass der Begriff der monogenen Function erweitert werden müsste.

Um jeden Zweifel über diesen Punkt zu beseitigen, habe ich mir die Aufgabe gestellt, einen Ausdruck
\[F(x)=\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
von der hier angenommenen Beschaffenheit, der den folgenden Bedingungen genüge, zu bilden: Der Convergenzbereich der Reihe soll aus \(n\) Stücken \NFolio{WE86}{81}\((A_1,A_2,\ldots A_n)\), wie sie oben definirt worden sind, bestehen, und es soll \(F(x)\) in \(A_1\) gleich \(F_1(x)\), in \(A_2\) gleich \(F_2(x)\), \(\ldots\) in \(A_n\) gleich \(F_n(x)\) sein, wo \(F_1(x)\), \(F_2(x)\), \(\ldots\) \(F_n(x)\) \Sp{willkürlich anzunehmende}, für das ganze Gebiet der Veränderlichen \(x\), mit Ausnahme von einzelnen Stellen, definirte eindeutige und monogene Functionen bedeuten.

Zur Lösung dieser Aufgabe stelle ich zunächst einen Ausdruck von der angegebenen Form her, welcher in der Nähe jeder Stelle, wo der reelle Theil von \(x\) nicht gleich Null ist, gleichmässig convergirt und den Werth
\[+1\text{ oder }-1\]
hat, jenachdem der reelle Theil von \(x\) positiv oder negativ ist. Formeln, die in der Theorie der elliptischen Functionen vorkommen, führen zu einem solchen Ausdruck. Bei der nachstehenden Herleitung desselben habe ich jedoch absichtlich aus der genannten Theorie nichts vorausgesetzt.

\Head{\SecKey{B3-s4}4.}
Nimmt man zwei endliche und von Null verschiedene complexe Grössen \((\omega,\omega')\) so an, dass der reelle Theil des Quotienten
\[\frac{\omega'}{\omega i}\]
nicht gleich Null ist, und versteht unter \(\nu\), \(\nu'\) unbeschränkt veränderliche ganze Zahlen, so hat bekanntlich die Summe
\[\sum'_{\nu,\nu'}\left|2\nu\omega+2\nu'\omega'\right|^{-3}\]
einen endlichen Werth, wenn bei der Summation dasjenige Glied, in welchem \(\nu\), \(\nu'\) beide gleich Null sind, fortgelassen wird\Fn{Durch das dem \(\Sigma\) beigefügte Zeichen (\('\)) soll hier und im Folgenden darauf hingewiesen werden, dass unter den Werthen, die der Ausdruck unter dem Summenzeichen annehmen kann, sich einer findet, der \(=\infty\) ist und bei der Summation fortgelassen werden muss.}. Es stellt deshalb --- wie in \Go{or-B1-s2}{§ 2} meiner Abhandlung über die eindeutigen Functionen gezeigt worden ist --- die Reihe
\[\frac{1}{u}+\sum'_{\nu,\nu'}\left\{\frac{1}{u-2\nu\omega-2\nu'\omega'}\left(\frac{4}{2\nu\omega+2\nu'\omega'}\Sic{112}\right)^{2}\right\},\] \NFolio{WE86}{82}welche bei jeder Anordnung ihrer Glieder denselben Werth hat, eine eindeutige analytische Function der Veränderlichen \(u\) --- mit der einen wesentlichen singulären Stelle \(\infty\) --- dar, welche Function hier mit
\[\psi(u,\omega,\omega')\]
bezeichnet werden möge.

Mit Hülfe der bekannten Gleichungen:
\[\begin{aligned}\pi\operatorname{ctg}u\pi&=\frac{1}{u}+\sum'_{\nu}\left(\frac{1}{u-\nu}+\frac{1}{\nu}\right),\\ \pi(\operatorname{ctg}u\pi-\operatorname{cotg}a\pi)&=\sum_{\nu}\left(\frac{1}{u-\nu}-\frac{1}{a-\nu}\right),\text{ wenn }a\text{ keine ganze Zahl},\\ \left(\frac{\pi}{\sin u\pi}\right)^{2}&=\sum_{\nu}\frac{1}{(u-\nu)^{2}},\\ \frac{\pi^{2}}{3}&=\sum'_{\nu}\frac{1}{\nu^{2}}\end{aligned}\]
lässt sich der vorstehende Ausdruck von \(\psi(u,\omega,\omega')\) folgendermassen umgestalten.

Es ist
\[\psi(u,\omega,\omega')=\frac{1}{u}+\sum'_{\nu,\nu'}\left(\frac{1}{u-2\nu\omega-2\nu'\omega'}+\frac{1}{2\nu\omega+2\nu'\omega'}+\frac{u}{(2\nu\omega+2\nu'\omega')^{2}}\right).\]
Die Summe aller Glieder dieser Reihe, in denen \(\nu'=0\), ist:
\[\frac{1}{2\omega}\left\{\frac{2\omega}{u}+\sum'_{\nu}\left(\frac{1}{\frac{u}{2\omega}-\nu}+\frac{1}{\nu}\right)\right\}+\frac{u}{4\omega^{2}}\sum'_{\nu}\frac{1}{\nu^{2}}=\frac{\pi}{2\omega}\operatorname{ctg}\frac{u\pi}{2\omega}+\frac{\pi^{2}}{12\omega^{2}}u.\]
Ferner die Summe aller Glieder, in denen \(\nu'\) einen bestimmten, von Null verschiedenen Werth hat:
\[\begin{aligned}&\frac{1}{2\omega}\sum_{\nu}\left(\frac{1}{\frac{u-2\nu'\omega'}{2\omega}-\nu}-\frac{1}{-\frac{\nu'\omega'}{\omega}-\nu}\right)+\frac{u}{4\omega^{2}}\sum_{\nu}\left(\frac{1}{\frac{\nu'\omega'}{\omega}+\nu}\right)^{2}\\ &=\frac{1}{2\omega}\Sic{113}\left(\operatorname{ctg}\frac{u-2\nu'\omega'}{2\omega}\pi+\operatorname{ctg}\frac{\nu'\omega'}{\omega}\pi\right)+\frac{\pi^{2}u}{4\omega^{2}\sin^{2}\left(\frac{\nu'\omega'}{\omega}\pi\right)}.\end{aligned}\] \NFolio{WE86}{83}Man hat also
\[\begin{aligned} \psi(u, \omega, \omega') = {} & \frac{\pi}{2\omega} \operatorname{ctg} \frac{u\pi}{\omega}\Sic{114} + \frac{\pi}{2\omega} \sum'_{\nu'} \left( \operatorname{ctg} \frac{u-2\nu'\omega'}{2\omega} \pi + \operatorname{ctg} \frac{\nu'\omega'}{\omega} \pi \right) \\ & + \left( \frac{1}{3} + \sum_{\nu'}\Sic{115} \sin^{-2} \left( \frac{\nu\omega'}{\omega}\Sic{116} \pi \right) \right) . \frac{u\pi^{2}}{4\omega}\Sic{117} \end{aligned}\]
oder auch, wenn man unter \(n\) eine ganze positive Zahl versteht, und
\[\eta = \frac{\pi^{2}}{\omega} \left( \frac{1}{12} + \frac{1}{2} \sum_{n=1}^{\infty} \sin^{-2} \left( \frac{n\omega'}{\omega} \pi \right) \right)\]
setzt,
\[\psi(u, \omega, \omega') = \frac{\eta u}{\omega} + \frac{\omega}{2\omega}\Sic{118} \operatorname{ctg} \frac{u\pi}{\omega}\Sic{119} + \frac{\pi}{2\omega} \sum_{n=1}^{\infty} \left( \operatorname{ctg} \frac{u-2n\omega'}{2\omega} \pi + \operatorname{ctg} \frac{u+2n\omega'}{2\omega} \pi \right).\]
Aus dieser Gleichung ergiebt sich:
\[\psi(u+2\omega, \omega, \omega') = \psi(u, \omega, \omega') + 2\eta.\]
Setzt man \(u=-\omega\), und bemerkt, dass \(\psi(u, \omega, \omega')\) eine ungrade Function von \(u\) ist und für \(u=-\omega'\Sic{120}\) nicht \(=\infty\) wird, so giebt die vorstehende Gleichung
\[\eta = \psi(\omega, \omega, \omega'),\]
und man erhält also aus der vorhergehenden Gleichung, wenn man
\[u = \omega'\]
setzt,
\[\begin{aligned} & \omega'\psi(\omega, \omega, \omega') - \omega\psi(\omega', \omega, \omega') \\ & = -\frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{\omega}\Sic{121} + \frac{\pi}{2} \sum_{n=1}^{\infty} \left( \operatorname{ctg} \frac{(2n-1)\omega'}{2\omega} \pi - \operatorname{ctg} \frac{(2n+1)\omega'}{2\omega} \pi \right). \end{aligned}\]
Man hat aber, wenn \(m\) eine beliebige positive ganze Zahl ist,
\[-\frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{\omega}\Sic{122} + \frac{\pi}{2} \sum_{n=1}^{m} \left( \operatorname{ctg} \frac{(2n-1)\omega'}{2\omega} \pi - \operatorname{ctg} \frac{(2n+1)\omega'}{2\omega} \pi \right) = -\frac{\pi}{2} \operatorname{ctg} \frac{(2m+1)\omega'}{2\omega} \pi;\] \NFolio{WE86}{84}es ist also der Ausdruck auf der rechten Seite der vorhergehenden Gleichung gleich der Grenze, der sich
\[-\frac{\pi}{2} \operatorname{ctg} \frac{(2m+1)\omega'}{\omega}\Sic{123} \pi = \frac{e^{\frac{(2m+1)\omega'}{\omega i}\pi} + e^{-\frac{(2m+1)\omega'}{\omega i}\pi}}{e^{\frac{(2m+1)\omega'}{\omega i}\pi} - e^{-\frac{(2m+1)\omega'}{\omega i}\pi}}\Sic{124} \cdot \frac{\pi i}{2}\]
nähert, wenn \(m\) unendlich gross wird. Diese Grenze aber hat den Werth
\[\frac{\pi i}{2} \text{ oder } -\frac{\pi i}{2},\]
jenachdem der reelle Theil von \(\frac{\omega'}{\omega i}\) positiv oder negativ ist.

Es geht ferner aus dem ursprünglichen Ausdruck von \(\psi(u, \omega, \omega')\), da derselbe sich nicht ändert, wenn man gleichzeitig
\[\nu' \text{ für } \nu, \text{ und } -\nu \text{ für } \nu'\]
setzt, die Gleichung
\[\psi(u, \omega, \omega') = \psi(u, \omega', -\omega)\]
hervor. Man hat also:
\[\omega'\psi(\omega, \omega, \omega') - \omega\psi(\omega', \omega', -\omega) = \pm \frac{\pi i}{2},\]
wo das obere oder das untere Zeichen gilt, jenachdem der reelle Theil von \(\frac{\omega'}{\omega i}\) positiv oder negativ ist.

Es gilt ferner, wenn \(c\) eine beliebige Grösse ist, die Gleichung
\[\psi(u, \omega, \omega') = c\psi(cu, c\omega, c\omega'),\]
woraus sich, wenn \(c = \frac{1}{\omega}\) gesetzt wird,
\[\psi(\omega, \omega, \omega') = \frac{1}{\omega} \psi\left(1, 1, \frac{\omega'}{\omega}\right)\]
ergiebt. Ebenso ist
\[\psi(\omega', \omega', -\omega) = \frac{1}{\omega'} \psi\left(1, 1, -\frac{\omega}{\omega'}\right),\]
und man hat also
\[\frac{\omega'}{\omega i} \psi\left(1, 1, \frac{\omega'}{\omega}\right) + \frac{\omega i}{\omega'} \psi\left(1, 1, -\frac{\omega}{\omega'}\right) = \pm \frac{\pi}{2}.\] \NFolio{WE86}{85}Setzt man nun
\[\frac{\omega'}{\omega i} = x,\]
so dass \(x\) eine complexe Grösse ist, welche jeden Werth, dessen reeller Theil nicht gleich Null ist, annehmen kann, und
\[\chi(x) = \frac{2x}{\pi} \psi(1, 1, xi) + \frac{2}{\pi x} \psi\left(1, 1, \frac{i}{x}\right),\]
\Sp{so ist}
\[\begin{aligned} \chi(x) = \frac{2}{\pi} (x+x^{-1}) & + \frac{2}{\pi} \sum'_{\nu, \nu'} \left( \frac{x}{(1-2\nu-2\nu'xi)(2\nu+2\nu'xi)^{2}} \right) \\ & + \frac{2}{\pi} \sum'_{\nu, \nu'} \left( \frac{x^{-1}}{(1-2\nu-2\nu'x^{-1}i)(2\nu+2\nu'x^{-1}i)^{2}} \right) \end{aligned}\]
\Sp{ein in der Form einer unendlichen Reihe, deren Glieder sämmtlich rationale Functionen von \(x\) sind, dargestellter Ausdruck und hat den Werth}
\[+1 \text{ oder } -1,\]
\Sp{jenachdem der reelle Theil von \(x\) positiv oder negativ ist.}

Man nehme nun im Gebiet der Grösse \(x\) einen ganz im Endlichen liegenden Bereich \((X)\) so an, dass weder im Innern noch an der Grenze desselben der reelle Theil von \(x\) gleich Null wird; so lässt sich leicht zeigen, \Sp{dass die vorstehende Reihe innerhalb dieses Bereiches unbedingt und gleichmässig convergirt.}

Man setze
\[w = 2\nu + 2\nu'xi,\]
so dass
\[\psi(1, 1, xi) = 1 + \sum_{\nu, \nu'}\Sic{125} \frac{1}{(1-w)w^{2}}\]
ist. Versteht man nun unter \(k\) den kleinsten Werth, den der absolute Betrag der Grösse
\[\varepsilon + \varepsilon'(\xi + \xi'i)i\]
für reelle Werthe der Veränderlichen \(\varepsilon\), \(\varepsilon'\), \(\xi\), \(\xi'\) unter der Bedingung, dass
\[\varepsilon\varepsilon + \varepsilon'\varepsilon' = 1\] \NFolio{WE86}{86}sein und \(\xi+\xi'i\) im Innern oder an der Grenze von \(X\) liegen soll, annehmen kann; so ist \(k\) nicht gleich Null, und man hat
\[\begin{aligned} |w| & \geqq 2k\sqrt{\nu\nu+\nu'\nu'} \\ |1-w| & \geqq k\sqrt{(2\nu-1)^{2}+4\nu'\nu'} \end{aligned}\]
für jeden nicht ausserhalb des Bereichs \(X\) liegenden Werth von \(x\). Es ist aber für jede ganze Zahl \(\nu\)
\[(2\nu-1)^{2} \geqq \nu^{2},\]
also
\[(2\nu-1)^{2}+4\nu'\nu' \geqq \nu\nu+\nu'\nu',\]
und somit
\[\left| \frac{1}{(1-w)w^{2}} \right| \leqq \frac{(\nu\nu+\nu'\nu')^{-\frac{3}{2}}}{4k^{3}}.\]
Hiernach ist jedes Glied der Reihe, durch welche \(\psi(1, 1, xi)\) dargestellt wird, seinem absoluten Betrage nach kleiner oder höchstens eben so gross als das entsprechende Glied der Reihe
\[1 + \sum_{\nu, \nu'}\Sic{126} \frac{(\nu\nu+\nu'\nu')^{-\frac{3}{2}}}{4k^{3}},\]
welche bekanntlich eine endliche Summe hat. Damit ist bewiesen, dass die erstgenannte Reihe für die dem Bereiche \(X\) angehörigen Werthe von \(x\) unbedingt und gleichmässig convergirt.

Es ist aber, wenn \(x\) in \(X\) angenommen wird, der Bereich der Grösse \(\frac{1}{x}\) ebenfalls so beschaffen, dass weder im Innern noch an der Grenze desselben der reelle Theil von \(\frac{1}{x}\) gleich Null wird. Daher convergirt auch der Ausdruck von \(\psi\left(1, 1, \frac{i}{x}\right)\) für die dem betrachteten Bereiche angehörigen Werthe von \(x\) unbedingt und gleichmässig. Dasselbe gilt also auch für die Reihe, durch welche \(\chi(x)\) dargestellt ist.

Es möge noch bemerkt werden, dass man in der Reihe \(\psi(1, 1, xi)\), weil dieselbe unbedingt convergent ist, je zwei Glieder, in denen \(\nu\) denselben, \(\nu'\) aber entgegengesetzte Werthe hat, in eines zusammenziehen kann, wodurch man, wenn unter \(n\) eine ganze positive Zahl verstanden wird,
\[\psi(1, 1, xi) = 1 + \sum'_{\nu} \frac{1}{4\nu^{2}(1-2\nu)} + \frac{1}{2} \sum_{n, \nu} \left\{ \frac{(6\nu-1)n^{2}x^{2}-(2\nu-1)\nu^{2}}{(4n^{2}x^{2}+(2\nu-1)^{2}(n^{2}x^{2}+\nu^{2})^{2}}\Sic{127} \right\}\] \NFolio{WE86}{87}erhält. Die Glieder der so umgeformten Reihe sind rationale Functionen von \(x\), welche rationale Coëfficienten haben, und nur für solche Werthe von \(x\), deren reeller Theil gleich Null ist, unendlich gross werden. Als Summe von ebenso beschaffenen Gliedern lässt sich also auch \(\chi(x)\) ausdrücken.

\Head{\SecKey{B3-s5}5.}
Nun sei \(x'\) eine beliebige rationale Function von \(x\), und es werde
\[\chi_{1}(x) = \chi(x')\]
gesetzt, so dass \(\chi_{1}(x)\) ebenfalls eine Summe von unendlich vielen rationalen Functionen der Veränderlichen \(x\) ist. In der Ebene der letzteren Grösse werden dann diejenigen Werthe derselben, für welche der reelle Theil von \(x'\) verschwindet, durch eine reelle algebraische Curve repräsentirt, welche die Ebene dergestalt in mehrere Stücke zerlegt, dass der reelle Theil von \(x'\) in einigen Stücken überall positiv, in den andern überall negativ ist. In den ersteren hat also \(\chi_{1}(x)\) überall den Werth \(+1\), in den andern überall den Werth \(-1\).

Nimmt man beispielsweise
\[x' = \frac{\alpha x+\beta}{\gamma x+\delta}\]
an, wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) Constanten bedeuten, deren Wahl keiner andern Beschränkung unterliegt, als dass \(\alpha\delta-\beta\gamma\) nicht gleich Null sein darf, so ist die genannte Curve bekanntlich ein Kreis\Fn{Dies gilt allgemein, wenn man eine unbegrenzte Gerade als einen Kreis mit unendlich grossem Radius betrachtet.}, und es können \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so bestimmt werden, dass dieser Kreis ein gegebener wird und der reelle Theil von \(x'\) für einen gegebenen Punkt ein vorgeschriebenes Zeichen hat.

Nun seien \(F_{1}(x)\), \(F_{2}(x)\) irgend zwei eindeutige Functionen von \(x\) mit einer endlichen Anzahl wesentlicher singulärer Stellen. Dann lässt sich, wenn
\[\chi_{1}(x) = \chi\left(\frac{\alpha x+\beta}{\gamma x+\delta}\right),\]
\[\mathfrak{F}_{0}(x) = \frac{F_{1}(x)+F_{2}(x)}{2}, \quad \mathfrak{F}_{1}(x) = \frac{F_{1}(x)-F_{2}(x)}{2}\] \NFolio{WE86}{88}gesetzt wird, der Ausdruck
\[\mathfrak{F}_{0}(x) + \mathfrak{F}_{1}(x)\chi_{1}(x)\]
in eine unendliche Reihe, deren Glieder rationale Functionen von \(x\) sind, umformen, und diese stellt in dem einen der beiden Theile, in welche das Gebiet der Veränderlichen \(x\) durch den genannten Kreis zerlegt wird, die Function \(F_{1}(x)\), in dem andern Theile dagegen die Function \(F_{2}(x)\) dar.

Nimmt man ferner in der Ebene der Grösse \(x\) beliebig viele Kreise (oder unbegrenzte Geraden):
\[K', K'', \ldots K^{(r)}\]
willkürlich an, und bestimmt \(r\) lineare Function\Sic{128} von \(x\)
\[x', x'', \ldots x^{(r)}\]
so, dass der reelle Theil von \(x^{(\lambda)}\) in der Linie \(K^{(\lambda)}\) verschwindet, so wird die Ebene durch die genannten Linien in eine gewisse Anzahl von Stücken dergestalt zerlegt, dass der reelle Theil einer jeden Function \(x^{(\lambda)}\) innerhalb eines solchen Stückes überall dasselbe Zeichen hat. Sind dann
\[\mathfrak{F}_{0}(x), \mathfrak{F}_{1}(x), \ldots \mathfrak{F}_{r}(x)\]
eindeutige Functionen von \(x\) mit einer endlichen Anzahl wesentlicher singulären\Sic{129} Stellen, und setzt man
\[\chi_{\lambda}(x) = \chi(x^{(\lambda)}), \quad (\lambda = 1, \ldots r)\]
so kann der Ausdruck
\[\mathfrak{F}_{0}(x) + \mathfrak{F}_{1}(x)\chi_{1}(x) + \mathfrak{F}_{2}(x)\chi_{2}(x) + \cdots + \mathfrak{F}_{r}(x)\chi_{r}(x)\]
ebenfalls in eine unendliche Reihe, deren Glieder rationale Functionen von \(x\) sind, umgeformt werden, und diese Reihe hat dann die Eigenthümlichkeit, dass sie zwar innerhalb eines jeden der Stücke, in welche die Ebene zerlegt ist, einen Zweig einer bestimmten monogenen Function darstellt, in verschiedenen Stücken aber Zweige verschiedener Functionen.

Sind z. B. \(K'\), \(K''\), \(\ldots\) \(K^{(r)}\) Kreise, von denen keiner einen andern umschliesst, so wird durch dieselbe\Sic{130} die Ebene in \((r+1)\) Stücke zerlegt; \NFolio{WE86}{89}und wenn man die Function \(x^{(\lambda)}\) so bestimmt\Fn{Ist \(r_{\lambda}\) der Radius des Kreises \(K^{(\lambda)}\), und \(a_{\lambda}\) der Werth von \(x\) im Mittelpunkt desselben, so kann man \[x^{(\lambda)} = \frac{r_{\lambda}-a_{\lambda}+x}{r_{\lambda}+a_{\lambda}-x}\] setzen.}, dass ihr reeller Theil im Mittelpunkt von \(K^{(\lambda)}\) positiv ist, so liefert der Ausdruck
\[F_{r+1}(x) + \frac{1}{2} \sum_{\lambda=1}^{r} \left(1+\chi_{\lambda}(x)\right)\left(F_{\lambda}(x)-F_{r+1}(x)\right),\]
der mit dem vorstehenden übereinstimmt, wenn unter \(F_{1}(x)\), \(F_{2}(x)\), \(\ldots\) \(F_{r+1}(x)\) ebenfalls eindeutige Functionen mit einer endlichen Anzahl wesentlicher singulärer Stellen verstanden werden, eine Reihe von der in Rede stehenden Eigenthümlichkeit, indem dieselbe, wenn \(x\) innerhalb der von \(K^{(\lambda)}\) begrenzten Kreisfläche angenommen wird, gleich \(F_{\lambda}(x)\), und wenn \(x\) ausserhalb aller dieser Flächen liegt, gleich \(F_{r+1}(x)\) ist, also innerhalb eines jeden der \((r+1)\) Stücke, worin die Ebene zerlegt ist, einen Zweig einer willkürlich anzunehmenden Function von der hier vorausgesetzten Beschaffenheit darstellt.

Ein anderes Beispiel erhält man, wenn die Kreise \(K'\), \(K''\), \(\ldots\) \(K^{(r)}\) so angenommen werden, dass jeder der \((r-1)\) ersten von dem folgenden umschlossen, und somit die Ebene durch sie gleichfalls in \((r+1)\) Stücke zerlegt wird. Dann hat nämlich der Ausdruck
\[\frac{1}{2}\left(F_{1}(x)+F_{r+1}(x)\right) + \frac{1}{2} \sum_{\lambda=1}^{r} \left(F_{\lambda}(x)-F_{\lambda+1}(x)\right)\chi_{\lambda}(x)\]
die Eigenschaft, dass er innerhalb eines jeden der genannten Stücke gleich einer der Functionen \(F_{1}(x)\), \(F_{2}(x)\), \(\ldots\) \(F_{r+1}(x)\) ist. (Ein besonderer Fall ist der, wo an die Stelle der \(r\) Kreise \(r\) einander parallel\Sic{131} gerade Linien treten.) Scheidet man ferner aus dem Gebiete der Veränderlichen \(x\) alle negativen Werthe (mit Einschluss von \(0\)) aus, so existiren bekanntlich\Fn{S. die auf die \Sp{Gauss}'schen Kettenbrüche und die nach Kugelfunctionen fortschreitenden Reihen sich beziehenden Abhandlungen von \Sp{Thomé} im 66. und 67. Bande des \Sp{Borchardt}'schen Journals.} unendliche, aus rationalen Functionen von \(x\) zusammengesetzte Reihen, welche einwerthige Zweige gewisser mehrdeutiger Functionen, wie z. B. \(\log x\), \(x^{m}\) (wo \(m\) eine beliebige Constante bedeutet) darstellen und in der Nähe jeder Stelle, die nicht zu den ausgeschlossenen gehört, gleichmässig convergiren. Es können nun in dem Ausdruck
\[\mathfrak{F}_{0}(x) + \mathfrak{F}_{1}(x)\chi_{1}(x) + \mathfrak{F}_{2}(x)\chi_{2}(x) + \cdots + \mathfrak{F}_{r}(x)\chi_{r}(x)\] \NFolio{WE86}{90}\(\mathfrak{F}_{0}(x)\), \(\mathfrak{F}_{1}(x)\), \(\mathfrak{F}_{2}(x)\), \(\ldots\) \(\mathfrak{F}_{r}(x)\) auch solche Reihen sein, und man erhält dann aus ihm eine gleichfalls aus rationalen Functionen gebildete Reihe, welche in jedem der Stücke, in die das Gebiet von \(x\) durch die Linien \(K^{(\lambda)}\) und die Strecke der negativen Werthe zerlegt wird, einen einwerthigen Zweig einer mehrdeutigen monogenen Function darstellt, in verschiedenen Stücken aber im Allgemeinen Zweige verschiedener Functionen.

Aus diesen Beispielen erhellt zur Genüge, dass die am Schlusse des \Go{or-B3-s3}{§ 3} aufgeworfene Frage folgendermassen zu beantworten ist:

\Sp{Wenn der Convergenzbereich einer Reihe, deren Glieder rationale Functionen einer Veränderlichen \(x\) sind, in der Art in mehrere Stücke zerlegt werden kann, dass in der Nähe jeder im Innern eines solchen Stückes gelegenen Stelle die Reihe gleichmässig convergirt; so stellt dieselbe in jedem einzelnen Stücke einen einwerthigen Zweig einer monogenen Function von \(x\) dar, in verschiedenen Stücken aber nicht nothwendig Zweige ein und derselben Function.}

\Head{\SecKey{B3-s6}6.}
Ich habe in meinen Vorlesungen über die Elemente der Functionenlehre von Anfang an zwei mit den gewöhnlichen Ansichten nicht übereinstimmende Sätze hervorgehoben, nämlich:

1) dass man bei einer Function eines \Sp{reellen} Arguments \Sp{aus der Stetigkeit} derselben \Sp{nicht folgern} könne, dass sie auch nur an einer einzigen Stelle \Sp{einen bestimmten Differentialquotienten}, geschweige denn eine --- wenigstens in Intervallen --- ebenfalls stetige Ableitung besitze;

2) dass eine Function eines \Sp{complexen} Arguments, welche für einen beschränkten Bereich des letzteren definirt ist, \Sp{sich nicht immer} über die Grenzen dieses Bereichs hinaus \Sp{fortsetzen} lasse; mit andern Worten, dass monogene Functionen einer Veränderlichen existiren, welche die Eigenthümlichkeit besitzen, dass in der Ebene der Veränderlichen diejenigen Stellen, für welche die Function nicht definirbar ist, nicht bloss einzelne Punkte sind, sondern auch Linien und \Sp{Flächen} bilden.

Da im Vorhergehenden von Functionen einer complexen Veränderlichen, denen die unter (2) genannte Eigenthümlichkeit zukommt, die Rede gewesen ist, so will ich bei dieser Gelegenheit ein leicht zu behandelndes Beispiel einer solchen Function beibringen.

\NFolio{WE86}{91}Angenommen, der Halbmesser des Convergenzbezirks einer gewöhnlichen Potenzreihe
\[\sum_{\nu=0}^{\infty} A_{\nu}x^{\nu}\]
sei gleich \(1\), die Reihe convergire aber auch unbedingt und gleichmässig für alle Werthe von \(x\), deren absoluter Betrag gleich \(1\) ist, so dass, wenn unter \(t\) eine reelle Veränderliche verstanden wird,
\[\sum_{\nu=0}^{\infty} A_{\nu}e^{\nu ti}\]
eine stetige Function von \(t\) ist.

Im Innern des Convergenzbezirks der Reihe nehme man eine Stelle \(x_{0}\) beliebig an und forme die gegebene Reihe in eine Potenzreihe \(\mathfrak{P}(x-x_{0})\) um. Ist \(r_{0}\) der absolute Betrag von \(x_{0}\), so kann der Halbmesser des Convergenzbezirks der Reihe \(\mathfrak{P}(x-x_{0})\) nicht kleiner als \(1-r_{0}\), wohl aber grösser sein. Ist das Letztere der Fall, so liegt eine Strecke der Begrenzung des Convergenzbezirks der gegebenen Reihe ganz im Convergenzbezirke von \(\mathfrak{P}(x-x_{0})\), und es besteht, wenn
\[\frac{x_{0}}{r_{0}} = e^{t_{0}i} \text{ ist, und } x_{t} = e^{ti}\]
gesetzt wird, für alle Werthe von \(t\) zwischen zwei bestimmten Grenzen \((t_{0}-\tau, t_{0}+\tau)\) die Gleichung
\[\sum_{\nu=0}^{\infty} A_{\nu}e^{\nu ti} = \mathfrak{P}(x_{t}-x_{0}).\]
Nun hat aber \(\mathfrak{P}(x-x_{0})\), als Function von \(x\) betrachtet, Ableitungen jeder Ordnung, dasselbe gilt also auch von \(\mathfrak{P}(x_{t}-x_{0})\), als Function von \(t\) betrachtet, für die zwischen \(t_{0}-\tau\) und \(t_{0}+\tau\) liegenden Werthe dieser Grösse. Hieraus folgt nun: Wenn sich in einem bestimmten Falle beweisen lässt, dass die Function
\[\sum_{\nu=0}^{\infty} A_{\nu}e^{\nu ti}\]
in keinem Intervalle der Veränderlichen \(t\) Ableitungen jeder Ordnung besitzt, so ist daraus zu schliessen, dass der Convergenzbezirk der Reihe \(\mathfrak{P}(x-x_{0})\), wie man auch \(x_{0}\) annehmen möge, ganz in dem Convergenzbezirk der gegebenen Reihe enthalten ist, die Function also, welche durch \NFolio{WE86}{92}diese letztere dargestellt wird, über deren Convergenzbezirk hinaus nicht fortgesetzt werden kann.

Nun sei \(a\) eine ungrade positive ganze Zahl, \(b\) eine positive Grösse, die \(<1\), und \(a_{\nu}=a^{\nu}\). Dann erfüllt die Reihe
\[\sum_{\nu=0}^{\infty} b^{\nu}x^{a_{\nu}}\]
die oben für die betrachtete Reihe gestellten Bedingungen. Es ist aber von mir der Beweis\Fn{Dieser Beweis ist von Hrn. P. \Sp{du Bois-Reymond}, dem ich ihn brieflich mitgetheilt hatte, im 79sten Bande von \Sp{Borchardt}'s Journal S. 30 veröffentlicht. (Ich berichtige bei dieser Gelegenheit zwei a. a. O. sich findende Druckfehler. Z. 10 v. o. muss es „\(x_{0}\)“ statt „\(a_{0}\)“, und Z. 4 v. u. „\Sp{auch}“ statt „\Sp{nicht}“ heissen.)} geführt worden, dass die Function
\[\sum_{\nu=0}^{\infty} b^{\nu} \cos a_{\nu}t,\]
sobald \(ab>1+\frac{3}{2}\pi\) ist, für keinen Werth von \(t\) einen bestimmten Differentialquotienten besitzt. Durch die Reihe
\[\sum_{\nu=0}^{\infty} b^{\nu}x^{a_{\nu}}\]
wird also, wenn \(ab>1+\frac{3}{2}\pi\), eine Function definirt, die nicht über den Convergenzbereich der Reihe hinaus fortgesetzt werden kann, und also ausschliesslich für solche Werthe von \(x\), deren absoluter Betrag die Einheit nicht überschreitet, existirt.

Es ist leicht, unzählige andere Potenzreihen von derselben Beschaffenheit wie die vorstehende anzugeben, und selbst für einen beliebig begrenzten Bereich der Veränderlichen \(x\) die Existenz von Functionen derselben, die über diesen Bereich hinaus nicht fortgesetzt werden können, nachzuweisen; worauf ich jedoch hier nicht eingehe.

Schliesslich möge noch bemerkt werden, dass sich auch in Beziehung auf zusammengesetztere arithmetische Formen, welche eindeutige monogene Functionen einer und mehrerer Veränderlichen oder einwerthige Zweige solcher Functionen auszudrücken geeignet sind, Untersuchungen anstellen lassen, welche der hier für eine der einfachsten Formen durchgeführten analog sind und zu ähnlichen Resultaten führen.

\NFolio{WE86}{93}\Head{\HeadMark{B3-h501}{Anmerkungen. 1. Zu S. 74, Z. 8 v. u}Anmerkungen.\NL 1. Zu S. 74, Z. 8 v. u.}
Den hier angeführten wichtigen Satz beweise ich in meinen Vorlesungen in sehr einfacher Weise.

Ich betrachte zunächst eine Potenzreihe \(P(x)\), welche nur eine \Sp{endliche} Anzahl von Gliedern enthält, also die Form
\[P(x) = \sum_{\nu=-m}^{\nu=+m} A_{\nu}x^{\nu}\]
hat, wo \(m\) eine ganze positive Zahl bedeutet.

Es sei \(\xi\) eine bestimmte Grösse, deren absoluter Betrag gleich \(1\) ist, und deren Wahl nur der Beschränkung unterliegt, dass \(\xi^{\nu}\), wenn \(\nu\) eine der Zahlen \(0\),\Sic{132} \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm m\) ist, nicht gleich \(1\) sein darf. Ferner bedeute \(r\) eine beliebig anzunehmende positive Grösse, so existirt für den absoluten Betrag von \(P(x)\), wenn man der Veränderlichen \(x\) nur solche Werthe beilegt, deren absoluter Betrag gleich \(r\) ist, eine endliche obere Grenze, die mit \(G\) bezeichnet werden möge. Dann ist, wenn unter \(l\) eine beliebige positive ganze Zahl verstanden wird,
\[\left| \frac{1}{l} \sum_{\lambda=0}^{l-1} P(r\xi^{\lambda}) \right| \leqq G.\]

Man hat aber
\[\begin{aligned} \frac{1}{l} \sum_{\lambda=0}^{l-1} P(r\xi^{\lambda}) & = \sum_{\nu=-m}^{\nu=+m} \sum_{\lambda=0}^{l-1} \left( \frac{1}{l} A_{\nu}r^{\nu\lambda}\Sic{133}\xi^{\nu\lambda} \right) \\ & = A_{0} + \frac{1}{l} \sum'_{\nu} A_{\nu} \frac{1-\xi^{l\nu}}{1-\xi^{\nu}} r^{\nu}, \end{aligned}\]
wo bei der durch das Zeichen \(\sum'\) angedeuteten Summation der Zahl \(\nu\) alle Werthe von \(-m\) bis \(+m\), \Sp{mit Ausschluss der Null}, zu geben sind. Nun kann man aber, nach Annahme einer beliebig kleinen positiven Grösse \(\delta\), der Zahl \(l\) einen so grossen Werth geben, dass der absolute Betrag von
\[\frac{1}{l} \sum'_{\nu} A_{\nu} \frac{1-\xi^{l\nu}}{1-\xi^{\nu}} r^{\nu}\] \NFolio{WE86}{94}kleiner als \(\delta\) wird; dann hat man
\[|A_{0}| < G+\delta,\]
also
\[|A_{0}| \leqq G.\]
Jetzt sei
\[P(x) = \sum_{\nu=-\infty}^{\nu=+\infty} A_{\nu}x^{\nu}\]
eine beliebige Potenzreihe, welche convergent ist für jeden Werth von \(x\), dessen absoluter Betrag zwischen zwei bestimmte\Sic{134} Grenzen \(R\), \(R'\) liegt. Ist dann \(r\) eine \Sp{zwischen} \(R\) und \(R'\) enthaltene, im Übrigen wilkürlich\Sic{135} anzunehmende positive Grösse, so giebt es wieder für den absoluten Betrag von \(P(x)\), wenn man der Veränderlichen \(x\) nur solche Werthe beilegt, deren absoluter Betrag gleich \(r\) ist, eine endliche obere Grenze, die mit \(g\) bezeichnet werden möge. Man kann ferner, nach Annahme einer beliebig kleinen positiven Grösse \(\delta\), eine Zahl \(m\) so bestimmen, dass für jeden Werth von \(x\), für den \(|x|=r\),
\[\left| \sum_{\nu=-m-1}^{\nu=-\infty} A_{\nu}x^{\nu} \right| < \frac{1}{2}\delta, \quad \left| \sum_{\nu=m+1}^{\nu=\infty} A\Sic{136}x^{\nu} \right| < \frac{1}{2}\delta\]
ist; dann hat man
\[\left| \sum_{\nu=-m}^{\nu=+m} A_{\nu}x^{\nu} \right| < g+\delta\]
also nach dem Bewiesenen
\[|A_{0}| < g+\delta\]
und somit
\[|A_{0}| \leqq g.\]
Lässt man ferner die Reihe \(x^{-\mu}P(x)\), wo \(\mu\) eine beliebige ganze Zahl bedeutet, an die Stelle von \(P(x)\) treten, so ist \(gr^{-\mu}\) die obere Grenze für den absoluten Betrag von \(x^{-\mu}P(x)\), wenn man der Grösse \(x\) nur solche Werthe giebt, deren absoluter Betrag gleich \(r\) ist; man hat also
\[|A_{\mu}| \leqq gr^{-\mu},\]
was zu beweisen war.

Für Potenzreihen von mehreren Veränderlichen gilt ein analoger Satz, der sich ebenso elementar wie der vorstehende beweisen lässt.

\NFolio{WE86}{95}\Head{2. Zu S. 81, Z. 9 v. u.}
Sind \(\omega\), \(\omega'\) zwei complexe Grössen, für welche der reelle Bestandtheil von \(\frac{\omega'}{\omega i}\) \Sp{positiv} ist, und bezeichnet man die Werthe, welche die Function \(p\Sic{137}(u\,|\,\omega,\penalty300  \omega')\) für \(u=\omega\), \(\omega+\omega'\), \(\omega'\) annimmt, beziehlich mit \(e_{1}\), \(e_{2}\), \(e_{3}\), so hat man\Fn{S. die „Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen, herausgegeben von H. A. \Sp{Schwarz}“, S. 43.}
\[\left(\frac{2\omega}{\pi}\right)^{2}.(e_{1}-e_{3}) = (1+2h+2h^{4}+2h^{9}+\cdots)^{4},\]
wo
\[h = e^{-\frac{\omega'\pi}{\omega i}}\]
ist. Nimmt man ferner vier ganze Zahlen \(p\), \(q\), \(p'\), \(q'\) so an, dass unter ihnen die Relation
\[pq'-p'q = 1\]
besteht, und setzt
\[\tilde{\omega} = p\omega+q\omega', \quad \tilde{\omega}' = p'\omega+q'\omega', \quad h_{1} = e^{-\frac{\tilde{\omega}'\pi}{\tilde{\omega}i}},\]
so ist, wenn \(p'\), \(q\) beide grade, \(p\), \(q'\) also beide ungrade Zahlen sind, auch
\[\wp(\tilde{\omega}\,|\,\omega, \omega') = e_{1}, \quad \wp(\tilde{\omega}+\tilde{\omega}'\,|\,\omega, \omega') = e_{2}, \quad \wp(\tilde{\omega}'\,|\,\omega, \omega') = e_{3},\]
und es gilt die Gleichung
\[\left(\frac{2\tilde{\omega}}{\pi}\right)^{2}.(e_{1}-e_{3}) = (1+2h_{1}+2h_{1}^{4}+2h_{1}^{9}+\cdots)^{4};\]
man hat also
\[\left(1+2\sum_{\nu=1}^{\infty} h_{1}^{\nu\nu}\right)^{4} = \left(2p+2q\frac{\omega'}{\omega}\right)^{4}\Sic{138} \cdot \left(1+2\sum_{\nu=1}^{\infty} h^{\nu\nu}\right)^{4}.\]
Nun sei \(t\) eine \Sp{positive} Grösse, und
\[\omega = \frac{1}{2}, \quad \omega' = \frac{1}{2}ti,\]
so ist
\[\operatorname*{Lim.}_{t=\infty} h = \operatorname*{Lim.}_{t=\infty} e^{-t\pi} = 0,\]
\[\operatorname*{Lim.}_{t=\infty} h_{1} = \operatorname*{Lim.}_{t=\infty} e^{\frac{p'+q'ti}{p+qti}\pi i} = e^{\frac{q'}{q}\pi i};\] \NFolio{WE86}{96}es ergiebt sich also, wenn unter \(x\) eine Veränderliche, deren absoluter Betrag kleiner als \(1\) ist, verstanden wird, aus der vorstehenden Gleichung, dass der absolute Betrag der Summe
\[1+2\sum_{\nu=1}^{\infty} x^{\nu\nu}\]
unendlich gross wird, wenn sich \(x\) auf einem bestimmten Wege dem Grenzwerthe
\[e^{\frac{q'}{q}\pi i}\]
nähert. Nun kann man aber, wenn \(x_{0}\) irgend eine bestimmte Grösse vom absoluten Betrage \(1\) ist, die Zahlen \(p\), \(q\), \(p'\), \(q'\) so annehmen, dass dieselben den angegebenen Bedingungen genügen und überdies der absolute Betrag der Differenz
\[e^{\frac{q'}{q}\pi i}-x_{0}\]
so klein wird, wie man will; \Sp{es giebt also in jeder noch so kleinen Umgebung von \(x_{0}\) Werthe der Veränderlichen \(x\), für welche der absolute Betrag von}
\[1+2\sum_{\nu=1}^{\infty} x^{\nu\nu}\]
\Sp{grösser ist als jede beliebig angenommene positive Grösse.}

Hieraus ergiebt sich nun ohne Weiteres das, was im Texte bereits von dem Ausdrucke
\[F(x) = \sum_{\nu=1}^{\infty} \left(\frac{1}{x^{\nu}+x^{-\nu}}\right)\]
gesagt worden ist, indem für diejenigen Werthe von \(x\), deren absoluter Betrag kleiner als \(1\) ist, die Gleichung
\[1+4F(x) = \left(1+2\sum_{\nu=1}^{\infty} x^{\nu\nu}\right)^{2}\]
gilt\Fn{Fund. nov. § 40, Gl. (4.) und § 95, Gl. (6.).}.

Dazu bemerke ich noch Folgendes:

Setzt man, unter \(\tau\) eine Grösse verstehend, deren zweite Coordinate nicht gleich Null sein soll,
\[x = e^{\tau\pi i}, \quad 1+4F(x) = \varphi(\tau),\] \NFolio{WE86}{97}so hat man, wenn die zweite Coordinate von \(\tau\) positiv ist,
\[\varphi(\tau) = \vartheta_{0}^{2}\Sic{139}(0\,|\,\tau),\]
woraus sich die Relation
\[\varphi(\tau) = \frac{i}{\tau}\varphi\left(-\frac{1}{\tau}\right)\]
ergiebt. Ist dagegen die zweite Coordinate von \(\tau\) \Sp{negativ}, so hat man
\[\varphi(\tau) = \varphi(-\tau) = \frac{i}{-\tau}\varphi\left(\frac{1}{\tau}\right),\]
also
\[\varphi(\tau) = -\frac{i}{\tau}\varphi\left(-\frac{1}{\tau}\right).\]
Hiernach ist also der Ausdruck
\[\frac{i\varphi\left(-\frac{1}{\tau}\right)}{\varphi(\tau)}\]
in dem einen Theile seines Geltungsbereichs gleich \(\tau\), in dem andern aber gleich \(-\tau\); er ist also nicht eine monogene Function von \(\tau\), und demzufolge auch \(F(x)\) nicht eine monogene Function von \(x\).

\Head{3. Zu S. 92, Z. 9.}
Ich lasse hier den angeführten Beweis aus dem 79sten Bande des \Sp{Borchardt}'schen Journals unverändert abdrucken.

„Es sei \(x\) eine \Sp{reelle} Veränderliche, \(a\) eine \Sp{ungrade ganze} Zahl, \(b\) eine \Sp{positive} Constante, \Sp{kleiner} als \(1\), und
\[f(x) = \sum_{n=0}^{\infty} b^{n} \cos(a^{n}x\pi);\]
so ist \(f(x)\) eine stetige Function, von der sich zeigen lässt, dass sie, sobald der Werth des Products \(ab\) eine gewisse Grenze übersteigt, \Sp{an keiner Stelle einen bestimmten Differentialquotienten hat.}

\NFolio{WE86}{98}Es sei \(x_{0}\) irgend ein bestimmter Werth von \(x\), und \(m\) eine beliebig angenommene ganze positive Zahl; so giebt es eine bestimmte ganze Zahl \(\alpha_{m}\), für welche die Differenz
\[a^{m}x_{0}-\alpha_{m},\]
die mit \(x_{m+1}\) bezeichnet werde, \(>-\frac{1}{2}\), aber \(\leqq\frac{1}{2}\) ist.

Setzt man dann
\[x' = \frac{\alpha_{m}-1}{a^{m}}, \quad x'' = \frac{\alpha_{m}+1}{a^{m}},\]
so hat man
\[x'-x_{0} = -\frac{1+x_{m+1}}{a^{m}}, \quad x''-x_{0} = \frac{1-x_{m+1}}{a^{m}};\]
es ist also
\[x' < x_{0} < x''.\]
Man kann aber \(m\) so gross annehmen, dass \(x'\), \(x''\) beide der Grösse \(x_{0}\) so nahe kommen, wie man will.

Nun ist
\[\begin{aligned} \frac{f(x')-f(x_{0})}{x'-x_{0}} = {} & \sum_{n=0}^{\infty} \left( b^{n} \cdot \frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_{0}\pi)}{x'-x_{0}} \right) \\ = {} & \sum_{n=0}^{m-1} \left( (ab)^{n} \cdot \frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_{0}\pi)}{a^{n}(x'-x_{0})} \right) \\ & + \sum_{n=0}^{\infty} \left( b^{m+n} \cdot \frac{\cos(a^{m+n}x'\pi)-\cos(a^{m+n}x_{0}\pi)}{x'-x_{0}} \right). \end{aligned}\]
Der erste Theil dieses Ausdrucks ist, da
\[\frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_{0}\pi)}{a^{n}(x'-x_{0})} = -\pi \sin\left(a^{n}\frac{x'+x_{0}}{2}\pi\right) \cdot \frac{\sin\left(a^{n}\frac{x'-x_{0}}{2}\pi\right)}{a^{n}\frac{x'-x_{0}}{2}\pi}\]
und der Werth von
\[\frac{\sin\left(a^{n}\frac{x'-x_{0}}{2}\pi\right)}{a^{n}\frac{x'-x_{0}}{2}\pi}\] \NFolio{WE86}{99}stets zwischen \(-1\) und \(+1\), liegt, dem absoluten Betrage nach kleiner als
\[\pi \sum_{n=0}^{m-1} (ab)^{n},\]
also auch kleiner als
\[\frac{\pi}{ab-1}(ab)^{m}.\]

Ferner hat man, weil \(a\) eine ungrade Zahl ist:
\[\begin{aligned} & \cos\left(a^{m+n}x'\pi\right) = \cos\left(a^{n}(\alpha_{m}-1)\pi\right) = -(-1)^{\alpha_{m}}, \\ & \cos\left(a^{m+n}x_{0}\pi\right) = \cos\left(a^{n}\alpha_{m}\pi+a^{n}x_{m+1}\pi\right) = (-1)^{\alpha_{m}} \cos\left(a^{n}x_{m+1}\pi\right), \end{aligned}\]
also
\[\sum_{n=0}^{\infty} b^{m+n} \cdot \left( \frac{\cos(a^{m+n}x'\pi)-\cos(a^{m+n}x_{0}\pi)}{x'-x_{0}} \right) = (-1)^{\alpha_{m}}(ab)^{m} \sum_{n=0}^{\infty} \frac{1+\cos(a^{n}x_{m+1}\pi)}{1+x_{m+1}} b^{n}.\]
Alle Glieder der Summe
\[\sum_{n=0}^{\infty} \frac{1+\cos(a^{n}x_{m+1}\pi)}{1+x_{m+1}} b^{n}\]
sind positiv, und das erste, da \(\cos(x_{m+1}\pi)\) nicht negativ ist, \(1+x_{m+1}\) aber zwischen \(\frac{1}{2}\) und \(\frac{3}{2}\) liegt, nicht kleiner als \(\frac{2}{3}\).

Hiernach hat man
\[\frac{f(x')-f(x_{0})}{x'-x_{0}} = (-1)^{\alpha_{m}}(ab)^{m}.\eta\left(\frac{2}{3}+\varepsilon\frac{\pi}{ab-1}\right),\]
wo \(\eta\) eine positive Grösse, die \(>1\), bezeichnet, während \(\varepsilon\) zwischen \(-1\) und \(+1\) enthalten ist.

Ebenso ergiebt sich
\[\frac{f(x'')-f(x_{0})}{x''-x_{0}} = -(-1)^{\alpha_{m}}(ab)^{m}.\eta_{1}\left(\frac{2}{3}+\varepsilon_{1}\frac{\pi}{ab-1}\right),\]
wo \(\eta_{1}\) ebenso wie \(\eta\) positiv und \(>1\) ist, \(\varepsilon_{1}\) aber zwischen \(-1\) und \(+1\) liegt.

\NFolio{WE86}{100}Nimmt man nun \(a\), \(b\) so an, dass \(ab>1+\frac{3}{2}\pi\), also
\[\frac{2}{3} > \frac{\pi}{ab-1}\]
ist, so haben
\[\frac{f(x')-f(x_{0})}{x'-x_{0}}, \quad \frac{f(x'')-f(x_{0})}{x''-x_{0}}\]
stets \Sp{entgegengesetzte} Zeichen, werden aber \Sp{beide}, wenn \(m\) ohne Ende wächst, \Sp{unendlich gross}.

Hieraus ergiebt sich unmittelbar, dass \(f(x)\) an der Stelle \((x=x_{0})\) weder einen bestimmten endlichen, noch auch einen bestimmten unendlich grossen Differentialquotienten besitzt“.

Im 13ten Bande der „Fortschritte der Mathematik“ finde ich auf S. 335 in einem Referate über Herrn \Sp{Wiener's} im 90sten Bande des Borchardt'schen Journals erschienene, auf die im Vorstehenden betrachtete Function \(f(x)\) sich beziehende Abhandlung die Bemerkung, es sei Herr \Sp{Wiener} durch eine gründliche geometrische und analytische Untersuchung der in Rede stehenden Function zu dem Resultate gelangt, dass die Behauptung, es besitze diese Function an keiner Stelle einen bestimmten Differentialquotienten, nicht durchweg aufrecht erhalten werden könne. Ich entnehme daraus, dass ich im Glauben, Jedermann wisse, was erforderlich ist, wenn eine stetige Function an einer bestimmten Stelle einen \Sp{bestimmten} Differentialquotienten besitzen soll, am Schlusse des obigen Beweises mich doch zu kurz gefasst haben muss, weswegen ich die folgenden Erläuterungen hinzufüge, welche freilich für die meisten Leser überflüssig sein werden.

Wenn eine stetige Function \(F(x)\) der reellen Veränderlichen \(x\) an einer bestimmten Stelle \((x=x_{0})\) einen \Sp{bestimmten endlichen} Differentialquotienten besitzen soll, so ist dazu \Sp{nothwendig} --- selbstverständlich aber nicht hinreichend --- dass \Sp{alle} Werthe, welche der Quotient
\[\frac{F(x)-F(x_{0})}{x-x_{0}}\]
nach Festsetzung einer oberen Grenze für den absoluten Betrag der Differenz \(x-x_{0}\) annehmen kann, zwischen endlichen Grenzen enthalten seien. Diese Bedingung ist für die von mir angegebene Function \(f(x)\) niemals erfüllt, wie man auch \(x_{0}\) annehmen möge.

\NFolio{WE86}{101}Soll ferner \(F(x)\) für \(x=x_{0}\) einen \Sp{bestimmten unendlich grossen} Differentialquotienten (\(+\infty\) oder \(-\infty\)) haben, so muss nach Annahme einer beliebigen positiven Grösse \(g\) für den absoluten Betrag von \(x-x_{0}\) eine obere Grenze sich so festsetzen lassen, dass jeder Werth, den der Quotient \(\frac{F(x)-F(x_{0})}{x-x_{0}}\) alsdann erhalten kann, im ersten Falle zwischen \(g\) und \(+\infty\), im zweiten dagegen zwischen \(-g\) und \(-\infty\) liegt. Eine nothwendige Bedingung für die Existenz eines bestimmten unendlich grossen Differentialquotienten der Function an der Stelle \((x=x_{0})\) ist also, dass der Quotient
\[\frac{F(x)-F(x_{0})}{x-x_{0}}\]
für alle einer hinlänglich klein angenommenen Umgebung der Stelle \(x_{0}\) angehörigen Werthe von \(x\) \Sp{dasselbe} Zeichen habe. Auch diese Bedingung ist für die in Rede stehende Function \(f(x)\), wie gezeigt worden, niemals erfüllt. Ich muss also den Satz, \Sp{dass die von mir aufgestellte Function an keiner Stelle einen bestimmten Differentialquotienten besitze}, als unbedingt gültig aufrecht erhalten. Herrn \Sp{Wiener's} Einwendungen dagegen beruhen übrigens auf einem leicht aufzuklärenden Missverständnisse. Es ist mit dem Satze gar wohl vereinbar, dass für gewisse Werthe \(x_{0}\) sich eine unendliche Reihe von Werthen \(x_{1}\), \(x_{2}\), \(x_{3}\), \(\ldots\) so bestimmen lässt, dass \(\operatorname*{Lim.}\limits_{n=\infty} x_{n} = x_{0}\) ist und zugleich
\[\operatorname*{Lim.}_{n=\infty} \frac{f(x_{n})-f(x_{0})}{x_{n}-x_{0}}\]
einen bestimmten Werth erhält. Daraus aber zu schliessen, dass in einem solchen Falle \(f(x)\) an der Stelle \((x=x_{0})\) einen \Sp{bestimmten} Differentialquotienten besitze, ist ebenso unzulässig, wie es sein würde, wenn man z. B. von der Function
\[F(x) = x \sin\left(x+\frac{1}{x}\right)\]
behaupten wollte, sie besitze an der Stelle \((x=0)\), den Differentialquotienten Null, weil sich, wenn man \(x_{n}=\frac{1}{n\pi}\) setzt,
\[\operatorname*{Lim.}_{n=\infty} x_{n} = 0 \text{ und } \operatorname*{Lim.}_{n=\infty} \frac{F(x_{n})}{x_{n}} = 0\]
ergiebt.

\selectlanguage{german}\frenchspacing
\UnitStart{B4}{No. 5.4}{5.4. Zur Functionenlehre, Nachtrag (1881)}
\Source{Berlin: Julius Springer, 1886, pp.~102--104}
\PaperTitle{\NFolio{WE86}{102}„Zur Functionenlehre“. Nachtrag.}
\Center{(Aus dem Monatsbericht der Akademie der Wissenschaften vom 21. Februar 1881.)}
In der am 12. August 1880 der Akademie vorgelegten Abhandlung „\Sp{Zur Functionenlehre}“ habe ich (in \Go{or-B3-s4}{§ 4}) eine aus rationalen Functionen einer Veränderlichen \(x\) gebildete unendliche Reihe aufgestellt, welche die Eigenthümlichkeit besitzt, dass sie den Werth
\[+1 \text{ oder } -1\]
hat, jenachdem der reelle Theil von \(x\) positiv oder negativ ist.

Obwohl diese Reihe an sich einfach genug ist und für den Gebrauch, den ich von ihr zum Beweise des in \Go{or-B3-s5}{§ 5} d. g. Abhdl. gegebenen Hauptsatzes gemacht habe, durchaus geeignet sich erweist, so ist doch ihre Herleitung einigermassen umständlich und setzt mehrere Sätze aus der Theorie der trigonometrischen Functionen voraus. Um so interessanter war es mir, kürzlich durch eine briefliche Mittheilung von Hrn. J. \Sp{Tannery}, Professor an der Faculté des sciences zu Paris, der meine Abhandlung in's Französische übersetzt hat, zu erfahren, dass es höchst einfache Reihen ähnlicher Art giebt, welche nicht nur für den angegebenen Zweck dasselbe leisten wie die meinige, sondern vor dieser zugleich den wesentlichen Vorzug haben, dass zu ihrer Aufstellung und zum Nachweis ihrer charakteristischen Eigenschaft nur die elementarsten Sätze der Functionenlehre erforderlich sind.

\NFolio{WE86}{103}Ich erlaube mir, aus Hrn. \Sp{Tannery's} Briefe das Nachstehende mitzutheilen.

„Man nehme eine unendliche Reihe positiver ganzer Zahlen
\[m_{0}, m_{1}, m_{2}, \ldots\]
so an, dass
\[\operatorname*{Lim.}_{n=\infty} m_{n} = \infty,\]
so ist
\[\operatorname*{Lim.}_{n=\infty} \frac{1+x^{m_{n}}}{1-x^{m_{n}}} = \left\{\begin{aligned} & +1, \text{ wenn } |x|<1, \\ & -1, \text{ wenn } |x|>1. \end{aligned}\right.\]
Man hat aber
\[\begin{aligned} \frac{1+x^{m_{n}}}{1-x^{m_{n}}} & = \frac{1+x^{m_{0}}}{1-x^{m_{0}}} + \sum_{\nu=1}^{n} \left\{ \frac{1+x^{m_{\nu}}}{1-x^{m_{\nu}}} - \frac{1+x^{m_{\nu-1}}}{1-x^{m_{\nu-1}}} \right\} \\ & = \frac{1+x^{m_{0}}}{1-x^{m_{0}}} + \sum_{\nu=1}^{n} \frac{2x^{m_{\nu-1}}(x^{m_{\nu}-m_{\nu-1}}-1)}{(x^{m_{\nu}}-1)(x^{m_{\nu-1}}-1)}; \end{aligned}\]
setzt man also
\[\psi(x) = \frac{1+x^{m_{0}}}{1-x^{m_{0}}} + \sum_{\nu=1}^{\infty} \frac{2x^{m_{\nu-1}}(x^{m_{\nu}-m_{\nu-1}}-1)}{(x^{m_{\nu}}-1)(x^{m_{\nu-1}}-1)},\]
so convergirt die Reihe auf der rechten Seite dieser Gleichung für jeden Werth von \(x\), dessen absoluter Betrag von \(1\) verschieden ist, und hat den Werth
\[+1 \text{ oder } -1,\]
jenachdem der absolute Betrag von \(x\) kleiner oder grösser als \(1\) ist.

Nimmt man in dem vorstehenden Ausdrucke von \(\psi(x)\)
\[m_{\nu} = 2^{\nu},\]
so erhält derselbe eine besonders einfache Gestalt; es ist dann
\[\psi(x) = \frac{1+x}{1-x} + \frac{2x}{x^{2}-1} + \frac{2x^{2}}{x^{4}-1} + \frac{2x^{4}}{x^{8}-1} + \cdots \text{“}\FnM{or3}\]\par\nobreak \FnT{or3}{Ich bin vor nicht langer Zeit darauf aufmerksam gemacht worden, dass sich in einer Abhandlung des Herrn E. \Sp{Schröder} a. d. J. 1876 (Schloemilch's Zeitschrift für Math. u. Phys., 22. Jahrg. S. 184) die Formel \[\frac{1}{x-x^{-1}} + \frac{1}{x^{2}-x^{-2}} + \frac{1}{x^{4}-x^{-4}} + \frac{1}{x^{8}-x^{-8}} + \cdots = \left\{\begin{aligned} & \frac{x}{x-1}, \text{ wenn } |x|<1, \\ & \frac{1}{x-1}, \text{ wenn } |x|>1, \end{aligned}\right.\] findet, woraus sich die im Texte nachgewiesene Eigenschaft der Function \(\psi(x)\) in dem Falle, wo \(m_{\nu}=2^{\nu}\) ist, unmittelbar ergiebt.}

\NFolio{WE86}{104}Dazu bemerke ich noch Folgendes.

Es ist unmittelbar ersichtlich, dass die von Hrn. \Sp{Tannery} gegebene Reihe in der Nähe jedes Werthes von \(x\), dessen absoluter Betrag nicht gleich \(1\) ist, gleichförmig convergirt.

Ist ferner \(x'\) eine beliebige rationale Function von \(x\), so werden in der Ebene der letzteren Grösse diejenigen Werthe derselben, für die der absolute Betrag von \(x'\) gleich \(1\) ist, durch eine algebraische Curve repräsentirt, welche die Ebene dergestalt in mehrere Stücke zerlegt, dass der absolute Betrag von \(x'\) in einigen Stücken kleiner als \(1\), in den andern grösser als \(1\) ist. Setzt man also
\[\psi(x') = \chi_{1}(x),\]
so ist \(\chi_{1}(x)\) ein Ausdruck von derselben Beschaffenheit wie der von mir im Anfang des \Go{or-B3-s5}{§ 5} d. g. Abhdl. ebenso bezeichnete. Nimmt man insbesondere
\[x' = \frac{1+x}{1-x}\Sic{140},\]
so erhält man einen Ausdruck, der gleich dem von mir mit \(\chi(x)\) bezeichneten den Werth
\[+1 \text{ oder } -1\]
hat, jenachdem der reelle Theil von \(x\) positiv oder negativ ist.

\selectlanguage{german}\frenchspacing
\UnitStart{B5}{No. 5.5}{5.5. Functionen mehrerer Veränderlichen (1879)}
\Source{Berlin: Julius Springer, 1886, pp.~105--164}
\PaperTitle{\NFolio{WE86}{107}Einige auf die Theorie der analytischen Functionen mehrerer Veränderlichen sich beziehende Sätze.}
\Head{\SecKey{B5-s1}\HeadMark{B5-h535}{1. Vorbereitungssatz}1. Vorbereitungssatz.\Fn{Diesen Satz habe ich seit dem Jahre 1860 wiederholt in meinen Universitäts-Vorlesungen vorgetragen.}}
Ist \(F(x, x_{1}, \ldots x_{n})\) eine gegebene, in der Form einer gewöhnlichen Potenzreihe dargestellte Function von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), welche, wenn diese Veränderlichen sämmtlich verschwinden, ebenfalls gleich Null wird, so giebt es stets \Sp{unendlich viele}, dem Convergenzbezirke der Reihe angehörige Werthsysteme der Grössen \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), welche die Gleichung
\[F(x, x_{1}, \ldots x_{n}) = 0\]
befriedigen.

Bei vielen Untersuchungen handelt es sich nun darum, von diesen Werthsystemen alle diejenigen zu bestimmen, für welche der absolute Betrag jeder einzelnen Grösse eine --- beliebig klein anzunehmende --- Grenze \(\delta\) nicht überschreitet.

Diese Aufgabe lässt sich folgendermassen lösen.

Es werde
\[F(x, 0, \ldots 0) \text{ mit } F_{0}(x)\]
bezeichnet und
\[F(x, x_{1}, \ldots x_{n}) = F_{0}(x)-F_{1}(x, x_{1}, \ldots x_{n})\]
gesetzt, so dass \(F_{1}\) für jeden Werth von \(x\) gleich Null wird, wenn \(x_{1}\), \(\ldots\) \(x_{n}\) \NFolio{WE86}{108}sämmtlich verschwinden. Ich nehme nun zunächst an, dass \(F_{0}(x)\) nicht für jeden Werth von \(x\) verschwinde. Dann kann man eine positive Grösse \(\rho\) so annehmen, dass \(F_{0}(x)\) für keinen Werth von \(x\), dessen absoluter Betrag \(>0\), aber \(\leqq\rho\) ist, verschwindet, und dass es zugleich Werthe von \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{n}\), die sämmtlich von Null verschieden sind, giebt, für welche die Reihe \(F_{1}(\rho, x_{1}, \ldots x_{n})\) convergirt. Wenn ferner eine zweite positive Grösse \(\rho_{0}\) so angenommen wird, dass sie \(>0\), aber \(<\rho\) ist, und festgesetzt wird, dass der absolute Betrag von \(x\) zwischen \(\rho_{0}\) und \(\rho\) liege, die absoluten Beträge von \(x_{1}\), \(\ldots\) \(x_{n}\) aber alle unter einer Grenze \(\rho_{1}\) bleiben sollen, so kann man \(\rho_{1}\) so klein annehmen, dass für alle Werthsysteme von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), welche diese Bedingungen erfüllen,
\[F_{0} \text{ dem absoluten Betrage nach \Sp{grösser} als } F_{1}\]
ist. Man hat dann
\[\begin{aligned} \frac{1}{F(x, x_{1}, \ldots x_{n})} & = \frac{1}{F_{0}} + \frac{F_{1}}{F_{0}^{2}} + \frac{F_{1}^{2}}{F_{0}^{3}} + \cdots = \sum_{\lambda=0}^{\lambda=\infty} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda+1}} \\ \frac{\frac{\partial F}{\partial x}}{F} & = \frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} + \sum_{\lambda=1}^{\lambda=\infty} \frac{F_{1}^{\lambda}\frac{\partial F_{0}}{\partial x}}{F_{0}^{\lambda+1}} - \sum_{\lambda=1}^{\lambda=\infty} \frac{F_{1}^{\lambda-1}\frac{\partial F_{1}}{\partial x}}{F_{0}^{\lambda}} \\ & = \frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} - \sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{\partial}{\partial x} \left( \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}} \right). \end{aligned}\]
Es ist aber, da der grösste Werth, welchen der absolute Betrag von \(\frac{F_{1}}{F_{0}}\) für alle jetzt betrachteten Werthe von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) besitzt, kleiner als \(1\) ist, die Reihe
\[\sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}\]
gleichmässig convergent, und daher
\[\frac{\frac{\partial F}{\partial x}}{F} = \frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} - \frac{\partial}{\partial x} \sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}.\] \NFolio{WE86}{109}Es kann ferner, wenn das Anfangsglied in der Entwickelung von \(F_{0}(x)\) den Exponenten \(m\) hat, \(\frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}\) in eine Reihe von der Form
\[\sum_{\mu=0}^{\mu=\infty} G(x_{1}, \ldots x_{n})_{\lambda, \mu} x^{-m\lambda+\mu}\]
entwickelt werden, wo \(G(x_{1}, \ldots x_{n})_{\lambda, \mu}\) eine gewöhnliche Potenzreihe von \(x_{1}\), \(\ldots\) \(x_{n}\) bedeutet; und bei der eben erwähnten Eigenschaft der Reihe
\[\sum_{\lambda=1}^{\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}\]
kann man alle Glieder, welche dieselbe Potenz von \(x\) enthalten, in eines zusammenziehen und erhält so:
\[\sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}} = \sum_{\nu=-\infty}^{\nu=+\infty} G(x_{1}, \ldots x_{n})_{\nu} x^{\nu},\]
wo auch \(G(x_{1}, \ldots x_{n})_{\nu}\) eine gewöhnliche Potenzreihe bezeichnet. Ferner ist
\[\frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} = mx^{-1}+G(x),\]
wo \(G(x)\) eine gewöhnliche Potenzreihe von \(x\) bedeutet. Also:
\[\frac{\frac{\partial F}{\partial x}}{F} = mx^{-1}+G(x)-\frac{\partial}{\partial x} \sum_{\nu=-\infty}^{\nu=+\infty} G(x_{1}, \ldots x_{n})_{\nu}.x^{\nu}\]
Aus dieser Gleichung lässt sich zunächst ersehen, dass, wenn man den Grössen \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{n}\) bestimmte Werthe, die dem absoluten Betrage nach sämmtlich kleiner als \(\rho_{1}\) sind, beilegt, die Gleichung
\[F(x, x_{1}, \ldots x_{n}) = 0\]
stets durch \(m\) Werthe von \(x\), die dem absoluten Betrage nach kleiner als \(\rho\) sind, befriedigt wird, vorausgesetzt, dass jeder so oft gezählt wird als die zugehörige Ordnungszahl anzeigt. (Vgl. S. 10.)

\NFolio{WE86}{110}Dass es überhaupt innerhalb des angegebenen Bereiches Werthe von \(x\) giebt, welche \(F=0\) machen, lässt sich so zeigen: Angenommen, es würde \(F(x, x_{1}, \ldots x_{n})\) bei gegebenen Werthen von \(x_{1}\), \(\ldots\) \(x_{n}\) für keinen der in Rede stehenden Werthe von \(x\) gleich Null, so liesse sich \(\frac{\frac{\partial F}{\partial x}}{F}\) für alle Werthe von \(x\), die dem absoluten Betrage nach kleiner als \(\rho\) sind, in eine nur ganze \Sp{positive} Potenzen von \(x\) enthaltende Reihe entwickeln, und diese müsste für die ihrem absoluten Betrage nach zwischen \(\rho_{0}\) und \(\rho\) liegenden Werthe von \(x\) mit der vorstehenden übereinstimmen. Dies ist aber nicht möglich, da in der letzteren Reihe das Glied \(mx^{-1}\) vorkommt. (Da die erste Ableitung einer Potenzreihe von \(x\) niemals ein Glied mit dem Exponenten \(-1\) enthält, so kann sich das angegebene Glied nicht gegen ein anderes heben). --- Angenommen nun, es seien
\[x', x'', \ldots x^{(r)}\]
die in dem angegebenen Bereiche liegenden Werthe von \(x\), welche die Gleichung \(F(x, x_{1}, \ldots x_{n})=0\) befriedigen, wobei ein jeder in diese Reihe so oft aufzunehmen ist, als seine Ordnungszahl anzeigt, so wird die Differenz
\[\frac{\frac{\partial F}{\partial x}}{F} - \frac{1}{x-x'} - \cdots - \frac{1}{x-x^{(r)}}\]
für keinen Werth von \(x\), dessen absoluter Betrag kleiner als \(\rho\) ist, unendlich gross, und kann daher in eine nur ganze positive Potenzen von \(x\) enthaltende Reihe \(\mathfrak{P}(x)\) entwickelt werden. Für alle Werthe von \(x\), die dem absoluten Betrage nach kleiner als \(\rho\), aber grösser als jede der Grössen \(x'\), \(x''\), \(\ldots\) \(x^{(r)}\) und \(\rho_{0}\) sind, hat man also:
\[\frac{\frac{\partial F}{\partial x}}{F} = \mathfrak{P}(x) + \sum_{\nu=0}^{\nu=\infty} s_{\nu}x^{-\nu-1},\]
wo
\[s_{\nu} = (x')^{\nu} + \cdots + (x^{(r)})^{\nu},\]
und
\[\frac{\frac{\partial F}{\partial x}}{F} = mx^{-1}+G(x) - \sum_{\nu=-\infty}^{\nu=+\infty} G(x_{1}, \ldots x_{n})_{\nu}.\nu x^{\nu-1}\] \NFolio{WE86}{111}Die Vergleichung dieser beiden Ausdrücke von \(\frac{\frac{\partial F}{\partial x}}{F}\) giebt
\[s_{0} = m \text{ oder } r = m\]
d. h. die Anzahl der in Rede stehenden, die Gleichung \(F(x, x_{1}, \ldots x_{n})=0\) befriedigenden Werthe von \(x\) ist gleich dem Grade des Anfangsgliedes von \(F(x, 0, \ldots 0)\).

Ferner ergiebt sich, wenn man
\[\nu = -l \text{ und } l>0 \text{ annimmt}\]
\[s_{l} = lG(x_{1}, \ldots x_{n})_{-l}\]
Setzt man daher:
\[f(x, x_{1}, \ldots x_{n}) = (x-x')\ldots(x-x^{(m)}) = x^{m}+f_{1}x^{m-1}+\cdots+f_{m}\]
so dass
\[\frac{\frac{\partial f}{\partial x}}{f} = \frac{1}{x-x'} + \cdots + \frac{1}{x-x^{(m)}}\]
ist, so erhält man für Werthe von \(x\), die dem absoluten Betrage nach grösser sind als \(x'\), \(\ldots\) \(x^{(m)}\),
\[\frac{mx^{m-1}+(m-1)f_{1}x^{m-2}+\cdots+f_{m-1}}{x^{m}+f_{1}x^{m-1}+\cdots+f_{m}} = mx^{-1}+s_{1}x^{-2}+s_{2}x^{-3}+\cdots\]
und hieraus:
\[\begin{array}{rl} f_{1} & = -s_{1} \\ 2f_{2} & = -s_{2}-s_{1}f_{1} \\ 3f_{3} & = -s_{3}-s_{2}f_{1}-s_{1}f_{2} \\ \hdotsfor{2} \\ mf_{m} & = -s_{m}-s_{m-1}f_{1}-s_{m-2}f_{2}-\cdots-s_{1}f_{m-1}. \end{array}\]

Hiernach sind \(f_{1}\), \(\ldots\) \(f_{m}\) sämmtlich Potenzreihen von \(x_{1}\), \(\ldots\) \(x_{n}\), welche sicher convergiren, wenn alle diese Grössen dem absoluten Betrage nach \NFolio{WE86}{112}kleiner als \(\rho_{1}\) sind. Die gesuchten \(m\) Werthe von \(x\) werden dann gefunden durch Auflösung der Gleichung
\[x^{m}+f_{1}x^{m-1}+\cdots+f_{m} = 0\]
Man erhält ferner durch Vergleichung der beiden Ausdrücke von \(\frac{\frac{\partial F}{\partial x}}{F}\)
\[\mathfrak{P}(x) = G(x) - \sum_{\nu=0}^{\infty} (\nu+1)G(x_{1}, \ldots x_{n})_{\nu+1}.x^{\nu}\]
für alle Werthe von \(x\), die dem absoluten Betrage nach kleiner als \(\rho\) sind.

Setzt man daher
\[\begin{aligned} \mathfrak{G}(x, x_{1}, \ldots x_{n}) & = \int\limits_{0} G(x)dx - \sum_{\nu=0}^{\infty} G(x_{1}, \ldots x_{n})_{\nu+1}x^{\nu+1}, \\ \mathfrak{F}(x, x_{1}, \ldots x_{n}) & = e^{\mathfrak{G}(x, x_{1}, \ldots x_{n})}, \end{aligned}\]
so sind \(\mathfrak{G}\) und \(\mathfrak{F}\) gewöhnliche Potenzreihen von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), welche sicher convergiren, wenn \(|x|<\rho\), \(|x_{1}|<\rho_{1}\), \(\ldots\) \(|x_{n}|<\rho_{1}\). Dabei wird \(\mathfrak{F}=1\), wenn \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) sämmtlich verschwinden.

Aus der Gleichung
\[\frac{\frac{\partial F}{\partial x}}{F} = \frac{\frac{\partial f}{\partial x}}{f} + \frac{\frac{\partial \mathfrak{F}}{\partial x}}{\mathfrak{F}}\]
folgt nun
\[F(x, x_{1}, \ldots x_{n}) = f(x, x_{1}, \ldots x_{n}).C\mathfrak{F}(x, x_{1}, \ldots x_{n}),\]
wo \(C\) den Coëfficienten von \(x^{m}\) in \(F(x, 0, \ldots 0)\) bedeutet.

Die Coëfficienten von \(f\), \(\mathfrak{F}\) sind nun unabhängig von den gewählten Grössen \(\rho\), \(\rho_{1}\); die vorstehende Gleichung muss also gelten für alle Werthe von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), bei denen die Reihen \(F\), \(f\), \(\mathfrak{F}\) alle drei convergiren.

Nehmen wir also eine Grösse \(\delta\) so an, dass erstens alle Werthsysteme von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), in denen jede dieser Grössen dem absoluten Betrage nach die Grenze \(\delta\) nicht überschreitet, dem Convergenzbezirk der genannten drei Reihen angehören, und dass zweitens \(\mathfrak{F}(x, x_{1}, \ldots x_{n})\) für keines derselben verschwindet, so werden diejenigen unter diesen Werthsystemen, welche die Gleichung \(F(x, x_{1}, \ldots x_{n})=0\) befriedigen, durch Auflösung der Gleichung \(m\)ten Grades \(f(x, x_{1}, \ldots x_{n})=0\) bestimmt.

\NFolio{WE86}{113}Es ist hierbei, wie bemerkt, angenommen worden, dass
\[F(x, 0, \ldots 0)\]
nicht identisch gleich Null ist. Ist dies der Fall, so hat man zur Lösung der gestellten Aufgabe folgendermassen zu verfahren.

Man bezeichne mit \((x, x_{1}, \ldots x_{n})_{\lambda}\) die Summe derjenigen Glieder von \(F(x, x_{1}, \ldots x_{n})\), welche von der \(\lambda\)ten Dimension sind, und mit \(\mu\) den kleinsten Werth von \(\lambda\); für welchen die Coëfficienten von \((x, x_{1}, \ldots x_{n})_{\lambda}\) nicht sämmtlich verschwinden, so dass man
\[F(x, x_{1}, \ldots x_{n}) = (x, x_{1}, \ldots x_{n})_{\mu}+(x, x_{1}, \ldots x_{n})_{\mu+1}+\cdots\]
hat. Sodann führe man an Stelle von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) ebenso viele andere Veränderliche \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) ein mittelst der Gleichungen:
\[\begin{array}{ll} x & = c_{00}y+c_{01}y_{1}+\cdots+c_{0n}y_{n} \\ x_{1} & = c_{10}y+c_{11}y_{1}+\cdots+c_{1n}y_{n} \\ \hdotsfor{2} \\ x_{n} & = c_{n0}y+c_{n1}y_{1}+\cdots+c_{nn}y_{n}, \end{array}\]
wo die Grössen \(c_{00}\), \(\ldots\) \(c_{nn}\) Constanten bezeichnen, die keiner andern Beschränkung unterworfen sind, als dass
\[\begin{vmatrix} c_{00}, & \cdots & c_{0n} \\ c_{10}, & \cdots & c_{1n} \\ \hdotsfor{3} \\ c_{n0}, & \cdots & c_{nn} \end{vmatrix}\]
und
\[(c_{00}, c_{10}, \ldots c_{n0})_{\mu}\]
von Null verschieden sein müssen. Durch diese Substitution verwandelt sich \(F(x, x_{1}, \ldots x_{n})\) in eine ähnliche Function von \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\), welche mit \(\overline{F}(y, y_{1}, \ldots y_{n})\) bezeichnet werden möge. Dann hat man:
\[\overline{F}(y, 0, \ldots 0) = (c_{00}, c_{10}, \ldots c_{n0})_{\mu}y^{\mu}+(c_{00}, c_{10}, \ldots c_{n0})_{\mu+1}y^{\mu+1}+\cdots\]

Es ist also die Function \(\overline{F}(y, 0, \ldots 0)\) nicht identisch gleich Null und ihr Anfangsglied von der \(\mu\)ten Ordnung.

Man kann daher nach dem Bewiesenen \(\overline{F}(y, y_{1}, \ldots y_{n})\) darstellen in der Form
\[\overline{F}(y, y_{1}, \ldots y_{n}) = \left(y^{\mu}+y^{\mu-1}\mathfrak{G}_{1}(y_{1}, \ldots y_{n})+\cdots+\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n})\right)\overline{\mathfrak{G}}(y, y_{1}, \ldots y_{n}),\] \NFolio{WE86}{114}wo \(\mathfrak{G}_{1}\), \(\ldots\) \(\mathfrak{G}_{\mu}\) Potenzreihen von \(y_{1}\), \(\ldots\) \(y_{n}\) bezeichnen, die sämmtlich gleich Null werden, wenn diese Veränderlichen sämmtlich verschwinden, während \(\overline{\mathfrak{G}}(y, y_{1}, \ldots y_{n})\) eine Potenzreihe von \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) ist, welche einen von Null verschiedenen Werth erhält, wenn \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) sämmtlich gleich Null gesetzt werden. Die letztere Reihe kann nun in eine ebenso beschaffene Potenzreihe von \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) verwandelt werden, die mit \(\mathfrak{G}(x, x_{1}, \ldots x_{n})\) bezeichnet werden möge. Dann hat man
\[F(x, x_{1}, \ldots x_{n}) = \left(y^{\mu}+y^{\mu-1}\mathfrak{G}_{1}(y_{1}, \ldots y_{n})+\cdots+\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n})\right)\mathfrak{G}(x, x_{1}, \ldots x_{n})\]

Nun kann man \(\delta\) so klein annehmen, dass für jedes Werthsystem der Grössen \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), in welchem jede einzelne dem absoluten Betrage nach kleiner als \(\delta\) ist, erstens \(\mathfrak{G}(x, x_{1}, \ldots x_{n})\) einen von Null verschiedenen Werth erhält und zweitens das entsprechende Werthsystem der Grössen \(y_{1}\), \(\ldots\) \(y_{n}\) dem gemeinschaftlichen Convergenzbezirke der Reihen \(\mathfrak{G}_{1}(y_{1}, \ldots y_{n})\), \(\ldots\) \(\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n})\) angehört. Hieraus ergiebt sich Folgendes:

Wenn man zu jedem dem gemeinschaftlichen Convergenzbezirke der Reihen \(\mathfrak{G}_{1}\), \(\ldots\) \(\mathfrak{G}_{\mu}\) angehörigen Werthsysteme \(y_{1}\), \(\ldots\) \(y_{n}\) die \(\mu\) der Gleichung
\[y^{\mu}+y^{\mu-1}\mathfrak{G}_{1}(y_{1}, \ldots y_{n})+\cdots+\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n}) = 0\]
genügenden Werthe von \(y\) bestimmt, und dann aus den so sich ergebenden Werthsystemen \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) die entsprechenden Werthsysteme \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) berechnet, so finden sich unter den letzteren alle diejenigen, welche die Gleichung \(F(x, x_{1}, \ldots x_{n})=0\) befriedigen und die Bedingung erfüllen, dass jede einzelne Grösse dem absoluten Betrage nach kleiner als die angegebene Grösse \(\delta\) ist.

\Head{\SecKey{B5-s2}2.}
Eine Potenzreihe \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) ist durch eine andere \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) \Sp{theilbar}, wenn sich eine dritte Reihe \(\mathfrak{P}_{2}(x_{1}, \ldots x_{n})\) so bestimmen lässt, dass
\[\mathfrak{P}_{1}(x_{1}, \ldots x_{n}) = \mathfrak{P}_{0}(x_{1}, \ldots x_{n})\mathfrak{P}_{2}(x_{1}, \ldots x_{n})\]
ist.

Hat \(\mathfrak{P}_{0}\) an der Stelle \((x_{1}=0, \ldots x_{n}=0)\) einen von Null verschiedenen Werth, so existirt stets eine die vorstehende Gleichung befriedigende \NFolio{WE86}{115}Reihe \(\mathfrak{P}_{2}\); dagegen ist dies nicht der Fall, wenn \(\mathfrak{P}_{0}(0, \ldots 0)=0\) ist, während \(\mathfrak{P}_{1}(0, \ldots 0)\) einen von Null verschiedenen Werth hat. Es bleibt daher nur zu untersuchen, unter welchen Bedingungen \(\mathfrak{P}_{1}\) durch \(\mathfrak{P}_{0}\) theilbar ist in dem Falle, wo
\[\mathfrak{P}_{0}(0, \ldots 0), \quad \mathfrak{P}_{1}(0, \ldots 0)\]
beide gleich Null sind.

Man führe (wie in \Go{or-B5-s1}{Art. 1}) an Stelle von \(x_{1}\), \(\ldots\) \(x_{n}\) \(n\) andere Veränderliche \(t_{1}\), \(\ldots\) \(t_{n}\) ein, indem man
\[\begin{array}{ll} x_{1} & = g_{11}t_{1}+\cdots+g_{1n}t_{n} \\ \hdotsfor{2} \\ x_{n} & = g_{n1}t_{1}+\cdots+g_{nn}t_{n} \end{array}\]
setzt und die Constanten \(g_{11}\), \(g_{12}\), \(\ldots\) \(g_{nn}\) so wählt, dass erstens \(x_{1}\), \(\ldots\) \(x_{n}\) von einander unabhängige Functionen der Grössen \(t_{1}\), \(\ldots\) \(t_{n}\) sind, und zweitens weder \(\mathfrak{P}_{0}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) noch \(\mathfrak{P}_{1}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) für jeden Werth von \(t_{1}\) verschwindet. Wenn dann die höchsten Potenzen von \(t_{1}\), durch welche diese beiden Functionen von \(t_{1}\) theilbar sind, beziehlich die Exponenten \(\mu\), \(\nu\) haben, so kann man, wie in \Go{or-B5-s1}{Art. 1} gezeigt worden,
\[\begin{array}{lcccl} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & \text{auf} & \text{die} & \text{Form} & G_{0}(t_{1}, t_{2}, \ldots t_{n})\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & \text{„} & \text{„} & \text{„} & G_{1}(t_{1}, t_{2}, \ldots t_{n})\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n}) \end{array}\]
bringen, wo
\[\begin{aligned} G_{0}(t_{1}, t_{2}, \ldots t_{n}) & = t_{1}^{\mu}+\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = t_{1}^{\nu}+\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\mu}\Sic{141}(t_{2}, \ldots t_{n}) \end{aligned}\]
ist. Dabei verschwinden \(\overset{0}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{0}{\mathfrak{P}}_{\mu}\), \(\overset{1}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{1}{\mathfrak{P}}_{\nu}\) sämmtlich an der Stelle \((t_{2}=0, \ldots t_{n}=0)\), während \(\overline{\mathfrak{P}}_{0}(0, \ldots 0)\), \(\overline{\mathfrak{P}}_{1}(0, \ldots 0)\) beide einen von Null verschiedenen Werth haben.

Man nehme nun eine positive Grösse \(\delta\) so an, dass für jedes den Bedingungen
\[|t_{1}| \leqq \delta, \ldots |t_{n}| \leqq \delta\] \NFolio{WE86}{116}genügende Werthsystem \((t_{1}, \ldots t_{n})\) die angegebenen Umformungen von \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) gelten. Dann kann man ferner eine positive Grösse \(\delta_{1}\), die kleiner als \(\delta\) ist, so annehmen, dass für jedes den Bedingungen
\[|t_{2}| \leqq \delta_{1}, \ldots |t_{n}| \leqq \delta_{1}\]
genügende Werthsystem \((t_{2}, \ldots t_{n})\) jede der beiden Gleichungen
\[\begin{aligned} & G_{0}(t_{1}, t_{2}, \ldots t_{n}) = 0, \\ & G_{1}(t_{1}, t_{2}, \ldots t_{n}) = 0 \end{aligned}\]
nur durch solche Werthe von \(t_{1}\), die dem absoluten Betrage nach kleiner als \(\delta\) sind, befriedigt wird. Sind für irgend ein System bestimmter Werthe von \(t_{2}\), \(\ldots\) \(t_{n}\)
\[t_{1}', t_{1}'', \ldots t_{1}^{(m)}\]
die von einander verschiedenen Werthe von \(t_{1}\), welche der einen oder der anderen dieser Gleichungen, oder auch beiden genügen, so hat man
\[\frac{G_{1}(t_{1}, t_{2}, \ldots t_{n})}{G_{0}(t_{1}, t_{2}, \ldots t_{n})} = (t_{1}-t_{1}')^{\lambda_{1}} \ldots (t_{1}-t_{1}^{(m)})^{\lambda_{m}},\]
wo \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) ganze Zahlen bezeichnen, deren Summe gleich \(\nu-\mu\) ist. Hat eine dieser Zahlen einen negativen Werth, so kann man der Grösse \(t_{1}\) einen solchen Werth geben, dass
\[\left| \frac{G_{1}(t_{1}, t_{2}, \ldots t_{n})}{G_{0}(t_{1}, t_{2}, \ldots t_{n})} \right| > g\]
ist, wo \(g\) eine beliebig angenommene positive Grösse bedeutet, ohne dass \(G_{0}(t_{1}, t_{2}, \ldots t_{n})=0\) ist. Infolge der Gleichung
\[\frac{\mathfrak{P}_{1}(x_{1}, \ldots x_{n})}{\mathfrak{P}_{0}(x_{1}, \ldots x_{n})} = \frac{G_{1}(t_{1}, t_{2}, \ldots t_{n})}{G_{0}(t_{1}, t_{2}, \ldots t_{n})} \cdot \frac{\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})}\]
existiren also in jeder noch so kleinen Umgebung der Stelle \((0, 0 \ldots 0)\) Werthsysteme \((x_{1}, \ldots x_{n})\), für die der Quotient
\[\frac{\mathfrak{P}_{1}(x_{1}, \ldots x_{n})}{\mathfrak{P}_{0}(x_{1}, \ldots x_{n})}\] \NFolio{WE86}{117}dem absoluten Betrage nach jede beliebig angenommene Grösse übertrifft. Daraus folgt sofort, dass, wenn \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) durch \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) theilbar sein soll, jede der Zahlen \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) positiv oder gleich Null, und somit (zunächst unter der Voraussetzung, dass \(t_{2}\), \(\ldots\) \(t_{n}\) bestimmte, den Bedingungen
\[|t_{2}| \leqq \delta_{1}, \ldots |t_{n}| \leqq \delta_{1}\]
genügende Werthe haben, und der absolute Betrag der Veränderlichen \(t_{1}\) nicht grösser als \(\delta\) sei) \(G_{1}(t_{1}, t_{2}, \ldots t_{n})\) durch \(G_{0}(t_{1}, t_{2}, \ldots t_{n})\) theilbar sein muss. Dazu ist zuerst erforderlich, dass \(\nu\geqq\mu\) sei.

Nun kann man aber, wenn diese Bedingung erfüllt ist, und
\[A_{0}t_{\nu}^{\mu}\Sic{142}+A_{1}t_{1}^{\mu-1}+\cdots+A_{\mu}, \quad B_{0}t_{1}^{\nu}+B_{1}t_{1}^{\nu-1}+\cdots+B_{\nu}\]
zwei ganze Functionen von \(t_{1}\) mit unbestimmten Coëfficienten sind, zwei andere Functionen
\[C_{0}t_{1}^{\nu-\mu}+\cdots+C_{\nu-\mu}, \quad D_{1}t_{1}^{\mu-1}+\cdots\Sic{143} D_{\mu}\]
dergestalt bestimmen, dass die Gleichung
\[\begin{aligned} & A_{0}^{\nu-\mu+1}(B_{0}t_{1}^{\nu}+\cdots+B_{\nu}) \\ & = (A_{0}t_{1}^{\mu}+\cdots+A_{\mu})(C_{0}t_{1}^{\nu-\mu}+\cdots+C_{\nu-\mu})+D_{1}t_{1}^{\mu-1}+\cdots+D_{\mu} \end{aligned}\]
besteht; und es sind dann
\[C_{0}, \ldots C_{\nu-\mu}, \quad D_{1}, \ldots D_{\mu}\]
ganze Functionen von \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\). Die nothwendigen und hinreichenden Bedingungen dafür, dass bei bestimmten Werthen von \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\) und unter der Voraussetzung, dass \(A_{0}\) nicht den Werth Null habe,
\[B_{0}t_{1}^{\nu}+\cdots+B_{\nu} \text{ durch } A_{0}t_{1}^{\mu}+\cdots+A_{\mu} \text{ theilbar sei},\]
werden dann durch die \(\mu\) Gleichungen
\[D_{1}=0, \ldots D_{\mu}=0\]
ausgedrückt.

\NFolio{WE86}{118}Setzt man nun
\[\begin{aligned} & A_{0}=1, \quad A_{1}=\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots A_{\mu}=\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ & B_{0}=1, \quad B_{1}=\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots B_{\nu}=\overset{1}{\mathfrak{P}}_{\nu}(t_{1}\Sic{144}, \ldots t_{n}), \end{aligned}\]
so werden \(C_{0}\), \(\ldots\) \(C_{\nu-\mu}\), \(D_{1}\), \(\ldots\) \(D_{\mu}\) Potenzreihen von \(t_{2}\), \(\ldots\) \(t_{n}\), die sämmtlich an der Stelle \((t_{2}=0, \ldots t_{n}=0)\) verschwinden und mit
\[\overset{3}{\mathfrak{P}}_{0}(t_{2}, \ldots t_{n}), \ldots \overset{3}{\mathfrak{P}}_{\nu-\mu}(t_{2}, \ldots t_{n}); \quad \overset{4}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n})\]
bezeichnet werden mögen. Damit \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) durch \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) theilbar sei, müssen nun
\[\overset{4}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{1}\Sic{145}, \ldots t_{n})\]
sämmtlich verschwinden, wenn
\[|t_{2}| \leqq \delta_{1}, \ldots |t_{n}| \leqq \delta_{1}.\]
Dies ist aber nur möglich, wenn in jeder Reihe sämmtliche Coëfficienten gleich Null sind.

Angenommen nun, diese Bedingung sei erfüllt, so hat man
\[\begin{aligned} G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = G_{0}(t_{1}, t_{2}, \ldots t_{n}).\left(t_{1}^{\nu-\mu}+\cdots+\overset{3}{\mathfrak{P}}_{\nu-\mu}(t_{2}, \ldots t_{n})\right) \\ & = G_{0}(t_{1}, t_{2}, \ldots t_{n}).G_{3}(t_{1}, t_{2}, \ldots t_{n}) \end{aligned}\]
und daher
\[\begin{aligned} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & = G_{0}(t_{1}, t_{2}, \ldots t_{n}).\overline{\mathfrak{P}}_{0}(t_{1}, t_{2}, \ldots t_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & = G_{0}(t_{1}, t_{2}, \ldots t_{n}).G_{3}(t_{1}, t_{2}, \ldots t_{n}).\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n}) \\ & = \mathfrak{P}_{0}(x_{1}, x_{2}, \ldots x_{n}).G_{3}(t_{1}, t_{2}, \ldots t_{n}).\frac{\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})} \\ & = \mathfrak{P}_{0}(x_{1}, x_{2}, \ldots x_{n}).\overline{\mathfrak{P}}_{2}(t_{1}, t_{2}, \ldots t_{n}). \end{aligned}\]
Verwandelt man nunmehr \(\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})\) in eine Potenzreihe von \(x_{1}\), \(\ldots\) \(x_{n}\), so ergiebt sich
\[\mathfrak{P}_{1}(x_{1}, \ldots x_{n}) = \mathfrak{P}_{0}(x_{1}, x_{2}, \ldots x_{n})\mathfrak{P}_{2}(x_{1}, x_{2}, \ldots x_{n}).\] \NFolio{WE86}{119}Wir haben also folgenden Satz:

Es seien \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) zwei Potenzreihen von \(x_{1}\), \(\ldots\) \(x_{n}\), welche beide an der Stelle \((x_{1}=0, \ldots x_{n}=0)\) verschwinden. Man bilde auf die angegebene Weise die beiden Ausdrücke
\[\begin{aligned} & t_{1}^{\mu}+\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ & t_{1}^{\nu}+\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n}), \end{aligned}\]
und setze aus \(\overset{0}{\mathfrak{P}}_{0}\Sic{146}\), \(\ldots\) \(\overset{0}{\mathfrak{P}}_{\mu}\), \(\overset{1}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{1}{\mathfrak{P}}_{\nu}\) die Potenzreihen
\[\overset{4}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n})\]
zusammen. Die \Sp{nothwendige} und \Sp{hinreichende} Bedingung dafür, dass \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) durch \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) \Sp{theilbar} sei, besteht dann darin, dass in jeder der Reihen \(\overset{4}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{4}{\mathfrak{P}}_{\mu}\) \Sp{sämmtliche Coëfficienten gleich Null sein müssen.}

Es geht aber auch aus dem Vorstehenden hervor, dass nur in dem Falle, wo eine der mit \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) bezeichneten Zahlen negativ ist, \(\mathfrak{P}_{1}\) nicht durch \(\mathfrak{P}_{0}\) theilbar ist. Daraus lässt sich schliessen:

Kann man zeigen, dass der absolute Betrag des Quotienten
\[\frac{\mathfrak{P}_{1}(x_{1}, \ldots x_{n})}{\mathfrak{P}_{0}(x_{1}, \ldots x_{n})},\]
wenn \((x_{1}, \ldots x_{n})\) in einer gewissen Umgebung der Stelle \((0, \ldots 0)\) und so, dass \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) nicht gleich Null ist, angenommen wird, stets kleiner als eine angebbare Grösse ist, so reicht dies aus, um festzustellen, dass \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) durch \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) theilbar ist.

Denn wäre das Letztere nicht der Fall, so müsste wenigstens eine der Zahlen \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) negativ sein, und es existirte, wie gezeigt worden, innerhalb jeder Umgebung der Stelle \((0, \ldots 0)\) ein Werthsystem \((x_{1}, \ldots x_{n})\), für welches der absolute Betrag des in Rede stehenden Quotienten jede angebbare Grösse überträfe, ohne dass \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) gleich Null wäre; was der Voraussetzung widerspricht.

In jedem Falle, wo entschieden werden kann, ob der Quotient \(\frac{\mathfrak{P}_{1}}{\mathfrak{P}_{0}}\) die angegebene Beschaffenheit hat oder nicht, ist man demnach der Bildung der Reihen \(\overset{4}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{4}{\mathfrak{P}}_{\mu}\) überhoben.

\NFolio{WE86}{120}Es soll nun ferner untersucht werden, \Sp{unter welchen Bedingungen zwei Reihen} \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\), die beide an der Stelle \((0, \ldots 0)\) verschwinden, \Sp{einen gemeinschaftlichen Theiler} von derselben Form, der ebenfalls an der Stelle \((0, \ldots 0)\) verschwindet, besitzen.

Angenommen, man habe
\[\begin{aligned} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n}).\mathfrak{P}_{3}(x_{1}, \ldots x_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n}).\mathfrak{P}_{4}(x_{1}, \ldots x_{n}), \end{aligned}\]
und es sei \(\mathfrak{P}_{2}(0, \ldots 0)=0\). Man verwandle wieder \(\mathfrak{P}_{0}\), \(\mathfrak{P}_{1}\) auf die angegebene Weise in Functionen von \(t_{1}\), \(\ldots\) \(t_{n}\). Zufolge der in Betreff der Functionen \(\mathfrak{P}_{0}(g_{11}t_{1}, \ldots g_{n1}t_{1})\), \(\mathfrak{P}_{1}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) gemachten Voraussetzung kann auch \(\mathfrak{P}_{2}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) nicht für jeden Werth von \(t_{1}\) verschwinden; die höchste Potenz von \(t_{1}\), durch welche diese Function theilbar ist, habe den Exponenten \(\lambda_{1}\Sic{147}\), so kann man
\[\mathfrak{P}_{2}(x_{1}, \ldots x_{n}) \text{ auf die Form } G_{2}(t_{1}, t_{2}, \ldots t_{n})\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})\]
bringen, wo
\[G_{2}(t_{1}, t_{2}, \ldots t_{n}) = t_{1}^{\lambda}+\overset{2}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\lambda-1}+\cdots+\overset{2}{\mathfrak{P}}_{\lambda}(t_{2}, \ldots t_{n}),\]
und \(\overline{\mathfrak{P}}_{2}(0, \ldots 0)\) nicht gleich Null ist.

\noindent Dann hat man
\[\begin{aligned} G_{0}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})\frac{\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})}\mathfrak{P}_{3}(x_{1}, \ldots x_{n}) = G_{2}(t_{1}, t_{2}, \ldots t_{n})\mathfrak{P}_{5}(t_{1}, \ldots t_{n}) \\ G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})\frac{\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})}\Sic{148}\mathfrak{P}_{4}(x_{1}, \ldots x_{n}) = G_{2}(t_{1}, t_{2}, \ldots t_{n})\mathfrak{P}_{6}(t_{1}, \ldots t_{n}). \end{aligned}\]
Es sind also
\[G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n})\]
beide durch \(G_{2}(t_{1}, t_{2}, \ldots t_{n})\) theilbar.

Nun kann man bekanntlich, wenn
\[A_{0}, A_{1}, \ldots A_{\mu}, \quad B_{0}, B_{1}, \ldots B_{\nu}\] \NFolio{WE86}{121}unbestimmte Grössen bedeuten, aus denselben eine Reihe von ganzen Functionen
\[C, C_{1}, C_{2}, \ldots\]
zusammensetzen, vermittelst welcher sich die nothwendigen und hinreichenden Bedingungen dafür, dass bei bestimmten Werthen von \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\) und unter der Voraussetzung, dass weder \(A_{0}\) noch \(B_{0}\) gleich Null sei, die Functionen
\[A_{0}t_{1}^{\mu}+\cdots+A_{\mu}, \quad B_{0}t_{1}^{\nu}+\cdots+B_{\nu}\]
einen grössten gemeinschaftlichen Theiler \(\lambda\)ten Grades besitzen, sich folgendermassen ausdrücken lassen: Es muss \(C_{\lambda}\) in der Reihe der Grössen \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) die erste sein, welche nicht gleich Null ist.

Diese Bedingung als erfüllt vorausgesetzt, stellt sich dann der grösste gemeinschaftliche Theiler der beiden Functionen in der Form
\[t_{1}^{\lambda}+\frac{C_{\lambda}'}{C_{\lambda}}t_{1}^{\lambda-1}+\cdots+\frac{C_{\lambda}^{(\lambda)}}{C_{\lambda}}\]
dar, wo \(C_{\lambda}'\), \(\ldots\) \(C_{\lambda}^{(\lambda)}\) ebenfalls ganze Functionen von \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\) sind. Nimmt man
\[\begin{aligned} & A_{0}=1, \quad A_{1}=\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots A_{\mu}=\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ & B_{0}=1, \quad B_{1}=\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots B_{\nu}=\overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n}), \end{aligned}\]
so werden \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\); \(C_{\lambda}'\), \(C_{\lambda}''\), \(\ldots\) Potenzreihen von \(t_{2}\), \(\ldots\) \(t_{n}\), die mit
\[\mathfrak{P}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(1)}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(2)}(t_{2}, \ldots t_{n})\ldots; \mathfrak{P}^{(\lambda, 1)}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(\lambda, 2)}(t_{1}\Sic{149}, \ldots t_{n}), \ldots\]
bezeichnet werden mögen. Dann muss, damit für ein bestimmtes Werthsystem \((t_{2}, \ldots t_{n})\)
\[G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n}),\]
als Functionen von \(t_{1}\) betrachtet, einen gemeinschaftlichen Theiler haben,
\[\mathfrak{P}(t_{2}, \ldots t_{n}) = 0\] \NFolio{WE86}{122}sein. Diese Gleichung besteht also bei der in Betreff der Functionen \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) gemachten Annahme, wenn man den Grössen \(t_{2}\), \(\ldots\) \(t_{n}\) solche Werthe giebt, für welche die angegebenen Umformungen von \(\mathfrak{P}_{0}\), \(\mathfrak{P}_{1}\) gelten; woraus folgt, dass die Coëfficienten der Reihe \(\mathfrak{P}(t_{2}, \ldots t_{n})\) sämmtlich gleich Null sein müssen.

Damit ist die \Sp{nothwendige} Bedingung dafür, dass \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) einen gemeinschaftlichen Theiler besitzen, festgestellt.

Angenommen nun, es seien für zwei gegebene Potenzreihen \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) die im Vorstehenden definirten Functionen
\[\begin{gathered} G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n}) \\ \mathfrak{P}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(1)}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(2)}(t_{2}, \ldots t_{n}), \ldots \end{gathered}\]
gebildet, und es ergebe sich, dass die Coëfficienten der Reihe \(\mathfrak{P}(t_{2}, \ldots \mathrm{t}_{n})\) sämmtlich gleich Null sind, so wie ferner, dass \(\mathfrak{P}^{(\lambda)}\) in der Reihe der Functionen \(\mathfrak{P}\), \(\mathfrak{P}^{(1)}\), \(\ldots\) die erste sei, die nicht identisch gleich Null ist. Nimmt man dann im Innern des gemeinschaftlichen Convergenzbezirkes der Reihen
\[\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}), \quad \overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n})\]
irgend ein bestimmtes Werthsystem \((t_{2}, \ldots t_{n}\Sic{150})\) der Grössen \(t_{2}\), \(\ldots\) \(t_{n}\) an und unterwirft diese der Bedingung, dass
\[|t_{2}| \leqq |\tau_{2}|, \ldots |t_{n}| \leqq |\tau_{n}|\]
und \(\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})\) nicht gleich Null sein soll, so haben
\[G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n}),\]
als Functionen von \(t_{1}\) betrachtet, einen grössten gemeinschaftlichen Theiler vom Grade \(\lambda\), der zunächst in der Form
\[t_{1}^{\lambda}+\frac{\mathfrak{P}^{(\lambda, 1)}(t_{2}, \ldots t_{n})}{\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})}t_{1}^{\lambda-1}+\cdots+\frac{\mathfrak{P}^{(\lambda, \lambda)}(t_{2}, \ldots t_{n})}{\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})}\]
erhalten wird. Die Werthe von \(t_{1}\), für welche diese Function verschwindet, sind sämmtlich unter denen, für die \(G_{0}(t_{1}, t_{2}, \ldots t_{n})=0\) wird, enthalten. \NFolio{WE86}{123}Jeder der letzteren aber hat, wie man auch \(t_{2}\), \(\ldots\) \(t_{n}\) den angegebenen Bedingungen entsprechend annehmen möge, einen endlichen Werth, dessen absoluter Betrag unterhalb einer angebbaren, von \(t_{2}\), \(\ldots\) \(t_{n}\) unabhängigen Grenze liegt. Dasselbe gilt also auch von dem Bruch
\[\frac{\mathfrak{P}^{(\lambda, \lambda')}(t_{2}, \ldots t_{n})}{\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})}, \quad (\lambda' = 1, \ldots \lambda)\]
woraus sich nach dem Obigen ergiebt, dass der Zähler durch den Nenner theilbar ist. Damit ist bewiesen, dass der vorstehende gemeinschaftliche Theiler von \(G_{0}(t_{1}, t_{2}, \ldots t_{n})\) und \(G_{1}(t_{1}, t_{2}, \ldots t_{n})\) in der Form
\[G_{2}(t_{1}, t_{2}, \ldots t_{n}\Sic{151} = t_{1}^{\lambda}+\overset{2}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\lambda-1}+\cdots+\overset{2}{\mathfrak{P}}_{\lambda}(t_{2}, \ldots t_{n})\]
dargestellt werden kann.

Betrachtet man nun wieder \(G_{0}(t_{1}, t_{2}, \ldots t_{n})\), \(G_{1}(t_{1}, t_{2}, \ldots t_{n})\), \(G_{2}(t_{1}, t_{2}, \ldots t_{n})\) als Functionen von \(t_{1}\) und dividirt die beiden ersten durch die dritte, so ergiebt sich:
\[\begin{aligned} G_{0}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})G_{3}(t_{1}, t_{2}, \ldots t_{n}) \\ G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})G_{4}(t_{1}, t_{2}, \ldots t_{n}), \end{aligned}\]
wo \(G_{3}\), \(G_{4}\) ganze Functionen von \(t_{1}\), deren Coëfficienten Potenzreihen von \(t_{2}\), \(\ldots\) \(t_{n}\) sind, bezeichnen.

Multiplicirt man sodann die erste dieser Gleichungen mit \(\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})\), die zweite mit \(\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})\) und drückt darauf \(t_{1}\), \(\ldots\) \(t_{n}\) durch \(x_{1}\), \(\ldots\) \(x_{n}\) aus, so ergiebt sich:
\[\begin{aligned} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n})\mathfrak{P}_{3}(x_{1}, \ldots x_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n})\mathfrak{P}_{4}(x_{1}, \ldots x_{n}), \end{aligned}\]
wo
\[\mathfrak{P}_{2}(x_{1}, \ldots x_{n}) = G_{2}(t_{1}, t_{2}, \ldots t_{n})\]
ist.

Es lässt sich nun ferner beweisen, dass \(\mathfrak{P}_{3}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{4}(x_{1}, \ldots x_{n})\) nicht beide durch eine an der Stelle \((x_{1}=0, \ldots x_{n}=0)\) verschwindende Potenzreihe von \(x_{1}\), \(\ldots\) \(x_{n}\) theilbar sind.

\NFolio{WE86}{124}Es ist:
\[\begin{aligned} \mathfrak{P}_3(x_1, \ldots x_n) &= G_3(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, t_2, \ldots t_n) \\ \mathfrak{P}_4(x_1, \ldots x_n) &= G_4(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_1(t_1, t_2, \ldots t_n). \end{aligned}\]
Wären nun \(\mathfrak{P}_3(x_1, \ldots x_n)\), \(\mathfrak{P}_4(x_1, \ldots x_n)\) beide durch eine an der Stelle \((x_1=0, \ldots x_n=0)\) verschwindende Potenzreihe von \(x_1\), \(\ldots\) \(x_n\) theilbar, so müssten sich, wie oben gezeigt worden ist, zwei Grössen \(\delta\), \(\delta_1\) so annehmen lassen, dass für jedes den Bedingungen
\[|t_2|\leqq\delta_1, \ldots |t_n|\leqq\delta_1\]
genügende Werthsystem \((t_2, \ldots t_n)\) die Gleichungen
\[\begin{aligned} G_3(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, \ldots t_n) &= 0, \\ G_4(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_1(t_1, \ldots t_n) &= 0 \end{aligned}\]
durch einen und denselben Werth von \(t_1\), dessen absoluter Betrag kleiner als \(\delta\) wäre, befriedigt würden. Bei hinlänglich kleinen Werthen von \(\delta\), \(\delta_1\) müsste dieser Werth von \(t_1\) also den beiden Gleichungen
\[\begin{aligned} G_3(t_1, t_2, \ldots t_n) &= 0, \\ G_4(t_1, t_2, \ldots t_n) &= 0 \end{aligned}\]
genügen, und es hätten somit für jedes den angegebenen Bedingungen entsprechende Werthsystem \((t_2, \ldots t_n)\)
\[G_3(t_1, t_2, \ldots t_n) \text{ und } G_4(t_1, t_2, \ldots t_n)\]
als Functionen von \(t_1\) betrachtet einen gemeinschaftlichen Theiler, und daher
\[G_0(t_1, t_2, \ldots t_n) \text{ und } G_1(t_1, t_2, \ldots t_n)\]
einen gemeinschaftlichen Theiler von höherem als dem \(\lambda\)ten Grade. Dies ist aber nicht der Fall, wenn man \(t_2\), \(\ldots\) \(t_n\) so annimmt, dass \(\mathfrak{P}^{(\lambda)}(t_2, \ldots t_n)\) nicht verschwindet; und es ist somit die Annahme, dass \(\mathfrak{P}_3(x_1, \ldots x_n)\) und \(\mathfrak{P}_4(x_1, \ldots x_n)\) beide durch eine an der Stelle \((x_1=0, \ldots x_n=0)\) verschwindende Potenzreihe von \(x_1\), \(\ldots\) \(x_n\) theilbar seien, unstatthaft.

\NFolio{WE86}{125}Wir haben also den Satz:

Die \Sp{nothwendige} und \Sp{hinreichende} Bedingung dafür, dass zwei gegebene, an der Stelle \((x_1=0, \ldots x_n=0)\) verschwindende Potenzreihen \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) beide durch eine dritte Reihe von derselben Beschaffenheit \Sp{theilbar} seien, besteht darin, dass die Coëfficienten einer bestimmten, nach der gegebenen Vorschrift zu bildenden Potenzreihe von \(n-1\) Veränderlichen \(t_2\), \(\ldots\) \(t_n\) sämmtlich gleich Null sein müssen. Ferner ist es, wenn diese Bedingung erfüllt ist, stets möglich, \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) in der Form
\[\begin{aligned} \mathfrak{P}_0(x_1, \ldots x_n) &= \mathfrak{P}_2(x_1, \ldots x_n)\ \mathfrak{P}_4(x_1, \ldots x_n) \\ \mathfrak{P}_1(x_1, \ldots x_n) &= \mathfrak{P}_2(x_1, \ldots x_n)\ \mathfrak{P}_5(x_1, \ldots x_n) \end{aligned}\]
so ausdrücken\Sic{152}, dass \(\mathfrak{P}_4(x_1, \ldots x_n)\), \(\mathfrak{P}_5(x_1, \ldots x_n)\) keinen an der Stelle \((x_1=0, \ldots x_n=0)\) verschwindenden gemeinschaftlichen Theiler haben.\Fn{Es lässt sich aus dem Vorhergehenden noch leicht ableiten, dass jede Potenzreihe von \(x_1\), \(\ldots\) \(x_n\), durch welche die gegebenen Reihen beide theilbar sind, nothwendig ein Theiler von \(\mathfrak{P}_2(x_1, \ldots x_n)\) ist.}

Hieran knüpfen sich nun noch einige andere Sätze.

Ich nehme jetzt an, es seien \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) nicht beide durch eine an der Stelle \((0, \ldots 0)\) verschwindende Potenzreihe von \(x_1\), \(\ldots\) \(x_n\) theilbar, aber \(\mathfrak{P}_0(0, \ldots 0)\) und \(\mathfrak{P}_1(0, \ldots 0)\) gleich Null. Dann giebt es in jeder Umgebung der Stelle \((0, \ldots 0)\) unendlich viele Werthsysteme \((x_1, \ldots x_n)\), für die sowohl \(\mathfrak{P}_0(x_1, \ldots x_n)\) als \(\mathfrak{P}_1(x_1, \ldots x_n)\) verschwindet. Denn man drücke wieder \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) auf die angegebene Weise durch die Veränderlichen \(t_1\), \(t_2\), \(\ldots\) \(t_n\) aus, bestimme die Function \(\mathfrak{P}(t_2, \ldots t_n)\) und nehme auch die Grössen \(\delta\), \(\delta_1\) so an, wie oben festgesetzt worden ist. Dann giebt es unendlich viele, den Bedingungen
\[|t_2|\leqq\delta_1, \ldots |t_n|\leqq\delta_1\]
entsprechende Werthsysteme \((t_2, \ldots t_n)\), für die
\[\mathfrak{P}(t_2, \ldots t_n) = 0\]
ist, und zu jedem dieser Werthsysteme giebt es wenigstens einen Werth \NFolio{WE86}{126}von \(t_1\), dessen absoluter Betrag kleiner als \(\delta\) ist, und der die beiden Gleichungen
\[\begin{aligned} \mathrm{G}_0(t_1, t_2, \ldots t_n) &= 0, \\ G_1(t_1, t_2, \ldots t_n) &= 0 \end{aligned}\]
befriedigt; woraus das zu Beweisende unmittelbar folgt.

Man nehme jetzt im Gebiete der Grössen \(x_1\), \(\ldots\) \(x_n\) irgend einen die Stelle \((0, \ldots 0)\) umgebenden Bezirk so an, dass für jedes demselben angehörige Werthsystem \((x_1, \ldots x_n)\) nicht nur die Gleichungen
\[\begin{aligned} \mathfrak{P}_0(x_1, \ldots x_n) &= G_0(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, \ldots t_n) \\ \mathfrak{P}_1(x_1, \ldots x_n) &= G_1(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_1(t_1, \ldots t_n) \end{aligned}\]
gelten, sondern auch \(\overline{\mathfrak{P}}_0(t_1, \ldots t_n)\), \(\overline{\mathfrak{P}}_1(t_1, \ldots t_n)\) beide einen von Null verschiedenen Werth haben; und setze, unter \((c_1, \ldots c_n)\) irgend ein bestimmtes Werthsystem der Grössen \(x_1\), \(\ldots\) \(x_n\) in dem genannten Bezirke und unter \((b_1, \ldots b_n)\) das entsprechende Werthsystem der Grössen \(t_1\), \(\ldots\) \(t_n\) verstehend,
\[\begin{gathered} x_1=c_1+u_1, \ldots x_n=c_n+u_n \\ t_1=b_1+s_1, \ldots t_n=b_n+s_n, \end{gathered}\]
so dass man
\[\begin{gathered} u_1 = g_{11}s_1+\cdots+g_{1n}s_n, \ldots u_n = g_{n1}s_1+\cdots+g_{nn}s_n \\ \mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n) = G_0(b_1+s_1, b_2+s_2, \ldots b_n+s_n)\ \overline{\mathfrak{P}}_0(b_1+s_1, \ldots b_n+s_n) \\ \mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n) = G_1(b_1+s_1, b_2+s_2, \ldots b_n+s_n)\ \overline{\mathfrak{P}}_1(b_1+s_1, \ldots b_n+s_n) \end{gathered}\]
hat.

Es können nun \(\mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n)\), \(\mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n)\), als Potenzreihen von \(u_1\), \(\ldots\) \(u_n\) betrachtet, einen an der Stelle \((u_1=0, \ldots u_n=0)\) verschwindenden gemeinschaftlichen Theiler nur in dem Falle besitzen, wo \(\mathfrak{P}_0(c_1, \ldots c_n)\), \(\mathfrak{P}_1(c_1, \ldots c_n)\) beide gleich Null sind. Dann ist auch
\[\begin{aligned} G_0(b_1, b_2, \ldots b_n) &= 0, \\ G_1(b_1, b_2, \ldots b_n) &= 0; \end{aligned}\] \NFolio{WE86}{127}es geht aber aus den Ausdrücken von \(G_0\), \(G_1\) hervor, dass weder \(G_0(b_1+s_1, b_2, \ldots b_n)\) noch \(G_1(b_1+s_1, b_2, \ldots b_n)\) für jeden Werth von \(s_1\) verschwindet; man kann also
\Wide{\small}{3pt}{\[\begin{aligned} G_0(b_1+s_1, b_2+s_2, \ldots b_n+s_n) &\text{ auf die Form } \left(s_1^{m}+\overset{0}{\mathfrak{P}}(s_2, \ldots s_n)_1 s_1^{m-1}+\cdots+\overset{0}{\mathfrak{P}}(s_2, \ldots s_n)_m\right)\overline{\mathfrak{P}}(s_1, \ldots s_n)_0 \\ G_1(b_1+s_1, b_2+s_2, \ldots b_n+s_n) &\quad \text{„} \quad \text{„} \quad \text{„} \quad \left(s_1^{n}+\overset{1}{\mathfrak{P}}(s_2, \ldots s_n)_1 s_1^{n-1}+\cdots+\overset{1}{\mathfrak{P}}(s_2, \ldots s_n)_n\right)\overline{\mathfrak{P}}(s_1, \ldots s_n)_1 \end{aligned}\]}
in der Art bringen, dass
\[\begin{aligned} &\overset{0}{\mathfrak{P}}(0, \ldots 0)_1, \ldots \overset{0}{\mathfrak{P}}(0, \ldots 0)_m, \\ &\overset{1}{\mathfrak{P}}(0, \ldots 0)_1, \ldots \overset{1}{\mathfrak{P}}(0, \ldots 0)_n \end{aligned}\]
sämmtlich gleich Null sind, während \(\overline{\mathfrak{P}}(0, \ldots 0)_0\), \(\overline{\mathfrak{P}}(0, \ldots 0)_1\) beide einen von Null verschiedenen Werth haben.

Angenommen nun, \(\mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n)\), \(\mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n)\) wären beide durch eine dritte an der Stelle \((u_1=0, \ldots u_n=0)\) verschwindende Potenzreihe von \(u_1\), \(\ldots\) \(u_n\) theilbar, so würde sich nach dem Vorhergehenden zu jedem System unendlich kleiner Werthe von \(s_2\), \(\ldots\) \(s_n\) ein ebenfalls unendlich kleiner Werth von \(s_1\) finden lassen für den
\[G_0(b_1+s_1, b_2+s_2, \ldots b_n+s_n), \quad G_1(b_1+s_1, b_2+s_2, \ldots b_n+s_n)\]
beide gleich Null wären. Dann aber müsste
\[\mathfrak{P}(b_2+s_2, \ldots b_n+s_n) = 0\]
für jedes System unendlich kleiner Werthe von \(s_2\), \(\ldots\) \(s_n\) sein, was nach einem bekannten Satze nur der Fall ist, wenn
\[\mathfrak{P}(t_2, \ldots t_n)\]
für jedes dem Convergenzbezirk der Reihe angehörige Werthsystem \(t_2\), \(\ldots\) \(t_n\) verschwindet, also die Coëfficienten der Reihe sämmtlich gleich Null sind. Bei der in Betreff der Reihen \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) gemachten Annahme ist aber \(\mathfrak{P}(t_2, \ldots t_n)\) nicht identisch gleich Null; und es ist somit erwiesen:

\NFolio{WE86}{128}Wenn die Reihen
\[\mathfrak{P}_0(x_1, \ldots x_n), \quad \mathfrak{P}_1(x_1, \ldots x_n)\]
keinen an der Stelle \((x_1=0, \ldots x_n=0)\) verschwindenden gemeinschaftlichen Theiler besitzen, so haben auch
\[\mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n), \quad \mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n)\]
als Potenzreihen von \(u_1\), \(\ldots\) \(u_n\) betrachtet, keinen an der Stelle \((u_1=0, \ldots u_n=0)\) verschwindenden gemeinschaftlichen Theiler, vorausgesetzt, dass die Stelle \((x_1=c_1, \ldots x_n=c_n)\) innerhalb einer gewissen --- oben definirten --- Umgebung der Stelle \((x_1=0, \ldots x_n=0)\) angenommen werde.

\Head{\SecKey{B5-s3}\HeadMark{B5-h585}{3. Zur Theorie der eindeutigen analytischen Functionen beliebig vieler Veränderlichen}3.\NL Zur Theorie der eindeutigen analytischen Functionen beliebig vieler Veränderlichen.}
Ich sage von einer eindeutigen analytischen Function \(f(x_1, \ldots x_n)\), sie verhalte sich an einer bestimmten Stelle \((a_1, \ldots a_n)\) regulär, wenn sie in einer gewissen Umgebung dieser Stelle durch eine Reihe von der Form
\[\begin{gathered} \sum\left\{A_{\nu_1, \ldots \nu_n}(x_1-a_1)^{\nu_1} \ldots (x_n-a_n)^{\nu_n}\right\} \\ (\nu_1, \ldots \nu_n = 0, \ldots \infty) \end{gathered}\]
dargestellt werden kann, wo \(\nu_1\), \(\ldots\) \(\nu_n\) ganze Zahlen bezeichnen und unter den Coëfficienten \(A_{\nu_1, \ldots \nu_n}\) von \(x_1\), \(\ldots\) \(x_n\) unabhängige Grössen zu verstehen sind. Diese Reihe nenne ich dann ein reguläres Element der Function. Dabei ist zu bemerken, dass die Grössen \(a_1\), \(\ldots\) \(a_n\) zum Theil oder auch alle den Werth \(\infty\) haben können, wenn festgesetzt wird, dass das Zeichen \(x-\infty\) gleichbedeutend mit \(\frac{1}{x}\) sein soll.

Aus der vorstehenden Definition ergiebt sich nun sofort:

Verhält sich eine eindeutige analytische Function \(f(x_1, \ldots x_n)\) regulär an einer bestimmten Stelle \((a_1, \ldots a_n)\), so gilt dasselbe auch von jeder Stelle \((a_1', \ldots a_n')\), die in einer gewissen Umgebung der ersteren liegt.

\NFolio{WE86}{129}Denn es sei \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) die Reihe, welche die betrachtete Function in der Umgebung von \((a_1, \ldots a_n)\) darstellt, so lässt sich aus derselben, wenn man im Innern ihres Convergenzbezirkes eine Stelle \((a_1', \ldots a_n')\) willkürlich annimmt, eine andere Reihe \(\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\) dergestalt ableiten, dass für alle einer gewissen Umgebung der Stelle \((a_1', \ldots a_n')\) angehörigen Werthsysteme \((x_1, \ldots x_n)\) die Gleichung
\[\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_1'\Sic{153}) = \mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\]
besteht. Es ist also \(\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\) ebenfalls ein Element der Function \(f(x_1, \ldots x_n)\), und es verhält sich diese demnach auch an der Stelle \((a_1', \ldots a_n')\) regulär.

Die Gesammtheit der Stellen, an denen die Function \(f(x_1, \ldots x_n)\) sich regulär verhält, bildet hiernach ein \(2n\)-fach ausgedehntes Continuum im Gebiet der Grössen \(x_1\), \(\ldots\) \(x_n\).

Dieses Continuum ist nun nothwendig \Sp{begrenzt}.

Angenommen nämlich, es sei \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) irgend ein Element der Function \(f\), wobei verausgesetzt\Sic{154} werde, dass die Stelle \((a_1, \ldots a_n)\) im Endlichen liege; so können zwei Fälle eintreten:

1. Convergirt die Reihe \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) für jedes System endlicher Werthe der Grössen \(x_1\), \(\ldots\) \(x_n\), so besteht, wenn \(\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\) irgend ein reguläres Element der Function \(f\) ist, für jedes dem Convergenzbezirk der Reihe \(\mathfrak{P}_1\) angehörige System endlicher Werthe von \(x_1\), \(\ldots\) \(x_n\) die Gleichung
\[\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n') = \mathfrak{P}(x_1-a_1, \ldots x_n-a_n).\]
Dies ist aber unmöglich, wenn die Grössen \(a_1'\), \(\ldots\) \(a_n'\) nicht sämmtlich endliche Werthe haben, woraus folgt, dass in dem angenommenen Falle eine Stelle \((x_1, \ldots x_n)\) im Innern oder an der Grenze des in Rede stehenden Continuums liegt, je nachdem die Grössen \(x_1\), \(\ldots\) \(x_n\) sämmtlich endliche Werthe haben oder nicht.

2. Liegen die den Convergenzbezirk der Reihe \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) begrenzenden Stellen alle oder zum Theil im Endlichen, so giebt es, wie in der Functionentheorie gezeigt wird, unter ihnen mindestens eine Stelle, an der sich \(f(x_1, \ldots x_n)\) nicht regulär verhält; eine solche Stelle liegt dann auch an der Grenze des in Rede stehenden Continuums.

Dies festgestellt, nenne ich jede an der Grenze dieses Continuums liegende Stelle eine \Sp{singuläre} Stelle für die betrachtete Function.

\NFolio{WE86}{130}Ist \((a_1', \ldots a_n')\) eine solche singuläre Stelle, so kann es möglicherweise eine Potenzreihe
\[\mathfrak{P}_0(x_1-a_1', \ldots x_n-a_n')\]
geben, die für \(x_1=a_1'\), \(\ldots\) \(x_n=a_n'\) verschwindet und so beschaffen ist, dass das Product
\[\mathfrak{P}_0(x_1-a_1', \ldots x_n-a_n')\ f(x_1, \ldots x_n)\]
für alle einer gewissen Umgebung der Stelle \((a_1', \ldots a_n')\) angehörigen Werthsysteme \((x_1, \ldots x_n)\) in der Form
\[\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\]
dargestellt werden kann. In diesem Falle nenne ich \((a_1', \ldots a_n')\) eine \Sp{ausserwesentliche}, in jedem andern Falle eine \Sp{wesentliche} singuläre Stelle.

Es giebt aber, wenn \(n>1\) ist, \Sp{zwei wohl von einander zu unterscheidende Arten von ausserwesentlichen singulären Stellen.}

Ist \((a_1, \ldots a_n)\) irgend eine solche Stelle, so lässt sich die Function \(f(x_1, \ldots x_n)\) für hinlänglich kleine Werthe der Differenzen \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) stets dergestalt in der Form
\[\frac{\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)}{\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)}\]
darstellen, dass \(\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)\), \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) nicht beide durch eine dritte, an der Stelle \((a_1, \ldots a_n)\) verschwindende Reihe \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) theilbar sind.

Wenn dann \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) an der Stelle \((a_1, \ldots a_n)\) einen von Null verschiedenen Werth hat, so ist für alle einer unendlich kleinen Umgebung der Stelle \((a_1, \ldots a_n)\) angehörigen Werthsysteme \((x_1, \ldots x_n)\) der Werth von \(f(x_1, \ldots x_n)\) unendlich gross, und daher
\[f(x_1, \ldots x_n)=\infty \text{ für } (x_1=a_1, \ldots x_n=a_n).\]

Verschwinden dagegen \(\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)\), \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) beide an der Stelle \((a_1, \ldots a_n)\), so kann man (nach \Go{or-B5-s1}{Art. 1}), indem man homogene lineare Functionen \(t_1\), \(t_2\), \(\ldots\) \(t_n\) von \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) einführt, \NFolio{WE86}{131}in mannigfaltiger Weise
\Wide{\small}{3pt}{\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &\text{ auf die Form } \left(t_1^{\mu}+\overset{0}{\mathfrak{P}}_1(t_2 \ldots t_n)t_1^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_2 \ldots t_n)\right)\overline{\mathfrak{P}}_0(x_1-a_1, \ldots x_n-a_n) \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &\quad \text{„} \quad \text{„} \quad \text{„} \quad \left(t_1^{\nu}+\overset{1}{\mathfrak{P}}_1(t_2 \ldots t_n)t_1^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_2 \ldots t_n)\right)\overline{\mathfrak{P}}_1(x_1-a_1, \ldots x_n-a_n) \end{aligned}\]}
bringen, dergestalt dass
\[\overset{0}{\mathfrak{P}}_1(t_2, \ldots t_n), \ldots \overset{0}{\mathfrak{P}}_{\mu}(t_2, \ldots t_n), \quad \overset{1}{\mathfrak{P}}_1(t_2, \ldots t_n), \ldots \overset{1}{\mathfrak{P}}_{\nu}(t_2, \ldots t_n)\]
für \(t_2=0\), \(\ldots\) \(t_n=0\) verschwinden, \(\overline{\mathfrak{P}}_0(0, \ldots 0)\), \(\overline{\mathfrak{P}}_1(0, \ldots 0)\) beide von Null verschieden sind und die Functionen
\[\begin{aligned} &t_1^{\mu}+\overset{0}{\mathfrak{P}}_1(t_2, \ldots t_n)\,t_1^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_2, \ldots t_n), \\ &t_1^{\nu}+\overset{1}{\mathfrak{P}}_2\Sic{155}(t_2, \ldots t_n)\,t_1^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_2, \ldots t_n) \end{aligned}\]
keinen an der Stelle \((t_1=0, \ldots t_n=0)\) verschwindenden gemeinschaftlichen Theiler besitzen. Dann existiren unzählige Systeme unendlich kleiner Werthe \(t_1\), \(t_2\), \(\ldots\) \(t_n\), für welche die erste der vorstehenden Functionen, nicht aber zugleich die zweite verschwindet; woraus folgt, dass es in jeder noch so kleinen Umgebung von \((a_1, \ldots a_n)\) andere Stellen \((x_1, \ldots x_n)\) giebt, an denen \(\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)\) verschwindet, \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) aber nicht, so dass an jeder solchen Stelle \(f(x_1, \ldots x_n)=\infty\) ist. Es hat aber, wenn \(b\) eine beliebig angenommene endliche Grösse ist, die Function
\[\frac{1}{f(x_1, \ldots x_n)-b}\]
in der Umgebung der Stelle \((a_1, \ldots a_n)\) dieselbe Form wie \(f(x_1, \ldots x_n)\); es existiren also in jeder Umgebung von \((a_1, \ldots a_n)\) auch Stellen, an denen
\[\frac{1}{f(x_1, \ldots x_n)-b} = \infty\]
d. h.
\[f(x_1, \ldots x_n) = b\]
ist. Es kann also \(f(x_1, \ldots x_n)\) in dem jetzt betrachteten Falle \Sp{in einer unendlich kleinen Umgebung der singulären Stelle \((a_1, \ldots a_n)\) jeden beliebigen Werth annehmen} und besitzt deshalb an dieser Stelle selbst keinen bestimmten Werth.

\NFolio{WE86}{132}Hierzu ist noch Folgendes zu bemerken:

Die Gesammtheit der Stellen, an denen sich \(f(x_1, \ldots x_n)\) wie eine rationale Function verhält --- d. h. die Gesammtheit der nicht singulären und der ausserwesentlichen singulären Stellen --- ist ein \(2n\)-fach ausgedehntes Continuum, dessen Begrenzung die wesentlichen singulären Stellen bilden.

Ist \((a_1, \ldots a_n)\) irgend eine bestimmte Stelle im Innern dieses Continuums, und hat \(f(a_1, \ldots a_n)\) einen bestimmten endlichen Werth, so verhält sich, wie schon oben angegeben worden ist, \(f(x_1, \ldots x_n)\) in einer bestimmten Umgebung der Stelle \((a_1, \ldots a_n)\) überall regulär.

Ist \(f(a_1, \ldots a_n)=\infty\), so giebt es in jeder Umgebung der Stelle \((a_1, \ldots a_n)\), die keine singuläre Stelle der Function
\[\frac{1}{f(x_1, \ldots x_n)}\]
enthält, unendlich viele, eine \((2n-2)\)-fache Mannigfaltigkeit bildende Stellen, an denen die Function \(f(x_1, \ldots x_n)\) den Werth \(\infty\) hat, während sie sich an allen übrigen Stellen des genannten Bereiches regulär verhält.

Hat endlich \(f(x_1, \ldots x_n)\) an der Stelle \((a_1, \ldots a_n)\) keinen bestimmten Werth, so giebt es in jeder Umgebung dieser Stelle nicht nur unendlich viele andere singuläre Stellen, an denen \(f(x_1, \ldots x_n)\) den Werth \(\infty\) hat --- was schon vorhin nachgewiesen ist --- sondern auch, wenn \(n>2\) ist, unendlich viele Stellen, an denen \(f(x_1, \ldots x_n)\) \Sp{keinen bestimmten} Werth hat. Das Letztere lässt sich folgendermassen zeigen:

Es gelte für alle Werthsysteme \((x_1, \ldots x_n)\) in der Umgebung von \((a_1, \ldots a_n)\) die Gleichung
\[\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)f(x_1, \ldots x_n) = \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n),\]
unter der gestatteten Annahme, dass die Potenzreihen \(\mathfrak{P}_0\), \(\mathfrak{P}_1\) keinen an der Stelle \((a_1, \ldots a_n)\) verschwindenden gemeinschaftlichen Theiler haben. Innerhalb des gemeinschaftlichen Convergenzbezirks der beiden Reihen nehme man eine Stelle \((a_1', \ldots a_n')\) zunächst beliebig an, und setze
\[\begin{gathered} x_1-a_1=\xi_1, \ldots x_n-a_n=\xi_n \\ x_1-a_1'=\xi_1', \ldots x_n-a_n'=\xi_n'. \end{gathered}\] \NFolio{WE86}{133}Ferner sei \(c_{\varkappa}\) der Werth von \(\xi_{\varkappa}\) für \(x_{\varkappa}=a_{\varkappa}'\), und \(\eta_{\varkappa}=\xi_{\varkappa}-c_{\varkappa}\), so sind \(\xi_{\varkappa}'\), \(\eta_{\varkappa}\) lineare Functionen von \(x_{\varkappa}\), die beide für \(x_{\varkappa}=a_{\varkappa}'\) verschwinden; man hat daher
\[\eta_{\varkappa} = \frac{h_{\varkappa}\xi_{\varkappa}'}{1+l_{\varkappa}\xi_{\varkappa}'}, \quad \xi_{\varkappa}' = \frac{\eta_{\varkappa}}{k_{\varkappa}-l_{\varkappa}\eta_{\varkappa}}\Sic{156}, \tag{$\varkappa=1, \ldots n$}\]
wo \(h_{\varkappa}\), \(l_{\varkappa}\) Constanten bezeichnen. (Wenn \(a_{\varkappa}\) nicht \(=\infty\) ist, so ist \(h_{\varkappa}=1\), \(l_{\varkappa}=0\).) Entwickelt man nun
\[\mathfrak{P}_0(c_1+\eta_1, \ldots c_n+\eta_n), \quad \mathfrak{P}_1(c_1+\eta_1, \ldots c_n+\eta_n)\]
nach Potenzen von \(\eta_1\), \(\ldots\) \(\eta_n\) und verwandelt die so sich ergebenden Reihen in Potenzreihen von \(\xi_1'\), \(\ldots\) \(\xi_n'\), die mit
\[\mathfrak{P}_2(\xi_1', \ldots \xi_n'), \quad \mathfrak{P}_3(\xi_1', \ldots \xi_n')\]
bezeichnet werden mögen, so gelten für alle einer bestimmten Umgebung der Stelle \((a_1', \ldots a_n')\) angehörigen Werthsysteme \((x_1, \ldots x_n)\) die Gleichungen
\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_2(x_1-a_1', \ldots x_n-a_n'), \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_3(x_1-a_1', \ldots x_n-a_n'), \\ \mathfrak{P}_2(x_1-a_1', \ldots x_n-a_n')f(x_1, \ldots x_n) &= \mathfrak{P}_3(x_1-a_1', \ldots x_n-a_n'). \end{aligned}\]
Nun nehme man --- was dem am Schlusse von \Go{or-B5-s2}{Art. 2} Bewiesenen zufolge stets angeht --- \(n\) positive Grössen \(C_1\), \(\ldots\) \(C_n\) so an, dass erstens die Stelle \((\xi_1=C_1, \ldots \xi_n=C_n)\) im gemeinschaftlichen Convergenzbezirk der Reihen \(\mathfrak{P}_0(\xi_1, \ldots \xi_n)\), \(\mathfrak{P}_1(\xi_1, \ldots \xi_n)\) liegt, und dass zweitens, wenn man \(c_1\), \(\ldots\) \(c_n\) den Bedingungen
\[|c_1|\leqq C_1, \ldots |c_n|\leqq C_n\]
unterwirft, \(\mathfrak{P}_0(c_1+\eta_1, \ldots c_n+\eta_n)\), \(\mathfrak{P}_1(c_1+\eta_1, \ldots c_n+\eta_n)\), als Potenzreihen von \(\eta_1\), \(\ldots\) \(\eta_n\) betrachtet, keinen an der Stelle \((\eta_1=0, \ldots \eta_n=0)\) verschwindenden gemeinschaftlichen Theiler haben. Dann besitzen auch die Reihen \(\mathfrak{P}_2(x_1-a_1', \ldots x_n-a_n')\) und \(\mathfrak{P}_3(x_1-a_1', \ldots x_n-a_n')\), wie sofort erhellt, keinen an der Stelle \((x_1=a_1', \ldots x_n=a_n')\) verschwindenden gemeinschaftlichen Theilern\Sic{157}, und es hat daher nach dem vorhin Bewiesenen \NFolio{WE86}{134}\(f(x_1, \ldots x_n)\) an der Stelle \((a_1', \ldots a_n')\) keinen bestimmten Werth, wenn \(\mathfrak{P}_2(0, \ldots 0)\), \(\mathfrak{P}_3(0, \ldots 0)\) beide gleich Null sind. Es giebt aber, wenn \(n>2\) ist, wie am Schlusse von \Go{or-B5-s2}{No. 2} gezeigt worden ist, unendlich viele, den vorstehenden Bedingungen genügende Werthsysteme \((c_1, \ldots c_n)\), für welche die beiden Gleichungen
\[\mathfrak{P}_0(c_1, \ldots c_n) = 0, \quad \mathfrak{P}_1(c_1, \ldots c_n) = 0\]
bestehen; jedem dieser Werthsysteme, deren Gesammtheit eine \((2n-4)\)-fache Mannigfaltigkeit bildet, entspricht also im Gebiete der Grössen \(x_1\), \(\ldots\) \(x_n\) innerhalb des durch die Bedingungen
\[|x_1-a_1|\leqq C_1, \ldots |x_n-a_n|\leqq C_n\]
definirten Bezirkes eine Stelle \((a_1', \ldots a_n')\), an der \(f(x_1, \ldots x_n)\) \Sp{keinen bestimmten} Werth hat.

Hieran knüpft sich noch eine wichtige Bemerkung.

Es seien zwei beliebige Potenzreihen
\[\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n), \quad \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\]
gegeben, so lässt sich für die dem Innern des gemeinschaftlichen Convergenzbezirks der beiden Reihen angehörigen Stellen \((x_1, \ldots x_n)\), deren Gesammtheit mit \(\mathfrak{G}\) bezeichnet werde, eine eindeutige Function \(f(x_1, \ldots x_n)\) in folgender Weise definiren:

Ist \(x_1'\), \(\ldots\) \(x_n'\) eine Stelle von \(\mathfrak{G}\), an der \(\mathfrak{P}_0\), \(\mathfrak{P}_1\) nicht beide verschwinden, so soll
\[f(x_1', \ldots x_n') = \frac{\mathfrak{P}_1(x_1'-a_1, \ldots x_n'-a_n)}{\mathfrak{P}_0(x_1'-a_1, \ldots x_n'-a_n)}\]
sein.

Hat aber an einer Stelle \((x_1', \ldots x_n')\) sowohl \(\mathfrak{P}_1\) als \(\mathfrak{P}_0\) den Werth Null, so bringe man auf die im Vorgehenden angegebene Weise
\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &\text{ auf die Form } \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n') \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &\quad \text{„} \quad \text{„} \quad \text{„} \quad \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n'), \end{aligned}\]
in der Art, dass die Reihen \(\mathfrak{P}_2\), \(\mathfrak{P}_3\) keinen an der Stelle \((x_1=x_1', \ldots x_n=x_n')\) verschwindenden gemeinschaftlichen Theiler haben. Wenn dann
\[\mathfrak{P}_2(0, \ldots 0), \quad \mathfrak{P}_3(0, \ldots 0)\] \NFolio{WE86}{135}nicht beide gleich Null sind, so soll
\[f(x_1', \ldots x_n') = \frac{\mathfrak{P}_3(0, \ldots 0)}{\mathfrak{P}_2(0, \ldots 0)}\]
sein. Dagegen soll, wenn sowohl
\[\mathfrak{P}_3(0, \ldots 0) = 0 \text{ als } \mathfrak{P}_2(0, \ldots 0) = 0\]
ist, \(f(x_1, \ldots x_n)\) an der Stelle \((x_1', \ldots x_n')\) keinen bestimmten Werth haben.

Dies lässt sich auch so ausdrücken. Ist \((x_1', \ldots x_n')\) irgend eine bestimmte Stelle von \(\mathfrak{G}\), so kann man stets zwei Potenzreihen
\[\mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n'), \quad \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_1'\Sic{158})\]
ohne einen an der Stelle \((x_1=x_1', \ldots x_n=x_n')\) verschwindenden gemeinschaftlichen Theiler so bestimmen, dass an allen einer bestimmten Umgebung der Stelle \((x_1', \ldots x_n')\) angehörigen Stellen die Gleichung
\[\mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) = \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\]
besteht. Dann ist
\[f(x_1', \ldots x_n') = \frac{\mathfrak{P}_3(0, \ldots 0)}{\mathfrak{P}_2(0, \ldots 0)}\]
zu setzen, mit der Massgabe, dass, wenn so dargestellt \(f(x_1', \ldots x_n')\) in der Form \(\frac{0}{0}\) erscheint, der Function \(f\) an der Stelle \((x_1', \ldots x_n')\) kein bestimmter Werth beizulegen ist.

Es ist nun zu zeigen, dass die so definirte Function \(f(x_1, \ldots x_n)\) innerhalb des Bereiches \(\mathfrak{G}\) eine eindeutige analytische Function ist, für welche diejenigen Stellen, an denen sie der gegebenen Definition gemäss den Werth \(\infty\) hat oder unbestimmt ist, ausserwesentliche singuläre Stellen in dem oben festgestellten Sinne sind, während sie an allen übrigen Stellen sich regulär verhält.

Es sei \((x_1', \ldots x_n')\) irgend eine bestimmte Stelle von \(\mathfrak{G}\), und
\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n').\mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n') \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n').\mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n'), \end{aligned}\] \NFolio{WE86}{136}wo \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\mathfrak{P}_4\) dieselbe Bedeutung wie im Vorstehenden haben, und \(\mathfrak{P}_4\) sich auf eine Constante reduciren kann. Nach dem oben Bewiesenen kann man nun eine Umgebung der Stelle \((x_1', \ldots x_n')\) so bestimmen, dass, wenn \((x_1'', \ldots x_n'')\) eine bestimmte Stelle dieser Umgebung ist, und man aus \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\mathfrak{P}_4\) die drei Potenzreihen \(\overline{\mathfrak{P}}_2\), \(\overline{\mathfrak{P}}_3\), \(\overline{\mathfrak{P}}_4\) von \(x_1-x_1''\), \(\ldots\) \(x_n-x_n''\) ableitet, für welche bei hinlänglich kleinen Werthen dieser Differenzen, die Gleichungen
\[\begin{aligned} \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n') &= \overline{\mathfrak{P}}_2(x_1-x_1'', \ldots x_n-x_n'') \\ \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n') &= \overline{\mathfrak{P}}_3(x_1-x_1'', \ldots x_n-x_n'') \\ \mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n') &= \overline{\mathfrak{P}}_4(x_1-x_1'', \ldots x_n-x_n'') \end{aligned}\]
bestehen, die beiden Reihen \(\overline{\mathfrak{P}}_2\), \(\overline{\mathfrak{P}}_3\) keinen an der Stelle \((x_1=x_1'', \ldots x_n=x_n'')\) verschwindenden gemeinschaftlichen Theiler besitzen. Wenn dann \(f(x_1'', \ldots x_n'')\) einen bestimmten endlichen Werth hat, so ist
\[\begin{aligned} f(x_1'', \ldots x_n'') &= \frac{\overline{\mathfrak{P}}_3(0, \ldots 0)}{\overline{\mathfrak{P}}_2(0, \ldots 0)} \\ &= \frac{\mathfrak{P}_3(x_1''-x_1', \ldots x_n''-x_n')}{\mathfrak{P}_2(x_1''-x_1', \ldots x_n''-x_n')} \end{aligned}\]
d. h. es gilt die Gleichung
\[f(x_1, \ldots x_n) = \frac{\mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')}{\mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')}\]
innerhalb einer gewissen Umgebung der Stelle \((x_1', \ldots x_n')\) für alle Stellen \((x_1, \ldots x_n)\), an denen \(f(x_1, \ldots x_n)\) einen bestimmten endlichen Werth hat. Wenn daher \(\mathfrak{P}_2(0, \ldots 0)\) \Sp{nicht} \(=0\) ist, so verhält sich \(f(x_1, \ldots x_n)\) an der Stelle \((x_1', \ldots x_n')\) regulär.

Ist \(\mathfrak{P}_2(0, \ldots 0)=0\), nicht aber \(\mathfrak{P}_3(0, \ldots 0)\), so kann man die in Rede stehende Umgebung von \((x_1', \ldots x_n')\) so klein annehmen, dass an allen Stellen derselben der absolute Betrag von \(f(x_1, \ldots x_n)\) grösser ist als jede beliebig angenommene endliche Grösse, so dass \(f(x_1', \ldots x_n')=\infty\) zu setzen ist, wie der Ausdruck von \(f(x_1, \ldots x_n)\) angiebt.

Sind endlich \(\mathfrak{P}_2(0, \ldots 0)\), \(\mathfrak{P}_3(0, \ldots 0)\) beide gleich Null, so giebt es, wie oben gezeigt worden ist, in jeder noch so kleinen Umgebung von \NFolio{WE86}{137}\((x_1', \ldots x_n')\) Stellen, an denen die Function \(f(x_1, \ldots x_n)\) einen beliebig vorgeschriebenen Werth hat; sie hat also an der Stelle \((x_1', \ldots x_n')\) selbst keinen bestimmten Werth.

Damit ist bewiesen, dass die in der angegebenen Weise definirte Function \(f(x_1, \ldots x_n)\) innerhalb des Bezirkes \(\mathfrak{G}\) sich überall wie eine rationale Function verhält.

\Head{\SecKey{B5-s4}\HeadMark{B5-h617}{4. Zur Theorie der ganzen eindeutigen Functionen von beliebig vielen Veränderlichen}4.\NL Zur Theorie der ganzen eindeutigen Functionen von beliebig vielen Veränderlichen.}
Dem Vorstehenden zufolge stellt eine Potenzreihe \(\mathfrak{P}(x_1, \ldots x_n)\), die für jedes System endlicher Werthe der Veränderlichen \(x_1\), \(\ldots\) \(x_n\) convergirt, eine eindeutige Function \(f(x_1, \ldots x_n)\) dar, die sich an jeder im Endlichen des Grössengebiets \((x_1, \ldots x_n)\) liegenden Stelle regulär verhält.

Umgekehrt weiss man, dass jede eindeutige Function \(f(x_1, \ldots x_n)\), die sich an allen im Endlichen liegenden Stellen des Gebietes \((x_1, \ldots x_n)\) regulär verhält, durch eine für jedes System endlicher Werthe von \(x_1\), \(\ldots\) \(x_n\) convergirende Reihe \(\mathfrak{P}(x_1, \ldots x_n)\) ausgedrückt werden kann.

Ich nenne eine solche Function \(f(x_1, \ldots x_n)\) eine \Sp{ganze} Function. Hat die Reihe, durch welche sie dargestellt wird, unendlich viele Glieder, deren Coëfficienten nicht gleich Null sind, so ist die Function eine transcendente.

Sind ferner zwei Potenzreihen \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) gegeben, welche beide für jedes System endlicher Werthe von \(x_1\), \(\ldots\) \(x_n\) convergiren, so wird durch den Quotienten
\[\frac{\mathfrak{P}_1(x_1, \ldots x_n)}{\mathfrak{P}_0(x_1, \ldots x_n)}\]
den in \Go{or-B5-s3}{Art. 3} festgesetzten Bestimmungen gemäss eine eindeutige Function \(f(x_1, \ldots x_n)\) definirt, die dadurch charakterisirt ist, dass sie sich an jeder im Endlichen liegenden Stelle des Grössengebiets \((x_1, \ldots x_n)\) wie eine rationale Function verhält.

Ob aber umgekehrt jede eindeutige Function \(f(x_1, \ldots x_n)\), welche sich im Endlichen überall wie eine rationale Function verhält --- also, wenn \((a_1, \ldots a_n)\) irgend ein System endlicher Werthe ist, in einer gewissen Umgebung der Stelle \((a_1, \ldots a_n)\) als Quotient zweier Potenzreihen \NFolio{WE86}{138}von \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) ausgedrückt werden kann ---, auch als Quotient zweier für jedes System endlicher Werthe von \(x_1\), \(\ldots\) \(x_n\) convergirenden Potenzreihen sich darstellen lasse, das ist eine für Functionen von mehreren Veränderlichen bis jetzt unerledigte Frage, welche sehr erhebliche Schwierigkeiten darzubieten scheint.

Mit dieser Frage ist aber noch eine andere verknüpft.

Für jede rationale Function von \(x_1\), \(\ldots\) \(x_n\) gilt, dass sie als Quotient zweier ganzen Functionen dieser Veränderlichen dargestellt werden kann und zwar so, dass der Dividend und der Divisor keinen gemeinschaftlichen Theiler besitzen. Dann verschwinden Dividend und Divisor gleichzeitig nur an solchen Stellen, an denen die Function keinen bestimmten Werth hat. Es entsteht also die Frage, ob in dem Falle, wo eine Function als Quotient zweier ganzen Functionen von \(x_1\), \(\ldots\) \(x_n\), von denen wenigstens eine transcendent ist, dargestellt werden kann, dies auch in der Art geschehen könne, dass der Quotient nur bei solchen Werthsystemen der Veränderlichen, für welche die Function unbestimmt ist, in der Form \(\frac{0}{0}\) erscheint --- mit andern Worten, dass aus den Werthen, welche Dividend und Divisor an einer bestimmten Stelle haben, sich unmittelbar entnehmen lässt, ob an dieser Stelle die Function einen bestimmten Werth hat oder nicht, und wie sie sich in der Umgebung dieser Stelle verhält. Auch diese Frage ist bis jetzt nur für Functionen von einer Veränderlichen --- und zwar für diese im bejahenden Sinne --- entschieden.

In manchen Fällen, wo eine eindeutige Function mehrerer Veränderlichen durch analytische Bestimmungen definirt ist, ist es aber möglich, die angeregten Fragen mittelst eines Theoremes, das ich im Folgenden ausführlich entwickeln will, zu erledigen.

Es bedeute jetzt \(f(x_1, \ldots x_n)\) eine (transcendente oder rationale) ganze Function der Veränderlichen \(x_1\), \(\ldots\) \(x_n\). Man setze für diese Grössen ganze lineare Functionen einer Veränderlichen \(\tau\)
\[x_1=a_1+c_1\tau, \ldots x_n=a_n+c_n\tau,\]
so geht \(f(x_1, \ldots x_n)\) in eine ganze Function von \(\tau\) über, welche im Allgemeinen --- d. h. wenn die Grössen \(c_1\), \(\ldots\) \(c_n\) einer sogleich anzugebenden Beschränkung unterworfen werden --- nicht für jeden Werth von \(\tau\) verschwindet. Denn es erhält \(f(x_1, \ldots x_n)\), nach Potenzen von \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) entwickelt, die Form
\[\sum_{\nu=0}^{\infty}(x_1-a_1, \ldots x_n-a_n)^{\nu},\] \NFolio{WE86}{139}wo \((x_1-a_1, \ldots x_n-a_n)^{\nu}\) eine homogene ganze Function von \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) bezeichnet; es brauchen also die Grössen \(c_1\), \(\ldots\) \(c_n\) nur die Bedingung zu erfüllen, dass die Ausdrücke
\[(c_1, \ldots c_n)^{\nu}\]
nicht alle gleich Null sind. Dies vorausgesetzt, sei in der Entwickelung von \(f(a_1+c_1\tau, \ldots a_n+c_n\tau)\) nach Potenzen von \(\tau\) das erste Glied, dessen Coëfficient nicht verschwindet, von der Ordnung \(\mu\), so hat man
\[f(a_1+c_1\tau, \ldots a_n+c_n\tau) = C_{\mu}\tau^{\mu}+C_{\mu+1}\tau^{\mu+1}+\cdots,\]
wo \(C_{\mu}\) nicht gleich Null ist. Daraus ergiebt sich für hinlänglich kleine Werthe von \(\tau\)
\[\frac{d\log f(a_1+c_1\tau, \ldots a_n+c_n\tau)}{d\tau} = \mu\tau^{-1}+\mathfrak{P}(\tau).\]
Setzt man also
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha},\]
wo \(f_1(x_1, \ldots x_n)\), \(\ldots\) \(f_n(x_1, \ldots x_n)\) eindeutige Functionen sind, welche sich an jeder im Endlichen liegenden Stelle des Gebietes \((x_1, \ldots x_n)\) wie rationale Functionen verhalten und den Gleichungen
\[\frac{\partial f_{\alpha}(x_1, \ldots x_n)}{\partial x_{\beta}} = \frac{\partial f_{\beta}(x_1, \ldots x_n)}{\partial x_{\alpha}} \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta&=1, \ldots n \end{aligned}\right)\]
genügen, so hat man
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = \left(\mu\tau^{-1}+\mathfrak{P}(\tau)\right)d\tau,\]
wenn
\[x_1=a_1+c_1\tau, \ldots x_n=a_n+c_n\tau\]
gesetzt wird, und es ist dann \(\mu\) \Sp{stets entweder gleich Null oder eine positive ganze Zahl.}

Dieser Satz lässt sich nun in folgender Weise \Sp{umkehren}:

\noindent Es seien \(n\) Functionen
\[f_1(x_1, \ldots x_n), \ldots f_n(x_1, \ldots x_n)\] \NFolio{WE86}{140}gegeben, welche den folgenden Bedingungen genügen:

1) Sie sollen eindeutige Functionen sein, für die wesentliche singuläre Stellen im Endlichen des Grössengebiets \((x_1, \ldots x_n)\) nicht existiren.

2) Der Differentialausdruck
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
soll die durch die Gleichungen
\[\frac{\partial f_{\alpha}(x_1, \ldots x_n)}{\partial x_{\beta}} = \frac{\partial f_{\beta}(x_1, \ldots x_n)}{\partial x_{\alpha}} \quad \left(\begin{aligned} \alpha&=1 \ldots n \\ \beta&=1 \ldots n \end{aligned}\right)\]
ausgedrückten Integrabilitätsbedingungen erfüllen.

3) Es soll, wenn man für \(x_1\), \(\ldots\) \(x_n\) irgend welche ganze lineare Functionen einer Veränderlichen \(\tau\) substituirt:
\[x_1=a_1+c_1\tau, \ldots x_n=a_n+c_n\tau,\]
für hinlänglich kleine Werthe von \(\tau\)
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} \text{ die Form } \left(\mu\tau^{-1}+\mathfrak{P}(\tau)\right)d\tau\]
annehmen, und dann \(\mu\) entweder gleich Null oder eine positive ganze Zahl sein, vorausgesetzt, dass von den beiden Potenzreihen von \(x_1-a_1\), \(\ldots\) \(x_n-a_n\), als deren Quotient
\[\sum_{\alpha=1}^{n}c_{\alpha}f_{\alpha}(x_1, \ldots x_n)\]
in der Umgebung der Stelle \((a_1, \ldots a_n)\) dargestellt werden kann, der Divisor durch die angegebenen Substitutionen nicht indentisch\Sic{159} gleich Null werde.

\Sp{Alsdann existirt eine ganze Function \(f(x_1, \ldots x_n)\), welche der Differentialgleichung}
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\] \NFolio{WE86}{141}\Sp{genügt} und völlig bestimmt ist, wenn der Werth irgend eines ihrer Coëfficienten, der in Folge der vorstehenden Gleichung nicht nothwendig gleich Null ist, fixirt wird, was in beliebiger Weise geschehen kann.

Um diesen Satz zu beweisen, nehme ich zuerst an, es sei innerhalb einer bestimmten Umgebung der Stelle \((0, \ldots 0)\) jede Function \(f_{\alpha}\) in der Form
\[\begin{aligned} f_{\alpha}(x_1, \ldots x_n) &= \mathfrak{P}_{\alpha}(x_1, \ldots x_n) \\ &= \sum_{\nu=0}^{\infty}(x_1, \ldots x_n)_{\alpha}^{\nu} \end{aligned}\]
darstellbar. Dann ist infolge der Bedingung (2)
\[\frac{\partial(x_1, \ldots x_n)_{\alpha}^{\nu}}{\partial x_{\beta}} = \frac{\partial(x_1, \ldots x_n)_{\beta}^{\nu}}{\partial x_{\alpha}}\]
Setzt man
\[(x_1, \ldots x_n)^{\nu+1} = \sum_{\alpha=1}^{n}\frac{1}{\nu+1}(x_1, \ldots x_n)_{\alpha}^{\nu}x_{\alpha},\]
so ist
\[d(x_1, \ldots x_n)^{\nu+1} = \sum_{\alpha=1}^{n}\left\{\frac{1}{\nu+1}(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha}\right\}+\frac{1}{\nu+1}\sum_{\alpha=1}^{n}\sum_{\beta=1}^{n}\frac{\partial(x_1, \ldots x_n)_{\alpha}^{\nu}}{\partial x_{\beta}}x_{\alpha}dx_{\beta}.\]
Es ist aber
\[\begin{aligned} \sum_{\alpha=1}^{n}\sum_{\beta=1}^{n}\frac{\partial(x_1, \ldots x_n)_{\alpha}^{\nu}}{\partial x_{\beta}}x_{\alpha}dx_{\beta} &= \sum_{\alpha=1}^{n}\sum_{\beta=1}^{n}\frac{\partial(x_1, \ldots x_n)_{\beta}^{\nu}}{\partial x_{\alpha}}x_{\alpha}dx_{\beta} \\ &= \sum_{\beta=1}^{n}\nu(x_1, \ldots x_n)_{\beta}^{\nu}dx_{\beta} \\ &= \sum_{\alpha=1}^{n}\nu(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha}, \end{aligned}\]
und daher
\[\begin{gathered} d(x_1, \ldots x_n)^{\nu+1} = \sum_{\alpha=1}^{n}(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha}, \\ \sum_{\alpha=1}^{n}\sum_{\nu=0}^{\infty}(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha} = d\sum_{\nu=0}^{\infty}(x_1, \ldots x_n)^{\nu+1} \end{gathered}\] \NFolio{WE86}{142}Entwickelt man also, unter \(C\) eine willkürlich anzunehmende Constante verstehend, den Ausdruck
\[Ce^{\sum\limits_{\nu=0}^{\infty}(x_1, \ldots x_n)^{\nu+1}}\]
nach Potenzen von \(x_1\), \(\ldots\) \(x_n\), so genügt die so sich ergebende Potenzreihe, für \(f(x_1, \ldots x_n)\) gesetzt, der in Rede stehenden Differentialgleichung und ist sicher convergent in dem gemeinschaftlichen Convergenzbezirk der Entwickelungen von \(f_1(x_1, \ldots x_n)\), \(\ldots\) \(f_n(x_1, \ldots x_n)\).

Zweitens nehme ich an, man habe für alle einer bestimmten Umgebung der Stelle \((0, \ldots 0)\) angehörigen Werthsysteme \((x_1, \ldots x_n)\)
\[f_{\alpha}(x_1, \ldots x_n) = \frac{\mathfrak{P}_{\alpha}^{(1)}(x_1, \ldots x_n)}{\mathfrak{P}_{\alpha}^{(0)}(x_1, \ldots x_n)},\]
wobei ich bemerke, dass es nicht eine nothwendige Bedingung ist, dass \(\mathfrak{P}_{\alpha}^{(1)}\Sic{160}(x_1, \ldots x_n)\), \(\mathfrak{P}_{\alpha}^{(1)}(x_1, \ldots x_n)\) keinen an der Stelle \((x_1=0, \ldots x_n=0)\) verschwindenden gemeinschaftlichen Theiler haben. Man substituire nun für \(x_1\), \(\ldots\) \(x_n\) homogene lineare Functionen von \(n\) andern Veränderlichen \(t_1\), \(\ldots\) \(t_n\)
\[x_{\alpha} = \sum_{\beta=1}^{n}g_{\alpha\beta}t_{\beta}, \tag{$\alpha=1, \ldots n$}\]
wodurch sich das Differential
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
in ein anderes von der Form
\[\sum_{\alpha=1}^{n}\varphi_{\alpha}(t_1, \ldots t_n)dt_{\alpha}\]
verwandelt, für welches die Integrabilitätsbedingungen ebenfalls erfüllt sind. Die Constanten \(g_{\alpha\beta}\) hat man so anzunehmen, dass die Determinante
\[\begin{vmatrix} g_{11} & g_{12} & \cdots & g_{1n} \\ g_{21} & g_{22} & \cdots & g_{2n} \\ \hdotsfor{4} \\ g_{n1} & g_{n2} & \cdots & g_{nn} \end{vmatrix}\] \NFolio{WE86}{143}von Null verschieden ist, und bei keiner der Functionen
\[\mathfrak{P}_1^{(0)}(g_{11}t_1, \ldots g_{n1}t_1), \ldots \mathfrak{P}_n^{(0)}(g_{11}t_1, \ldots g_{n1}t_1),\]
wenn man sie nach Potenzen von \(t_1\) entwickelt, sämmtliche Coëfficienten verschwinden.

Dann lässt sich
\[\varphi_{\alpha}(t_1, \ldots t_n) \text{ in der Form } \frac{\mathfrak{P}_{\alpha}(t_1, \ldots t_n)}{\mathfrak{P}_0(t_1, \ldots t_n)}\]
darstellen, und es ist \(\mathfrak{P}_0(t_1, 0, \ldots 0)\) eine Potenzreihe von \(t_1\), deren Coëfficienten nicht sämmtlich gleich Null sind. Ist das Anfangsglied dieser Reihe von der Ordnung \(l\), so nehme man eine positive Grösse \(\delta_1\) so an, dass die Stelle \((t_1=\delta_1, t_2=0, \ldots t_n=0)\) innerhalb des gemeinschaftlichen Convergenzbezirks der Reihen
\[\mathfrak{P}_0(t_1, \ldots t_n), \mathfrak{P}_1(t_1, \ldots t_n), \ldots \mathfrak{P}_n(t_1, \ldots t_n)\]
liegt, und die Function
\[t_1^{-l}\mathfrak{P}_0(t_1, 0, \ldots 0)\]
für jeden Werth von \(t_1\), dessen absoluter Betrag nicht grösser als \(\delta_1\) ist, einen von Null verschiedenen Werth hat. Wird darauf eine zweite positive Grösse \(\delta'\), die kleiner als \(\delta_1\) ist, beliebig angenommen, so lassen sich \(n-1\) andere \(\delta_2\), \(\ldots\) \(\delta_n\) so bestimmen, dass die Stelle \((t_1=\delta_1, t_2=\delta_2, \ldots t_n=\delta_n)\) innerhalb des gemeinschaftlichen Convergenzbezirkes der Reihen \(\mathfrak{P}_0\), \(\mathfrak{P}_1\), \(\ldots\) \(\mathfrak{P}_n\) liegt, und für jedes den Bedingungen
\[\EqKey{or-eq-635-A}\delta_1\geqq|t_1|\geqq\delta', \quad |t_2|\leqq\delta_2, \ldots |t_n|\leqq\delta_n \tag*{A)}\]
genügende Werthsystem \((t_1, t_2, \ldots t_n)\)
\[|\mathfrak{P}_0(t_1, 0, \ldots 0)|>|\mathfrak{P}_0(t_1, t_2, \ldots t_n)-\mathfrak{P}_0(t_1, 0, \ldots 0)|\]
ist. Dann giebt es, wie in \Go{or-B5-s1}{Art. 1} gezeigt worden ist, für jedes den Bedingungen
\[|t_2|\leqq\delta_2, \ldots |t_n|\leqq\delta_n \tag*{B)}\] \NFolio{WE86}{144}entsprechende Werthsystem \((t_2, \ldots t_n)\) unter denjenigen Werthen von \(t_1\), für welche \(|t_1|\leqq\delta_1\) ist, nicht mehr als \(l\), welche der Gleichung
\[\mathfrak{P}_0(t_1, t_2, \ldots t_n) = 0\]
genügen, und diese sind ihrem absoluten Betrage nach sämmtlich kleiner als \(\delta'\). Nun sei \((t_2', \ldots t_n')\) irgend ein System bestimmter, den Bedingungen B) genügender Werthe von \(t_2\), \(\ldots\) \(t_n\), und es habe die Gleichung
\[\mathfrak{P}_0(t_1, t_2', \ldots t_n') = 0\]
\(r\) von einander verschiedene Wurzeln
\[t_1', t_1'', \ldots t_1^{(r)},\]
welche ihrem absoluten Betrage nach kleiner als \(\delta'\) sind. Setzt man dann
\[t_1=t_1'+\tau, \quad t_2=t_2', \ldots t_n=t_n',\]
so werden \(x_1\), \(\ldots\) \(x_n\) ganze lineare Funtionen\Sic{161} von \(\tau\), welche der oben (unter 3) angegebenen Bedingung genügen, indem
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = \sum_{\alpha=1}^{n}\frac{\mathfrak{P}_{\alpha}(t_1, \ldots t_n)}{\mathfrak{P}_0(t_1, \ldots t_n)}dt_{\alpha}\]
ist, und \(\mathfrak{P}_0(t_1'+\tau, t_2', \ldots t_n')\) nicht für jeden Werth von \(\tau\) verschwindet. Man erhält also für hinlänglich kleine Werthe von \(\tau\)
\[\varphi_1(t_1'+\tau, t_2', \ldots t_n') = \frac{m'}{\tau}+\mathfrak{P}'(\tau),\]
wo \(m'\) eine ganze Zahl und \(\geqq 0\) ist; und ebenso
\[\varphi_1(t_1''+\tau, t_2', \ldots t_n') = \frac{m''}{\tau}+\mathfrak{P}''(\tau), \ldots \varphi_1(t_1^{(r)}+\tau, t_2', \ldots t_n') = \frac{m^{(r)}}{\tau}+\mathfrak{P}^{(r)}(\tau),\]
wo \(m''\), \(\ldots\) \(m^{(r)}\) gleichfalls ganze, nicht negative Zahlen sind. Daraus folgt, dass die Differenz
\[\varphi_1(t_1, t_2', \ldots t_n')-\left(\frac{m'}{t_1-t_1'}+\frac{m''}{t_1-t_1''}+\cdots+\frac{m^{(r)}}{t_1-t^{(r)}}\Sic{162}\right)\] \NFolio{WE86}{145}für keinen Werth von \(t_1\), dessen absoluter Betrag kleiner als \(\delta_1\) ist, unendlich gross wird und demgemäss in der Form
\[\mathfrak{P}(t_1)\]
dargestellt werden kann. Setzt man also
\[\varphi(t) = (t-t_1')^{m'}(t-t_1'')^{m''} \ldots (t-t_1^{(r)})^{m^{(r)}},\]
so ergiebt sich für jeden der Bedingung \(|t_1|<\delta_1\) genügenden Werth von \(t_1\)
\[\varphi_1(t_1, t_2', \ldots t_n') = \frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1}+\mathfrak{P}(t_1)\]
Die Function \(\varphi(t)\) lässt sich aber ermitteln, ohne dass es nöthig wäre, die Grössen \(t_1'\), \(t_1''\), \(\ldots\) \(t_1^{(r)}\) und die zugehörigen Zahlen \(m'\), \(m''\), \(\ldots\) \(m^{(r)}\) zu bestimmen.

Man kann, wenn man die Grössen \(t_1\), \(t_2\), \(\ldots\) \(t_n\) den Bedingungen
\[\EqKey{or-eq-636-C}|t_1|\leqq\delta_1, |t_2|\leqq\delta_2, \ldots |t_n|\leqq\delta_n \tag*{C)}\]
unterwirft, \(\mathfrak{P}_0(t_1, t_2, \ldots t_n)\) in der oben (in \Go{or-B5-s1}{Art. 1}) angegebenen Weise auf die Form
\[G_0(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, \ldots t_n)\]
bringen, in der Art, dass \(\overline{\mathfrak{P}}_0(t_1, \ldots t_n)\) für kein den vorstehenden Bedingungen entsprechendes Werthsystem \((t_1, t_2, \ldots t_n)\) verschwindet. Die Function \(G_0(t_1, t_2, \ldots t_n)\) kann dann nicht unendlich klein werden, wenn man die Grössen \(t_1\), \(t_2\), \(\ldots\) \(t_n\) den Bedingungen \Go{or-eq-635-A}{(A)} unterwirft. Für alle diesen Bedingungen genügenden Werthsysteme \((t_1, t_2, \ldots t_n)\) lässt sich deshalb
\[\frac{1}{G_0(t_1, t_2, \ldots t_n)}\]
in eine gleichmässig convergirende Reihe von der Form
\[\sum_{\nu=0}^{\infty}\mathrm{T}_{\nu}t_1^{-l-\nu}\] \NFolio{WE86}{146}entwickeln, in der die Coëfficienten \(\mathrm{T}_{\nu}\) gewöhnliche Potenzreihen von \(t_2\), \(\ldots\) \(t_n\) sind. Diese Reihe convergirt dann auch, als Potenzreihe von \(t_1\), \(t_2\), \(\ldots\) \(t_n\) betrachtet, bei jeder Anordnung ihrer Glieder. Dasselbe gilt für die gewöhnliche Potenzreihe von \(t_1\), \(t_2\), \(\ldots\) \(t_n\), in welche der Quotient
\[\frac{\mathfrak{P}_1(t_1, \ldots t_n)}{\mathfrak{P}_0(t_1, \ldots t_n)}\Sic{163}\]
verwandelt werden kann; man erhält daher für die jetzt betrachteten Werthsysteme \((t_1, \ldots t_n)\) die Function \(\varphi_1(t_1, \ldots t_n)\) dargestellt durch eine bei jeder Anordnung ihrer Glieder convergirende Potenzreihe der Grössen \(t_1\), \(t_2\), \(\ldots\) \(t_n\), welche negative Potenzen von \(t_1\) in unendlicher Anzahl, aber keine negative Potenzen von \(t_2\), \(\ldots\) \(t_n\) enthält und somit auf die Form:
\[\sum_{\mu=0}^{\infty}\mathfrak{P}^{(-\mu-1)}(t_2, \ldots t_n)t_1^{-\mu-1}+\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)t_1^{\nu}\]
gebracht werden kann.\Fn{Diese Reihe erhält man auch dadurch, dass man (unter der Annahme \(\delta_1\geqq|t_1|\geqq\delta'\Sic{164}\) die Function \(\varphi_1(t_1, t_2, \ldots t_n)\) als Potenzreihe von \(t_2\), \(\ldots\) \(t_n\) darstellt und darauf die Coëfficienten derselben, welche sämmtlich die Form \[\frac{\mathfrak{P}(t_1)}{\mathfrak{P}_0^{\nu}(t_1, 0 \ldots 0)}\] haben, nach steigenden Potenzen von \(t_1\) entwickelt.}

Es lässt sich aber auch
\[\frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = \frac{m'}{t_1-t_1'}+\frac{m''}{t_1-t_1''}+\cdots+\frac{m^{(r)}}{t_1-t_1^{(r)}},\]
wenn \(|t_1|\geqq\delta'\) ist, in eine Reihe von der Form
\[\sum_{\mu=0}^{\infty}\mathrm{T}_{\mu+1}'t_1^{-\mu-1}\]
entwickeln, und es ist dann namentlich \(\mathrm{T}_1'=m'+m''+\cdots+m^{(r)}\). Man hat also
\[\varphi_1(t_1, t_2', \ldots t_n')-\frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = \sum_{\mu=0}^{\infty}\left\{\mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n')-\mathrm{T}_{\mu+1}'\right\}t_1^{-\mu-1}+\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2', \ldots t_n')t_1^{\nu}.\]

\NFolio{WE86}{147}Aus dieser Reihe müssen nun dem vorhin Bemerkten zufolge alle Glieder mit einer negativen Potenz von \(t_1\) verschwinden; man hat also
\[\mathrm{T}_{\mu+1}' = \mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n'). \tag{$\mu=0, \ldots \infty$}\]

Es ist daher \(\mathfrak{P}^{(-1)}(t_2, \ldots t_n)\) für jedes der betrachteten Werthsysteme \((t_2, \ldots t_n)\) eine ganze Zahl. Daraus folgt, dass sich \(\mathfrak{P}^{(-1)}(t_2, \ldots t_n)\) auf ein von \(t_2\), \(\ldots\) \(t_n\) unabhängiges Glied reducirt. Denn wäre dies nicht der Fall, so würde \(\mathfrak{P}^{(-1)}(t_2, \ldots t_n)\) eine continuirliche Function von \(t_2 \ldots t_n\) sein, die auch andere als ganzzahlige Werthe haben könnte. Es ist also die Summe \((m'+m''+\cdots+m^{(r)})\) von dem gewählten Werthsystem \((t_2', \ldots t_n')\) unabhängig und kann gefunden werden, wenn man gleichzeitig \(t_2'=0\), \(\ldots\) \(t_n'=0\) setzt.

Da nun, wenn \(t_2'\), \(\ldots\) \(t_n'\) sämmtlich gleich Null gesetzt werden,
\[\begin{gathered} \varphi_1(t_1, 0 \ldots 0) = \sum_{\mu=0}^{\infty}\mathfrak{P}^{(-\mu-1)}(0, \ldots 0)t_1^{-\mu-1}+\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(0, \ldots 0)t_1^{\nu} \\ \Sic{165}\frac{d\varphi(t_1)}{dt_1} = (m'+m''+\cdots+m^{(r)})t_1^{-1} \end{gathered}\]
ist, und aus der Differenz der Ausdrücke auf der Rechten dieser Gleichungen alle Glieder mit negativen Potenzen von \(t_1\) wegfallen müssen, so sieht man, dass die Entwickelung von
\[\varphi_1(t_1, 0, \ldots 0)\]
für jeden Werth von \(t_1\), dessen absoluter Betrag \(\leqq\delta_1\) ist, die Gestalt
\[mt_1^{-1}+\mathfrak{P}(t_1)\]
hat, wo \(m\) eine ganze Zahl bedeutet, die \(\geqq 0\) ist, und dass man
\[m'+m''+\cdots+m^{(r)} = m\]
hat. Dabei ist noch zu bemerken, dass \(m\) immer \(>0\) ist, wenn nicht etwa jede Function \(\mathfrak{P}_{\alpha}^{(1)}(x_1, \ldots x_n)\) durch \(\mathfrak{P}_{\alpha}^{(0)}(x_1, \ldots x_n)\) theilbar ist, welcher Fall schon behandelt worden und hier auszuschliessen ist.

\NFolio{WE86}{148}Nachdem so der Grad der Function \(\varphi(t_1)\) ermittelt ist, setze man
\[\varphi(t_1) = t_1^{m}+F_1't_1^{m-1}+\cdots+F_m',\]
so hat man, zunächst für die der Bedingung
\[\delta_1\geqq|t_1|\geqq\delta'\]
genügenden Werthe von \(t_1\),
\Wide{\small}{3pt}{\[\begin{gathered} \frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = \sum_{\mu=0}^{\infty}\mathrm{T}_{\mu+1}'t_1^{-\mu-1} = \sum_{\mu=0}^{\infty}\mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n')t_1^{-\mu-1}, \\ mt_1^{m-1}+(m-1)F_1't_1^{m-2}+\cdots+F_{m-1}' = \left(t_1^{m}+F_1't_1^{m-1}+\cdots+F_m'\right)\left\{mt_1^{-1}+\sum_{\mu=1}^{\infty}\mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n')t_1^{-\mu-1}\right\} \end{gathered}\]}
Daraus ergeben sich die Gleichungen
\[\begin{aligned} &F_1'+\mathfrak{P}^{(-2)}(t_2', \ldots t_n') = 0 \\ &2F_2'+F_1'.\mathfrak{P}^{(-2)}(t_2', \ldots t_n')+\mathfrak{P}^{(-3)}(t_2', \ldots t_n') = 0 \\ &3F_3'+F_2'.\mathfrak{P}^{(-2)}(t_2', \ldots t_n')+F_1'.\mathfrak{P}^{(-3)}(t_2', \ldots t_n')+\mathfrak{P}^{(-4)}(t_2', \ldots t_n') = 0 \\ &\hdotsfor{1} \\ &mF_m'+F_{m-1}'\mathfrak{P}^{(-2)}(t_2', \ldots t_n')+F_{m-2}'\mathfrak{P}^{(-3)}(t_2', \ldots t_n')+\cdots+\mathfrak{P}^{(-m-1)}(t_2', \ldots t_n') = 0. \end{aligned}\]

Durch diese Gleichungen lassen sich die Grössen \(F_1'\), \(\ldots\) \(F_m'\) bestimmen. Substituirt man in den Ausdrücken derselben für \(t_2'\), \(\ldots\) \(t_n'\) die unbestimmten Grössen \(t_2\), \(\ldots\) \(t_n\), bezeichnet die Potenzreihe von \(t_2\), \(\ldots\) \(t_n\), in welche \(F_{\mu}'\) dadurch übergeht, mit
\[F_{\mu}(t_2, \ldots t_n)\]
und setzt
\[\varphi(t_1, t_2, \ldots t_n) = t_1^{m}+F_1(t_2, \ldots t_n)t_1^{m-1}+\cdots+F_m(t_2, \ldots t_n),\]
so ist durch das Vorstehende bewiesen, dass für jedes den angegebenen Bedingungen entsprechende Werthsystem \((t_1, t_2, \ldots t_n)\)
\[\varphi_1(t_1, t_2, \ldots t_n)-\frac{\partial\log\varphi(t_1, t_2, \ldots t_n)}{\partial t_1} = \sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)t_1^{\nu}\] \NFolio{WE86}{149}ist. Da aber die Reihe auf der Rechten dieser Gleichung keine negativen Potenzen von \(t_1\) enthält, so convergirt sie für jedes den Bedingungen \Go{or-eq-636-C}{(C)} genügende Werthsystem \((t_1, t_2, \ldots t_n)\), und zwar, wie aus ihrer Entstehungsweise hervorgeht, unabhängig von der Anordnung ihrer Glieder. Dasselbe gilt von den Reihen
\[F_1(t_2, \ldots t_n), \ldots F_m(t_2, \ldots t_n);\]
es besteht somit die vorstehende Gleichung für jedes den zuletzt angegebenen Bedingungen entsprechende Werthsystem \((t_1, \ldots t_n)\).

Nun hat man, wenn \(\alpha>1\) ist,
\[\begin{gathered} \frac{\partial\varphi_{\alpha}(t_1, \ldots t_n)}{\partial t_1} = \frac{\partial\varphi_1(t_1, \ldots t_n)}{\partial t_{\alpha}} = \frac{\partial^2\log\varphi(t_1, \ldots t_n)}{\partial t_1\partial t_{\alpha}}+\frac{\partial}{\partial t_{\alpha}}\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)t_1^{\nu}, \\ \frac{\partial}{\partial t_1}\left\{\varphi_{\alpha}(t_1, \ldots t_n)-\frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}}\right\} = \frac{\partial}{\partial t_1}\sum_{\nu=0}^{\infty}\left\{\frac{t_1^{\nu+1}}{\nu+1}\frac{\partial\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)}{\partial t_{\alpha}}\right\}. \end{gathered}\]
Es lassen sich aber, wenn man \(t_1\), \(t_2\), \(\ldots\) \(t_n\) wieder den Bedingungen \Go{or-eq-635-A}{(A)} unterwirft,
\[\varphi_{\alpha}(t_1, \ldots t_n) \text{ und } \frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}}\]
in Reihen von derselben Form, wie die im Vorhergehenden für \(\varphi_1(t_1, \ldots t_n)\) angegebene, entwickeln. Die vorstehende Gleichung lehrt nun, dass in der Differenz dieser beiden Reihen Glieder mit einer negativen Potenz von \(t_1\) nicht vorkommen, und dass man
\[\varphi_{\alpha}(t_1, \ldots t_n)-\frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}} = \mathfrak{P}_{\alpha}^{(0)}(t_2, \ldots t_n)-\varphi_{\alpha}^{(0)}(t_2, \ldots t_n)+\sum_{\nu=0}^{\infty}\frac{t_1^{\nu+1}}{\nu+1}\frac{\partial\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)}{\partial t_{\alpha}}\]
hat, wo \(\mathfrak{P}_{\alpha}^{(0)}(t_2, \ldots t_n)\) die Summe der von \(t_1\) unabhängigen Glieder der eben erwähnten Entwickelung von \(\varphi_{\alpha}(t_1, \ldots t_n)\) bezeichnet, und \(\varphi_{\alpha}^{(0)}(t_2, \ldots t_n)\) dieselbe Bedeutung für die Function \(\frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}}\) hat. Aus der Form der Ausdrücke auf beiden Seiten dieser Gleichung ergiebt sich dann wieder, dass die Gleichung für jedes den Bedingungen \Go{or-eq-636-C}{(C)} entsprechende Werthsystem \((t_1, t_2, \ldots t_n)\) gilt.

\NFolio{WE86}{150}Damit ist bewiesen, dass sich
\[\sum_{\alpha=1}^{n}\varphi_{\alpha}(t_1, \ldots t_n)dt_{\alpha}\]
auf die Form
\[d\log\varphi(t_1, \ldots t_n)+\sum_{\alpha=1}^{n}\mathfrak{P}(t_1, \ldots t_1)_n\Sic{166} dt_{\alpha}\]
bringen lässt. Der Ausdruck unter dem Summenzeichen genügt dann wieder den Integrabilitätsbedingungen und kann nach dem im zuerst betrachteten Falle Bewiesenen in der Form
\[d\log\mathfrak{P}(t_1, \ldots t_n)\]
dargestellt werden, wobei man \(\mathfrak{P}(0, \ldots 0)=1\) annehmen kann. Folglich ist, wenn man, unter \(C\) eine von Null verschiedene, im Übrigen willkürlich anzunehmende Constante verstehend,
\[\psi(t_1, \ldots t_n) = C\varphi(t_1, \ldots t_n)\,\mathfrak{P}(t_1, \ldots t_n)\]
setzt,
\[\sum_{\alpha=1}^{n}\varphi_{\alpha}(t_1, \ldots t_n)dt_{\alpha} = d\log\psi(t_1, \ldots t_n).\]
Drückt man nunmehr \(t_1\), \(\ldots\) \(t_n\) durch \(x_1\), \(\ldots\) \(x_n\) aus und setzt
\[\psi(t_1, \ldots t_n) = f(x_1, \ldots x_n),\]
so ergiebt sich
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = d\log f(x_1, \ldots x_n).\]
Diese Gleichung gilt nun ihrer Herleitung zufolge für alle einer gewissen Umgebung der Stelle \((0, \ldots 0)\) angehörigen Werthsysteme \((x_1, \ldots x_n)\). Etwas Bestimmteres über den Convergenzbezirk der Reihe für \(f(x_1, \ldots x_n)\) lässt sich durch die gegebene Deduction nicht ermitteln, weil bei derselben nur vorausgesetzt ist, dass die Functionen \(f_{\alpha}(x_1, \ldots x_n)\) innerhalb einer begrenzten Umgebung der Stelle \((0, \ldots 0)\) überall eindeutig definirt seien und sich wie rationale Functionen verhalten. Gleichwohl reicht der in der vorstehenden Gleichung ausgesprochene Satz aus, um für den Fall, \NFolio{WE86}{151}wo die Functionen \(f_{\alpha}(x_1, \ldots x_n)\) sich an allen im Endlichen des Grössengebietes \((x_1, \ldots x_n)\) liegenden Stellen wie rationale Functionen verhalten, das oben ausgesprochene Theorem zu beweisen.

Es sei \((a_1, \ldots a_n)\) ein System bestimmter, endlicher Werthe von \(x_1\), \(\ldots\) \(x_n\), und man nehme an, es convergire die auf die beschriebene Weise hergeleitete Reihe \(f(x_1, \ldots x_n)\) (in der wir uns jetzt für die Constante \(C\) einen bestimmten Werth gesetzt denken) für jedes den Bedingungen
\[|x_1|<|a_1|, \ldots |x_n|<|a_n|\]
genügende Werthsystem \((x_1, \ldots x_n)\). --- Ferner sei \((a_1', \ldots a_n')\) irgend ein bestimmtes Werthsystem, das den Bedingungen
\[|a_1'|=|a_1|, \ldots |a_n'|=|a_n|\]
gemäss, im Übrigen aber beliebig angenommen ist. Dann kann man innerhalb einer bestimmten Umgebung der Stelle \((a_1', \ldots a_n')\)
\[f_{\alpha}(x_1, \ldots x_n) \text{ in der Form } \frac{\mathfrak{P}_{\alpha}^{(1)}(x_1-a_1', \ldots x_n-a_n')}{\mathfrak{P}_{\alpha}^{(0)}(x_1-a_1', \ldots x_n-a_n')}\]
darstellen und nach dem Vorhergehenden eine Reihe
\[\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')\]
herleiten, welche der Gleichung
\[d\log\mathfrak{P}(x_1-a_1', \ldots x_n-a_n') = \sum_{\alpha}\frac{\mathfrak{P}_{\alpha}^{(1)}(x_1-a_1', \ldots x_n-a_n')}{\mathfrak{P}_{\alpha}^{(0)}(x_1-a_1', \ldots x_n-a_n')}dx_{\alpha}\]
genügt. Diese Reihe möge convergiren an allen Stellen, für die
\[|x_1-a_1'|<\delta, \ldots |x_n-a_n'|<\delta\]
ist, wo \(\delta\) eine positive Grösse bedeutet. Unter diesen Stellen giebt es nun auch solche --- und zwar bilden dieselben ein \(2n\)-fach ausgedehntes Continuum, --- welche zugleich den Bedingungen
\[|x_1|<|a_1|, \ldots |x_n|<|a_n|\] \NFolio{WE86}{152}genügen. Innerhalb des Bereiches dieser Stellen hat man also
\[\begin{aligned} d\log\mathfrak{P}(x_1-a_1', \ldots x_n-a_n') &= \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} \\ d\log f(x_1, \ldots x_n) &= \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} \\ \frac{d\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')}{\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')} &= \frac{df(x_1, \ldots x_n)}{f(x_1, \ldots x_n)}, \end{aligned}\]
woraus sich, da die Functionen \(f(x_1, \ldots x_n)\), \(\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')\) innerhalb des in Rede stehenden Bereichs an allen Stellen sich regulär verhalten,
\[f(x_1, \ldots x_n) = C'\,\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')\]
ergiebt, wo \(C'\) eine von \(x_1\), \(\ldots\) \(x_n\) unabhängige Grösse bedeutet. Da dies für jedes den angegebenen Bedingungen entsprechende Werthsystem \((a_1', \ldots a_n')\) gilt, so folgt daraus (nach einem der Sätze, welche in der Functionentheorie in Betreff der Convergenzbedingungen für Potenzreihen entwickelt werden), dass die Reihe auch noch convergirt für jedes den Bedingungen
\[|x_1|<|a_1|+\delta, \ldots |x_n|<|a_n|+\delta\]
genügende Werthsystem \((x_1, \ldots x_n)\) Daraus ergiebt sich sofort, dass die Reihe \(f(x_1, \ldots x_n)\) für jedes System endlicher Werthe von \(x_1\), \(\ldots\) \(x_n\) convergirt und die Gleichung
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = d\log f(x_1, \ldots x_n)\]
befriedigt.

Man sieht zugleich, wie sich die in \(f(x_1, \ldots x_n)\) vorkommende Constante \(C\) so bestimmen lässt, dass einer der Coëfficienten der Reihe, welcher nicht nothwendig bei jedem Werth von \(C\) gleich Null ist, einen vorgeschriebenen Werth erhält.

Es bedarf kaum der Erinnerung, dass in einem gegebenen Falle die Entwickelung der Reihe \(f(x_1, \ldots x_n)\) nicht nothwendig auf dem beschriebenen Wege bewerkstelligt zu werden braucht. Vielmehr kann man, nachdem einmal durch das Vorstehende die Form und der Convergenzbezirk der Reihe festgestellt worden sind, jedes zur Bestimmung ihrer Coëfficienten führende Verfahren ohne Verstoss gegen die Strenge der Herleitung anwenden.

\NFolio{WE86}{153}\Head{\SecKey{B5-s5}5.}
An das im Vorstehenden entwickelte Theorem schliesst sich nun ein anderes an, durch welches in manchen Fällen für eine eindeutige Function \(f(x_1, \ldots x_n)\), welche an allen im Endlichen des Grössengebietes \((x_1, \ldots x_n)\) liegenden Stellen sich wie eine rationale Function verhält, der Nachweis geführt werden kann, dass sie als Quotient zweier --- transcendenten oder rationalen --- ganzen Functionen von \(x_1\), \(\ldots\) \(x_n\) darstellbar ist, und zwar in der Art, dass nur an denjenigen Stellen, wo \(f(x_1, \ldots x_n)\) keinen bestimmten Werth hat, der Dividend sowohl als der Divisor verschwindet.

Angenommen, es sei eine bestimmte Function \(f(x_1, \ldots x_n)\) in der angegebenen Weise als Quotient zweier ganzen Functionen \(g_1(x_1, \ldots x_n)\), \(g_0(x_1, \ldots x_n)\) ausgedrückt, so hat man, wenn
\[\begin{aligned} \frac{\partial\log g_0(x_1, \ldots x_n)}{\partial x_{\alpha}} &= f_{\alpha}^{(0)}(x_1, \ldots x_n) \\ \frac{\partial\log g_1(x_1, \ldots x_n)}{\partial x_{\alpha}} &= f_{\alpha}^{(1)}(x_1, \ldots x_n) \end{aligned}\]
gesetzt wird,
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}-\sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha}\]
und es besitzen die Functionen \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) folgende Eigenschaften:

1) Sie sind alle eindeutige Functionen von \(x_1\), \(\ldots\) \(x_n\), welche sich im Endlichen überall wie rationale Functionen verhalten.

2) Die Differentialausdrücke
\[\sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}, \quad \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha}\]
genügen beide den Integrabilitätsbedingungen.

3) Jede im Endlichen gelegene singuläre Stelle einer der Functionen \(f_{\alpha}^{(0)}(x_1, \ldots x_n)\) ist zugleich eine singuläre Stelle der Function \(f(x_1 \ldots x_n)\); jede im Endlichen gelegene singuläre Stelle einer der Functionen \(f_{\alpha}^{(1)}(x_1, \ldots x_n)\) ist entweder eine Null-Stelle von \(f(x_1, \ldots x_n)\) oder eine derjenigen singulären Stellen dieser Function, an denen sie keinen bestimmten Werth hat.

\NFolio{WE86}{154}Dies Theorem --- dessen Beweis auf der Hand liegt --- lässt sich folgendermassen umkehren.

Angenommen, man wisse von einer irgendwie definirten Function \(f(x_1, \ldots x_n)\), dass sie eine eindeutige Function der hier betrachteten Art sei, und es gelinge, das Differential
\[d\log f(x_1, \ldots x_n)\]
in der Form
\[\sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}-\sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha}\]
dergestalt auszudrücken, dass die Functionen \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) die im Vorstehenden (unter 1, 2, 3) angegebenen Eigenschaften besitzen; so sind diese Functionen auch so beschaffen, dass sich auf die in \Go{or-B5-s4}{Art. 4} gelehrte Weise zwei ganze Functionen \(g_0(x_1, \ldots x_n)\), \(g_1(x_1, \ldots x_n)\) bestimmen lassen, welche die Gleichungen
\[\begin{aligned} d\log g_0(x_1, \ldots x_n) &= \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha} \\ d\log g_1(x_1, \ldots x_n) &= \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_n\Sic{167} \end{aligned} \tag*{A)}\]
befriedigen. Dann ist
\[f(x_1, \ldots x_n) = C\frac{g_1(x_1, \ldots x_n)}{g_0(x_1, \ldots x_n)}, \tag*{B)}\]
wo \(C\) eine von \(x_1\), \(\ldots\) \(x_n\) unabhängige Grösse bezeichnet, und es verschwinden \(g_0\), \(g_1\) gleichzeitig nur an solchen Stellen \((x_1, \ldots x_n)\), wo \(f(x_1, \ldots x_n)\) keinen bestimmten Werth hat.

Es sei \((a_1, \ldots a_n)\) irgend ein System endlicher Werthe der Grössen \(x_1\), \(\ldots\) \(x_n\) so giebt es --- nach \Go{or-B5-s2}{Art. 2} --- eine gewisse Umgebung \((\mathfrak{C})\) der Stelle \((a_1 \ldots a_n)\), innerhalb welcher jede der Functionen \(f\), \(f_1^{(0)}\), \(\ldots\) \(f_n^{(0)}\), \(f_1^{(1)}\), \(\ldots\) \(f_n^{(1)}\) sich als Quotient zweier Potenzreihen von \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) in der Art darstellen lässt, dass der Dividend und der Divisor nur an solchen Stellen \((x_1, \ldots x_n)\), wo die betreffende Function keinen bestimmten Werth hat, gleichzeitig verschwinden. Bezeichnet man für \(f\), \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\)\Sic{168} die Dividenden \NFolio{WE86}{155}bez. mit \(p\), \(p_{\alpha}'\), \(q_{\alpha}'\) und die Divisoren bez. mit \(q\), \(p_{\alpha}\), \(q_{\alpha}\), so hat man
\[\sum_{\alpha=1}^{n}\left(\frac{1}{p}\frac{\partial p}{\partial x_{\alpha}}-\frac{p_{\alpha}'}{p_{\alpha}}\right)dx_{\alpha} = \sum_{\alpha=1}^{n}\left(\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}}\right)dx_{\alpha},\]
woraus sich, da die Veränderlichen \(x_1\), \(\ldots\) \(x_n\) unabhängig von einander sind,
\[\frac{1}{p}\frac{\partial p}{\partial x_{\alpha}}-\frac{p_{\alpha}'}{p_{\alpha}} = \frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}} \tag{$\alpha=1, 2, \ldots n$}\]
ergiebt.

Der Voraussetzung (3) nach kann \(q_{\alpha}\) innerhalb des Bereiches \((\mathfrak{C})\) nur an solchen Stellen \((x_1, \ldots x_n)\) verschwinden, die zugleich singuläre Stellen der Function \(\frac{p}{q}\) sind, für welche also \(q=0\) ist. Ebenso kann \(p_{\alpha}\) nur an solchen Stellen verschwinden, an denen \(p=0\) ist. Daraus kann man schliessen, dass die Function
\[\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}}\]
sich innerhalb \((\mathfrak{C})\) regulär verhält. Denn wäre dies nicht der Fall, so hätte sie (nach \Go{or-B5-s3}{Art. 3}) innerhalb \((\mathfrak{C})\) unendlich viele singuläre Stellen, und unter diesen gäbe es unzählige, an denen \(q=0\) wäre, \(p\) aber, und somit auch \(p_{\alpha}\), einen von Null verschiedenen Werth besässe, was der Gleichung
\[\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}} = \frac{1}{p}\frac{\partial p}{\partial x_{\alpha}}-\frac{p_{\alpha}'}{p_{\alpha}}\]
widersprechen würde.\Sic{169} Man kann also für die dem Bereiche \((\mathfrak{C})\) angehörigen Werthsysteme \((x_1, \ldots x_n)\)
\[\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}} = \mathfrak{P}_{\alpha}(x-a_1, \ldots x_n-a_{\alpha}\Sic{170})\]
setzen und hat dann
\[\begin{aligned} \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha} &= d\log q-\sum_{\alpha=1}^{n}\mathfrak{P}_{\alpha}(x_1-a_1, \ldots x_n-a_n)dx_{\alpha} \\ \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha} &= d\log p-\sum_{\alpha=1}^{n}\mathfrak{P}_{\alpha}(x_1-a_1, \ldots x_n-a_n)dx_{\alpha}. \end{aligned}\] \NFolio{WE86}{156}Der Differentialausdruck auf der rechten Seite dieser Gleichungen genügt nun den Integrabilitätsbedingungen; man kann ihn daher in der Form
\[d\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\]
darstellen und erhält dann
\[\begin{aligned} \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha} &= d\log\left\{q.e^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)}\right\} = d\log\mathfrak{P}^{(0)}(x_1-a_1, \ldots x_1\Sic{171}-a_n) \\ \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha} &= d\log\left\{p.e^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)}\right\} = d\log\mathfrak{P}^{(1)}(x_1-a_1, \ldots x_n-a_n). \end{aligned}\]
Es sind also die Functionen \(f_{\alpha}^{(0)}(x_1, \ldots x_n)\), \(f_{\alpha}^{(1)}(x_1, \ldots x_n)\) in der That so beschaffen, dass man (nach \Go{or-B5-s4}{Art. 4}) zwei ganze Functionen \(g_0(x_1, \ldots x_n)\), \(g_1(x_1, \ldots x_n)\) bestimmen kann, für welche --- bei gehöriger Bestimmung der Constante \(C\) --- die vorstehenden Gleichungen (A, B) gelten. In der Umgebung jeder bestimmten Stelle \((a_1, \ldots a_n)\) ist dann
\[\begin{aligned} g_0(x_1, \ldots x_n) &= C_1qe^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)} \\ g_1(x_1, \ldots x_n) &= C_2pe^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)}, \end{aligned}\]
wo \(C_1\), \(C_2\) Constanten bezeichnen; es verschwinden daher \(g_0\), \(g_1\) gleichzeitig an der Stelle \((a_1, \ldots a_n)\) nur dann, wenn auch \(p\), \(q\) an derselben beide verschwinden, \(f(x_1, \ldots x_n)\) also für das Werthsystem \((x_1=a_1, \ldots x_n=a_n)\) keinen bestimmten Werth besitzt; w. z. b. w.

\Head{\HeadMark{B5-h658}{Anmerkungen}Anmerkungen.}
1. Es ist vorausgesetzt worden, man wisse von der Function \(f(x_1, \ldots x_n)\), dass sie eine eindeutige Function sei und im Endlichen sich überall wie eine rationale Function verhalte. Ist dies nicht bekannt, vielmehr die Aufgabe gestellt, die Function so zu bestimmen, dass sie der Differentialgleichung
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}-\sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha}\]
genüge, so hat man zur Lösung dieser Aufgabe kein anderes Mittel als zu untersuchen, ob jeder der beiden Differentialausdrücke auf der Rechten \NFolio{WE86}{157}der Gleichung die in \Go{or-B5-s4}{Art. 4} von dem dort betrachteten Ausdruck
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
vorausgesetzte Beschaffenheit habe, und im Falle, dass sich dies bestätigt und somit feststeht, dass \(f(x_1, \ldots x_n)\) in der Form
\[\frac{g_1(x_1, \ldots x_n)}{g_0(x_1, \ldots x_n)}\]
dargestellt werden kann, sich zu vergewissern, ob die Functionen \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) auch der oben (unter 3) angegebenen Bedingung entsprechen.

2. Das im Vorstehenden entwickelte Theorem kann ohne Schwierigkeit folgendermassen verallgemeinert werden:

Es sei von einer irgendwie definirten Function \(f(x_1, \ldots x_n)\) bekannt, dass sie sich im Endlichen überall wie eine rationale Function verhalte, und es lasse sich \(d^{m}\log f(x_1, \ldots x_n)\) in die\Sic{172} Form
\[\begin{gathered} d^{m}\log f(x_1, \ldots x_n) = \sum f_{\alpha_1, \ldots \alpha_m}^{(1)}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m}-\sum f_{\alpha_1, \ldots \alpha_m}^{(0)}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m} \\ (a_1, \ldots a_m\Sic{173}=1, 2, \ldots n) \end{gathered}\]
dergestalt ausdrücken, dass jeder der beiden Differentialausdrücke auf der Rechten der Gleichung den Integrabilitätsbedingungen genüge, und die Functionen \(f_{\alpha_1, \ldots \alpha_m}^{(0)}\), \(f_{\alpha_1, \ldots \alpha_m}^{(1)}\) die im Vorstehenden unter (1, 3) angegebene Beschaffenheit besitzen, so ist \(f(x_1, \ldots x_n)\) in der Form
\[\frac{g_1(x_1, \ldots x_n)}{g_0(x_1, \ldots x_n)}\]
darstellbar, wo \(g_0\), \(g_1\) ganze Functionen von \(x_1\), \(\ldots\) \(x_n\) sind, welche nur an solchen Stellen \((x_1, \ldots x_n)\), wo \(f(x_1, \ldots x_n)\) keinen bestimmten Werth hat, gleichzeitig verschwinden.

Der Beweis dieses Satzes ist dem für den Fall, wo \(m=1\) ist, durchgeführten ganz analog, und braucht dabei nur folgender, leicht abzuleitende Hülfssatz vorausgesetzt zu werden:

\NFolio{WE86}{158}Genügt ein Differentialausdruck
\[\sum\mathfrak{P}_{\alpha_1, \ldots \alpha_m}(x_1-a_1, \ldots x_n-a_n)dx_{\alpha_1} \ldots dx_{\alpha_m}\]
den Integrabilitätsbedingungen, so kann er auf die Form
\[d^{m}\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\]
gebracht werden.

3. Auch das in \Go{or-B5-s4}{Art. 4} bewiesene Theorem kann folgendermassen verallgemeinert werden:

Ist ein den Integrabilitätsbedingungen genügender Differentialausdruck
\[\begin{gathered} \sum f_{\alpha_1, \ldots \alpha_m}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m} \\ (\alpha_1, \ldots \alpha_m=1, 2, \ldots n) \end{gathered}\]
gegeben, in welchem die Functionen \(f_{\alpha_1, \ldots \alpha_m}(x_1, \ldots x_n)\) eindeutige Functionen der hier betrachteten Art sind, und lässt sich zeigen, dass derselbe, wenn für \(x_1\), \(\ldots\) \(x_n\) lineare Functionen einer Veränderlichen \(\tau\) gesetzt werden --- welche nur der in \Go{or-B5-s4}{Art. 4} für den Fall, wo \(m=1\) ist, angegebenen Bedingung unterworfen sind --- für hinlänglich kleine Werthe von \(\tau\) stets die Gestalt
\[\mu d^{m}\log\tau+\mathfrak{P}(\tau)d\tau^{m}\]
erhält, wo \(\mu\) entweder gleich 0 oder eine \Sp{positive} ganze Zahl ist, so ist jede der Differentialgleichung
\[d^{m}\log f(x_1, \ldots x_n) = \sum_{\alpha}f_{\alpha_1, \ldots \alpha_m}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m}\]
genügende Function \(f(x_1, \ldots x_n)\) eine ganze Function von \(x_1\), \(\ldots\) \(x_n\); und ist \Sp{eine} solche Function \(f_0(x_1, \ldots x_n)\) bestimmt, so erhält man den allgemeinen Ausdruck von \(f(x_1, \ldots x_n)\), wenn man
\[f(x_1, \ldots x_n) = f_0(x_1, \ldots x_n)e^{G(x_1, \ldots x_n)}\]
setzt und für \(G(x_1, \ldots x_n)\) eine ganze rationale Function \((m-1)\)ten Grades von \(x_1\), \(\ldots\) \(x_n\) mit willkürlichen Coëfficienten nimmt.

\NFolio{WE86}{159}Um diesen Satz beweisen zu können, hat man zunächst zu untersuchen, unter welchen Bedingungen ein gegebener Ausdruck
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha},\]
in welchem die Functionen \(f_{\alpha}(x_1, \ldots x_n)\) eindeutige Functionen der hier betrachteten Art sind, das Differential einer ebenfalls eindeutigen Function ist --- eine Frage, welche sich mit Hülfe der Ergebnisse der vorhergehenden Untersuchungen ohne Schwierigkeit erledigen lässt, auf die ich aber hier, wo es sich hauptsächlich um eine Zusammenstellung solcher Sätze handelt, die in meiner Vorlesung über die Abel'schen Functionen als Hülfssätze gebraucht werden, nicht eingehe.

\Head{\SecKey{B5-s6}\HeadMark{B5-h667}{6. Über n-fach periodische ganze Functionen von n Veränderlichen}6.\NL Über \(n\)-fach periodische ganze Functionen von \(n\) Veränderlichen.}
Eine ganze Function \(f(u_1, \ldots u_n)\) der \(n\) Veränderlichen \(u_1\), \(\ldots\) \(u_n\) sei \(n\)-fach periodisch; d. h. es soll \(n\) Systeme von je \(n\) Constanten
\[\begin{array}{llll} 2\omega_{11}, & 2\omega_{12}, & \ldots & 2\omega_{1n} \\ 2\omega_{21}, & 2\omega_{22}, & \ldots & 2\omega_{2n} \\ \hdotsfor{4} \\ 2\omega_{n1}, & 2\omega_{n2}, & \ldots & 2\omega_{nn} \end{array}\]
geben, für welche bei beliebigen Werthen von \(u_1\), \(\ldots\) \(u_n\) die \(n\) Gleichungen
\[f(u_1+2\omega_{1\beta}, \ldots u_{\alpha}+2\omega_{\alpha\beta}\Sic{174}) = f(u_1, \ldots u_n) \tag{$\beta=1, 2, \ldots n$}\]
gelten, wobei vorausgesetzt werde, dass die Determinante
\[\begin{vmatrix} \omega_{11}, & \ldots & \omega_{1n} \\ \hdotsfor{3} \\ \omega_{n1}, & \ldots & \omega_{nn} \end{vmatrix}\]
nicht gleich Null sei.

Führt man statt \(u_1\), \(\ldots\) \(u_n\) andere Veränderlichen \(v_1\), \(\ldots\) \(v_n\) ein mittelst der Gleichungen
\[u_{\alpha} = \sum_{\beta=1}^{n}2\omega_{\alpha\beta}v_{\beta} \tag{$\alpha=1, \ldots n$}\] \NFolio{WE86}{160}und bezeichnet mit \(\varphi(v_1, v_2, \ldots v_n)\) die Function, in welche \(f(u_1, \ldots u_n)\) durch diese Substitution übergeht, so hat man
\[\begin{gathered} \varphi(v_1+1, v_2, \ldots v_n) = \varphi(v_1, v_2, \ldots v_n), \\ \varphi(v_1, v_2+1, \ldots v_n) = \varphi(v_1, v_2, \ldots v_n), \\ \hdotsfor{1} \\ \varphi(v_1, v_2, \ldots v_n+1) = \varphi(v_1, v_2, \ldots v_n), \end{gathered}\]
aus welchen Gleichungen sich die allgemeinere
\[\varphi(v_1+m_1, v_2+m_2, \ldots v_n+m_n) = \varphi(v_1, v_2, \ldots v_n)\]
ergiebt, wo \(m_1\), \(m_2\), \(\ldots\) \(m_n\) beliebige ganze Zahlen bedeuten.

Es soll nun bewiesen werden, dass sich \(\varphi(v_1, v_2, \ldots v_n)\) durch eine beständig convergirende Reihe von der Form
\[\begin{gathered} \sum C_{\nu_1, \nu_2, \ldots \nu_n}e^{2(\nu_1v_1+\nu_2v_2+\cdots+\nu_nv_n)\pi i} \\ (\nu_1, \nu_2, \ldots \nu_n=-\infty\cdots+\infty) \end{gathered}\]
darstellen lässt, wo die \(C_{\nu_1, \nu_2, \ldots \nu_n}\) von \(v_1\), \(v_2\), \(\ldots\) \(v_n\) unabhängige Grössen sind.

Es ist leicht, diesen Satz aus dem auf Functionen mehrerer Veränderlichen ausgedehnten Fourier'schen Theoreme abzuleiten. Man setzt zu dem Ende, unter \(s_1\), \(\ldots\) \(s_n\), \(t_1\), \(\ldots\) \(t_n\) reelle Grössen verstehend,
\[v_{\alpha} = t_{\alpha}+s_{\alpha}i,\]
so lässt sich \(\varphi(t_1+s_1i, \ldots t_n+s_ni)\), als Function von \(t_1\), \(\ldots\) \(t_n\) betrachtet, in der Form
\[\sum C_{\nu_1, \ldots \nu_n}'e^{2(\nu_1t_1+\cdots+\nu_nt_n)\pi i} \tag{$\nu_1, \ldots \nu_n=-\infty\cdots+\infty$}\]
ausdrücken, wenn man
\[C_{\nu_1, \ldots \nu_n}' = \int\limits_{0}^{1} \ldots \int\limits_{0}^{1}\varphi(t_1+s_1i, \ldots t_n+s_ni)e^{-2(\nu_1t_1+\cdots+\nu_nt_n)\pi i}dt_1 \ldots dt_n\] \NFolio{WE86}{161}nimmt. Man beweist dann leicht, dass die partiellen Ableitungen der als Function von \(s_1\), \(\ldots\) \(s_n\) betrachteten Grösse
\[C_{\nu_1, \ldots \nu_n}'e^{2(\nu_1s_1+\cdots+\nu_ns_n)\pi}\]
bei der vorausgesetzten Beschaffenheit der Function \(\varphi\) sämmtlich gleich Null sind, diese Grösse also einen von \(s_1\), \(\ldots\) \(s_n\) unabhängigen Werth hat, woraus sich der angegebene Ausdruck von \(\varphi(v_1, \ldots v_n)\) und die Bestimmung von \(C_{\nu_1, \ldots \nu_n}\), nämlich
\[C_{\nu_1, \ldots \nu_n} = \int\limits_{0}^{1} \ldots \int\limits_{0}^{1}\varphi(t_1, \ldots t_n)e^{-2(\nu_1t_1+\cdots+\nu_nt_n)\pi i}dt_1 \ldots dt_n\]
ergiebt.

Die Schwierigkeiten, mit denen eine strenge Begründung des Fourierschen Theorems für beliebige Functionen reeller Veränderlichen verknüpft ist, fallen für die Function \(\varphi(t_1+s_1i, \ldots t_n+s_ni)\) fort, indem deren Ableitungen stetige Functionen von \(t_1\), \(\ldots\) \(t_n\) sind.

Es lässt sich indess der in Rede stehende Ausdruck von \(\varphi(v_1, \ldots v_n)\) auch aus den Fundamentalsätzen der Theorie der gewöhnlichen Potenzreihen ableiten. Dies soll hier ausgeführt werden.

Es sei
\[g(v, x_1, \ldots x_r)\]
eine ganze Function der \(r+1\) von einander unabhängigen Veränderlichen \(v\), \(x_1\), \(\ldots\) \(x_r\), welche in Beziehung auf die Veränderliche \(v\) die Periode 1 besitzt, so dass, wenn \(m\) eine beliebige ganze Zahl ist, die Gleichung
\[g(v+m, x_1, \ldots x_r) = g(v, x_1, \ldots x_r)\]
besteht. Setzt man dann
\[\begin{aligned} g_0(v, x_1, \ldots x_r) &= \frac{1}{2}g(v, x_1, \ldots x_r)+\frac{1}{2}g(-v, x_1, \ldots x_r), \\ g_1(v, x_1, \ldots x_r) &= \frac{\frac{1}{2}g(v, x_1, \ldots x_r)-\frac{1}{2}g(-v, x_1, \ldots x_r)}{\sin 2v\pi}, \end{aligned}\]
so ist nicht nur \(g_0\), sondern auch \(g_1\) eine ganze Function von \(v\), \(x_1\), \(\ldots\) \(x_r\). Denn der Nenner von \(g_1\) verschwindet nur, wenn \(v=\frac{m}{2}\) und \(m\) eine ganze Zahl ist; setzt man aber \(v=\frac{m}{2}+h\), so ist
\[\sin 2\left(\frac{m}{2}+h\right)\pi = \pm\sin 2h\pi\]
\NFolio{WE86}{162}\[\begin{gathered} g\left(-\frac{m}{2}-h, x_1, \ldots x_r\right) = g\left(\frac{m}{2}-h, x_1, \ldots x_r\right), \text{ also } \\ g\left(\frac{m}{2}+h, x_1, \ldots x_r\right)-g\left(-\frac{m}{2}-h, x_1, \ldots x_r\right) = h\mathfrak{P}(h, x_1, \ldots x_r), \end{gathered}\]
und es hat somit \(g_1(v, x_1, \ldots x_{\nu}\Sic{175})\) auch für \(v=\frac{m}{2}\) einen bestimmten endlichen Werth.

Jetzt sei \(s\) eine neue unbeschränkt veränderliche Grösse, und es werde eine Function \(G_0(s, x_1, \ldots x_r)\) folgendermassen definirt: Jedem endlichen Werthe von \(s\) ordne man einen die Gleichung
\[s = \cos 2v\pi\]
befriedigenden Werth von \(v\) zu und nehme dann
\[G_0(s, x_1, \ldots x_r) = g_0(v, x_1, \ldots x_r),\]
so hat \(G_0(s, x_1, \ldots x_r)\) für jedes System endlicher Werthe von \(v\Sic{176}\), \(x_1\), \(\ldots\) \(x_r\) einen bestimmten und ebenfalls endlichen Werth. Denn es sei \(v'\) irgend einer derjenigen Werthe von \(v\), welche für einen gegebenen Werth \(s'\) von \(s\) der Gleichung \(s'=\cos 2v\pi\) genügen, so werden alle übrigen durch die Formel
\[\pm v'+m\]
geliefert, wo \(m\) eine ganze Zahl bedeutet; für alle diese Werthe von \(v\) hat aber \(g_0(v, x_1, \ldots x_r)\) denselben Werth. Nimmt man ferner \(s\) hinlänglich nahe bei \(s'\) an und setzt \(h=2\pi(v-v')\), so erhält man aus der Gleichung
\[s-s' = -\sin 2v'\pi.\left(h-\frac{h^{3}}{3!}+\cdots\right)-\cos 2v'\pi\left(\frac{h^{2}}{2!}-\frac{h^{4}}{4!}+\cdots\right),\]
falls \(\sin 2v'\pi\) nicht gleich Null ist, einen dieselbe befriedigenden Werth von \(v-v'\), und in dem Falle, wo \(\sin 2v'\pi=0\) ist, einen Werth von \((v-v')^{2}\) in der Form einer Potenzreihe von \(s-s'\) ausgedrückt. Da nun im letzteren Falle \(v'=\frac{m}{2}\) und daher
\[\begin{aligned} g_0(v, x_1, \ldots x_r) &= \frac{1}{2}g\left(\frac{m}{2}+(v-v'), x_1, \ldots x_r\right)+\frac{1}{2}g\left(-\frac{m}{2}-(v-v'), x_1, \ldots x_r\right) \\ &= \frac{1}{2}g\left(\frac{m}{2}+(v-v'), x_1, \ldots x_r\right)+\frac{1}{2}g\left(\frac{m}{2}-(v-v'), x_1, \ldots x_r\right) \end{aligned}\]
ist, also in der Entwickelung von \(g_0(v, x_1, \ldots x_r)\) nach Potenzen von \(v-v'\) nur gerade Potenzen dieser Grösse vorkommen, so lässt sich in beiden \NFolio{WE86}{163}Fällen \(G_0(s, x_1, \ldots x_r)\) als Potenzreihe von \(s-s'\), \(x_1\), \(\ldots\) \(x_r\) darstellen. Damit ist bewiesen, dass \(G_0(s, x_1, \ldots x_r)\) eine \Sp{ganze} Function von \(s\), \(x_1\), \(\ldots\) \(x_r\) ist, welche, wenn \(s=\cos 2v\pi\) gesetzt wird, in \(g_0(v, x_1, \ldots x_r)\) übergeht.

Ebenso wird gezeigt, dass eine ganze Function \(G_1(s, x_1, \ldots x_r)\) existirt, welche, wenn \(s=\cos 2v\pi\) gesetzt wird, in \(g_1(v, x_1, \ldots x_r)\) übergeht.

Hiernach hat man
\[g(v, x_1, \ldots x_r) = G_0(\cos 2v\pi, x_1, \ldots x_r)+G_1(\cos 2v\pi, x_1, \ldots x_r)\sin 2v\pi.\]

Wendet man nun diesen Satz auf die Function \(\varphi(v_1, v_2, \ldots v_n)\) an, so kann man dieselbe zunächst auf die Form
\[G_0(\cos 2v_1\pi, v_2 \ldots v_n)+G_1(\cos 2v_1\pi, v_2, \ldots v_n)\sin 2v_1\pi\]
bringen. Die Functionen \(G_0\), \(G_1\) haben dann in Beziehung auf jedes Argument \(v_2\), \(\ldots\) \(v_n\) die Periode 1, und man erhält also (für \(\varepsilon=0, 1\)):
\[\begin{aligned} G_{\varepsilon}(\cos 2v_1\pi, v_2, \ldots v_n) = {}&G_{\varepsilon, 0}(\cos 2v_1\pi, \cos 2v_2\pi, v_3, \ldots v_n) \\ &+G_{\varepsilon, 1}(\cos 2v_1\pi, \cos 2v_2\pi, v_3, \ldots v_n)\sin 2v_2\pi. \end{aligned}\]
Dann haben die Functionen \(G_{\varepsilon, 0}\), \(G_{\varepsilon, 1}\), in Beziehung auf jedes der Argumente \(v_3\), \(\ldots\) \(v_n\) die Periode 1; man erhält also (für \(\varepsilon=0, 1\); \(\varepsilon_1=0, 1\))
\[\begin{aligned} G_{\varepsilon, \varepsilon_1}(\cos 2v_1\pi, \cos 2v_2\pi, v_3, \ldots v_n) = {}&G_{\varepsilon, \varepsilon_1, 0}(\cos 2v_1\pi, \cos 2v_2\pi, \cos 2v_3\pi, v_4, \ldots v_n) \\ &+G_{\varepsilon, \varepsilon_1, 0}\Sic{177}(\cos 2v_1\pi, \cos 2v_2\pi, \cos 2v_3\pi, v_4, \ldots v_n)\sin 2v_3\pi. \end{aligned}\]
So fortfahrend kommt man zu dem Ergebniss, dass sich \(\varphi(v_1, v_2, \ldots v_n)\) in der Form
\[\sum_{\varepsilon=0}^{\varepsilon=1}\sum_{\varepsilon_1=0}^{\varepsilon_1=1}\cdots\sum_{\varepsilon_{n-1}=0}^{\varepsilon_{n-1}=1}G_{\varepsilon, \varepsilon_1, \ldots \varepsilon_{n-1}}(\cos 2v_1\pi, \cos 2v_2\pi, \ldots \cos 2v_n\pi)\sin^{\varepsilon}2v_1\pi.\sin^{\varepsilon_1}2v_2\pi \ldots \sin^{\varepsilon_{n-1}}2v_n\pi\]
darstellen lässt, wo die Functionen \(G_{\varepsilon, \varepsilon_1, \ldots \varepsilon_{n-1}}\) sämmtlich ganze Functionen der Grössen \(\cos 2v_1\pi\), \(\cos 2v_2\pi\), \(\ldots\) \(\cos 2v_n\pi\) sind.

Setzt man sodann
\[\begin{gathered} \cos 2v_{\alpha}\pi = \frac{1}{2}e^{2v_{\alpha}\pi i}+\frac{1}{2}e^{-2v_{\alpha}\pi i}, \quad \sin 2v_{\alpha}\pi = \frac{1}{2i}e^{2v_{\alpha}\pi i}-\frac{1}{2i}e^{-2v_{\alpha}\pi i}, \\ (\alpha=1, \ldots n), \end{gathered}\] \NFolio{WE86}{164}so kann der vorstehende Ausdruck in eine beständig convergirende Potenzreihe der \(2n\) Grössen
\[e^{2v_1\pi i}, e^{-2v_1\pi i}, \ldots e^{2v_n\pi i}, e^{-2v_n\pi i}\]
verwandelt werden, so dass man
\[\begin{gathered} \varphi(v_1, v_2, \ldots v_n) = \sum A_{\lambda_1, \mu_1, \ldots \lambda_n, \mu_n}e^{2((\lambda_1-\mu_1)v_1+(\lambda_2-\mu_2)v_2+\cdots+(\lambda_n-\mu_n)v_n)\pi i} \\ (\lambda_1, \mu_1, \ldots \lambda_n, \mu_n=0, \ldots \infty) \end{gathered}\]
erhält. Da diese Reihe gleichmässig convergirt, so kann man, wenn \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_n\) irgend \(n\) bestimmte ganze Zahlen sind, diejenigen Glieder der Reihe, in denen die Differenzen
\[\lambda_1-\mu_1, \lambda_2-\mu_2, \ldots \lambda_n-\mu_n\]
bezüglich die Werthe
\[\nu_1, \nu_2, \ldots \nu_n\]
haben, in \Sp{ein} Glied zusammenziehen, wodurch sich die oben angegebene, ebenfalls gleichmässig convergirende Reihe für \(\varphi(v_1, v_2, \ldots v_n)\) ergiebt.

Drückt man sodann \(v_1\), \(v_2\), \(\ldots\) \(v_n\) durch die ursprünglichen Veränderlichen \(u_1\), \(u_2\), \(\ldots\) \(u_n\) aus, so gelangt man zu einer Entwickelung von \(f(u_1, u_2, \ldots u_n)\), in welcher jedes einzelne Glied dieselbe Periodicität wie die Function \(f(u_1, \ldots u_n)\) selbst besitzt.

Der gleichmässigen Convergenz der für \(\varphi(v_1, v_2, \ldots v_n)\) gefundenen Reihe wegen ist, wenn \(\mu_1\), \(\ldots\) \(\mu_n\) beliebige ganze Zahlen sind,
\[\begin{gathered} \int\limits_{0}^{1}\cdots\int\limits_{0}^{1}\varphi(v_1, \ldots v_n)e^{-2(\mu_1v_1+\cdots+\mu_nv_n)\pi i}dv_1 \ldots dv_n \\ = \sum C_{\nu_1, \ldots \nu_n}\int\limits_{0}^{1}\cdots\int\limits_{0}^{1}e^{2((\nu_1-\mu_1)v_1+\cdots+(\nu_n-\mu_n)v_n)\pi i}dv_1 \ldots dv_n \\ (\nu_1, \ldots \nu_n=-\infty\cdots+\infty) \end{gathered}\]
woraus in Übereinstimmung mit dem oben Angegebenen
\[C_{\mu_1, \ldots \mu_n} = \int\limits_{0}^{1}\cdots\int\limits_{0}^{1}\varphi(v_1, \ldots v_n)e^{-2(\mu_1v_1+\cdots+\mu_nv_n)\pi i}dv_1 \ldots dv_n\]
folgt.

\selectlanguage{german}\frenchspacing
\UnitStart{B6}{No. 5.6}{5.6. Periodische Functionen (1876)}
\Source{Berlin: Julius Springer, 1886, pp.~165--182}
\PaperTitle{\NFolio{WE86}{165}Neuer Beweis eines Hauptsatzes der Theorie der periodischen Functionen von mehreren Veränderlichen.\Fn{Vgl. \Sp{Hermite}, Extrait de lettres à C. G. J. \Sp{Jacobi} (Crelle's Journal Bd. 40, S. 310); und \NPar \Sp{Riemann}, Auszug aus einem Schreiben an \Sp{Weierstrass}, ebd. Bd. 71, S. 197.}}
\Center{(Monatsberichte der Akademie der Wissenschaften zu Berlin a. d. J. 1876, S. 680--693.)}
\Head{\SecKey{B6-s1}1.}
Eine Function \(f\) von \(n\) Veränderlichen \((u_1, u_2, \ldots u_n)\) kann so beschaffen sein, dass für bestimmte Systeme constanter Grössen \((P_1, P_2, \ldots P_n)\) bei beliebigen Werthen von \(u_1\), \(u_2\), \(\ldots\) \(u_n\) die Gleichung
\[f(u_1+P_1, u_2+P_2, \ldots u_n+P_n) = f(u_1, u_2, \ldots u_n)\]
besteht. Die Function heisst alsdann periodisch, und jedes einzelne Grössensystem \((P_1, P_2, \ldots P_n)\) ein Periodensystem derselben.\Fn{Dies gilt, mag die Function \(f\) eine analytische Function sein oder nicht. Ist sie mehrdeutig, so besagt die aufgestellte Gleichung, dass die Gesammtheit der zu einem bestimmten Werthsystem \((u_1, u_2, \ldots u_n)\) gehörigen Werthe von \(f\) identisch ist mit der Gesammtheit der zu \((u_1+P_1, u_2+P_2, \ldots u_n+P_n)\) gehörigen.}

Aus dieser Definition ergeben sich die folgenden Sätze:

1) Ist
\[(P_1', P_2', \ldots P_n')\]
ein Periodensystem einer Function von \(n\) Veränderlichen, so ist auch
\[(-P_1', -P_2', \cdots -P_n')\]
ein solches.

\NFolio{WE86}{166}2) Sind
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n'')\]
irgend zwei Periodensysteme der Function, so ist auch
\[(P_1'+P_1'', P_2'+P_2'', \ldots P_n'+P_n'')\]
ein solches System.

3) Aus diesen beiden Sätzen folgt dann der allgemeinere:

Sind irgend \(r\) Periodensysteme
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n''), \ldots (P_1^{(r)}, P_2^{(r)}, \ldots P_n^{(r)})\]
der Function gegeben, so kann man aus ihnen beliebig viele andere \((P_1, P_2, \ldots P_n)\) ableiten, indem man \(r\) ganze Zahlen \((m_1, m_2, \ldots m_r)\) willkürlich annimmt und (für \(\alpha=1, \ldots n\))
\[P_{\alpha} = \sum_{\beta=1}^{r}m_{\beta}P_{\alpha}^{(\beta)}\]
setzt.

4) Werden aus der Gesammtheit der Periodensysteme der betrachteten Function irgend \((\rho+1)\) Systeme
\[(P_1', P_2', \ldots P_n') \ldots (P_1^{(\rho+1)}, P_2^{(\rho+1)}, \ldots P_n^{(\rho+1)})\]
willkürlich herausgehoben, und ist
\[P_{\alpha}^{(\beta)} = p_{\alpha\beta}+ip_{\alpha\beta}',\]
wo \(p_{\alpha\beta}\) und \(p_{\alpha\beta}'\) reelle Grössen bedeuten; so lassen sich im Falle, dass \(\rho\geqq 2n\) ist, stets \((\rho+1)\) reelle Grössen \((\mu_1, \ldots \mu_{\rho+1})\) bestimmen, welche die \(2n\) Gleichungen
\[\sum_{\beta=1}^{\rho+1}\mu_{\beta}p_{\alpha\beta} = 0, \quad \sum_{\beta=1}^{\rho+1}\mu_{\beta}p_{\alpha\beta}' = 0 \tag{$\alpha=1, \ldots n$}\]
befriedigen und nicht sämmtlich gleich Null sind. Möglicherweise ist dies auch noch der Fall für \(\rho=2n-1\), \(\rho=2n-2\) u. s. w., \NFolio{WE86}{167}jedenfalls aber nicht für \(\varrho=0\). Es muss also einen \Sp{kleinsten}, zwischen \(0\) und \(2n+1\) liegenden Werth von \(\varrho\) geben, bei dem es noch möglich ist, die vorstehenden Gleichungen für \Sp{beliebige} \((\varrho+1)\) Periodensysteme in der angegebenen Weise zu befriedigen. Dieser Werth von \(\varrho\) werde fortan mit \(r\) bezeichnet. Dann existiren nothwendig Complexe von \(r\) Periodensystemen, für welche den in Rede stehenden Gleichungen, wenn man \(\varrho=r-1\) nimmt, nur dadurch, dass man jeder der Grössen \(\mu_1\), \(\ldots\) \(\mu_r\) den Werth Null giebt, genügt werden kann.

Angenommen nun, es seien
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n''), \ldots (P_1^{(r)}, P_2^{(r)}, \ldots P_n^{(r)})\]
irgend \(r\) Systeme, welche einen solchen Complex bilden, und \((P_1, P_2, \ldots P_n)\) ein beliebiges Periodensystem, so lassen sich \((r+1)\) reelle Grössen \(\mu\), \(\mu_1\), \(\ldots\) \(\mu_r\), die nicht sämmtlich den Werth Null haben, so bestimmen, dass die Gleichungen
\[\mu P_\alpha+\sum_{\beta=1}^{r}\mu_\beta P_\alpha^{(\beta)}=0 \quad (\alpha=1, \ldots n)\]
bestehen.

In diesen Gleichungen hat dann \(\mu\) nothwendig einen von Null verschiedenen Werth; man erhält also, wenn man
\[m_\beta=-\frac{\mu_\beta}{\mu} \quad (\beta=1, \ldots r)\]
setzt,
\[\EqKey{or-eq-692-A}\left\{\begin{aligned} P_1&=\sum_{\beta=1}^{r} m_\beta P_1^{(\beta)}, \\ P_2&=\sum_{\beta=1}^{r} m_\beta P_2^{(\beta)}, \\ \hdotsfor{2} \\ P_n&=\sum_{\beta=1}^{r} m_\beta P_n^{(\beta)}. \end{aligned}\right. \tag{A}\]
Zugleich folgt aus der angenommenen Beschaffenheit der Systeme \((P_1^{(\beta)}, P_2^{(\beta)}, \ldots P_n^{(\beta)})\), dass zu einem bestimmten Periodensysteme \NFolio{WE86}{168}\((P_1, P_2, \ldots P_n)\) nur \Sp{ein} System reeller Grössen \(m_1\), \(m_2\), \(\ldots\) \(m_r\), für welches die vorstehenden Gleichungen gelten, gehört.

5) Obgleich die Function unendlich viele Periodensysteme besitzt, so kann sie doch so beschaffen sein, dass die Anzahl derjenigen Periodensysteme, in denen jede einzelne Periode ihrem absoluten Betrage nach eine willkürlich anzunehmende Grenze nicht überschreitet, endlich ist. In diesem Falle sind die in den vorstehenden Gleichungen \Go{or-eq-692-A}{(A)} vorkommenden Grössen \(m_1\), \(m_2\), \(\ldots\) \(m_r\) immer \Sp{rationale} Zahlen.

Es lassen sich aber alsdann die Periodensysteme
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n''), \ldots (P_1^{(r)}, P_2^{(r)}, \ldots P_n^{(r)})\]
stets auch so auswählen, dass die Grössen \(m_1\), \(m_2\), \(\ldots\) \(m_r\) für jedes Periodensystem \((P_1, P_2, \ldots P_r\Sic{178})\) sämmtlich \Sp{ganze} Zahlen werden.

Der Beweis dieses fundamentalen Satzes kann folgendermassen geführt werden.

Es bedeute \(\lambda\) irgend eine der Zahlen \(1\), \(2\), \(\ldots\) \(r\), so fasse man, unter der Voraussetzung, dass die Periodensysteme
\[(P_1^{(\beta)}, P_2^{(\beta)}, \ldots P_n^{(\beta)}) \quad (\beta=1 \ldots r)\]
den unter (4) angegebenen Bedingungen gemäss angenommen seien, diejenigen Periodensysteme \((P_1, P_2, \ldots P_n)\) in's Auge, für welche die in den Gleichungen \Go{or-eq-692-A}{(A)} vorkommenden Grössen \(m_1\), \(m_2\), \(\ldots\) \(m_r\) folgenden Bedingungen genügen:
\[\begin{aligned} &0<m_\lambda\leqq 1, \\ &0\leqq m_\beta\leqq 1, \text{ wenn } \beta<\lambda, \\ &0=m_\beta, \text{ wenn } \beta>\lambda. \end{aligned}\]

Solche Systeme giebt es --- namentlich ist \((P_1^{(\lambda)}, P_2^{(\lambda)}, \ldots P_n^{(\lambda)})\) eines von ihnen --- sie sind aber, weil durch die angegebene Beschränkung der Grössen \(m_\beta\) für den absoluten Betrag jeder einzelnen Periode eine Grenze, die er nicht überschreiten kann, festgestellt wird, nur in endlicher Anzahl vorhanden, und es muss sich unter ihnen eines finden, für welches \(m_\lambda\) den kleinsten Werth hat. Die zu diesem System gehörigen Grössen \(m_1\), \(\ldots\) \(m_\lambda\) mögen mit \(m_1^{(\lambda)}\), \(\ldots\) \(m_\lambda^{(\lambda)}\) bezeichnet werden.

\NFolio{WE86}{169}Nach diesen Festsetzungen ist, wenn \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) reelle Grössen sind, welche die Bedingungen
\[0\leqq m_1'<m_1^{(1)}, \quad 0\leqq m_2'<m_2^{(2)} \ldots 0\leqq m_r'<m_r^{(r)}\]
erfüllen, das System
\[\left(\sum_{\beta=1}^{r} m_\beta' P_1^{(\beta)}, \sum_{\beta=1}^{r} m_\beta' P_2^{(\beta)}, \ldots \sum_{\beta=1}^{r} m_\beta' P_n^{(\beta)}\right)\]
ein Periodensystem nur in dem Falle, wo \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) sämmtlich gleich Null sind.

Nun werde gesetzt
\[\EqKey{or-eq-699-B}P_{\alpha\lambda}=\sum_{\beta=1}^{\lambda} m_\beta^{(\lambda)} P_\alpha^{(\beta)}, \quad \left(\begin{aligned} \alpha&=1, \ldots u\Sic{179} \\ \lambda&=1, \ldots r \end{aligned}\right) \tag{B}\]
so lässt sich, wenn \(m_1\), \(m_2\), \(\ldots\) \(m_r\) \Sp{beliebige} reelle Grössen sind, der Ausdruck
\[\sum_{\beta=1}^{r} m_\beta P_\alpha^{(\beta)}\]
stets auf die Form
\[\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}+\sum_{\beta=1}^{r} m_\beta' P_\alpha^{(\beta)}\]
in der Art bringen, dass \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) die eben angegebenen Bedingungen erfüllen und zugleich \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) \Sp{ganze} Zahlen werden; was aus den zu befriedigenden Gleichungen
\[\begin{aligned} m_r&=\nu_r m_r^{(r)}+m_r', \\ m_{r-1}&=\nu_{r-1} m_{r-1}^{(r-1)}+\nu_r m_{r-1}^{(r)}+m_{r-1}', \\ &\text{u. s. w.} \\ m_1&=\nu_1 m_1^{(1)}+\nu_2 m_1^{(2)}+\cdots+\nu_r m_1^{(r)}+m_1' \end{aligned}\]
unmittelbar ersichtlich ist. Wenn aber
\[\left(\sum_{\beta=1}^{r} m_\beta P_1^{(\beta)}, \sum_{\beta=1}^{r} m_\beta P_2^{(\beta)}, \ldots \sum_{\beta=1}^{r} m_\beta P_n^{(\beta)}\right)\] \NFolio{WE86}{170}ein Periodensystem ist, so ist auch
\[\left(\sum_{\beta=1}^{r} m_\beta' P_1^{(\beta)}, \sum_{\beta=1}^{r} m_\beta' P_2^{(\beta)}, \ldots \sum_{\beta=1}^{r} m_\beta' P_n^{(\beta)}\right)\]
ein solches, und es müssen daher \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) sämmtlich gleich Null sein. Man hat also
\[\sum_{\beta=1}^{r} m_\beta P_\alpha^{(\beta)}=\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta},\]
und die Gleichungen \Go{or-eq-692-A}{(A)} wandeln sich um in die folgenden:
\[\EqKey{or-eq-699-C}\left\{\begin{aligned} P_1&=\sum_{\beta=1}^{r}\nu_\beta P_{1\beta}, \\ P_2&=\sum_{\beta=1}^{r}\nu_\beta P_{2\beta}, \\ \hdotsfor{2} \\ P_n&=\sum_{\beta=1}^{r}\nu_\beta P_{n\beta}. \end{aligned}\right. \tag{C}\]

\Sp{Die durch die Gleichungen \Go{or-eq-699-B}{(B)} definirten Periodensysteme}
\[(P_{11}, P_{21}, \ldots P_{n1}), (P_{12}, P_{22}, \ldots P_{n2}), \ldots (P_{1r}, P_{2r}, \ldots P_{nr})\]
\Sp{sind demnach so beschaffen, dass sich aus ihnen alle übrigen auf die oben --- unter (3) --- angegebene Weise ableiten lassen.}

In den Gleichungen \Go{or-eq-699-C}{(C)} nehme man nun, unter \(\gamma\) eine der Zahlen \(1\), \(2\), \(\ldots\) \(r\) verstehend,
\[P_1=P_1^{(\gamma)}, \quad P_2=P_2^{(\gamma)}, \ldots P_n=P_n^{(\gamma)},\]
und bezeichne die Werthe, die dann \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) haben, mit
\[\nu_{\gamma 1}, \nu_{\gamma 2}, \ldots \nu_{\gamma r},\]
so dass man
\[P_\alpha^{(\gamma)}=\sum_{\beta=1}^{r}\nu_{\gamma\beta} P_{\alpha\beta} \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \gamma&=1, \ldots r \end{aligned}\right)\] \NFolio{WE86}{171}hat. Dann ist die Determinante
\[\begin{vmatrix} \nu_{11}, & \ldots & \nu_{1r} \\ \hdotsfor{3} \\ \nu_{r1}, & \ldots & \nu_{rr} \end{vmatrix}\]
nothwendig von Null verschieden, weil sich sonst die \(2n\) Gleichungen
\[\sum_{\beta=1}^{r}\mu_\beta p_{\alpha\beta}=0, \quad \sum_{\beta=1}^{r}\mu_\beta p_{\alpha\beta}'=0 \quad (\alpha=1, \ldots n)\]
durch reelle Werthe der Grössen \(\mu_\beta\), ohne dass diese sämmtlich gleich Null zu sein brauchten, würden befriedigen lassen. Man kann daher, wenn \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) beliebige ganze Zahlen sind, \(r\) \Sp{rationale} Zahlen \(m_1\), \(\ldots\) \(m_r\) so bestimmen, dass die \(r\) Gleichungen
\[\sum_{\gamma=1}^{r} m_\beta\Sic{180}\nu_{\gamma\beta}=\nu_\beta \quad (\beta=1, \ldots r)\]
bestehen. Dann ist gemäss den Gleichungen \Go{or-eq-699-C}{(C)}
\[P_\alpha=\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}=\sum_{\gamma=1}^{r} m_\gamma P_\alpha^{(\gamma)}=\sum_{\beta=1}^{r} m_\beta P_\alpha^{(\beta)} \quad (\alpha=1, \ldots n)\]

Da es nun, wie vorhin bemerkt worden, für jedes Periodensystem \((P_1, P_2, \ldots P_n)\) nur \Sp{ein} System reeller Grössen \(m_1\), \(m_2\), \(\ldots\) \(m_r\) giebt, für das die Gleichungen \Go{or-eq-692-A}{(A)} gelten, so ist bewiesen, dass diese Grössen, wie man auch die \(r\) Periodensysteme
\[(P_1^{(\beta)}, P_2^{(\beta)}, \ldots P_n^{(\beta)}) \quad (\beta=1, \ldots n\Sic{181})\]
den unter (4) angegebenen Bestimmungen entsprechend annehmen möge, stets \Sp{rationale} Zahlen sind.

6) Zu dem vorstehenden Satze ist noch Folgendes zu bemerken.

Angenommen, es seien für eine periodische Function von \(n\) Veränderlichen die Zahl \(r\) und die Grössen \(P_\alpha^{(\beta)}\) so bestimmt, wie unter (4) \NFolio{WE86}{172}angegeben wurde. Setzt man dann, unter \(m_1\), \(m_2\), \(\ldots\) \(m_r\) \Sp{reelle} Grössen verstehend, wie oben
\[\begin{aligned} P_{\alpha\beta}\Sic{182}&=p_{\alpha\beta}+ip_{\alpha\beta}', \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta&=1, \ldots r \end{aligned}\right) \\ P_\alpha&=\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}+i\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}', \end{aligned}\]
so hat der Ausdruck
\[P=\sum_{\alpha=1}^{n}\left\{\left(\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}\right)^2+\left(\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}'\right)^2\right\}=\sum_{\alpha=1}^{n}\left|P_\alpha\right|^2\]
stets einen positiven Werth, wenn die Grössen \(m\) nicht sämmtlich gleich Null sind. Es ist deshalb, wenn \(g\) eine willkürlich angenommene positive Grösse bezeichnet, \(P>g\), sobald der Werth von \(\sum\limits_{\beta=1}^{r} m_\beta^2\) eine bestimmte Grenze überschreitet, und es giebt daher unter denjenigen Werthsystemen \((m_1, m_2, \ldots m_r)\), in denen jede einzelne Grösse eine ganze Zahl ist, nur eine endliche Anzahl solcher, für welche die absoluten Beträge von \(P_1\), \(P_2\), \(\ldots\) \(P_n\) sämmtlich kleiner als \(g\) sind. Daraus folgt, dass die Gleichungen \Go{or-eq-692-A}{(A)}, wenn in denselben den Grössen \(m_1\), \(m_2\), \(\ldots\) \(m_n\Sic{183}\) bloss ganzzahlige Werthe gegeben werden, sämmtliche Periodensysteme der Function \Sp{nur} in dem Falle liefern können, wo die oben (im Anfange dieser Nr.) in Betreff der Beschaffenheit der Function gemachten\Sic{184} Voraussetzung zutrifft.

Diese Voraussetzung ist aber gleichbedeutend mit der Annahme, \Sp{dass die Function kein System unendlich kleiner Perioden besitze.}

Man setze
\[P_\alpha=p_\alpha+ip_{n+\alpha}, \quad (\alpha=1, \ldots n)\]
wo \(p_\alpha\) und \(p_{n+\alpha}\) reelle Grössen bedeuten, und nehme an, es lasse sich eine positive Grösse \(k\) so bestimmen, dass in jedem Periodensystem wenigstens eine der Grössen \(p_1\), \(p_2\), \(\ldots\) \(p_{2n}\) dem absoluten Betrage nach grösser als \(k\) ist.

Wenn man dann \(2n\) ganze Zahlen
\[\nu_1, \nu_2, \ldots \nu_{2n}\]
willkürlich annimmt, so kann es höchstens \Sp{ein} Periodensystem geben, in \NFolio{WE86}{173}welchem die Grössen \(p_1\), \(p_2\), \(\ldots\) \(p_{2n}\) den Bedingungen
\[\nu_\lambda k\leqq p_\lambda<\nu_\lambda k+k \quad (\lambda+1\Sic{185}, \ldots 2n)\]
genügen. Denn angenommen, es sei
\[(p_1'+ip_{n+1}', p_2'+ip_{n+2}', \ldots p_n'+ip_{2n}')\]
ein solches, und \((q_1, q_2, \ldots q_{2n})\) ein beliebiges System von \(2n\) Grössen, welche ebenfalls die Bedingungen
\[\nu_\lambda k\leqq q_\lambda<\nu_\lambda k+k \quad (\lambda=1, \ldots 2n)\]
erfüllen, so ist, wenn man
\[q_\lambda=p_\lambda'+k_\lambda,\]
setzt, \(k_\lambda\) dem absoluten Betrage nach kleiner als \(k\), und deshalb
\[(k_1+ik_{n+1}, k_2+ik_{n+2}, \ldots k_n+ik_{2n})\]
kein Periodensystem, woraus folgt, dass auch
\[(q_1+iq_{n+1}, q_2+iq_{n+3}\Sic{186}, \ldots q_n+iq_{n+1}\Sic{187})\]
kein solches ist.

Nun sei \(g\) eine willkürlich angenommene positive Grösse, so giebt es nur eine endliche Anzahl solcher Zahlsysteme \((\nu_1, \nu_2, \ldots \nu_{2n})\), für welche
\[\nu_1 k, \nu_2 k, \ldots \nu_{2n} k\]
sämmtlich zwischen den Grenzen \(g\), \(-g\) liegen; es existirt also auch nur eine endliche Anzahl von Periodensystemen, für welche jede der Grössen \(p_\lambda\) ihrem absoluten Betrage nach kleiner als \(g\) ist.

\Head{\SecKey{B6-s2}2.}
Ich will jetzt annehmen, die betrachtete periodische Function \(f(u_1, u_2, \ldots u_n)\) sei eine \Sp{eindeutige analytische} Function, und zunächst nachweisen, \Sp{dass dieselbe ein System unendlich kleiner Perioden} \NFolio{WE86}{174}\Sp{nur in dem Falle besitzt, wo sie sich als Function von weniger als \(n\) Argumenten, die ganze lineare Functionen von \(u_1\), \(u_2\), \(\ldots\) \(u_n\) sind, darstellen lässt.}

Es seien \(v_1\), \(v_2\), \(\ldots\) \(v_m\) ganze lineare Functionen von \(u_1\), \(u_2\), \(\ldots\) \(u_n\), und \(m<n\), so können \(n\) Grössen \(P_1\), \(P_2\), \(\ldots\) \(P_n\) so bestimmt werden, dass \(v_1\), \(v_2\), \(\ldots\) \(v_m\) sich nicht ändern, wenn man \(u_1+P_1\), \(u_2+P_2\), \(\ldots\) \(u_n+P_n\) für \(u_1\), \(u_2\), \(\ldots\) \(u_n\) setzt. Im Falle, dass sich \(f\) als Function von \(v_1\), \(v_2\), \(\ldots\) \(v_m\) ausdrücken lässt, ist also
\[f(u_1+P_1, u_2+P_2, \ldots u_n+P_n)=f(u_1, u_2, \ldots u_n).\]

Man kann aber \((n-m)\) der Grössen \(P\) beliebig annehmen, und giebt man diesen unendlich kleine Werthe, so werden die übrigen ebenfalls unendlich klein. Es besitzt also \(f(u_1, u_2, \ldots u_n)\) Systeme unendlich kleiner Perioden.

Bezeichnet man \(f\), als Function von \(v_1\), \(v_2\), \(\ldots\) \(v_m\) betrachtet, mit \(\overline{f}\), so hat man
\[\frac{\partial f}{\partial u_\alpha}=\sum_{\beta=1}^{m}\frac{\partial\overline{f}}{\partial v_\beta}\frac{\partial v_\beta}{\partial u_\alpha}; \quad (\alpha=1 \ldots n)\]
es bestehen also zwischen den partiellen Ableitungen von \(f\), von denen jetzt die \(\alpha\)te mit \(f(u_1, u_2, \ldots u_n)_\alpha\) bezeichnet werden möge, \((n-m)\) Gleichungen von der Form
\[\sum_{\alpha=1}^{n} c_\alpha f(u_1, \ldots u_n)_\alpha=0,\]
wo \(c_1\), \(c_2\), \(\ldots\) \(c_n\) Constanten bezeichnen, welche nicht sämmtlich gleich Null sind.

Dagegen findet bekanntlich, wenn die Function \(f\) nicht die besondere Eigenschaft besitzt, sich auf die angegebene Weise in eine Function von weniger als \(n\) Argumenten verwandeln zu lassen, unter ihren Ableitungen keine solche Relation statt, und es ist daher möglich, \(n\) nicht singuläre\Fn{Es ist \((u_1' u_2', \ldots u_n')\) ein nicht singuläres Argumentensystem, wenn sich \(f(u_1, u_2, \ldots n_n\Sic{188})\) unter der Bedingung, dass die absoluten Beträge von \(u_1-u_1'\), \(u_2-u_2'\), \(\ldots\) \(u_n-u_n'\) gewisse Grenzen nicht übersteigen, nach ganzen positiven Potenzen dieser Differenzen in eine convergirende Reihe entwickeln lässt.} Werthsysteme der Grössen \(u_1\), \(u_2\), \(\ldots\) \(u_n\)
\[(u_1', u_2', \ldots u_n'), (u_1'', u_2'', \ldots u_n''), \ldots (u_1^{(n)}, u_2^{(n)}, \ldots u_n^{(n)})\] \NFolio{WE86}{175}so anzunehmen, dass die Determinante
\[\begin{vmatrix} f(u_1', u_2', \ldots u_n')_1, & \ldots & f(u_1', u_2', \ldots u_n')_n \\ f(u_1'', u_2'', \ldots u_n'')_1, & \ldots & f(u_1'', u_2'', \ldots u_n'')_n \\ \hdotsfor{3} \\ f(u_1^{(n)}, u_2^{(n)}, \ldots u_u^{(n)}\Sic{189})_1, & \ldots & f(u_1^{(n)}, u_2^{(n)}, \ldots n_n^{(n)}\Sic{190})_n \end{vmatrix}\]
einen von Null verschiedenen Werth hat.

Man kann dann ferner, unter \(h_1\), \(h_2\), \(\ldots\) \(h_n\) veränderliche Grössen verstehend, deren absolute Beträge eine Grenze \(h\) nicht übersteigen sollen, die letztere so klein annehmen, dass (für \(\alpha=1, \ldots n\))
\[\begin{aligned} &f(u_1^{(\alpha)}+h_1, u_2^{(\alpha)}+h_2, \ldots u_n^{(\alpha)}+h_n)-f(u_1, u_2, \ldots u_n\Sic{191}) \\ &=\sum_{\beta=1}^{n} h_\beta\int\limits_{0}^{1} f(u_1^{(\alpha)}+th_1, u_2^{(\alpha)}+th_2, \ldots u_n^{(\alpha)}+th_n)_\beta\, dt, \end{aligned}\]
und zugleich die Determinante der als lineare Functionen von \(h_1\), \(h_2\), \(\ldots\) \(h_n\) betrachteten Ausdrücke auf der rechten Seite dieser \(n\) Gleichungen, welche für unendlich kleine Werthe von \(h_1\), \(h_2\), \(\ldots\) \(h_n\) unendlich wenig von der vorstehenden verschieden ist, ebenfalls nicht gleich Null ist. Dann sind die Differenzen auf der linken Seite der Gleichungen nur in dem Falle sämmtlich gleich Null, wenn sämmtliche Grössen \(h_1\), \(h_2\), \(\ldots\) \(h_n\) es sind. Hiernach ist es unmöglich, dass in einem Periodensystem der Function \(f\) jede einzelne Periode ihrem absoluten Betrage nach kleiner als \(h\) sei; mit anderen Worten, die Function besitzt kein System unendlich kleiner Perioden.

Es gilt also der Satz:

„Eine eindeutige analytische Function von \(n\) Veränderlichen sei periodisch, ohne als Function einer geringeren Anzahl von Argumenten, die ganze lineare Functionen der ursprünglichen sind, darstellbar zu sein, und \(r\) sei für sie die oben für eine beliebige periodische Function definirte Zahl, welche also einen der Werthe \(1\), \(2\), \(\ldots\) \(2n\) hat. Dann lassen sich stets \(r\) Periodensysteme der Function
\[(P_{11}, P_{21}, \ldots P_{n1}), \ldots (P_{1r}, P_{2r}, \ldots P_{nr})\] \NFolio{WE86}{176}so auswählen, dass durch die Gleichungen
\[P_\alpha=\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}, \quad (\alpha=1, \ldots n)\]
in denen \(\nu_1\), \(\nu_1\), \(\ldots\) \(\nu_n\)\Sic{192} beliebig anzunehmende ganze Zahlen bezeichnen, \Sp{sämmtliche} Periodensysteme der Function geliefert werden.“

Hierzu ist noch zu bemerken, dass es unmöglich ist, aus irgend welchen \((r-1)\) Periodensystemen alle übrigen abzuleiten; was aus der gegebenen Definition der Zahl \(r\) unmittelbar hervorgeht.

Dagegen lassen sich die \(r\) Systeme
\[(P_{1\beta}, P_{2\beta}, \ldots P_{n\beta})\]
durch unendlich viele Complexe von \(r\) anderen ersetzen.

Nimmt man nämlich an
\[\overline{P}_{\alpha\beta}=\sum_{\gamma=1}^{r+1}\Sic{193}\nu_{\beta\gamma}P_{\alpha\gamma}, \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta&=1, \ldots r \end{aligned}\right)\]
wo die \(\nu_{\beta\gamma}\) ganze Zahlen bezeichnen, und es sollen sich aus den \(r\) Periodensystemen
\[(\overline{P}_{1\beta}, \overline{P}_{2\beta}, \ldots \overline{P}_{n\beta}) \quad (\beta=1, \ldots r)\]
alle übrigen ableiten lassen, so muss man haben
\[P_{\alpha\gamma}=\sum_{\beta=1}^{r}\nu_{\beta\gamma}'\overline{P}_{\alpha\beta}, \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta\Sic{194}&=1, \ldots r \end{aligned}\right)\]
wo die \(\nu_{\beta\gamma}'\) ebenfalls ganze Zahlen bedeuten, und somit
\[P_{\alpha\gamma}=\sum_{\beta=1}^{r}\sum_{\delta=1}^{r}\nu_{\beta\gamma}'\nu_{\beta\delta}P_{\alpha\delta}.\]

Es sind aber die Grössen \(P_{\alpha\gamma}\) wie aus der gegebenen Definition derselben hervorgeht, so beschaffen, dass es unmöglich ist, die \(n\) Gleichungen
\[\sum_{\gamma=1}^{r}\mu_\gamma P_{\alpha\gamma}=0 \quad (\alpha=1, \ldots n)\] \NFolio{WE86}{177}durch reelle Werthe von \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_r\), wenn diese nicht sämmtlich gleich Null sind, zu befriedigen. Folglich muss
\[\sum_{\beta=1}^{r}\nu_{\beta\gamma}'\nu_{\beta\delta}=\left\{\begin{aligned} &1, \text{ wenn } \gamma=\delta, \\ &0, \text{ wenn } \gamma\lessgtr\delta, \end{aligned}\right.\]
sein. Daraus ergiebt sich
\[\begin{vmatrix} \nu_{11}, & \ldots & \nu_{1r} \\ \hdotsfor{3} \\ \nu_{r1}, & \ldots & \nu_{rr} \end{vmatrix}\cdot\begin{vmatrix} \nu_{11}', & \ldots & \nu_{1r}' \\ \hdotsfor{3} \\ \nu_{r1}', & \ldots & \nu_{rr}' \end{vmatrix}=1,\]
und es müssen daher die Zahlen \(\nu_{\beta\gamma}\) so gewählt werden, dass die Determinante
\[\begin{vmatrix} \nu_{11}, & \ldots & \nu_{1r} \\ \hdotsfor{3} \\ \nu_{r1}, & \ldots & \nu_{rr} \end{vmatrix}=\pm 1\]
ist. Umgekehrt erhält man, wenn diese Bedingung erfüllt ist, die Grössen \(P_{\alpha\gamma}\) durch die \(\overline{P}_{\alpha\beta}\) so ausgedrückt, dass die \(\nu_{\beta\gamma}'\) ganze Zahlen sind, und kann daher sämmtliche Periodensysteme \((P_1, P_2, \ldots P_n)\) auch aus den \(r\) Systemen
\[(\overline{P}_{11}, \overline{P}_{21}, \ldots \overline{P}_{n1}), \ldots (\overline{P}_{1r}, \overline{P}_{2r}, \ldots \overline{P}_{nr})\]
ableiten.

\Head{\SecKey{B6-s3}3.}
Der im Vorstehenden bewiesene Satz gilt, wie ich jetzt zeigen will, auch in dem Falle, wo \(f(u_1, u_2, \ldots u_n)\) eine \Sp{\(m\)-deutige} analytische Function ist.

Bezeichnet man die \(m\) Werthe der Function, welche zu demselben Werthsystem \((u_1, u_2, \ldots u_n)\) gehören, mit \(f^{(1)}\), \(f^{(2)}\), \(\ldots\) \(f^{(m)}\), und versteht unter \(x\) eine unbestimmte Grösse, so ist das Product
\[(x-f^{(1)})(x-f^{(2)})\ldots(x-f^{(m)})\] \NFolio{WE86}{178}eine \Sp{eindeutige} analytische Function von \(u_1\), \(u_2\), \(\ldots\) \(u_n\), und eine ganze rationale Function von \(x\); es können also \(f^{(1)}\), \(f^{(2)}\), \(\ldots\) \(f^{(m)}\) definirt werden als die Wurzeln einer Gleichung \(m\)ten Grades
\[x^m+f_1(u_1, u_2, \ldots u_n)x^{m-1}+\cdots+f_m(u_1, u_2, \ldots u_n)=0,\]
deren Coëfficienten eindeutige Functionen von \(u_1\), \(u_2\), \(\ldots\) \(u_n\) sind.

Diese Functionen von \(n\) Veränderlichen können nun so beschaffen sein, dass sie sich alle als Functionen einer \Sp{geringeren} Anzahl von Argumenten \((v_1, v_2, \ldots v_l)\), welche ganze lineare Functionen von \(u_1\), \(u_2\), \(\ldots\) \(u_n\) sind, darstellen lassen. In diesem Falle kann man \(n\) Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_n\), die nicht sämmtlich gleich Null sind, so bestimmen, dass die Gleichungen
\[\sum_{\alpha=1}^{n} c_\alpha\frac{\partial v_\beta}{\partial u_\alpha}=0 \quad (\beta=1, \ldots l)\]
befriedigt werden, und daher \(v_1\), \(v_2\), \(\ldots\) \(v_l\) sich nicht ändern, wenn man, unter \(t\) eine unbestimmte Grösse verstehend,
\[u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt \text{ für } u_1, u_2, \ldots u_n\]
setzt. Es bestehen also die \(m\) Gleichungen
\[\EqKey{or-eq-725-A}\begin{gathered} f_\mu(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)=f_\mu(u_1, u_2, \ldots u_n), \\ (\mu=1, \ldots m) \end{gathered} \tag{A}\]
und es sind demzufolge die \(m\) Werthe von \(f(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)\) identisch mit den \(m\) Werthen von \(f(u_1, u_2, \ldots u_n)\).

Die Function \(f\) besitzt also, wenn \(f_1\), \(\ldots\) \(f_m\) die angegebene Beschaffenheit haben, ein Periodensystem \((c_1t, c_2t, \ldots c_nt)\), in welchem, wenn man \(t\) unendlich klein annimmt, jede einzelne Periode einen unendlich kleinen Werth hat.

Aus den Gleichungen \Go{or-eq-725-A}{(A)} ergeben sich die nachstehenden:
\[\EqKey{or-eq-727-B}\sum_{\alpha=1}^{n} c_\alpha\frac{\partial f_\mu(u_1, u_2, \ldots u_n)}{\partial u_\alpha}=0, \quad (\mu=1, \ldots m) \tag{B}\] \NFolio{WE86}{179}welche also eine nothwendige Folge der in Betreff der Functionen \(f_1\), \(\ldots\) \(f_m\) gemachten Annahme sind.

Umgekehrt haben diese Functionen die in Rede stehende Beschaffenheit, wenn für irgend ein System constanter Grössen \(c_1\), \(c_2\), \(\ldots\) \(c_n\), die nicht sämmtlich gleich Null sind, die Gleichungen \Go{or-eq-727-B}{(B)} bestehen. Denn dann ist
\[\frac{\partial f_\mu(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)}{\partial t}=0,\]
also \(f_\mu(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)\) von \(t\) unabhängig, und es gelten somit die Gleichungen \Go{or-eq-725-A}{(A)}. Setzt man aber in den letzteren
\[t=-\frac{u_\lambda}{c_\lambda},\]
wo \(\lambda\) so zu wählen ist, dass \(c_\lambda\) nicht den Werth Null hat, so ergiebt sich
\[f_\mu(u_1, u_2, \ldots u_n)=f_\mu(v_1, v_1\Sic{195}, \ldots v_n), \quad (\mu=1, \ldots m)\]
wo
\[v_\alpha=u_\alpha-\frac{c_\alpha}{c_\lambda}u_\lambda, \quad v_\lambda=0.\]
Nun ist aber, damit \(f(u_1, u_2, \ldots u_n)\) als Function von \((n-1)\) linear durch \(u_1\), \(u_2\), \(\ldots\) \(u_n\) ausdrückbaren Argumenten betrachtet werden könne, nothwendig und hinreichend, dass sich \(f_1(u_1, u_2, \ldots u_n)\), \(\ldots\) \(f_m(u_1, u_2, \ldots u_n)\) sämmtlich als Functionen derselben \((n-1)\) Grössen darstellen lassen. Wenn also, wie in dem zu beweisenden Satze angenommen wird, \(f(u_1, u_2, \ldots u_n)\) die angegebene besondere Beschaffenheit \Sp{nicht} besitzt, so ist es unmöglich, dass für irgend ein System constanter Grössen \((c_1, c_2, \ldots c_n)\) wofern nicht jede von ihnen den Werth Null hat, die \(m\) Functionen
\[\sum_{\alpha=1}^{n} c_\alpha f_\mu(u_1, u_2, \ldots u_n)_\alpha,\]
wo \(f_\mu(u_1, \ldots u_n)_\alpha\) die erste Ableitung von \(f_\mu(u_1, u_2, \ldots u_n)\) nach \(u_\alpha\) bedeutet, alle identisch gleich Null sind. Daraus lässt sich folgern, dass man \(n\) \NFolio{WE86}{180}nicht singuläre Werthsysteme
\[(u_1', \ldots u_n'), (u_1'', \ldots u_n''), \ldots (u_1^{(n)}, \ldots u_n^{(n)}),\]
und \(n\) ganze Zahlen \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\), von denen jede einen der Werthe \(1\), \(2\), \(\ldots\) \(m\) hat, so auswählen kann, dass die Determinante
\[D=\begin{vmatrix} f_{\mu_1}(u_1', \ldots u_n')_1, & \ldots & f_{\mu_1}(u_1', \ldots u_n')_n \\ f_{\mu_2}(u_1'', \ldots u_n'')_1, & \ldots & f_{\mu_2}(u_1'', \ldots u_n'')_n \\ \hdotsfor{3} \\ f_{\mu_n}(u_1^{(n)}, \ldots u_n^{(n)})_1, & \ldots & f_{\mu_n}(u_n^{(n)}\Sic{196}, \ldots u_n^{(n)})_n \end{vmatrix}\]
einen von Null verschiedenen Werth erhält.

Man bezeichne, unter \(s\) eine der Zahlen \(1\), \(2\), \(\ldots\) \(n\) verstehend, mit \(D_s\) die Determinante
\[\begin{vmatrix} f_{\mu_1}(u_1', \ldots u_n')_1, & \ldots & f_{\mu_1}(u_1', \ldots u_n')_s \\ \hdotsfor{3} \\ f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_1, & \ldots & f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_s \end{vmatrix},\]
so dass
\[D_1=f_{\mu_1}(u_1', \ldots u_n')_1\]
und \(D_n=D\) ist. Dann hat man, wenn \(s>1\),
\[D_s=D_{s-1}f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_1+D_{s-1}'f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_2+\cdots,\]
wo \(D_{s-1}\), \(D_{s-1}'\), \(\ldots\) nur von den \((s-1)\) ersten Werthsystemen \((u_1^{(\alpha)}, \ldots u_n^{(\alpha)})\) abhängen. Sind nun diese und die Zahlen \(\mu_1\), \(\ldots\) \(\mu_{s-1}\) so gewählt, dass \(D_{s-1}\) nicht gleich Null ist, so ist
\[D_{s-1}f_\mu(u_1, \ldots u_n)_1+D_{s-1}'f_\mu(u_1, \ldots u_n)_2+\cdots\]
nicht für jeden Werth von \(\mu\) identisch gleich Null; man kann also \(\mu_s\) und
\[(u_1^{(s)}, \ldots u_n^{(s)})\] \NFolio{WE86}{181}so annehmen, dass auch \(D_s\) nicht gleich Null ist. Da nun nicht alle Functionen
\[f_\mu(u_1, \ldots u_n)_1\]
gleich Null sind, so kann man zunächst
\[\mu_1 \text{ und } u_1', u_2', \ldots u_n',\]
sodann
\[\mu_2 \text{ und } u_1'', u_2'', \ldots u_n'',\]
u. s. w. bis zuletzt
\[\mu_n \text{ und } u_1^{(n)}, u_2^{(n)}, \ldots u_n^{(n)}\]
so wählen, dass \(D_1\), \(D_2\), \(\ldots\) \(D_n\) sämmtlich von Null verschiedene Werthe erhalten.

Man kann dann ferner eine Grenze \(h\) so fixiren, dass für alle Werthsysteme
\[(h_1, h_2, \ldots h_n),\]
in denen jede einzelne Grösse dem absoluten Betrage nach kleiner als \(h\) ist,
\[\begin{aligned} &f_{\mu_s}(u_1^{(s)}+h_1, \ldots u_n^{(s)}+h_n)-f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)}) \\ &=\sum_{\beta=1}^{n} h_\beta\int\limits_{0}^{1} f_{\mu_s}(u_1^{(s)}+th_1, \ldots u_n^{(s)}+th_n)_\beta\, dt, \quad (s=1, \ldots m\Sic{197}) \end{aligned}\]
und zugleich die Determinante der als lineare Functionen von \(h_1\), \(\ldots\) \(h_n\) betrachteten Ausdrücke auf der rechten Seite dieser Gleichungen, welche bei einem unendlich kleinen Werthe von \(h\) sich unendlich wenig von \(D\) unterscheidet, ebenfalls nicht gleich Null ist. Dann sind die Differenzen auf der linken Seite der Gleichungen nur in dem Falle sämmtlich gleich Null, wenn sämmtliche Grössen \(h_1\), \(\ldots\) \(h_n\) es sind. Es ist also unmöglich, dass in einem gemeinschaftlichen Periodensysteme der Functionen \(f_1(u_1, u_2, \ldots u_n)\), \(\ldots\) \(f_m(u_1, u_2, \ldots u_n)\) jede einzelne Periode dem absoluten Betrage nach kleiner als \(h\) sei. Da nun die \(m\) Werthe von \(f(u_1+h_1, u_2+h_2, \ldots u_n+h_n)\) nur in dem Falle, wo \((h_1, h_2, \ldots h_n)\) ein gemeinschaftliches \NFolio{WE86}{182}Periodensystem der Functionen \(f_1\), \(\ldots\) \(f_m\) ist, mit den \(m\) Werthen von \(f(u_1, u_2, \ldots u_n)\) identisch sind, so folgt, \Sp{dass die Function \(f(u_1, \ldots u_n)\), wofern sie nicht die besprochene besondere Beschaffenheit hat, kein System unendlich kleiner Perioden besitzt, und demnach der in \Go{or-B6-s2}{(2)} für eine eindeutige Function aufgestellte Satz bestehen bleibt, wenn das Wort „eindeutig“ in „\(m\)-deutig“ umgeändert wird.}

\ShortRule
\Sp{Anm.} 1. Unter welchen Bedingungen der vorstehende Satz für eine analytische Function \(f(u_1, u_2, \ldots u_n)\) auch in dem Falle gültig bleibe, wo sie so beschaffen ist, dass zu jedem Werthsysteme der Veränderlichen \(u_1\), \(u_2\), \(\ldots\) \(u_n\) unendlich \Sp{viele} Werthe von \(f(u_1, u_2, \ldots u_n)\) gehören, ist noch nicht ermittelt worden. Dass es aber Functionen dieser Art giebt, für welche der Satz \Sp{nicht} gilt, ist bekannt. Herr \Sp{Casorati} hat bereits vor Jahren gezeigt, wie sich analytische Functionen \Sp{eines} Arguments, deren Perioden sich nicht aus zwei derselben ableiten lassen, in sehr einfacher Weise definiren lassen. (Compt. rend. 21. dec. 1863 et 25. janv. 1864).

\Sp{Anm.} 2. Das in \Go{or-B6-s1}{§ 1} begründete Theorem gilt, wie schon oben bemerkt worden ist, für eine beliebige (analytische oder nicht analytische) Function \(f(u_1, u_2, \ldots u_n)\). Es findet also auch Anwendung, wenn diese Function nur für reelle Werthe der Veränderlichen \(u_1\), \(u_2\), \(\ldots\) \(u_n\) definirt ist und somit auch nur \Sp{Systeme reeller Perioden} in Betracht kommen, in welchem Falle dann die Zahl \(r\) der gegebenen Definition nach nicht grösser als \(n\) sein kann. Dagegen ist der Satz, dass eine Function von \(n\) Variabeln nur dann Systeme unendlich kleiner Perioden haben kann, wenn sie sich als Function von weniger als \(n\) Argumenten, die ganze lineare Functionen der ursprünglichen sind, darstellen lässt, von mir nur für ein- oder \(m\)deutige analytische Functionen bewiesen worden. Auf eine nicht analytische eindeutige und stetige Function reeller Argumente findet jedoch der gegebene Beweis auch noch Anwendung, wenn die partiellen Ableitungen erster Ordnung der Function existiren und ebenfalls stetige Functionen sind. Dass der in Rede stehende Satz aber richtig ist und sich beweisen lässt, wenn für eine Function reeller Veränderlichen nur feststeht, dass sie eindeutig und stetig sei, hat neuerdings Herr \Sp{Kronecker} nachgewiesen. (Sitzungsberichte der Berliner Akademie, 20. November 1884.)

\selectlanguage{german}\frenchspacing
\UnitStart{B7}{No. 5.7}{5.7. Analytische Facultäten (1856)}
\Source{Berlin: Julius Springer, 1886, pp.~183--260}
\PaperTitle{\NFolio{WE86}{185}Über die Theorie der analytischen Facultäten.}
\Center{(Aus \Sp{Crelle}'s Journal für die reine und angewandte Mathematik, B. 51, S. 1--60).}
\Head{\HeadMark{B7-h735}{Einleitung}Einleitung.}
\noindent Bezeichnet man, unter \(u\) und \(x\) unbeschränkt veränderliche Grössen, unter \(y\) aber zunächst eine positive ganze Zahl verstehend, die durch das Product
\[\prod_{\nu=0}^{y-1}(u+\nu x)\]
dargestellte Function von \(u\), \(x\), \(y\) durch \(f(u, x, y)\), so gelten die nachstehenden, zum Theil schon von \Sp{Vandermonde}\Fn{Siehe die Abhandlung: Mémoire sur les irrationelles des diff. ordres. (Mém. Par. 1772.) Vandermonde betrachtet nur die Function \(f(u, -1, y)\) --- von ihm durch \([u]^{y}\) bezeichnet --- auf die er \(f(u, x, y)\) reducirt; es finden sich daher bei ihm die Gleichungen \Go{or-eq-736-c}{(c)}, \Go{or-eq-736-d}{(d)} nicht ausdrücklich angegeben.} und vollständig zuerst von \Sp{Kramp}\Fn{In einem Abschnitt der Schrift: Analyse des refractions astronomiques et terrestres, 1798.} aufgestellten Gleichungen, in denen \(y'\) auch eine positive ganze Zahl, \(k\) hingegen eine willkürlich anzunehmende Grösse bedeutet:
\[\EqKey{or-eq-736-a}f(u, x, y+y')=f(u, x, y)f(u+yx, x, y'), \tag{a}\]
\[\EqKey{or-eq-736-b}f(u, x, 1)=u, \tag{b}\]
\[\EqKey{or-eq-736-c}f(ku, kx, y)=k^{y}f(u, x, y), \tag{c}\]
\[\EqKey{or-eq-736-d}f(u, x, y)=f(u+yx-x, -x, y), \tag{d}\]
\[\EqKey{or-eq-736-e}f(u, 0, y)=u^{y}. \tag{e}\]

Die in den drei ersten dieser Gleichungen ausgesprochenen Eigenschaften der betrachteten Function sind den durch die Gleichungen
\[\begin{aligned} u^{y+y'}&=u^{y}u^{y'}, \\ u^{1}&=u \\ (ku)^{y}&=k^{y}u^{y}, \end{aligned}\] \NFolio{WE86}{186}ausgedrückten Eigenschaften der Potenz \(u^{y}\), in welche \(f(u, x, y)\) für \(x=0\) übergeht, so analog, dass die genannten Mathematiker sich berechtigt hielten, die Existenz einer analytischen Function \(f(u, x, y)\) anzunehmen, welche für jeden positiven ganzzahligen Werth von \(y\) durch das obige Product dargestellt werde, aber ebenso wie die Function \(u^{y}\) für \Sp{beliebige} Werthe von \(y\) eine Bedeutung habe und den Gleichungen \Go{or-eq-736-a}{(a)} bis \Go{or-eq-736-e}{(e)} genüge. Für diese hypothetische Function schlug \Sp{Kramp} die Benennung „Facultät“ und die Bezeichnung
\[u^{y|x}\]
vor; \(u\) nannte er die Basis, \(x\) die Differenz und \(y\) den Exponenten der Facultät. Der von ihm unternommene Versuch jedoch, eine Theorie dieser Function aus den vorausgesetzten Eigenschaften derselben abzuleiten, ist längst als ein gänzlich verfehlter erkannt. Eine Function, wie sie sich \Sp{Kramp} unter \(u^{y|x}\) vorstellte, \Sp{giebt es gar nicht}; denn die Gleichungen \Go{or-eq-736-a}{(a)} bis \Go{or-eq-736-e}{(e)} sind nicht mit einander vereinbar, wenn \(y\) keine ganze Zahl ist. Ausserdem hat \Sp{Kramp} bei seinen Deductionen den Fehler begangen, dass er aus der Gleichung \Go{or-eq-736-e}{(e)} schloss, es sei
\[\operatorname*{Lim.}_{x=0} u^{y|x}=u^{y},\]
in welcher Weise auch \(x\) sich der Grenze Null nähern möge --- eine Annahme, die sich als unzulässig herausstellt, wie ich im Folgenden (\Go{or-B7-s2}{§ 2}) zeigen werde.

Ungeachtet der Unhaltbarkeit der \Sp{Kramp}'schen Facultäten-Theorie wurde indessen der Grundgedanke derselben, angemessen modificirt, von anderen Mathematikern als Ausgangspunkt für neue Untersuchungen aufgenommen.

\Sp{Bessel}\Fn{Königsberger Archiv für Naturwissenschaft und Mathematik, Jahrg. 1812, St. 3} suchte die Widersprüche, in welche \Sp{Kramp} sich verwickelt hatte, dadurch zu vermeiden, dass er zur Definition der Facultät \(u^{y|x}\) von den obigen Gleichungen \Go{or-eq-736-a}{(a)} bis \Go{or-eq-736-e}{(e)} nur die erste, zweite und vierte benutzte:
\[\EqKey{or-eq-739-f}\left\{\begin{aligned} u^{y+y'|x}&=u^{y|x}(u+yx)^{y'|x}, \\ u^{1|x}&=u, \end{aligned}\right. \tag{f}\]
\[\EqKey{or-eq-739-g}u^{y|x}=(u+yx-x)^{y|-x}, \tag{g}\] \NFolio{WE86}{187}ausserdem aber, seine Untersuchung auf reelle Werthe der Veränderlichen \(u\), \(x\), \(y\) beschränkend, festsetzte, es solle
\[\EqKey{or-eq-739-h}\operatorname*{Lim.}_{u=+\infty}\frac{u^{y|x}}{u^{y}}=1 \tag{h}\]
sein, mit der auch im Folgenden festzuhaltenden Bedingung, dass der Potenz \(u^{y}\), wenn \(u\) positiv ist, ihr reeller Werth beigelegt werde.

Diesen Bestimmungen gemäss ergab sich ihm:
\[\EqKey{or-eq-740-k}u^{y|x}=\operatorname*{Lim.}_{n=\infty}\left\{(nx)^{y}\prod_{\nu=0}^{n-1}\left(\frac{u+\nu x}{u+yx+\nu x}\right)\right\}, \text{ wenn } x \text{ \Sp{positiv}}, \tag{k}\]
\[\EqKey{or-eq-740-l}u^{y|x}=\operatorname*{Lim.}_{n=\infty}\left\{(-nx)^{y}\prod_{\nu=1}^{n}\left(\frac{u+yx-\nu x}{u-\nu x}\right)\right\}, \text{ wenn } x \text{ \Sp{negativ} ist}. \tag{l}\]

Durch diese Formeln wird nun in der That für alle reellen Werthsysteme der Grössen \(u\), \(x\), \(y\) (mit Ausnahme derer, in welchen \(x=0\) ist) eine Function \(u^{y|x}\) definirt, welche die in den Gleichungen \Go{or-eq-739-f}{(f)}, \Go{or-eq-739-g}{(g)} ausgesprochenen Eigenschaften besitzt und zugleich, worauf \Sp{Bessel} Gewicht legte, stets einen reellen Werth hat.

Gegen diese \Sp{Bessel}'sche Definition der Facultät ist aber Folgendes einzuwenden. Die Ausdrücke auf der Rechten der Gleichungen \Go{or-eq-740-k}{(k)}, \Go{or-eq-740-l}{(l)} sind beide --- unter der Bedingung, dass vom Gebiete der Veränderlichen \(x\) der Werth \(x=0\) ausgeschlossen werde --- analytische, für beliebige (complexe sowohl als reelle) Werthe der Veränderlichen \(u\), \(x\), \(y\) definirte Functionen. In der Bestimmung, dass \(u^{y|x}\) für positive Werthe von \(x\) durch den ersten Ausdruck --- zu welchem man mit Nothwendigkeit gelangt, wenn man von den Gleichungen \Go{or-eq-739-f}{(f)}, \Go{or-eq-739-h}{(h)} ausgeht --- für negative Werthe von \(x\) aber durch den zweiten Ausdruck, der eine ganz andere Function ist als jener, dargestellt werden solle, liegt also eine Willkürlichkeit, die ebenso wenig zu rechtfertigen ist, wie wenn man z. B. \(\log x\) für positive Werthe von \(x\) auf die gewöhnliche Weise definiren, für negative aber \(\log x=\log(-x)\) annehmen wollte.\Fn{Mit Anwendung der in der Abhandlung „Zur Functionenlehre“ eingeführten Terminologie würde ich mich jetzt so ausdrücken: Die von \Sp{Bessel} definirte Facultät \(u^{y|x}\) ist keine \Sp{monogene} Function ihrer Argumente; die beiden Ausdrücke, von denen der eine sie für positive, der andere für negative Werthe von \(x\) darstellen soll, sind Zweige zweier verschiedenen analytischen Functionen. (Spätere Anmerkung.)} Auch wüsste ich nicht, nach welchem Princip man verfahren sollte, um die \Sp{Bessel}'sche Definition von \(u^{y|x}\) auf complexe \NFolio{WE86}{188}Werthe von \(x\) auszudehnen. Ein Übelstand ist es ferner, dass die obige Gleichung \Go{or-eq-736-c}{(c)} für \Sp{Bessel}'s Facultät nur gilt, wenn \(k\) eine positive Grösse ist, während doch die Ausdrücke auf beiden Seiten der Gleichung auch für negative Werthe von \(k\) bestimmte Werthe haben.

Abweichend von \Sp{Bessel} hat \Sp{Crelle}\Fn{Theorie der analytischen Facultäten, 1824. \NPar Mémoire sur la théorie des puissances, des fonctions angulaires et des facultés analytiques, 1831. (Ursprünglich im 7. Bande des \Sp{Crelle}'schen Journals erschienen.)} von den obigen Gleichungen \Go{or-eq-736-a}{(a)} bis \Go{or-eq-736-e}{(e)} die drei ersten als die Grundgleichungen hingestellt, aus denen sich die ganze Theorie der analytischen Facultäten ableiten lasse. Dies ist aber keineswegs der Fall; denn die genannten Gleichungen sind zwar, wie im Folgenden (\Go{or-B7-s1}{§ 1}) nachgewiesen wird, mit einander vereinbar, \Sp{reichen aber zur Bestimmung der Function \(f(u, x, y)\) gar nicht aus.}

Es sei nämlich \(f_1(u, x, y)\) irgend eine bestimmte, den in Rede stehenden Gleichungen genügende Function, so werden die Gleichungen \Go{or-eq-736-a}{(a)}, \Go{or-eq-736-c}{(c)} auch befriedigt, wenn man, unter \(\varphi(u)\) eine willkürlich anzunehmende Function von \(u\) verstehend,
\[f(u, x, y)=\frac{\varphi\left(\frac{u}{x}+y\right)}{\varphi\left(\frac{u}{x}\right)}f_1(u, x, y)\]
setzt. Damit nun \(f(u, x, y)\) auch der Gleichung \Go{or-eq-736-b}{(b)} genüge, braucht die Function \(\varphi(u)\) nur so angenommen werden, dass
\[\varphi\left(\frac{u}{x}+1\right)=\varphi\left(\frac{u}{x}\right)\]
oder für jeden Werth von \(u\)
\[\varphi(u+1)=\varphi(u)\]
ist; man kann also z. B. für \(\varphi(u)\) eine willkürliche Function von \(\cos(2u\pi)\) und \(\sin(2u\pi)\) nehmen.

\Sp{Es giebt hiernach unendlich viele Functionen \(f(u, x, y)\), welche den Gleichungen \Go{or-eq-736-a}{(a)}, \Go{or-eq-736-b}{(b)}, \Go{or-eq-736-c}{(c)} genügen.}

Wenn also \Sp{Crelle} aus diesen Gleichungen allein völlig bestimmte Darstellungen einer denselben genügenden Function \(f(u, x, y)\) abgeleitet hat, so sind dabei nothwendig Fehler von ihm begangen worden, die er nicht wahrgenommen hat. Die Quelle dieser Fehler findet sich in \Go{or-B7-s2}{§ 8}\Sic{198} der Abhandlung angegeben.

\NFolio{WE86}{189}Von den späteren Bearbeitungen der Facultätenlehre führe ich noch die von \Sp{Ohm}\Fn{\Sp{Crelle}'s Journal, B. 39.} und \Sp{Öttinger}\Fn{Ebend. B. 33, 35, 38, 44.} herrührenden an.

\Sp{Ohm} definirt die Facultät \(u^{y|x}\), auf reelle Werthe der Grössen \(u\), \(x\), \(y\) sich beschränkend, zunächst für (positive und negative) ganzzahlige Werthe von \(y\), und gelangt dann zu dem Ausdrucke
\[u^{y|x}=\operatorname{Lim.}\left[(nx)^{y}\frac{u^{n|x}}{(u+yx)^{n|x}}\right] \text{ für } \left\{\begin{aligned} n&=+\infty, \text{ wenn } x \text{ \Sp{positiv}}, \\ n&=-\infty, \text{ wenn } x \text{ \Sp{negativ} ist}. \end{aligned}\right.\]

Diese Definition von \(u^{y|x}\) stimmt vollkommen mit der \Sp{Bessel}'schen überein, so dass etwas Weiteres darüber zu bemerken unnöthig ist.

\Sp{Öttinger}'s Begründung der Facultäten-Theorie muss als eine ebenso verfehlte wie die \Sp{Kramp}'sche bezeichnet werden. Auch \Sp{Öttinger} hat es für überflüssig gehalten, genau zu definiren, was unter einer Facultät mit einem nicht ganzzahligen Exponenten zu verstehen sei, und kein Bedenken getragen, derselben alle diejenigen Eigenschaften beizulegen, die ihr zukommen, wenn der Exponent eine unbestimmte positive ganze Zahl ist. Das Auffallendste aber ist Folgendes. Es lässt sich eine Reihe von der Form
\[u^{y}\left(1+(y)_1\frac{x}{u}+(y)_2\frac{x^{2}}{u^{2}}+(y)_3\frac{x^{3}}{u^{3}}+\cdots\right),\]
wo \((y)_1\), \((y)_2\), \((y)_3\), \(\ldots\) ganze rationale Functionen von \(y\) sein sollen, wie schon \Sp{Kramp} ausgeführt hat, so bestimmen, dass dieselbe für jeden positiven ganzzahligen Werth von \(y\) gleich
\[\prod_{0}^{y-1}(u+\nu x)\]
ist. \Sp{Öttinger} hat nun diese Reihe für beliebige Werthe von \(y\) als Ausdruck der Facultät \(u^{y|x}\) betrachtet und häufig Anwendung davon gemacht, ohne zu ahnen, dass diese Reihe, wenn \(y\) keine positive\Sic{199} ganze Zahl ist, \Sp{niemals} convergirt (\Go{or-B7-s7}{§ 7} der Abhandlung), also jedes mit ihrer Hülfe erhaltene Ergebniss nothwendig, wenn nicht unrichtig, doch jedenfalls unsicher ist.

\NFolio{WE86}{190}Aus den vorstehenden Bemerkungen erhellt zur Genüge, dass die Theorie der analytischen Facultäten, so vielfach dieselbe auch schon behandelt worden ist, noch immer an wesentlichen Mängeln leidet. Diese darzulegen und zu beseitigen, ist der Zweck des vorliegenden Aufsatzes.\Fn{Der Leser wolle bemerken, dass die vorliegende Abhandlung bereits im Jahre 1854, und zwar auf den ausdrücklichen Wunsch \Sp{Crelle}'s, den\Sic{200} ich meine Bedenken gegen seine Theorie der Facultäten mitgetheilt hatte, geschrieben ist, nachdem ich einen Theil ihres Inhalts schon im Jahre 1843 (als Beilage zum Jahresbericht des Progymnasiums zu \Sp{Deutsch-Crone}) veröffentlicht hatte. Obwohl die Theorie der analytischen Facultäten in meinen Augen durchaus nicht die Wichtigkeit hat, die ihr in früherer Zeit viele Mathematiker beimassen, so habe ich doch die Abhandlung jetzt wieder abdrucken lassen, weil sie manches enthält, das auch gegenwärtig noch, wie ich glaube, angehenden Mathematikern von Nutzen sein kann. Wesentliche Veränderungen habe ich nicht vorgenommen; nur die Einleitung ist neu bearbeitet worden, weil es mir zweckmässig erschien, auf den Inhalt der kritisirten, heutzutage nicht Jedermann mehr zugänglichen Schriften etwas ausführlicher als ich es früher für nöthig gehalten, einzugehen.}

\Head{\SecKey{B7-s1}1.}
Ich beginne mit der allgemeinsten Bestimmung derjenigen von drei Veränderlichen \(u\), \(x\), \(y\) abhängigen Function \(f(u, x, y)\), welche den von \Sp{Crelle} aufgestellten Gleichungen
\[\EqKey{or-eq-753-1}f(u, x, y+k)=f(u, x, y)f(u+yx, x, k) \tag{1.}\]
\[\EqKey{or-eq-753-2}f(ku, kx, y)=k^{y}f(u, x, y) \tag{2.}\]
\[\EqKey{or-eq-753-3}f(u, x, 1)=u \tag{3.}\]
Genüge leistet.

Vertauscht man in der ersten Gleichung \(y\) und \(k\) mit einander, so erhält man
\[f(u, x, y+k)=f(u, x, k)f(u+kx, x, y),\]
und wenn man hierin \(u-kx\) für \(u\) setzt,
\[f(u, x, y)=\frac{f(u-kx, x, y+k)}{f(u-kx, x, k)};\]
woraus ferner, indem man \(u-kx=wx\), also \(k=\frac{u}{x}-w\) setzt,
\[f(u, x, y)=\frac{f\left(wx, x, \frac{u}{x}+y-w\right)}{f\left(wx, x, \frac{u}{x}-w\right)},\] \NFolio{WE86}{191}und sodann, mit Anwendung der \Sp{zweiten} Gleichung,
\[f(u, x, y)=x^{y}\frac{f\left(w, 1, \frac{u}{x}+y-w\right)}{f\left(w, 1, \frac{u}{x}-w\right)} \tag{4.}\]
folgt.

Legt man jetzt der willkürlichen Grösse \(w\) irgend einen bestimmten Werth bei, und setzt
\[f(w, 1, u-w)=F(u), \tag{5.}\]
so erhält man:
\[\EqKey{or-eq-755-6}f(u, x, y)=x^{y}.\frac{F\left(\frac{u}{x}+y\right)}{F\left(\frac{u}{x}\right)}. \tag{6.}\]

\Sp{Umgekehrt} erhellet, dass jede Function \(f(x, u\Sic{201}, y)\), die, bei \Sp{ganz willkürlicher} Annahme von \(F(u)\), durch diese Formel bestimmt wird, den beiden ersten der obigen Gleichungen Genüge thut. Denn es ergiebt sich aus \Go{or-eq-755-6}{(6)}:
\[\begin{aligned} f(u, x, y+k)&=x^{y+k}.\frac{F\left(\frac{u}{x}+y+k\right)}{F\left(\frac{u}{x}\right)} \\ &=x^{y}.\frac{F\left(\frac{u}{x}+y\right)}{F\left(\frac{u}{x}\right)}.x^{k}.\frac{F\left(\frac{u+yx}{x}+k\right)}{F\left(\frac{u+yx}{x}\right)} \\ &=f(u, x, y)f(u+yx, x, k), \end{aligned}\]
sowie ferner
\[f(ku, kx, y)=(kx)^{y}.\frac{F\left(\frac{u}{x}+y\right)}{F\left(\frac{u}{x}\right)}=k^{y}f(u, x, y).\]

\NFolio{WE86}{192}Damit nun auch die dritte Gleichung befriedigt werde, ist nöthig, dass
\[\begin{gathered} f(u, x, 1)=x.\frac{F\left(\frac{u}{x}+1\right)}{F\left(\frac{u}{x}\right)}=u \text{ oder } \\ F\left(\frac{u}{x}+1\right)=\frac{u}{x}.F\left(\frac{u}{x}\right) \end{gathered}\]
sei; woraus, wenn man \(ux\) statt \(u\) setzt, die Relation
\[\EqKey{or-eq-757-7}F(u+1)=uF(u) \tag{7.}\]
folgt. Man sieht sofort, dass \Sp{eine} Function, welche dieser Gleichung genügt, die \Sp{Legendre}'sche \(\Gamma(u)\) ist\Fn{\(\Gamma(u)\) ist gleichbedeutend mit der \Sp{Gauss}'ischen Function \(\Pi(u-1)\).}, und dass man, um den allgemeinsten Ausdruck von \(F(u)\) zu haben,
\[F(u)=\varphi(u)\Gamma(u)\]
setzen muss; wo unter \(\varphi(u)\) eine \Sp{periodische} Function zu verstehen ist, welche unverändert bleibt, wenn \(u\) in \(u+1\) übergeht. Ohne aber hinsichtlich der Theorie der \(\Gamma\)-Function irgend etwas vorauszusetzen, kann man folgendermassen fortfahren.

Aus \Go{or-eq-757-7}{(7)} folgt, wenn \(n\) eine \Sp{ganze positive} Zahl bedeutet:
\[F(u+n)=u(u+1)(u+2)\ldots(u+n-1)F(u),\]
und hieraus, wenn \(n-1\) statt \(n\), und \(1\) statt \(u\) gesetzt wird:
\[\begin{gathered} F(n)=1.2\ldots(n-1)F(1), \text{ also } \\ \frac{F(1)}{F(u)}=u\left(1+\frac{1}{1}u\right)\left(1+\frac{1}{2}u\right)\ldots\left(1+\frac{u}{n-1}\right)\cdot\frac{F(n)}{F(u+n)}. \end{gathered}\]

Nun ergiebt sich aber aus den Sätzen über die Convergenz der unendlichen Producte, die ich im Folgenden zusammenstellen werde, dass sich eine Function \(\psi(n)\) der positiven veränderlichen Zahl \(n\), falls \(n\) ohne Ende wächst, einer bestimmten endlichen Grenze nähert, wenn der \NFolio{WE86}{193}Werth von \(n^{2}\left(\frac{\psi(n)}{\psi(n-1)}-1\right)\) für \(n=\infty\) nicht unendlich gross wird. Setzt man nun
\[u(1+u)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)=\psi(n),\]
so ist
\[\frac{\psi(n)}{\psi(n-1)}=1+\frac{u}{n-1},\]
und man sieht, dass zwar nicht \(\psi(n)\), wohl aber \(n^{-u}\psi(n)\) für \(n=\infty\) einen bestimmten endlichen Werth annimmt, weil für hinlänglich grosse Werthe von \(n\)
\[\begin{aligned} \frac{n^{-u}\psi(n)}{(n-1)^{-u}\psi(n-1)}&=\left(1+\frac{u}{n}\Sic{202}\right)\left(1-\frac{1}{n}\right)^{u}=\left(1+\frac{u}{n}\Sic{203}\right)\left(1-\frac{u}{n}+\frac{u(u-1)}{1.2.n^{2}}-\cdots\right) \\ &=1-\frac{u(u+1)}{1.2.n^{2}}+\cdots \end{aligned}\]
ist, für \(n=\infty\) also
\[n^{2}\left(\frac{n^{-u}\psi(n)}{(n-1)^{-u}\psi(n-1)}-1\right)=-\frac{1}{2}u(u+1).\]
Da nun ferner
\[n^{-u}=\left(\frac{1}{2}\right)^{u}\left(\frac{2}{3}\right)^{u}\ldots\left(\frac{n-1}{n}\right)^{u}\]
ist, so hat man:
\[n^{-u}\psi(n)=u.\left(\frac{1}{2}\right)^{u}\left(1+\frac{u}{1}\right).\left(\frac{2}{3}\right)^{u}\left(1+\frac{u}{2}\right)\ldots\left(\frac{n-1}{n}\right)^{u}\left(1+\frac{u}{n-1}\right),\]
und es hat das unendliche Product
\[u.\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^{u}\left(1+\frac{u}{\alpha}\right)\right\}\]
einen endlichen, bestimmten Werth, welchen (reellen oder imaginären) Werth auch \(u\) haben möge. Ich möchte für dasselbe die Benennung „\Sp{Factorielle} von \(u\)“ und die Bezeichnung \(Fc(u)\) vorschlagen, indem \NFolio{WE86}{194}die Anwendung dieser Function in der Theorie der Facultäten dem Gebrauch der \(\Gamma\)-Function deshalb vorzuziehen sein dürfte, weil sie für keinen Werth von \(u\) eine Unterbrechung der Stetigkeit erleidet und überhaupt, gleich den einfachsten transcendenten Functionen \(e^{u}\), \(\sin u\), \(\cos u\) u. s. w. im Wesentlichen den Charakter einer rationalen \Sp{ganzen} Function besitzt, so dass sie z. B. auch nach ganzen positiven Potenzen von \(u\) in eine \Sp{beständig} convergirende Reihe entwickelt werden kann.

Nun ist
\[\frac{n^{-(u+1)}(u+1)\left(1+\frac{u+1}{1}\right)\left(1+\frac{u+1}{2}\right)\ldots\left(1+\frac{u+1}{n-1}\right)}{n^{-u}u\left(1+\frac{u}{1}\right)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)}=\frac{1}{u}\cdot\frac{u+n}{n},\]
mithin, wenn man \(n=+\infty\) setzt:
\[\frac{Fc(u+1)}{Fc(u)}=\frac{1}{u},\]
oder
\[Fc(u)=u.Fc(u+1). \tag{8.}\]
Verbindet man diese Gleichung mit der obigen \Go{or-eq-757-7}{(7)}, so erhält man
\[Fc(u).F(u)=Fc(u+1).F(u+1);\]
d. h. es ist \(Fc(u).F(u)\) eine Function von \(u\), die sich nicht ändert, wenn \(u+1\) statt \(u\) gesetzt wird. Bezeichnet man daher eine solche Function durch \(\varphi(u)\), so ergiebt sich
\[F(u)=\frac{\varphi(u)}{Fc(u)},\]
\Sp{und es wird daher der allgemeinste Ausdruck einer Function \(f(u, x, y)\), welche die Gleichungen \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-2}{(2)}, \Go{or-eq-753-3}{(3)} befriedigen soll, durch die Formel}
\[\EqKey{or-eq-760-9}f(u, x, y)=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\cdot\frac{\varphi\left(\frac{u}{x}+y\right)}{\varphi\left(\frac{u}{x}\right)} \tag{9.}\] \NFolio{WE86}{195}gegeben, wo
\[\EqKey{or-eq-760-10}Fc(u)=u.\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^{u}\left(1+\frac{u}{\alpha}\right)\right\} \tag{10.}\]
\Sp{ist, und \(\varphi(u)\) eine beliebige Function von \(u\) bedeutet, für welche die Relation}
\[\varphi(u+1)=\varphi(u) \tag{11.}\]
\Sp{gilt. Wenn \(y\) eine ganze Zahl ist, so fällt \(\varphi\) aus dem Ausdrucke von \(f(u, x, y)\) weg.}

\Head{\SecKey{B7-s2}2.}
Nach dem Vorstehenden ist es zur vollständigen Definition von \(f(u, x, y)\) nothwendig, den obigen drei Grundgleichungen noch \Sp{eine neue Bedingung hinzuzufügen}, durch welche die Function \(\varphi(u)\) bestimmt wird. Ehe ich aber dieselbe aufsuche, muss ich auf eine, allen Functionen, welche den Gleichungen \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-2}{(2)}, \Go{or-eq-753-3}{(3)} genügen, gemeinsame Eigenthümlichkeit aufmerksam machen, \Sp{aus deren Nichtbeachtung in mehreren der bisherigen Darstellungen der Facultätenlehre erhebliche Irrthümer hervorgegangen sind.}

Man hat zur Bestimmung von \(f(u, x, y)\) unter anderen folgenden Weg eingeschlagen. Es ist (gemäss \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-3}{(2\Sic{204})})
\[\begin{aligned} f(u, x, y+1)&=f(u, x, y)f(u+yx, x, 1)=(u+yx).f(u, x, y) \\ f(u, x, y+1)&=f(u, x, 1)f(u+x, x, y)=u.f(u+x, x, y) \end{aligned}\]
und daher
\[f(u, x, y)=\frac{u}{u+yx}\cdot f(u+x, x, y); \tag{12.}\]
woraus man, indem man \(u+x\), \(u+2x\), \(u+3x\), u. s. w. statt \(u\) setzt, weiter
\[\EqKey{or-eq-763-13}f(u, x, y)=\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{(u+yx)(u+yx+x)\ldots(u+yx+(n-1)x)}\cdot f(u+nx, x, y) \tag{13.}\]
folgert, wo \(n\) eine \Sp{ganze positive} Zahl bedeutet. Setzt man ferner in dieser Formel \(u-nx\) statt \(u\), so erhält man
\[\EqKey{or-eq-763-14}f(u, x, y)=\frac{(u+yx-x)(u+yx-2x)\ldots(u+yx-nx)}{(u-x)(u-2x)\ldots(u-nx)}\cdot f(u-nx, x, y). \tag{14.}\] \NFolio{WE86}{196}Nun ist aber
\[\EqKey{or-eq-763-15}Fc(u)=\operatorname*{Lim.}_{n=\infty}\left\{n^{-u}\cdot\frac{u(u+1)(u+2)\ldots(u+n-1)}{1.2\ldots(n-1)}\right\}, \tag{15.}\]
also, wenn unter \(w\) eine beliebig anzunehmende Grösse verstanden wird,
\[\EqKey{or-eq-763-16}\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{w}{x}\right)}=\operatorname*{Lim.}_{n=\infty}\left\{n^{-\frac{u}{x}+\frac{w}{x}}\cdot\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{w(w+x)(w+2x)\ldots(w+(n-1)x)}\right\}, \tag{16.}\]
woraus, wenn man \(w-x\) statt \(u\), \(u-x\) statt \(w\), \(-x\) statt \(x\) setzt,
\[\EqKey{or-eq-763-17}\frac{Fc\left(1-\frac{w}{x}\right)}{Fc\left(1-\frac{u}{x}\right)}=\operatorname*{Lim.}_{n=\infty}\left\{n^{-\frac{w}{x}+\frac{u}{x}}\Sic{205}\cdot\frac{(w-x)(w-2x)\ldots(w-nx)}{(u-x)(u-2x)\ldots(u-nx)}\right\} \tag{17.}\]
folgt. Hiernach geben die Gleichungen \Go{or-eq-763-13}{(13)}, \Go{or-eq-763-14}{(14)}, \Go{or-eq-763-16}{(16)}, \Go{or-eq-763-17}{(17)}, wenn man \(w=u+yx\) setzt,
\[f(u, x, y)=\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\cdot\operatorname*{Lim.}_{n=\infty}\left\{n^{-y}.f(u+nx, x, y)\right\} \tag{18.}\]
und
\[f(u, x, y)=\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)}\cdot\operatorname*{Lim.}_{n=\infty}\left\{n^{-y}.f(u-nx, x, y)\right\}. \tag{19.}\]

Bis hierher sind nur die Gleichungen \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-3}{(3)} angewandt. Mit Hülfe der \Sp{zweiten} ergiebt sich ferner, da
\[\begin{aligned} f(u+nx, x, y)&=(u+nx)^{y}.f\left(1, \frac{x}{u+nx}, y\right) \\ f(u-nx, x, y)&=(u-nx)^{y}.f\left(1, \frac{x}{u-nx}, y\right), \end{aligned}\]
und
\[\begin{aligned} \operatorname*{Lim.}_{n=\infty}\left\{n^{-y}(u+nx)^{y}\right\}&=x^{y}.\operatorname*{Lim.}_{n=\infty}\left(1+\frac{u}{nx}\right)^{y}=x^{y}, \\ \operatorname*{Lim.}_{n=\infty}\left\{n^{-y}(u-nx)^{y}\right\}&=(-x)^{y}.\operatorname*{Lim.}_{n=\infty}\left(1-\frac{u}{nx}\right)^{y}=(-x)^{y} \end{aligned}\] \NFolio{WE86}{197}ist:
\[\EqKey{or-eq-764-20}f(u, x, y)=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\cdot\operatorname*{Lim.}_{n=\infty} f\left(1, \frac{x}{u+nx}, y\right), \tag{20.}\]
und
\[\EqKey{or-eq-764-21}f(u, x, y)=(-x)^{y}\cdot\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)}\cdot\operatorname*{Lim.}_{n=\infty} f\left(1, \frac{x}{u-nx}, y\right). \tag{21.}\]
Setzt man \(x=0\), so können die Gleichungen \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-2}{(2)}, \Go{or-eq-753-3}{(3)}, die dann in
\[\begin{gathered} f(u, 0, y+k)=f(u, 0, y)f(u, 0, k) \\ f(ku, 0, y)=k^{y}.f(u, 0, y) \\ f(u, 0, 1)=u \end{gathered}\]
übergehen, nicht anders befriedigt werden, als wenn man
\[f(u, 0, y)=u^{y}\]
annimmt. Könnte man hieraus folgern, dass \(f(u, x, y)\), wenn \(x\) seinem numerischen Werthe nach beständig abnimmt, sich unbedingt der Grenze \(u^{y}\) nähern müsse, so würde die Gleichung \Go{or-eq-764-20}{(20)}
\[f(u, x, y)=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)} \tag{22.}\]
geben; was mit dem vorhin Bewiesenen, dass \(f(u, x, y)\) durch die Gleichungen \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-2}{(2)}, \Go{or-eq-753-3}{(3)} allein \Sp{nicht} bestimmt sei, im Widerspruch steht. Aber noch mehr. Die Gleichung \Go{or-eq-764-21}{(21)} würde, unter derselben Voraussetzung,
\[f(u, x, y)=(-x)^{y}\cdot\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)} \tag{23.}\]
geben, und es müsste
\[(-x)^{y}\cdot\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)}=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}.\]
\NFolio{WE86}{198}\[\frac{Fc\left(\frac{u}{x}+y\right).Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right).Fc\left(\frac{u}{x}\right)}=(-1)^{y},\]
sein; was ein offenbar falsches Resultat ist, wie schon daraus erhellt, dass für \(u=x\) der Ausdruck links die Form \(\frac{1}{0}\) annimmt, sobald \(y\) eine\Sic{206} ganze Zahl ist.

Da die Gleichungen \Go{or-eq-764-20}{(20)}, \Go{or-eq-764-21}{(21)} strenge Folgerungen aus den Gleichungen \Go{or-eq-753-1}{(1)}, \Go{or-eq-753-2}{(2)}, \Go{or-eq-753-3}{(3)} sind, und dieselben wirklich befriedigt werden, wenn man für \(f(u, x, y)\) irgend eine der durch die Formel \Go{or-eq-760-9}{(9)} gegebenen Functionen annimmt: so kann der hervorgetretene Widerspruch nur in der Voraussetzung seinen Grund haben, dass sich \(f(1, x, y)\), wenn der numerische Werth von \(x\) unendlich klein wird, unbedingt der Grenze \(1\) nähere. Diese Annahme ist also unstatthaft.

Dies lässt sich aber auch direct folgendermassen nachweisen.

Setzt man, unter \(w\) eine positive reelle Grösse verstehend, in der Formel \Go{or-eq-760-9}{(9)} \(wx\) statt \(u\), und wendet die Relation \Go{or-eq-753-2}{(2)} an, so erhält man:
\[\EqKey{or-eq-767-24}f\left(1, \frac{1}{w}, y\right)=1^{y}\cdot\frac{Fc(w)}{w^{y}.Fc(w+y)}\cdot\frac{\varphi(w+y)}{\varphi(w)}. \tag{24.}\]
Setzt man aber \(-x\) statt \(x\) und darauf \(wx\) statt \(u\), so ergiebt sich:
\[f\left(1, -\frac{1}{w}, y\right)=(-1)^{y}\cdot\frac{Fc(-w)}{w^{y}.Fc(-w+y)}\cdot\frac{\varphi(-w+y)}{\varphi(-w)}.\]
In Folge der Formel \Go{or-eq-760-10}{(10)} ist aber
\[Fc(u).Fc(-u)=-u.u\prod_{\alpha=1}^{\alpha=+\infty}\left(1-\frac{u^{2}}{\alpha^{2}}\right)=-u\frac{\sin(u\pi)}{\pi},\]
oder, weil \(Fc(u)=u.Fc(u+1)\) ist:
\[Fc(-u)=-\frac{\sin(u\pi)}{\pi Fc(1+u)}; \tag{25.}\]
daher ist
\[f\left(1, -\frac{1}{w}, y\right)=(-1)^{y}\cdot\frac{Fc(1+w-y)}{w^{y}Fc(1+w)}\cdot\frac{\sin(w\pi)}{\sin(w-y)\pi}\cdot\frac{\varphi(-w+y)}{\varphi(-w)}, \tag{26.}\] \NFolio{WE86}{199}oder, wenn man
\[(-1)^{u}\frac{\sin(u\pi)}{\varphi(-u)}=\psi(u)\]
setzt, wo dann \(\psi(u)\), eben wie \(\varphi(u)\), die Eigenschaft hat, dass
\[\psi(u+1)=\psi(u)\]
ist:
\[\EqKey{or-eq-767-27}f\left(1, -\frac{1}{w}, y\right)=1^{y}\cdot\frac{Fc(1+w-y)}{w^{y}Fc(1+w)}\cdot\frac{\psi(w)}{\psi(w-y)}. \tag{27.}\]

Nun hat man ferner:
\[Fc(u)=u(u+1)(u+2)\ldots(u+n-1).Fc(u+n), \tag{28.}\]
\[Fc(1)=1.2.3\ldots(n-1).Fc(n),\]
wenn \(n\) eine \Sp{ganze positive} Zahl bedeutet. Nach \Go{or-eq-760-10}{(10)} ist \(Fc(1)=1\), also
\[\frac{Fc(n)}{nFc(u+n)}\Sic{207}\cdot Fc(u)=n^{-u}\cdot\frac{u(u+1)\ldots(u+n-1)}{1.2\ldots(n-1)};\]
woraus, mit Berücksichtigung von \Go{or-eq-763-15}{(15)}
\[\EqKey{or-eq-768-29}\operatorname*{Lim.}_{n=\infty}\left\{\frac{Fc(n)}{n^{u}Fc(n+u)}\right\}=1 \tag{29.}\]
folgt.

Es sei nun \(n\) die grösste in \(w\) enthaltene ganze Zahl, und \(w=n+w'\), so hat man:
\[\frac{Fc(w)}{w^{u}Fc(w+u)}=\left(\frac{Fc(n)}{n^{u+w'}Fc(n+w'+u)}:\frac{Fc(n)}{n^{w'}Fc(w'+n)}\right)\cdot\left(\frac{w'+n}{n}\right)^{-u},\]
mithin nach \Go{or-eq-768-29}{(29)}
\[\EqKey{or-eq-769-30}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{Fc(w)}{w^{u}Fc(w+u)}\right\}=1. \tag{30.}\] \NFolio{WE86}{200}Eben so ist, weil
\[\frac{Fc(1+w-u)}{w^{u}Fc(1+w)}=\left(1:\frac{Fc(1+w)}{(1+w)^{-u}.Fc(1+w-u)}\right)\cdot\left(\frac{1+w}{w}\right)^{u} \text{ ist},\]
\[\EqKey{or-eq-769-31}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{Fc(1+w-u)}{w^{u}Fc(1+w)}\right\}=1, \tag{31.}\]
folglich, gemäss \Go{or-eq-767-24}{(24)}, \Go{or-eq-769-30}{(30)} und \Go{or-eq-767-27}{(27)}, \Go{or-eq-769-31}{(31)}:
\[\left\{\begin{aligned} \operatorname*{Lim.}_{w=+\infty} f\left(1, \frac{1}{w}, y\right)&=1^{y}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{\varphi(w+y)}{\varphi(w)}\right\}, \\ \operatorname*{Lim.}_{w=+\infty} f\left(1, -\frac{1}{w}, y\right)&=1^{y}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{\psi(w)}{\psi(w-y)}\right\}, \end{aligned}\right. \tag{32.}\]

Es sind aber \(\frac{\varphi(w+y)}{\varphi(w)}\) und \(\frac{\psi(w)}{\psi(w-y)}\) beides \Sp{periodische} Functionen von \(w\), und können als solche, wenn \(w\) ohne Ende zunimmt, keiner bestimmten Grenze sich nähern, wenn sie sich nicht etwa auf \Sp{Constanten} reduciren. Soll dies für jeden Werth von \(y\) geschehen, so müssen \(\varphi(u)\) und \(\psi(u)\) selber von \(u\) unabhängig sein. Das ist aber, weil
\[\psi(u)=(-1)^{u}\frac{\mathit{sin}(u\pi)}{\varphi(-u)}\]
ist, für beide gleichzeitig nicht möglich. Mithin können sich die Functionen
\[f(1, +x, y) \text{ und } f(1, -x, y),\]
wenn \(x\) unendlich klein wird, in keinem Falle \Sp{beide} einer bestimmten Grenze nähern.

\Head{\SecKey{B7-s3}3.}
Aus dem Vorhergehenden ist zugleich zu ersehen, dass man eine Bestimmung der Function, wie sie zur vollständigen Definition von \(f(u, x, y)\) noch nöthig ist, erhält, wenn man festsetzt, es solle sich \(f(1, x, y)\), entweder für einen \Sp{positiven}, oder für einen \Sp{negativen} Werth von \(x\), wenn derselbe ohne Ende abnimmt, der Grenze \(1^{y}\) nähern. \Sp{Eine} dieser Annahmen ist nothwendig, wenn die Analogie der Facultäten mit den Potenzen so viel als möglich behauptet werden soll.

\NFolio{WE86}{201}Bei der \Sp{ersten} Annahme muss sich \(\varphi(u)\) auf eine Constante reduciren; und wenn man die Function, in welche alsdann \(f(u, x, y)\) übergeht, mit \Sp{Crelle} durch \((u, +x)^{y}\) bezeichnet, so hat man:
\[\EqKey{or-eq-773-33}(u, +x)^{y}=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}. \tag{33.}\]

Hiernach bedeutet \((u, +x)^{y}\) eine Function von \(u\), \(x\), \(y\), welche den Gleichungen
\[\EqKey{or-eq-774-34}\begin{aligned} (u, +x)^{y+k}&=(u, +x)^{y}(u+yx, +x)^{k} \\ (ku, +kx)^{y}&=k^{y}(u, +x)^{y} \\ (u, +x)^{1}&=u \end{aligned} \tag{34.}\]
genügt, und zugleich die Eigenschaft hat, dass sich \((1, +x)^{y}\) der Grenze \(1^{y}\) nähert, wenn \(x\), stets positiv bleibend, ohne Ende abnimmt.

Bei der \Sp{zweiten} Annahme muss \(\psi(u)=(-1)^{n}\Sic{208}\frac{\sin(u\pi)}{\varphi(-u)}\) eine Constante sein. Dann hat man:
\[f(u, -x, y)=(-x)^{y}\cdot\frac{Fc\left(-\frac{u}{x}\right)}{Fc\left(-\frac{u}{x}+y\right)}\cdot\frac{\varphi\left(-\frac{u}{x}+y\right)}{\varphi\left(-\frac{u}{x}\right)}=x^{y}\cdot\frac{Fc\left(1+\frac{u}{x}-y\right)}{Fc\left(1+\frac{u}{x}\right)}.\]
Diesen besondern Ausdruck für \(f(u, -x, y)\) will ich durch
\[(u, -x)^{y}\]
bezeichnen; wobei \Sp{wohl} zu beachten ist, dass man in den Ausdrücken \((u, +x)^{y}\), \((u, -x)^{y}\) die Zeichen \((+)\) und \((-)\) vor \(x\) nicht als zu \(x\) gehörige \Sp{Vorzeichen} betrachten darf, so dass also \((u, -x)^{y}\) keineswegs die Function bedeutet, in welche \((u, +x)^{y}\) übergeht, wenn \(x\) in \(-x\) verwandelt wird, welche vielmehr durch
\[(u, +(-x))^{y}\]
zu bezeichnen wäre. Es soll vielmehr, ganz in dem Sinne des Urhebers dieser Bezeichnungsweise, durch das \((+)\) oder das \((-)\) vor dem \(x\), nur angedeutet werden, dass \(x\) mit \(u\) in eine gewisse Verbindung trete, die \NFolio{WE86}{202}in dem einfachsten Falle, wo \(y\) eine ganze positive Zahl und
\[(u, +x)^{y}=u(u+x)(u+2x)\ldots(u+(y-1)x)\]
und
\[(u, -x)^{y}=u(u-x)(u-2x)\ldots(u-(y-1)x)\]
ist, in der That bei dem ersten Ausdrucke durch \Sp{Addition}, so wie bei dem andern durch \Sp{Subtraction} vermittelt wird.

Es ist also
\[\EqKey{or-eq-776-35}(u, -x)^{y}=x^{y}\cdot\frac{Fc\left(1+\frac{u}{x}-y\right)}{Fc\left(1+\frac{u}{x}\right)}, \tag{35.}\]
und es gelten für \((u, -x)^{y}\) die Grundgleichungen
\[\EqKey{or-eq-776-36}\begin{aligned} (u, -x)^{y+k}&=(u, -x)^{y}(u-yx, -x)^{k}, \\ (ku, -kx)^{y}&=k^{y}(u, -x)^{y}, \\ (u, -x)^{1}&=u, \end{aligned} \tag{36.}\]
zu denen noch die Bestimmung tritt, dass sich \((1, -x)^{y}\) der Grenze \(1^{y}\) nähert, wenn \(x\), stets positiv bleibend, ohne Ende abnimmt.

Hierdurch sind nun \Sp{zwei} Arten von Facultäten auf völlig bestimmte Weise definirt, indem für beide analytische Ausdrücke gefunden sind, die für alle Werthe von \(u\), \(x\), \(y\) ihre Gültigkeit behalten. Es scheint zweckmässig, \Sp{beide} Formen
\[(u, +x)^{y} \text{ und } (u, -x)^{y}\]
beizubehalten, indem man, wenn die Differenz \(x\) \Sp{positiv} ist, vorzugsweise die \Sp{erstere}, im entgegengesetzten Falle aber lieber die \Sp{andere} anwendet. Sie hängen übrigens, wie aus \Go{or-eq-773-33}{(33)}, \Go{or-eq-776-35}{(35)} ersichtlich, sehr einfach zusammen, indem
\[(u, -x)^{y}=(u-(y-1)x, +x)^{y} \tag{37.}\]
und
\[(u, +x)^{y}=(u+(y-1)x, -x)^{y} \tag{38.}\] \NFolio{WE86}{203}ist. Man hat ferner
\[\begin{aligned} (u, +(-x))^{y}&=(-x)^{y}\cdot\frac{Fc\left(-\frac{u}{x}\right)}{Fc\left(-\frac{u}{x}+y\right)} \\ &=(-x)^{y}\cdot\frac{Fc\left(1+\frac{u}{x}-y\right)}{Fc\left(1+\frac{u}{x}\right)}\cdot\frac{\sin\left(\frac{u}{x}\right)\pi}{\sin\left(\frac{u}{x}-y\right)\pi}, \end{aligned}\]
also
\[(u, +(-x))^{y}=(-1)^{y}\cdot\frac{\sin\left(\frac{u}{x}\right)\pi}{\sin\left(\frac{u}{x}-y\right)\pi}\cdot(u, -x)^{y}; \tag{39.}\]
woraus man sieht, dass \((u, +(-x))^{y}\) nur dann mit \((u, -x)^{y}\) gleichbedeutend ist, wenn \(y\) eine \Sp{ganze} Zahl ist.

\Sp{Anm.} Wenn man die in der Einleitung angegebene, von \Sp{Bessel} und \Sp{Ohm} aufgestellte Formel für die von ihnen durch \(u^{y|x}\) bezeichnete Function entwickelt, so erhält man
\[\begin{aligned} u^{y|x}&=(u, +x)^{y}, \\ u^{y|-x}&=(u, -x)^{y}, \end{aligned}\]
wenn in beiden Fällen \(x\) \Sp{positiv} ist. Hiernach kann, wie schon bemerkt, \(u^{y|x}\) nicht für alle Werthe von \(x\) durch einen einzigen analytischen Ausdruck dargestellt werden --- abgesehen davon, dass die Definition von \(u^{y|x}\) nur für \Sp{reelle} Werthe von \(x\) gegeben ist. Ferner ist es zwar dadurch, dass für positive und negative Werthe von \(x\) verschiedene Definitionen gegeben werden, erreicht, dass für positive Werthe von \(u\) allerdings die Gleichung
\[\operatorname*{Lim.}_{x=0} n^{y|x}\Sic{209}=n^{y}\Sic{210}\]
besteht, sowohl wenn \(x\) \Sp{positiv}, als wenn \(x\) \Sp{negativ} ist; es gilt aber diese Gleichung nicht mehr für negative Werthe von \(u\), also auch nicht allgemein.

\NFolio{WE86}{204}\Head{\SecKey{B7-s4}4.}
Die bisherigen Erörterungen haben nun zwar zu einer unzweideutigen Definition von
\[(u, +x)^{y} \text{ und } (u, -x)^{y}\]
geführt; es sind dazu aber \Sp{vier} Bestimmungen für jede dieser Functionen nöthig gewesen. Dies ist, wie schon aus den im Vorhergehenden ausgeführten Entwickelungen ohne Mühe nachgewiesen werden könnte, \Sp{mehr}, als nöthig.

Ich werde daher jetzt zeigen, wie man, ausgehend von einer \Sp{ganz allgemeinen} Definition von
\[(u, +x)^{y} \text{ und } (u, -x)^{y}\]
die für jede dieser Functionen nur \Sp{zwei} Bestimmungen giebt, auf völlig systematischem Wege zu den Darstellungen derselben durch die Formeln \Go{or-eq-773-33}{(33)}, \Go{or-eq-776-35}{(35)} gelangt; wodurch zugleich die Grundgleichungen \Go{or-eq-774-34}{(34)}, \Go{or-eq-776-36}{(36)} gegeben werden.

So wie sich aus dem Begriffe eines \Sp{Products von gleichen Factoren} der allgemeine Begriff der \Sp{Potenz} entwickelt hat, so bildet für die Facultätenlehre die Betrachtung eines \Sp{Products äquidifferenter Factoren} den Ausgangspunkt. Nachdem nun, wenn \(y\) eine \Sp{ganze positive} Zahl bedeutet, das Product
\[u(u+x)(u+2x)\ldots(u+(y-1)x)\]
durch \((n\Sic{211}, +x)^{y}\) bezeichnet worden ist, findet man, auch ohne dass die Eigenschaften eines solchen Products weiter untersucht werden, indem
\[(u+x, +x)^{y}=\frac{u+yx}{u}\cdot(u, +x)^{y}\]
ist, die Differenzen-Gleichung
\[\frac{\Delta(u, +x)^{y}}{(u, +x)^{y}}=\frac{y\Delta u}{u}, \tag{40.}\]
wenn sich das Zeichen \(\Delta\) auf \(u\) bezieht, und \(\Delta u=x\) angenommen wird. \NFolio{WE86}{205}Gleich wie nun die Betrachtung der \Sp{Differential-Gleichung}
\[\frac{df(u)}{f(u)}=\frac{y\,du}{u}\]
zu der Potenz \(u^{y}\) mit willkürlichem Exponenten führt, so kann man sich die Bestimmung einer Function von \(u\) zur Aufgabe stellen, welche der \Sp{Differenzen-Gleichung}
\[\EqKey{or-eq-782-41}\frac{\Delta f(u)}{f(u)}=\frac{y\Delta u}{u} \tag{41.}\]
bei einem beliebigen Werthe von \(y\) genügen soll.

Aus der vorstehenden Gleichung folgt, wenn \(\Delta u=x\) gesetzt wird:
\[\begin{aligned} f(u+x)-f(u)&=\frac{yx}{u}f(u), \\ f(u+x)&=\frac{u+yx}{u}f(u), \\ f(u)&=\frac{u}{u+yx}f(u+x); \end{aligned}\]
woraus, wenn \(n\) eine \Sp{ganze positive} Zahl bedeutet, weiter
\[f(u)=\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{(u+yx)(u+yx+x)\ldots(u+(y+n-1)x)}\cdot f(u+nx),\]
oder
\[\EqKey{or-eq-783-42}f(u)=\frac{(u, +x)^{n}}{(u+yx, +x)^{n}}\cdot f(u+nx) \tag{42.}\]
folgt. Wenn \(y\) eine \Sp{ganze} Zahl ist, so kann man, wie gezeigt, \(f(u)=(u, +x)^{y}\) setzen. Dann hat man:
\[(u+nx, +x)^{y}=(u+nx)^{y}.\left(1+\frac{x}{u+nx}\right)\left(1+\frac{2x}{u+nx}\right)\ldots\left(1+\frac{(y-1)x}{u+nx}\right),\]
also
\[\operatorname*{Lim.}_{n=\infty}\frac{(u+nx, +x)^{y}}{(u+nx)^{y}}=1.\] \NFolio{WE86}{206}Dieser Umstand führt darauf, in der Gleichung \Go{or-eq-783-42}{(42)} \(n=\infty\) zu setzen und sie so zu schreiben:
\[\EqKey{or-eq-783-43}f(u)=\operatorname*{Lim.}_{n=\infty}\left\{(u+nx)^{y}\cdot\frac{(u, +x)^{n}}{(u+yx, +x)^{n}}\right\}\cdot\operatorname*{Lim.}_{n=\infty}\frac{f(u+nx)}{(u+nx)^{y}}. \tag{43.}\]
Es ist daher vor allen Dingen nöthig, genauer zu untersuchen, was aus dem Ausdrucke
\[(u+nx)^{y}\cdot\frac{(u, +x)^{n}}{(u+yx, +x)^{n}}\]
wird, wenn die positive ganze Zahl \(n\) ohne Ende wächst.

Zu dem Ende schalte ich hier zunächst einige allgemeine Sätze über die \Sp{Convergenz der unendlichen Producte} ein. Dieselben sind zwar, so wie die damit verbundenen Sätze über die Convergenz einer bestimmten Gattung von unendlichen Reihen, zum grossen Theile bekannt. Ich glaube aber, wenn ich gleichwohl ausführlicher darauf eingehe, nicht nur wegen der ganz elementaren Herleitung derselben, die einiges Eigenthümliche haben dürfte, sondern vorzüglich deswegen auf Entschuldigung rechnen zu dürfen, weil ich überall bei den vorkommenden Grössen die Untersuchung nicht auf \Sp{reelle} Werthe derselben einschränken, sondern auch auf \Sp{complexe} (imaginäre) Werthe ausdehnen werde.

\Head{\SecKey{B7-s5}\HeadMark{B7-h785}{5. Einige Sätze über die Convergenz und Divergenz unendlicher Producte}5.\NL Einige Sätze über die Convergenz und Divergenz unendlicher Producte.}
\LineKey{or-eq-786-I}(I.) Wenn die Glieder einer unendlichen Reihe
\[u_0, u_1, u_2, \ldots \infty\]
sämmtlich reell, positiv und kleiner als Eins sind, und zugleich diese Reihe eine endliche Summe hat, so \Sp{convergiren} die Producte
\[\begin{aligned} P_n&=(1-u_0)(1-u_1)(1-u_2)\ldots(1-u_n) \\ Q_n&=(1+u_0)(1+u_1)(1+u_2)\ldots(1+u_n), \end{aligned}\]
wenn \(n\) ohne Ende wächst, beide gegen eine bestimmte, positive Grenze; und zwar das erste beständig \Sp{abnehmend}, das andere beständig \Sp{zunehmend}.

\NFolio{WE86}{207}Es ist klar, dass \(P_n\), \(Q_n\) beständig \Sp{positiv} sind, und dass die erste Grösse beständig \Sp{abnimmt}, die andere aber \Sp{zunimmt}, wenn \(n\) beständig wächst. Es ist daher zum Beweise des aufgestellten Satzes nur nöthig, zu zeigen, dass \(P_n\) stets grösser, und \(Q_n\) stets kleiner bleibt, als eine gewisse positive Grösse.

Es ist, wenn \(a\), \(b\), \(c\), \(d\ldots\) reelle und positive Grössen sind,
\[\begin{gathered} (1+a)(1+b)=1+a+b+ab>1+a+b \\ (1+a)\Sic{212}1+b)(1+c)>(1+a+b)(1+c)>1+a+b+c \\ (1+a)(1+b)(1+c)(1+d)>(1+a+b+c)(1+d)>1+a+b+c+d \end{gathered}\]
u. s. w. Dieselben Ungleichheiten bestehen auch, wenn \(a\), \(b\), \(c\), \(d\ldots\) sämmtlich negative Grössen, ihrem absoluten Betrage nach aber kleiner als \(1\) sind.

Ferner kann man, wenn \(E\) irgend einen echten positiven Bruch bedeutet, \(m\) so gross annehmen, dass die Summe
\[u_{m+1}+u_{m+2}+\cdots+u_{m+r}\]
für jeden Werth von \(r\) kleiner als \(E\) ist. Dies vorausgesetzt, werde \(n=m+r\) gesetzt, wo auch \(m\), \(r\) ganze positive Zahlen bedeuten sollen; so ist
\[\begin{aligned} \frac{P_{m+r}}{P_m}&=(1-u_{m+1})(1-u_{m+2})\ldots(1-u_{m+r}) \\ &>1-u_{m+1}-u_{m+2}-\cdots-u_{m+r}>1-E, \end{aligned}\]
also
\[P_n>P_m(1-E), \text{ wenn } n>m;\]
was gezeigt werden sollte.

Ferner ist
\[\frac{1}{Q_n}=\left(1-\frac{u_0}{1+u_0}\right)\left(1-\frac{u_1}{1+u_1}\right)\ldots\left(1-\frac{u_n}{1+u_n}\right),\]
und da nun, wenn \(n>m\), \(E\) auch grösser als
\[\frac{u_{m+1}}{1+u_{m+1}}+\cdots+\frac{u_n}{1+u_n}\] \NFolio{WE86}{208}ist, so hat man:
\[\begin{aligned} \frac{1}{Q_n} &> \left(1-\frac{u_0}{1+u_0}\right)\ldots\left(1-\frac{u_m}{1+u_m}\right)(1-E) \\ \frac{1}{Q_n} &> \frac{1}{Q_m}(1-E), \\ Q_n &< \frac{Q_m}{1-E},\text{ wenn }n>m. \end{aligned}\]

\LineKey{or-eq-791-II}(II.) Wenn dagegen die Reihe
\[u_0, u_1, u_2, \ldots\]
keine endliche Summe hat, so wird, wenn \(n\) ohne Ende zunimmt, indem\Sic{213} \(P_n\), beständig positiv bleibend und abnehmend, sich der Grenze Null nähert\Sic{214}, während \(Q_n\) über jede Grenze hinaus wächst.

Es ist nämlich
\[Q_n>1+u_0+u_1+\cdots+u_n,\]
und die Summe \(u_0+u_1+\cdots+u_n\) wächst mit \(n\) über jede Grenze hinaus. Ferner ist
\[\frac{1}{P_n}=\left(1+\frac{u_0}{1-u_0}\right)\left(1+\frac{u_1}{1-u_1}\right)\ldots\left(1+\frac{u_n}{1-u_n}\right),\]
und die Reihe \(\frac{u_0}{1-u_0}\), \(\frac{u_1}{1-u_1}\), u. s. w. hat ebenfalls keine endliche Summe. Es nimmt mithin \(\frac{1}{P_n}\), gleichzeitig mit \(n\), ohne Ende zu; und zwar über jede Grenze hinaus; woraus folgt, dass \(P_n\), beständig abnehmend, sich der Grenze Null nähern muss.

\Sp{Zusatz.} Setzt man
\[P_n=\left(1-\frac{1}{2}\right)\left(1-\frac{1}{3}\right)\ldots\left(1-\frac{1}{n}\right),\]
so ist
\[P_n=\frac{1.2\ldots(n-1)}{2.3\ldots n}=\frac{1}{n},\] \NFolio{WE86}{209}also \(P_n=0\), für \(n=\infty\). Daraus geht hervor, dass die unendliche Reihe
\[\frac{1}{2}, \frac{1}{3}, \frac{1}{4}, \ldots \frac{1}{n}, \ldots\]
keine endliche Summe haben kann. Wird dagegen
\[P_n=\left(1-\frac{1}{2^2}\right)\left(1-\frac{1}{3^2}\right)\ldots\left(1-\frac{1}{n^2}\right)\]
gesetzt, so ist
\[\begin{aligned} P_n&=\frac{1.3}{2.2}\cdot\frac{2.4}{3.3}\cdots\frac{(n-1)(n+1)}{n.n} \\ &=\frac{1.2\ldots(n-1)}{2.3\ldots n}\cdot\frac{3.4\ldots(n+1)}{2.3\ldots n}=\frac{n+1}{2n}, \end{aligned}\]
also \(P_n=\frac{1}{2}\) für \(n=\infty\). Mithin wird die unendliche Reihe
\[\frac{1}{4}, \frac{1}{9}, \ldots \frac{1}{n^2}, \ldots\]
eine endliche Summe haben.

(III.) Wenn die Glieder der Reihe
\[u_0, u_1, u_2, \ldots\]
sämmtlich \Sp{reell} sind, und von einem bestimmten Gliede an beständig dasselbe Zeichen behalten und kleiner als Eins bleiben, so wird das Product
\[P_n=(1+u_0)(1+u_1)\ldots(1+u_n),\]
wenn \(n\) ohne Ende wächst, gegen eine bestimmte endliche Grenze (die, sobald keine der Grössen \(u_0\), \(u_1\), \(\ldots=-1\) ist, nicht Null ist) convergiren, wofern die Reihe \(u_0\), \(u_1\), \(\ldots\) eine endliche Summe hat.

Wenn aber das Letztere nicht der Fall ist, so wird
\[P_n=\infty\text{ oder }P_n=0\text{ für }n=\infty\]
sein, je nachdem die Grössen \(u_0\), \(u_1\), \(\ldots\) von einer bestimmten Grösse an, stets \Sp{positiv} oder stets \Sp{negativ} sind.

\NFolio{WE86}{210}Alles dies folgt unmittelbar aus den beiden vorhergehenden Sätzen.

\LineKey{or-eq-797-IV}(IV.) Auch wenn die Glieder der unendlichen Reihe
\[u_0, u_1, u_2, \ldots \infty\]
\Sp{complexe} (imaginäre) Werthe haben und die Reihe \Sp{unabhängig von der Anordnung ihrer Glieder} eine endliche Summe hat, nähert sich das Product
\[P_n=(1+u_0)(1+u_1)\ldots(1+u_n),\]
wenn \(n\) ohne Ende wächst, einer bestimmten Grenze, die von Null verschieden ist, wofern nicht eine der Grössen \(u_0\), \(u_1\), \(\ldots=-1\) ist.

Es werde \(u_n=v_n+iw_n\) und
\[\begin{gathered} (1+u_0)(1+u_1)\ldots(1+u_n)=p_n+iq_n, \\ \sqrt{p_n^2+q_n^2}=s_n, \end{gathered}\]
gesetzt, wo die Quadratwurzel positiv zu nehmen ist. Dann hat man:
\[s_n=\sqrt{(1+v_0)^2+w_0^2}.\sqrt{(1+v_1)^2+w_1^2}\ldots\sqrt{(1+v_n)^2+w_n^2}.\]
Nimmt man nun \(m\) so gross an, dass für jeden Werth von \(n\), welcher \(\geqq m\) ist, die Summe der absoluten Beträge von \(v_n\) und \(w_n\) kleiner als \(1\) ist, so kann man
\[\sqrt{(1+v_n)^2+w_n^2}=1+v_n+\varepsilon_n w_n\]
setzen, wo \(\varepsilon_n\) dasselbe Zeichen wie \(w_n\) hat, dem absoluten Betrage nach aber kleiner als Eins ist. Bezeichnet man darauf den absoluten Betrag von \(v_n\) durch \(v_n'\), so liegt \(\frac{s_n}{s_m}\), wenn \(n>m\) ist, zwischen den Grenzen
\[\begin{aligned} &(1-v_{m+1}\Sic{215}-\varepsilon_{m+1}w_{m+1})(1-v_{m+2}'-\varepsilon_{m+2}w_{m+2})\ldots(1-v_n'-\varepsilon_n w_n)\text{ und} \\ &(1+v_{m+1}\Sic{216}+\varepsilon_{m+1}w_{m+1})(1+v_{m+2}'+\varepsilon_{m+2}w_{m+2})\ldots(1+v_n'+\varepsilon_n w_n) \end{aligned}\]
Beide Producte nähern sich aber, wenn \(n\) ohne Ende wächst, zufolge des Satzes \Go{or-eq-786-I}{(I.)}, bestimmten positiven Grenzen; also bleibt der Werth von \NFolio{WE86}{211}\(\frac{s_n}{s_m}\), und daher auch der Werth von \(s_n\) oder \(\sqrt{p_n^2+q_n^2}\) stets zwischen zwei endlichen Grenzen, wie gross auch \(n\) werden mag. Mithin muss es auch für jede der Grössen \(p_n\), \(q_n\) eine Grenze geben, welche den absoluten\Sic{217} Betrag der Grösse nicht übersteigen kann.

Nun ist aber
\[\begin{aligned} p_{n+1}+iq_{n+1}&=(1+v_{n+1}+iw_{n+1})(p_n+iq_n)\text{ und} \\ p_{n+1}-p_n&=v_{n+1}p_n-w_{n+1}q_n, \\ q_{n+1}-q_n&=v_{n+1}q_n+w_{n+1}p_n; \end{aligned}\]
woraus, wenn man statt \(n\) der Reihe nach \(m\), \(m+1\), \(\ldots\) \(m+r\Sic{218}\) setzt,
\[\begin{aligned} p_{m+r}-p_m=&+v_{m+1}p_m+v_{m+2}p_{m+1}+\cdots+v_{m+r}p_{m+r-1} \\ &-w_{m+1}q_m-w_{m+2}q_{m+1}-\cdots-w_{m+r}q_{m+r-1} \\ q_{m+r}-q_m=&+v_{m+1}q_m+v_{m+2}q_{m+1}+\cdots+v_{m+r}q_{m+r}\Sic{219} \\ &+w_{m+1}p_m+w_{m+2}p_{m+1}+\cdots+w_{m+r}p_{m+r}\Sic{220} \end{aligned}\]
folgt. Es hat aber jede der Reihen
\[\begin{gathered} v_0, v_1, v_2, \ldots \\ w_0, w_1, w_2, \ldots \end{gathered}\]
unabhängig von der Anordnung ihrer Glieder eine endliche Summe; und da die resp. absoluten Beträge von \(p_n\), \(q_n\), wie gross auch \(n\) werden mag, gewisse Grenzen nicht übersteigen, so müssen auch die Reihen
\[\begin{gathered} p_0v_0, p_1v_1, \ldots; p_0w_0, p_1w_1, \ldots \\ q_0v_0, q_1v_1, \ldots; q_0w_0, q_1w_1, \ldots \end{gathered}\]
endliche Summen haben. Folglich kann man \(m\) so gross werden lassen, dass für jeden Werth von \(r\) die Ausdrücke auf der Rechten der vorstehenden Gleichungen, also auch \(p_{m+r}-p_m\) und \(q_{m+r}-q_m\), dem absoluten Betrage nach, kleiner als jede gegebene Grösse sind. Damit aber ist bewiesen, dass \(p_n\), \(q_n\) nicht blos endlich bleiben, wenn \(n\) ohne Ende wächst, sondern auch dass jede gegen eine bestimmte Grenze convergirt. Ferner ist klar, dass diese Grenzen nicht beide gleich Null sein können, weil sonst \(s_n=\sqrt{p_n^2+q_n^2}\) \NFolio{WE86}{212}für \(n=\infty\) ebenfalls \(=0\) sein würde; was, wie vorhin gezeigt, nicht der Fall ist, wofern nicht eine der Grössen \(u_0\), \(u_1\), \(\ldots=-1\) ist. Dieser Fall aber kann ganz ausgeschlossen bleiben, weil dann \(P_n\), für jeden Werth von \(n\), von einem bestimmten Werthe an, gleich Null sein würde.

\SecKey{B7-i800}\LineKey{or-eq-800-V}(V.) Nicht selten trifft man eine unendliche Reihe an, deren Glieder
\[u_0, u_1, u_2, \ldots u_n, \ldots\]
ein solches Gesetz befolgen, dass sich der Quotient \(\frac{u_n}{u_{n-1}}\) in eine (endliche oder unendliche) Reihe von der Form
\[1+\frac{a_1}{n}+\frac{a_2}{n^2}+\frac{a_3}{n^3}+\cdots\]
entwickeln lässt, wo \(a_1\), \(a_2\), \(a_3\), \(\ldots\) von \(n\) unabhängig sind, übrigens aber beliebige complexe Werthe haben können, auf die Weise, dass
\[\left.\begin{aligned} &\operatorname{Lim.}n\left(\frac{u_n}{u_{n-1}}-1\right)=a_1 \\ &\operatorname{Lim.}n^2\left(\frac{u_n}{u_{n-1}}-1-\frac{a_1}{n}\right)=a_2 \\ &\operatorname{Lim.}n^3\left(\frac{u_n}{u_{n-1}}-1-\frac{a_1}{n}-\frac{a_2}{n^2}\right)=a_3 \end{aligned}\right\}\text{ für }n=\infty\]
u. s. w. ist.

Wenn in diesem Falle \(a_\mu\) die erste der Grössen \(a_1\), \(a_2\), \(\ldots\) ist, welche nicht verschwindet, so dass
\[\operatorname*{Lim.}_{n=\infty}u^\mu\Sic{221}\left(\frac{u_n}{u_{n-1}}-1\right)=a_\mu\]
ist, und es ist \Sp{erstens} \(\mu>1\), so wird \(u_n\), wenn \(n\) ohne Ende zunimmt, gegen eine bestimmte, endliche und von Null verschiedene Grenze convergiren. Wird dieselbe durch \(u\) bezeichnet, so kann man ferner
\[u_n=u+\frac{v_n}{n^{\mu-1}}\] \NFolio{WE86}{213}setzen, wo \(v_n\) eine Grösse ist, die endlich bleibt, wie gross auch \(n\) werden mag.

Setzt man
\[\frac{u_n}{u_{n-1}}=1+\frac{k_n}{n^\mu},\]
so erhält man
\[u_n=u_0\left(1+\frac{k_1}{1^\mu}\right)\left(1+\frac{k_2}{2^\mu}\right)\ldots\left(1+\frac{k_n}{n^\mu}\right).\]
Nun ist aber \(\operatorname*{Lim.}\limits_{n=\infty}k_n=a_\mu\); es bleibt mithin \(k_n\) endlich, wie gross auch \(n\) werden mag. Daraus folgt, dass die Reihe
\[\frac{k_1}{1^\mu}, \frac{k_2}{2^\mu}, \ldots, \frac{k_n}{n^\mu}, \ldots \infty,\]
unabhängig von der Anordnung ihrer Glieder, eine endliche Summe hat, weil dies für die Reihe
\[1, \frac{1}{2^\mu}, \frac{1}{3^\mu}, \ldots, \frac{1}{n^\mu}, \ldots\]
gilt, was bereits für \(\mu=2\) im Zusatze zu \Go{or-eq-791-II}{(No. II.)} gezeigt wurde, und daher auch feststeht, wenn \(\mu>2\) ist. Damit ist aber nach (No. \Go{or-eq-797-IV}{III}\Sic{222}.) erwiesen, dass \(u_n\) für \(n=\infty\) einen bestimmten endlichen, von Null verschiedenen Werth annimmt.

Bei diesem Beweise ist allerdings vorausgesetzt worden, dass keine der Grössen \(u_0\), \(u_1\), \(\ldots\) gleich Null sei; der Satz bleibt aber gültig, wenn diese Bedingung für alle Grössen der Reihe, von einer bestimmten \(u_m\) an, erfüllt ist. Setzt man nämlich \(n=m+r\), so ist
\[\frac{u_{m+r}}{u_{m+r-1}}=1+\frac{a_\mu}{(r+m)^\mu}+\frac{a_{\mu+1}}{(r+m)^{\mu+1}}+\cdots\]
woraus, sobald \(r>m\) ist,
\[\frac{u_{m+r}}{u_{m+r-1}}=1+\frac{a_\mu}{r^\mu}+\frac{a_{\mu+1}'}{r^{\mu+1}}+\cdots\]
folgt, wo \(a_\mu\), \(a_{\mu+1}'\), \(\ldots\) von \(r\) unabhängig sind. Mithin bekommt \(u_{m+r}\) für \(r=\infty\) einen endlichen, von Null verschiedenen Werth.

\NFolio{WE86}{214}Ist nun
\[\operatorname*{Lim.}_{n=\infty}u_n=u,\]
so setze man \(u_n=v_n+iw_n\), \(k_n=g_n+ih_n\); alsdann hat man:
\[u_n-u_{n-1}=\frac{g_n+ih_n}{n^\mu}(v_{n-1}+iw_{n-1}),\]
und daher, wenn man \(g_nv_{n-1}-h_nw_{n-1}=p_n\), \(g_nw_{n-1}+h_nv_{n-1}=q_n\) setzt,
\[u_n-u_{n+1}=-\frac{p_{n+1}+iq_{n+1}}{(n+1)^\mu}.\]
Setzt man nun der Reihe nach \(n+1\), \(n+2\), \(\ldots\) \(n+r-1\) statt \(n\), wo \(r\) irgend eine positive ganze Zahl bedeutet, und addirt die so entstehenden Gleichungen zu der vorstehenden, so ergiebt sich:
\[u_n-u_{n+r}=-\frac{p_{n+1}+iq_{n+1}}{(n+1)^\mu}-\cdots-\frac{p_{n+r}+iq_{n+r}}{(n+r)^\mu},\]
oder auch, wenn
\[\sigma_{n,r}=\frac{1}{(n+1)^\mu}+\cdots+\frac{1}{(n+r)^\mu}\]
ist, und \(P_{n,r}\) einen Mittelwerth zwischen der grössten und der kleinsten der Grössen \(p_{n+1}\), \(\ldots\) \(p_{n+r}\), und ebenso \(Q_{n,r}\) einen Mittelwerth zwischen der grössten und kleinsten der Grössen \(q_{n+1}\), \(\ldots\) \(q_{n+r}\) bezeichnet:
\[u_n-u_{n+r}=-(P_{n,r}+iQ_{n,r}).\sigma_{n,r}.\]
Lässt man nun \(r\) ohne Ende wachsen, während \(n\) constant bleibt, so nähert sich \(u_{n+r}\) der Grenze \(u\); ebenso nähert sich \(\sigma_{n,r}\) einer Grenze, die durch \(\sigma_n\) bezeichnet werden möge, und deshalb müssen auch \(P_{n,r}\), \(Q_{n,r}\) gegen bestimmte Grenzen convergiren, welche \(P_n\), \(Q_n\) sein mögen. Man erhält daher
\[u_n=u-\sigma_n(P_n+iQ_n),\]
und es ist klar, dass \(P_n\), \(Q_n\) endlich bleiben, wie gross auch \(n\) werden mag, da dies für \(g_n\), \(h_n\), \(v_n\), \(w_n\), also auch für \(p_n\), \(q_n\), der Fall ist, und \NFolio{WE86}{215}daher Grenzen existiren müssen, die \(P_{n,r}\) und \(Q_{n,r}\) und mithin auch \(P_n\), \(Q_n\), dem absoluten Betrage nach, nicht übersteigen können. Ferner ist
\[\begin{aligned} \sigma_n&=\frac{1}{(n+1)^\mu}+\frac{1}{(n+2)^\mu}+\frac{1}{(n+3)^\mu}+\cdots\infty \\ &=\frac{1}{(n+1)^2}\cdot\frac{1}{(n+1)^{\mu-2}}+\frac{1}{(n+2)^2(n+2)^{\mu-2}}+\cdots\infty, \\ &\leqq\left(\frac{1}{(n+1)^2}+\frac{1}{(n+2)^2}+\cdots\right)\cdot\frac{1}{(n+1)^{\mu-2}} \\ &<\left(\frac{1}{n(n+1)}+\frac{1}{(n+1)(n+2)}+\cdots\right)\cdot\frac{1}{n^{\mu-2}}, \\ \text{also }\quad\sigma_n&<\left(\frac{1}{n}-\frac{1}{n+1}+\frac{1}{n+1}-\frac{1}{n+2}+\cdots\right)\cdot\frac{1}{n^{\mu-2}}, \\ \text{d. h. }\quad\sigma_n&<\frac{1}{n^{\mu-1}}. \end{aligned}\]
Man kann also \(\sigma_n=\frac{\varepsilon_n}{n^{\mu-1}}\) setzen, wo \(\varepsilon_n\) ein echter Bruch ist, und wenn man \(\varepsilon_n(P_n+iQ_n)\) durch \(-v_n\) bezeichnet, so hat man:
\[u_n=u+\frac{v_n}{n^{\mu-1}},\]
und es bleibt \(v_n\) \Sp{endlich}, wie gross auch \(n\) werden mag.

\LineKey{or-eq-805-VI}(VI.) Wenn aber \Sp{zweitens} \(a_1\) nicht Null ist, so sind drei Fälle zu unterscheiden.

(A.) Ist der reelle Theil von \(a_1\) \Sp{positiv}, so wird \(u_n\) unendlich gross für \(n=\infty\);

(B.) Ist der reelle Theil von \(a_1\) \Sp{Null}, so bleibt zwar \(u_n\) endlich, wie gross auch \(n\) werden mag, nähert sich aber, wenn \(n\) beständig zunimmt, keiner bestimmten Grenze.

(C.) Ist der reelle Theil von \(a_1\) \Sp{negativ}, so wird \(u_n=0\) für \(n=\infty\).

Es sei \(a_1=g+hi\) und es werde
\[\begin{aligned} p_n&=\left(1+\frac{g}{m}\right)\left(1+\frac{g}{m+1}\right)\ldots\left(1+\frac{g}{m+n}\right), \\ q_n&=\left(1+\frac{hi}{m}\right)\left(1+\frac{hi}{m+1}\right)\ldots\left(1+\frac{hi}{m+n}\right) \end{aligned}\] \NFolio{WE86}{216}gesetzt, wo \(m\) eine ganze positive Zahl bedeuten soll, die grösser ist als der absolute Betrag sowohl von \(g\) als auch von \(h\). Dann hat man:
\[\begin{aligned} \frac{u_n}{p_nq_n}:\frac{u_{n-1}}{p_{n-1}q_{n-1}}&=\frac{u_n}{u_{n-1}}\cdot\frac{p_{n-1}q_{n-1}}{p_nq_n} \\ &=\left(1+\frac{a_1}{n}+\frac{a_2}{n^2}+\cdots\right)\left(1+\frac{g}{n+m}\right)^{-1}\left(1+\frac{hi}{n+m}\right)^{-1} \\ &=\left(1+\frac{a_1}{n}+\cdots\right)\left(1-\frac{g}{n}+\cdots\right)\left(1-\frac{hi}{n}+\cdots\right) \\ &=1+\frac{a_2'}{n^2}+\cdots, \end{aligned}\]
wo \(a_2'\) u. s. w. von \(n\) unabhängig ist. Mithin convergirt, nach dem vorhergehenden Satze, \(\frac{u_n}{p_nq_n}\), wenn \(n\) beständig zunimmt, gegen eine bestimmte endliche und von Null verschiedene Grenze, und man kann
\[\begin{aligned} \frac{u_n}{p_nq_n}&=v+\frac{v_n}{n},\text{ also} \\ u_n&=p_nq_n\cdot\left(v+\frac{v_n}{n}\right) \end{aligned}\]
setzen, wo \(v\) von \(n\) unabhängig ist, \(v_n\) aber stets endlich bleibt.

Setzt man \(q\Sic{223}=q_n'+iq_n''\), so hat man:
\[q_n'q_n'+q_n''q_n''=\left(1+\frac{h^2}{m^2}\right)\left(1+\frac{h^2}{(m+1)^2}\right)\cdots\left(1+\frac{h^2}{(m+n)^2}\right),\]
und es nähert sich diese Grösse, nach \Go{or-eq-786-I}{(No. I.)}, wenn \(n\) ohne Ende wächst, einer bestimmten, von Null verschiedenen Grenze, weil die Reihe
\[\frac{h^2}{m^2}, \frac{h^2}{(m+1)^2}, \ldots\]
eine endliche Summe hat. Mithin bleiben auch \(q_n'\) und \(q_n''\) stets endlich.

Bezeichnet man \(\frac{h}{m+n}\) durch \(t_n\), so hat man:
\[q_n'+iq_n''=(1+it_n)(q_{n-1}'+iq_{n-1}''),\] \NFolio{WE86}{217}also
\[\begin{aligned} q_n'-q_{n-1}'&=-t_nq_{n-1}'', \\ q_n''-q_{n-1}''&=t_nq_{n-1}'. \end{aligned}\]
Setzt man in diesen Gleichungen statt \(n\) der Reihe nach \(n\), \(n+1\), \(\ldots\), \(n+r\) und addirt die so sich ergebenden Gleichungen, so erhält man:
\[\begin{aligned} q_{n+r}'-q_{n-1}'&=-(t_n+t_{n+1}+\cdots+t_{n+r-1}\Sic{224})q_{n,r}'' \\ q_{n+r}''-q_{n-1}''&=(t_n+t_{n+1}+\cdots+t_{n+r-1}\Sic{225})q_{n,r}'; \end{aligned}\]
wo \(q_{n,r}'\) einen Mittelwerth der Grössen \(q_{n-1}'\), \(q_n'\), \(\ldots\) \(q_{n+r-1}'\), und \(q_{n,r}''\) einen Mittelwerth der Grössen \(q_{n-1}''\), \(q_n''\), \(\ldots\) \(q_{n+r-1}''\) bedeutet. Nun bleiben aber die Werthe der Grössen auf der Linken dieser Gleichungen stets endlich, während die Summe
\[t_n+t_{n+1}+\cdots+t_{n+r-1}\Sic{226}=\frac{h}{m+n}+\frac{h}{m+n+1}+\cdots+\frac{h}{m+n+r+1}\Sic{227},\]
wenn \(r\) wächst und \(n\) constant bleibt, über jede Grenze hinaus zunimmt. Daher müssen \(q_{n,r}'\), \(q_{n,r}''\) beide sich der Null nähern, wenn \(r\) ohne Ende zunimmt, \(n\) aber unverändert bleibt.

Es werde nun \(n\) so gross angenommen, dass die Differenz zwischen je zwei aufeinander folgenden Gliedern der Reihe \(q_{n-1}'\), \(q_n'\), \(q_{n+1}'\), \(\ldots\) dem absoluten Betrage nach kleiner sei als eine beliebig angenommene, noch so kleine Zahl \(E\); was möglich ist, weil
\[q_{n+r}'-q_{n+r-1}'=-t_{n+r}q_{n+r-1}'',\]
und \(t_{n+r}\) beliebig klein werden kann, wenn nur \(n\) gross genug angenommen wird, während \(q_{n+r-1}''\) stets endlich bleibt. Ferner sei \(r\) so gross, dass auch der absolute Betrag von \(q_{n,r}'\) kleiner als \(E\) ist. Haben dann in der Reihe \(q_{n-1}'\), \(q_n'\), \(\ldots\) \(q_{n+r-1}'\) sämmtliche Glieder dasselbe Zeichen, so ist \(q_{n,r}'\) dem absoluten Betrage nach grösser als das kleinste derselben; dieses muss daher von Null weniger verschieden sein als \(E\). Im entgegengesetzten Fall aber muss es zwei \Sp{unmittelbar} auf einander folgende Glieder von verschiedenen Zeichen geben, und da die Differenz derselben kleiner als \(E\) ist, so folgt, dass jedes von ihnen kleiner als \(E\) ist. Man sieht also, dass man, wenn man in der Reihe \(q_0'\), \(q_1'\), \(\ldots\) von \NFolio{WE86}{218}irgend einem Gliede aus weiter geht, stets auf eines kommen muss, dass\Sic{228} dem absoluten Betrage nach noch kleiner als jede gegebene Grösse ist. Dasselbe gilt für die Reihe \(q_0''\), \(q_1''\), \(\ldots\)

Nun nähert sich aber der Werth von \(q_n'q_n'+q_n''q_n''\), wenn \(n\) beständig zunimmt, einer bestimmten Grenze \(G\), und wenn daher wieder \(E\) eine beliebige kleine Grösse ist, so muss man, ausgehend von einem beliebigen Gliede der Reihe \(q_0\), \(q_1\), \(\ldots\) unter den folgenden stets auf eines kommen, für welches die Bedingungen
\[\begin{aligned} G-E<q_n'q_n'+q_n''q_n''&<G+E, \\ q_n''q_n''&<E \end{aligned}\]
erfüllt werden. Dann hat man
\[G-2E<q_n'q_n'<G+E;\]
d. h. es muss auf jedes Glied der Reihe \(q_0'\), \(q_1'\), \(\ldots\), wie weit vom Anfange entfernt es auch sei, stets wieder ein solches Glied folgen, welches seinem absoluten Betrage nach der Grenze \(\sqrt{G}\) beliebig nahe kommt. Dasselbe gilt von den Gliedern der Reihe \(q_0''\), \(q_1''\), \(\ldots\); und somit ist erwiesen, dass sich \(q_n\), wenn \(n\) beständig wächst, keiner bestimmten Grenze nähert, sondern sowohl der reelle, als auch der imaginäre Theil dieser Grösse zwischen zwei verschiedenen endlichen Grenzen \Sp{schwankt}.

Für das Product \(p_n\) folgt unmittelbar aus (Nr. \Go{or-eq-791-II}{I}\Sic{229}.), in Verbindung mit dem Umstande, dass die Reihe
\[\frac{g}{m}, \frac{g}{m+1}, \ldots \frac{g}{m+n}, \ldots\]
keine endliche Summe hat:
\[\begin{aligned} &\operatorname*{Lim.}_{n=\infty}p_n=\infty,\text{ wenn }g\text{ positiv ist und} \\ &\operatorname*{Lim.}_{n=\infty}p_n=0,\text{ wenn }g\text{ negativ ist.} \end{aligned}\]

Aus der Formel
\[u_n=\left(v+\frac{v_n}{n}\right)p_nq_n\]
ergiebt sich jetzt ohne Weiteres Folgendes:

\NFolio{WE86}{219}1. Wenn \(g\) \Sp{positiv} ist, so wird der absolute Betrag von \(u_n\) unendlich gross für \(n=\infty\);

2. Wenn \(g\) \Sp{negativ} ist, so wird derselbe unendlich klein für \(n=\infty\);

3. Wenn \(g=\) \Sp{Null} ist, so nähert sich derselbe, wenn \(n\) beständig zunimmt, zwar einer bestimmten Grenze, aber da dann
\[u_n=vq_n+\frac{v_nq_n}{n}\text{ und }\operatorname*{Lim.}_{n=\infty}\frac{vq_n}{n}\Sic{230}=0\]
ist, so convergirt \(u_n\) selbst, gegen keinen bestimmten Werth, sondern \Sp{schwankt}.

\Sp{Anmerkung.} Setzt man, was hier absichtlich vermieden ist, die Theorie der \Sp{Potenzen} mit beliebigen Exponenten voraus, so lässt sich der vorstehende Satz viel kürzer begründen. Denn es ist
\[\begin{aligned} \frac{u_n}{n^{g+hi}}:\frac{u_{n-1}}{(n-1)^{g+hi}}=\frac{u_n}{u_{n-1}}\cdot\left(1-\frac{1}{n}\right)^{g+hi}&=\left(1+\frac{g+hi}{n}+\cdots\right)\left(1-\frac{g+hi}{n}+\cdots\right) \\ &=\left(1+\frac{a_2'}{n^2}+\cdots\right), \end{aligned}\]
folglich nähert sich, wenn \(n\) ohne Ende zunimmt, \(\frac{u_n}{n^{g+hi}}\) nach (\Go{or-B7-i800}{Nr. 5}) einer bestimmten, von Null verschiedenen Grenze; und wenn man dieselbe durch \(v\) bezeichnet, so kann man
\[\frac{u_n}{n^{g+hi}}=v+\frac{v_n}{n},\]
oder
\[u_n=n^g.\left(v+\frac{v_n}{n}\right)[\cos(h\log n)+i\sin(h\log n)]\]
setzen, wo \(v_n\) stets endlich bleibt. Aus dieser Formel folgt der zu beweisende Satz unmittelbar.

\LineKey{or-eq-820-VII}(VII.) Wenn wieder
\[\frac{u_n}{u_{n-1}}=1+\frac{g+hi}{n}+\frac{a_2}{n^2}+\cdots\] \NFolio{WE86}{220}ist, so weiss man, dass die Summe
\[\EqKey{or-eq-820-A}u_0+u_1x+u_2x^2+\cdots+u_nx^n,\tag{A.}\]
wenn \(n\) ohne Ende zunimmt, gegen eine bestimmte endliche Grenze \Sp{convergirt}, sobald der absolute Betrag von \(x\) \Sp{kleiner} als \(1\) ist; so wie auch, dass sie \Sp{divergirt}, wenn der genannte Betrag \Sp{grösser} als \(1\) ist. Beides gilt auch, wenn \(t_n\) den absoluten Betrag von \(u_n\), \(\xi\) den von \(x\) bedeutet, für die Summe
\[\EqKey{or-eq-820-B}t_0+t_1\xi+t_2\xi^2+\cdots+t_n\xi^n.\tag{B.}\]

Ist aber der absolute Betrag von \(x\) gleich \(1\), so gelten folgende Sätze.

1) Die Summe \Go{or-eq-820-A}{(A)} \Sp{convergirt}, wofern nicht \(x=1\) ist, sobald \(g\) \Sp{negativ}, die Summe \Go{or-eq-820-B}{(B)} aber nur, wenn \(g<-1\) ist.

2) Wenn aber \(x=1\) ist, so \Sp{convergirt} die Reihe \Go{or-eq-820-A}{(A)} --- und dann gleichzeitig auch \Go{or-eq-820-B}{(B)} --- nur in dem Falle, wo \(g<-1\) ist; sie bleibt zwar endlich, wie gross auch \(n\) werden mag, nähert sich aber keiner bestimmten Grenze, wenn \(g=-1\) und \(h\lessgtr 0\) ist; und divergirt in jedem anderen Falle.

3) Beide Reihen \Sp{divergiren}, wenn \(g\geqq 0\) ist, indem dann weder \(u_nx^n\), noch \(t_n\xi^n\), für \(n=\infty\) unendlich klein werden.

Da der absolute Betrag von \(x\) der Einheit gleich sein soll, so ist die Summe \Go{or-eq-820-B}{(B)} gleich
\[t_0+t_1+\cdots+t_n.\]
Ferner, wenn
\[\frac{u_n}{u_{n-1}}=1+\frac{g+hi}{n}+\frac{g'+h'i}{n^2}+\cdots\]
ist, so hat man
\[\begin{aligned} \frac{t_n}{t_{n-1}}&=\sqrt{\left(1+\frac{g}{n}+\frac{g'}{n^2}+\cdots\right)^2+\left(\frac{h}{n}+\frac{h'}{n^2}+\cdots\right)^2} \\ &=1+\frac{g}{n}+\cdots \end{aligned}\]

\NFolio{WE86}{221}Setzt man nun, wenn \(m\) eine ganze positive Zahl bedeutet, die grösser ist als der absolute Betrag von \(g\), wieder
\[p_n=\left(1+\frac{g}{m}\right)\left(1+\frac{g}{m+1}\right)\cdots\left(1+\frac{g}{m+n}\right),\]
so kann man (nach \Go{or-eq-805-VI}{Nr. VI}), wenn man \(t_n\) an die Stelle der dort mit \(u_n\) bezeichneten Grösse treten lässt, wo dann \(q_n=1\) wird,
\[t_n=\left(t+\frac{t_n'}{n}\right)p_n\]
setzen, wo \(t\) von \(n\) unabhängig ist, \(t_n'\) aber stets endlich bleibt.

Nun ist
\[\begin{gathered} p_n-p_{n-1}=\frac{g}{m+n}\cdot p_{n-1}, \\ (m+n).p_n-(m+n-1).p_{n-1}=(g+1).p_{n-1}; \end{gathered}\]
setzt man also in dieser Gleichung statt \(n\) der Reihe nach \(1\), \(2\), \(\ldots\) \(n\), so erhält man durch Zusammenziehung der so entstehenden Gleichungen:
\[(m+n)p_n-mp_0=(g+1)(p_0+p_1+\cdots+p_{n-1}).\]
Aus dieser Gleichung aber ist zu ersehen, dass es, wofern nicht \(g+1=0\) ist, zur Convergenz der Summe
\[p_0+p_1+\cdots+p_{n-1}\]
hinreichend und nothwendig ist, dass \((m+n)p_n\) einer bestimmten Grenze sich nähere, wenn \(n\) beständig zunimmt. Dies kann aber, da
\[\begin{aligned} \frac{(m+n)p_n}{(m+n-1)p_{n-1}}&=\left(1+\frac{g}{n+m}\right)\left(1-\frac{1}{m+n}\right)^{-1} \\ &=\left(1+\frac{g}{n}+\cdots\right)\left(1+\frac{1}{n}+\cdots\right)=1+\frac{g+1}{n}+\cdots \end{aligned}\]
ist, nur dann geschehen, wenn \(g+1\) \Sp{negativ} ist, (indem der Fall \(g+1=0\) ausgeschlossen ist), wo dann \((m+n)p_n\) für \(n=\infty\) (gemäss Art. VI) unendlich klein wird.

\NFolio{WE86}{222}Ist \(g+1=0\), so hat man
\[p_n=\left(1-\frac{1}{m}\right)\left(1-\frac{1}{m+1}\right)\cdots\left(1-\frac{1}{m+n}\right)=\frac{m+1}{m+n}\Sic{231}\]
und
\[p_0+p_1+\cdots+p_n=(m-1)\left(\frac{1}{m}+\frac{1}{m+1}+\cdots+\frac{1}{m+n}\right).\]
Diese Summe ist aber (Art. II Zus.) divergent. Mithin ist es zur Convergenz der Summe
\[p_0+p_1+\cdots+p_n\]
nothwendig und hinreichend, dass \(g<-1\) sei.

Nun ist aber
\[t_0+t_1+\cdots+t_n=t_0+t(p_1+\cdots+p_n)+(t_1'p_1)+\frac{1}{2}(t_2'p_2)+\cdots+\frac{1}{n}(t_n'p_n).\]
Wenn daher \(g<-1\) ist, so wird auch \(t_0+t_1+\cdots+t_n\) convergiren, indem \((t_1'p_1)+\frac{1}{2}(t_2'p_2)+\cdots+\frac{1}{n}(t_n'p_n)\) gleichzeitig mit \(p_1+p_2+\cdots+p_n\) convergirt.

Ist \(g\geqq-1\), aber \(<0\), so divergirt von diesen beiden letzten Summen die zweite, während die erste, da
\[\frac{p_n}{n}:\frac{p_{n-1}}{n-1}=\frac{p_n}{p_{n-1}}\cdot\frac{n-1}{n}=\left(1+\frac{g}{n}+\cdots\right)\left(1+\frac{1}{n}\Sic{232}\right)=1+\frac{g+1}{n}\Sic{233}+\cdots\]
ist, noch convergirt; folglich divergirt auch \(t_0+t_1+\cdots+t_n\). Dasselbe findet statt, wenn \(g\geqq 0\) ist, weil dann \(t_n\) für \(n=\infty\) nicht unendlich klein wird. Man sieht also, dass die Reihe \Go{or-eq-820-B}{(B)} convergirt oder divergirt, je nachdem \(g<-1\) ist oder nicht.

Im\Sic{234} Convergenz der Summe \Go{or-eq-820-A}{(A)} ist zunächst erforderlich, dass \(\operatorname*{Lim.}\limits_{n=\infty}t_n=0\) sei, weshalb \(g<0\) sein muss. Dies vorausgesetzt, werde
\[\left(1+\frac{g+hi}{m}\right)\left(1+\frac{g+hi}{m+1}\right)\cdots\left(1+\frac{g+hi}{m+n}\right)=P_n\] \NFolio{WE86}{223}gesetzt, so hat man:
\[\begin{aligned} \frac{u_n}{P_n}:\frac{u_{n-1}}{P_{n-1}}=\frac{u_n}{u_{n-1}}\cdot\frac{P_{n-1}}{P_n}&=\left(1+\frac{g+hi}{n}+\frac{a_2}{n^2}+\cdots\right)\left(1+\frac{g+hi}{n+m}\right)^{-1} \\ &=1+\frac{a_2'}{n^2}+\cdots \end{aligned}\]
Mithin kann man (nach \Go{or-eq-800-V}{Nr. V})
\[u_n=P_n\left(v+\frac{w_n}{n}\right),\]
setzen, wo wieder \(v\) von \(n\) unabhängig ist, \(w_n\) aber stets endlich bleibt. Ferner sei
\[\begin{aligned} s_n&=u_1x+u_2x^2+\cdots+u_nx^n \\ S_n&=P_1x+P_2x^2+\cdots+P_nx^n \\ S_n'&=w_1P_1x+\frac{1}{2}w_2P_2x^2+\cdots+\frac{1}{n}w_nP_nx^n; \end{aligned}\]
dann hat man
\[s_n=vS_n+S_n'.\]
Nun ist
\[\frac{P_n}{n}:\frac{P_{n-1}}{n-1}=\left(1-\frac{1}{n}\right)\left(1+\frac{g+hi}{n}\Sic{235}\right)=1+\frac{g-1+hi}{n}+\cdots,\]
und da \(g-1<-1\) ist, so convergirt, wenn man durch \(Q_n\) den absoluten Betrag von \(P_n\) bezeichnet, nach dem vorher Bewiesenen die Summe
\[\frac{1}{1}Q_1+\frac{1}{2}Q_2+\cdots+\frac{1}{n}Q_n,\]
und daher auch, indem \(x^nw_n\) stets endlich bleibt, \(S_n''\Sic{236}\). Daraus folgt, dass \(s_n\) gleichzeitig mit \(S_n\) \Sp{convergirt}, \Sp{schwankt} oder \Sp{divergirt}.

Es ist aber
\[\begin{aligned} (1-x)S_n&=P_1x+(P_2-P_1)x^2+(P_3-P_2)x^3+\cdots+(P_n-P_{n-1})x^n-P_nx^{n+1} \\ &=P_1x+(g+hi)\cdot\left\{\frac{P_1}{m+2}x+\frac{P_2}{m+3}x^2+\cdots+\frac{P_{n-1}}{m+n}x^{n-1}\right\}x-P_nx^{n+1}. \end{aligned}\] \NFolio{WE86}{224}Die eingeklammerte Summe convergirt, was gerade so gezeigt wird, wie für \(S_n'\), und \(\operatorname*{Lim.}\limits_{n=\infty}P_n=0\), weil \(g\) negativ angenommen worden; folglich wird auch \((1-x)S_n\), und, wenn nicht \(1-x=0\), auch \(S_n\) convergiren.

Die Summe \Go{or-eq-820-A}{(A)} convergirt also stets, wenn \(g=0\Sic{237}\), und nicht \(x=1\) ist.

Wenn aber \(x=1\), so hat man
\[S_n+P_0=P_0+P_1+\cdots+P_n=\frac{(m+n+1)P_{n-1}-m.P_0}{g+hi+1}\Sic{238};\]
wie sich unmittelbar aus der im Vorhergehenden gefundenen Formel für die Summe \(p_0+p_1+\cdots+p_{n-1}\) ergiebt, wenn man in derselben \(g+hi\) für \(g\) und \(n+1\) statt \(n\) setzt. Es wird daher, wofern nicht etwa \(g=-1\) und zugleich \(h=0\) ist, \(S_n\) convergiren, wenn sich \((m+n+1)P_{n+1}\) bei beständig zunehmendem Werthe von \(n\) einer bestimmten Grenze nähert. Dies kann, da
\[\begin{aligned} \frac{(m+n+1)P_{n+1}}{(m+n)P_n}&=\left(1+\frac{g+hi}{n+1}+\cdots\right)\left(1+\frac{m+1}{n}\right)\left(1+\frac{m}{n}\right)^{-1} \\ &=1+\frac{g+1+hi}{n}+\cdots, \end{aligned}\]
ist, nur geschehen, wenn \(g+1<0\) ist, indem der Fall \(g+1=0\), \(h=0\) ausgeschlossen ist.

Ist \(g+1=0\) und \(h=0\), so ist die Divergenz der Summe \(P_0+P_1+\cdots+P_n\) bereits im Vorhergehenden bewiesen.

Folglich convergirt, wofern \(x=1\) ist, die Summe \Go{or-eq-820-A}{(A)} nur, gleichzeitig mit der Summe \Go{or-eq-820-B}{(B)}, wenn \(g<-1\) ist.

Wenn \(g=-1\) und \(h\lessgtr 0\), so bleibt der Werth von \((m+n+1)P_{n+1}\) nach (Art. VI.) zwar stets endlich, nähert sich aber keiner bestimmten Grenze. Dasselbe gilt also auch von \(S_n\) und von der Summe \Go{or-eq-820-A}{(A)}.

Wenn endlich \(g>-1\), also \(g+1>0\) ist, so wird der Werth von \((m+n+1)P_{n+1}\) unendlich gross für \(n=\infty\). Mithin divergirt in diesem Falle \(S_n\), und auch die Summe \Go{or-eq-820-A}{(A)}.

Damit ist der aufgestellte Satz in allen seinen Theilen erwiesen.

\Sp{Anmerkung} 1. Setzt man statt \(u_n\) den in der Anm. zu (Art. VI) gegebenen Ausdruck \(u_n=\frac{u}{n^{g+hi}}+\frac{v_n}{n^{g+1+hi}}\), so ist leicht zu sehen, dass die \NFolio{WE86}{225}Summe \Go{or-eq-820-A}{(A)} gleichzeitig mit der folgenden:
\[1+x+\frac{x^2}{2^{g+hi}}+\frac{x^3}{3^{g+hi}}+\cdots+\frac{x^n}{n^{g+hi}}\]
\Sp{convergirt}, \Sp{schwankt}, oder \Sp{divergirt}.

\Sp{Anm.} 2. Die Sätze \Go{or-eq-800-V}{V} bis \Go{or-eq-820-VII}{VII} stimmen, wenn man den in ihnen vorkommenden Grössen nur reelle Werthe beilegt, im Wesentlichen mit denen überein, welche \Sp{Gauss} in der Abhandlung „Disquisitiones generales circa seriem infinitam“
\[1+\frac{\alpha\beta}{\gamma}x+\frac{\alpha(\alpha+1)\beta(\beta+1)}{2.\gamma(\gamma+1)}x^2+\cdots\]
begründet hat. Mit der hier gegebenen Erweiterung dienen sie für eine grosse Menge von unendlichen Reihen, die in der Analysis vorkommen, zur Entscheidung über die Convergenz oder Divergenz derselben. Aus diesem Grunde habe ich sie ausführlicher entwickelt, als gerade für den nächsten Zweck nöthig gewesen wäre. Übrigens würden sie sich ohne Mühe noch bedeutend verallgemeinern lassen.

\Head{\SecKey{B7-s6}6.}
Jetzt zurückkehrend zu der Gleichung \Go{or-eq-783-43}{(43)} des \Go{or-B7-s4}{§ 4}, gebe ich, da
\[\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx)^y}{(nx)^y}\right\}=1^y\]
und
\[\begin{aligned} \frac{(u,+x)^n}{(u+yx,+x)^n}&=\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{(u+yx)(u+yx+x)\ldots(u+(y+n-1)x)} \\ &=\frac{\frac{u}{x}\left(1+\frac{u}{x}\right)\left(1+\frac{u}{2x}\right)\ldots\left(1+\frac{u}{(n-1)x}\right)}{\left(\frac{u+yx}{x}\right)\left(1+\frac{u+yx}{x}\right)\left(1+\frac{u+yx}{2x}\right)\ldots\left(1+\frac{u+yx}{(n-1)x}\right)} \end{aligned}\]
ist, indem ich
\[n^{-u}u(1+u)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)=F(u,n)\tag{44.}\] \NFolio{WE86}{226}setze, derselben die Form:
\[\EqKey{or-eq-843-45}f(u)=x^y\operatorname*{Lim.}_{n=\infty}\left\{\frac{F\left(\frac{u}{x},n\right)}{F\left(\frac{u}{x}+y,n\right)}\right\}\operatorname*{Lim.}_{n=\infty}\left\{\frac{f(u+nx)}{(u+nx)^y}\right\}.\tag{45.}\]
Nun ist
\[\begin{aligned} \frac{F(u,n)}{F(u,n-1)}&=\left(\frac{n}{n-1}\right)^{-u}\left(1+\frac{u}{n-1}\right) \\ &=\left(1-\frac{1}{n}\right)^u\left(1+\frac{u}{n-1}\right) \\ &=\left(1-\frac{u}{n}+\frac{u(u-1)}{2n^2}-\cdots\right)\left(1+\frac{u}{n}+\frac{u}{n^2}+\cdots\right) \\ &=1-\frac{u(u-1)}{2n^2}+\cdots, \end{aligned}\]
also convergirt \(F(u,n)\), wenn \(n\) ohne Ende zunimmt, gemäss Art. V des \Go{or-B7-s5}{§ 5}, gegen eine bestimmte endliche Grenze, welchen Werth auch \(u\) haben mag. Bezeichnet man diese Grenze, die eine Function von \(u\) ist, durch \(Fc(u)\), so hat man:
\[\EqKey{or-eq-843-46}Fc(u)=\operatorname*{Lim.}_{n=\infty}\left\{n^{-u}u(1+u)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)\right\},\tag{46.}\]
oder
\[Fc(u)=u\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}.\tag{47.}\]

Es erhellt aus diesen Formeln zugleich, dass \(Fc(u)\) nur verschwindet, wenn \(u\) der Null oder einer negativen ganzen Zahl gleich ist.

Hiernach ist
\[\operatorname*{Lim.}_{n=\infty}\frac{F\left(\frac{u}{x},n\right)}{F\left(\frac{u}{x}+y,n\right)}=\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)},\]
und es muss daher, der Gleichung \Go{or-eq-843-45}{(45)} gemäss, wenn es wirklich eine Function \(f(u)\) giebt, die der Gleichung \Go{or-eq-782-41}{(41)} genügt, \(\frac{f(u+nx)}{(u+nx)^y}\) einer bestimmten \NFolio{WE86}{227}endlichen Grenze sich nähern, wenn \(n\) beständig zunimmt --- wenigstens wofern nicht \(Fc\left(\frac{u}{x}\right)=0\) ist.

Bezeichnet man diese Grenze, als Function von \(u\) betrachtet, durch \(\psi(u)\), so muss
\[\EqKey{or-eq-846-48}\psi(u+x)=\psi(u)\tag{48.}\]
sein, da
\[\operatorname*{Lim.}_{n=\infty}\frac{f(u+nx)}{(u+nx)^y}=\operatorname*{Lim.}_{n=\infty}\frac{f(u+x+nx)}{(u+x+nx)^y}\]
ist, und es ergiebt sich
\[\EqKey{or-eq-846-49}f(u)=x^y\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\psi(u).\tag{49.}\]

Umgekehrt lässt sich nun erweisen, dass jede Function von \(u\), welche durch diese Formel dargestellt wird, wenn nur \(\psi(u)\) die in der Gleichung \Go{or-eq-846-48}{(48)} ausgesprochene Eigenschaft hat, der Gleichung \Go{or-eq-782-41}{(41)} genügt.\Fn{Es ist zu bemerken, dass bei der Herleitung der Formel \Go{or-eq-846-49}{(49)} die Grössen \(x\), \(y\) als Constanten betrachtet worden sind und deshalb \(\psi(u)\) anzusehen ist als eine von \(u\) und von \(x\), \(y\) abhängende Grösse, die, als Function von \(u\) betrachtet, der Gleichung \Go{or-eq-846-48}{(48)} genügt.} Denn es ist
\[uF(u+1,n)=n^{-u-1}\frac{(u+1)(u+2)\ldots(u+n)}{1.2\ldots(n-1)}\Sic{239}=\frac{u+n}{n}F(u,n),\]
woraus für \(n=\infty\),
\[\EqKey{or-eq-847-50}Fc(u)=uFc(u+1)\tag{50.}\]
folgt. Mithin ist
\[f(u+x)=x^y\frac{Fc\left(\frac{u}{x}+1\right)}{Fc\left(\frac{u}{x}+y+1\right)}\psi(u+x)=\frac{u+yx}{u}f(u),\]
oder
\[\frac{f(u+x)-f(u)}{f(u)}=\frac{yx}{u},\]
welches die Gleichung \Go{or-eq-782-41}{(41)} ist.

\NFolio{WE86}{228}Um nun die Function \(\psi(u)\) zweckmässig zu bestimmen, kann man die Forderung stellen, es solle, sowie für die Function \((u,+x)^y\), falls \(y\) eine \Sp{ganze Zahl} ist, die Gleichung
\[\operatorname*{Lim.}_{n=\infty}\frac{(u+nx,+x)^y}{(u+nx)^y}=1^y\]
gilt, der Function \(f(u)\) für \Sp{jeden} Werth von \(y\) die durch die Gleichung
\[\Sic{240}\frac{f(u+nx)}{(u+nx)^y}=1^y\]
ausgesprochene Eigenschaft zukommen.

Dann muss nach dem Vorhergehenden \(\psi(u)=1^y\) sein und somit \(f(u)\) durch die Formel
\[\EqKey{or-eq-849-51}f(u)=x^y\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\tag{51.}\]
definirt werden.

Nun ist (in \Go{or-B7-s2}{§ 2}) mittels der beiden, aus \Go{or-eq-847-50}{(50)} und \Go{or-eq-843-46}{(46)} folgenden Gleichungen
\[Fc(u)=u(u+1)\ldots(u+n-1)Fc(u+n)\tag{52.}\]
\[\EqKey{or-eq-850-53}Fc(1)=1\tag{53.}\]
gezeigt worden, dass
\[\EqKey{or-eq-850-54}\operatorname*{Lim.}_{n=\infty}\left\{\frac{n^{-u}Fc(n)}{Fc(u+n)}\right\}=1\tag{54.}\]
ist; wobei zu bemerken, dass hier, wie auch in \Go{or-eq-843-46}{(46)}
\[n^{-u}=e^{-u\log n}=1-u\log n+\frac{u^2\log^2 n}{1.2}-\cdots\]
zu setzen ist, unter der Bedingung, dass von den verschiedenen Werthen von \(\log n\) der \Sp{reelle} genommen werde, so dass also \(Fc(u)\) eine \Sp{eindeutige} Function von \(u\) ist.

\NFolio{WE86}{229}Hiernach ist, wenn man jetzt für die durch die Gleichung \Go{or-eq-849-51}{(51)} definirte Function \(f(u)\) die Bezeichnung \((u,+x)^y\) einführt,
\[(u+nx,+x)^y=x^y\frac{Fc\left(\frac{u}{x}+n\right)}{Fc\left(\frac{u}{x}+y+n\right)},\]
\[\frac{(u+nx,+x)^y}{(u+nx)^y}=\frac{(nx)^y}{(u+nx)^y}\left\{\frac{n^{-\frac{u}{x}-y}Fc(n)}{Fc\left(\frac{u}{x}+y+n\right)}:\frac{n^{-\frac{u}{x}}Fc(n)}{Fc\left(\frac{u}{x}+n\right)}\right\};\]
mithin ist für jeden Werth von \(y\) in der That:
\[\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx,+x)^y}{(u+nx)^y}\right\}=1^y.\tag{55.}\]

Hinsichtlich der Function \(Fc(u)\) ist noch zu bemerken, dass sie durch die Gleichungen \Go{or-eq-847-50}{(50)}, \Go{or-eq-850-53}{(53)}, \Go{or-eq-850-54}{(54)} vollständig bestimmt wird. Denn aus \Go{or-eq-847-50}{(50)} und \Go{or-eq-850-53}{(53)} folgt
\[Fc(u)=\frac{u(u+1)\ldots(u+n-1)}{1.2\ldots(n-1)}\frac{Fc(n)}{Fc(n+u)}\Sic{241};\]
woraus sich mittels \Go{or-eq-850-54}{(54)} die Formel \Go{or-eq-843-46}{(46)} ergiebt.

Durch das Vorstehende sind also jetzt folgende Resultate erlangt.

I. Es giebt \Sp{eine}, und zwar \Sp{nur eine}, für alle Werthe der unbeschränkt veränderlichen Grösse \(u\) definirte, eindeutige und für keinen endlichen Werth von \(u\) unendlich gross werdende Function \(Fc(u)\), welche die in den Gleichungen
\[\left\{\begin{aligned} &Fc(u)=uFc(u+1), \\ &Fc(1)=1, \\ &\operatorname*{Lim.}_{n=\infty}\left.\frac{n^{-u}Fc(n)}{Fc(u+n)}\right\}\Sic{242}=1 \end{aligned}\right.\tag{56.}\]
ausgesprochenen Eigenschaften hat und durch die Formel
\[Fc(u)=u\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}\]
dargestellt wird.

\NFolio{WE86}{230}II. Es giebt \Sp{eine}, und zwar \Sp{nur eine}, von drei unbeschränkt veränderlichen Argumenten, der Basis \(u\), der Differenz \(x\) und dem Exponenten \(y\), abhängige und durch \((u,+x)^y\) bezeichnete Function, welche der Gleichung
\[\EqKey{or-eq-855-57}\frac{\Delta(u,+x)^y}{(u,+x)^y}=\frac{yx}{u},\tag{57.}\]
in der sich das Zeichen \(\Delta\) auf \(u\) bezieht und \(\Delta u=x\) zu nehmen ist, genügt, und zugleich die in der Formel
\[\EqKey{or-eq-855-58}\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx,+x)^y}{(u+nx)^y}\right\}=1^y,\tag{58.}\]
wo \(n\) \Sp{eine positive ganze} Zahl bedeutet, ausgesprochene Eigenschaft besitzt. Ihr allgemeiner Ausdruck ist
\[\EqKey{or-eq-855-59}(u,+x)^y=x^y\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)},\tag{59.}\]
oder
\[\EqKey{or-eq-855-60}(u,+x)^y=x^y\frac{u}{u+yx}\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha+1}{\alpha}\right)^y\frac{u+\alpha x}{u+(y+\alpha)x}\right\}\tag{60.}\]

Aus der Formel \Go{or-eq-855-59}{(59)} ergeben sich dann, wie in \Go{or-B7-s1}{§ 1} gezeigt worden, für \((u,+x)^y\) die Grundgleichungen
\[(u,+x)^{y+k}=(u,+x)^y(u+yx,+x)^k,\tag{61.}\]
\[(u,+x)^{y-k}=\frac{(u,+x)^y}{(u+(y-k)x,+x)^k},\tag{62.}\]
\[(ku,+kx)^y=k^y(u,+x)^y,\tag{63.}\]
\[(u,+x)^1=u,\tag{64.}\]
aus welchen sich nun eine Reihe anderer herleiten lässt, z. B.
\[(u,+x)^0=1,\tag{65.}\]
\[\EqKey{or-eq-856-66}(u,+x)^{-y}=\frac{1}{(u-yx,+x)^y},\tag{66.}\] \NFolio{WE86}{231}und insbesondere, wenn \(y\) eine positive ganze Zahl ist,
\[\EqKey{or-eq-856-67}(u,+x)^y=u(u+x)(u+2x)\ldots(u+(y-1)x)\tag{67.}\]
\[(u,+x)^{-y}=\frac{1}{(u-x)(u-2x)\ldots(u-yx)}.\tag{68.}\]
Ferner, wenn \(y\), \(v\), \(w\) beliebige Grössen bedeuten,
\[\EqKey{or-eq-856-69}(u,+x)^y=\left(\frac{x}{w}\right)^y\frac{(v,+w)^{\frac{u}{x}-\frac{v}{w}+y}}{(v,+w)^{\frac{u}{x}-\frac{v}{w}}}\tag{69.}\]
u. s. w. (Vgl. \Sp{Crelle's} „Mémoire sur la théorie des puissances, des fonctions angulaires et des facultés analytiques“).

Ich bemerke noch, dass die Formel \Go{or-eq-783-43}{(43)}, welche aus der Bestimmungsgleichung \Go{or-eq-855-57}{(57)} folgt, mittels der anderen \Go{or-eq-855-58}{(58)} unmittelbar zu dem Ausdrucke von \((u,+x)^y\) in der Form des unendlichen Products \Go{or-eq-855-60}{(67\Sic{243})} führt, dessen Convergenz nach dem Satze (Art. V. \Go{or-B7-s5}{§ 5}) feststeht, sobald nicht \(\frac{u}{x}+y\) Null oder eine \Sp{negative ganze} Zahl ist. Ist aber \(\frac{u}{x}+y=-m\), (unter \(m\) eine ganze positive Zahl, Null eingeschlossen, verstanden), so folgt aus \Go{or-eq-856-69}{(69)}, wenn man \(v=1\), \(w=1\) setzt:
\[(u,+x)^y=\frac{x^y(1,+1)^{-m-1}}{(1,+1)^{-y-m-1}};\]
da nun, nach \Go{or-eq-856-66}{(66)}, \((1,+1)^{-m-1}=\infty\) ist, so sieht man, dass die Form \(\frac{1}{0}\), welche in diesem Falle das Product \Go{or-eq-855-60}{(60)} annimmt, durch die Natur der Function \((u,+x)^y\) gefordert wird.

Nachdem auf die angegebene Weise eine Definition der Facultät \((u,+x)^y\) gefunden ist, \Sp{die nicht mehr Bestimmungen enthält, als nöthig sind}, und die alsbald zu einem allgemeinen Ausdrucke, sowie zu den wichtigsten Eigenschaften der Function führt, gelangt man auf einem ganz ähnlichen Wege zu der anderen Facultäten-Form \((u,-x)^y\); worunter, um wiederholt daran zu erinnern, \Sp{nicht} \((u,+(-x))^y\) verstanden werden soll.

\NFolio{WE86}{232}Sie wird nämlich durch die beiden Gleichungen
\[\EqKey{or-eq-859-70}\left\{\begin{aligned} &\frac{\Delta(u,-x)^y}{(u,-x)^y}=-\frac{yx}{u}, \\ &\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx,-x)^y}{(u+nx)^y}\right\}=1^y \end{aligned}\right.\tag{70.}\]
definirt, wo aber jetzt \(\Delta u=-x\) zu setzen ist.

Dann folgt aus der ersten dieser Gleichungen
\[\begin{gathered} \frac{(u-x,-x)^y-(u,-x)^y}{(u,-x)^y}=-\frac{yx}{u}, \\ (u-x,-x)^y=\frac{u-yx}{u}(u,-x)^y, \end{gathered}\]
und hieraus, wenn man \(u+x\) statt \(u\) setzt:
\[(u,-x)^y=\frac{u+(1-y)x}{u}\Sic{244}(u+x,-x)^y,\]
welche Gleichung zu der folgenden:
\[\begin{aligned} &(u,-x)^y \\ &=\frac{u+(1-y)x}{u+x}\frac{u+(2-y)x}{u+2x}\cdots\frac{u+(n-y)x}{u+nx}(u+nx,-x)^y \\ &=\frac{\left(\frac{u}{x}+1-y\right)\left(1+\frac{\frac{u}{x}+1-y}{1}\right)\left(1+\frac{\frac{u}{x}+1-y}{2}\right)\cdots\left(1+\frac{\frac{u}{x}+1-y}{u-1}\right)}{\left(\frac{u}{x}+1\right)\left(1+\frac{\frac{u}{x}+1}{1}\right)\left(1+\frac{\frac{u}{x}+1}{2}\right)\cdots\left(1+\frac{\frac{u}{x}+1}{n-1}\right)}\Sic{245}(u+nx,-x)^y \end{aligned}\]
führt. Setzt man statt \((u+nx,-x)^y\)
\[x^y\frac{(u+nx,-x)^y}{(u+nx)^y}\frac{n^{-\frac{u}{x}+y-1}}{n^{-\frac{u}{x}-1}}\left(\frac{nx}{u+nx}\right)^{-y},\] \NFolio{WE86}{233}und dann \(n=\infty\), so erhält man, gemäss \Go{or-eq-859-70}{(70)} und \Go{or-eq-843-46}{(46)}:
\[\EqKey{or-eq-860-71}(u,-x)^y=x^y\frac{Fc\left(\frac{u}{x}+1-y\right)}{Fc\left(\frac{u}{x}+1\right)},\tag{71.}\]
oder auch
\[(u,-x)^y=x^y\frac{u+x-yx}{u+x}\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha+1}{\alpha}\right)^y\frac{u+(\alpha+1-y)x}{u+(\alpha+1)x}\right\}.\tag{72.}\]

Zugleich lässt sich aus der Formel \Go{or-eq-860-71}{(71)} mittels der Eigenschaften der Function \(Fc(u)\) ohne Weiteres beweisen, dass die durch dieselbe ausgedrückte Function \((u,-x)^y\) wirklich die in den Gleichungen \Go{or-eq-859-70}{(70)} ausgesprochenen Eigenschaften hat.

Es ergeben sich dann aus \Go{or-eq-860-71}{(71)} für \((u,-x)^y\) die Grundgleichungen:
\[\EqKey{or-eq-862-73}(u,-x)^{y+k}=(u,-x)^y(u-yx,-x)^k,\tag{73.}\]
\[\EqKey{or-eq-862-74}(u,-x)^{y-k}=\frac{(u,-x)^y}{(u-(y-k)x,-x)^y}\Sic{246},\tag{74.}\]
\[(ku,-kx)^y=k^y(u,-x)^y,\tag{75.}\]
\[\EqKey{or-eq-862-76}(u,-x)^1=u;\tag{76.}\]
aus denen wieder die folgenden:
\[(u,-y\Sic{247})^0=1,\tag{77.}\]
\[\EqKey{or-eq-862-78}(u,-x)^{-y}=\frac{1}{(u+yx,-x)^y},\tag{78.}\]
und insbesondere, wenn \(y\) eine positive ganze Zahl ist,
\[(u,-x)^y=u(u-x)(u-2x)\ldots(n\Sic{248}-(y-1)x),\tag{79.}\]
\[(u,-x)^{-y}=\frac{1}{(u+x)(u+2x)\ldots(u+yx)},\tag{80.}\] \NFolio{WE86}{234}sowie, wenn \(y\), \(v\), \(w\) beliebige Grössen bedeuten,
\[(u,-x)^y=\left(\frac{x}{w}\right)^y\frac{(v,-w)^{\frac{v}{w}-\frac{u}{x}+y}}{(v,-w)^{\frac{v}{w}-\frac{u}{x}}}\tag{81.}\]
u. s. w. hergeleitet werden\Fn{Es ist hierbei zu bemerken, dass, obwohl \((u,-x)^y\) nicht gleich \((u,+(-x))^y\) ist, gleichwohl alle Gleichungen, die ohne Zuziehung der zweiten Gleichung \Go{or-eq-859-70}{(70)} aus den Gleichungen (\Go{or-eq-862-73}{73}--\Go{or-eq-862-76}{76}) folgen, aus den entsprechenden für \((u,+x)^y\) durch Verwandlung von \(x\) in \((-x)\) sich ergeben.}. Ferner hat man:
\[\EqKey{or-eq-862-82}\left\{\begin{aligned} &(u,-x)^y=(u+x-yx,+x)^y=\frac{1}{(u+x,+x)^{-y}} \\ &(u,+x)^y=(u-x+yx,+x\Sic{249})^y=\frac{1}{(u-x,-x)^{+y}}\Sic{250}. \end{aligned}\right.\tag{82.}\]
Setzt man endlich in \Go{or-eq-855-59}{(59)} \(u=x=1\), und \(u-1\) für \(y\), so findet sich
\[\EqKey{or-eq-862-83}Fc(u)=\frac{1}{(1,+1)^{u-1}},\tag{83.}\]
und wenn man in \Go{or-eq-860-71}{(71)} \(u=0\), \(x=1\) und \(-u+1\) statt \(y\) setzt:
\[Fc(u)=(0,-1)^{1-u},\tag{84.}\]
so dass also die \Sp{Factorielle} \(Fc(u)\) selbst eine \Sp{Facultät} ist.

\Head{\SecKey{B7-s7}7.}
Es ist oben angegeben worden, dass sich die Function \(Fc(u)\) nach ganzen positiven Potenzen von \(u\) in eine \Sp{beständig}, d. h. für alle reellen und imaginären Werthe von \(u\) convergirende Reihe entwickeln lasse; sowie, dass die Reihe, in welche man die Facultät \((u,+x)^y\) nach steigenden Potenzen der Differenz \(x\) entwickeln kann, \Sp{niemals} convergirt, wenn \(y\) keine ganze Zahl ist. Es erscheint mir nicht unangemessen, auf die Rechtfertigung beider Behauptungen näher einzugehen.

\NFolio{WE86}{235}Zu dem Ende stelle ich noch einige Sätze über die Convergenz der unendlichen Reihen zusammen, welche hier, sowie auch im Folgenden, zur Anwendung kommen.

1) Hat man eine unenliche\Sic{251} Reihe von der Form
\[\sum a_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots,\]
hat,\Sic{252} wo \(x\), \(y\), \(\ldots\) veränderliche Grössen sind und \(\alpha\), \(\beta\), \(\ldots\) ganze Zahlen, von denen jede, unabhängig von den andern, alle Werthe von \(0\) bis \(+\infty\) durchläuft, und es bleiben die absoluten Beträge der Glieder der Reihe, wie gross auch \(\alpha\), \(\beta\), \(\ldots\) werden mögen, sämmtlich kleiner als eine angebbare Grösse, wenn für \(x\), \(y\), \(\ldots\) bestimmte Werthe \(x_0\), \(y_0\), \(\ldots\) gesetzt werden; so convergirt die Reihe für alle Werthe von \(x\), \(y\), \(\ldots\), die ihrem absoluten Betrage nach beziehlich kleiner als \(x_0\), \(y_0\), \(\ldots\) sind, und zwar unbedingt.\Fn{Eine Reihe soll \Sp{unbedingt} convergent genannt werden, wenn sie bei \Sp{jeder beliebigen} Anordnung ihrer Glieder convergirt. Dazu ist erforderlich und hinreichend, dass die Reihe der absoluten Beträge ihrer Glieder eine endliche Summe habe.}

Bezeichnet man nämlich die absoluten Beträge von
\[a_{\alpha,\beta,\ldots},\quad x, y, \ldots,\quad x_0, y_0, \ldots,\]
durch
\[A_{\alpha,\beta,\ldots},\quad \xi, \eta, \ldots,\quad \xi_0, \eta_0, \ldots,\]
so lässt sich, der Voraussetzung nach, eine (positive) Grösse \(G\) angeben, die grösser ist als
\[A_{\alpha,\beta,\ldots}\xi_0^\alpha\eta_0^\beta\ldots,\]
welche Werthe auch \(\alpha\), \(\beta\), \(\ldots\) haben mögen. Alsdann ist der absolute Betrag von \(a_{\alpha,\beta,\ldots}\) kleiner als \(G\xi_0^{-\alpha}\eta_0^{-\beta}\ldots\), also der absolute Betrag von \(a_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots\) kleiner als \(G\xi_0^{-\alpha}\eta_0^{-\beta}\ldots\xi^\alpha\eta^\beta\ldots\), und daher die Summe von beliebig vielen Gliedern der betrachteten Reihe dem absoluten Betrage nach kleiner als
\[\sum G\xi_0^{-\alpha}\eta_0^{-\beta}\ldots\xi^\alpha\eta^\beta\ldots=\frac{G}{\left(1-\frac{\xi}{\xi_0}\right)\left(1-\frac{\eta}{\eta_0}\right)\ldots},\]
wofern \(\xi<\xi_0\), \(\eta<\eta_0\), \(\ldots\), wodurch der aufgestellte Satz erwiesen ist.

\NFolio{WE86}{236}2) Es seien die Glieder einer unendlichen Reihe
\[\varphi, \varphi', \varphi''\ldots\]
Functionen beliebig vieler Veränderlichen \(x\), \(y\), \(\ldots\), die sich nach ganzen positiven Potenzen von \(x\), \(y\), \(\ldots\) in Reihen entwickeln lassen. Ferner sollen \(\psi\), \(\psi'\), \(\psi''\), \(\ldots\) diejenigen Reihen bezeichnen, in welche die Reihen-Ausdrücke von \(\varphi\), \(\varphi'\), \(\varphi''\), \(\ldots\) dadurch übergehen, dass jeder Coëfficient derselben durch seinen absoluten Betrag ersetzt wird.

Wenn nun für bestimmte positive Werthe \(\xi_0\), \(\eta_0\), \(\ldots\) von \(x\), \(y\), \(\ldots\) jede einzelne der Reihen \(\psi\), \(\psi'\), \(\psi''\), \(\ldots\) und ebenso ihre Summe
\[\psi+\psi'+\psi''+\cdots\]
convergirt, so convergirt auch die Summe
\[\varphi+\varphi'+\varphi''+\cdots,\]
für alle Werthe von \(x\), \(y\), \(\ldots\), die ihrem absoluten Betrage nach nicht grösser als beziehlich \(\xi_0\), \(\eta_0\), \(\ldots\) sind. Bezeichnet man in den Reihen-Ausdrücken von \(\varphi\), \(\varphi'\), \(\varphi''\), \(\ldots\) die Coëfficienten von \(x^\alpha y^\beta\ldots\) beziehlich durch \(a_{\alpha,\beta,\ldots}\), \(a_{\alpha,\beta,\ldots}'\), \(a_{\alpha,\beta,\ldots}''\), \(\ldots\) und setzt
\[a_{\alpha,\beta,\ldots}+a_{\alpha,\beta,\ldots}'+a_{\alpha,\beta,\ldots}''+\cdots=A_{\alpha,\beta,\ldots},\]
so hat jede der Grössen \(A_{\alpha,\beta,\ldots}\) einen endlichen Werth, und es ist für die genannten Werthe von \(x\), \(y\), \(\ldots\) die Reihe
\[\sum A_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots\]
nicht nur convergent, sondern auch gleich der Summe
\[\varphi+\varphi'+\varphi''+\cdots\]

Dieser Satz ergiebt sich unmittelbar aus dem vorhergehenden und aus dem Begriffe einer \Sp{unbedingt} convergenten Reihe.

\NFolio{WE86}{237}3) Wenn von den beiden Reihen
\[\begin{aligned} \varphi&=\sum a_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots \\ \varphi_1&=\sum b_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots \end{aligned}\]
jede für alle Werthe von \(x\), \(y\), \(\ldots\), die dem absoluten Betrage nach kleiner als beziehlich \(\xi_0\), \(\eta_0\), \(\ldots\) sind, convergirt, so ergiebt sich aus dem vorhergehenden Satze, dass auch die Reihen
\[\begin{aligned} &\sum(a_{\alpha,\beta,\ldots}\pm b_{\alpha,\beta,\ldots})x^\alpha y^\beta\ldots \\ &\sum(a_{\alpha',\beta',\ldots}b_{\alpha'',\beta'',\ldots}x^\alpha y^\beta\ldots),\quad(\alpha'+\alpha''=\alpha, \beta'+\beta''=\beta, \ldots) \end{aligned}\]
für dieselben Werthe von \(x\), \(y\), \(\ldots\) convergent sind, und beziehlich die Summe, die Differenz und das Product von \(\varphi\) und \(\varphi_1\) darstellen.

\noindent Daraus ergiebt sich, als weitere Folgerung:

4) Wenn \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) beliebig viele Functionen von \(x\), \(y\), \(\ldots\) sind, die sich nach ganzen positiven Potenzen dieser Grössen in Reihen entwickeln lassen, und \(F\) ist eine ganze rationale Function von \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), so ist die Reihe, welche aus \(F\) durch Substitution jener Reihen für \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) und durch formelle Entwickelung nach Potenzen von \(x\), \(y\), \(\ldots\) hervorgeht, stets \Sp{unbedingt convergent} und ihre Summe gleich \(F\) für alle diejenigen Werthe von \(x\), \(y\), \(\ldots\), für welche die Entwickelungen von \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) sämmtlich unbedingt convergiren.

5) Ist aber \(F\) eine Function von \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), die sich in eine \Sp{unendliche} Reihe
\[\sum C_{\alpha,\beta,\gamma,\ldots}\varphi^\alpha\varphi_1^\beta\varphi_2^\gamma\ldots\]
entwickeln lässt, und man setzt statt \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) ihre Reihen-Ausdrücke, so gelten hinsichtlich der Convergenz der Reihe, die man aus der vorstehenden durch Entwickelung derselben nach Potenzen von \(x\), \(y\), \(\ldots\) erhält, folgende Bestimmungen.

A) Es convergire die ursprüngliche Reihe für \(F\), sobald \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) ihrem absoluten Betrage nach kleiner sind als beziehlich \(\rho\), \(\rho_1\), \(\rho_2\), \(\ldots\), und es seien \(\psi\), \(\psi_1\), \(\psi_2\), \(\ldots\) die Reihen, in welche \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) übergehen, wenn man jeden Coëfficienten der letzteren durch seinen absoluten Betrag ersetzt; ferner sei \(f(x,y,\ldots)\) die Reihe, in \NFolio{WE86}{238}welche \(F\) durch die angegebene Substitution übergeht, und \(\xi\), \(\eta\), \(\ldots\) seien wieder die absoluten Beträge von \(x\), \(y\), \(\ldots\); alsdann convergirt \(f(x,y,\ldots)\) und es besteht die Gleichung
\[F(\varphi,\varphi_1,\varphi_2,\ldots)=f(x,y,\ldots)\]
jedenfalls für alle Werthe von \(x\), \(y\), \(\ldots\), die den Bedingungen
\[\psi(\xi,\eta,\ldots)<\rho,\quad\psi_1(\xi,\eta,\ldots)<\rho_1,\quad\psi_2(\xi,\eta,\ldots)<\rho_2,\quad\ldots\]
Genüge leisten. Wenn daher \(\varphi(0,0,\ldots)\), \(\varphi_1(0,0,\ldots)\), \(\varphi_2(0,0,\ldots)\), \(\ldots\) ihrem absoluten Betrage nach kleiner als beziehlich \(\rho\), \(\rho_1\), \(\rho_2\), \(\ldots\) sind, so wird die Reihe \(f(x,y,\ldots)\) wenigstens für ale\Sic{253} Werthe von \(x\), \(y\), \(\ldots\), deren absolute Beträge gewisse Grenzen nicht überschreiten, convergiren.

B) Convergirt die Reihe, in welche \(F\) nach Potenzen von \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) entwickelt werden kann, für alle Werthe dieser Grössen, so convergirt die Reihe \(f(x,y,\ldots)\) und es besteht die Gleichung
\[f(x,y,\ldots)=F(\varphi,\varphi_1,\varphi_2,\ldots)\]
für alle diejenigen Werthe von \(x\), \(y\), \(\ldots\), für welche die Reihen-Entwickelungen von \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) sämmtlich unbedingt convergiren.

\Sp{Anm.} Es ist wohl zu bemerken, dass die vorstehenden Sätze (2--5) nicht unbedingt \Sp{umgekehrt} werden dürfen; man darf also z. B. nicht behaupten, in dem zuletzt betrachteten Falle convergire \(f(x,y,\ldots)\) \Sp{nur} für solche Werthe von \(x\), \(y\), \(\ldots\), für welche die Entwickelungen von \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) sämmtlich convergiren. Die Sätze geben daher, obgleich sie sich bei vielen Untersuchungen nützlich erweisen, keineswegs die wahren Kriterien, nach welchen über die Convergenz von Reihen, die nach ganzen positiven Potenzen einer oder mehrerer Veränderlichen fortschreiten, entschieden werden kann. Diese Kriterien müssen vielmehr aus einer andern Quelle abgeleitet werden; wie ich dies bei einer andern Gelegenheit zu zeigen gedenke.

Ich betrachte jetzt, um den ersten der oben angegebenen Sätze zu beweisen, die Function \(Fc(u)\), und beschränke die Veränderlichkeit von \(u\) zunächst auf solche Werthe, deren absoluter Betrag kleiner als eine beliebig angenommene ganze positive Zahl \(m\) ist.

\NFolio{WE86}{239}Man hat
\[Fc(u)=u\prod_{\alpha=1}^{\alpha=m-1}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}\prod_{\alpha=m}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}\]
Setzt man nun
\[\prod_{\alpha=m}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}=\prod_{\alpha=0}^{\alpha=+\infty}\left\{\left(\frac{\alpha+m}{\alpha+m+1}\right)^u\left(1+\frac{u}{\alpha+m}\right)\right\}=\varphi(u,m),\]
so ist
\[\begin{aligned} \log\varphi(u,m)&=\sum_{\alpha=0}^{\alpha=+\infty}\left\{-u\log\left(1+\frac{1}{\alpha+m}\right)+\log\left(1+\frac{u}{\alpha+m}\right)\right\} \\ &=\sum_{\alpha=0}^{\alpha=+\infty}\left\{\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(-1)^{\mathfrak{a}}(u^{\mathfrak{a}}-u)}{\mathfrak{a}(\alpha+m)^{\mathfrak{a}}}\right\} \end{aligned}\]
Es sei ferner
\[\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(-1)^{\mathfrak{a}}(u^{\mathfrak{a}}-u)}{\mathfrak{a}(m+\alpha)^{\mathfrak{a}}}=\varphi_\alpha(u)\]
und
\[\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(u^{\mathfrak{a}}+u)}{\mathfrak{a}(m+\alpha)^{\mathfrak{a}}}=\psi_\alpha(u),\]
so dass \(\psi_\alpha(u)\) aus der Reihe \(\varphi_\alpha(u)\) dadurch hervorgeht, dass man in dieser jeden Coëfficienten durch seinen absoluten Betrag ersetzt. Dann wird sich nach dem zweiten der vorstehenden Sätze
\[\log\varphi(u,m)=\varphi_1(u)+\varphi_2(u)\Sic{254}+\cdots+\varphi_n(u)+\cdots\]
nach Potenzen von \(u\) in eine convergirende Reihe entwickeln lassen, wenn die Summe
\[\sum_{\alpha=0}^{\alpha=+\infty}\psi_\alpha(u)=\sum_{\alpha=0}^{\alpha=+\infty}\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{u^{\mathfrak{a}}+u}{\mathfrak{a}(m+\alpha)^{\mathfrak{a}}}\]
für jeden positiven Werth von \(u\), der kleiner als \(m\) ist, einen endlichen Werth hat. Dies ist in der That der Fall.

\NFolio{WE86}{240}Es ist nämlich
\[\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{(m+\alpha)^{\mathfrak{a}}}=\frac{1}{m^{\mathfrak{a}}}\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{\left(1+\frac{\alpha}{m}\right)^{\mathfrak{a}}},\]
und wenn man in der letzteren Summe das \((n+1)\)te Glied durch \(t_n\) bezeichnet:
\[\frac{t_n}{t_{n-1}}=\frac{\left(1+\frac{n-1}{m}\right)^{\mathfrak{a}}}{\left(1+\frac{n}{m}\right)^{\mathfrak{a}}}=\frac{\left(1+\frac{m-1}{n}\right)^{\mathfrak{a}}}{\left(1+\frac{m}{n}\right)^{\mathfrak{a}}}=1-\frac{\mathfrak{a}}{n}+\cdots,\]
also wenn
\[\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{\left(1+\frac{\alpha}{m}\right)^{\mathfrak{a}}}=s_{\mathfrak{a}}\]
gesetzt wird, für \(\mathfrak{a}>1\) nach (\Go{or-B7-s5}{§ 5}, \Go{or-eq-820-VII}{VII}, 2) \(s_{\mathfrak{a}}\) eine endliche Grösse, die abnimmt, wenn \(\mathfrak{a}\) wächst; woraus, da
\[\sum_{\alpha=0}^{\alpha=+\infty}\psi_\alpha(u)=\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(u^{\mathfrak{a}}+u)s_{\mathfrak{a}}}{\mathfrak{a}m^{\mathfrak{a}}}\]
ist, das Behauptete unmittelbar folgt.

Nach dem fünften der obigen Sätze (Art. B.) lässt sich nun von den beiden Factoren, in die \(Fc(u)\) zerlegt ist, der zweite, welcher gleich
\[e^{\log\varphi(u,m)}\]
ist, nach ganzen positiven Potenzen von \(u\) in eine Reihe entwickeln, die sicher für jeden der betrachteten Werthe von \(u\) convergirt; der erste Factor aber ist durch eine \Sp{beständig} convergirende Reihe von derselben Form darstellbar. Es ergiebt sich also, nach dem dritten der angeführten Sätze, für \(Fc(u)\) eine nach ganzen positiven Potenzen von \(u\) fortschreitende Reihe, welche jedenfalls convergirt, wenn der absolute Betrag von \(u\) kleiner als \(m\) ist. Die Coëfficienten dieser Reihe sind aber von \(m\) unabhängig; da man nun diese Zahl beliebig gross annehmen kann, so muss die in Rede stehende Reihe für \Sp{jeden} endlichen Werth von \(u\) convergiren; w. z. b. w.

Was den \Sp{zweiten} der obigen Sätze angeht, so bemerke ich zunächst Folgendes.

\NFolio{WE86}{241}Wenn \(y\) eine positive ganze Zahl ist, so kann die Facultät \((u,+x)^y\) in eine endliche Reihe von der Form
\[u^y\left\{1+(y)_1\frac{x}{u}+(y)_2\frac{x^2}{u^2}+\cdots\right\}\]
entwickelt werden, wo sich die Coëfficienten \((y)_1\), \((y)_2\), \(\ldots\) als ganze Functionen von \(y\) darstellen lassen. Nimmt man für \(y\) eine beliebige Grösse an, so verwandelt sich die vorstehende Formel in eine unendliche Reihe. Ist \(y\) eine negative ganze Zahl, so lässt sich leicht zeigen, dass diese Reihe für alle Werthe von \(u\), \(x\), bei denen der absolute Betrag von \(\frac{x}{u}\) unter einer bestimmten, von \(y\) abhängigen Grenze liegt, convergirt und ebenfalls gleich \((u,+x)^y\) ist. Man hat nun angenommen, dies müsse auch für nicht ganzzahlige Werthe von \(y\) der Fall sein, und es hat namentlich \Sp{Öttinger} in der oben (S. 189) angeführten Abhandlung bei seinen Deductionen die in Rede stehende Reihe vielfach benutzt. Aus den nachstehenden Betrachtungen erhellt indessen, dass die Reihe, wofern \(y\) \Sp{keine ganze} Zahl ist, \Sp{niemals} convergirt, welche Werthe man auch den Grössen \(u\), \(x\), beilegen möge.

Wenn eine Reihe von der Form
\[\sum_{\alpha=-\infty}^{\alpha=+\infty}a_\alpha x^\alpha,\]
wo \(\alpha\) eine veränderliche ganze Zahl bedeutet, für jeden Werth von \(x\), dessen absoluter Betrag zwischen zwei Grenzen \(a\) und \(b\) liegt, convergirt, so giebt es, wofern man \(x\) auf irgend einen, ganz \Sp{innerhalb} des Convergenzgebietes der Reihe liegenden Bereich beschränkt, in demselben stets nur eine \Sp{endliche} Anzahl von Werthen, für welche die Reihe den Werth Null annimmt. Der strenge Beweis dieses Satzes, von dem man bei manchen Untersuchungen Gebrauch machen kann, lässt sich aus den oben aufgestellten Convergenz-Sätzen ableiten; was ich jedoch hier der Kürze wegen übergehe.

Dies vorausgesetzt, werde in der obigen Reihe (was unbeschadet der Allgemeinheit geschehen kann) \(x=1\) gesetzt, für \(y\) irgend ein bestimmter Werth angenommen, und unter \(u\) zunächst eine \Sp{positive} reelle Grösse verstanden. Angenommen nun, die Reihe convergire für irgend einen \NFolio{WE86}{242}bestimmten Werth \(u_0\) von \(u\), so wird dies auch für jeden grösseren Werth der Fall sein und es ist unter der Bedingung, dass \(u\) zwischen den Grenzen \(u_0\) und \(+\infty\) angenommen und bei der Bestimmung der Potenz \(u^y\) dem Logarithmus von \(u\) sein reeller Werth beigelegt werde,
\[\varphi(u)=u^y\{1+(y)_1u^{-1}+(y)_2u^{-2}+\cdots\}\]
eine eindeutige und continuirliche Function der Grösse \(u\).

Wenn \(y\) eine \Sp{ganze positive} Zahl ist, so hat man
\[\varphi(u+1)=\frac{u+y}{u}\varphi(u),\]
also
\[(u+y)\{u^y+(y)_1u^{y-1}+(y)_2u^{y-2}+\cdots\}=u\{(u+1)^y+(y)_1(u+1)^{y-1}+\cdots\}.\]
Entwickelt man, \(y\) als eine unbestimmte Grösse betrachtend, beide Seiten dieser Gleichung in Reihen, die nach fallenden Potenzen von \(u\) fortschreiten, so müssen die Coëfficienten der einen Reihe den gleichstelligen der anderen Reihe für alle positiven ganzzahligen Werthe von \(y\) gleich sein; woraus folgt, dass sie \Sp{identisch} einander gleich sein werden, weil sie nämlich sämmtlich ganze rationale Functionen von \(y\) sind. (In der That gelangt man, wenn man die angedeutete Rechnung ausführt, zu den bekannten Ausdrücken von \((y)_1\), \((y)_2\), \(\ldots\)). Mithin muss die in der vorstehenden Gleichung ausgesprochene Relation
\[\varphi(u+1)=\frac{u+y}{u}\varphi(u)\]
gelten, sobald nur die genannten Reihen beide convergiren; was bei den obigen Annahmen sicher der Fall ist, wenn \(u\) nicht nur \(>u_0\), sondern auch \(>1\) ist.

Aus dieser Relation ergiebt sich, wenn \(n\) eine beliebige positive ganze Zahl bezeichnet,
\[\varphi(u)=\frac{u(u+1)\ldots(u+n-1)}{(u+y)(u+y+1)\ldots(u+y+n-1)}\varphi(u+n)\] \NFolio{WE86}{243}oder, wenn \(F(u,n)\) dieselbe Bedeutung hat wie im Anfange des \Go{or-B7-s6}{§ 6},
\[\varphi(u)=\frac{F(u,n)}{F(u+y,n)}\frac{\varphi(u+n)}{(u+n)^y}.\]

Es ist aber
\[\operatorname*{Lim.}_{n=\infty}\frac{\varphi(u+n)}{(u+n)^y}=1,\]
und daher (\Go{or-B7-s6}{§ 6}, Gleichung \Go{or-eq-843-46}{46)}
\[\varphi(u)=\frac{Fc(u)}{Fc(u+y)},\]
wenigstens für jeden Werth von \(u\), der \(>u_0\) und zugleich \(>1\) ist.

Aus dieser Gleichung folgt, wenn man
\[\varphi_1(u)=1+(y)_1u^{-1}+(y)_2u^{-2}+\cdots\]
setzt,
\[\begin{gathered} \frac{1}{Fc(u)}\frac{dFc(u)}{du}-\frac{1}{Fc(u+y)}\frac{dFc(u+y)}{du}=\frac{y}{u}+\frac{1}{\varphi_1(u)}\frac{d\varphi_1(u)}{du}, \\ \varphi_1(u)\left(Fc(u+y)\frac{dFc(u)}{du}-Fc(u)\frac{dFc(u+y)}{du}\right)-Fc(u)Fc(u+y)\left(\frac{y}{u}\varphi_1(u)+\frac{d\varphi_1(u)}{du}\right)=0. \end{gathered}\]

Der Ausdruck auf der linken Seite der letzten Gleichung lässt sich nun in eine nach ganzen (positiven und negativen) Potenzen von \(u\) fortschreitende Reihe entwickeln, welche jedenfalls convergirt, wenn der absolute Betrag von \(u\) grösser als \(u_0\) ist; die Coëfficienten dieser Reihe müssen aber, da die Gleichung für jeden zwischen bestimmten Grenzen liegenden reellen Werth von \(u\) gilt, nach dem oben angeführten Hülfssatze sämmtlich gleich Null sein.

Daraus folgt, \Sp{dass die vorstehende Gleichung für jeden (reellen oder complexen) Werth von \(u\), dessen absoluter Betrag grösser als \(u_0\) ist, besteht.} Dies ist aber nur möglich, wenn \(y\) eine ganze Zahl ist. Nimmt man nämlich eine ganze positive Zahl \(n\), die \(>u_0\) ist, so an, dass \(\varphi_1(-n)\) einen von Null verschiedenen Werth erhält, und setzt \(u=-n\), so reducirt sich die linke Seite der Gleichung auf
\[\varphi_1(-n)Fc(-n+y)\left(\frac{dFc(u)}{du}\right)_{u=-n},\] \NFolio{WE86}{244}und dies Product hat stets einen von Null verschiedenen Werth, wenn \(y\) keine ganze Zahl ist.

Hiernach ist die Annahme, dass die Reihe
\[u^y\{1+(y)_1u^{-1}+(y)_2u^{-2}+\cdots\},\]
wenn der Grösse \(y\) ein nicht ganzzahliger Werth beigelegt wird, für irgend einen endlichen Werth von \(u\) convergire, \Sp{unstatthaft}.

Damit soll jedoch keineswegs behauptet werden, dass die Differenz zwischen \((u,+1)^y\) und der Summe mehrerer der ersten Glieder der vorstehenden Reihe, wenn \(u\) ohne Ende wächst, nicht kleiner werden könne, als jede gegebene Grösse. Indessen leuchtet ein, dass sich aus der in Rede stehenden Reihe hinsichtlich der Facultät \((u,+x)^y\), namentlich was das Verhalten derselben betrifft, wenn der Quotient \(\frac{x}{u}\) unendlich klein wird, ohne Betrachtung des Ergänzungsgliedes, welches der Reihe hinzuzufügen ist, sobald man sie mit irgend einem Gliede abbricht, durchaus keine sicheren Schlüsse ziehen lassen. Ein brauchbarer Ausdruck für dieses Ergänzungsglied dürfte sich aber nur mit Schwierigkeit ermitteln lassen.

\Head{\SecKey{B7-s8}8.}
Ich gehe jetzt zu den Entwickelungen von
\[(u+k,+x)^y\text{ und }(u+k,-x)^y,\]
sowie von
\[\log(u,+x)^y\text{ und }\log(u,-x)^y\]
über, welche in dem erwähnten \Sp{Crelle}'schen „Mémoire“ aus der daselbst als \Sp{allgemeine Taylor}'sche Reihe aufgestellten Entwickelungsformel hergeleitet worden sind. In der Gestalt, wie diese Entwickelungen dort gegeben sind, ist ihre Richtigkeit ausser Frage, indem sie \Sp{identische} Umgestaltungen der darzustellenden Functionen sind, und dem allgemeinen \(n\)ten Gliede jedesmal der ergänzende \Sp{Rest} beigefügt ist. Anwendbar sind sie jedoch nur, insofern sich dieses Ergänzungsglied der Grenze Null nähert, wenn \(n\) ohne Ende zunimmt. Ob dies der Fall sei, lässt sich in den meisten Fällen aus der Betrachtung des Ergänzungsgliedes selbst nur schwer erkennen, (es dürfte vielleicht möglich sein, den in Rede stehenden Rest durch ein \Sp{bestimmtes Integral} \NFolio{WE86}{245}auszudrücken, welches eine leichtere Beurtheilung seines Betrages zuliesse), indem der am angeführten Orte zu diesem Zwecke aufgestellte Satz, wie es von dem Verfasser selbst in einer späteren Abhandlung über denselben Gegenstand bemerkt worden ist, nur dann gilt, wenn die Reihe mit irgend einem Gliede \Sp{abbricht}. Aus dem blossen Umstande aber, dass die Summe der \(n\) ersten Glieder, wenn \(n\) ohne Ende wächst, sich einer bestimmten endlichen Grenze nähert, lässt sich bei einer Reihe von dieser Form nicht schliessen, dass sie der zu entwickelnden Grösse \Sp{gleich} sei. Denn gesetzt, es bestehe für eine bestimmte Function \(F(x)\) und für alle einem gewissen continuirlichen Bereiche angehörigen Werthe von \(x\) und \(x+k\) wirklich die Gleichung
\[F(x+k)=F(x)+\sum_{\nu=1}^{\nu=+\infty}\left\{\frac{(k,-\alpha)^\nu}{(1,+1)^\nu}\frac{\Delta^\nu F(x)}{\alpha^\nu}\right\},\]
wo \(\alpha\) eine Constante bedeutet und \(\Delta x=\alpha\) zu nehmen ist; so sei \(\psi(x)\) eine der Bedingung
\[\psi(x+\alpha)=\psi(x)\]
genügende Function und
\[F_1(x)=\psi(x)F(x).\]
Dann convergirt, indem
\[\Delta^\nu F_1(x)=\psi(x)\Delta^\nu F(x)\]
ist, für die genannten Werthe von \(x\) und \(x+k\) auch die Reihe
\[F_1(x)+\sum_{\nu=1}^{\nu=+\infty}\left\{\frac{(k,-\alpha)^\nu}{(1,+1)^\nu}\frac{\Delta^\nu F_1(x)}{\alpha^\nu}\right\};\]
dieselbe ist aber gleich \(\psi(x)F(x+k)\), also nur dann gleich \(F_1(x+k)\), wenn
\[\psi(x+k)=\psi(x)\]
ist, was bei einem bestimmten Werthe von \(x\) nicht für alle einem continuirlichen Bereiche angehörigen Werthe von \(k\) stattfinden kann.

Wenngleich hiernach die Benutzung der in Rede stehenden Entwickelungsformel in den meisten Fällen nicht ohne Schwierigkeit ist, so bleibt sie doch jedenfalls ein treffliches Mittel, um für manche Functionen \NFolio{WE86}{246}auf einem natürlichen und directen Wege Reihen-Ausdrücke zu erlangen, von denen man, nachdem sie gefunden worden sind, in vielen Fällen ohne Schwierigkeit nachweisen kann, dass sie die zu entwickelnden Grössen wirklich darstellen.

Für die Function \((u,+x)^y\) hat man, wenn man das Zeichen \(\Delta\) auf \(u\) bezieht und \(\Delta u=x\) setzt:
\[\Delta(u,+x)^y=yx\frac{(u,+x)^y}{u}.\]
Aber es ist
\[(u+x,+x)^{y-1}=(u+x,+x)^{-1}(u,+x)^y=\frac{(u,+x)^y}{u},\]
also
\[\Delta(u,+x)^y=yx(u+x,+x)^{y-1}.\tag{85.}\]
Durch mehrmalige Wiederholung derselben Operation folgt hieraus:
\[\Delta^n(u,+x)^y=x^n(y,-1)^n(u+nx,+x)^{y-n}.\tag{86.}\]
Aber es ist
\[(u+nx,+x)^{y-n}=(u+nx,+x)^{-n}(u,+x)^y=\frac{(u,+x)^y}{(u,+x)^n},\]
also
\[\EqKey{or-eq-897-87}\Delta^n(u,+x)^y=x^n(y,-1)^n\frac{(u,+x)^y}{(u,+x)^n}.\tag{87.}\]

Für die Function \((u,-x)^y\) erhält man, wenn man in der ersten Formel \Go{or-eq-859-70}{(70)}
\[\frac{(u-x,-x)^y-(u,-x)^y}{(u,-x)^y}=-\frac{yx}{u}\]
\(u+x\) statt \(u\) setzt und \(\Delta u=x\) nimmt,
\[\Delta(u,-x)^y=\frac{yx}{u+x}(u+x,-x)^y=yx(u,-x)^{y-1},\] \NFolio{WE86}{247}woraus weiter
\[\begin{aligned} \Delta^n(u,-x)^y&=x^n(y,-1)^n(u,-x)^{y-n} \\ &=x^n(y,-1)^n\frac{(u,-x)^y}{(u-yx+x,+x)^n} \end{aligned}\tag{88.}\]
folgt.

Die angeführte Entwickelungsformel giebt nun
\[\begin{aligned} &(u+k,+x)^y \\ &=(u,+x)^y\left\{1+\frac{yk}{u}+\frac{y(y-1)}{1.2}\frac{k(k-x)}{u(u+x)}+\cdots+\frac{(y,-1)^n}{(1,+1)^n}\frac{(k,-x)^n}{(u,+x)^n}\right\}+R_n, \end{aligned}\tag{89.}\]
wo \(R_n\) das Ergänzungsglied bezeichnet, auf dessen Ausdruck es hier nicht weiter ankommt. Wenn \(y\) eine positive ganze Zahl ist, so bricht die Reihe mit dem \((y+1)\)ten Gliede ab und giebt den vollständigen Ausdruck für \((u+k,+x)^y\). In jedem andern Falle aber ist die Zahl ihrer Glieder unendlich, und es ist zu untersuchen:

\Sp{erstens}, unter welchen Bedingungen die Reihe dann eine endliche Summe habe; und

\Sp{zweitens}, ob diese Summe wirklich gleich \((u+k,+x)^y\) sei.

Es werde (für \(n=0\), \(1\), \(\ldots\) \(+\infty\))
\[\frac{(y,-1)^n}{(1,+1)^n}\cdot\frac{(k,-x)^n}{(u,+x)^n}=t_n\]
gesetzt; dann ist
\[\begin{aligned} \frac{t_n}{t_{n-1}}=\frac{y-n+1}{n}\frac{k-nx+x}{u+nx-x}&=\left(1-\frac{y-1}{n}\Sic{255}\right)\left(1-\frac{k+x}{nx}\right)\left(1+\frac{u+x}{nx}\Sic{256}\right)^{-1} \\ &=1-\frac{y+\frac{u+k}{x}-1}{n}\Sic{257}+\cdots \end{aligned}\]
Die Reihe \(\sum\limits_{\nu=0}^{\nu=+\infty}t_\nu\) hat daher nach dem Satze (\Go{or-B7-s5}{§ 5}, \Go{or-eq-820-VII}{VII}, 1\Sic{258}) eine endliche Summe, sobald der reelle Theil von
\[\frac{u+k}{x}+y\]
\Sp{positiv} ist.

\NFolio{WE86}{248}Nun ist, wenn \(x=1\) gesetzt wird,
\[\frac{(u+k,+1)^y}{(u,+1)^y}=\frac{(u,+1)^{y+k}}{(u,+1)^y(u,+1)^k}.\]
Bezeichnet man diesen Ausdruck durch \(\varphi(u)\), so ergiebt sich (nach Gleichung \Go{or-eq-855-57}{57)}
\[\varphi(u+1)=\frac{(u+y+k)u}{(u+y)(u+k)}\varphi(u)\]
und (nach Gleichung \Go{or-eq-855-58}{58)}
\[\operatorname*{Lim.}_{n=+\infty}\varphi(u+n)=1\]
Setzt man daher
\[\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{(y,-1)^\nu(k,-1)^\nu}{(1,+1)^\nu(u,+1)^\nu}\right\}=\varphi_1(u),\]
so ist zu untersuchen, ob bei bestimmten Werthen von \(y\), \(k\) für alle diejenigen Werthe von \(u\), für welche die Reihe convergirt, ebenfalls die Relation
\[\varphi_1(u+1)=\frac{(u+y+k)u}{(u+y)(u+k)}\varphi_1(u)\]
sich ergebe. Ist dies der Fall, so hat man
\[\frac{\varphi_1(u+1)}{\varphi(u+1)}=\frac{\varphi_1(u)}{\varphi(u)};\]
woraus weiter, für jeden ganzzahligen Werth von \(n\),
\[\frac{\varphi_1(u+n)}{\varphi(u+n)}=\frac{\varphi_1(u)}{\varphi(u)}\]
folgt. Daraus folgt, da auch \(\operatorname*{Lim.}\limits_{n=+\infty}\varphi_1(u+n)=1\) ist,
\[\varphi_1(u)=\varphi(u),\] \NFolio{WE86}{249}d. h. es besteht die Gleichung
\[\EqKey{or-eq-903-90}\begin{aligned} &\frac{(u,+1)^{y+k}}{(u,+1)^y(u,+1)^k} \\ &=1+\frac{yk}{u}+\frac{y(y-1)k(k-1)}{1.2.u(u+1)}+\frac{y(y-1)(y-2)k(k-1)(k-2)}{1.2.3.u(u+1)(u+1)}\Sic{259}+\cdots \end{aligned}\tag{90.}\]
für alle diejenigen Werthe von \(u\), \(y\), \(k\), bei denen \(u+y+k\) eine \Sp{postive\Sic{260}}, oder auch eine \Sp{complexe} Grösse mit \Sp{positivem} reellen Theile ist. Wird dann \(\frac{u}{x}\) statt \(u\) und \(\frac{k}{x}\) statt \(k\) gesetzt, so ergiebt sich die Richtigkeit der Gleichung
\[\EqKey{or-eq-903-91}\begin{aligned} &(u+k,+x)^y \\ &=(u,+x)^y\left\{1+\frac{yk}{u}+\frac{y(y-1)k(k-x)}{1.2.u(u+x)}+\frac{y(y-1)(y-2)k(k-x)(k-2x)}{1.2.3.u(u+x)(u+2x)}+\cdots\right\} \end{aligned}\tag{91.}\]
für die angegebenen Werthe von \(u\), \(x\), \(y\), \(k\), bei denen die Reihe convergirt.

Die fragliche Relation für \(\varphi_1(u)\) lässt sich aber folgendermassen erweisen.

Es ist, wenn man in dem obigen Ausdrucke \(t_\nu\) der Grösse \(x\) den Werth \(1\) beilegt,
\[\varphi_1(u)=\sum_{\nu=0}^{\nu=+\infty}t_\nu,\]
und aus dieser Gleichung ergiebt sich
\[\varphi_1(u+1)=u\sum_{\nu=0}^{\nu=+\infty}\frac{t_\nu}{u+\nu},\]
indem sich \(t_\nu\) in \(\frac{u}{u+\nu}t_\nu\) verwandelt, wenn \(u+1\) statt \(u\) gesetzt wird. Nun ist aber
\[\begin{aligned} t_{\nu+1}&=\frac{(y-\nu)(k-\nu)}{(\nu+1)(u+\nu)}t_\nu, \\ \frac{t_\nu}{u+\nu}&=\frac{\nu+1}{(y-\nu)(k-\nu)}t_{\nu+1}, \end{aligned}\]
also
\[\varphi_1(u+1)=\sum_{\nu=0}^{\nu=+\infty}\frac{(\nu+1)ut_{\nu+1}}{(y-\nu)(k-\nu)}=\sum_{\nu=1}^{\nu=+\infty}\frac{\nu ut_\nu}{(y-\nu+1)(k-\nu+1)}=\sum_{\nu=0}^{\nu=+\infty}\frac{\nu ut_\nu}{(y-\nu+1)(k-\nu+1)},\] \NFolio{WE86}{250}indem in der letzten Reihe das Glied, in welchem \(\nu=0\) ist, sich auf Null reducirt. Es ist aber
\[\frac{\nu u}{(y-\nu+1)(k-\nu+1)}=\frac{u(y+1)}{(k-y)(y-\nu+1)}+\frac{u(k+1)}{(y-k)(k-\nu+1)},\]
und daher
\[\varphi_1(u+1)=\sum_{\nu=0}^{\nu=+\infty}\frac{u(y+1)t_\nu}{(k-y)(y-\nu+1)}+\sum_{\nu=0}^{\nu=+\infty}\frac{u(k+1)t_\nu}{(y-k)(k-\nu+1)},\]
Ferner ist
\[(y-\nu)t_\nu=\frac{(\nu+1)(u+\nu)}{k-\nu}t_{\nu+1},\]
also
\[\sum_{\nu=0}^{\nu=+\infty}(y-\nu)t_\nu=\sum_{\nu=0}^{\nu=+\infty}\frac{(\nu+1)(u+\nu)t_{\nu+1}}{k-\nu}=\sum_{\nu=0}^{\nu=+\infty}\frac{\nu(u+\nu-1)t_\nu}{k-\nu+1},\]
mithin
\[\sum_{\nu=0}^{\nu=+\infty}\left(y-\nu-\frac{\nu(u+\nu-1}{k-\nu+1}\Sic{261}\right)t_\nu=0.\]
Aber es ist
\[y-\nu-\frac{\nu(u+\nu-1)}{k-\nu+1}=(u+y+k)-\frac{(k+1)(u+k)}{k-\nu+1},\]
mithin
\[\sum_{\nu=0}^{\nu=+\infty}(u+y+k)t_\nu-\sum_{\nu=0}^{\nu=+\infty}\frac{(k+1)(u+k)}{k-\nu+1}t_\nu=0,\]
oder
\[\sum_{\nu=0}^{\nu=+\infty}\frac{(k+1)t_\nu}{k-\nu+1}=\frac{u+y+k}{u+k}\varphi_1(u).\]
Vertauscht man in dieser Gleichung \(k\) und \(y\) mit einander, so erhält man weiter:
\[\sum_{\nu=0}^{\nu=+\infty}\frac{(y+1)t_\nu}{y-\nu+1}=\frac{u+y+k}{u+y}\varphi_1(u),\] \NFolio{WE86}{251}und durch Verbindung beider Gleichungen, indem
\[\sum_{\nu=0}^{\nu=+\infty}\frac{(k+1)t_\nu}{k-\nu+1}-\sum_{\nu=0}^{\nu=+\infty}\frac{(y+1)t_\nu}{y-\nu+1}=\frac{y-k}{u}\varphi_1(u+1)\]
ist, die zu beweisende Relation
\[\varphi_1(u+1)=\frac{u(u+y+k)}{(u+y)(u+k)}\varphi_1(u).\]

Die Formel \Go{or-eq-903-90}{(90)}, eine der wichtigsten in der Facultäten-Lehre, findet sich in der oben (Seite 225) erwähnten Abhandlung von \Sp{Gauss}, wenn auch in etwas anderer Form; ich habe sie hier hergeleitet, ohne die allgemeinen Relationen, aus denen sie dort hervorgeht, vorauszusetzen.

Die Reihe für \((u+k,-x)^y\) lässt sich auf ganz ähnliche Weise finden, noch leichter aber aus der vorhergehenden herleiten, indem nach der ersten Formel \Go{or-eq-862-82}{(82)}
\[(u+k,-x)^y=(u+k-(y-1)x,+x)^y\]
ist, und daher in \Go{or-eq-903-91}{(74\Sic{262})} nur \((u,+x)^y\) in \((u-(y-1)x,+x)^y=(u,-x)^y\) zu verwandeln und in der eingeklammerten Reihe \(u-(y-1)x\) statt \(u\) zu setzen ist. Da nun aber, nach \Go{or-eq-862-73}{(73)} u. \Go{or-eq-862-78}{(78)},
\[\frac{(u,-x)^y}{(u-(y-1)x,+x)^n}=\frac{(u,-x)^y}{(u-yx+nx,-x)^n}=(u,-x)^{y-n}\]
ist, so ergiebt sich
\[\begin{aligned} (u+k,-x)^y=(u,-x)^y&+y(u,-x)^{y-1}k+\frac{y(y-1)}{1.2}(u,-x)^{y-2}k(k-x) \\ &+\frac{y(y-1)(y-2)}{1.2.3}(u,-x)^{y-3}k(k-x)(k-2x)+\cdots \end{aligned}\tag{92.}\]
Dem Obigen zufolge gilt diese Reihe für alle Werthe von \(u\), \(x\), \(y\), \(k\), bei denen der reelle Theil von \(\frac{u-(y-1)x+k}{x}+y=\frac{u+k}{x}+1\) \Sp{positiv} ist.

\NFolio{WE86}{252}Dagegen ist die von \Sp{Kramp} u. A. aufgestellte Gleichung
\[(u+k,+1)^{y}=\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{(y,-1)^{\nu}}{(1,+1)^{\nu}}(u,+1)^{y-\nu}(k,+1)^{\nu}\right\},\]
zu welcher man gelangt, wenn man \((u+k,+1)^{y}\) auf ähnliche Weise, wie im Vorhergehenden entwickelt, aber \(\Delta u=-1\) setzt, im Allgemeinen \Sp{unrichtig}.

Weil nämlich
\[\begin{aligned}(u,+1)^{y-\nu}(k,+1)^{\nu}&=\frac{(u,+1)^{y}(k,+1)^{\nu}}{(u+y-\nu,+1)^{\nu}}\\&=\frac{(u,+1)^{y}(k,+1)^{\nu}}{(u+y-1,-1)^{y}}\Sic{263}=\frac{(u,+1)^{y}(-k,+1)^{\nu}}{(1-u-y,+1)^{\nu}}\Sic{264}\end{aligned}\]
ist, so hat in Folge der Gleichung \Go{or-eq-903-91}{(91)}, wenn in dieser \(1-u-y\) statt \(u\), ferner \(-k\) statt \(k\) und \(x=1\) gesetzt wird, sobald der reelle Theil von \(1-u-k\) \Sp{positiv} ist, die Reihe auf der Rechten der vorstehenden Gleichung den Werth
\[\frac{(u,+1)^{y}(1-u-y-k,+1)^{y}}{(1-u-y,+1)^{y}}=\frac{(u,+1)^{y}}{(-u,-1^{y}}\Sic{265}(-u-k,-1)^{y}.\]
Es ist aber\Fn{S. d. folg. §.}
\[\frac{(u,+1)^{y}}{(-u,-1)^{y}}=\frac{Fc(u)Fc(1-u)}{Fc(u+y)Fc(1-u-y)}=\frac{\sin(u\pi)}{\sin(u+y)\pi},\]
und es ergiebt sich demnach an Stelle der obigen Gleichung die folgende:
\[\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{(y,-1)^{\nu}}{(1,+1)^{\nu}}(u,+1)^{y-\nu}(k,+1)^{\nu}\right\}=\frac{\sin(u\pi)}{\sin(u+y)\pi}\frac{\sin(u+k+y)\pi}{\sin(u+k)\pi}(u+k,+1)^{y};\tag{93.}\]
wie dies bereits \Sp{Ohm}\Fn{System der Mathematik, Thl. 2, S. 89.} bemerkt hat.

Man hat hier ein treffendes Beispiel zu dem oben Gesagten, dass man beim Gebrauch der Formel
\[F(u+k)=F(u)+\frac{\Delta F(u)}{\Delta u}k+\frac{\Delta^{2}F(u)}{\Delta u^{2}}\frac{k(k-\Delta u)}{2}+\cdots+\frac{\Delta^{n}F(u)}{\Delta u^{n}}\frac{(k,-\Delta u)^{n}}{(1,+1)^{n}}+R_{n}\] \NFolio{WE86}{253}nicht schliessen dürfe, es sei \(R_{n}=0\) für \(n=\infty\), sobald die Summe der \(n\) ersten Glieder bei stets wachsendem Werthe von \(u\Sic{266}\) sich einer bestimmten Grenze nähert.

Aus \Go{or-eq-903-91}{(91)} folgt
\[\frac{1}{k}\left(\frac{(u+k,+x)^{y}}{(u,+x)^{y}}-1\right)=\frac{y}{u}+\frac{y(y-1)}{1.2}\frac{k-x}{u(u+x)}+\frac{y(y-1)(y-2)}{1.2.3}\frac{(k-x)(k-2x)}{u(u+x)(u+2x)}+\cdots.\]
Nimmt man nun an, es sei der reelle Theil\Sic{267} \(\frac{u}{x}+y\) \Sp{positiv}, und lässt \(k\) unendlich klein werden, so ergiebt sich:
\[\begin{aligned}\frac{\partial\log(u,+x)^{y}}{\partial u}&=\frac{y}{u}-\frac{y(y-1)}{1.2}\frac{x}{u(u+x)}+\frac{y(y-1)(y-2)}{1.2.3}\frac{2x^{2}}{u(u+x)(u+2x)}-\cdots\\&\quad+(-1)^{n-1}\frac{(y,-1)^{n}}{(1,+1)^{n}}\frac{(1,+1)^{n-1}}{(u,+x)^{n}}x^{n-1}+\cdots\\&=\frac{y}{u}-\frac{y(y-1)}{2}\frac{x}{u(u+x)}+\frac{y(y-1)(y-2)}{3}\frac{x^{2}}{u(u+x)(u+2x)}+\cdots\end{aligned}\tag{94.}\]
Nun folgt aber aus der Formel \Go{or-eq-897-87}{(87)}, wenn man in derselben \(n-1\) statt \(n\) und \(u+x\) statt \(u\) setzt:
\[\Delta^{n-1}(u+x,+x)^{y}=(y,-1)^{n-1}\frac{(u+x,+x)^{y}x^{n-1}}{(u+x,+x)^{n-1}},\text{ für }\Delta u=x,\tag{95.}\]
und hieraus, wenn man \(y=-1\) setzt:
\[\Delta^{n-1}\left(\frac{1}{u}\right)=(-1)^{n-1}\frac{(1,+1)^{n-1}x^{n-1}}{(u,+x)^{n}},\text{ für }\Delta u=x;\tag{96.}\]
folglich ist
\[\EqKey{or-eq-911-97}\begin{aligned}\frac{\partial\log(u,+x)^{y}}{\partial u}=\frac{y}{u}+\frac{y(y-1)}{1.2}\Delta\left(\frac{1}{u}\right)+\frac{y(y-1)(y-2)}{1.2.3}\Delta^{2}\left(\frac{1}{u}\right)+\cdots&\\+\frac{(y,-1)^{n}}{(1,+1)^{n}}\Delta^{n-1}\left(\frac{1}{u}\right)+\cdots&\end{aligned}\tag{97.}\]

\NFolio{WE86}{254}Legt man nun, bei gegebenen Werthen von \(x\), \(y\), der Grösse \(u\) nur solche Werthe bei, für welche nicht nur der reelle Theil von \(\frac{u}{x}+y\), sondern auch der reelle Theil von \(\frac{u}{x}\) positiv ist, so sind die Ausdrücke auf beiden Seiten dieser Gleichung stetige Functionen von \(u\), und man erhält durch Integration:
\[\EqKey{or-eq-912-98}\begin{aligned}\log(u,+x)^{y}=y\log u+\frac{y(y-1)}{1.2}\Delta\log u+\frac{y(y-1)(y-2)}{1.2.3}\Delta^{2}\log u+\cdots&\\+\frac{(y,-1)}{(1,+1)^{n}}\Sic{268}\Delta^{n-1}\log u+\cdots,&\end{aligned}\tag{98.}\]
in welcher Gleichung die Werthe der darin vorkommenden Logarithmen folgendermassen zu fixiren sind. Man bestimme den Werth von \(\log x\) so, dass \(e^{y\log x}\) gleich der in dem Ausdrucke \Go{or-eq-855-60}{(60.)} von \((u,+x)^{y}\) vorkommenden Potenz \(x^{y}\) ist. Ferner setze man, wenn \(w\) eine Grösse ist, für welche der reelle Theil von \(\frac{w}{x}\) einen positiven Werth hat,
\[\log w=\log x+\log\left(\frac{w}{x}\right)\]
und lege dem Logarithmus von \(\frac{w}{x}\) dessen Hauptwerth\Fn{Ist \(\xi\) eine positive und \(\eta\) eine beliebige reelle Grösse, so ist der Hauptwerth von \(\log(\xi+\eta i)\) gleich \(\frac{1}{2}\log(\xi^{2}+\eta^{2})+i\operatorname{arc.tg}\left(\frac{\eta}{\xi}\right)\), wo dem Logarithmus von \((\xi^{2}+\eta^{2})\) sein reeller Werth beizulegen und der Arcus zwischen \(-\frac{\pi}{2}\) und \(+\frac{\pi}{2}\) anzunehmen ist.} bei. Dann wird einer der Werthe von \(\log(u,+x)^{y}\) durch die Formel
\[y\log x+\log u-\log(u+xy)+\sum_{\alpha=1}^{\alpha=+\infty}\left\{\log(u+\alpha x)-\log(u+(y+\alpha x)\Sic{269})+y\cdot\log\left(1+\frac{1}{\alpha}\right)\right\}\]
(wo dem Logarithmus von \(1+\frac{1}{\alpha}\) sein reeller Werth beizulegen ist) dargestellt, und dieser wird durch die Gleichung \Go{or-eq-912-98}{(98)} gegeben, wenn man auch in dem Ausdrucke auf der Rechten die Werthe der Logarithmen
\[\log u,\log(u+x),\log(u+2x),\ldots,\] \NFolio{WE86}{255}aus denen die Glieder desselben zusammengesetzt sind, so, wie bestimmt worden ist, fixirt.

Auf diese Weise definirt, sind nämlich beide Seiten der genannten Gleichung stetige Functionen von \(u\), welche der Gleichung \Go{or-eq-911-97}{(97)} zufolge nur um eine von \(u\) unabhängige Grösse von einander verschieden sein können.

Setzt man ferner, unter \(\nu\) eine ganze positive Zahl verstehend, \(u=\nu x\), so werden die Grössen
\[\log(u,+x)^{y}-y\log u,\quad\Delta\log u,\quad\Delta^{2}\log u,\ldots\]
sämmtlich unendlich klein für einen unendlich grossen Werth von \(\nu\); es muss also die genannte Grösse gleich Null sein.

Da
\[(u,+x)^{y+\nu}=(u,+x)^{y}(u+yx,+x)^{\nu}=(u,+x)^{\nu}(u+\nu x,+x)^{y},\]
also
\[(u,+x)^{y}=\frac{(u,+x)^{\nu}}{(u+yx,+x)^{\nu}}(u+\nu x,+x)^{y}\]
ist, und man die ganze positive Zahl \(\nu\) so gross annehmen kann, dass die reellen Theile von
\[\frac{u}{x}+\nu\text{ und }\frac{u}{x}+\nu+y\]
beide positiv sind, so folgt, dass die Formel \Go{or-eq-912-98}{(98)} in allen Fällen zur Berechnung von \((u,+x)^{y}\) ausreicht.

Aus der Gleichung \((u,-x)^{y}=\frac{1}{(u+x,+x)^{-y}}\) ergiebt sich ferner, wenn die reellen Theile von
\[\frac{u}{x}+1,\text{ und }\frac{u}{x}+1-y\]
beide \Sp{positiv} sind:
\[\EqKey{or-eq-916-99}\begin{aligned}\log(u,-x)^{y}=y\log(u+x)-\frac{y(y+1)}{1.2}\Delta\log(u+x)+\frac{y(y+1)(y+2)}{1.2.3}\Delta^{2}\log(u+x)-\cdots&\\\cdots+(-1)^{n-1}\frac{(y,+1)^{n}}{(1,+1)^{n}}\Delta^{n-1}\log(u+x)+\cdots,&\end{aligned}\tag{99.}\]
wo wieder, wie in \Go{or-eq-911-97}{(97)}, \(\Delta u=x\) zu setzen ist.

\NFolio{WE86}{256}Ferner hat man
\[\begin{aligned}(u,-x)^{y-\nu}&=(u,-x)^{y}(u+yx,-x)^{-\nu}=\frac{(u,-x)^{y}}{(u+yx+x,+x)^{\nu}},\\(u,-x)^{y-\nu}&=(u,-x)^{-\nu}(u+\nu x,-x)^{y}=\frac{(u+\nu x,-x)^{y}}{(u+x,+x)^{\nu}},\end{aligned}\]
also
\[(u,-x)^{y}=\frac{(u+yx+x,+x)^{\nu}}{(u+x,+x)^{\nu}}(u+\nu x,-x)^{y},\tag{100.}\]
und es lässt sich wieder in allen Fällen \(\nu\) so gross annehmen, dass die Formel \Go{or-eq-916-99}{(99)} zur Berechnung von \((u,-x)^{y}\) benutzbar ist.

\Head{\SecKey{B7-s9}9.}
Um eine Anwendung der im vorhergehenden Paragraphen entwickelten Formeln zu geben, will ich daraus die Ausdrücke der \Sp{trigonometrischen} Functionen durch \Sp{Facultäten} herleiten.

Man hat, wenn \(\sin u=z\) gesetzt wird,
\[u=z+\frac{1}{2}\frac{z^{3}}{3}+\frac{1.3}{2.4}\frac{z^{5}}{5}+\frac{1.3.5}{2.4.6}\frac{z^{7}}{7}+\cdots,\]
für alle reellen Werthe von \(u\) zwischen den Grenzen \(-\frac{1}{2}\pi\) und \(+\frac{1}{2}\pi\), diese selbst nicht ausgeschlossen.

Substituirt man nun, unter \(m\) eine ganz beliebige (complexe) Grösse verstehend, den vorstehenden Ausdruck von \(u\) in die Reihe
\[1+(mi)u+(mi)^{2}\frac{u^{2}}{1.2}+(mi)^{3}\frac{u^{3}}{1.2.3}+\cdots=e^{mui},\]
und entwickelt dann die Formel nach Potenzen von \(z\), so muss die daraus hervorgehende Reihe, die von der Form
\[\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}z^{\alpha}=\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}\sin^{\alpha}u\] \NFolio{WE86}{257}ist, in Folge des Satzes (5, B. d. \Go{or-B7-s7}{§ 7}) ebenfalls für alle jene Werthe von \(u\) convergiren, und die Gleichung
\[e^{mui}=\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}\sin^{\alpha}u\]
bestehen.

Nachdem auf diese Weise die Bedingung, unter welcher die vorstehende Gleichung gilt, festgestellt ist, kann man sich zur Bestimmung der Coëfficienten \(a_{\alpha}\) irgend einer passenden Methode bedienen. Man erhält z. B. durch zweimaliges Differentiiren der Gleichung nach \(u\), indem
\[\begin{aligned}\frac{d\sin^{\alpha}u}{du}&=\alpha\sin^{\alpha-1}u\cos u,\\\frac{d^{2}\sin^{\alpha}u}{du^{2}}&=\alpha(\alpha-1)\sin^{\alpha-2}u\cos^{2}u-\alpha\sin^{2}\Sic{270}u,\\&=\alpha(\alpha-1)\sin^{\alpha-2}u-\alpha^{2}\sin^{\alpha}u\end{aligned}\]
ist,
\[\begin{aligned}-m^{2}e^{mui}&=\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}(\alpha(\alpha-1)\sin^{\alpha-2}u-\alpha^{2}\sin^{\alpha}u)\\&=\sum_{\alpha=0}^{\alpha=+\infty}((\alpha+2)(\alpha+1)a_{\alpha+2}\sin^{\alpha}u)-\sum_{\alpha=0}^{\alpha=+\infty}(\alpha^{2}a_{\alpha}\sin^{\alpha}u),\end{aligned}\]
oder
\[e^{mui}=\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{m^{2}}(\alpha^{2}a_{\alpha}-(\alpha+1)(\alpha+2)a_{\alpha+2})\sin^{\alpha}u;\]
es muss also
\[\frac{1}{m^{2}}(\alpha^{2}a_{\alpha}-(\alpha+1)(\alpha+2)a_{\alpha+2})=a_{\alpha},\quad(\alpha=0,1,\cdots+\infty)\]
oder
\[a_{\alpha+2}=\frac{\alpha^{2}-m^{2}}{(\alpha+1)(\alpha+2)}\Sic{271}\]
sein.

\NFolio{WE86}{258}Hieraus ergiebt sich (für \(\nu=0,1,\cdots+\infty\))
\[\begin{aligned}a_{2\nu}&=\frac{\left(\frac{1}{2}m,-1\right)^{\nu}\left(-\frac{1}{2}m,-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{1}{2},+1\right)^{\nu}}\\&=(-1)^{\nu}\frac{(m,-2)^{\nu}(m,+2)^{\nu}}{(2,+2)^{\nu}(1,+2)^{\nu}}\\&=(-1)^{\nu}\frac{(m,-2)^{\nu}(m,+2)^{\nu}}{(1,+1)^{2\nu}},\\a_{2\nu+1}&=\frac{im\left(\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}\left(-\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{3}{2},+1\right)^{\nu}}\\&=(-1)^{\nu}\frac{mi(m-1,-2)^{\nu}(m+1,+2)^{\nu}}{(1,+1)^{2\nu+1}},\end{aligned}\]
indem dann wirklich
\[\begin{aligned}\frac{a_{2\nu}}{a_{2\nu-2}}&=-\frac{(m-2(\nu-1))(m+2(\nu-1))}{(2\nu-1)2\nu}=\frac{(2\nu-2)^{2}-m^{2}}{(2\nu-1)2\nu}\\\frac{a_{2\nu+1}}{a_{2\nu-1}}&=-\frac{(m-1-2(\nu-1))(m+1+2(\nu-1))}{2\nu(2\nu+1)}=\frac{(2\nu-1)^{2}-m^{2}}{2\nu(2\nu+1)}\end{aligned}\]
ist, und durch Substitution der Reihe \(u=\sin u+\cdots\) in die Reihe für \(e^{mui}\) sich \(a_{0}=1\), \(a_{1}=mi\) findet. Man hat daher
\[\begin{aligned}\cos mu&=\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{\left(\frac{1}{2}m,-1\right)^{\nu}\left(-\frac{1}{2}m,-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{1}{2},+1\right)^{\nu}}\sin^{2\nu}u\right\}\\&=\sum_{\nu=0}^{\nu=+\infty}\left\{(-1)^{\nu}\frac{(m,-2)^{\nu}(m,+2)^{\nu}}{(1,+1)^{2\nu}}\sin^{2\nu}u\right\}\end{aligned}\tag{101.}\]
\NFolio{WE86}{259}\[\begin{aligned}\sin mu&=m\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{\left(\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}\left(-\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{3}{2},+1\right)^{\nu}}\sin^{2\nu+1}u\right\}\\&=m\sum_{\nu=0}^{\nu=+\infty}\left\{(-1)^{\nu}\frac{m(m-1,-2)^{\nu}(m+1,+2)^{\nu}}{(1,+1)^{2\nu+1}}\Sic{272}\sin^{2\nu+1}u\right\}\end{aligned}\tag{102.}\]
für jeden Werth von \(m\), und für alle diejenigen reellen Werthe von \(u\), die nicht ausserhalb des Intervalls \(-\frac{1}{2}\pi\) und \(+\frac{1}{2}\pi\) liegen.

Setzt man nun \(u=\frac{1}{2}\pi\), und \(2m\) statt \(m\), so erhält man durch Vergleichung der so sich ergebenden Ausdrücke von \(\cos m\pi\), \(\sin m\pi\) mit der Formel \Go{or-eq-903-90}{(90)}, indem man in dieser \(u=\frac{1}{2}\), \(y=m\), \(k=-m\), und auch \(u=\frac{3}{2}\), \(y=m-\frac{1}{2}\), \(k=m\Sic{273}-\frac{1}{2}\) setzt:
\[\left\{\begin{aligned}\cos m\pi&=\frac{1}{\left(\frac{1}{2},+1\right)^{+m}\left(\frac{1}{2},+1\right)^{-m}},\\\sin m\pi&=\frac{2m\left(\frac{3}{2},+1\right)^{-1}}{\left(\frac{3}{2},+1\right)^{m-\frac{1}{2}}\left(\frac{3}{2},+1\right)^{-m-\frac{1}{2}}},\end{aligned}\right.\tag{103.}\]
oder, weil
\[\begin{aligned}\left(\frac{3}{2},+1\right)^{-1}&=\frac{1}{\frac{3}{2}-2}\Sic{274}=2,\\(1,+1)^{m}&=(1,+1)^{\frac{1}{2}}\left(\frac{3}{2},+1\right)^{m-\frac{1}{2}},\\(1,+1)^{-m}&=(1,+1)^{\frac{1}{2}}\left(\frac{3}{2},+1\right)^{-m-\frac{1}{2}}\end{aligned}\]
ist,
\[\sin m\pi=\frac{4m(1,+1)^{\frac{1}{2}}(1,+1)^{\frac{1}{2}}}{(1,+1)^{+m}(1,+1)^{-m}}.\tag{104.}\] \NFolio{WE86}{260}Dividirt man diese Gleichung durch \(m\) und setzt darauf \(m=0\), so ergiebt sich:
\[\frac{1}{2}\sqrt{\pi}=(1,+1)^{\frac{1}{2}},\tag{105.}\]
und daher
\[\sin m\pi=\frac{m\pi}{(1,+1)^{-m}(1,+1)^{+m}}.\tag{106.}\]

Da (nach \Go{or-eq-862-83}{83)}
\[(1,+1)^{m}=\frac{1}{Fc(1+m)}\]
ist, so erhält man aus den vorstehenden Formeln:
\[\EqKey{or-eq-925-107}\begin{aligned}\sin m\pi&=m\pi Fc(m+1)Fc(1-m)\\&=\pi Fc(m)Fc(1-m),\end{aligned}\tag{107.}\]
\[\sqrt{\pi}=\frac{1}{Fc\left(\frac{1}{2}\right)},\tag{108.}\]
und, da
\[\left(\frac{1}{2},+1\right)^{m}=\frac{Fc\left(\frac{1}{2}\right)}{Fc\left(m+\frac{1}{2}\right)}\]
ist:
\[\EqKey{or-eq-925-109}\cos m\pi=\pi Fc\left(\frac{1}{2}+m\right)Fc\left(\frac{1}{2}-m\right),\tag{109.}\]
übereinstimmend mit \Go{or-eq-925-107}{(107)}, wenn man dort \(m+\frac{1}{2}\) statt \(m\) setzt.

Alle diese Formeln\Fn{Setzt man die Darstellungen von \(\sin u\pi\), \(\cos u\pi\) in der Form unendlicher Producte als bekannt voraus, so ergeben sich die Formeln (\Go{or-eq-925-107}{107}, \Go{or-eq-925-109}{109}) unmittelbar aus dem Ausdrucke von \(Fc(u)\).} gelten, nach der hier gegebenen Ableitung, für jeden reellen und imaginären Werth von \(m\).

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Weierstrass-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\VolumeStart{1}{Four papers, 1868--1885}
\UnitStart{1}{No. 1}{1. Bilinear and quadratic forms (1868)}
\Source{\emph{Monatsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1868, pp.~310--338}
\PaperTitle{On the Theory of Bilinear and Quadratic Forms.\Fn{This paper continues one read before the Academy in March 1858 and should be regarded as a revision and further development of it.}}
\NFolio{WE68}{310}\Center{May 18. Meeting of the Class of Physical and Mathematical Sciences.}
\Center{Mr. \Sp{Weierstrass} read the following paper:}
\Head{\SecKey{1-s1}1.}
Let two bilinear forms in the same \(2n\) variables (\(x_1\ldots x_n\) and \(y_1\ldots y_n\)) be given:
\[\begin{aligned}P&=\sum_{\alpha\beta}A_{\alpha\beta}x_{\alpha}y_{\beta}\\ Q&=\sum_{\alpha\beta}B_{\alpha\beta}x_{\alpha}y_{\beta},\end{aligned}\tag{1}\]
where \(\alpha\), \(\beta\) --- as do the first few lowercase Greek letters throughout this paper --- denote numbers in the sequence \(1\), \(2\ldots n\). Then the determinant of the form
\[pP+qQ\]
where \(p\), \(q\) are indeterminate quantities, that is, the determinant of the array
\[\EqKey{en-eq-3-2}\begin{matrix}pA_{11}+qB_{11}&\ldots&pA_{1n}+qB_{1n}\\ \hdotsfor{3}\\ pA_{n1}+qB_{n1}&\ldots&pA_{nn}+qB_{nn},\end{matrix}\tag{2}\]
which I will denote by
\[[P, Q]\]
to indicate its relation to the forms \(P\), \(Q\), is a homogeneous polynomial of degree \(n\) in \(p\), \(q\) and, apart from the singular case in which its coefficients are all zero, can be written as a product of \(n\) factors which are homogeneous linear functions of \(p\), \(q\).

\NFolio{WE68}{311}Let \(ap+bq\) be any one of these factors, and \(l\) the exponent of the highest power of it that divides \([P, Q]\). Further, let\Fn{The notation \(l^{(v)}\) is to be understood in the sense that \(l^{(0)}=l\), \(l^{(1)}=l'\), \(l^{(2)}=l''\ldots\)} \(l^{(\varkappa)}\) denote the exponent of the highest power of \(ap+bq\) that divides \Sp{all} the partial determinants of order \((n-\varkappa)\) formed from the elements of \([P, Q]\) --- homogeneous polynomials of degree \((n-\varkappa)\) in \(p\), \(q\), which we may call, for short, minors of \([P, Q]\).

Every determinant of order \((n-\varkappa+1)\) of the array \Go{en-eq-3-2}{(2)} can be written as a sum in which each term, apart from its sign, is the product of a determinant of order \((n-\varkappa)\) and an element of \([P, Q]\). A common divisor of all the determinants of order \((n-\varkappa)\) must therefore also divide all the determinants of order \((n-\varkappa+1)\), and thus in general all the determinants of order higher than \((n-\varkappa)\). It follows that if any one of the numbers \(l\), \(l'\ldots\) is zero, so are all those that follow. Further, the derivatives of a determinant of order \((n-\varkappa+1)\) with respect to \(p\) and \(q\) can be written as sums in which each term is the product of a determinant of order \((n-\varkappa)\) and a coefficient of \(P\) or \(Q\). Hence we must have \(l^{(\varkappa-1)}>l^{(\varkappa)}\) unless \(l^{(\varkappa)}=0\). Thus if the last nonzero number in the sequence \(l\), \(l'\ldots\) has the index \((r-1)\), we have the inequalities
\[l>l'\ldots>l^{(r-1)}>0.\tag{3}\]
If, then, we put
\[e=l-l', e'=l'-l''\ldots e^{(r-1)}=l^{(r-1)}\tag{4}\]
the numbers \(e\), \(e'\ldots e^{(r-1)}\) are \Sp{positive}, and we have
\[(ap+bq)^{l}=(ap+bq)^{e}(ap+bq)^{e'}\ldots(ap+bq)^{e^{(r-1)}}.\tag{5}\]
Let us call each of the \(r\) factors of
\[(ap+bq)^{l}\]
so defined an \Sp{elementary divisor} of the determinant of \(pP+qQ\) --- a name whose introduction the following theorems will justify.

\NFolio{WE68}{312}Thus the determinant of \(pP+qQ\) is the product of all its elementary divisors and a quantity independent of \(p\), \(q\). But just how important this particular decomposition of \([P, Q]\) into factors is for the pair of forms \((P, Q)\) is clear from the following theorem:

\Sp{Suppose that the substitutions}
\[\EqKey{en-eq-7-6}\begin{aligned}x_1&=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\\ y_1&=\sum_{\gamma}k_{1\gamma}v_{\gamma}\ldots y_n=\sum_{\gamma}k_{n\gamma}v_{\gamma},\end{aligned}\tag{6}\]
\Sp{where \(u_1\ldots u_n\) and \(v_1\ldots v_n\) are new variables, and \(h_{11}\ldots h_{nn}\), \(k_{11}\ldots k_{nn}\) constants subject only to the restriction that the determinants}
\[H=\begin{vmatrix}h_{11}&\ldots&h_{1n}\\ \hdotsfor{3}\\ h_{n1}&\ldots&h_{nn}\end{vmatrix}, K=\begin{vmatrix}k_{11}&\ldots&k_{1n}\\ \hdotsfor{3}\\ k_{n1}&\ldots&k_{nn}\end{vmatrix}\tag{7}\]
\Sp{must both be different from zero, transform the form}
\[P(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ \Sp{into another} }P'(u_1\ldots u_n\,|\,v_1\ldots v_n)\]
\Sp{and at the same time}
\[Q(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ \Sp{into} }Q'(u_1\ldots u_n\,|\,v_1\ldots v_n).\]
\Sp{Then the determinants of the two forms}
\[pP+qQ, pP'+qQ'\]
\Sp{have the same elementary divisors.}

If we put
\[\begin{aligned}P'&=\sum_{\alpha\beta}A_{\alpha\beta}'u_{\alpha}v_{\beta}\\ Q'&=\sum_{\alpha\beta}B_{\alpha\beta}'u_{\alpha}v_{\beta},\end{aligned}\tag{8}\]
then the array of elements of \([P', Q']\)
\[\left\{\begin{matrix}pA_{11}'+qB_{11}'&\ldots&pA_{1n}'+qB_{1n}'\\ \hdotsfor{3}\\ pA_{n1}'+qB_{n1}'&\ldots&pA_{nn}'+qB_{nn}'\end{matrix}\right\}\tag{9}\]
is formed by composing the following three arrays:
\[\left\{\begin{matrix}h_{11}&\ldots&h_{n1}\\ \hdotsfor{3}\\ h_{1n}&\ldots&h_{nn}\end{matrix}\right\}\tag{10}\]
\NFolio{WE68}{313}\[\left\{\begin{matrix}pA_{11}+qB_{11}&\ldots&pA_{1n}+qB_{1n}\\ \hdotsfor{3}\\ pA_{n1}+qB_{n1}&\ldots&pA_{nn}+qB_{nn}\end{matrix}\right\}\tag{11}\]
\[\left\{\begin{matrix}k_{11}&\ldots&k_{1n}\\ \hdotsfor{3}\\ k_{n1}&\ldots&k_{nn}\end{matrix}\right\}.\tag{12}\]
Consequently
\[[P', Q']=HK[P, Q]\tag{13}\]
so that every divisor of either determinant is also a divisor of the other. Further, every minor of order \((n-\varkappa)\) of \([P', Q']\) can be written as a sum of products of three factors, minors of order \((n-\varkappa)\) of \(H\), \(K\) and \([P, Q]\). Thus every common divisor of all the minors of a given order of \([P, Q]\) also divides all the minors of the same order of \([P', Q']\). But \(P'\) in turn becomes \(P\), and at the same time \(Q'\) becomes \(Q\), when for \(u_1\ldots u_n\) and \(v_1\ldots v_n\) we substitute the linear functions of \(x_1\ldots x_n\) and \(y_1\ldots y_n\) given by equations \Go{en-eq-7-6}{(6)}. Hence every common divisor of all the minors of a given order of \([P', Q']\) must also divide all the minors of the same order of \([P, Q]\).

Thus, in our earlier notation,
\[(ap+bq)^{l}\]
is also the highest power of \((ap+bq)\) that divides \([P', Q']\), and
\[(ap+bq)^{l^{(\varkappa)}}\]
the highest that divides all the minors of order \((n-\varkappa)\) of \([P', Q']\). The \(r\) factors of \((ap+bq)^{l}\) defined as elementary divisors of \([P, Q]\),
\[(ap+bq)^{l-l'}, (ap+bq)^{l'-l''}\ldots(ap+bq)^{l^{(r-1)}}\tag{14}\]
are therefore also the elementary divisors of \([P', Q']\) belonging to the same divisor \((ap+bq)^{l}\), as was to be proved.

The preceding theorem is all the more important because its converse also holds. That is, \Sp{if two pairs of forms} \NFolio{WE68}{314}\[\begin{gathered}P(x_1\ldots x_n\,|\,y_1\ldots y_n), Q(x_1\ldots x_n\,|\,y_1\ldots y_n)\\ \text{and}\\ P'(u_1\ldots u_n\,|\,v_1\ldots v_n), Q'(u_1\ldots u_n\,|\,v_1\ldots v_n)\end{gathered}\]
\Sp{are given, and the two determinants}
\[[P, Q], [P', Q']\]
\Sp{have the same elementary divisors, one can always determine \(2nn\) constants \((h_{11}\ldots h_{nn})\) and \((k_{11}\ldots k_{nn})\) so that the substitutions}
\[\begin{aligned}x_{\alpha}&=\sum_{\gamma}h_{\alpha\gamma}u_{\gamma}\\ y_{\alpha}&=\sum_{\gamma}k_{\alpha\gamma}v_{\gamma}\end{aligned}\quad (\alpha=1\ldots n)\tag{16}\]
\Sp{transform \(P\) into \(P'\) and at the same time \(Q\) into \(Q'\).}

The proof of this rests on a distinctive transformation of the forms \(P\), \(Q\).

\Head{\SecKey{1-s2}2.}
Let \(s\) be a quantity free to vary without restriction, and \(g\), \(h\), \(g'\), \(h'\) constants --- most simply integers --- which must be chosen so that neither \(gh'-hg'\) nor the determinant of \(gP+hQ\) is zero. Put
\[p=gs-g', q=hs-h'\tag{17}\]
\[\varphi=gP+hQ, \psi=g'P+h'Q\tag{18}\]
\[a_{\alpha\beta}=gA_{\alpha\beta}+hB_{\alpha\beta}, b_{\alpha\beta}=g'A_{\alpha\beta}+h'B_{\alpha\beta}\tag{19}\]
\[S=[P, Q]=\begin{vmatrix}sa_{11}-b_{11}&\ldots&sa_{1n}-b_{1n}\\ \hdotsfor{3}\\ sa_{n1}-b_{n1}&\ldots&sa_{nn}-b_{nn}\end{vmatrix}.\tag{20}\]
Then the equations
\[\begin{aligned}p\frac{\partial P}{\partial x_{\alpha}}+q\frac{\partial Q}{\partial x_{\alpha}}&=s\frac{\partial\varphi}{\partial x_{\alpha}}-\frac{\partial\psi}{\partial x_{\alpha}}=\sum_{\beta}(sa_{\alpha\beta}-b_{\alpha\beta})y_{\beta}\\ p\frac{\partial P}{\partial y_{\beta}}+q\frac{\partial Q}{\partial y_{\beta}}&=s\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\psi}{\partial y_{\beta}}=\sum_{\alpha}(sa_{\alpha\beta}-b_{\alpha\beta})x_{\alpha},\end{aligned}\tag{21}\]
give, if we denote by
\[(-1)^{\alpha+\beta}S_{\alpha\beta}\]
the minor whose array of elements \NFolio{WE68}{315}is formed from that of \(S\) by striking out row \(\alpha\) and column \(\beta\),
\[\EqKey{en-eq-13-22}\left\{\begin{aligned}y_{\beta}&=\sum_{\alpha}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial x_{\alpha}}-\frac{\partial\psi}{\partial x_{\alpha}}\right)\\ x_{\alpha}&=\sum_{\beta}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\psi}{\partial y_{\beta}}\right)\\ \varphi&=\sum_{\beta}\frac{\partial\varphi}{\partial y_{\beta}}y_{\beta}=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial x_{\alpha}}\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\varphi}{\partial y_{\beta}}\frac{\partial\psi}{\partial x_{\alpha}}\right)\\ \psi&=\sum_{\alpha}\frac{\partial\psi}{\partial x_{\alpha}}x_{\alpha}=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\left(s\frac{\partial\varphi}{\partial y_{\beta}}\frac{\partial\psi}{\partial x_{\alpha}}-\frac{\partial\psi}{\partial x_{\alpha}}\frac{\partial\psi}{\partial y_{\beta}}\right)\\ s\varphi+\psi&=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\left(s^{2}\frac{\partial\varphi}{\partial x_{\alpha}}\frac{\partial\varphi}{\partial y_{\beta}}-\frac{\partial\psi}{\partial x_{\alpha}}\frac{\partial\psi}{\partial y_{\beta}}\right).\end{aligned}\right.\tag{22}\]
Now \(S\) is a polynomial of degree \(n\) in \(s\) (since the coefficient of \(s^{n}\) in it is the determinant of \(gP+hQ\)), while \(S_{\alpha\beta}\) is one of degree at most \((n-1)\). If, then, we take
\[\xi_1\ldots\xi_n, \eta_1\ldots\eta_n\]
as \(2n\) new variables and put
\[F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)=\sum_{\alpha\beta}\frac{S_{\alpha\beta}}{S}\eta_{\alpha}\xi_{\beta}\tag{23}\]
we can, for all values of \(s\) greater in absolute value than every root of the equation \(S=0\), expand \(F\) in descending powers of \(s\) in the form
\[\EqKey{en-eq-13-24}\begin{aligned}F&=s^{-1}F_1(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)\\ &+s^{-2}F_2(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)+\ldots;\end{aligned}\tag{24}\]
and then the last of the equations in \Go{en-eq-13-22}{(22)} gives
\[\begin{aligned}\varphi&=gP+hQ=F_1\left(\frac{\partial\varphi}{\partial y_1}\ldots\frac{\partial\varphi}{\partial y_n}\,\bigg|\,\frac{\partial\varphi}{\partial x_1}\ldots\frac{\partial\varphi}{\partial x_n}\right)\\ \psi&=g'P+h'Q=F_2\left(\frac{\partial\varphi}{\partial y_1}\ldots\frac{\partial\varphi}{\partial y_n}\,\bigg|\,\frac{\partial\varphi}{\partial x_1}\ldots\frac{\partial\varphi}{\partial x_n}\right)\end{aligned}.\tag{25}\]

Now let
\[S^{(\varkappa)}\]
denote the determinant of order \((n-\varkappa)\) whose \NFolio{WE68}{316}array of elements we get from that of \(S\) by striking out the first \(\varkappa\) rows and columns at the same time. Further, when \(\alpha\), \(\beta\) are both greater than \(\varkappa\), let
\[(-1)^{\alpha+\beta}S_{\alpha\beta}^{(\varkappa)}\]
denote the determinant of order \((n-\varkappa-1)\) whose array of elements we get from that of \(S^{(\varkappa)}\) by striking out row \((\alpha-\varkappa)\) and column \((\beta-\varkappa)\) --- but take it to be zero if either \(\alpha\) or \(\beta\leqq\varkappa\). Then
\[S_{\varkappa\varkappa}^{(\varkappa-1)}=S^{(\varkappa)}\tag{26}\]
and we have the relations
\[\EqKey{en-eq-14-27}\begin{gathered}\begin{aligned}S_{11}S_{\alpha\beta}-S_{\alpha 1}S_{1\beta}&=S S_{\alpha\beta}'\\ S_{22}'S_{\alpha\beta}'-S_{\alpha 2}'S_{2\beta}'&=S'S_{\alpha\beta}''\\ S_{33}''S_{\alpha\beta}''-S_{\alpha 3}''S_{3\beta}''&=S''S_{\alpha\beta}'''\end{aligned}\\ \text{etc.}\end{gathered}\tag{27}\]
From these we get
\[\begin{gathered}\begin{aligned}\frac{S_{\alpha\beta}}{S}&=\frac{S_{\alpha 1}S_{1\beta}}{SS'}+\frac{S_{\alpha\beta}'}{S'}\\ \frac{S_{\alpha\beta}'}{S'}&=\frac{S_{\alpha 2}'S_{2\beta}'}{S'S''}+\frac{S_{\alpha\beta}''}{S''}\\ \frac{S_{\alpha\beta}''}{S''}&=\frac{S_{\alpha 3}''S_{3\beta}''}{S''S'''}+\frac{S_{\alpha\beta}'''}{S'''}\end{aligned}\\ \text{etc.}\end{gathered}\tag{28}\]
and hence
\[\frac{S_{\alpha\beta}}{S}=\frac{S_{\alpha 1}S_{1\beta}}{SS'}+\frac{S_{\alpha 2}'S_{2\beta}'}{S'S''}+\frac{S_{\alpha 3}''S_{3\beta}''}{S''S'''}+\ldots.\tag{29}\]
The expression on the right consists of \(n\) terms, and the rule they follow is clear. If we now multiply both sides of this equation by \(\eta_{\alpha}\xi_{\beta}\) and then sum over \(\alpha\), \(\beta\), we find
\[\EqKey{en-eq-14-30}F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)=\frac{XY}{SS'}+\frac{X'Y'}{S'S''}+\frac{X''Y''}{S''S'''}+\ldots\tag{30}\]
where \NFolio{WE68}{317}\[\EqKey{en-eq-14-31}\begin{gathered}\begin{aligned}X&=S_{11}\xi_1+S_{12}\xi_2\ldots+S_{1n}\xi_n\\ X'&=S_{22}'\xi_2+S_{23}'\xi_3\ldots+S_{2n}'\xi_n\\ X''&=S_{33}''\xi_3+S_{34}''\xi_4\ldots+S_{3n}''\xi_n\\ \hdotsfor{2}\\ Y&=S_{11}\eta_1+S_{21}\eta_2\ldots+S_{n1}\eta_n\\ Y'&=S_{22}'\eta_2+S_{32}'\eta_3\ldots+S_{n2}'\eta_n\\ Y''&=S_{33}''\eta_3+S_{43}''\eta_4\ldots+S_{n3}''\eta_n\end{aligned}\\ \text{etc.}\end{gathered}\tag{31}\]
We must now decompose this expression for \(F\), considered as a function of \(s\), into partial fractions.

Let \(ap+bq\) again be any linear divisor of \([P, Q]\), and \(c\) the value of \(s\) for which it vanishes. Since the substitutions \(p=gs-g'\), \(q=hs-h'\) give \(S\) from \([P, Q]\), and likewise each minor of \(S\) from the corresponding minor of \([P, Q]\), the functions
\[S, S', S''\ldots\]
are divisible respectively by
\[(s-c)^{l}, (s-c)^{l'}, (s-c)^{l''}\ldots\]
if \(l\), \(l'\), \(l''\ldots\) again have the meanings assigned to them above. I will assume for the present that none of these functions contains as a factor any higher power of \(s-c\) than the one indicated.

With this assumption, let
\[(a_1p+b_1q)^{e_1}, (a_2p+b_2q)^{e_2}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
be all the elementary divisors of \([P, Q]\), taken in any order, and \(c_1\), \(c_2\ldots c_{\varrho}\) the values of \(s\) for which they vanish. Let \(\lambda\) be any one of the numbers \(1\ldots\varrho\). If \(e_{\lambda}\) comes in position \(\varkappa\) in the sequence of numbers \(e\) belonging to the divisor \((a_{\lambda}p+b_{\lambda}q)\), expand
\[S^{(\varkappa-1)}, S^{(\varkappa)}, X^{(\varkappa-1)}, Y^{(\varkappa-1)}\]
in ascending powers of \(s-c_{\lambda}\). Then the degree of the initial term in the first of these expansions exceeds that of the initial term in each of the other three by \(e_{\lambda}\) units. Thus for sufficiently small values of \(s-c_{\lambda}\) we get \NFolio{WE68}{318}\[\begin{aligned}\frac{X^{(\varkappa-1)}}{\sqrt{S^{(\varkappa-1)}S^{(\varkappa)}}}&=(s-c_{\lambda})^{-\frac{1}{2}e_{\lambda}}\sum_{(\mu=0,1\ldots\infty)}X_{\lambda\mu}(s-c_{\lambda})^{\mu}\\ \frac{Y^{(\varkappa-1)}}{\sqrt{S^{(\varkappa-1)}S^{(\varkappa)}}}&=(s-c_{\lambda})^{-\frac{1}{2}e_{\lambda}}\sum_{(\nu=0,1\ldots\infty)}Y_{\lambda\nu}(s-c_{\lambda})^{\nu}\end{aligned}\tag{32}\]
\[\frac{X^{(\varkappa-1)}Y^{(\varkappa-1)}}{S^{(\varkappa-1)}S^{(\varkappa)}}=\sum X_{\lambda\mu}Y_{\lambda\nu}(s-c_{\lambda})^{\mu+\nu-e_{\lambda}}\tag{33}\]
\[\EqKey{en-eq-16-34}\begin{aligned}X_{\lambda\mu}&=\frac{1}{\sqrt{C_{\lambda}}}(C_{\varkappa\lambda\mu}\xi_{\varkappa}\ldots+C_{n\lambda\mu}\xi_n)\\ Y_{\lambda\nu}&=\frac{1}{\sqrt{C_{\lambda}}}(C_{\varkappa\lambda\nu}'\eta_{\varkappa}\ldots+C_{n\lambda\nu}'\eta_n),\end{aligned}\tag{34}\]
where \(C_{\lambda}\) and all the coefficients of the quantities \(\xi\), \(\eta\) are polynomials in \(c_{\lambda}\) and in the coefficients of the forms \(P\), \(Q\).

Now let \(c\) be any one of the quantities \(c_1\ldots c_{\varrho}\) and suppose it occurs \(r\) times in this sequence. Then in the expression \Go{en-eq-14-30}{(30)} for \(F\) only the first \(r\) terms become infinitely large for \(s=c\). Thus the series
\[\sum_{\lambda}\sum_{\mu\nu}X_{\lambda\mu}Y_{\lambda\nu}(s-c_{\lambda})^{\mu+\nu-e_{\lambda}}\]
if we extend the summation only over those values of \(\lambda\) for which \(c_{\lambda}=c\), agrees with the expansion of \(F\) in powers of \(s-c\) in all the terms that become infinitely large for \(s=c\). If we also observe that \(F=0\) for \(s=\infty\), we have at once
\[F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)=\sum_{\lambda}\sum_{(\mu+\nu<e_{\lambda})}\left[X_{\lambda\mu}Y_{\lambda\nu}(s-c_{\lambda})^{\mu+\nu-e_{\lambda}}\right].\tag{35}\]

For brevity, if \(e\) is any integer, let us denote
\[\sum_{(\mu+\nu=e-1)}X_{\lambda\mu}Y_{\lambda\nu}\text{ by }(X_{\lambda}Y_{\lambda})_e.\tag{36}\]
Then
\[\begin{aligned}&F(\xi_1\ldots\xi_n\,|\,\eta_1\ldots\eta_n)\\ &=\sum_{\lambda}\left[\frac{(X_{\lambda}Y_{\lambda})_{e_{\lambda}}}{s-c_{\lambda}}+\frac{(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}}{(s-c_{\lambda})^{2}}+\ldots\right]\end{aligned}\tag{37}\]
\NFolio{WE68}{319}By formulas \Go{en-eq-13-24}{(24)} this gives
\[\EqKey{en-eq-18-38}\begin{aligned}\varphi&=gP+hQ=\sum_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}\\ \psi&=g'P+h'Q=\sum_{\lambda}c_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+\sum(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1},\end{aligned}\tag{38}\]
if in the preceding expressions for the quantities \(X_{\lambda\mu}\), \(Y_{\lambda\nu}\) we put
\[\EqKey{en-eq-18-39}\begin{aligned}\xi_{\beta}&=g\frac{\partial P}{\partial y_{\beta}}+h\frac{\partial Q}{\partial y_{\beta}}=\sum_{\alpha}(gA_{\alpha\beta}+hB_{\alpha\beta})x_{\alpha}\\ \eta_{\alpha}&=g\frac{\partial P}{\partial x_{\alpha}}+h\frac{\partial Q}{\partial x_{\alpha}}=\sum_{\beta}(gA_{\alpha\beta}+hB_{\alpha\beta})y_{\beta}\end{aligned}.\tag{39}\]

We can choose the numbers \(g\), \(g'\), \(h\), \(h'\) so that
\[gh'-hg'=1.\tag{40}\]
Further, since we may replace \(a_{\lambda}\), \(b_{\lambda}\) by any two other quantities proportional to them, and \((ga_{\lambda}+hb_{\lambda})\) is different from zero, we can determine \(a_{\lambda}\), \(b_{\lambda}\) so that
\[ga_{\lambda}+hb_{\lambda}=1\quad (\lambda=1\ldots\varrho).\tag{41}\]

Then, denoting by \((g, h)\) the value of \([P, Q]\) for \(p=g\), \(q=h\), we have
\[[P, Q]=(g, h)\prod_{\lambda}(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}.\tag{42}\]
Further, if we put \(p=gs-g'\), \(q=hs-h'\), we get
\[a_{\lambda}p+b_{\lambda}q=s-g'a_{\lambda}-h'b_{\lambda}=s-c_{\lambda},\text{ hence }\]
\[a_{\lambda}=h'-hc_{\lambda}, b_{\lambda}=-g'+gc_{\lambda}.\tag{43}\]
\Sp{Thus we get from equations} \Go{en-eq-18-38}{(38)}
\[\EqKey{en-eq-20-44}\begin{aligned}P&=\sum_{\lambda}[a_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}-h(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}]\\ Q&=\sum_{\lambda}[b_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+g(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}].\end{aligned}\tag{44}\]
In these formulas we are to put
\[(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}=0\text{ if }e_{\lambda}=1.\]

If the determinant of \(P\) is different from zero, we may take \(g=1\), \(h=0\), \(g'=0\), \(h'=1\). Likewise, if the determinant of \(Q\) is different from zero, we may take
\[g=0, h=-1, g'=1, h'=0.\]
From eq. \Go{en-eq-18-38}{(38)} it follows that if \NFolio{WE68}{320}\[\mu+\nu+1=e_{\lambda}\tag{45}\]
then
\[\EqKey{en-eq-21-46}\frac{\partial(gP+hQ)}{\partial Y_{\lambda\nu}}=X_{\lambda\mu}, \frac{\partial(gP+hQ)}{\partial X_{\lambda\mu}}=Y_{\lambda\nu}.\tag{46}\]
Since, by this, \(gP+hQ\), considered as a bilinear form in the \(2n\) quantities \(X_{\lambda\mu}\), \(Y_{\lambda\nu}\), has determinant one, \((g, h)\) is the product of the determinant of the \(n\) functions \(X_{\lambda\mu}\) with respect to the variables \(x\) and the determinant of the \(Y_{\lambda\mu}\) with respect to the \(y\). Thus neither determinant is zero. We can therefore express the quantities \(x\) in terms of the \(X_{\lambda\mu}\), and the \(y\) in terms of the \(Y_{\lambda\mu}\), in the form
\[\EqKey{en-eq-21-47}\begin{aligned}x_{\alpha}&=\sum_{\lambda}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha,\lambda,\mu)X_{\lambda\mu}\\ y_{\beta}&=\sum_{\lambda}\sum_{(\nu=0\ldots e_{\lambda}-1)}(\beta,\lambda,\nu)'Y_{\lambda\nu}.\end{aligned}\tag{47}\]
But we have
\[\begin{aligned}X_{\lambda\mu}&=\frac{\partial(gP+hQ)}{\partial Y_{\lambda\nu}}=\sum_{\beta}\frac{\partial y_{\beta}}{\partial Y_{\lambda\nu}}\frac{\partial(gP+hQ)}{\partial y_{\beta}}\\ Y_{\lambda\nu}&=\frac{\partial(gP+hQ)}{\partial X_{\lambda\mu}}=\sum_{\alpha}\frac{\partial x_{\alpha}}{\partial X_{\lambda\mu}}\frac{\partial(gP+hQ)}{\partial x_{\alpha}},\end{aligned}\]
hence
\[\EqKey{en-eq-21-48}\begin{aligned}X_{\lambda\mu}&=\sum_{\beta}(\beta,\lambda,\nu)'\frac{\partial(gP+hQ)}{\partial y_{\beta}}\\ Y_{\lambda\nu}&=\sum_{\alpha}(\alpha,\lambda,\mu)\frac{\partial(gP+hQ)}{\partial x_{\alpha}}.\end{aligned}\tag{48}\]
Thus equations \Go{en-eq-16-34}{(34)} determine the constants in formulas \Go{en-eq-21-47}{(47)}.

In the preceding developments we assumed that \(P\), \(Q\) were such that for each linear factor of the determinant \(S\) the highest power that divides both this determinant and all its minors of order \((n-\varkappa)\) is also the highest power that divides \(S^{(\varkappa)}\). If this assumption fails, we can always, as I will show in a moment, transform the forms \(P\), \(Q\) by a simultaneous linear transformation into others
\[\overline{P}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n'), \overline{Q}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n')\]
\NFolio{WE68}{321}with the stated property, and do so in such a way that the quantities \(x_{\alpha}'\) are linear functions of the \(x_{\alpha}\) with integral coefficients, and the \(y_{\beta}'\) are linear functions of the \(y_{\beta}\) with integral coefficients as well. Now since the determinants \([\overline{P}, \overline{Q}]\), \([P, Q]\) have the same elementary divisors, we can write \(\overline{P}\), \(\overline{Q}\) as in \Go{en-eq-20-44}{(44)}. If we then express the \(x_{\alpha}'\), \(y_{\beta}'\) in terms of the \(x_{\alpha}\), \(y_{\beta}\), the forms \(\overline{P}\), \(\overline{Q}\) become \(P\), \(Q\), the \(X_{\lambda\mu}\), \(Y_{\lambda\nu}\) become homogeneous linear functions of the quantities \(\frac{\partial(gP+hQ)}{\partial y_{\beta}}\), \(\frac{\partial(gP+hQ)}{\partial x_{\alpha}}\), and what was said about the algebraic composition of the coefficients of these expressions still holds. Thus we can \Sp{always} transform \(P\), \(Q\) into the forms given in \Go{en-eq-20-44}{(44)}. Further, since equations \Go{en-eq-21-46}{(46)} follow from eq. \Go{en-eq-18-38}{(38)}, it is also true in general that each of the two systems of equations (\Go{en-eq-21-47}{47}, \Go{en-eq-21-48}{48}) follows from the other.

Now the lemma just cited can be proved as follows.

When the forms \(\varphi\), \(\psi\) are transformed in the way indicated into others
\[\overline{\varphi}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n'), \overline{\psi}(x_1'\ldots x_n'\,|\,y_1'\ldots y_n'),\]
let us denote the coefficients of \(\overline{\varphi}\), \(\overline{\psi}\) respectively by \(\overline{a}_{\alpha\beta}\), \(\overline{b}_{\alpha\beta}\). Likewise, if \(\mathfrak{R}\) is any rational expression in the coefficients of \(\varphi\), \(\psi\) (and the quantity \(s\)), let \(\overline{\mathfrak{R}}\) denote the corresponding expression formed from the coefficients of \(\overline{\varphi}\), \(\overline{\psi}\).

With this understood, let
\[R=\prod_{\lambda}(s-c_{\lambda})^{e_{\lambda}}\]
let \(R^{(\varkappa)}\) be the greatest common divisor of \(R\) and all the minors of order \((n-\varkappa)\) of \(S\) --- which, as shown above, is also the greatest divisor common to all these minors --- and \(m\) the greatest value of \(\varkappa\) for which such a divisor exists. Then, if we also stipulate that the coefficient of the highest power of \(s\) in \(R^{(\varkappa)}\) is to be one, we have \NFolio{WE68}{322}\[R=\overline{R}, R^{(\varkappa)}=\overline{R}^{(\varkappa)}\quad (\text{for }\varkappa=1\ldots m)\tag{49}\]
and the problem is to determine the coefficients of the \(x_{\alpha}'\), \(y_{\beta}'\) so that none of the functions
\[\frac{\overline{S}'}{R'}, \frac{\overline{S}''}{R''}\ldots\frac{\overline{S}^{(m)}}{R^{(m)}}\]
vanishes for \(s=c_1\), \(c_2\ldots c_{\varrho}\).

Suppose that in the sequence of functions
\[\frac{S}{R}, \frac{S'}{R'}\ldots\frac{S^{(m)}}{R^{(m)}}\]
\(\frac{S^{(r)}}{R^{(r)}}\) is the first that does \Sp{not} have the property in question. Put
\[\begin{aligned}x_r'&=x_r+h_{r+1}x_{r+1}\ldots+h_nx_n, x_{\alpha}'=x_{\alpha},\text{ if }\alpha\gtrless r,\\ y_r'&=y_r+k_{r+1}y_{r+1}\ldots+k_ny_n, y_{\beta}'=y_{\beta},\text{ if }\beta\gtrless r,\end{aligned}\tag{50}\]
where the \(h\), \(k\) are quantities left undetermined for the present. Then
\[\EqKey{en-eq-26-51}\begin{aligned}x_r&=x_r'-h_{r+1}x_{r+1}'\ldots-h_nx_n', x_{\alpha}=x_{\alpha}'\quad (\alpha\gtrless r),\\ y_r&=y_r'-k_{r+1}y_{r+1}'\ldots-k_ny_n', y_{\beta}=y_{\beta}'\quad (\beta\gtrless r).\end{aligned}\tag{51}\]
Now \(S^{(\varkappa)}\), \(\overline{S}^{(\varkappa)}\) are the determinants of the bilinear forms
\[\EqKey{en-eq-26-52}s\varphi^{(\varkappa)}-\psi^{(\varkappa)}, s\overline{\varphi}^{(\varkappa)}-\overline{\psi}^{(\varkappa)}\tag{52}\]
that we get from
\[s\varphi-\psi\text{ and }s\overline{\varphi}-\overline{\psi}\]
by setting equal to zero each of the quantities \(x_{\alpha}\), \(y_{\beta}\), \(x_{\alpha}'\), \(y_{\beta}'\) whose index is less than \((\varkappa+1)\). If, then, we assume \(\varkappa<r\), we get the second of the forms \Go{en-eq-26-52}{(52)} from the first by the substitutions in \Go{en-eq-26-51}{(51)}, omitting the equations in which \(\alpha\), \(\beta<r\). Since the determinants of the two substitutions are both one, it follows that
\[\overline{S}^{(\varkappa)}=S^{(\varkappa)}\text{ for }\varkappa=0\ldots r-1.\tag{53}\]

Further, from the meaning assigned above to \NFolio{WE68}{323}\[S_{\alpha\beta}^{(r-1)}\]
for the case in which \(\alpha>r-1\) and at the same time \(\beta>r-1\), it follows that
\[\EqKey{en-eq-27-54}\sum_{(\alpha>r-1, \beta>r-1)}S_{\alpha\beta}^{(r-1)}\eta_{\alpha}\xi_{\beta}, \sum_{(\alpha>r-1, \beta>r-1)}\overline{S}_{\alpha\beta}^{(r-1)}\eta_{\alpha}'\xi_{\beta}'\tag{54}\]
are the adjoints of the forms
\[s\varphi^{(r-1)}-\psi^{(r-1)}, s\overline{\varphi}^{(r-1)}-\overline{\psi}^{(r-1)}.\tag{55}\]
Now we get the second of these from the first by the substitution
\[\begin{aligned}x_r&=x_r'-h_{r+1}x_{r+1}'\ldots-h_nx_n', x_{r+1}=x_{r+1}'\ldots x_n=x_n'\\ y_r&=y_r'-k_{r+1}y_{r+1}'\ldots-k_ny_n', y_{r+1}=y_{r+1}'\ldots y_n=y_n'\end{aligned}\tag{56}\]
in which once again both determinants are one. Hence the two preceding forms \Go{en-eq-27-54}{(54)} become equal if we put
\[\begin{aligned}\eta_r'&=\eta_r, \eta_{r+1}'=-h_{r+1}\eta_r+\eta_{r+1}\ldots\eta_n'=-h_n\eta_r+\eta_n\\ \xi_r'&=\xi_r, \xi_{r+1}'=-k_{r+1}\xi_r+\xi_{r+1}\ldots\xi_n'=-k_n\xi_r+\xi_n\end{aligned}.\tag{57}\]
In particular, if we take
\[\begin{aligned}\eta_r&=1, \eta_{r+1}=h_{r+1}\ldots\eta_n=h_n\\ \xi_r&=1, \xi_{r+1}=k_{r+1}\ldots\xi_n=k_n,\end{aligned}\]
we find
\[\overline{S}^{(r)}=\overline{S}_{rr}^{(r-1)}=\sum_{\alpha\beta}S_{\alpha\beta}^{(r-1)}h_{\alpha}k_{\beta}\tag{58}\]
where we are to put \(h_r=k_r=1\).

If we now put \(s=c_1\ldots c_{\varrho}\) in
\[\EqKey{en-eq-28-59}\sum_{\alpha\beta}\frac{S_{\alpha\beta}^{(r-1)}}{R^{(r)}}h_{\alpha}k_{\beta},\tag{59}\]
we get a sequence of polynomials in the coefficients \(h\), \(k\) of the substitutions, in none of which do all the coefficients vanish. Thus there are infinitely many systems of these coefficients that give us forms \(\overline{\varphi}\), \(\overline{\psi}\) with the property that
\[\frac{\overline{S}^{(r)}}{R^{(r)}}\]
\NFolio{WE68}{324}too is different from zero for \(s=c_1\ldots c_{\varrho}\), so that any function in the sequence
\[\frac{\overline{S}}{R}, \frac{\overline{S}'}{R'}, \frac{\overline{S}''}{R''}\ldots\]
that vanishes for even one of these values of \(s\), if there is such a function at all, must come after position \((r+1)\). Apply the same procedure once more to the forms \(\overline{\varphi}\), \(\overline{\psi}\) just found, then again, if need be, to those so found, and so on. In the end we arrive at forms that satisfy the assumption we made above in transforming \(P\), \(Q\) into the forms given in \Go{en-eq-20-44}{(44)}.

There is one more point to note here. If the coefficients of \(P\), \(Q\) satisfy the relations
\[A_{\alpha\beta}=A_{\beta\alpha}, B_{\alpha\beta}=B_{\beta\alpha}\]
so that we also have
\[a_{\alpha\beta}=a_{\beta\alpha}, b_{\alpha\beta}=b_{\beta\alpha}, S_{\alpha\beta}^{(k)}=S_{\beta\alpha}^{(k)}\]
we can also achieve our purpose in transforming \(\varphi\), \(\psi\) by the substitution \Go{en-eq-26-51}{(51)} if we take
\[k_{r+1}=h_{r+1}\ldots k_n=h_n.\]
For the functions of the quantities \(h\) that we then get from the expression \Go{en-eq-28-59}{(59)} in the way indicated retain the property that in none of them do all the coefficients vanish. At the same time this gives us forms \(\overline{\varphi}\), \(\overline{\psi}\) whose coefficients likewise satisfy the relations
\[\overline{a}_{\alpha\beta}=\overline{a}_{\beta\alpha}, \overline{b}_{\alpha\beta}=\overline{b}_{\beta\alpha}, \overline{S}_{\alpha\beta}^{(k)}=\overline{S}_{\beta\alpha}^{(k)}.\]
It follows that the same holds for the forms that finally take the place of \(\varphi\), \(\psi\), and that in these each argument \(y_{\alpha}'\) is the same function of \(y_1\ldots y_n\) as the corresponding \(x_{\alpha}'\) is of \(x_1\ldots x_n\).

Further, we can give all the coefficients of the substitutions integral values as well. This is convenient because the coefficients of all the new forms are then polynomials in the original coefficients \((A_{\alpha\beta}, B_{\alpha\beta})\).

\NFolio{WE68}{325}\Head{\SecKey{1-s3}3.}
Suppose now that a second pair of forms
\[P'(u_1\ldots u_n\,|\,v_1\ldots v_n), Q'(u_1\ldots u_n\,|\,v_1\ldots v_n)\]
is given, and that the determinant of
\[pP'+qQ'\]
has the same elementary divisors as the determinant of
\[pP+qQ.\]
Then we can determine \(n\) homogeneous linear functions
\[\begin{matrix}U_{10}&\ldots&U_{1(e_1-1)}\\ \hdotsfor{3}\\ U_{\varrho 0}&\ldots&U_{\varrho(e_{\varrho}-1)}\end{matrix}\]
of the quantities \(u_1\ldots u_n\), and \(n\) others
\[\begin{matrix}V_{10}&\ldots&V_{1(e_1-1)}\\ \hdotsfor{3}\\ V_{\varrho 0}&\ldots&V_{\varrho(e_{\varrho}-1)}\end{matrix}\]
of the quantities \(v_1\ldots v_n\), so that
\[\begin{aligned}P'&=\sum_{\lambda}[a_{\lambda}(U_{\lambda}V_{\lambda})_{e_{\lambda}}-h(U_{\lambda}V_{\lambda})_{e_{\lambda}-1}],\\ Q'&=\sum_{\lambda}[b_{\lambda}(U_{\lambda}V_{\lambda})_{e_{\lambda}}+g(U_{\lambda}V_{\lambda})_{e_{\lambda}-1}]\end{aligned}.\tag{60}\]
If, therefore, in the expressions \Go{en-eq-21-47}{(47)} above for the quantities \(x\), \(y\) in terms of the \(X\), \(Y\) we make the following substitutions:
\[\begin{matrix}X_{1\mu}=U_{1\mu}, Y_{1\mu}=V_{1\mu}&(\mu=0\ldots e_1-1)\\ X_{2\mu}=U_{2\mu}, Y_{2\mu}=V_{2\mu}&(\mu=0\ldots e_2-1)\\ \hdotsfor{2}\\ X_{\varrho\mu}=U_{\varrho\mu}, Y_{\varrho\mu}=V_{\varrho\mu}&(\mu=0\ldots e_{\varrho}-1),\end{matrix}\tag{61}\]
the \(x_1\ldots x_n\) become homogeneous linear functions of \(u_1\ldots u_n\), the \(y_1\ldots y_n\) become homogeneous linear functions of \(v_1\ldots v_n\), and at the same time the substitutions take
\[\begin{gathered}P(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ becomes }P'(u_1\ldots u_n\,|\,v_1\ldots v_n)\\ Q(x_1\ldots x_n\,|\,y_1\ldots y_n)\text{ becomes }Q'(u_1\ldots u_n\,|\,v_1\ldots v_n).\end{gathered}\tag{62}\]
This completes the proof of the theorem stated in \Go{en-1-s1}{§ 1}. For substitutions of the form \NFolio{WE68}{326}\[\begin{aligned}x_1&=\sum_{\beta}h_{1\beta}u_{\beta}\ldots x_n=\sum_{\beta}h_{n\beta}u_{\beta}\\ y_1&=\sum_{\beta}k_{1\beta}v_{\beta}\ldots y_n=\sum_{\beta}k_{n\beta}v_{\beta},\end{aligned}\tag{63}\]
to transform two given bilinear forms \(P\), \(Q\) in the variables \((x_1\ldots x_n\,|\,y_1\ldots y_n)\) simultaneously into two others \(P'\), \(Q'\) in the variables \((u_1\ldots u_n\,|\,v_1\ldots v_n)\), it is \Sp{necessary} and \Sp{sufficient} that the determinants of the forms
\[pP+qQ, pP'+qQ'\]
have the same \Sp{elementary divisors}. In the special case where the coefficients of \(P\), \(Q\), \(P'\), \(Q'\) satisfy the relations
\[A_{\alpha\beta}=A_{\beta\alpha}, B_{\alpha\beta}=B_{\beta\alpha}, A_{\alpha\beta}'=A_{\beta\alpha}', B_{\alpha\beta}'=B_{\beta\alpha}'\]
\(Y_{\lambda\mu}\) is the same function of \(y_1\ldots y_n\) as \(X_{\lambda\mu}\) is of \(x_1\ldots x_n\), and likewise \(V_{\lambda\mu}\) the same function of \(v_1\ldots v_n\) as \(U_{\lambda\mu}\) is of \(u_1\ldots u_n\). This is clear from formulas (\Go{en-eq-14-31}{31}--\Go{en-eq-18-39}{39}) and from the remarks at the end of \Go{en-1-s2}{§ 2} on the preliminary transformation of \(P\), \(Q\) that may be needed. Thus in this case the substitutions that take \(P\), \(Q\) into \(P'\), \(Q'\) have the form
\[\begin{aligned}x_1&=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\\ y_1&=\sum_{\gamma}h_{1\gamma}v_{\gamma}\ldots y_n=\sum_{\gamma}h_{n\gamma}v_{\gamma}.\end{aligned}\]

Yet to apply the preceding theorem, which settles one of the main questions in the theory of bilinear forms, we need not actually decompose the two determinants into their elementary divisors. It suffices to determine for the form \((pP+qQ=s\varphi-\psi)\) the functions
\[R(s), R'(s)\text{ etc.}\]
defined in the preceding section, and for the form \((pP'+qQ'=s\varphi'-\psi')\) the corresponding functions
\[\overline{R}(s), \overline{R}'(s)\text{ etc.}\]
To each linear divisor \((ap+bq)\) of \([P, Q]\) there then corresponds a divisor \((s-c)\) of \(R(s)\), and if \(l\), \(l'\), \(l''\ldots\) are the numbers defined above for the \NFolio{WE68}{327}former, \(l^{(\nu)}\) is also the exponent of the highest power of \((s-c)\) that divides \(R^{(\nu)}(s)\). Now, as we have already observed, every divisor of \(R^{(\nu)}(s)\) is also a divisor of \(R(s)\), and the coefficient of \(R^{(\nu)}(s)\) is one. Hence for the determinants \([P, Q]\), \([P', Q']\) to have the same elementary divisors it is necessary and sufficient that the equations
\[R(s)=\overline{R}(s), R'(s)=\overline{R}'(s)\text{ etc.}\tag{64}\]
hold for every value of \(s\).

\Head{\SecKey{1-s4}4.}
The expressions found in \Go{en-1-s2}{§ 2}
\[\begin{aligned}\overline{P}&=\sum_{\lambda}[a_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}-h(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}],\\ \overline{Q}&=\sum_{\lambda}[b_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+g(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}],\end{aligned}\tag{65}\]
which become \(P\), \(Q\) when for
\[\begin{gathered}X_{10}\ldots X_{1(e_1-1)}\ldots X_{\varrho 0}\ldots X_{\varrho(e_{\varrho}-1)}\\ Y_{10}\ldots Y_{1(e_1-1)}\ldots Y_{\varrho 0}\ldots Y_{\varrho(e_{\varrho}-1)}\end{gathered}\]
we substitute the functions of \(x_1\ldots x_n\) and \(y_1\ldots y_n\) given there (eq. \Go{en-eq-21-48}{48}), have this peculiarity. Considered as bilinear forms in the quantities \(X\), \(Y\), they are completely determined as soon as we know the elementary divisors of \([P, Q]\) and have suitably chosen the numbers \(g\), \(h\). The converse question now arises. If in these forms we take the numbers \(e_1\ldots e_{\varrho}\) and the constants \(a_1\), \(b_1\ldots a_{\varrho}\), \(b_{\varrho}\), \(g\), \(h\) subject to the conditions
\[\begin{gathered}e_1+\ldots+e_{\varrho}=n\\ ga_1+hb_1=1\ldots ga_{\varrho}+hb_{\varrho}=1\end{gathered}\tag{66}\]
but otherwise at will, does the determinant
\[[\overline{P}, \overline{Q}]\]
always have the elementary divisors \NFolio{WE68}{328}\[(a_1p+b_1q)^{e_1}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
?

If
\[\begin{aligned}P_{\lambda}&=a_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}-h(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1}\\ Q_{\lambda}&=b_{\lambda}(X_{\lambda}Y_{\lambda})_{e_{\lambda}}+g(X_{\lambda}Y_{\lambda})_{e_{\lambda}-1},\end{aligned}\tag{67}\]
then on putting
\[a_{\lambda}p+b_{\lambda}q=u, gq-hp=v\]
we have
\[[P_{\lambda}, Q_{\lambda}]=\begin{vmatrix}0,&0&\ldots&0,&v,&u\\ 0,&0&\ldots&v,&u,&0\\ \hdotsfor{6}\\ v,&u&\ldots&0,&0,&0\\ u,&0&\ldots&0,&0,&0\end{vmatrix}=\pm u^{e_{\lambda}}.\tag{68}\]
Further, the minor of \([P_{\lambda}, Q_{\lambda}]\) whose array of elements we get by striking out the last row and the last column of the array above is equal to \(\pm v^{e_{\lambda}-1}\) and hence is not divisible by \(a_{\lambda}p+b_{\lambda}q\). Consequently the determinant
\[[P_{\lambda}, Q_{\lambda}]\text{ has just the \Sp{one} elementary divisor }(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}.\]
It follows in the first place that
\[[\overline{P}, \overline{Q}]=\prod_{\lambda}[P_{\lambda}, Q_{\lambda}]=\pm\prod_{\lambda}(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}.\tag{69}\]
Further, of the minors of order \((n-\varkappa)\) of \([\overline{P}, \overline{Q}]\) only the following do not vanish identically in \(p\), \(q\). If we denote by
\[[P_{\lambda}, Q_{\lambda}]^{(m)}\]
any minor of order \((e_{\lambda}-m)\) of \([P_{\lambda}, Q_{\lambda}]\) or, when \(m=0\), this determinant itself, they are the ones we can write in the form
\[\prod_{\lambda}[P_{\lambda}, Q_{\lambda}]^{(m_{\lambda})}\tag{70}\]
where we must have
\[\sum_{\lambda}m_{\lambda}=\varkappa.\tag{71}\]
For each linear divisor of \NFolio{WE68}{329}\([\overline{P}, \overline{Q}]\) we must therefore find how many times it occurs as a factor in all these products.

Let \(ap+bq\) be any one of these divisors, \(\lambda_1\ldots\lambda_r\) the values of \(\lambda\) for which \(a_{\lambda}=a\), \(b_{\lambda}=b\), and
\[e\ldots e^{(r-1)}\]
the corresponding exponents \(e_{\lambda}\), but arranged so that none is greater than the one before it.

Now if \(\varkappa\geqq r\), there is at least one of the minors in question in which \(m_{\lambda}\) has the value \(1\) for \(\lambda=\lambda_1\ldots\lambda_r\), and this minor does \Sp{not} contain the factor \(ap+bq\). But if \(\varkappa<r\), at least \(\varrho-\varkappa=\varrho-r+(r-\varkappa)\) of the numbers \(m_1\ldots m_{\varrho}\) must be zero, so that among those with the indices \(\lambda_1\ldots\lambda_r\) there must be at least \((r-\varkappa)\) zeros. Thus every minor of order \((n-\varkappa)\) is divisible by a power of \(ap+bq\) whose exponent is the sum of \((r-\varkappa)\) of the numbers
\[e\ldots e^{(r-1)}\]
and is therefore certainly no less than
\[\sum_{(k=\varkappa\ldots r-1)}e^{(k)}.\]
Hence if we put
\[\EqKey{en-eq-38-72}\begin{gathered}l=e+\ldots+e^{(r-1)}, l'=l-e, l''=l'-e'\\ \text{etc.}\end{gathered}\tag{72}\]
every minor of order \((n-\varkappa)\) of \([\overline{P}, \overline{Q}]\) has the divisor
\[(ap+bq)^{l^{(\varkappa)}}\]
provided \(\varkappa<r\). But among them there is always one that is not divisible by a higher power of \(ap+bq\). We get such a minor by giving the value one to the \(\varkappa\) numbers \(m_{\lambda}\) whose indices correspond to the exponents
\[e\ldots e^{(\varkappa-1)}\]
and the value \(0\) to all the others. Thus
\[(ap+bq)^{l}\]
\NFolio{WE68}{330}is the highest power of \(ap+bq\) that divides \([\overline{P}, \overline{Q}]\), and
\[(ap+bq)^{l^{(\varkappa)}}\]
the highest that divides all the minors of order \((n-\varkappa)\) of \([\overline{P}, \overline{Q}]\).\Fn{If, starting from the original forms \(P\), \(Q\), we determine for a linear divisor \(ap+bq\) of \([P, Q]\) the corresponding exponents \(e\ldots e^{(r-1)}\) in the way indicated at the beginning, we get
\[e=l-l', e'=l'-l''\ldots e^{(r-1)}=l^{(r-1)}.\]
But since the sequence of numbers \(l\), \(l'\ldots\) does not change when we consider \(ap+bq\) as a divisor of \([\overline{P}, \overline{Q}]\), equations \Go{en-eq-38-72}{(72)} give the same values of \(e\ldots e^{(r-1)}\) on the assumption that
\[e\geqq e'\ldots\geqq e^{(r-1)}.\]
We may conclude from this that when \(r>1\) we must have
\[\begin{aligned}&&l^{(\varkappa-1)}-l^{(\varkappa)}&\geqq l^{(\varkappa)}-l^{(\varkappa+1)}\\ &\text{or }&2l^{(\varkappa)}&\leqq l^{(\varkappa-1)}+l^{(\varkappa+1)}\end{aligned}\quad (\varkappa=1\ldots r-1).\]
This is also easy to prove directly by means of the relations \Go{en-eq-14-27}{(27)} above.} It follows at once that the factors
\[(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}\]
in the preceding expression for \([\overline{P}, \overline{Q}]\) \Sp{are indeed all elementary divisors of this determinant}. The answer to the question raised is therefore yes.

To give an application of the theorem just proved, I will consider the case where the determinant \([P, Q]\) has \(n\) elementary divisors --- some of which, however, may be equal --- so that the exponents \(e_1\ldots e_n\) are all one. Then according to formulas (\Go{en-eq-20-44}{44}--\Go{en-eq-21-48}{48}) we get: \NFolio{WE68}{331}\[\begin{aligned}P&=a_1X_1Y_1+a_2X_2Y_2\ldots+a_nX_nY_n,\\ Q&=b_1X_1Y_1+b_2X_2Y_2\ldots+b_nX_nY_n,\\ X_{\lambda}&=\sum_{\beta}(\beta,\lambda)'\frac{\partial(gP+hQ)}{\partial y_{\beta}},\quad x_{\alpha}=\sum_{\lambda}(\alpha,\lambda)X_{\lambda},\\ Y_{\lambda}&=\sum_{\alpha}(\alpha,\lambda)\frac{\partial(gP+hQ)}{\partial x_{\alpha}},\quad y_{\beta}=\sum_{\lambda}(\beta,\lambda)'Y_{\lambda},\end{aligned}\tag{73}\]
where we have written \(X_{\lambda}\), \(Y_{\lambda}\), \((\alpha,\lambda)\), \((\beta,\lambda)'\) for \(X_{\lambda 0}\), \(Y_{\lambda 0}\), \((\alpha,\lambda,0)\), \((\beta,\lambda,0)'\). But by what precedes, the determinant of the form
\[p\overline{P}+q\overline{Q}=\sum_{\lambda}(a_{\lambda}p+b_{\lambda}q)X_{\lambda}Y_{\lambda}\]
has the elementary divisors
\[a_1p+b_1q\ldots a_np+b_nq\]
it is therefore \Sp{necessary}, if \(P\), \(Q\) are to be expressible in the form indicated, that the determinant \([P, Q]\) have \(n\) elementary divisors. Now if \([P, Q]\) contains one of its linear divisors to the power \(l\), and the corresponding exponents \(e\), \(e'\ldots\) are all one, we have \(l'=l-1\), \(l''=l-2\ldots\) etc., \(r=l\), and hence this divisor is also common to all the minors of order \((n-l+1)\). And since, conversely, a linear divisor common to all these determinants occurs as a factor in \([P, Q]\) with multiplicity at least \(l\), we have the theorem:

\Sp{For it to be possible to express the forms \(P\), \(Q\) by means of \(n\) linear functions \(X_1\ldots X_n\) of \(x_1\ldots x_n\), and \(n\) others \(Y_1\ldots Y_n\) of \(y_1\ldots y_n\), in the form}
\[\begin{aligned}P&=a_1X_1Y_1+a_2X_2Y_2\ldots+a_nX_nY_n\\ Q&=b_1X_1Y_1+b_2X_2Y_2\ldots+b_nX_nY_n\end{aligned}\tag{74}\]
\Sp{it is necessary and sufficient that every linear divisor of the determinant \([P, Q]\), if it occurs there as a factor with multiplicity \(l\) and \(l>1\), also be a common divisor of all the minors of order \((n-l+1)\) of \([P, Q]\).}

\NFolio{WE68}{332}\Head{\SecKey{1-s5}5.}
From the theorems on bilinear forms developed above a number of analogous theorems on quadratic forms now follow at once.

\SecKey{1-i43}A. \Sp{If substitutions of the form}
\[x_1=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\tag{75}\]
\Sp{simultaneously transform two quadratic forms \(\mathfrak{P}\), \(\mathfrak{Q}\) in \(n\) variables \(x_1\ldots x_n\) into two others \(\mathfrak{P}'\), \(\mathfrak{Q}'\) in \(u_1\ldots u_n\), and the determinant of the substitution}
\[\begin{vmatrix}h_{11}&\ldots&h_{1n}\\ \hdotsfor{3}\\ h_{n1}&\ldots&h_{nn}\end{vmatrix}\]
\Sp{is different from zero, then the determinants of the two forms}
\[p\mathfrak{P}+q\mathfrak{Q}, p\mathfrak{P}'+q\mathfrak{Q}'\]
\Sp{have the same elementary divisors.}

For if we form the bilinear forms
\[\begin{aligned}P&=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{P}}{\partial x_{\beta}}y_{\beta},\quad Q=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{Q}}{\partial x_{\beta}}y_{\beta},\\ P'&=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{P}'}{\partial u_{\beta}}v_{\beta},\quad Q'=\sum_{\beta}\frac{1}{2}\frac{\partial\mathfrak{Q}'}{\partial u_{\beta}}v_{\beta},\end{aligned}\tag{76}\]
the determinants of \(p\mathfrak{P}+q\mathfrak{Q}\), \(p\mathfrak{P}'+q\mathfrak{Q}'\) are by definition identical with those of \(pP+qQ\), \(pP'+qQ'\). But the latter two have the same elementary divisors, because \(P\), \(Q\) become \(P'\), \(Q'\) when for \(x_1\ldots x_n\) we substitute the indicated functions of \(u_1\ldots u_n\) and for \(y_1\ldots y_n\) the same functions of \(v_1\ldots v_n\).

\SecKey{1-i45}\NFolio{WE68}{333}B. \Sp{Assume that the determinant of \(p\mathfrak{P}+q\mathfrak{Q}\), which we may again denote by \([\mathfrak{P}, \mathfrak{Q}]\), does not vanish identically in the quantities \(p\), \(q\). Let}
\[(a_1p+b_1q)^{e_1}, \ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
\Sp{be all its elementary divisors, and let the constants \(a_1\), \(b_1\) etc. be so determined that}
\[ga_1+hb_1=1, \ldots ga_{\varrho}+hb_{\varrho}=1\tag{77}\]
\Sp{where \(g\), \(h\) are any two integers for which the determinant of \(g\mathfrak{P}+h\mathfrak{Q}\) is different from zero. Then we can determine \(n\) homogeneous linear functions of \(x_1\ldots x_n\)}
\[X_{10}\ldots X_{1(e_1-1)}\ldots X_{\varrho 0}\ldots X_{\varrho(e_{\varrho}-1)}\]
\Sp{so that}
\[\EqKey{en-eq-45-78}\begin{aligned}\mathfrak{P}&=\sum_{\lambda}[a_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}-h(X_{\lambda}X_{\lambda})_{e_{\lambda}-1}]\\ \mathfrak{Q}&=\sum_{\lambda}[b_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}+g(X_{\lambda}X_{\lambda})_{e_{\lambda}-1}]\end{aligned}\tag{78}\]
\Sp{where in these formulas we are to put}
\[(X_{\lambda}X_{\lambda})_{e_{\lambda}-1}=0\]
\Sp{if \(e_{\lambda}=1\).}

For the coefficients of \(x_{\alpha}y_{\beta}\) and \(x_{\beta}y_{\alpha}\) are equal in both \(P\) and \(Q\). Thus, as already observed in \Go{en-1-s3}{§ 3}, when we write \(P\), \(Q\) in the form given in \Go{en-eq-20-44}{(44)}, \(Y_{\lambda\mu}\) is the same function of \(y_1\ldots y_n\) as \(X_{\lambda\mu}\) is of \(x_1\ldots x_n\), and hence \(Y_{\lambda\mu}=X_{\lambda\mu}\) if we put \(y_1=x_1\ldots y_n=x_n\), which at the same time turns \(P\), \(Q\) into \(\mathfrak{P}\), \(\mathfrak{Q}\).

\Sp{If we put}
\[X_{\lambda\mu}=\sum_{\beta}(\beta,\lambda,\mu)\left(\frac{1}{2}g\frac{\partial\mathfrak{P}}{\partial x_{\beta}}+\frac{1}{2}h\frac{\partial\mathfrak{Q}}{\partial x_{\beta}}\right)\tag{79}\]
\NFolio{WE68}{334}\Sp{then by eq.} \Go{en-eq-16-34}{(34)}
\[(\beta,\lambda,\mu)=\frac{C_{\beta\lambda\mu}}{\sqrt{C_{\lambda}}}\tag{80}\]
\Sp{where \(C_{\lambda}\) and \(C_{\beta\lambda\mu}\) are polynomials in \(a_{\lambda}\), \(b_{\lambda}\) and the coefficients of the forms \(\mathfrak{P}\), \(\mathfrak{Q}\). At the same time we have}
\[\EqKey{en-eq-47-81}x_{\alpha}=\sum_{\lambda}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha,\lambda,\mu)X_{\lambda\mu}.\tag{81}\]

C. \Sp{The converse of theorem \Go{en-1-i43}{(A.)} also holds. That is, if the forms \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{P}'\), \(\mathfrak{Q}'\) are such that the determinants of}
\[p\mathfrak{P}+q\mathfrak{Q}, p\mathfrak{P}'+q\mathfrak{Q}'\]
\Sp{have the same elementary divisors}
\[(a_1p+b_1q)^{e_1}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}\]
\Sp{then we can always determine the constants \(h_{11}\ldots h_{nn}\) so that the substitutions}
\[x_1=\sum_{\gamma}h_{1\gamma}u_{\gamma}\ldots x_n=\sum_{\gamma}h_{n\gamma}u_{\gamma}\]
\Sp{transform \(\mathfrak{P}\) into \(\mathfrak{P}'\) and at the same time \(\mathfrak{Q}\) into \(\mathfrak{Q}'\).}

To this end we must determine the \(n\) functions
\[U_{10}\ldots U_{1(e_1-1)}\ldots U_{\varrho 0}\ldots U_{\varrho(e_{\varrho}-1)}\]
of the quantities \(u_1\ldots u_n\) by means of which we can express \(\mathfrak{P}'\), \(\mathfrak{Q}'\) in the form
\[\begin{aligned}\mathfrak{P}'&=\sum_{\lambda}[a_{\lambda}(U_{\lambda}U_{\lambda})_{e_{\lambda}}-h(U_{\lambda}U_{\lambda})_{e_{\lambda}-1}]\\ \mathfrak{Q}'&=\sum_{\lambda}[b_{\lambda}(U_{\lambda}U_{\lambda})_{e_{\lambda}}+g(U_{\lambda}U_{\lambda})_{e_{\lambda}-1}]\end{aligned}.\tag{82}\]
Then by the preceding theorem
\[\mathfrak{P}=\mathfrak{P}', \mathfrak{Q}=\mathfrak{Q}'\tag{83}\]
if we put
\[x_{\alpha}=\sum_{\lambda}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha,\lambda,\mu)U_{\lambda\mu}.\tag{84}\]

\NFolio{WE68}{335}D. \Sp{The converse of theorem \Go{en-1-i45}{(B)} also holds. If we take the numbers \(e_1\ldots e_{\varrho}\) and the constants \(g\), \(h\), \(a_1\), \(b_1\ldots a_{\varrho}\), \(b_{\varrho}\) subject to the conditions}
\[\sum e_{\lambda}=n, ga_1+hb_1=1\ldots ga_{\varrho}+hb_{\varrho}=1\]
\Sp{but otherwise at will, and put}
\[\begin{gathered}\mathfrak{P}_{\lambda}=a_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}-h(X_{\lambda}X_{\lambda})_{e_{\lambda}-1},\\ \mathfrak{Q}_{\lambda}=b_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}+g(X_{\lambda}X_{\lambda})_{e_{\lambda}-1},\\ \overline{\mathfrak{P}}=\sum\mathfrak{P}_{\lambda},\quad \overline{\mathfrak{Q}}=\sum\mathfrak{Q}_{\lambda};\end{gathered}\]
\Sp{then the determinant \([\mathfrak{P}_{\lambda}, \mathfrak{Q}_{\lambda}]\), when we consider the form \(p\mathfrak{P}_{\lambda}+q\mathfrak{Q}_{\lambda}\) as a function of the \(e_{\lambda}\) quantities}
\[X_{\lambda 0}\ldots X_{\lambda(e_{\lambda}-1)}\]
\Sp{that occur in it, has only the one elementary divisor}
\[(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}\]
\Sp{and this is also an elementary divisor of the determinant \([\overline{\mathfrak{P}}, \overline{\mathfrak{Q}}]\).}

Thus if in \(\overline{\mathfrak{P}}\), \(\overline{\mathfrak{Q}}\) we substitute for the \(n\) quantities \(X\) arbitrary but mutually independent homogeneous linear functions of the variables \(x_1\ldots x_n\), we always get quadratic forms \(\mathfrak{P}\), \(\mathfrak{Q}\) such that the determinant \([\mathfrak{P}, \mathfrak{Q}]\) has the elementary divisors
\[(a_1p+b_1q)^{e_1}\ldots(a_{\varrho}p+b_{\varrho}q)^{e_{\varrho}}.\]

E. \Sp{If the number of elementary divisors of \([\mathfrak{P}, \mathfrak{Q}]\) is \(n\), so that each of the numbers \(e_{\lambda}\) is one, equations} (\Go{en-eq-45-78}{78}--\Go{en-eq-47-81}{81}) \Sp{take the form:} \NFolio{WE68}{336}\[\left\{\begin{aligned}\mathfrak{P}&=a_1X_1^{2}+a_2X_2^{2}\ldots+a_nX_n^{2},\\ \mathfrak{Q}&=b_1X_1^{2}+b_2X_2^{2}\ldots+b_nX_n^{2},\\ X_{\alpha}&=\sum_{\beta}(\beta,\alpha)\left(\frac{1}{2}g\frac{\partial\mathfrak{P}}{\partial x_{\beta}}+\frac{1}{2}h\frac{\partial\mathfrak{Q}}{\partial x_{\beta}}\right)\\ (\beta,\alpha)&=\frac{C_{\beta\alpha}}{\sqrt{C_{\alpha}}}\\ x_{\alpha}&=\sum_{\beta}(\alpha,\beta)X_{\beta},\end{aligned}\right.\tag{85}\]
\Sp{Here we have written \(\alpha\) for \(\lambda\) and \(C_{\beta\alpha}\) for \(C_{\beta\alpha 0}\).}

Conversely, if it is to be possible to build up \(\mathfrak{P}\), \(\mathfrak{Q}\) from the squares of linear functions of the quantities \(x_1\ldots x_n\), the numbers \(e_{\lambda}\) \Sp{must} all be one. Now for this it is necessary and sufficient that every linear divisor of the determinant \([\mathfrak{P}, \mathfrak{Q}]\) that occurs in it as a factor with multiplicity \(l\) also be a common divisor of all the minors of order \((n-l+1)\) of \([\mathfrak{P}, \mathfrak{Q}]\).

F. \Sp{This condition, as I showed in the paper cited above} (Monatsberichte der Akademie for 1858, p. 207), \Sp{is always satisfied if the coefficients of \(\mathfrak{P}\), \(\mathfrak{Q}\) are real and among the forms}
\[p\mathfrak{P}+q\mathfrak{Q}\]
\Sp{there is any one that, for real values of \(x_1\ldots x_n\), can be zero only when these quantities themselves all vanish.}

Now that we have worked out in full the expressions for \(\mathfrak{P}\), \(\mathfrak{Q}\) in terms of the quantities \(X\), we can derive the proof of this theorem directly from the equation
\[g\mathfrak{P}+h\mathfrak{Q}=\sum_{\lambda}(X_{\lambda}X_{\lambda})_{e_{\lambda}}.\]
For this purpose, however, we must give the quantities \(g\), \(h\), \(g'\), \(h'\) arbitrary real values, subject only to the condition that \(gh'-hg'=1\) and that the determinant of the form \(g\mathfrak{P}+h\mathfrak{Q}\) does not vanish. \NFolio{WE68}{337}Suppose now that for a particular value of \(\lambda\) the quotient \(\frac{b_{\lambda}}{a_{\lambda}}\) is real, and hence by the equation \(ga_{\lambda}+hb_{\lambda}=1\) each of the quantities \(a_{\lambda}\), \(b_{\lambda}\) is itself real, and let \(\varepsilon_{\lambda}\) denote plus one or minus one according as \(C_{\lambda}\) is positive or negative. Then, if we put
\[X_{\lambda\mu}=\sqrt{\varepsilon_{\lambda}}\cdot\mathfrak{X}_{\lambda\mu}\]
\(\mathfrak{X}_{\lambda\mu}\) becomes a linear function of \(x_1\ldots x_n\) with real coefficients, and we have
\[(X_{\lambda}X_{\lambda})_{e_{\lambda}}=\varepsilon_{\lambda}(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}.\]
If, on the other hand, \(\frac{b_{\lambda}}{a_{\lambda}}\) is a complex quantity, the elementary divisor
\[(a_{\lambda}p+b_{\lambda}q)^{e_{\lambda}}\]
of \([\mathfrak{P}, \mathfrak{Q}]\) is accompanied by a second
\[(a_{\lambda'}p+b_{\lambda'}q)^{e_{\lambda}}\]
in which \(a_{\lambda'}\), \(b_{\lambda'}\) are the complex conjugates of \(a_{\lambda}\), \(b_{\lambda}\). If we then give the square roots \(\sqrt{C_{\lambda}}\), \(\sqrt{C_{\lambda'}}\) conjugate values as well, and put
\[\begin{aligned}X_{\lambda\mu}&=\mathfrak{X}_{\lambda\mu}+i\mathfrak{X}_{\lambda\mu}'\\ X_{\lambda'\mu}&=\mathfrak{X}_{\lambda\mu}-i\mathfrak{X}_{\lambda\mu}',\end{aligned}\]
then \(\mathfrak{X}_{\lambda\mu}\) and \(\mathfrak{X}_{\lambda\mu}'\) too become linear functions of \(x_1\ldots x_n\) with real coefficients, and we have
\[(X_{\lambda}X_{\lambda})_{e_{\lambda}}+(X_{\lambda'}X_{\lambda'})_{e_{\lambda'}}=2(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}-2(\mathfrak{X}_{\lambda}'\mathfrak{X}_{\lambda}')_{e_{\lambda}}.\]
Thus if among the quotients \(\frac{b_{\lambda}}{a_{\lambda}}\) there are \(\sigma\) real ones, we can write \(g\mathfrak{P}+h\mathfrak{Q}\) in the form
\[g\mathfrak{P}+h\mathfrak{Q}=\sum_{\lambda=1\ldots\sigma}\varepsilon_{\lambda}(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}+2\sum_{\left(\lambda=\sigma+1\ldots\sigma+\frac{\varrho-\sigma}{2}\right)}\left[(\mathfrak{X}_{\lambda}\mathfrak{X}_{\lambda})_{e_{\lambda}}-(\mathfrak{X}_{\lambda}'\mathfrak{X}_{\lambda}')_{e_{\lambda}}\right]\]
in such a way that real values of the original variables \(x\) always give real values of the newly introduced \(\mathfrak{X}\) as well. If now for some value of \(\lambda\) the exponent satisfies \NFolio{WE68}{338}\(e_{\lambda}>1\), then \(g\mathfrak{P}+h\mathfrak{Q}=0\) when we set all the quantities \(\mathfrak{X}\), \(\mathfrak{X}'\) except \(\mathfrak{X}_{\lambda 0}\) equal to zero. Further, if \(\lambda\) is one of the numbers \(\sigma+1\ldots\sigma+\frac{\varrho-\sigma}{2}\), then even when \(e_{\lambda}=1\) we can make \(g\mathfrak{P}+h\mathfrak{Q}\) vanish by putting \(\mathfrak{X}_{\lambda 0}=\mathfrak{X}_{\lambda 0}'\) and setting the remaining \(\mathfrak{X}\), \(\mathfrak{X}'\) equal to zero. It follows that if among the forms \(g\mathfrak{P}+h\mathfrak{Q}\) there is one that, for real values of the variables \(x_1\ldots x_n\), vanishes only when they all vanish, the determinant of \(p\mathfrak{P}+q\mathfrak{Q}\) must have \(n\) elementary divisors and at the same time the quotients \(\frac{b_{\lambda}}{a_{\lambda}}\) must all be real. But then the preceding equation takes the form
\[g\mathfrak{P}+h\mathfrak{Q}=\sum_{(\lambda=1\ldots\varrho)}\varepsilon_{\lambda}\mathfrak{X}_{\lambda}^{2}\]
(where we have written \(\mathfrak{X}_{\lambda}\) for \(\mathfrak{X}_{\lambda 0}\)) and so the numbers \(\varepsilon_{\lambda}\) must all have the same value \((\varepsilon)\). Further, by eq. \Go{en-eq-18-38}{(38)} we have
\[g'\mathfrak{P}+h'\mathfrak{Q}=\sum_{\lambda}\varepsilon_{\lambda}c_{\lambda}\mathfrak{X}_{\lambda}^{2}\]
and hence
\[\begin{aligned}\mathfrak{P}&=\varepsilon\sum_{\lambda}a_{\lambda}\mathfrak{X}_{\lambda}^{2},\\ \mathfrak{Q}&=\varepsilon\sum_{\lambda}b_{\lambda}\mathfrak{X}_{\lambda}^{2},\end{aligned}\]
where \(\varepsilon=\pm 1\), \(\mathfrak{X}_1\ldots\mathfrak{X}_{\varrho}\) are homogeneous linear functions of \(x_1\ldots x_n\) with real coefficients, and the constants \(a_{\lambda}\), \(b_{\lambda}\) are likewise all real quantities.

\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Functions without a derivative (1872)}
\Source{\emph{Mathematische Werke}~II (1895), pp.~71--74}
\PaperTitle{\NFolio{WE72}{71}On Continuous Functions of a Real Argument That Have a Definite Differential Quotient for No Value of the Argument}
\noindent \NFolio{WE72}{72}This paper is not translated here, because there is a good English translation of the whole: “On Continuous Functions of a Real Argument that do not have a Well-defined Differential Quotient”, in G.~A.~Edgar (ed.), \emph{Classics on Fractals} (1993), pp.~3--7. The \href{https://api.pageplace.de/preview/DT0400.9780429691225_A36700312/preview-9780429691225_A36700312.pdf}{preview of the publisher} shows it in full. \NFolio{WE72}{73}Its title leaves out “for no value of the argument”, which is the point of the paper. Weierstrass printed the proof once more in 1886. \NFolio{WE72}{74}It stands \Go{en-f-WE86-97}{on pp.~97--100 of his book}, in English here.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Representing arbitrary functions (1885)}
\Source{\emph{Mathematische Werke}~III (1903), pp.~1--37; first in the \emph{Sitzungsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1885, pp.~633--639 and 789--805}
\PaperTitle{\NFolio{WE85w}{1}On the Analytic Representability of So-Called Arbitrary Functions of Real Arguments.}
\Center{(From the report of the meetings of the Royal Academy of Sciences of July 9 and 30, 1885.)}
\Head{\SecKey{3-s1}1.}
If for the present we confine ourselves to functions of \Sp{one} variable, we may state the main result of the following investigation in these terms:

Let \(x\) be a real variable that can take every value in the interval \((-\infty\cdots+\infty)\), and let \(f(x)\) be a real function of \(x\), continuous throughout. Then one can always form in many ways a series of entire functions \(f_{1}(x)\), \(f_{2}(x)\), \(\ldots\) such that for every one of the values of \(x\) in question
\[f(x)=f_{1}(x)+f_{2}(x)+\cdots.\]
Moreover, the series \(f_{1}(x)+f_{2}(x)+\cdots\) converges uniformly in every finite interval.

If \(f(x)\) is a continuous real function uniquely defined for every real value of the variable \(x\), and its absolute value has a finite upper bound, then, as is well known, the following equation holds, in which \(u\) denotes a second real variable and \(k\) is to be understood as a positive quantity independent of \(x\) and \(u\):
\[\EqKey{en-eq-72-1}\operatorname*{Lim}_{k=0}\frac{1}{k\sqrt{\pi}}\int_{-\infty}^{+\infty}f(u)e^{-\left(\frac{u-x}{k}\right)^{2}}du=f(x).\tag{1.}\]

It is easy to generalize the theorem expressed by this equation.

\NFolio{WE85w}{2}Take any function \(\psi(x)\) of the same kind as \(f(x)\) which does not change sign, satisfies the equation \(\psi(-x)=\psi(x)\) and meets the further condition that the integral
\[\int_{0}^{+\infty}\psi(x)dx\]
must have a finite value, which we will denote by \(\omega\). If we then put
\[F(x,k)=\frac{1}{2k\omega}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du\tag{2.}\]
we have
\[\EqKey{en-eq-74-3}\operatorname*{Lim}_{k=0}F(x,k)=f(x).\tag{3.}\]

On the proof of equations \Go{en-eq-72-1}{(1.)} and \Go{en-eq-74-3}{(3.)} let me make the following remark. Let \(a_{1}\), \(a_{2}\), \(b_{1}\), \(b_{2}\) be positive quantities, \(b_{1}>a_{1}\), \(b_{2}>a_{2}\). Then we have
\[\begin{aligned}&\frac{1}{k}\int_{-b_{1}}^{b_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du-\frac{1}{k}\int_{-a_{1}}^{a_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du\\&\quad=\frac{1}{k}\int_{-b_{1}}^{-a_{1}}f(u)\psi\left(\frac{u-x}{k}\right)du+\frac{1}{k}\int_{a_{2}}^{b_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du\\&\quad=f(-b_{1}\cdots-a_{1})\int_{\frac{a_{1}+x}{k}}^{\frac{b_{1}+x}{k}}\psi(u)du+f(a_{2}\ldots b_{2})\int_{\frac{a_{2}-x}{k}}^{\frac{b_{2}-x}{k}}\psi(u)du.\FnM{en4}\end{aligned}\]\par\nobreak \FnT{en4}{I use \(f(x_{1}\ldots x_{2})\) to denote a mean value between the least and greatest of the values that \(f(x)\) takes in the interval from \(x=x_{1}\) to \(x=x_{2}\).}

Taken together with the assumptions made about the functions \(f(x)\), \(\psi(x)\), this equation shows that the integral
\[\frac{1}{k}\int_{-a_{1}}^{a_{2}}f(u)\psi\left(\frac{u-x}{k}\right)du\]
if we give the quantities \(x\), \(k\) fixed values and then let \(a_{1}\), \(a_{2}\) become infinitely large independently of one another, approaches a definite \NFolio{WE85w}{3}finite limit, and thus that the integral
\[\frac{1}{k}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du\]
is a well-defined quantity.

This being settled, let \(\delta\) now be a positive quantity which we may take as small as we please. Then
\[\begin{aligned}F(x,k)&=\frac{1}{2k\omega}\int_{-\infty}^{x-\delta}f(u)\psi\left(\frac{u-x}{k}\right)du+\frac{1}{2k\omega}\int_{x+\delta}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du\\&+\frac{1}{2k\omega}\int_{x-\delta}^{x}f(u)\psi\left(\frac{u-x}{k}\right)du+\frac{1}{2k\omega}\int_{x}^{x+\delta}f(u)\psi\left(\frac{u-x}{k}\right)du\\&=\frac{1}{2\omega}f(-\infty\ldots x-\delta)\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du+\frac{1}{2\omega}f(x+\delta\cdots+\infty)\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du\\&+\frac{1}{2\omega}\int_{0}^{\frac{\delta}{k}}(f(x-ku)+f(x+ku))\psi(u)du.\end{aligned}\]

It follows that
\[\begin{aligned}F(x,k)-f(x)&=\frac{f(-\infty\cdots+\infty)-f(x)}{\omega}\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du\\&+\frac{1}{2\omega}\int_{0}^{\frac{\delta}{k}}(f(x-ku)+f(x+ku)-2f(x))\psi(u)du\\&=\frac{f(-\infty\cdots+\infty)-f(x)}{\omega}\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du\\&+\frac{1}{2}\varepsilon_{1}(f(x-\varepsilon\delta)+f(x+\varepsilon\delta)-2f(x)),\end{aligned}\]
where \(\varepsilon\), \(\varepsilon_{1}\) denote positive quantities between \(0\) and \(1\).

Now let \(x_{1}\), \(x_{2}\) be any two fixed values of \(x\), \(G\) the least upper bound of the absolute value of \(f(x)\), and \(g_{1}\), \(g_{2}\) two positive quantities which we may take as small as we please. We can first give \(\delta\) so small a value that the absolute value of
\[\frac{1}{2}(f(x-u)+f(x+u)-2f(x))\]
\NFolio{WE85w}{4}is always less than \(g_{1}\) when \(x\) is taken in the interval \((x_{1}\ldots x_{2})\) and at the same time \(u\) in the interval \((0\ldots\delta)\). Once we have fixed such a value of \(\delta\), we can further determine a positive quantity \(k'\) so that for every \(k\) \(<k'\) we have
\[\frac{2G}{\omega}\int_{\frac{\delta}{k}}^{+\infty}\psi(u)du<g_{2}\]
and hence, by the preceding equation, the difference between \(F(x,k)\) and \(f(x)\) is less in absolute value than \(g_{1}+g_{2}\), and this for every one of the values of \(x\) in question.

Thus we have proved not only that for each individual value of \(x\), \(F(x,k)\) approaches the limit \(f(x)\) as \(k\) becomes infinitely small, but also that the approach is uniform for all values of \(x\) in a finite interval.

From equation \Go{en-eq-74-3}{(3.)} I now draw a remarkable conclusion.

Among the functions \(\psi(x)\) that meet the conditions given above there are countless transcendental entire functions for which, moreover, the corresponding functions \(F(x,k)\) can, for each fixed value of the quantity \(k\), be expanded in everywhere convergent power series in \(x\). If we take for \(\psi(x)\) such a function, for example \(\psi(x)=e^{-xx}\), we have the following theorem:

A. ``If \(f(x)\) is a function uniquely defined only for real values of the variable \(x\) and continuous throughout, one can construct in many ways a transcendental \Sp{entire} function \(F(x,k)\) which contains, besides \(x\), a variable (positive) parameter \(k\) and is such that for every real value of \(x\) the equation
\[\operatorname*{Lim}_{k=0}F(x,k)=f(x)\]
holds.''

If, further, we restrict the variable \(x\) to any finite interval, then, as we have shown, for any positive quantity \(g'\), however small, we can choose a value \(k'\) of the parameter \(k\) so small that for every value of \(x\) the difference between \NFolio{WE85w}{5}\(F(x,k')\) and \(f(x)\) is less in absolute value than \(g'\). If we then write \(F(x,k')\) as a power series
\[A_{0}+A_{1}x+A_{2}x^{2}+\cdots\]
and denote the sum of the first \(n\) terms of this series by \(G(x)\), we can, on taking another positive quantity \(g''\), choose \(n\) so large that for every value of \(x\) in the chosen interval the absolute value of \(F(x,k')-G(x)\) is less than \(g''\), and hence the absolute value of \(f(x)-G(x)\) less than \(g'+g''\).

This proves the following:

B. ``If \(f(x)\) is a function of the kind indicated, and the variable \(x\) is restricted to any finite interval, then, given an arbitrarily small positive quantity \(g\), one can determine in many ways a \Sp{polynomial} \(G(x)\) which approximates the function \(f(x)\) so closely in the specified interval that the difference \(f(x)-G(x)\) is always less in absolute value than \(g\).''

Now take two infinite sequences of positive quantities
\[\begin{aligned}&a_{1},a_{2},a_{3},\ldots,\\&g_{1},g_{2},g_{3},\ldots\end{aligned}\]
such that \(\operatorname*{Lim}\limits_{n=\infty}a_{n}=\infty\) and \(\sum\limits_{\nu=1}^{\infty}g_{\nu}\) has a finite value. Then by what precedes we can determine a sequence of polynomials
\[G_{1}(x),G_{2}(x),G_{3}(x),\ldots\]
such that (for \(\nu=1,2,\ldots\infty\))
\[|f(x)-G_{\nu}(x)|<g_{\nu}\]
whenever \(x\) lies in the interval \((-a_{\nu}\ldots a_{\nu})\). If we then put
\[f_{0}(x)=G_{1}(x),\quad f_{\nu}(x)=G_{\nu+1}(x)-G_{\nu}(x)\]
we have
\[\sum_{\nu=0}^{n}f_{\nu}(x)=G_{n+1}(x)\]
and for every fixed value of \(x\)
\[\operatorname*{Lim}_{n=\infty}G_{n+1}(x)=f(x)\]
\NFolio{WE85w}{6}whence
\[f(x)=\sum_{\nu=0}^{\infty}f_{\nu}(x).\]

Now let \(x_1\), \(x_2\) be any two fixed finite values of \(x\). It follows from the inequalities
\[\begin{aligned}&|f(x)-G_{\nu}(x)|<g_{\nu},&&(-a_{\nu}\leqq x\leqq a_{\nu})\\&|f(x)-G_{\nu+1}(x)|<g_{\nu+1},&&(-a_{\nu+1}\leqq x\leqq a_{\nu+1})\end{aligned}\]
that for every value of \(x\) in the interval \((x_1\ldots x_2)\) we have
\[|f_{\nu}(x)|<g_{\nu}+g_{\nu+1}\]
as soon as \(\nu\) is greater than a certain number \(\nu'\), defined by the requirement that every interval \((-a_{\nu}\ldots a_{\nu})\) for which \(\nu>\nu'\) must contain both values \(x_1\), \(x_2\). Thus we have
\[\sum_{\nu=\nu'+1}^{\infty}|f_{\nu}(x)|<\sum_{\nu=\nu'+1}^{\infty}(g_{\nu}+g_{\nu+1}),\text{ if }x_1\leqq x\leqq x_2\]
and consequently the series
\[\sum_{\nu=\nu'+1}^{\infty}f_{\nu}(x)\]
and hence also the series
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
converge \Sp{unconditionally} and \Sp{uniformly} for the values of \(x\) in the interval \((x_1\ldots x_2)\). But the only restriction on the choice of the quantities \(x_1\), \(x_2\) is that they must have finite real values, and the functions \(f_{\nu}(x)\) are independent of them. Thus the preceding series converges unconditionally for \Sp{every} value of \(x\) and uniformly in every interval
\[x_1\leqq x\leqq x_2\]
whose endpoints have finite values. We have, then, the theorem:

C. ``Every function \(f(x)\) of the kind indicated can be represented in many ways in the form of an infinite series whose terms are \Sp{polynomials} in \(x\). This series converges \NFolio{WE85w}{7}unconditionally for every finite value of \(x\) and uniformly in every interval \((x_1\ldots x_2)\) whose endpoints are finite quantities.''

As for theorem B., observe that to prove it we need only assume that \(\psi(x)\) is a transcendental entire function which for real values of \(x\) has the properties indicated above. There is no need to assume that \(F(x,k)\) too is an entire function of \(x\). This does not necessarily follow from the first assumption.

In fact, if we take \(a\), \(b\) to be any two real quantities and put
\[F_1(x,k)=\frac{1}{2k\omega}\int_{a}^{b}f(u)\psi\left(\frac{u-x}{k}\right)du\]
then for real values of \(x\) we have
\[F(x,k)=F_1(x,k)+\frac{1}{2\omega}\int_{\frac{x-a}{k}}^{+\infty}f(x-ku)\psi(u)du+\frac{1}{2\omega}\int_{\frac{b-x}{k}}^{+\infty}f(x+ku)\psi(u)du\]
and thus, if \(a\), \(b\), \(x_1\), \(x_2\) are chosen to satisfy the condition
\[a<x_1<x_2<b\]
and an arbitrarily small positive quantity \(g_1\) is given, we can fix the value of \(k\) so that for every value of \(x\) in the interval \((x_1\ldots x_2)\) the absolute value of the difference \(f(x)-F_1(x,k)\) is less than \(g_1\). With this understood, since \(F_1(x,k)\) is certainly a (transcendental) entire function of \(x\), we can further, on taking any second positive quantity \(g_2\), determine a \Sp{polynomial} \(G(x)\) so that in the interval \((x_1\leqq x\leqq x_2)\)
\[|G(x)-F_1(x,k)|<g_2\]
and hence
\[|f(x)-G(x)|<g_1+g_2.\]
This gives theorem B.

This proof of the theorem in question is, I believe, perfectly rigorous and suffices if all we want to show is that there do exist polynomials \(G(x)\) which approximate a given function \(f(x)\) at every point of an arbitrarily chosen interval \((x_1\ldots x_2)\) as closely \NFolio{WE85w}{8}as we please, and that we can actually determine them. On the other hand, the method of forming such functions given above has a serious defect. If we put
\[F_1(x,k)=\sum_{\nu=0}^{\infty}(k)_{\nu}x^{\nu}\]
where \((k)_{\nu}\) is a function of \(k\) for which we find the expression
\[(k)_{\nu}=\frac{(-1)^{\nu}}{2\omega k^{\nu}\nu!}\int_{\frac{a}{k}}^{\frac{b}{k}}f(ku)\frac{d^{\nu}\psi(u)}{du^{\nu}}du\]
and
\[G^{(n)}(x,k)=\sum_{\nu=0}^{n-1}(k)_{\nu}x^{\nu}\]
then to be sure, given any positive quantity \(\delta\), there are values of \(k\) and \(n\) for which in the interval \((x_1\leqq x\leqq x_2)\)
\[|f(x)-G^{(n)}(x,k)|<\delta.\]
But as \(\delta\) becomes infinitely small, \(k\) too becomes infinitely small, and we run into this difficulty. From the preceding expression for \((k)_{\nu}\) one cannot tell whether, as \(k\) becomes infinitely small, it approaches a finite limit or at least remains finite, which is absolutely necessary if by the method in question we are to get a usable approximation to the function \(f(x)\) for an arbitrarily small value \(\delta\).

But we can remedy this difficulty as follows.

Let \(f(x)\), as before, denote a continuous real function uniquely defined for every real value of the variable \(x\) whose absolute value has a finite least upper bound \((G)\). For \(\psi(x)\), on the other hand, take a transcendental entire function of which for the present we assume only that it is real for real values of \(x\) and satisfies the condition \(\psi(-x)=\psi(x)\). Further, let \(u\), \(v\) be independent real variables, and put
\[\sqrt{\psi(u+vi)\psi(u-vi)}=\psi(u,v)\]
where we are to give the square root its positive value. Then \NFolio{WE85w}{9}the absolute value of \(\frac{\psi(u+vi)}{\psi(u,v)}\) is \(1\), and hence if \(a\), \(b\) are real quantities we have
\[\EqKey{en-eq-94-4}\int_{a}^{b}f(u)\psi(u+vi)du=\int_{a}^{b}f(u)\frac{\psi(u+vi)}{\psi(u,v)}\cdot\psi(u,v)du=\varepsilon G\int_{a}^{b}\psi(u,v)du \tag{4.}\]
where \(\varepsilon\) denotes a complex quantity whose absolute value is less than \(1\). Suppose now that \(\psi(x)\) is such that the integral
\[\int_{0}^{+\infty}\psi(u,v)du\]
has a finite value for every value of \(v\). Then if \(a_1\), \(a_2\), \(b_1\), \(b_2\) are positive quantities, \(b_1>a_1\), \(b_2>a_2\), the integrals
\[\int_{a_2}^{b_2}\psi(u,v)du,\quad\int_{-b_1}^{-a_1}\psi(u,v)du\]
of which the second (since \(\psi(-u,v)=\psi(u,v)\)) is equal to
\[\int_{a_1}^{b_1}\psi(u,v)du\]
both become infinitely small as \(a_1\), \(a_2\) become infinitely large. By the preceding equation the same holds, then, for the integrals
\[\int_{-b_1}^{-a_1}f(u)\psi(u+vi)du,\quad\int_{a_2}^{b_2}f(u)\psi(u+vi)du\]
and so the integral
\[\int_{-\infty}^{+\infty}f(u)\psi(u+vi)du\]
has a definite finite value for every value of \(v\).

I will assume further that as \(a_2\) becomes infinitely large the integral
\[\int_{a_2}^{+\infty}\psi(u,v)du\]
converges \Sp{uniformly} \NFolio{WE85w}{10}to the limit zero for all values of \(v\) whose absolute value does not exceed an arbitrarily fixed bound. Then by equation \Go{en-eq-94-4}{(4.)} the same holds for the integral
\[\int_{a_2}^{+\infty}f(u)\psi(u+vi)du\]
and likewise, as \(a_1\) becomes infinitely large, for
\[\int_{-\infty}^{-a_1}f(u)\psi(u+vi)du.\]

Thus if \(V\), \(g\) are given positive quantities, of which \(V\) may be as large and \(g\) as small as we please, we can always determine two positive quantities \(a_1\), \(a_2\) so that the absolute value of the difference
\[\int_{-\infty}^{+\infty}f(u)\psi(u+vi)du-\int_{-a_1}^{a_2}f(u)\psi(u+vi)du\]
is less than \(g\) for every value of \(v\) satisfying the condition
\[-V\leqq v\leqq V.\]

Now let \(x=\xi+\xi'i\) be a complex variable and, as before, \(k\) a positive constant, \(\omega=\int_{0}^{+\infty}\psi(u)du\). Then by what precedes the integral
\[\EqKey{en-eq-97-5}\frac{1}{2\omega}\int_{-\infty}^{+\infty}f(\xi+ku)\psi\left(u-\frac{\xi'i}{k}\right)du=\frac{1}{2k\omega}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du \tag{5.}\]
is for every finite value of \(x\) a uniquely defined finite quantity, which we denoted above by \(F(x,k)\).

We must now prove that \(F(x,k)\) is a (transcendental) entire function of \(x\).

Fix an upper bound \(r\) for the absolute value of \(x\). Then, on taking two arbitrarily small positive quantities \(g'\), \(g''\), we can determine two others \(a_1\), \(a_2\) for which the absolute value of the sum
\[\frac{1}{2\omega}\int_{-\infty}^{-\frac{a_1+\xi}{k}}f(\xi+ku)\psi\left(u-\frac{\xi'i}{k}\right)du+\frac{1}{2\omega}\int_{\frac{a_2-\xi}{k}}^{+\infty}f(\xi+ku)\psi\left(u-\frac{\xi'i}{k}\right)du\]
is less than \(g'\) for all values of \(\xi\), \(\xi'\) satisfying the condition \NFolio{WE85w}{11}\[\xi^{2}+\xi'^{2}\leqq r^{2}.\]
We then have
\[F(x,k)=\frac{1}{2k\omega}\int_{-a_1}^{a_2}f(u)\psi\left(\frac{u-x}{k}\right)du+\varepsilon'g' \tag{6.}\]
where \(\varepsilon'\) denotes a quantity whose absolute value is less than \(1\). But the integral on the right of this equation can be expanded in an everywhere convergent power series \(\mathfrak{P}(x)\), and if we denote the sum of the first \(n\) terms of \(\frac{1}{2k\omega}\mathfrak{P}(x)\) by \(G^{(n)}(x)\), we can take \(n\) so large that for every value of \(x\) satisfying the condition \(|x|\leqq r\) we have
\[|F(x,k)-G^{(n)}(x)|<g'+g''.\]

With this established, we can go on to show, by the procedure used to prove Theorem C, that \(F(x,k)\) can be represented by an infinite series whose terms are polynomials in \(x\), and that this series converges uniformly for all values of \(x\) in any finite region. To do so, take two sequences of positive quantities
\[\begin{aligned}&r_1,\ r_2,\ r_3,\ \ldots,\\&g_1,\ g_2,\ g_3,\ \ldots\end{aligned}\]
such that \(\operatorname*{Lim}\limits_{n=\infty}r_n=\infty\) and \(\sum\limits_{n=1}^{\infty}g_n\) has a finite value. Then determine a sequence of polynomials \(G_1(x)\), \(G_2(x)\), \(G_3(x)\), \(\ldots\) such that for every value of \(x\) satisfying the condition \(|x|\leqq r_{\nu}\) we have
\[|F(x,k)-G_{\nu}(x)|<g_{\nu}\quad(\nu=1,2,\ldots\infty), \tag{7.}\]
and put
\[f_0(x)=G_1(x),\quad f_{\nu}(x)=G_{\nu+1}(x)-G_{\nu}(x). \tag{8.}\]
Then
\[F(x,k)=\sum_{\nu=0}^{\infty}f_{\nu}(x). \tag{9.}\]

But by a theorem I proved earlier by elementary means (Monatsberichte der Akademie for 1880, p. 723\Fn{[Cf. vol. II, p. 205 of this edition.]}), we can transform the series on the right of this equation, since it converges uniformly in every finite \NFolio{WE85w}{12}region, into a power series \(\mathfrak{P}(x)\) that converges for every finite value of \(x\).

If we take
\[\psi(x)=e^{-x^{2}}\]
then
\[\psi(u,v)=e^{-u^{2}+v^{2}}\]
and this function \(\psi(u,v)\) has the properties assumed above. The same holds if we put
\[\psi(x)=e^{-(c_1x^{2}+c_2x^{4}+\cdots+c_{\varrho}x^{2\varrho})}\]
and give the constant \(c_{\varrho}\) a positive value, while \(c_1\), \(\ldots\) \(c_{\varrho-1}\) may have any real values.

Thus there are indeed, as stated in the proof of Theorem A, countless functions \(\psi(x)\) for which the corresponding functions \(F(x,k)\) are transcendental entire functions.

Now let \(F(x,k)\) denote any particular one of these functions. The power series \(\mathfrak{P}(x)\) that represents it can be transformed into a series in \Sp{spherical functions} that likewise converges for every finite value of \(x\). For it follows at once from Mr. C. \Sp{Neumann}'s well-known theorem on the expansion of single-valued analytic functions of a complex variable \(x\) in spherical functions of the first kind that every entire function \(G(x)\) (transcendental or rational) can be represented by a series converging for every finite value of \(x\) and having the form
\[G(x)=\sum_{\nu=0}^{\infty}C_{\nu}\mathrm{P}^{(\nu)}(x).\FnM{en5}\]\par\nobreak \FnT{en5}{This can also be proved, by the way, as follows. The definition of the spherical functions gives
\[|\mathrm{P}^{(n)}(x)|\leqq|x+\sqrt{x^{2}-1}|^{n}\]
if we choose \(\sqrt{x^{2}-1}\) so that \(|x+\sqrt{x^{2}-1}|\geqq 1\). Further,
\[x^{n}=c_{n,0}\mathrm{P}^{(n)}(x)+c_{n,1}\mathrm{P}^{(n-2)}(x)+\cdots\]
and hence, if
\[\sum_{n=0}^{\infty}A_nx^{n}\]
is an everywhere convergent power series in \(x\),
\[\sum_{n=0}^{\infty}A_nx^{n}=\sum_{n}\sum_{\nu}A_nc_{n,\nu}\mathrm{P}^{(n-2\nu)}(x).\]
Now the \(c_{n,\nu}\) are all \Sp{positive} quantities and \(\sum\limits_{\nu}c_{n,\nu}=1\), so
\[\sum_{\nu}|c_{n,\nu}\mathrm{P}^{(n-2\nu)}(x)|\leqq|x+\sqrt{x^{2}-1}|^{n}.\]
It follows that \(\sum\limits_{n=0}^{\infty}\sum\limits_{\nu}|A_nc_{n,\nu}\mathrm{P}^{(n-2\nu)}(x)|\) is a finite quantity, and hence, if we put
\[C_{\mu}=\sum_{\substack{n,\nu\\(n-2\nu=\mu)}}c_{n,\nu}A_n=\sum_{\nu=0}^{\infty}c_{\mu+2\nu,\nu}A_{\mu+2\nu}\]
for \(\mu=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\infty\), we have
\[\sum_{n=0}^{\infty}A_nx^{n}=C_0+\sum_{\mu=1}^{\infty}C_{\mu}\mathrm{P}^{(\mu)}(x).\]
}

\NFolio{WE85w}{13}The coefficients of this series are such that
\[\sum_{\nu=0}^{\infty}|C_{\nu}|r^{\nu}\]
has a finite value for every positive value \(r\). Further, the series converges uniformly for all values of \(x\) in a finite region. (Cf. the paper by Mr. \Sp{Thomé}: ``Über die Reihen, welche nach Kugelfunctionen fortschreiten'', \Sp{Borchardt's} Journal, vol. 66, p. 337.) This last property of the series allows us to write
\[\int_{-1}^{+1}G(x')\mathrm{P}^{(\mu)}(x')dx'=\sum_{\nu=0}^{\infty}C_{\nu}\int_{-1}^{+1}\mathrm{P}^{(\mu)}(x')\mathrm{P}^{(\nu)}(x')dx',\]
where \(x'\) denotes a real variable. It follows that
\[C_{\mu}=\frac{2\mu+1}{2}\int_{-1}^{+1}G(x')\mathrm{P}^{(\mu)}(x')dx'\quad(\mu=0,1,\ldots\infty).\]

For the function \(F(x,k)\) we thus have
\[\begin{aligned}C_{\nu}&=\frac{2\nu+1}{2}\cdot\frac{1}{2k\omega}\int_{-1}^{+1}\mathrm{P}^{(\nu)}(x')dx'\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x'}{k}\right)du\\&=\frac{2\nu+1}{4\omega}\int_{-1}^{+1}\mathrm{P}^{(\nu)}(x')dx'\int_{-\infty}^{+\infty}f(x'+ku)\psi(u)du;\end{aligned}\]
\NFolio{WE85w}{14}hence, if we put
\[\frac{2\nu+1}{2}\int_{-1}^{+1}f(x'+u)\mathrm{P}^{(\nu)}(x')dx'=f_{\nu}(u),\]
we get
\[C_{\nu}=\frac{1}{2\omega}\int_{-\infty}^{+\infty}f_{\nu}(ku)\psi(u)du.\]

The function \(f_{\nu}(u)\), like \(f(u)\), is continuous throughout, and its absolute value is at most \((2\nu+1)G\), since the absolute value of \(\mathrm{P}^{(\nu)}(x')\) is no greater than \(1\) for values of \(x'\) in the interval \((-1\cdots+1)\). Now if \(a\) is any positive quantity, we have
\[C_{\nu}=\frac{1}{2\omega}\int_{-a}^{a}f_{\nu}(ku)\psi(u)du+\frac{1}{2\omega}\int_{a}^{+\infty}f_{\nu}(ku)\psi(u)du+\frac{1}{2\omega}\int_{-\infty}^{-a}f_{\nu}(ku)\psi(u)du\]
and
\[\begin{aligned}&\left|\int_{a}^{+\infty}f_{\nu}(ku)\psi(u)du\right|\leqq(2\nu+1)G\int_{a}^{+\infty}|\psi(u)|du,\\&\left|\int_{-\infty}^{-a}f_{\nu}(ku)\psi(u)du\right|\leqq(2\nu+1)G\int_{-\infty}^{-a}|\psi(u)|du;\end{aligned}\]
so if we let \(k\) become infinitely small, we get
\[\operatorname*{Lim}_{k=0}C_{\nu}=f_{\nu}(0)\cdot\frac{1}{2\omega}\int_{-a}^{+a}\psi(u)du+\cdots\]
where the omitted terms on the right become infinitely small as \(a\) becomes infinitely large. Since we may take \(a\) as large as we please, it follows that
\[\operatorname*{Lim}_{k=0}C_{\nu}=f_{\nu}(0)=\frac{2\nu+1}{2}\int_{-1}^{+1}f(x)\mathrm{P}^{(\nu)}(x)dx.\]

If we put
\[C_{\nu}=\frac{1}{2\omega}\int_{-\infty}^{+\infty}f_{\nu}(ku)\psi(u)du=\varphi_{\nu}(k)\]
and take \(\delta\) to be a real quantity whose absolute value is less than \(k\), we have
\[\varphi_{\nu}(k+\delta)-\varphi_{\nu}(k)=\frac{1}{2\omega}\int_{-a}^{+a}(f_{\nu}(ku+\delta u)-f_{\nu}(ku))\psi(u)du+\cdots\]
where again the omitted terms on the right become arbitrarily small \NFolio{WE85w}{15}if we take \(a\) large enough. Thus, given an arbitrarily small positive quantity \(\delta_1\), we can assign to \(a\) a definite value for which
\[\varphi_{\nu}(k+\delta)-\varphi_{\nu}(k)-\frac{1}{2\omega}\int_{-a}^{+a}(f_{\nu}(ku+\delta u)-f_{\nu}(ku))\psi(u)du\]
is less than \(\delta_1\) in absolute value, and this for arbitrary values of \(k\) and \(\delta\). Then, given a second, arbitrary positive quantity \(\delta_2\), we can also fix an upper bound \(\delta'\) for the absolute value of \(\delta\) such that
\[\frac{1}{2\omega}\int_{-a}^{a}(f_{\nu}(ku+\delta u)-f_{\nu}(ku))\psi(u)du\]
is less than \(\delta_2\) in absolute value, and hence
\[|\varphi_{\nu}(k+\delta)-\varphi_{\nu}(k)|<\delta_1+\delta_2\]
whenever \(|\delta|<\delta'\). Thus \(\varphi_{\nu}(k)\) is a continuous function of \(k\).

We have thus proved the following:

``If \(\psi(x)\) is a function of the kind described above, and
\[F(x,k)=\frac{1}{2k\omega}\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x}{k}\right)du\]
then for every finite complex value of \(x\) we have
\[F(x,k)=\sum_{\nu=0}^{\infty}\varphi_{\nu}(k)\mathrm{P}^{(\nu)}(x) \tag{10.}\]
if we put
\[\left\{\begin{aligned}f_{\nu}(u)&=\frac{2\nu+1}{2}\int_{-1}^{+1}f(x'+u)\mathrm{P}^{(\nu)}(x')dx'\\\varphi_{\nu}(k)&=\frac{1}{2\omega}\int_{-\infty}^{+\infty}f_{\nu}(ku)\psi(u)du\end{aligned}\right., \tag{11.}\]
and the \(\varphi_{\nu}(k)\) are then continuous functions of \(k\).''

Now let \(x\) again be a real variable, so that
\[f(x)=\operatorname*{Lim}_{k=0}F(x,k).\]
If we then restrict \(x\) to the interval
\[-a\leqq x\leqq a,\]
\NFolio{WE85w}{16}where \(a\) denotes any positive quantity, we can, after choosing an arbitrarily small positive quantity \(g'\), first give the parameter \(k\) a definite value \(k'\) for which
\[|f(x)-F(x,k')|<g'.\]
If we further denote by \(R\) the largest absolute value the quantity
\[x+\sqrt{x^{2}-1}\]
can take for the values of \(x\) now under consideration, we have
\[R=\left\{\begin{aligned}&1,&&\text{ if }a\leqq 1,\\&a+\sqrt{a^{2}-1},&&\text{ if }a>1,\end{aligned}\right.\]
and hence, by what we said above,
\[|\mathrm{P}^{(\nu)}(x)|\leqq R^{\nu}.\]

Now since the series
\[\sum_{\nu=0}^{\infty}|\varphi_{\nu}(k')|R^{\nu}\]
has a finite value, we can always, after choosing a second positive quantity \(g''\), find a positive integer \(n\) for which the absolute value of
\[\sum_{\nu=n+1}^{\infty}\varphi_{\nu}(k')\mathrm{P}^{(\nu)}(x)\]
is less than \(g''\). Thus if we put
\[\EqKey{en-eq-112-12}G^{(n)}(x,k)=\sum_{\nu=0}^{n}\varphi_{\nu}(k)\mathrm{P}^{(\nu)}(x) \tag{12.}\]
we have
\[|f(x)-G^{(n)}(x,k')|<g'+g''.\]

Accordingly we can state Theorem B above as follows:

``Let \(a\), \(g\) be positive quantities, the first of which may be taken as large and the second as small as we please. Then in the expression \(G^{(n)}(x,k)\) defined by equation \Go{en-eq-112-12}{(12.)}, which is a polynomial of degree \(n\) in \(x\), we can always give the parameter \(k\) and the number \(n\) such values that for the values of \(x\) in the interval \((-a\ldots a)\) \NFolio{WE85w}{17}the absolute value of the difference between
\[f(x)\text{ and }G^{(n)}(x,k)\]
is less than \(g\).''

The expression we have just developed for the function \(F(x,k)\) has one essential advantage over a power series representation of the same function. Its coefficients --- the \(\varphi_{\nu}(k)\) --- appear in a form that shows them to be continuous functions of the quantity \(k\) and shows that for each coefficient there is a bound that its absolute value never exceeds, whatever the value of \(k\), while at the same time, for each fixed value of \(k\), \(\operatorname*{Lim}\limits_{\nu=\infty}\varphi_{\nu}(k)=0\).

This removes the difficulty that arises, as I pointed out earlier, when we define the function \(G(x)\) in Theorem B as we did at first in deriving that theorem.

So far we have assumed that the absolute value of the function \(f(x)\) has a finite upper bound. We can drop this assumption if all we want is to find a polynomial \(G(x)\) that approximates the function \(f(x)\) on a given finite interval \((x_1\ldots x_2)\) so closely that the absolute value of the difference \(f(x)-G(x)\) lies below an arbitrarily prescribed bound \(g\) for every value of \(x\).

In fact, if we define a function \(f_1(x)\) by putting
\[\begin{aligned}f_1(x)&=f(x_1)&&\text{ for }x<x_1,\\f_1(x)&=f(x)&&\text{ for }x_1\leqq x\leqq x_2,\\f_1(x)&=f(x_2)&&\text{ for }x>x_2,\end{aligned}\]
then \(f_1(x)\) has the properties we have so far assumed for the function \(f(x)\), and we can therefore determine a function \(G(x)\) such that for every value of \(x\) in the interval \((x_1\ldots x_2)\) we have
\[|f_1(x)-G(x)|<g\]
and hence also
\[|f(x)-G(x)|<g.\]

\NFolio{WE85w}{18}Now in proving Theorem C the only assumption we made about the function \(f(x)\) was that, given any two positive quantities \(a_{\nu}\), \(g_{\nu}\), we could construct a polynomial \(G_{\nu}(x)\) for which
\[|f(x)-G_{\nu}(x)|<g_{\nu}\text{ holds if }-a_{\nu}\leqq x\leqq a_{\nu}\]
\Sp{and so the theorem in question holds as stated if we assume only that for every finite real value of \(x\) the function \(f(x)\) has a definite finite value that varies continuously with \(x\).}

It remains to examine how the theorems developed so far must be modified if we also drop the assumption that \(f(x)\) is continuous throughout. I will not go into this here, however.

\ShortRule
I will now assume that \(f(x)\) is a \Sp{periodic} function, that is, that its value does not change when its argument is increased by a certain positive quantity \(2c\). Then the corresponding function \(F(x,k)\) can also be represented by a \Sp{Fourier} series that converges for every complex value of \(x\) and whose coefficients are continuous functions of the quantity \(k\).

Equation \Go{en-eq-97-5}{(5.)} above gives
\[F(x+2c,k)=F(x,k)\]
so if we take \(z\) to be a new complex variable and put
\[\overline{F}(z)=F\left(\frac{c}{\pi i}\log z,k\right)\]
then \(\overline{F}(z)\) is a single-valued analytic function of \(z\) with only two singular points in the entire domain of this quantity, namely \(0\) and \(\infty\), and can therefore be expanded in an everywhere convergent series of the form
\[\sum_{\nu=-\infty}^{\nu=+\infty}C_{\nu}z^{\nu}.\]
\NFolio{WE85w}{19}If we put \(z=e^{\frac{\pi x}{c}i}\), we have \(\overline{F}(z)=F(x,k)\), and thus
\[F(x,k)=\sum_{\nu=-\infty}^{\nu=+\infty}C_{\nu}e^{\frac{\nu\pi x}{c}i}\]
for every finite value of \(x\).

Since this expansion of \(F(x,k)\) converges uniformly in every finite region of the variable \(x\), we have, if \(x'\) again denotes a real variable and \(n\) an integer,
\[\frac{1}{2c}\int_{-c}^{c}F(x',k)e^{-\frac{nx'\pi}{c}i}dx'=\frac{1}{2c}\sum_{\nu=-\infty}^{\nu=+\infty}C_{\nu}\int_{-c}^{c}e^{\frac{(\nu-n)\pi x'}{c}i}dx'=C_n.\]

Thus
\[\begin{aligned}2cC_n&=\frac{1}{2k\omega}\int_{-c}^{c}e^{-\frac{n\pi x'}{c}i}dx'\int_{-\infty}^{+\infty}f(u)\psi\left(\frac{u-x'}{k}\right)du\\&=\frac{1}{2\omega}\int_{-c}^{c}e^{-\frac{n\pi x'}{c}i}dx'\int_{-\infty}^{+\infty}f(x'+ku)\psi(u)du\\&=\frac{1}{2\omega}\int_{-\infty}^{+\infty}\psi(u)e^{\frac{nku\pi}{c}i}du\int_{-c}^{c}f(x'+ku)e^{-\frac{n\pi}{c}(x'+ku)i}dx'.\end{aligned}\]

Now if we put
\[f_1(x')=f(x')e^{-\frac{n\pi x'}{c}i}\]
and take \(x_0\) to be a quantity independent of \(x'\), we have
\[\begin{aligned}\int_{-c}^{c}f_1(x')dx'&=\int_{-c}^{x_0-c}f_1(x')dx'+\int_{x_0-c}^{c}f_1(x')dx'=\int_{x_0-c}^{c}f_1(x')dx'+\int_{-c}^{x_0-c}f_1(x'+2c)dx'\\&=\int_{x_0-c}^{c}f_1(x')dx'+\int_{c}^{x_0+c}f_1(x')dx'=\int_{x_0-c}^{x_0+c}f_1(x')dx'=\int_{-c}^{c}f_1(x'+x_0)dx';\end{aligned}\]
so
\[\int_{-c}^{c}f(x'+ku)e^{-\frac{n\pi}{c}(x'+ku)i}dx'=\int_{-c}^{c}f(x')e^{-\frac{n\pi x'}{c}i}dx'\]
and hence, if we take \(v\) to be any real quantity and put
\[\EqKey{en-eq-126-13}\varphi(v)=\frac{1}{2\omega}\int_{-\infty}^{+\infty}\psi(u)e^{uvi}du=\frac{1}{\omega}\int_{0}^{\infty}\psi(u)\cos(vu)du, \tag{13.}\]
\NFolio{WE85w}{20}we have
\[C_n=\varphi\left(\frac{nk\pi}{c}\right)\int_{-c}^{c}\frac{1}{2c}f(x')e^{-\frac{n\pi x'}{c}i}dx'. \tag{14.}\]

If we put
\[A_n=\frac{1}{2c}\int_{-c}^{c}f(x')\cos\left(\frac{n\pi}{c}x'\right)dx',\quad A_n'=\frac{1}{2c}\int_{-c}^{c}f(x')\sin\left(\frac{n\pi}{c}x'\right)dx' \tag{15.}\]
then
\[C_n=(A_n-iA_n')\varphi\left(\frac{nk\pi}{c}\right), \tag{16.}\]
and hence
\[\EqKey{en-eq-127-17}F(x,k)=A_0+2\sum_{n=1}^{\infty}\varphi\left(\frac{nk\pi}{c}\right)\cdot\left(A_n\cos\left(\frac{n\pi}{c}x\right)+A_n'\sin\left(\frac{n\pi}{c}x\right)\right). \tag{17.}\]

By formula \Go{en-eq-126-13}{(13.)}, \(\varphi(v)\) is a continuous function of \(v\) that takes the value \(1\) for \(v=0\).

If we put \(k=0\) in the expression on the right of the preceding equation, it reduces to
\[A_0+2\sum_{n=1}^{\infty}\left(A_n\cos\left(\frac{n\pi}{c}x\right)+A_n'\sin\left(\frac{n\pi}{c}x\right)\right)\]
that is, it becomes the series in which, by Fourier's theorem, the function \(f(x)\) can in general be expanded --- that is, if we leave out of account certain special functions that have yet to be adequately characterized. But as Mr. P. \Sp{du Bois-Reymond} was the first to show by an example, there are in fact functions \(f(x)\) which the above series fails to represent for certain values of \(x\), and there may even be infinitely many such values in every interval \((x_1\ldots x_2)\), however small. This shows that to find the limit which the series on the right of equation \Go{en-eq-127-17}{(17.)} approaches as \(k\) becomes infinitely small, we cannot always put \(k=0\) in each term of the series.

The series \(\sum\limits_{n=-\infty}^{n=+\infty}C_nz^{n}\) converges, as we have shown, for every value of \(z\) except the two values \(0\), \(\infty\). Thus the series
\[\sum_{n=1}^{\infty}C_nz^{n}\]
converges for every finite value of \(z\).

\NFolio{WE85w}{21}Now if, for example, we take
\[f(x)=\sum_{n=1}^{n=+\infty}\frac{2}{n^{2}}\cos\left(\frac{n\pi}{c}x\right)\]
then
\[A_n=\frac{1}{n^{2}},\quad A_n'=0\]
and hence
\[C_n=\frac{1}{n^{2}}\varphi\left(\frac{nk\pi}{c}\right)\]
it follows that the series
\[\sum_{n=1}^{\infty}\varphi\left(\frac{nk\pi}{c}\right)z^{n}\]
too converges for every finite value of \(z\).

Thus if we put
\[\chi(x;v)=\sum_{n=-\infty}^{n=+\infty}\varphi(nv)e^{nxi} \tag{18.}\]
then \(\chi(x;v)\) is a single-valued analytic function defined for every finite complex value of \(x\) and every nonzero real value of \(v\). Since \(\varphi(-v)=\varphi(v)\), we also have the expression
\[\chi(x;v)=\sum_{n=-\infty}^{n=+\infty}\varphi(nv)\cos nx=1+2\sum_{n=1}^{\infty}\varphi(nv)\cos nx \tag{19.}\]
for it, and we can then express the function \(F(x,k)\) as follows:
\[F(x,k)=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi;\frac{k\pi}{c}\right)dx'. \tag{20.}\]

Now let \(g'\), \(g''\) again be given positive quantities as small as we please, and let \(k'\) be a definite value of \(k\) chosen so that
\[|f(x)-F(x,k')|\]
is less than \(g'\) for every real value of \(x\). If we then determine a positive integer \(n\) so that the absolute value of
\[2\sum_{\nu=n+1}^{\infty}\varphi\left(\frac{\nu k'\pi}{c}\right)\left(A_{\nu}\cos\left(\frac{\nu\pi}{c}x\right)+A_{\nu}'\sin\left(\frac{\nu\pi}{c}x\right)\right)\]
\NFolio{WE85w}{22}is less than \(g''\) for every real value of \(x\), and put
\[f(x)=A_0+2\sum_{\nu=1}^{n}\varphi\left(\frac{\nu k'\pi}{c}\right)\left(A_{\nu}\cos\left(\frac{\nu\pi}{c}x\right)+A_{\nu}'\sin\left(\frac{\nu\pi}{c}x\right)\right)+R_n \tag{21.}\]
then the absolute value of \(R_n\) is always less than \(g'+g''\).

This gives the theorem

D. ``If \(f(x)\) is a function uniquely defined for every real value of \(x\), continuous throughout and periodic with a real period, then, given an arbitrarily small positive quantity \(g\), we can construct in many ways a \Sp{finite} Fourier series that approximates the function \(f(x)\) so closely that for no value of \(x\) does the difference between the two functions exceed \(g\).''

From this theorem we can then derive the following by the procedure used in proving Theorem C, if for the functions \(G_1(x)\), \(G_2(x)\), \(G_3(x)\), \(\ldots\) used there we now take finite Fourier series with the same primitive period as \(f(x)\):

E. ``Every function \(f(x)\) of the kind described under D can, if \(2c\) is its primitive period, be represented as a sum whose terms are all finite Fourier series with period \(2c\). This series converges unconditionally and uniformly for all values of \(x\).''

To illustrate the foregoing by a simple example, I take
\[\psi(x)=e^{-x^{2}}.\]
Then \(2\omega=\sqrt{\pi}\) and
\[\varphi(v)=\frac{1}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-u^{2}+uvi}du=\frac{e^{-\frac{v^{2}}{4}}}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-\left(u-\frac{vi}{2}\right)^{2}}du=e^{-\frac{v^{2}}{4}}.\]

This gives
\[\EqKey{en-eq-139-22}\chi(x;v)=\sum_{\nu=-\infty}^{\nu=+\infty}e^{-\frac{\nu^{2}v^{2}}{4}}\cos\nu x \tag{22.}\]
and so, on putting
\[q=e^{-\frac{v^{2}}{4}} \tag{23.}\]
we have
\[\chi(x;v)=\vartheta_3\left(\frac{x}{2},q\right) \tag{24.}\]
\NFolio{WE85w}{23}where \(\vartheta_3(x,q)\) is \Sp{Jacobi}'s function
\[1+2q\cos 2x+2q^{4}\cos 4x+2q^{9}\cos 6x+\cdots.\]

Thus for \(q=e^{-\frac{k^{2}\pi^{2}}{4c^{2}}}\) we have
\[F(x,k)=\frac{1}{2c}\int_{-c}^{c}f(x')\vartheta_3\left(\frac{x-x'}{2c}\pi,q\right)dx'. \tag{25.}\]

The formula on the right of this equation already occurs in Fourier (Théorie analytique de la chaleur, Chapitre X\Qm{1}\Qt{1}{``The Analytical Theory of Heat, Chapter X''}). Given the temperature distribution at any one instant in an infinitely thin homogeneous ring of length \(2c\) that radiates no heat, to find it at any time we must determine a function \(\varphi\) of two real variables \(x\), \(t\) that satisfies the differential equation
\[\frac{\partial\varphi}{\partial t}=\mu\frac{\partial^{2}\varphi}{\partial x^{2}},\]
where \(\mu\) denotes a positive constant, has period \(2c\) as a function of \(x\), and for \(t=0\) is equal in the interval
\[-c\leqq x\leqq c\]
to a given arbitrary function \(F(x)\), of which we assume only that \(F(x)\) is continuous and \(F(-c)=F(c)\).

For the function \(\varphi\) so defined, Fourier finds the expression
\[\left\{\begin{aligned}\varphi&=\frac{1}{2c}\sum_{\nu=-\infty}^{\nu=+\infty}\int_{-c}^{c}F(x')e^{-\frac{\nu^{2}\mu\pi^{2}}{c^{2}}t}\cos\left(\nu\frac{x-x'}{c}\pi\right)dx'\\&=\frac{1}{2c}\int_{-c}^{c}F(x')\sum_{\nu=-\infty}^{\nu=+\infty}e^{-\frac{\nu^{2}\mu\pi^{2}}{c^{2}}t}\cos\left(\nu\frac{x-x'}{c}\pi\right)dx',\end{aligned}\right. \tag{26.}\]
and hence
\[\varphi=F(x,k) \tag{27.}\]
if we choose the function \(f(x)\) to agree with \(F(x)\) in the interval \((-c\leqq x\leqq c)\), and take
\[k=2\sqrt{\mu t}. \tag{28.}\]
To prove that \(\varphi\), for \(t=0\), is equal to \(F(x)\) in the interval \NFolio{WE85w}{24}\((-c\leqq x\leqq c)\), Fourier puts \(t=0\) in the individual terms of his expression. This turns it into the series
\[\frac{1}{2c}\sum_{\nu=-\infty}^{\nu=+\infty}\int_{-c}^{c}F(x')\cos\left(\nu\frac{x-x'}{c}\pi\right)dx',\]
which he assumed would always represent the function \(F(x)\) in the given interval. But it deserves notice that, despite the objections one can raise to Fourier's procedure, the expression he gives for the function \(\varphi\) is correct without exception. For since, as we have shown, it can be transformed into \(F(x,2\sqrt{\mu t})\), it follows in the first place, without calling on Fourier's theorem, that
\[\operatorname*{Lim}_{t=0}\varphi=F(x).\]
Further, the individual terms satisfy the differential equation
\[\frac{\partial\varphi}{\partial t}=\mu\frac{\partial^{2}\varphi}{\partial x^{2}}\]
and hence \(\varphi\) itself satisfies it too, since the series in question is a single-valued analytic function of \(x\) and \(t\) if we require the real part of the quantity \(t\) to be positive, and since, moreover, the series converges uniformly in every finite region of the quantities \(x\), \(t\). Finally, the series does not change its value when we substitute \(x+2c\) for \(x\). Thus the function it represents meets all the conditions laid down.

It is most remarkable that in a problem of mathematical physics, where we seek a function of two variables which by their physical meaning can take only real values, and require this function, for a particular value of one of its arguments, to equal a given \Sp{arbitrary} function of the other, we arrive at an expression that is an analytic function of the variables and thus has a meaning even for complex values of those variables.

Now let \(n\) denote a positive integer and put
\[\chi(x;v)_n=\sum_{\nu=-n}^{\nu=+n}e^{-\frac{\nu^{2}v^{2}}{4}}\cos\nu x\]
\NFolio{WE85w}{25}Then by equation \Go{en-eq-139-22}{(22.)} we have
\[\chi(x;v)=\chi(x;v)_n+2\sum_{\nu=n+1}^{\nu=\infty}e^{-\frac{\nu^{2}v^{2}}{4}}\cos\nu x.\]

But for real values of \(x\) the absolute value of the second term on the right of this equation, which we will denote by \(R_n\), is never greater than
\[2\sum_{\nu=n+1}^{\infty}e^{-\frac{\nu^{2}v^{2}}{4}}=2\sum_{\nu=1}^{\infty}e^{-\frac{n^{2}+2n\nu+\nu^{2}}{4}v^{2}}\]
so
\[R_n<e^{-\frac{n^{2}+2n}{4}v^{2}}\cdot 2\sum_{\nu=1}^{\infty}e^{-\frac{\nu^{2}v^{2}}{4}}.\]

If now in the well-known equation
\[1+2\sum_{\nu=1}^{\infty}e^{-\nu^{2}\tau\pi}=\frac{1}{\sqrt{\tau}}\left(1+2\sum_{\nu=1}^{\infty}e^{-\frac{\nu^{2}\pi}{\tau}}\right)\]
where \(\tau\) denotes a positive quantity, we put \(\tau=\frac{v^{2}}{4\pi}\), we get, for positive \(v\),
\[2\sum_{\nu=1}^{\infty}e^{-\frac{\nu^{2}v^{2}}{4}}=\frac{2\sqrt{\pi}}{v}-1+\frac{4\sqrt{\pi}}{v}\sum_{\nu=1}^{\infty}e^{-\frac{4\nu^{2}\pi^{2}}{v^{2}}}\]
and so
\[R_n<\frac{2\sqrt{\pi}}{v}e^{-\frac{(n+1)^{2}}{4}v^{2}}\cdot\left\{1-\frac{v}{2\sqrt{\pi}}+2\sum_{\nu=1}^{\infty}e^{-\frac{4\nu^{2}\pi^{2}}{v^{2}}}\right\}e^{\frac{v^{2}}{4}}.\]

If now we take \(m\) to be a positive quantity and put
\[v=\frac{2\sqrt{m\log(n+1)}}{n+1} \tag{29.}\]
then
\[R_n<\frac{\sqrt{\pi}(n+1)^{-m+1}}{\sqrt{m\log(n+1)}}\cdot(1+[n])\]
where \([n]\) denotes a quantity that becomes infinitely small as \(n\) becomes infinitely large. Thus if we take
\[m\geqq 1\]
we have
\[\operatorname*{Lim}_{n=\infty}R_n=0.\]
\NFolio{WE85w}{26}But then
\[e^{-\frac{v^{2}}{4}}=e^{-\frac{m\log(n+1)}{(n+1)^{2}}}=(n+1)^{-\frac{m}{(n+1)^{2}}}\]
and so, if we put
\[(n+1)^{-\frac{m}{(n+1)^{2}}}=\{n\} \tag{30.}\]
and
\[\chi(x,n)=\sum_{\nu=-n}^{\nu=+n}\{n\}^{\nu\nu}\cos\nu x=1+2\sum_{\nu=1}^{n}\{n\}^{\nu\nu}\cos\nu x, \tag{31.}\]
we have
\[\chi(x;v)_n=\chi(x,n).\]

From the equation
\[F(x,k)=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi;\frac{k\pi}{c}\right)dx'\]
we then get
\[F\left(x,\frac{cv}{\pi}\right)=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi;v\right)dx'=\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi,n\right)dx'+R_n'\]
where \(R_n'\) too denotes a quantity that becomes infinitely small as \(n\) becomes infinitely large. Since now \(\operatorname*{Lim}\limits_{n=\infty}v=0\) and \(\operatorname*{Lim}\limits_{v=0}F\left(x,\frac{cv}{\pi}\right)=f(x)\), it follows that
\[\EqKey{en-eq-148-32}f(x)=\operatorname*{Lim}_{n=\infty}\frac{1}{2c}\int_{-c}^{c}f(x')\chi\left(\frac{x-x'}{c}\pi,n\right)dx'. \tag{32.}\]

Fourier's theorem, precisely stated, says that
\[f(x)=\operatorname*{Lim}_{n=\infty}\frac{1}{2c}\int_{-c}^{+c}f(x')\overline{\chi}\left(\frac{x-x'}{c}\pi,n\right)dx' \tag{33.}\]
if we put
\[\overline{\chi}(x,n)=\sum_{\nu=-n}^{\nu=+n}\cos\nu x. \tag{34.}\]
Thus the preceding equation, which holds without exception, takes the place of this one, which is not correct under all circumstances. In the preceding equation the function \(\overline{\chi}(x,n)\) is replaced by another, \(\chi(x,n)\), which, like \(\overline{\chi}(x,n)\), has the form
\[1+2(n,1)\cos x+2(n,2)\cos 2x+\cdots+2(n,n)\cos nx,\]
where \((n,\nu)\) denotes a positive quantity depending on \(n\) and \(\nu\), which reduces to unity in \NFolio{WE85w}{27}\(\overline{\chi}(x,n)\). For each fixed number \(\nu\) we have
\[\operatorname*{Lim}_{n=\infty}(n,\nu)=1\]
so we can take \(n\) so large that the first \((\nu+1)\) terms of \(\chi(x,n)\) agree as closely as we please with the corresponding terms of \(\overline{\chi}(x,n)\).

Functions \(\chi(x,n)\) having the same form and properties as the one considered here, for which equation \Go{en-eq-148-32}{(32.)} likewise holds unconditionally, can also be derived from the above function \(\chi(x;v)\) arising from an arbitrary function \(\psi(u)\). We can always determine a positive quantity \(v_n\) depending on \(n\), which becomes infinitely small as \(n\) increases without bound, in such a way that the difference
\[\chi(x;v_n)-\sum_{\nu=-n}^{\nu=+n}\varphi(\nu v_n)\cos\nu x\]
converges to zero as \(n\) increases indefinitely, and then
\[\chi(x,n)=\sum_{\nu=-n}^{\nu=+n}\varphi(\nu v_n)\cos\nu x=1+2\sum_{\nu=1}^{n}\varphi(\nu v_n)\cos\nu x \tag{35.}\]
is a function of the kind described.

Of course I do not mean to say that we get all functions of the kind in question in this way.

Finally, let me add that for values of \(x\) \Sp{between} \(-c\) and \(c\), equation \Go{en-eq-148-32}{(32.)} still holds, as is easy to prove, even if we take \(f(x)\) to be a function uniquely defined and continuous in the interval from \(x=-c\) to \(x=c\), without requiring that \(f(c)=f(-c)\). For \(x=\pm c\) we must then put
\[\frac{1}{2}(f(-c)+f(c))\]
in place of \(f(\pm c)\) on the left of the equation.

\Head{\SecKey{3-s2}2.}
Some of the preceding theorems can now be extended to functions of several real variables as well.

In the domain of \(n\) real quantities \(x_1\), \(\ldots\) \(x_n\) free to vary without restriction, let an arbitrary \(n\)-dimensional open continuum \(S\) be given. \NFolio{WE85w}{28}Further, let \(f(x_1,\ldots x_n)\) be an arbitrary real-valued continuous function uniquely defined everywhere in the region \(S\), and assume in addition that its absolute value has a finite upper bound \(G\). Finally, let \(\psi(x)\) denote a real-valued continuous function uniquely defined for every real value of the variable \(x\), satisfying the equation \(\psi(-x)=\psi(x)\), positive for every nonzero value of \(x\), and meeting the further condition that the integral
\[\int_{0}^{+\infty}\psi(x)dx\]
has a finite value, which we will denote by \(\omega\).

If then, taking \((x_1',\ldots x_n')\) to be an undetermined point of the region \(S\) and \(k\) a \Sp{positive} variable independent of \(x_1\), \(\ldots\) \(x_n\) and \(x_1'\), \(\ldots\) \(x_n'\), we put
\[\EqKey{en-eq-156-1}F(x_1,\ldots x_n;k)=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S)}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n' \tag{1.}\]
where the integration extends over the whole region \(S\), the following theorems hold:

A. For every system of values \((x_1,\ldots x_n)\) belonging to the region \(S\) we have
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=f(x_1,\ldots x_n).\]

B. On the other hand,
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=0\]
if the point \((x_1,\ldots x_n)\) belongs neither to the region \(S\) nor to its boundary.

Under the assumptions we have made, the integral on the right of equation \Go{en-eq-156-1}{(1.)} always has a definite finite value. This is immediately clear if the region \(S\) is bounded. But if it is not, let \(S'\) be any bounded part of \(S\). Then, since the quantities
\[\psi\left(\frac{x_1'-x_1}{k}\right),\ldots\psi\left(\frac{x_n'-x_n}{k}\right)\]
\NFolio{WE85w}{29}do not change sign, the absolute value of the integral
\[F'=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S')}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\]
is no greater than the product of \(G\) and the integral
\[\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S')}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\]
and the latter is less than
\[\begin{aligned}&\frac{1}{2^{n}k^{n}\omega^{n}}\int_{-\infty}^{+\infty}\cdots\int_{-\infty}^{+\infty}\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\\&\quad=\frac{1}{2^{n}\omega^{n}}\int_{-\infty}^{+\infty}\cdots\int_{-\infty}^{+\infty}\psi(u_1)\ldots\psi(u_n)du_1\ldots du_n=1.\end{aligned}\]
Thus
\[|F'|<G\]
however we choose the region \(S'\). This suffices to prove that even when the region \(S\) extends to infinity, the expression \(F(x_1,\ldots x_n;k)\) has a definite finite value for every system of finite values of the quantities \(x_1\), \(\ldots\) \(x_n\) and every positive value of \(k\).

Now suppose we fix a point \((x_1,\ldots x_n)\) in \(S\) and take \(\delta\) to be a positive quantity so small that all the points \((x_1',\ldots x_n')\) defined by the following formulas
\[x_1'=x_1+u_1\delta,\ldots x_n'=x_n+u_n\delta\quad(-1\leqq u_1\leqq 1,\ldots-1\leqq u_n\leqq1)\]
lie in \(S\). Denote the set of these points by \(S_1\) and the set of all remaining points of \(S\) by \(S_2\). Then if we put
\[\begin{aligned}F_1&=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_1)}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n',\\F_2&=\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_2)}\cdots\int f(x_1',\ldots x_n')\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\end{aligned},\]
\NFolio{WE85w}{30}we have
\[F(x_1,\ldots x_n;k)=F_1+F_2.\]
Now the absolute value of \(F_2\) is no greater than the product of \(G\) and
\[\frac{1}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_2)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\]
so
\[\begin{aligned}F_2&=\frac{\varepsilon G}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_2)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\\&=\frac{\varepsilon G}{2^{n}k^{n}\omega^{n}}\left\{\int_{-\infty}^{+\infty}\cdots\int_{-\infty}^{+\infty}\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\right.\\&\quad\left.-\int_{x_1-\delta}^{x_1+\delta}\cdots\int_{x_n-\delta}^{x_n+\delta}\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\right\}\\&=\varepsilon G\left\{1-\frac{1}{2^{n}\omega^{n}}\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_1)du_1\ldots\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_n)du_n\right\},\end{aligned}\]
where \(\varepsilon\) denotes a quantity whose absolute value is less than \(1\). Further, we have
\[\begin{aligned}F_1&=\frac{1}{2^{n}\omega^{n}}\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\cdots\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}f(x_1+ku_1,\ldots x_n+ku_n)\psi(u_1)\ldots\psi(u_n)du_1\ldots du_n\\&=\frac{1}{2^{n}\omega^{n}}f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_1)du_1\ldots\int_{-\frac{\delta}{k}}^{\frac{\delta}{k}}\psi(u_n)du_n\\&=f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)\cdot\frac{1}{\omega}\int_{0}^{\frac{\delta}{k}}\psi(u_1)du_1\cdots\frac{1}{\omega}\int_{0}^{\frac{\delta}{k}}\psi(u_n)du_n,\end{aligned}\]
where \(\varepsilon_1\), \(\ldots\) \(\varepsilon_n\) denote quantities each of which lies between \(-1\) and \(+1\).

If we now put
\[\frac{1}{\omega}\int_{u}^{+\infty}\psi(u)du=\chi(u)\]
\NFolio{WE85w}{31}we have, from what we have just seen,
\[\begin{aligned}F_2&=\varepsilon G\left\{1-\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\right\},\\F_1&=f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)\cdot \left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\\&=f(x_1,\ldots x_n)\cdot \left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}+(f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)-f(x_1,\ldots x_n))\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\\&=f(x_1,\ldots x_n)+\left[\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}-1\right]f(x_1,\ldots x_n)\\&\quad+(f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)-f(x_1,\ldots x_n))\cdot \left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}.\end{aligned}\]

Now take for \(\delta\) a continuous function of \(k\) that becomes infinitely small with \(k\), but in such a way that the same holds also for \(\frac{k}{\delta}\), as when, for example, we put \(\delta=\sqrt{k}\). Then
\[\operatorname*{Lim}_{k=0}F_2=0,\quad\operatorname*{Lim}_{k=0}F_1=f(x_1,\ldots x_n).\]
For \(\frac{d\chi(u)}{du}=-\frac{1}{\omega}\psi(u)\), so \(\chi(u)\) decreases steadily as \(u\) increases, and
\[\operatorname*{Lim}_{u=+\infty}\chi(u)=0.\]
Further,
\[f(x_1+\varepsilon_1\delta,\ldots x_n+\varepsilon_n\delta)-f(x_1,\ldots x_n)\]
becomes infinitely small with \(\delta\). Thus we get
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=f(x_1,\ldots x_n)\]
for every system of values \((x_1,\ldots x_n)\) belonging to the region \(S\).

This proves Theorem A above. At the same time it follows that as \(k\) converges to zero, the function \(F(x_1,\ldots x_n;k)\) approaches the function \(f(x_1,\ldots x_n)\) \Sp{uniformly} for all systems of values \(x_1\), \(\ldots\) \(x_n\) belonging to a closed bounded part of the region \(S\).

To establish assertion B, take the point \((x_1,\ldots x_n)\) outside the domain of integration \(S\) and choose around \((x_1,\ldots x_n)\) a region \(S_1\) whose points \((x_1',\ldots x_n')\) are defined by the inequalities
\[x_{\lambda}-\delta\leqq x_{\lambda}'\leqq x_{\lambda}+\delta\quad(\lambda=1,2,\ldots n),\]
\NFolio{WE85w}{32}taking care that all these points still lie outside the domain \(S\). We can always do this by a suitable choice of \(\delta\).

We have
\[F(x_1,\ldots x_n;k)=\frac{\varepsilon G}{2^{n}k^{n}\omega^{n}}\int\limits_{(S)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'.\]
Now if \(S_3\) denotes the part left after excluding \(S_1\) from the whole domain \(\Sigma\) of the variables \((x_1',\ldots x_n')\), then \(S\) is a part of \(S_3\). Thus, if \(\varepsilon'\) denotes a quantity smaller in absolute value than both \(1\) and \(\varepsilon\), we have
\[\begin{aligned}F(x_1,\ldots x_n;k)&=\frac{\varepsilon'G}{2^{n}k^{n}\omega^{n}}\int\limits_{(S_3)}\cdots\int\psi\left(\frac{x_1'-x_1}{k}\right)\cdots\psi\left(\frac{x_n'-x_n}{k}\right)dx_1'\ldots dx_n'\\&=\varepsilon'G\left\{1-\left(1-\chi\left(\frac{\delta}{k}\right)\right)^{n}\right\}.\end{aligned}\]
Taking \(\delta=\sqrt{k}\), we see from this that
\[\operatorname*{Lim}_{k=0}F(x_1,\ldots x_n;k)=0\]
if \((x_1,\ldots x_n)\) is taken outside the domain \(S\), and at the same time we see that the approach to zero is uniform.

For points \((x_1,\ldots x_n)\) on the boundary of the domain of integration \(S\), we cannot determine the limit of \(F(x_1,\ldots x_n;k)\) for \(k=0\) in full generality.

Now take a bounded closed continuum \(S'\) within the region \(S\), which may itself extend to infinity. We can show that if we restrict \((x_1,\ldots x_n)\) to \(S'\), then, given an arbitrarily small quantity \(\delta\), we can always construct a polynomial \(G(x_1,\ldots x_n)\) that differs from the function \(f(x_1,\ldots x_n)\) by less than \(\delta\) throughout \(S'\), so that
\[|f(x_1,\ldots x_n)-G(x_1,\ldots x_n)|<\delta\]
for all points \((x_1,\ldots x_n)\) in \(S'\).

First divide \(S\) into two parts, \(S_1\) and \(S_2\). Let the first contain all the points \((x_1,\ldots x_n)\) of \(S\) whose distance from, say, the origin of coordinates (that is, the point \(x_1=0\), \(\ldots\) \(x_n=0\)) is less than \(R\), and let \(S_2\) contain the rest of \(S\). Clearly \NFolio{WE85w}{33}we can always choose \(R\) so that \(S_1\) contains the entire region \(S'\). This division then splits \(F(k)\) into two parts \(F_1(k)\) and \(F_2(k)\), of which the latter converges uniformly to zero as \(k\) approaches this limit, since all the points of \(S_2\) lie outside \(S'\). On the other hand, for all points in \(S_1\), and hence also in \(S'\), \(F_1(k)\) converges uniformly to \(f(x_1,\ldots x_n)\). That is, given an arbitrarily small quantity \(\delta_1\), we can fix an upper bound \(k'\) for \(k\) such that for all values of \(k\) less than \(k'\) we have
\[|F_1(k)-f(x_1,\ldots x_n)|<\delta_1\]
whenever \((x_1,\ldots x_n)\) lies anywhere in \(S'\).

If we now assume that \(\psi(x)\) is a transcendental entire function, for example \(\psi(x)=e^{-x^{2}}\), we can expand the quantities \(\psi\left(\frac{x_{\lambda}'-x_{\lambda}}{k}\right)\) in positive integral powers of \(x_1\), \(\ldots\) \(x_n\), since both the \(x_{\lambda}'\) and the \(x_{\lambda}\) are confined to finite regions, the former to \(S_1\), the latter to \(S'\). Thus we can likewise expand the product of the \(n\) functions \(\psi\) in a power series in \(x_1\), \(\ldots\) \(x_n\) which, since it converges uniformly, we may integrate term by term. This gives us for \(F_1(k)\) too an everywhere convergent power series in \(x_1\), \(\ldots\) \(x_n\). Hence, given an arbitrarily small quantity \(\delta_2\), we can separate off from \(F_1(k)\) a polynomial \(G(x_1,\ldots x_n)\) such that
\[|F_1(k)-G(x_1,\ldots x_n)|<\delta_2.\]
Combining this inequality with the preceding one and choosing \(\delta_1\), \(\delta_2\) so that their sum equals the prescribed quantity \(\delta\), we get
\[|f(x_1,\ldots x_n)-G(x_1,\ldots x_n)|<\delta\]
as required.

So far we have assumed that the absolute value of the function \(f(x_1,\ldots x_n)\) has a finite upper bound. But we can drop this assumption if all we wish to do is to construct a polynomial \(G(x_1,\ldots x_n)\) that, on a given finite region \(S'\) contained with its boundary entirely in the interior of \(S\), approximates the function \(f(x_1,\ldots x_n)\) so closely that the absolute \NFolio{WE85w}{34}value of the difference \(f(x_1,\ldots x_n)-G(x_1,\ldots x_n)\) lies below an arbitrarily prescribed bound \(\delta\) at every point \((x_1,\ldots x_n)\) of the region \(S'\).

For clearly we can take within \(S\) a bounded region \(S_1\) such that \(|f(x_1,\ldots x_n)|\) lies below a certain bound at all its points, and we can choose this region \(S_1\) so that it entirely surrounds the given region \(S'\). To do so, take around each finite point of the boundary of \(S\) a neighborhood such that no point of any of these neighborhoods lies in \(S'\), and exclude all points of these neighborhoods and also all points whose distance from, say, the origin of coordinates exceeds \(R\). By choosing the quantity \(R\) and the radii of these neighborhoods suitably, we can then always arrange for the resulting continuum \(S_1\) to satisfy all the conditions stated. If we now replace \(S\) by \(S_1\) and apply the theorem above, we find the assertion confirmed.

With these preparations we can now prove the main theorem, namely that the function \(f(x_1,\ldots x_n)\) can be represented by an everywhere convergent series whose individual terms are polynomials in \(x_1\), \(\ldots\) \(x_n\).

For this purpose imagine a ball of radius \(\varrho_1\) drawn about each finite point of the boundary of \(S\), and also a ball of radius \(R_1\) about the origin. If we then exclude all the points inside the first balls and all those outside the last ball, then, for a suitable choice of the radii \(\varrho_1\) and \(R_1\), what remains of \(S\) is still a continuum, which we will denote by \(S_1\). Further, let \(\varrho_2\), \(\varrho_3\), \(\ldots\) and \(R_2\), \(R_3\), \(\ldots\) be quantities satisfying the conditions
\[\begin{aligned}&\varrho_1>\varrho_2>\varrho_3>\cdots,&&\operatorname*{Lim}_{m=\infty}\varrho_m=0,\\&R_1<R_2<R_3<\cdots,&&\operatorname*{Lim}_{m=\infty}R_m=\infty\end{aligned},\]
and let \(S_2\), \(S_3\), \(\ldots\) be the regions formed from \(S\) in just the same way as \(S_1\) when we replace \(\varrho_1\), \(R_1\) by \(\varrho_2\), \(R_2\); \(\varrho_3\), \(R_3\); \(\ldots\). Then, given a particular point \(P=(x_1,\ldots x_n)\), we can clearly always find a number \(r\) such that all the regions \(S_{r+1}\), \(S_{r+2}\), \(\ldots\) contain the point \(P\).

\NFolio{WE85w}{35}Further, take an infinite sequence of arbitrarily small positive quantities \(\delta_1\), \(\delta_2\), \(\ldots\) such that \(\operatorname*{Lim}\limits_{m=\infty}\delta_m=0\) and, in addition,
\[\sum_{m=1}^{\infty}\delta_m\]
has a definite finite value.

Now for the several regions \(S_{\nu}\) we can construct a corresponding sequence of polynomials
\[G_1(x_1,\ldots x_n),\ G_2(x_1,\ldots x_n),\ G_3(x_1,\ldots x_n),\ \ldots\]
such that
\[|f(x_1,\ldots x_n)-G_{\nu}(x_1,\ldots x_n)|<\delta_{\nu}\quad(\nu=1,2,\ldots\infty)\]
whenever the point \((x_1,\ldots x_n)\) belongs to the region \(S_{\nu}\). If we then form the quantities
\[\begin{array}{rcl}f_0(x_1,\ldots x_n)&=&G_1(x_1,\ldots x_n)\\f_1(x_1,\ldots x_n)&=&G_2(x_1,\ldots x_n)-G_1(x_1,\ldots x_n)\\\hdotsfor{3}\\f_m(x_1,\ldots x_n)&=&G_{m+1}(x_1,\ldots x_n)-G_m(x_1,\ldots x_n)\\\hdotsfor{3}\end{array}\]
the \(f_0\), \(f_1\), \(\ldots\) too are polynomials, and we have
\[\sum_{\mu=0}^{m}f_{\mu}(x_1,\ldots x_n)=G_{m+1}(x_1,\ldots x_n).\]
Now if we choose \(m\) large enough, the region \(S_m\) and all subsequent regions will contain the point \((x_1,\ldots x_n)\), and hence we have
\[\begin{aligned}|f(x_1,\ldots x_n)-G_m(x_1,\ldots x_n)|&<\delta_m,\\|f(x_1,\ldots x_n)-G_{m+1}(x_1,\ldots x_n)|&<\delta_{m+1},\end{aligned}\]
so
\[|G_{m+1}(x_1,\ldots x_n)-G_m(x_1,\ldots x_n)|<\delta_m+\delta_{m+1},\]
or
\[|f_m(x_1,\ldots x_n)|<\delta_m+\delta_{m+1}\]
as soon as \(m\) exceeds a certain number \(r\). It follows then that
\[\sum_{\mu=r+1}^{\infty}|f_{\mu}|<\sum_{\mu=r+1}^{\infty}\delta_{\mu}+\sum_{\mu=r+1}^{\infty}\delta_{\mu+1}.\]
\NFolio{WE85w}{36}But since the series \(\sum\limits_{m=1}^{\infty}\delta_m\) converges, the magnitude of the right side of this inequality has a finite value. Thus the series
\[\sum_{\mu=0}^{\infty}f_{\mu}(x_1,\ldots x_n)\]
converges unconditionally at each fixed point \((x_1,\ldots x_n)\).

We can now also determine the value of this series. We have
\[\sum_{\mu=0}^{\infty}f_{\mu}=\operatorname*{Lim}_{m=\infty}\sum_{\mu=0}^{m}f_{\mu}=\operatorname*{Lim}_{m=\infty}G_{m+1}=f(x_1,\ldots x_n)\]
since by assumption \(\operatorname*{Lim}\limits_{m=\infty}\delta_m=0\). Thus we have represented the function \(f(x_1,\ldots x_n)\) by a series of polynomials \(f_{\mu}(x_1,\ldots x_n)\) that converges unconditionally at each fixed point \((x_1,\ldots x_n)\).

Now given a bounded region \(S'\) that lies with its boundary entirely in the interior of \(S\), we can choose \(r\) so that all the regions \(S_{r+1}\), \(S_{r+2}\), \(\ldots\) entirely surround the region \(S'\). The above inequalities will then hold for all systems of values \((x_1,\ldots x_n)\) belonging to the region \(S'\), that is, the series
\[\sum_{\mu=0}^{\infty}f_{\mu}(x_1,\ldots x_n)\]
converges uniformly as well throughout the region \(S'\). We thus have the theorem:

\Sp{Every function \(f(x_1,\ldots x_n)\) of the kind described can be represented in many ways by an infinite series whose terms are polynomials in \(x_1\), \(\ldots\) \(x_n\); this series converges unconditionally for every finite system of values \((x_1,\ldots x_n)\) in the region \(S\) and uniformly on every bounded closed part of \(S\).}

To this I will add a few remarks quite analogous to those I made above on functions of one variable.

We can arrange for the coefficients of the functions \(f_{\mu}(x_1,\ldots x_n)\) to be rational numbers. Further, since the series converge uniformly, to calculate to a prescribed accuracy the value of the function corresponding to any system of values \((x_1,\ldots x_n)\), we need to know that system, not with absolute exactness, but \NFolio{WE85w}{37}only to a degree of precision to be determined in each particular case, and the value we find will always be a rational number, since for this purpose we need to sum only a finite number of terms.

But this is of less theoretical importance. What matters most is that we have come to see that every function of the kind assumed always has an arithmetical representation, and indeed in the form of an infinite series all of whose terms are polynomials in the arguments of the function, though what we have done so far has admittedly not yet shown how we can actually construct the expansion of the function in such an infinite series.

If we further assume that the region \(S\) in which the function \(f(x_1,\ldots x_n)\) is defined contains only \Sp{one} singular point, which may then also lie at infinity, we can introduce \(n\) new variables \(x_1'\), \(\ldots\) \(x_n'\) in place of \(x_1\), \(\ldots\) \(x_n\) in such a way that the new variables are rational functions of the original ones and conversely the original variables are rational functions of \(x_1'\), \(\ldots\) \(x_n'\), while at the same time the function into which this substitution transforms \(f(x_1,\ldots x_n)\) has \Sp{only one} singular point, and that at infinity.

By the preceding theorem, then, \(f(x_1,\ldots x_n)\) can be transformed into a series in which each individual term is a \Sp{polynomial} in \(x_1'\), \(\ldots\) \(x_n'\) and hence a rational function of \(x_1\), \(\ldots\) \(x_n\).

On the strength of this theorem it is now easy to form more elaborate series suited to representing functions of the kind we have considered. I will not go further into this here, however.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. On Lindemann’s paper (1885)}
\Source{\emph{Sitzungsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} 1885, pp.~1067--1085}
\PaperTitle{\NFolio{WE85b}{1067}On Lindemann's Paper ``On Ludolph's Number''.}
\Center{By K. Weierstrass.}
\Center{(Presented on October 22 [see above, p. 919].)}
\noindent The results of the investigations reported in the paper just named\Fn{I presented this paper, whose title gives only an incomplete account of its contents, to the Academy on June 22, 1882. Shortly afterward it also appeared in a somewhat fuller form in the ``Mathematischen Annalen'' (vol. XX).} by Mr. \Name{Lindemann} --- in particular the proof it contains, sought in vain until then, that the number \(\pi\) is not an algebraic number and that it is therefore impossible to square the circle by construction --- have aroused such lively interest in the widest circles that I believe many mathematicians will welcome the kind of proof of \Name{Lindemann}'s theorems I attempt to give below, as elementary as possible and based only on theorems familiar to everyone.\Fn{I expressly state that I publish this paper, written in the summer of 1882 and presented in substance to the Academy on October 26 of the same year, with Mr. \Name{Lindemann}'s agreement, and that my sole aim is to simplify and complete the proofs he has given or outlined of his theorems without substantially modifying the ideas that guide them. I simplify the proofs chiefly by dispensing with Mr. \Name{Lindemann}'s assumption that the reader knows the entire contents of \Name{Hermite}'s famous paper ``Sur la fonction exponentielle''\Qm{2} (Compt. rend. 1873). From it I take only the method of deriving the lemma stated in \Go{en-4-s1}{§ 1} under \Go{en-4-i205}{No. VI}. \NPar I should add that I shared the paper in manuscript with several mathematicians who are friends of mine and then revised it in the light of the remarks some of them sent me. In particular, Mr. H. A. \Name{Schwarz} suggested several editorial changes, which I was glad to adopt. I also owe special thanks to Mr. \Name{Dedekind} for a communication concerning the proof of the lemma stated at the beginning of \Go{en-4-s3}{§ 3}. It enabled me to simplify that proof considerably.}\Qt{2}{``On the Exponential Function''}

\NFolio{WE85b}{1068}\Head{\SecKey{4-s1}\HeadMark{4-h188}{§ 1. Lemmas from the Theory of the Exponential Function}§ 1.\NL Lemmas from the Theory of the Exponential Function.}
\SecKey{4-i189}I. For every nonnegative integer value of \(\lambda\), let \([z,\lambda]\) denote the polynomial of degree \(\lambda\) in the argument \(z\) defined by the equation
\[\EqKey{en-eq-189-1}\frac{[z,\lambda]}{\lambda!}=\sum_{\varkappa=0}^{\lambda}\frac{z^{\varkappa}}{\varkappa!}. \tag{1}\]
Further, let
\[g(z)=\sum_{\lambda=0}^{l}b_{\lambda}z^{\lambda} \tag{2}\]
be any polynomial in \(z\), and put
\[\EqKey{en-eq-189-3}G(z)=\sum_{\lambda=0}^{l}b_{\lambda}[z,\lambda] \tag{3}\]
then the equation
\[\EqKey{en-eq-189-4}g(z)e^{-z}dz=d\left(-G(z)e^{-z}\right) \tag{4}\]
holds, and \(G(z)\) is a polynomial in the variable \(z\) of the same degree as the function \(g(z)\).

Note that the preceding equation defines the function \(G(z)\) uniquely.

\SecKey{4-i191}II. Let
\[\left\{\begin{aligned}f(z)&=\sum_{\nu=0}^{n+1}a_{\nu}z^{n+1-\nu},\\h(z)&=\sum_{\nu=0}^{n}c_{\nu}z^{\nu}\end{aligned}\right. \tag{5}\]
be two polynomials in \(z\) of degrees \((n+1)\) and \(n\) respectively. The coefficients of the second may be chosen at will, and the only restriction on those of the first is that \(a_0\) must differ from zero and that the function \(f(z)\) must have no common divisor with its first derivative \(f'(z)\). Taking \(m\) to be any positive integer, determine as in \Go{en-4-i189}{(I.)} a sequence of polynomials
\[H_0(z),\ H_1(z),\ \ldots\ H_m(z) \tag{6}\]
satisfying the equations
\[\EqKey{en-eq-191-7}\left\{\begin{aligned}h(z)e^{-z}dz&=d\left(-H_0(z)e^{-z}\right)\\f'(z)H_{\mu-1}(z)e^{-z}dz&=d\left(-H_{\mu}(z)e^{-z}\right)\end{aligned}\right.\quad(\mu=1,2,\ldots m). \tag{7}\]
Then if we put \NFolio{WE85b}{1069}\[h_0(z)=h(z),\quad h_{\mu}(z)=f'(z)H_{\mu-1}(z)\quad(\mu=1,2,\ldots m), \tag{8}\]
we have, for \(\mu=0,1,\ldots m-1\),
\[d\left(-\frac{H_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}e^{-z}\right)=\frac{h_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}e^{-z}dz-\frac{h_{\mu+1}(z)}{(m-\mu-1)!}\overset{m-\mu-1}{f(z)}e^{-z}dz \tag{9}\]
and (for \(\mu=m\))
\[d\left(-H_m(z)e^{-z}\right)=h_m(z)e^{-z}dz. \tag{10}\]

Adding these \((m+1)\) equations, we get
\[\EqKey{en-eq-192-11}\frac{h(z)}{m!}\overset{m}{f(z)}e^{-z}dz=d\sum_{\mu=0}^{m}\left\{-\frac{H_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}e^{-z}\right\}. \tag{11}\]

The coefficients of the functions \([z,\lambda]\) are integers, as we see at once from formula \Go{en-eq-189-1}{(1)}. Thus the coefficients of the function \(G(z)\) defined by equation \Go{en-eq-189-3}{(3)} are linear polynomials in the quantities \(b_0\), \(b_1\), \(\ldots\) \(b_l\) with integral coefficients. Accordingly, formulas \Go{en-eq-191-7}{(7)} show that each of the functions \(H_0(z)\), \(H_1(z)\), \(\ldots\) \(H_m(z)\) is a polynomial in the quantities
\[z,\ a_0,\ a_1,\ \ldots\ a_{n+1},\ c_0,\ c_1,\ \ldots\ c_n\]
with integral coefficients.

\SecKey{4-i194}III. \Sp{The function \(H_m(z)\) defined above is never divisible by the function \(f(z)\), except when the quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\) are all zero and hence each of the functions \(H_0(z)\), \(H_1(z)\), \(\ldots\) \(H_m(z)\) reduces to zero for every value of \(z\).}

Put
\[\EqKey{en-eq-195-12}\overline{H}_m(z)=\sum_{\mu=0}^{m}\left\{\frac{H_{\mu}(z)}{(m-\mu)!}\overset{m-\mu}{f(z)}\right\} \tag{12}\]
then [by equation \Go{en-eq-192-11}{(11)}] we have
\[\overline{H}_m(z)-\frac{d\overline{H}_m(z)}{dz}=\frac{h(z)}{m!}\overset{m}{f(z)}.\]

Hence if the coefficients of the function \(h(z)\) are not all zero, \(\overline{H}_m(z)\) is a polynomial in \(z\) that does not vanish identically and whose degree (by \Go{en-4-i189}{I.}) is no greater than \(m(n+1)+n=(m+1)(n+1)-1\). Thus if we denote by \(\rho+1\) the smallest positive integer for which \(\overline{H}_m(z)\) is not divisible by \(\overset{\varrho+1}{f(z)}\), and put
\[\overline{H}_m(z)=H_m^{*}(z)\overset{\varrho}{f(z)}\]
\NFolio{WE85b}{1070}then \(H_m^{*}(z)\) is a polynomial in \(z\) that does not vanish identically, and \(\rho\leqq m\). We then have
\[\left(H_m^{*}(z)-\frac{dH_m^{*}(z)}{dz}\right)f(z)-\rho H_m^{*}(z)f'(z)=\frac{h(z)}{m!}\overset{m-\varrho+1}{f(z)}\]
and hence \(\rho H_m^{*}(z)f'(z)\) is divisible by \(f(z)\). But since the functions \(f(z)\), \(f'(z)\) have no common divisor and the function \(H_m^{*}(z)\) is not divisible by \(f(z)\), this can be so only for \(\rho=0\). Thus \(f(z)\) does not divide \(\overline{H}_m(z)\) and hence, by equation \Go{en-eq-195-12}{(12)}, does not divide the function \(H_m(z)\) either.

\SecKey{4-i197}IV. If (assuming that \(n>1\)) we denote by \(z'\), \(z''\) any two of the values of \(z\) for which \(f(z)=0\), equation \Go{en-eq-192-11}{(11)} gives
\[\EqKey{en-eq-197-13}H_m(z'')e^{-z''}-H_m(z')e^{-z'}=-\int\limits_{z'}^{z''}\frac{h(z)}{m!}\overset{m}{f(z)}e^{-z}dz. \tag{13}\]

Equations (\Go{en-eq-191-7}{7} and \Go{en-eq-189-1}{1}--\Go{en-eq-189-4}{4}) show that when the quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\) have indeterminate values, the function \(H_m(z)\) is of degree \((mn+n)\) and that in it the coefficients of
\[z^{mn+n},\ z^{mn+n-1},\ \ldots\ z^{mn+n-(m-1)}\]
are divisible respectively by
\[a_0^{m},\ a_0^{m-1},\ \ldots\ a_0.\]
It follows that we can put the function \(a_0^{m(n-1)}H_m(z)\) in the form
\[a_0^{m(n-1)}H_m(z)=G(z,m)f(z)+g(z,m) \tag{14}\]
in such a way that \(G(z,m)\), \(g(z,m)\) are both polynomials in the quantities \(z\), \(a_0\), \(a_1\), \(\ldots\) \(a_{n+1}\), \(c_0\), \(c_1\), \(\ldots\) \(c_n\) with integral coefficients and \(g(z,m)\) has degree at most \(n\) in \(z\). Thus we can transform equation \Go{en-eq-197-13}{(13)} into the following:
\[\EqKey{en-eq-198-15}g(z'',m)e^{-z''}-g(z',m)e^{-z'}=-\int\limits_{z'}^{z''}\frac{h(z)\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}dz. \tag{15}\]

The coefficients of the functions \(H_m(z)\), \(G(z,m)\), \(g(z,m)\) are homogeneous linear polynomials in the quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\), which we may choose at will. For the first function this follows from the way we formed it above, and for the other two from the definition just given. Thus if, taking \(\nu\) to be any one of the numbers \(0\), \(1\), \(\ldots\) \(n\), we denote by \(g_{\nu}(z,m)\) the function into which \(g(z,m)\) changes when we put \(c_{\nu}=1\) \NFolio{WE85b}{1071}and take all the remaining quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\) equal to zero, we have
\[g(z,m)=\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m) \tag{16}\]
and equation \Go{en-eq-198-15}{(15)} gives the following \((n+1)\) equations:
\[\EqKey{en-eq-199-17}g_{\nu}(z'',m)e^{-z''}-g_{\nu}(z',m)e^{-z'}=-\int\limits_{z'}^{z''}\frac{z^{\nu}\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}dz.\quad(\nu=0,1,\ldots n). \tag{17}\]

The functions \(g_{\nu}(z,m)\) are polynomials in the quantities \(z\), \(a_0\), \(a_1\), \(\ldots\) \(a_{n+1}\) with integral coefficients. If further we denote by \(G_{\nu}(z,m)\) the function into which \(G(z,m)\) changes when we put
\[h(z)=z^{\nu},\]
then
\[\left\{\begin{aligned}G(z,m)&=\sum_{\nu=0}^{n}c_{\nu}G_{\nu}(z,m),\\a_0^{m(n-1)}H_m(z)&=f(z)\sum_{\nu=0}^{n}c_{\nu}G_{\nu}(z,m)+\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m),\end{aligned}\right. \tag{18}\]
and from the last equation, since by \Go{en-4-i194}{III.} \(H_m(z)\) is divisible by \(f(z)\) only when the quantities \(c_{\nu}\) all vanish, it follows that the expression
\[\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m)\]
is zero for every value of \(z\) only when each of the quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\) is zero --- in other words, \Sp{that among the \((n+1)\) polynomials in \(z\) occurring in equations \Go{en-eq-199-17}{(17)}}
\[g_0(z,m),\ g_1(z,m),\ \ldots\ g_n(z,m)\]
\Sp{there is no linear dependence for any value of \(m\).}

This property of the functions \(g_{\nu}(z,m)\) also gives the following result:

\Sp{If we give the quantity \(z\) any \((n+1)\) definite values}
\[z_0,\ z_1,\ \ldots\ z_n\]
\Sp{no two of them equal, the determinant}
\[|g_{\nu}(z_{\lambda},m)|(\lambda,\nu=0,1,\ldots n)\]
\Sp{always has a value different from zero.}

For if this determinant were zero, we could determine \((n+1)\) quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\) so that the \((n+1)\) equations
\[\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z_{\lambda},m)=0\quad(\lambda=0,1,\ldots n)\]
\NFolio{WE85b}{1072}would hold without all the quantities \(c_0\), \(c_1\), \(\ldots\) \(c_n\) being zero. But then the expression
\[\sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,m)\]
which is a polynomial in the variable \(z\) of degree at most \(n\), would vanish for \Sp{every} value of \(z\), and this, as we have seen, is impossible.

V. Since
\[\frac{z^{\nu}\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}\]
is a (transcendental) \Sp{entire} function of \(z\), the integral on the right of equation \Go{en-eq-199-17}{(17)} has, for given values of \(m\), \(\nu\), \(z'\), \(z''\), a uniquely determined value independent of the path of integration. Taking \(\tau\) to be a \Sp{real} variable restricted to the interval \((0\ldots 1)\), we can represent this value in the form
\[\int\limits_{0}^{1}\frac{(z''-z')(z'+(z''-z')\tau)^{\nu}\left(a_0^{n-1}f(z'+(z''-z')\tau)\right)^{m}}{m!}e^{-z'-(z''-z')\tau}d\tau.\]
But given an arbitrarily small positive quantity \(\delta\), we can determine an integer \(M\) such that for every value of \(m\) greater than \(M\) and every value of \(\tau\) under consideration we have
\[\left|\frac{(z''-z')(z'+(z''-z')\tau)^{\nu}\left(a_0^{n-1}f(z'+(z''-z')\tau)\right)^{m}}{m!}e^{-z'-(z''-z')\tau}\right|<\delta\]
and hence also, by a well-known theorem, the absolute value of the integral
\[\int\limits_{z'}^{z''}\frac{z^{\nu}\left(a_0^{n-1}f(z)\right)^{m}}{m!}e^{-z}dz\]
is less than \(\delta\). Thus if we multiply both sides of equation \Go{en-eq-199-17}{(17)} by
\[e^{z''+z'},\]
we get
\[\EqKey{en-eq-204-19}\operatorname*{Lim.}_{m=\infty}\{g_{\nu}(z',m)e^{z''}-g_{\nu}(z'',m)e^{z'}\}=0.\quad(\nu=0,1,\ldots n). \tag{19}\]

\SecKey{4-i205}VI. So far we have imposed no restriction on the coefficients of the function \(f(z)\) beyond the one stated above (under \Go{en-4-i191}{II.}). But if we now stipulate in addition that they shall all be given \Sp{integers}, then by what we observed \NFolio{WE85b}{1073}above \Go{en-4-i197}{(IV.)} all the coefficients of the functions \(g_{\nu}(z,m)\) likewise become integers for every value of the number \(m\). Further, if \(z_0\), \(z_1\), \(\ldots\) \(z_n\) are the roots of the equation \(f(z)=0\), we can, by equations \Go{en-eq-204-19}{(19)}, take \(m\) so large that each of the differences
\[g_{\nu}(z_0,m)e^{z_{\lambda}}-g_{\nu}(z_{\lambda},m)e^{z_0}\quad\left(\begin{aligned}\lambda&=0,1,\ldots n\\\nu&=0,1,\ldots n\end{aligned}\right)\]
is smaller in absolute value than a positive quantity \(\delta\) taken as small as we please. At the same time the determinant
\[|g_{\nu}(z_{\lambda},m)|\quad(\lambda,\nu=0,1\ldots n)\]
has a value different from zero, since no two of the quantities \(z_0\), \(z_1\), \(\ldots\) \(z_n\) are equal.

We have thus proved a theorem which will serve chiefly to establish \Name{Lindemann}'s theorems below and which we can state as follows:

``Let \(f(z)\) be a polynomial of degree \((n+1)\) in the variable \(z\) with given \Sp{integral} coefficients such that the equation
\[f(z)=0\]
has \((n+1)\) \Sp{distinct} roots, which we may denote by
\[z_0,\ z_1,\ \ldots\ z_n.\]
Then, given an arbitrarily small positive quantity \(\delta\), we can determine in many ways a system of \((n+1)\) polynomials
\[g_0(z),\ g_1(z),\ \ldots\ g_n(z)\]
in the argument \(z\) of degree at most \(n\), with all their coefficients \Sp{integers}, so that \Sp{first} each of the differences
\[g_{\nu}(z_0)e^{z_{\lambda}}-g_{\nu}(z_{\lambda})e^{z_0}\quad\left(\begin{aligned}\lambda&=0,1,\ldots n\\\nu&=0,1,\ldots n\end{aligned}\right)\]
is less in absolute value than \(\delta\), and \Sp{second} the determinant
\[|g_{\nu}(z_{\lambda})|\quad(\lambda,\nu=0,1,\ldots n)\]
has a value different from zero.''

\Head{\SecKey{4-s2}\HeadMark{4-h208}{§ 2. Proof That Ludolph’s Number π Is a Transcendental Number}§ 2.\NL Proof That Ludolph's Number \(\pi\) Is a Transcendental Number.}
Since \(e^{\pi i}=-1\) and the function \(e^{x}\) takes the value \(-1\) only for values of its argument that are (odd) multiples of \(\pi i\), we can substitute the following theorem for the one to be proved:

\NFolio{WE85b}{1074}``The quantity \(e^{x}+1\) always has a value different from zero when \(x\) is an \Sp{algebraic} number.''

Let \(x_1\) denote any given algebraic number. Let it be a root of an equation of degree \(r\),
\[x^{r}+c_1x^{r-1}+\ldots+c_r=0\]
whose coefficients are all \Sp{rational} numbers --- where we may assume that \(r>1\), since for \(r=1\) we have \(e^{x_1}=e^{-c_1}\) and the value is therefore positive. Besides \(x_1\) the above equation then has \((r-1)\) other roots. If we denote these by \(x_2\), \(\ldots\) \(x_r\), it is necessary and sufficient for the theorem stated above to hold that the quantity
\[\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)\]
have a value different from zero. But this can be shown as follows:

Let \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) be independent variables. Then we have
\[\prod_{\lambda=1}^{r}(e^{\xi_{\lambda}}+1)=\sum_{\varepsilon_1,\varepsilon_2,\ldots\varepsilon_r}e^{\varepsilon_1\xi_1+\varepsilon_2\xi_2+\ldots+\varepsilon_r\xi_r},\quad(\varepsilon_1,\varepsilon_2,\ldots\varepsilon_r=0,1)\]
or, if we put \(2^{r}=p\) and denote the \(p\) functions
\[\varepsilon_1\xi_1+\varepsilon_2\xi_2+\ldots+\varepsilon_r\xi_r,\quad(\varepsilon_1,\varepsilon_2,\ldots\varepsilon_r=0,1),\]
taken in any order, by \(\zeta_0\), \(\zeta_1\), \(\ldots\) \(\zeta_{p-1}\),
\[\prod_{\lambda=1}^{r}(e^{\xi_{\lambda}}+1)=\sum_{\mu=0}^{p-1}e^{\zeta_{\mu}}.\]

If then
\[z_0,\ z_1,\ \ldots\ z_{p-1}\]
are the values that
\[\zeta_0,\ \zeta_1,\ \ldots\ \zeta_{p-1}\]
take when we put
\[\xi_1=x_1,\ \xi_2=x_2,\ \ldots\ \xi_r=x_r,\]
we have
\[\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)=\sum_{\mu=0}^{p-1}e^{z_{\mu}}.\]

Let \(n+1\) be the number of \Sp{distinct} values in the sequence \(z_0\), \(z_1\), \(\ldots\) \(z_{p-1}\), and let the expressions \(\zeta_0\), \(\zeta_1\), \(\ldots\) \(\zeta_{p-1}\) be so ordered that no two of the \((n+1)\) quantities \(z_0\), \(z_1\), \(\ldots\) \(z_n\) are equal and that \(z_0=0\). Observe here that \(n+1>1\), since the sequence \(z_0\), \(z_1\), \(\ldots\) \(z_{p-1}\) also includes the quantities \(x_1\), \(\ldots\) \(x_r\). Then, \NFolio{WE85b}{1075}taking \(z\) to be an indeterminate quantity, we can construct a polynomial \(f(z)\) of degree \(n+1\) with integral coefficients only, which vanishes for \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\). For the product
\[\prod_{\mu=0}^{p-1}(z-\zeta_{\mu})\]
can be represented as a polynomial with integral coefficients in the quantities \(z\), \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\), and this polynomial does not change when the quantities \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) are permuted in any way. Therefore, when for \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) we substitute the roots of an equation of degree \(r\) all of whose numerical coefficients are rational, it becomes a polynomial of degree \(p\) in \(z\) with coefficients of the same kind. Thus we can represent \(\prod\limits_{\mu=0}^{p-1}(z-z_{\mu})\) as a polynomial in \(z\) with all its numerical coefficients rational. If we then divide this polynomial by the greatest divisor common to it and its first derivative, the quotient is a polynomial of degree \((n+1)\) in \(z\), and by multiplying it by a suitable integer we get a function
\[f(z)=a_0z^{n+1}+a_1z^{n}+\ldots+a_{n+1}\]
with integral coefficients only, which vanishes for \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\).

Once we have constructed this function \(f(z)\), we can, given an arbitrarily small positive quantity \(\delta\), derive from it a system of \(n+1\) polynomials
\[g_0(z),\ g_1(z),\ \ldots\ g_n(z)\]
of the kind described in the final theorem \Go{en-4-i205}{(VI.)} of the preceding section, so that if we put
\[g_{\nu}(0)e^{z_{\lambda}}-g_{\nu}(z_{\lambda})=\varepsilon_{\lambda,\nu}\delta\quad\left(\begin{aligned}\lambda&=0,1,\ldots n\\\nu&=0,1,\ldots n\end{aligned}\right),\]
each of the quantities \(\varepsilon_{\lambda,\nu}\) is less than \(1\) in absolute value.

The quantities \(g_{\nu}(z_{\lambda})\) are all algebraic numbers. If we multiply each of them by \(a_0^{n}\), they all become algebraic \Sp{integers}.\Fn{In the terminology introduced by Mr. \Name{Kronecker}, a quantity \(x\) is called an \Sp{algebraic} number if it satisfies an algebraic equation of the form
\[x^{\nu}+A_1x^{\nu-1}+\ldots+A_{\nu}=0\]
in which the coefficients \(A_1\), \(\ldots\) \(A_{\nu}\) are all \Sp{rational} numbers. If in particular these coefficients are all integers, \(x\) is called an algebraic \Sp{integer}, and in this case every polynomial in \(x\) with integral coefficients only is also an algebraic integer. \NPar Hence, since
\[a_0^{n}f(z)=(a_0z)^{n+1}+a_1(a_0z)^{n}+\ldots+a_na_0^{n-1}(a_0z)+a_{n+1}a_0^{n}\]
the quantities \(a_0z_0\), \(a_0z_1\), \(\ldots\) \(a_0z_n\) are all algebraic integers, and so, since the degree of the function \(g_{\nu}(z)\) is no greater than \(n\), the same holds for each of the quantities \(a_0^{n}g_{\nu}(z_{\lambda})\).}

\NFolio{WE85b}{1076}If we now take \(\delta\) so small that \(|(p-1)a_0^{n}\delta|<1\), the preceding equation gives
\[a_0^{n}g_{\nu}(0)\sum_{\mu=0}^{p-1}e^{z_{\mu}}=\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})+\varepsilon_{\nu},\quad(\nu=0,1\ldots n)\]
where each of the quantities \(\varepsilon_{\nu}\) is less than \(1\) in absolute value.

But for every value of \(\nu\),
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(\zeta_{\mu})\]
is a \Sp{symmetric} polynomial in the quantities \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) with integral coefficients. Thus the algebraic integer
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})\]
is also a \Sp{rational} number, that is, it is an integer in the ordinary sense. Further, we can show that the \(n+1\) numbers
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})\quad(\nu=0,1,\ldots n)\]
are not all zero. For we have
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})=\sum_{\lambda=0}^{n}N_{\lambda}g_{\nu}(z_{\lambda})\]
where \(N_0\), \(N_1\), \(\ldots\) \(N_n\) are all \Sp{positive} integers. Thus if the numbers in question were all zero, the determinant
\[|g_{\nu}(z_{\lambda})|\quad(\lambda,\nu=0,1,\ldots n)\]
would have to be zero, which it is not.

There is therefore at least \Sp{one} definite value of \(\nu\) for which
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})\]
\Sp{is a nonzero rational integer, and hence}
\[\sum_{\mu=0}^{p-1}a_0^{n}g_{\nu}(z_{\mu})+\varepsilon_{\nu}=a_0^{n}g_{\nu}(0)\sum_{\mu=0}^{p-1}e^{z_{\mu}}=a_0^{n}g_{\nu}(0)\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)\]
\Sp{is not equal to zero.}

\NFolio{WE85b}{1077}It follows at once that the product
\[\prod_{\lambda=1}^{r}(e^{x_{\lambda}}+1)\]
and hence also each of its factors has a value different from zero. Q.E.D.

This proves, in view of what we observed above, \Sp{that the number \(\pi i\), and therefore \(\pi\) itself, is a transcendental number.}

As a corollary to this theorem it follows \Sp{that the ``quadrature of the circle'' is an insoluble problem if we require that it be carried out by a geometric construction in which only algebraic curves and surfaces are used.} (Cf. the final theorem of \Go{en-4-s3}{§ 3})

\Head{\SecKey{4-s3}\HeadMark{4-h223}{§ 3. More General Theorems on the Exponential Function}§ 3.\NL More General Theorems on the Exponential Function.}
\SecKey{4-i224}I. First we must prove the following lemma. Suppose we are given \(k+1\) rows of \(r\) quantities each,
\[\begin{array}{lllll}(1)&A_1',&A_2',&\ldots&A_r'\\(2)&A_1'',&A_2'',&\ldots&A_r''\\\vdots&\hdotsfor{4}\\(k)&A_1^{(k)},&A_2^{(k)},&\ldots&A_r^{(k)}\\(k+1)&x_1,&x_2,&\ldots&x_r,\end{array}\]
and assume that in each of the first \(k\) rows at least \Sp{one} quantity has a value different from zero, and that no two quantities in the last row are equal. Form the product
\[\sum_{\mathfrak{a}=1}^{r}A_{\mathfrak{a}}'e^{x_{\mathfrak{a}}}\cdot\sum_{\mathfrak{b}=1}^{r}A_{\mathfrak{b}}''e^{x_{\mathfrak{b}}}\ldots\sum_{\mathfrak{k}=1}^{r}A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{k}}}\]
and write it, denoting it by \(P\), in the form\Fn{In rewriting \(P\) we must take the argument of the exponential quantity that represents the product of the factors
\[e^{x_{\mathfrak{a}}},\ e^{x_{\mathfrak{b}}},\ \ldots\ e^{x_{\mathfrak{k}}}\]
to be \(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}\), and not, as would in itself be permissible, this sum plus a multiple of \(2\pi i\). Without this convention the quantities \(C_{\lambda}\) to be introduced below would not be properly determined.}
\[P=\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+ x_{\mathfrak{k}}}.\quad(\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]

\NFolio{WE85b}{1078}Of all the values that the sum of \(k\) terms
\[x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}\]
takes when we substitute for \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) \(\mathfrak{k}\) all possible systems of \(k\) numbers drawn from the sequence \(1\), \(2\), \(\ldots\) \(r\), pick out the \Sp{distinct} ones, say \(n+1\) in number. If we denote them by \(z_0\), \(z_1\), \(\ldots\) \(z_n\), we have
\[P=\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}}\]
where, for each particular value of \(\lambda\),
\[C_{\lambda}=\sum'_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}\]
provided we sum over those systems of values \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) \(\mathfrak{k}\) for which \(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}=z_{\lambda}\). We must now prove \Sp{that at least one of the quantities \(C_{\lambda}\) so defined is different from zero.}

The quantities \(x_1\), \(\ldots\) \(x_r\) may have complex as well as real values. Let us count a complex quantity \(t+t'i\) (where \(t\), \(t'\) denote real quantities) as \Sp{positive} if \(t>0\) or if \(t=0\), \(t'>0\), and as \Sp{negative} if \(t<0\) or if \(t=0\), \(t'<0\). Then, since the value of the product \(P\) does not change when we interchange any two columns in the given array of quantities, we may assume that the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_r\) are so ordered that the differences
\[x_1-x_2,\ x_2-x_3,\ \ldots\ x_{r-1}-x_r\]
are all \Sp{positive} quantities.

On this assumption, take from each of the above rows (1), (2), \(\ldots\) (\(k\)) the first quantity whose value is not zero. Let this be \(A_{\alpha}'\) in the first row, \(A_{\beta}''\) in the second, \(\ldots\), \(A_{\varkappa}^{(k)}\) in the \(k\)th. Then
\[A_{\alpha}'A_{\beta}''\ldots A_{\varkappa}^{(k)}e^{x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa}}\]
is one of the terms that make up \(P\). For any other term whose coefficient is different from zero, say
\[A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}}\]
we have
\[\mathfrak{a}\geqq\alpha,\ \mathfrak{b}\geqq\beta,\ \ldots\ \mathfrak{k}\geqq\varkappa\]
and at least \Sp{one} of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) \(\mathfrak{k}\) is greater than the corresponding one of the numbers \(\alpha\), \(\beta\), \(\ldots\) \(\varkappa\). Consequently \NFolio{WE85b}{1079}\((x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}})-(x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa})=(x_{\mathfrak{a}}-x_{\alpha})+(x_{\mathfrak{b}}-x_{\beta})+\ldots+(x_{\mathfrak{k}}-x_{\varkappa})\) is a \Sp{negative} quantity, and so \((x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}})\) is not equal to \((x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa})\). Thus in none of the terms
\[A_{\mathfrak{a}}'A_{\mathfrak{b}}''\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}}\]
does the argument of the exponential quantity have the same value as in the term
\[A_{\alpha}'A_{\beta}''\ldots A_{\varkappa}^{(k)}e^{x_{\alpha}+x_{\beta}+\ldots+x_{\varkappa}}\]
\Sp{the coefficient of the latter is therefore one of the quantities \(C_{\lambda}\), and we see that under all circumstances at least one of these is different from zero.}\Fn{I owe to Mr.~\Name{Dedekind} the observation that we can at once pick out a nonzero quantity from the sequence \(C_0\), \(C_1\), \(\ldots\) \(C_n\) in the way indicated, if we take the quantities \(x_1\), \(\ldots\) \(x_r\) in such an order that the differences \(x_1-x_2\), \(x_2-x_3\), \(\ldots\) \(x_{r-1}-x_r\) all have positive values (in the sense agreed upon).}

\SecKey{4-i228}II. Now let \(x_1\), \(x_2\), \(\ldots\) \(x_r\) be, as in \Go{en-4-s2}{§ 2}, the roots of an equation of degree \(r\)
\[x^{r}+c_1x^{r-1}+\ldots+c_r=0\]
whose coefficients are all given rational numbers and whose discriminant is different from zero. Further, let \(N_1\), \(N_2\), \(\ldots\) \(N_r\) be given \Sp{integers}, at least \Sp{one} of which is different from zero. We can then prove \Sp{that the sum}
\[\sum_{\varrho=1}^{r}N_{\varrho}e^{x_{\varrho}}\]
\Sp{never has the value zero.}

If we permute \(x_1\), \(\ldots\) \(x_r\) in the preceding sum in every possible way, let us denote the resulting quantities by
\[X', X'', \ldots X^{(k)}\]
where \(k=r!\). Then, if \(\mathfrak{n}\) stands for any one of the numbers \(1\), \(2\), \(\ldots\) \(k\), \(X^{(\mathfrak{n})}\) has the form
\[X^{(\mathfrak{n})}=\sum_{\varrho=1}^{r}N_{\varrho}^{(\mathfrak{n})}e^{x_{\varrho}}\]
where the sequence of numbers \(N_1^{(\mathfrak{n})}\), \(N_2^{(\mathfrak{n})}\), \(\ldots\) \(N_r^{(\mathfrak{n})}\) results from the sequence \(N_1\), \(N_2\), \(\ldots\) \(N_r\) by a particular permutation of its terms. If we now put
\[P=\prod_{\mathfrak{n}=1}^{k}X^{(\mathfrak{n})}\]
\NFolio{WE85b}{1080}we have
\[P=\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}},\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,2,\ldots r)\tag{1}\]
and hence, if we denote the \Sp{distinct} values of the quantities
\[x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}},\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
by \(z_0\), \(z_1\), \(\ldots\) \(z_n\) as in \Go{en-4-i224}{(I.)}, we find
\[P=\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}}\tag{2}\]
where the quantities \(C_{\lambda}\) are now all \Sp{integers}, at least \Sp{one} of which, by what we proved in \Go{en-4-i224}{(I.)}, is different from zero.

From the given equation, whose roots are \(x_1\), \(x_2\), \(\ldots\) \(x_r\), we can now form an equation of degree \((n+1)\) with integral coefficients whose roots are the quantities \(z_0\), \(z_1\), \(\ldots\) \(z_n\). For if we take \(z\), \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) to be independent variables and form the product of the quantities represented by the formula
\[z-(\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}})\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r),\]
this product is a polynomial in \(z\), \(\xi_1\), \(\ldots\) \(\xi_r\) with integral coefficients and at the same time a symmetric function of \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\). Thus, when we put \(\xi_1=x_1\), \(\xi_2=x_2\), \(\ldots\) \(\xi_r=x_r\), it becomes a polynomial in \(z\) with rational numerical coefficients, which vanishes for \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\) and \Sp{only} for these values of \(z\). If we now divide this polynomial by the greatest divisor it has in common with its first derivative, the quotient is a polynomial of degree \((n+1)\), from which, on multiplying by a suitable integer, we get a polynomial
\[f(z)=a_0z^{n+1}+a_1z^{n}+\ldots+a_{n+1}\tag{3}\]
with integral coefficients which vanishes for \(z=z_0\), \(z_1\), \(\ldots\) \(z_n\).

From this polynomial \(f(z)\), once we have chosen an arbitrarily small positive quantity \(\delta\), we can now derive a system of \((n+1)\) polynomials
\[g_0(z), g_1(z), \ldots g_n(z)\]
of the kind described in the last theorem \Go{en-4-i205}{(VI.)} of \Go{en-4-s1}{§ 1}, so that, if we put
\[g_{\nu}(z_0)e^{z_{\lambda}}-g_{\nu}(z_{\lambda})e^{z_0}=\varepsilon_{\lambda,\nu}\delta\quad \left(\begin{matrix}\lambda=0,1,\ldots n\\ \nu=0,1,\ldots n\end{matrix}\right)\tag{4}\]
\NFolio{WE85b}{1081}each of the quantities \(\varepsilon_{\lambda,\nu}\) is less than \(1\) in absolute value. The above expression for \(P\) then gives
\[\EqKey{en-eq-231-5}a_0^{n}g_{\nu}(z_0)e^{-z_0}P=\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})+a_0^{n}e^{-z_0}\delta\sum_{\lambda=0}^{n}\varepsilon_{\lambda,\nu}C_{\lambda}.\quad (\nu=0,1\ldots n)\tag{5}\]

Now each of the quantities \(a_0^{n}g_{\nu}(z_{\lambda})\) is an algebraic integer. Yet we can show that each of the \((n+1)\) sums
\[\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})\]
is a \Sp{rational} integer, that is, an integer in the ordinary sense.

If we again take \(z\), \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\) to be independent variables, the product
\[\sum_{\mathfrak{a}=1}^{r}N_{\mathfrak{a}}'e^{\xi_{\mathfrak{a}}}\cdot \sum_{\mathfrak{b}=1}^{r}N_{\mathfrak{b}}''e^{\xi_{\mathfrak{b}}}\ldots\sum_{\mathfrak{k}=1}^{r}N_{\mathfrak{k}}^{(k)}e^{\xi_{\mathfrak{k}}}\]
--- and hence also the sum
\[\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}e^{\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}}}\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r)\]
--- is a \Sp{symmetric} function of \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\). If we expand it in a power series in \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\), the sum of the terms of degree \(\mathfrak{m}\) in this series, namely
\[\frac{1}{\mathfrak{m}!}\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}(\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}})^{\mathfrak{m}},\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r),\]
is a symmetric polynomial in the quantities \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_r\). Hence, if \(g(z)\) is any polynomial in \(z\), the same is true of
\[\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}g(\xi_{\mathfrak{a}}+\xi_{\mathfrak{b}}+\ldots+\xi_{\mathfrak{k}})\quad (\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}=1,\ldots r).\]
Thus if we take \(g(z)=g_{\nu}(z)\) (for \(\nu=0\), \(1\), \(\ldots\) \(n\)) and put \(\xi_1=x_1\), \(\xi_2=x_2\), \(\ldots\) \(\xi_r=x_r\), the latter has a rational value which becomes an integer on multiplication by \(a_0^{n}\). But by the above, for each particular value of \(\lambda\),
\[C_{\lambda}=\sum'_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}\tag{6}\]
if we sum over those systems of numbers for which \(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}}=z_{\lambda}\), and hence
\[\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})=\sum_{\mathfrak{a},\mathfrak{b},\ldots\mathfrak{k}}N_{\mathfrak{a}}'N_{\mathfrak{b}}''\ldots N_{\mathfrak{k}}^{(k)}a_0^{n}g_{\nu}(x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots+x_{\mathfrak{k}})\tag{7}\]
\Sp{so that \(\sum\limits_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})\) too is a rational integer.}

But we can also show that this number is different from zero for at least \Sp{one} value of \(\nu\). For \NFolio{WE85b}{1082}since the quantities \(C_{\lambda}\) are not all zero (by \Go{en-4-i224}{I.}), if all \((n+1)\) numbers
\[\sum_{\lambda=0}^{n}C_{\lambda}a_0^{n}g_{\nu}(z_{\lambda})\quad (\nu=0,1,\ldots n)\]
were zero, the determinant
\[|g_{\nu}(z_{\lambda})|\quad (\lambda,\nu=0,1,\ldots n)\]
would have to be zero, which it is not.

If then we take \(\delta\) so small that each of the quantities
\[a_0^{n}e^{-z_0}\delta\sum_{\lambda=0}^{n}\varepsilon_{\lambda,\nu}C_{\lambda}\quad (\nu=0,1,\ldots n)\]
is less than \(1\) in absolute value, at least \Sp{one} of the quantities on the right of equations \Go{en-eq-231-5}{(5)} is different from zero. It follows at once that the product \(P\), \Sp{and hence also the quantity}
\[\sum_{\varrho=1}^{r}N_{\varrho}e^{x_{\varrho}}\]
\Sp{which is a factor of this product, has a value different from zero}. This was to be proved.

Of course this theorem also holds if we take \(N_1\), \(N_2\), \(\ldots\) \(N_r\) to be \Sp{rational} numbers.

If we take for \(x_1\), \(x_2\), \(\ldots\) \(x_r\) any \(r\) distinct \Sp{integers}, we get, as a special case of the preceding theorem, the theorem proved by \Name{Hermite}, \Sp{that the number \(e\) is not an algebraic number.}

The theorem admits the following natural generalization.

Given any \(r\) distinct algebraic numbers \(x_1\), \(x_2\), \(\ldots\) \(x_r\), we can always form an algebraic equation --- in general of degree higher than \(r\) --- with rational numerical coefficients and nonvanishing discriminant, among whose roots are the given quantities \(x_1\), \(x_2\), \(\ldots\) \(x_r\). If the degree of this equation is \(r\), then \(x_1\), \(x_2\), \(\ldots\) \(x_r\) are \(r\) quantities to which the theorem we have proved applies directly. But if, besides \(x_1\), \(x_2\), \(\ldots\) \(x_r\), the equation has \(l\) other roots
\[x_{r+1}, \ldots x_{r+l}\]
and we take \(N_1\), \(N_2\), \(\ldots\) \(N_{r+l}\) to be rational numbers, then
\[\sum_{\varrho=1}^{r+l}N_{\varrho}e^{x_{\varrho}}\]
is zero only when \(N_1\), \(N_2\), \(\ldots\) \(N_{r+l}\) all have the \NFolio{WE85b}{1083}value zero. If then we take \(N_{\varrho}=0\) for every value of \(\rho\) greater than \(r\), we find that

\Sp{if \(x_1\), \(x_2\), \(\ldots\) \(x_r\) are any \(r\) distinct algebraic numbers and \(N_1\), \(N_2\), \(\ldots\) \(N_r\) any rational numbers, the equation}
\[\sum_{\varrho=1}^{r}N_{\varrho}e^{x_{\varrho}}=0\]
\Sp{can be satisfied only by giving each of the numbers \(N_{\varrho}\) the value zero.}

III. Now let
\[\begin{gathered}X_1, X_2, \ldots X_r\\ x_1, x_2, \ldots x_r\end{gathered}\]
be two systems of \(r\) given algebraic numbers each, and assume that the quantities \(X_1\), \(X_2\), \(\ldots\) \(X_r\) are not all zero and that no two of the \(x_1\), \(x_2\), \(\ldots\) \(x_r\) are equal.

We can express the quantities \(X_1\), \(X_2\), \(\ldots\) \(X_r\) in terms of a quantity \(\xi\), one of the roots of a certain irreducible algebraic equation with rational numerical coefficients, in the form
\[X_1=G_1(\xi), X_2=G_2(\xi), \ldots X_r=G_r(\xi)\]
where \(G_1(\xi)\), \(G_2(\xi)\), \(\ldots\) \(G_r(\xi)\) denote polynomials in \(\xi\) whose coefficients are all rational numbers. If we denote by \(\xi'\) any other root of the equation in question, the quantities
\[G_1(\xi'), G_2(\xi'), \ldots G_r(\xi')\]
are not all zero, since, by the well-known property of an irreducible equation, \(G_{\varrho}(\xi')\) cannot be zero unless we also have \(G_{\varrho}(\xi)=0\) (for the same value of \(\rho\)). Now let \(\xi\), \(\xi'\), \(\ldots\) \(\xi^{(k-1)}\) be all the roots of the equation in question. Take the product
\[P=\sum_{\mathfrak{a}=1}^{r}G_{\mathfrak{a}}(\xi)e^{x_{\mathfrak{a}}}\cdot \sum_{\mathfrak{b}=1}^{r}G_{\mathfrak{b}}(\xi')e^{x_{\mathfrak{b}}}\ldots\sum_{\mathfrak{k}=1}^{r}G_{\mathfrak{k}}(\xi^{(k-1)})e^{x_{\mathfrak{k}}}\]
and proceed as in \Go{en-4-i224}{(I.)}, substituting for the indeterminate quantities there denoted by
\[A_{\varrho}', A_{\varrho}'', \ldots A_{\varrho}^{(k)}\quad (\rho=1,2,\ldots r)\]
the quantities
\[G_{\varrho}(\xi), G_{\varrho}(\xi'), \ldots G_{\varrho}(\xi^{(k-1)})\]
respectively. The product then takes the form
\[\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}}\]
\NFolio{WE85b}{1084}where \(z_0\), \(z_1\), \(\ldots\) \(z_n\) are thus distinct algebraic numbers, while \(C_0\), \(C_1\), \(\ldots\) \(C_n\) can first be expressed as symmetric polynomials in \(\xi\), \(\xi'\), \(\ldots\) \(\xi^{(k-1)}\) with rational numerical coefficients, and hence all as \Sp{rational} numbers. Now since \(C_0\), \(C_1\), \(\ldots\) \(C_n\) are not all zero, it follows from the last theorem of \Go{en-4-i228}{(II.)} that the quantity
\[\sum_{\lambda=0}^{n}C_{\lambda}e^{z_{\lambda}}\]
has a value different from zero under the assumptions made about the quantities \(X_1\), \(X_2\), \(\ldots\) \(X_r\), \(x_1\), \(x_2\), \(\ldots\) \(x_r\). The same therefore holds for the product \(P\) and hence also for the expression
\[\sum_{\varrho=1}^{r}X_{\varrho}e^{x_{\varrho}}=\sum_{\varrho=1}^{r}G_{\varrho}(\xi)e^{x_{\varrho}}\]
which is a factor of the product.

We have thus proved the following theorem.

``\Sp{If we take for \(x_1\), \(x_2\), \(\ldots\) \(x_r\) any \(r\) distinct and for \(X_1\), \(X_2\), \(\ldots\) \(X_r\) arbitrary} \textbf{algebraic} \Sp{numbers, the equation}
\[\sum_{\varrho=1}^{r}X_{\varrho}e^{x_{\varrho}}=0\]
\Sp{can hold only when \(X_1\), \(X_2\), \(\ldots\) \(X_r\) all have the value zero.}''

This general theorem, which \Name{Lindemann} stated without giving a detailed proof, brings to a close the investigations into the exponential function begun by \Name{Hermite}.

IV. Finally, let me mention a few special theorems that follow directly from the preceding theorem.

If we take \(r=2\), \(X_1=-1\), \(x_2=0\) and put \(x\) for \(x_1\) and \(X\) for \(X_2\), we find that the equation \(e^{x}=X\) cannot hold if \(x\), \(X\) are both algebraic numbers and \(x\) is at the same time different from zero. It follows that

``The exponential quantity \(e^{x}\) is always a \Sp{transcendental} number if \(x\) is an \Sp{algebraic} number different from zero.''

``The natural logarithm of an algebraic number \(X\) is always a transcendental number if \(X\) does not have the value \(1\).''

These two theorems, to which \Name{Lindemann} drew special attention, seem to me to be among the most beautiful theorems in arithmetic.

If further we take
\[r=3, X_1=i, X_2=-i, x_2=-x_1, x_3=0\]
\NFolio{WE85b}{1085}and put \(\frac{xi}{2}\) for \(x_1\) and \(X\) for \(X_3\), we find that the equation
\[2\sin\frac{x}{2}=X\]
cannot hold if \(x\), \(X\) are both algebraic numbers and \(x\) is different from zero. It follows that

\Sp{if the length of the chord of a circular arc, measured in units of the radius, can be expressed algebraically, the arc cannot be rectified by a geometric construction that uses only algebraic curves and surfaces, nor can the corresponding sector of the circle be squared by such a construction.}

For if, in a circle whose radius we take as the unit of length, an arc has length \(x\), so that its chord has length \(2\sin\frac{x}{2}\) and the corresponding sector has area \(\frac{1}{2}x\), then, if we could rectify the arc or square the sector by a construction of the kind described, an algebraic equation between \(x\) and \(2\sin\frac{x}{2}\) would follow. But no such equation exists if \(2\sin\frac{x}{2}\) is, as we have assumed, an algebraic number.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{B0}{Papers from the Theory of Functions, 1886}
\UnitStart{B0}{PREFACE}{Preface}
\Source{Berlin: Julius Springer, 1886, p.~III}
\PaperTitle{\NFolio{WE86}{III}Preface.}
\noindent Of the papers collected in this volume, the first four, which deal with the \Sp{theory of single-valued functions of one variable}, were written in 1876, 1880 and 1881 and are reprinted from the Denkschriften and the Monatsberichte of the Berlin Academy without substantial changes. The fifth paper contains a number of \Sp{theorems on single-valued functions of several arguments} which I use in my lectures on \Sp{Abelian transcendents}. In 1879 I had it lithographed for those who attended my lectures, without putting it on sale through the booksellers. In reprinting the paper that follows, ``\Sp{Neuer Beweis eines Hauptsatzes der Theorie der periodischen Functionen von mehreren Veränderlichen},'' taken from the Monatsberichte for 1876, I have made various editorial changes. The last paper, finally, ``\Sp{Über die Theorie der analytischen Facultäten},'' which I have included for the reason given in the introduction, has on the whole been left as it appeared (in 1854) in vol. 51 of \Sp{Crelle}'s Journal. But as it went through the press I became convinced that I must make corrections and improvements in many places, particularly in the introduction and in \Go{en-B7-s7}{§§ 7}, \Go{en-B7-s8}{8}. I could not bring myself to recast the paper entirely with the means that the theory of functions now offers.

\Right{Weierstrass.}
\selectlanguage{english}\frenchspacing
\UnitStart{B1}{No. 5.1}{5.1. Single-valued analytic functions (1876)}
\Source{Berlin: Julius Springer, 1886, pp.~1--52}
\PaperTitle{\NFolio{WE86}{1}On the Theory of Single-Valued Analytic Functions.}
\Head{\SecKey{B1-s1}\HeadMark{B1-h256}{1. Introduction}1. Introduction.}
\noindent Among the single-valued analytic functions of \Sp{one} variable, the \Sp{rational} functions stand out by a characteristic property which we will first establish.

I will say that a single-valued analytic function \(f(x)\) of the complex variable \(x\) behaves \Sp{regularly} in the neighborhood of a particular point \((x=a)\) if, everywhere within a certain disc with center \(a\), it has a finite value that varies continuously with \(x\). By a well-known theorem there is then a power series \(\mathfrak{P}(x\,|\,a)\) which represents the function within this disc. This holds also when \(a=\infty\), if we understand \(\mathfrak{P}(x\,|\,\infty)\) to mean a power series in \(\frac{1}{x}\).\Fn{I use the symbol \(\mathfrak{P}(x)\), to be read ``power series in \(x\),'' to denote a series of the form
\[\sum_{\nu} A_{\nu}x^{\nu} \quad (\nu=0, 1, 2, \ldots \infty)\]
when the values of the coefficients \(A_0\), \(A_1\), \(A_2\), \(\ldots\), which are independent of \(x\), do not matter. Further, if \(a\) is a particular value of \(x\), I write \(\mathfrak{P}(x\,|\,a)\) for \(\mathfrak{P}(x-a)\) to bring out the fact that \(a\) is the center of the disc of convergence of the series. I keep this notation even when \(a=\infty\), giving the expression
\[x-\infty\]
the meaning \(\frac{1}{x}\) in this case.}

I call the set of all points at which \(f(x)\) has these two properties the \Sp{region of continuity} of the function.

This region --- apart from the case where \(f(x)\) reduces to a constant --- always has a boundary, as we can show in the following way.

\NFolio{WE86}{2}Let \(a\) be any point in the finite part and \(r\) the radius of the disc of convergence of the series \(\mathfrak{P}(x\,|\,a)\) that represents the function \(f(x)\) in a certain neighborhood of \(a\).

If \(r\) has a finite value, then among the values of \(x\) for which \(|x-a|\geqq r\)\Fn{I denote the absolute value of a complex quantity \(x\) by \(|x|\).} there is at least \Sp{one} \((x')\) that does not belong to the region in question. Then either \(x'\) itself is a boundary point of the region or there is such a point on the segment \((x'\ldots a)\) between \(x'\) and \(a\).

If, on the other hand, \(r=\infty\), there are infinitely large values of \(x\) to which there correspond infinitely large values of \(f(x)\). In this case, then, the point \((x=\infty)\) --- and this point alone --- is excluded from the region of continuity of the function under consideration and forms its boundary.

We have thus established that for every function \(f(x)\) the domain of the variable \(x\) must contain what I will call \Sp{singular} points. These are boundary points of the region of continuity of the function but do not belong to the region itself. (The latter follows at once from the definition of the region of continuity.)

If \(a'\) is any such singular point, then within any disc with center \(a'\) there are infinitely many points that belong to the region of continuity of \(f(x)\). It is possible, if we take the radius of the disc sufficiently small, that this holds for \Sp{all} points of the disc, and it may then happen that by multiplying \(f(x)\) by an integral power of \(x-a'\) we can turn it into a function that behaves regularly in the neighborhood of \(a'\). According as this is or is not the case, I call \(a'\) a \Sp{non-essential} or an \Sp{essential} singular point of the function \(f(x)\).

One further remark is in order. A function \(f(x)\) may be such that in the domain of \(x\) there are points that neither belong to the region of continuity \((A)\) of the function nor are boundary points of that region. At these points the function is then undefined. Let us denote the set of all these points by \(A''\). But \(A''\) is a region of the same kind as \(A\). If we take any point \(a''\) in it, all the points of a certain neighborhood of \(a''\) also lie in \(A''\). It follows that the region \(A''\) has a boundary, but that its boundary points do not belong to it, and \NFolio{WE86}{3}hence, since they do not lie in \(A\) either, must coincide with boundary points of the latter region, and in fact with boundary points that are essential singular points of the function under consideration. Now every segment joining a point of \(A''\) to a point of \(A\) contains at least one boundary point of the region \(A''\). In the case supposed, then, the function \(f(x)\) has \Sp{infinitely many essential singular points}.

After these explanations we can now define the class of rational functions of \Sp{one} variable \((x)\) as the \Sp{set of all single-valued functions of \(x\) that have only non-essential singular points in the domain of this quantity}.

For suppose first that \(f(x)\) is a rational function --- in the ordinary sense --- and \(a\) any particular value of \(x\). We can begin by representing \(f(x)\) as the quotient of two polynomials in \((x-a)\) which are not both zero for \(x=a\), and then, if the lowest of the nonvanishing terms of the divisor is of order \(m\), expand
\[(x-a)^{m}f(x)\]
for sufficiently small values of \((x-a)\) in a series \(\mathfrak{P}(x\,|\,a)\). That is, the function \(f(x)\) has only non-essential singular points.

Suppose, secondly, that \(f(x)\) is a single-valued function, defined in any way whatever, for which we can establish that there are no essential singular points anywhere in the domain of \(x\), so that in the neighborhood of any point \(a\) the function can be represented in the form
\[(x-a)^{-m}\mathfrak{P}(x\,|\,a)\]
where \(m\) denotes a nonnegative integer. If we first take \(a=\infty\), then by what precedes there is either no singular point at all within the disc of convergence of the series \(\mathfrak{P}(x\,|\,a)\) or just the \Sp{one} point \(\infty\), according as \(m\mathrel{\overset{=}{>}}0\). All the singular points --- apart from \(\infty\) --- must therefore be sought in a region lying wholly in the finite part. But there can be only a \Sp{finite} number of such points in this region. For if any single-valued function has infinitely many non-essential singular points in the interior of a region with a boundary, there is at least \Sp{one} point in the interior or on the boundary of the region with this \NFolio{WE86}{4}characteristic property: every neighborhood of it contains singular points distinct from it. Such a point must therefore be an \Sp{essential} singular point of the function. Thus the properties assumed for the function \(f(x)\) necessarily imply that it can have only finitely many singular points.

The first possibility is that \(f(x)\) behaves regularly in the neighborhood of every finite point and can therefore be represented by a series of the form
\[A_0+A_1x+A_2x^2+\cdots\]
converging for every finite value of \(x\). The function then has only the \Sp{one} singular point \(\infty\), and since by assumption this is a non-essential singular point, it must be possible to choose a nonnegative integer \(m\) such that
\[\left(\frac{1}{x}\right)^{m+1}f(x)\]
is infinitely small for every infinitely large value of \(x\). But by a well-known theorem this is possible only if every coefficient in the preceding series whose index is greater than \(m\) vanishes. Thus in the case under consideration \(f(x)\) is a \Sp{polynomial}.

If further \(f(x)\) has singular points in the finite part, let us denote them by
\[a_1, \ldots a_r\]
and let \(m_k\) be the least integer for which the function
\[(x-a_k)^{m_k}f(x)\]
behaves regularly in the neighborhood of the point \(a_k\). Then
\[(x-a_1)^{m_1}\ldots(x-a_r)^{m_r}f(x)\]
is a function that behaves regularly in the neighborhood of every finite point. It follows from what we have proved that we can write \(f(x)\) in the form
\[\frac{G(x)}{(x-a_1)^{m_1}\ldots(x-a_r)^{m_r}}\]
\NFolio{WE86}{5}where \(G(x)\) denotes a polynomial in \(x\).

We have thus proved that the definition given really does express the characteristic property of the rational functions of one variable.

But the preceding discussion also gives us a hint as to how to investigate and classify the \Sp{transcendental} single-valued functions of \Sp{one} argument.

If we add to the region of continuity of a function those of its boundary points that are \Sp{non-essential} singular points of the function, we get a region \(A'\) in which, as we may say in view of what we have just established, \(f(x)\) behaves everywhere like a rational function. This region has no boundary if \(f(x)\) is a \Sp{rational} function and has a boundary if it is a \Sp{transcendental} function. In the latter case its boundary consists of the \Sp{essential} singular points of the function, which may be finite or even infinite in number.

If we now group in \Sp{one} class all the functions \(f(x)\) for which the region \(A'\) just defined is the same, then by what we have seen the rational functions of \(x\) taken together form \Sp{one} such class. On the other hand there are countless classes of transcendental functions \(f(x)\). To find a suitable principle for dividing them into kinds, we will have to investigate what essential differences there can be in the way a region \(A'\), having the meaning just given for a class of single-valued functions of \(x\), is bounded. But even without going further into this investigation we will see that the single-valued functions with a \Sp{finite} number of essential singular points come closest to the rational functions, and we will group together as \Sp{one} kind all those for which the number of such points is the same.

It is easy to see for oneself that there really are functions of this kind with \Sp{arbitrarily many} essential singular points, and indeed with the points \Sp{prescribed}.

As remarked above, every infinite series
\[A_0+A_1x+A_2x^2+\cdots\]
whose coefficients are given constants such that the series converges for all finite values of the variable \(x\) represents a \NFolio{WE86}{6}function with the \Sp{one} essential singular point \(\infty\). As we can show in much the same way, if \(G_1(x)\), \(G_2(x)\) are two such functions --- though one of them may also be a polynomial --- the same holds for the quotient
\[\frac{G_1(x)}{G_2(x)}\]
whenever it cannot be reduced to a rational function.

With this understood, let
\[G_1(x_1), G_2(x_1), \ldots G_{2n-1}(x_n), G_{2n}(x_n)\]
be any \(n\) pairs of such functions, and \(x_1\), \(\ldots\) \(x_n\) linear functions of \(x\) which become infinitely large at \(n\) distinct but otherwise arbitrarily chosen points
\[c_1, \ldots c_n.\]
Then
\[f(x)=\prod_{\nu=1}^{n}\frac{G_{2\nu-1}(x_\nu)}{G_{2\nu}(x_\nu)}\]
is a single-valued function of \(x\) for which
\[c_1, \ldots c_n\]
are essential singular points, while in the neighborhood of every other point it behaves like a rational function.

We can form more complicated expressions for such functions by substituting arbitrary rational functions of the variable \(x\) for \(x_1\), \(x_2\), \(\ldots\) \(x_n\) in an everywhere convergent infinite series of the form
\[\begin{gathered}\sum\left\{A_{\nu_1, \nu_2, \ldots \nu_n}x_1^{\nu_1}x_2^{\nu_2}\ldots x_n^{\nu_n}\right\}, \\ (\nu_1=0\ldots\infty, \nu_2=0\ldots\infty, \ldots \nu_n=0\ldots\infty)\end{gathered}\]
or again in the quotient of two such series. The function of \(x\) so \NFolio{WE86}{7}formed then has no essential singular points other than those at which one of the quantities \(x_1\), \(\ldots\) \(x_n\) becomes infinite.

Now we have shown above that all we need to know about a function \(f(x)\) to be sure we can represent it as the quotient of two polynomials in \(x\) (one of which may even reduce to a constant) is that it is single-valued and \Sp{without} an essential singular point. In other words, we have proved that the two properties we assumed the function to have also govern and determine the way in which its value depends arithmetically on the value of the independent variable. This suggests the question whether anything similar holds for single-valued functions with a finite number of essential singular points --- \Sp{whether we can form arithmetic expressions built up out of the variable \(x\) and indeterminate constants which represent all the functions of a given class --- and these alone.}

This question poses a problem in the elements of the theory of functions, at once general and sharply defined. The present paper settles it completely. The result is simpler than one might have expected from the variety of forms in which, as the examples given show, functions of the kind in question can occur.

Of the functions we are concerned with --- now including the rational ones --- the simplest are those that have only \Sp{one} singular point (essential or non-essential) in the whole domain of the independent variable. If this point is at infinity, then, as remarked above, such a function can always be represented by a series of the form
\[A_0+A_1x+A_2x^2+\cdots\]
in which \(x\) denotes the argument of the function and the coefficients \(A_0\), \(A_1\), \(A_2\), \(\ldots\) are definite quantities independent of \(x\). And conversely, every series of this form, if it converges for every finite value of \(x\), expresses a single-valued function of \(x\) with the \Sp{one} singular point \(\infty\). I will call such a function an \Sp{entire} single-valued function of \(x\) --- or simply, \NFolio{WE86}{8}where this gives rise to no ambiguity, an entire function. We must thus distinguish between \Sp{rational} entire functions, for which the point \(\infty\) is a non-essential singular point and the series in question consists of a finite number of terms, and \Sp{transcendental} entire functions, for which \(\infty\) is an essential singular point and the series has infinitely many terms. In what follows I will continue to use the letter \(G\) as the symbol for an indeterminate function conceived of as expressed in the form in question. When I have to denote several such functions I distinguish them by adding indices.

With this understood, the following theorems now give the answer to the question we have asked.

\SecKey{B1-i284}A. The general expression for a single-valued function of \(x\) with only \Sp{one} singular point \((c)\) (essential or non-essential) is
\[G\left(\frac{1}{x-c}\right)\]
where, by the convention made above, if \(c=\infty\) we must replace \(\frac{1}{x-c}\) by \(x\). The singular point is essential or non-essential according as \(G\) is a transcendental or a rational entire function of \(\frac{1}{x-c}\).

\SecKey{B1-i285}B. The general expression for a single-valued function of \(x\) with \(n\) singular points \((c_1, \ldots c_n)\) (essential or non-essential) can be built up in many ways out of \(n\) functions with \Sp{one} singular point each. The simplest way, however, is to write it in the following forms
\[\text{1)}\quad \sum_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right); \qquad \text{2)}\quad \prod_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)\cdot R^*(x)\]
where \(R^*(x)\) denotes a \Sp{rational} function which becomes zero and infinitely large only at the essential singular points of the function to be represented.

\SecKey{B1-i286}C. Every single-valued function of \(x\) which has \(n\) \Sp{essential} singular points \((c_1, \ldots c_n)\) and besides these as many \NFolio{WE86}{9}non-essential ones as we please (even infinitely many) can be expressed in each of the following two forms
\[\begin{aligned} &\text{1)}\quad \frac{\sum\limits_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)}{\sum\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_\nu}\right)}, \\ &\text{2)}\quad \frac{\prod\limits_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)}{\prod\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_\nu}\right)}\cdot R^*(x) \end{aligned}\]
and indeed in such a way that the numerator and denominator never both vanish for the same value of \(x\).

Conversely, if we choose the functions \(G_1\), \(\ldots\) \(G_{2n}\) arbitrarily, each of these expressions represents a single-valued function of \(x\) which in general has \(n\) essential singular points, though in special cases it may have fewer than \(n\), while there is no bound to the number of non-essential singular points at which the function becomes infinite.

Of these theorems only the one given under \Go{en-B1-i284}{(A)} was known until now, and the one stated under \Go{en-B1-i285}{(B, 1)} was easy to deduce from known theorems. Once the problem in question had been stated with due precision, the others were not hard to find. To prove them in general, however, I first had to fill a gap in the theory of transcendental entire functions, as soon became clear. I will say in a moment what the gap was. Only a short time ago, after many fruitless attempts, did I succeed in filling it to my satisfaction.

Take any single-valued function \(f(x)\). In any part of the domain of \(x\) that contains no essential singular point either in its interior or on its boundary, there are always only finitely many values for which \(f(x)=\infty\) and likewise only finitely many for which \(f(x)=0\). The former follows at once from what was remarked above (p. 3), and so does the latter if we observe that the function
\[\frac{1}{f(x)}\]
has the same essential singular points as \(f(x)\) itself.

\NFolio{WE86}{10}In particular, if \(f(x)\) is an entire single-valued function, then among the values of \(x\) whose absolute value does not exceed an arbitrarily chosen bound there are always only finitely many for which \(f(x)\) is zero. This still holds if, in keeping with the usual practice for polynomials, we agree on the following rule for determining the number in question. If at a value the function \(f(x)\) itself and its first \((\mu-1)\) derivatives vanish but its derivative of order \(\mu\) does not, we count the value \(\mu\) times.

It follows that from the values of \(x\) for which a given single-valued entire function of this variable vanishes we can always form a sequence
\[a_1, a_2, a_3, \ldots\]
in which each value occurs as often as it is to be counted by our convention and which at the same time, if the number of its terms is infinite, satisfies the condition
\[\operatorname*{Lim.}_{n=\infty}|a_n|=\infty.\]
Let us call the sequence \((a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \ldots)\) so formed the sequence of ``zeros'' of the function in question.

With this settled, two questions now arise.

1) How far is a function \(G(x)\) determined by the sequence of its zeros?

2) Given an infinite sequence of specified quantities \(a_1\), \(a_2\), \(a_3\), \(\ldots\) satisfying the condition \(\operatorname*{Lim.}\limits_{n=\infty}|a_n|=\infty\), is there always a function \(G(x)\) for which this sequence is the sequence of zeros in the sense just defined?

The first question is easily answered. There are infinitely many entire functions with the same zeros as a given \(G(x)\). The expression
\[G(x)e^{\overline{G}(x)}\]
includes them all, if we take \(\overline{G}(x)\) to be an arbitrary entire function.

The second question, on the other hand, has so far remained open. I will show in the next section \Sp{that the answer is yes, without qualification.}

\NFolio{WE86}{11}The fundamental theorem thus gained makes it easy to prove first those of the theorems stated above under (A, B, C) which concern functions with \Sp{one} essential singular point.

I then insert the following lemma.

Let
\[\varphi(x)=k_0+\frac{k_1}{x-c_1}+\cdots+\frac{k_n}{x-c_n}\]
where the \((c, k)\) denote constants subject only to the restriction that none of the quantities \(k_1\), \(\ldots\) \(k_n\) is to be zero and no two of the quantities \(c_1\), \(\ldots\) \(c_n\) are to be equal. Further, let \(F_0(y)\), \(F_1(y)\), \(\ldots\) \(F_{n-1}(y)\) be single-valued functions of the variable \(y\) with the one essential singular point \(\infty\). Then the expression
\[\sum_{\nu=0}^{n-1}F_\nu(y)\cdot\left(\frac{1}{x-c}\right)^{\nu}\]
where \(c\) denotes any one of the quantities \(c_1\), \(\ldots\) \(c_n\), always represents, when we put
\[y=\varphi(x)\]
in it, a single-valued function with the essential singular points \(c_1\), \(\ldots\) \(c_n\). And more than this, for \Sp{every} given function \(f(x)\) of this kind we can determine the functions \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) so that
\[f(x)=\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))\cdot\left(\frac{1}{x-c}\right)^{\nu}.\]
Here \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) are all \Sp{entire} functions of \(y\) if the function \(f(x)\) has no non-essential singular point.

This theorem serves to establish the expression given under \Go{en-B1-i285}{(B, 1)} for a function with \(n\) singular points (essential or non-essential).

It may happen that such a function has no zeros away from the points \(c_1\), \(\ldots\) \(c_n\). In this case we find for the function the expression
\[R^*(x)\prod_{\nu=1}^{n}e^{\overline{G}_\nu\left(\frac{1}{x-c_\nu}\right)}.\]

\NFolio{WE86}{12}Now let \(f(x)\) be any single-valued function with the \(n\) essential singular points \(c_1\), \(\ldots\) \(c_n\). We have to divide the domain of the variable \(x\) into \(n\) parts in such a way that each part contains one of the points named in its interior and that at the same time the function \(f(x)\) has a finite value different from zero everywhere on the boundary between any two parts. We can do this in infinitely many ways. If we denote by \(c\) any one of the points \(c_1\), \(\ldots\) \(c_n\) and by \(C\) the corresponding part, then among the values of \(x\) belonging to \(C\) for which
\[|x-c|>\rho,\]
where \(\rho\) denotes a positive quantity that we may take as small as we please, there are only finitely many for which \(f(x)\) vanishes. This still holds if here too we agree to count these values as we did just now for an entire function. Thus, if there are any values at all in \(C\) for which \(f(x)=0\), we can form from all of them a sequence
\[a_1, a_2, a_3, \ldots\]
in which each value occurs as often as it is to be counted by our convention, and for which at the same time, if the sequence does not break off,
\[\operatorname*{Lim.}_{n=\infty}|a_n-c|=0.\]
The sequence
\[\frac{1}{a_1-c}, \frac{1}{a_2-c}, \ldots, \frac{1}{a_n-c}, \ldots\]
is then the sequence of zeros of a function \(G(x')\). If we put \(x'=\frac{1}{x-c}\) in this function,
\[G\left(\frac{1}{x-c}\right)\]
is a function of \(x\) with just the one essential singular point \(c\). Its relation to the function \(f(x)\) is that the complete \NFolio{WE86}{13}sequence of its zeros is identical with the sequence of those zeros of \(f(x)\) that belong to the part \(C\) under consideration. (If there are no values of \(x\) in \(C\) for which \(f(x)\) vanishes, the function \(G\) just defined is to be replaced in the following formulas by the number 1.) Similarly, since the function \(\frac{1}{f(x)}\) has the same essential singular points as \(f(x)\), there is a function \(G'\left(\frac{1}{x-c}\right)\) that stands in the same relation to \(\frac{1}{f(x)}\) as \(G\left(\frac{1}{x-c}\right)\) to \(f(x)\).

If we now denote these two functions for the point \(c_\nu\) by
\[G^{(\nu)}\left(\frac{1}{x-c_\nu}\right), \quad G^{(n+\nu)}\left(\frac{1}{x-c_\nu}\right)\]
and put
\[f(x)=\prod_{\nu=1}^{n}\left\{\frac{G^{(\nu)}\left(\frac{1}{x-c_\nu}\right)}{G^{(n+\nu)}\left(\frac{1}{x-c_\nu}\right)}\right\}\cdot f_1(x)\]
\Sp{then \(f_1(x)\) is a function that has a finite value different from zero at all points of the domain of \(x\) except the points \(c_1\), \(\ldots\) \(c_n\).}

If we then express this function \(f_1(x)\) in the way indicated above, we arrive at the forms of \(f(x)\) given under \Go{en-B1-i285}{(B, 2)} and \Go{en-B1-i286}{(C, 2)}. From the latter, finally, theorem \Go{en-B1-i285}{(B, 1)} gives us the expression for the same function given under \Go{en-B1-i286}{(C, 1)}.

We can now go still further in developing the expressions collected above for a single-valued function with a finite number of essential singular points, so as to show at a glance how the value of the function depends arithmetically on the value of its argument. In formulas \Go{en-B1-i285}{(B, 1)} and \Go{en-B1-i286}{(C, 1)} the best way to do this is to represent each function \(G\left(\frac{1}{x-c}\right)\) in the form of a power series in \(\frac{1}{x-c}\). But as I will show in \Go{en-B1-s2}{§ 2}, every function \(G(x)\) can also be represented as a product of infinitely many factors which, like the powers of \(x\), are functions that can be \NFolio{WE86}{14}characterized precisely. This form of the functions \(G\left(\frac{1}{x-c}\right)\) is the most suitable one to use in developing formulas \Go{en-B1-i285}{(B, 2)} and \Go{en-B1-i286}{(C, 2)} further.

If
\[a_1, a_2, \ldots a_r\]
is the sequence of zeros of a polynomial \(G(x)\) and \(x_0\) any value not in this sequence, we have
\[\frac{G(x)}{G(x_0)}=\prod_{n=1}^{r}\left(\frac{x-a_n}{x_0-a_n}\right).\]
Attempts were made quite early to extend this theorem to transcendental entire functions, but considerable difficulties arose. It was recognized that in general one had to include in the expression on the right a further factor of the form
\[e^{\overline{G}(x)}\]
(\Sp{Cauchy}, Exercices de Mathématiques, III.). But if we set aside the case where the function has only finitely many zeros, this suffices only when the series
\[\sum_{n=1}^{\infty}\frac{1}{a_n-x}\]
converges, and with it the product
\[\prod_{n=1}^{\infty}\left(\frac{x-a_n}{x_0-a_n}\right),\]
which in general is not the case.

For some functions, it is true, we can make the product conditionally convergent by fixing a particular order of the factors or, more generally, by prescribing a particular way of carrying out the infinitely many multiplications. But in general even this is impossible, as is shown among other examples by the function
\[\frac{1}{\Pi(x)}\]
\NFolio{WE86}{15}for which the product in question, to be formed from the factors
\[1+x, \quad 1+\frac{x}{2}, \quad 1+\frac{x}{3}, \ldots\]
diverges under all circumstances.

But this very function points the way to the goal. By the definition given by \Sp{Gauss} it is expressed by the everywhere convergent infinite product
\[\prod_{n=1}^{\infty}\left\{\left(1+\frac{x}{n}\right)\cdot\left(\frac{n+1}{n}\right)^{-x}\right\}\]
or
\[\prod_{n=1}^{\infty}\left\{\left(1+\frac{x}{n}\right)e^{-x\log\left(\frac{n+1}{n}\right)}\right\}\]
that is, we can represent the function as a product of infinitely many factors which, though they are not linear polynomials in \(x\), are nevertheless, like them, \Sp{single-valued functions with only one singular point \((\infty)\) and also only one zero.}

Starting from this observation, I asked myself whether it might not be possible to build up every function \(G(x)\) out of factors of the form
\[(kx+l)e^{\overline{G}(x)},\]
and in following up this idea I finally reached a result that brings the theory of single-valued functions with a finite number of essential singular points to a satisfactory conclusion.

I call a ``\Sp{primary function}'' of \(x\) any single-valued function of this quantity that has only one singular point (essential or non-essential) and either just one zero or none at all. If we denote the singular point by \(c\), the most general expression for such a function is
\[\left(\frac{k}{x-c}+l\right)e^{G\left(\frac{1}{x-c}\right)}\]
where \(k\), \(l\) denote constants, and we must bear in mind that \(k\) may also be zero and \(G\left(\frac{1}{x-c}\right)\) a constant. But for \NFolio{WE86}{16}the purpose I have in view it turns out to be both sufficient and convenient to introduce only those primary functions for which \(G\left(\frac{1}{x-c}\right)\) is a \Sp{rational} entire function of \(\frac{1}{x-c}\). I will therefore tacitly assume this in what follows whenever I speak of primary functions.

With this settled, it follows first that every single-valued function \(f(x)\) with one singular point (essential or non-essential) \Sp{is either itself a primary function or a product of primary functions with the same singular point}. The expressions given under \Go{en-B1-i285}{(B, 2)} and \Go{en-B1-i286}{(C, 2)} then show at once that any function of the kind considered here \Sp{can be built up out of primary functions by multiplication and division}, and show us how.

Having thus analyzed the main content of my paper and set out the ideas that guided me, I now give the necessary developments in a more synthetic form. I would point out that I have deliberately assumed a knowledge of only a few elementary theorems of the theory of series and the properties of the exponential function.

\Head{\SecKey{B1-s2}\HeadMark{B1-h313}{2. On the Theory of Entire Single-Valued Functions of One Variable}2. On the Theory of Entire Single-Valued Functions of One Variable.}
If an infinite sequence of given quantities
\[a_1, a_2, a_3, \ldots\]
none of which has the value zero, is such that
\[\operatorname*{Lim.}_{n=\infty}|a_n|=\infty\]
we can assign to it in many ways a sequence of integers
\[m_1, m_2, m_3, \ldots\]
each of which is \(\geqq 0\), so that the sum
\[\sum_{\nu=1}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|\]
has a finite value for every value of the variable \(x\).

\NFolio{WE86}{17}For this we need only choose any infinite sequence of positive quantities
\[\varepsilon, \varepsilon_1, \varepsilon_2, \varepsilon_3, \ldots\]
so that \(\varepsilon<1\) and
\[\sum_{\nu=1}^{\infty}\varepsilon_\nu\]
has a finite value, and then determine the numbers \(m_1\), \(m_2\), \(m_3\), \(\ldots\) so that (for \(\nu=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\infty\))
\[\varepsilon^{m_\nu+1}\leqq\varepsilon_\nu\]

If we now put
\[F(x)=\sum_{\nu=1}^{\infty}\frac{1}{x-a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\]
then \(F(x)\) is a single-valued function defined for every finite value of \(x\) and such that, if \(a\) is any particular value of \(x\), we can represent \(F(a+k)\) for sufficiently small values of the variable \(k\) in the form
\[\frac{m}{k}+\mathfrak{P}(k)\]
where \(m\) is a (nonnegative) integer that tells us how often the value \(a\) occurs in the sequence \(a_1\), \(a_2\), \(a_3\), \(\ldots\). Thus by a theorem I proved earlier (\Sp{Crelle's} Journal, vol. 52, p. 333) there is a function \(G(x)\) which satisfies the equation
\[\frac{dG(x)}{dx}=F(x)\cdot G(x)\]
and has the property that the sequence
\[a_1, a_2, a_3, \ldots\]
is its sequence of zeros in the sense given above.

But we can prove this as follows, even more simply than in the paper just cited.

\NFolio{WE86}{18}For those values of \(x\) whose absolute value is less than one we have
\[\frac{1}{1-x}=\sum_{r=0}^{\infty}x^r=\frac{d}{dx}\sum_{r=0}^{\infty}\frac{x^{r+1}}{r+1}\]
from which it follows that
\[1-x=e^{-\sum\limits_{r=0}^{\infty}\left(\frac{x^{r+1}}{r+1}\right)}.\]
Now put
\[\begin{array}{l} E(x, 0)=1-x, \\ E(x, 1)=(1-x)e^{x}, \\ E(x, 2)=(1-x)e^{x+\frac{1}{2}x^2}, \\[7pt] \hdotsfor{1} \\ E(x, m)=(1-x)e^{\sum\limits_{r=1}^{m}\left(\frac{x^r}{r}\right)}, \end{array}\]
and we have, provided \(|x|<1\),
\[E(x, m)=e^{-\sum\limits_{r=1}^{\infty}\left(\frac{x^{m+r}}{m+r}\right)}.\]
Consider now all the quantities that arise from the formula
\[\frac{1}{r+m_\nu}\left|\frac{x}{a_\nu}\right|^{r+m_\nu}\]
when we put \(r=1, 2, \ldots\infty\) and \(\nu=n, n+1, \ldots\infty\). It is clear that the sum of these quantities has a finite value if we give the variable \(x\) only such values as are smaller in absolute value than each of the quantities
\[a_n, a_{n+1}, \ldots\]
for it is then less than
\[\sum_{\nu=n}^{\infty}\sum_{r=1}^{\infty}\left|\frac{x}{a_\nu}\right|^{r+m_\nu}=\sum_{\nu=n}^{\infty}\frac{1}{1-\left|\frac{x}{a_\nu}\right|}\cdot\left|\frac{x}{a_\nu}\right|^{m_\nu+1}\]
\NFolio{WE86}{19}and thus, if we denote by \(k\) the least of the values
\[1-\left|\frac{x}{a_n}\right|, \quad 1-\left|\frac{x}{a_{n+1}}\right|, \ldots,\]
less than the product of \(\left|\frac{x}{k}\right|\) and the sum
\[\sum_{\nu=n}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|\]
which by assumption has a finite value. It follows that for the indicated values of \(x\) the double sum
\[\sum_{\nu=n}^{\infty}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu}\]
not only converges unconditionally but can also be turned into a power series
\[\mathfrak{P}(x, n)\]
by combining all the terms that contain the same power of \(x\) into a single term.

If now we first take \(x\) smaller in absolute value than each of the quantities \(a_1\), \(a_2\), \(\ldots\), all the series
\[\mathfrak{P}(x, 1), \mathfrak{P}(x, 2), \ldots\]
converge, and we have
\[\mathfrak{P}(x, 1)-\mathfrak{P}(x, n+1)=\sum_{\nu=1}^{n}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu}\]
from which we get
\[e^{-\mathfrak{P}(x, 1)}=\prod_{\nu=1}^{n}E\left(\frac{x}{a_\nu}, m_\nu\right)\cdot e^{-\mathfrak{P}(x, n+1)}.\]

But we can expand each of the functions
\[E\left(\frac{x}{a_\nu}, m_\nu\right)\]
\NFolio{WE86}{20}in a series of the form
\[1+A_1^{(\nu)}x+A_2^{(\nu)}x^2+\cdots\]
converging for every finite value of \(x\), and
\[e^{-\mathfrak{P}(x, n+1)}\]
in a series of the same form
\[1+B_1^{(n)}x+B_2^{(n)}x^2+\cdots\]
which certainly converges if \(x\) is smaller in absolute value than each of the quantities \(a_{n+1}\), \(a_{n+2}\), \(\ldots\). Thus if we choose a positive quantity \(g\) arbitrarily, but \(n\) so that
\[|a_\nu|>g\text{ whenever }\nu>n\]
the expansion of the product
\[(1+B_1^{(n)}x+B_2^{(n)}x^2+\cdots)\prod_{\nu=1}^{n}(1+A_1^{(\nu)}x+A_2^{(\nu)}x^2+\cdots)\]
gives a series
\[1+A_1x+A_2x^2+\cdots\]
which certainly converges for those values of \(x\) whose absolute value is no greater than \(g\). But by the preceding equation we have, for sufficiently small values of \(x\),
\[1+A_1x+A_2x^2+\cdots=e^{-\mathfrak{P}(x, 1)}.\]
Hence the coefficients of this series are independent of the arbitrarily chosen quantity \(g\). It follows then from what we have proved \Sp{that the series converges for every finite value of \(x\) and thus represents an entire single-valued function \(G(x)\).}

Now this function vanishes for a particular value \(a\) of \(x\) only if \(a\) occurs in the sequence \(a_1\), \(a_2\), \(\ldots\). This is clear at once from the equation
\[G(x)=\prod_{\nu=1}^{n}E\left(\frac{x}{a_\nu}, m_\nu\right)e^{-\mathfrak{P}(x, n+1)}\]
\NFolio{WE86}{21}if we take \(n\) so large that \(a\) lies within the disc of convergence of the series
\[\mathfrak{P}(x, n+1)\]
and observe that the exponential function vanishes for no finite value of its argument. But we also see that if \(a\) occurs \(\mu\) times in the sequence \(a_1\), \(a_2\), \(\ldots\), we can write
\[G(x)\text{ in the form }(x-a)^{\mu}f(x)\]
where \(f(x)\) has a finite value different from zero for \(x=a\). Thus the given sequence
\[a_1, a_2, a_3, \ldots\]
is the sequence of zeros of the function \(G(x)\), which, by what precedes, we can construct by first putting the sum
\[\sum_{\nu=1}^{\infty}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu}\]
in which the numbers \(m_\nu\) have the meaning given above, in the form \(\mathfrak{P}(x, 1)\), and then expanding
\[e^{-\mathfrak{P}(x, 1)}\]
in powers of \(x\).

If we further multiply \(G(x)\) by \(x^{\lambda}\), where \(\lambda\) denotes a positive integer, we get a function whose sequence of zeros contains, besides the quantities \(a_1\), \(a_2\), \(a_3\), \(\ldots\), another \(\lambda\) terms equal to zero.

Thus we can always form an entire single-valued function \(G(x)\) with prescribed zeros
\[a_1, a_2, a_3, \ldots\]
provided only that the necessary condition
\[\operatorname*{Lim.}_{n=\infty}|a_n|=\infty\]
is fulfilled.

\NFolio{WE86}{22}But there is more than \Sp{one} such function. There are \Sp{infinitely many}.

For if we put
\[G_1(x)=G(x)e^{\overline{G}(x)}\]
the function \(G_1(x)\) clearly has the same zeros as \(G(x)\), however we choose the function \(\overline{G}(x)\). Conversely, if two functions \(G(x)\), \(G_1(x)\) have the same zeros, their quotient
\[\frac{G_1(x)}{G(x)}\]
which we may denote by \(G_2(x)\), is a function that has a finite value different from zero for every finite value of \(x\). We can therefore expand
\[\frac{1}{G_2(x)}\frac{dG_2(x)}{dx}\]
in an everywhere convergent series
\[C_1+C_2x+C_3x^2+\cdots\]
and if we put
\[\overline{G}(x)=C_0+C_1x+\frac{1}{2}C_2x^2+\frac{1}{3}C_3x^3+\cdots\]
and choose the constant \(C_0\) so that
\[G_2(0)=e^{C_0},\]
we get
\[\begin{aligned} \frac{1}{G_2(x)}\frac{dG_2(x)}{dx}&=\frac{d\overline{G}(x)}{dx}, \\ G_2(x)&=e^{\overline{G}(x)}. \end{aligned}\]
Thus the formula
\[G(x)e^{\overline{G}(x)}\]
gives \Sp{all} the entire single-valued functions of \(x\) that have the same zeros as \(G(x)\).

\NFolio{WE86}{23}Now let \(G(x)\) denote any \Sp{given} entire function of \(x\). Three cases can arise.

1) It has \Sp{no} zeros --- then it is a function like the one just denoted by \(G_2(x)\) and can be expressed in the form
\[e^{\overline{G}(x)}.\]

2) It has a \Sp{finite} number of zeros --- then we can represent it in the form
\[G_0(x)e^{\overline{G}(x)}\]
where \(G_0(x)\) denotes a polynomial.

3) It has \Sp{infinitely many} zeros --- in this case we can put it in the form
\[x^{\lambda}G_0(x)e^{\overline{G}(x)}\]
where \(\lambda\) is zero or a positive integer, while \(G_0(x)\) is to be built up in the way described out of the zeros \((a_1,\penalty300  a_2,\penalty300  a_3,\penalty300  \ldots)\) of the function that are different from zero, a sequence of integers \((m_1,\penalty300  m_2,\penalty300  m_3,\penalty300  \ldots)\) and the variable \(x\).

By what precedes we can now give this function \(G_0(x)\), for a particular value of \(x\), the form
\[\prod_{\nu=1}^{n}E\left(\frac{x}{a_\nu}, m_\nu\right)e^{-\mathfrak{P}(x, n+1)}\]
if we take \(n\) so large that \(x\) is smaller in absolute value than each of the quantities \(a_{n+1}\), \(a_{n+2}\), \(\ldots\). But from the expression found above for the bound below which the absolute value of
\[\mathfrak{P}(x, n)\]
always lies we get
\[\operatorname*{Lim.}_{n=\infty}\mathfrak{P}(x, n+1)=0\]
since we have
\[\operatorname*{Lim.}_{n=\infty}\sum_{\nu=n}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|=0\]
\NFolio{WE86}{24}if, as we have assumed, the numbers \(m_\nu\) are so chosen that
\[\sum_{\nu=1}^{\infty}\left|\frac{1}{a_\nu}\left(\frac{x}{a_\nu}\right)^{m_\nu}\right|\]
has a finite value. Consequently we have --- for every value of \(x\) ---
\[G_0(x)=\prod_{\nu=1}^{\infty}E\left(\frac{x}{a_\nu}, m_\nu\right).\]
Further, we can in many ways give the function \(\overline{G}(x)\) the form
\[\overline{G}(0)+\sum_{\nu=1}^{\infty}\overline{g}_\nu(x)\]
in such a way that the \(\overline{g}_\nu(x)\) are all polynomials vanishing for \(x=0\). If we then put
\[g_\nu(x)=\overline{g}_\nu(x)+\sum_{r=1}^{m_\nu}\frac{1}{r}\left(\frac{x}{a_\nu}\right)^{r}\]
we find
\[G(x)=C\cdot x^{\lambda}\prod_{\nu=1}^{\infty}\left\{\left(1-\frac{x}{a_\nu}\right)e^{g_\nu(x)}\right\}\]
where \(C\) denotes a constant. Now in case (1) we also have
\[G(x)=C\prod_{\nu=1}^{\infty}e^{\overline{g}_\nu(x)}\]
and in case (2), if \(a_1\), \(a_2\), \(\ldots\) \(a_m\) are the zeros of the function \(G_0(x)\) different from zero,
\[G(x)=Cx^{\lambda}\prod_{\nu=1}^{m}\left\{\left(1-\frac{x}{a_\nu}\right)e^{\overline{g}_\nu(x)}\right\}\cdot\prod_{\nu=m+1}^{\infty}e^{\overline{g}_\nu(x)}.\]
We have thus established the following theorem.

\Sp{Every entire single-valued function of \(x\) can be represented as a product whose factors are all primary functions of the form}
\[(kx+l)e^{g(x)}\]
\NFolio{WE86}{25}\Sp{where \(g(x)\) is a polynomial vanishing for \(x=0\) and \(k\), \(l\) denote constants.} (Here we must bear in mind that \(g(x)\), and likewise one of the quantities \(k\), \(l\), may also have the value zero, so that a constant too is to count as a primary function.)

\noindent I have still the following remarks to add.

The product that represents \(G(x)\) converges --- if it consists of infinitely many factors --- \Sp{unconditionally}, and at the same time \Sp{uniformly} for all values of \(x\) whose absolute value does not exceed an arbitrarily chosen bound, provided we carry out the indicated decomposition of the function \(\overline{G}(x)\) in such a way that the series
\[\sum_{\nu=1}^{\infty}\overline{g}_\nu(x)\]
converges unconditionally and, for the values of \(x\) in question, uniformly. This is always possible. For on this assumption we need only show that the product
\[\prod_{\nu=1}^{\infty}E\left(\frac{x}{a_\nu}, m_\nu\right)\]
has the property indicated, and this will be the case if the following condition is fulfilled. Having chosen two positive quantities \(\xi\), \(\delta\), the first of which may be as large and the other as small as we please, we must be able to determine a number \(n\) such that the product of any number of the functions
\[E\left(\frac{x}{a_\nu}, m_\nu\right)\]
with \(\nu>n\) differs from unity by a quantity whose absolute value is less than \(\delta\) for every value of \(x\) whose absolute value is less than \(\xi\). And this is indeed possible. For if we take \(n\) so large that \(|a_\nu|>\xi\) as soon as \(\nu>n\), we have, for every value of \(\nu\) greater than \(n\) and every value of \(x\) whose absolute value is no greater than \(\xi\),
\[E\left(\frac{x}{a_\nu}, m_\nu\right)=e^{-\sum\limits_{r=1}^{\infty}\frac{1}{r+m_\nu}\left(\frac{x}{a_\nu}\right)^{r+m_\nu}}\]
\NFolio{WE86}{26}and hence, if we choose any number of these functions \(E\left(\frac{x}{a_\nu}, m_\nu\right)\) and put their product equal to
\[e^{-f(x)}\]
the quantity \(|f(x)|\) is always less than
\[\sum_{\nu=n+1}^{\infty}\sum_{r=1}^{\infty}\frac{1}{r+m_\nu}\left|\frac{\xi}{a_\nu}\right|^{r+m_\nu}\]
a quantity which we have shown to become infinitely small for an infinitely large value of \(n\). Our assertion follows at once.

We must further observe that the exponential quantities that occur in the primary factors of the function \(G(x)\) are not completely determined. For if we choose a sequence of polynomials \(g_\nu'(x)\) such that for every value of \(x\)
\[\sum_{\nu=1}^{\infty}g_\nu'(x)=0\]
--- which can be done in infinitely many ways --- the value of the expression for \(G(x)\) does not change when in each of its factors we substitute
\[g_\nu(x)+g_\nu'(x)\text{ for }g_\nu(x).\]
Conversely, it is clear that in this way we get all possible representations of \(G(x)\) in the form of a product of primary functions.

Finally, let me remark that in the case, which occurs frequently, where for some particular positive integer \(\mu\)
\[\sum_{\nu=1}^{\infty}\left|\frac{1}{a_\nu}\right|^{\mu}\]
has a finite value, we can take the numbers \(m_1\), \(m_2\), \(\ldots\) that occur in the functions \(E\left(\frac{x}{a_\nu}, m_\nu\right)\) all equal to \((\mu-1)\).\Fn{I gave a full account of the theorems contained in this section and the next in my university lectures as early as the fall of 1874.}

\NFolio{WE86}{27}\Head{\SecKey{B1-s3}\HeadMark{B1-h336}{3. Single-Valued Functions of x with One Essential Singular Point}3. Single-Valued Functions of \(x\) with One Essential Singular Point.}
Let \(f(x)\) be a single-valued function of \(x\) with the \Sp{one} essential singular point \(\infty\). If besides this it has any number (even an infinite number) of non-essential singular points, we can construct a function \(G_2(x)\) whose sequence of zeros is identical with the sequence of zeros of the function
\[\frac{1}{f(x)}.\]
Then \(G_2(x)\cdot f(x)\) is also an entire function of \(x\), and if we denote it by \(G_1(x)\) we have
\[f(x)=\frac{G_1(x)}{G_2(x)}.\]
At the same time the functions \(G_1(x)\), \(G_2(x)\) are such that they do not both vanish for the same value of \(x\). And conversely, if we take any two entire functions with this property, and at least one of them is transcendental, the quotient
\[\frac{G_1(x)}{G_2(x)}\]
represents a single-valued function of \(x\) with the one essential singular point \(\infty\).

Further, if \(f(x)\) is a single-valued function with \Sp{one} singular point \(c\) (essential or non-essential), then on putting
\[x'=\frac{1}{x-c}\]
we turn \(f(x)\) into a function of \(x'\) with the one singular point \(\infty\), from which it follows that
\[f(x)=G\left(\frac{1}{x-c}\right).\]
\NFolio{WE86}{28}Here \(G\) is a transcendental or a rational function according as the singular point \(c\) is essential or non-essential.

Similarly the general expression for a single-valued function of \(x\) which, besides one essential singular point \(c\), has any number of non-essential ones is the quotient
\[\frac{G_1\left(\frac{1}{x-c}\right)}{G_2\left(\frac{1}{x-c}\right)}\]
where the functions \(G_1\), \(G_2\) do not both vanish for one and the same value of \(x\) and at least one of them is transcendental.

\Head{\SecKey{B1-s4}\HeadMark{B1-h340}{4. A Lemma}4. A Lemma.}
If \(F(y)\) is a single-valued function with the \Sp{one} essential singular point \(\infty\), and \(\varphi(x)\) a \Sp{rational} function of degree \(n\) that becomes equal to \(\infty\) at \(n\) distinct points \((c_1, \ldots c_n)\), then on putting \(y=\varphi(x)\) we transform \(F(y)\) into a single-valued function of \(x\) with the \(n\) essential singular points \((c_1, \ldots c_n)\). It is easy to see, however, that in this way we get only special functions of this kind. But we can indeed, as stated in \Go{en-B1-s1}{§ 1} and as we will now prove, represent every single-valued function \(f(x)\) whose essential singular points are \((c_1, \ldots c_n)\) in the form
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))\cdot \left(\frac{1}{x-c}\right)^{\nu}\]
where \(c\) stands for any one of the quantities \(c_1\), \(\ldots\) \(c_n\).

I will first assume that one of the essential singular points of \(f(x)\), say \(c_1\), has the value \(\infty\), so that
\[\varphi(x)=k_0+k_1x+\frac{k_2}{x-c_2}+\cdots+\frac{k_n}{x-c_n}\]
where none of the constants \(k_1\), \(\ldots\) \(k_n\) has the value zero. If we now assume the equation
\[\varphi(x)=y\]
\NFolio{WE86}{29}between \(x\) and another variable \(y\), then to each finite value of \(y\) there correspond in general \(n\) values of \(x\), likewise finite and at the same time distinct from \(c_2\), \(\ldots\) \(c_n\). Let us denote them by \(x_1\), \(\ldots\) \(x_n\). If for the present we leave out of account the special values of \(y\), only finitely many in number, for which some of the quantities \(x_1\), \(\ldots\) \(x_n\) are equal, we can determine \(n\) quantities \(F_0\), \(F_1\), \(\ldots\) \(F_{n-1}\) depending on \(y\) so that
\[\sum_{\nu=0}^{n-1}F_\nu x^{\nu}=f(x)\text{ holds for }x=x_1, \ldots x_n.\]
If we put
\[\Pi(x)=(x-x_1)\ldots(x-x_n), \quad \Pi'(x)=\frac{d\Pi(x)}{dx}\]
we have
\[\sum_{\nu=0}^{n-1}F_\nu x^{\nu}=\sum_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\frac{\Pi(x)}{x-x_\nu}\]
from this we get --- if we put
\[\Pi(x)=x^{n}+X_1x^{n-1}+X_2x^{n-2}+\cdots+X_n\]
so that
\[\frac{\Pi(x)}{x-x_\nu}=x^{n-1}+(x_\nu+X_1)x^{n-2}+(x_\nu^{2}+X_1x_\nu+X_2)x^{n-3}+\cdots+(x_\nu^{n-1}+X_1x_\nu^{n-2}+\cdots+X_{n-1})\]
--- the following formulas.
\[\begin{array}{lllll} F_{n-1} & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}, & & & \\[9pt] F_{n-2} & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\cdot X_1 & +\sum\limits_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}, & & \\[9pt] F_{n-3} & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\cdot X_2 & +\sum\limits_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}\cdot X_1 & +\sum\limits_{\nu=1}^{n}\frac{x_\nu^{2}f(x_\nu)}{\Pi'(x_\nu)}, & \\[9pt] \hdotsfor{5} \\ F_0 & =\sum\limits_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}\cdot X_{n-1} & +\sum\limits_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}\cdot X_{n-2} & +\cdots & +\sum\limits_{\nu=1}^{n}\frac{x_\nu^{n-1}f(x_\nu)}{\Pi'(x_\nu)}. \end{array}\]
\NFolio{WE86}{30}We must now show that these expressions \(F_0\), \(F_1\), \(\ldots\) \(F_{n-1}\) are single-valued functions of \(y\) with the \Sp{one} essential singular point \(\infty\).

If we put
\[(x-c_2)\ldots(x-c_n)=\psi(x)\]
we have
\[\psi(x)(\varphi(x)-y)=k_1\Pi(x)\]
and so \(X_1\), \(\ldots\) \(X_{n-1}\) are all linear polynomials in \(y\). Further, the expressions
\[\sum_{\nu=1}^{n}\frac{f(x_\nu)}{\Pi'(x_\nu)}, \quad \sum_{\nu=1}^{n}\frac{x_\nu f(x_\nu)}{\Pi'(x_\nu)}, \quad \ldots \sum_{\nu=1}^{n}\frac{x_\nu^{n-1}f(x_\nu)}{\Pi'(x_\nu)},\]
in which the quantities \(x_1\), \(\ldots\) \(x_n\) occur symmetrically, just as they do in \(X_1\), \(\ldots\) \(X_n\), likewise have uniquely determined values for every value of \(y\) apart from those we have excluded for the present. But this does not suffice to prove that they --- and with them \(F_0\), \(\ldots\) \(F_{n-1}\) --- are functions of \(y\) of the kind indicated. We must also show that when we take \(y\) in the neighborhood of any given finite value \(b\), we can represent them, either directly or at any rate after multiplying them by a certain positive integral power of \((y-b)\), in the form
\[\mathfrak{P}(y-b).\]

Suppose first that we take \(b\) so that no two roots of the equation \(\varphi(x)=b\) are equal, and let us denote the roots by \(a_1\), \(\ldots\) \(a_n\). Then
\[\varphi'(a_\nu) \quad (\nu=1, \ldots n)\]
is different from zero, and so the equation
\[\varphi(x)=y\]
which, if we take \(x\) in the neighborhood of \(a_\nu\), we can put in the form
\[\varphi'(a_\nu)\cdot (x-a_\nu)+\frac{1}{2}\varphi''(a_\nu)\cdot (x-a_\nu)^{2}+\cdots=y-b,\]
\NFolio{WE86}{31}has, for sufficiently small values of \((y-b)\), a root that we can represent in the form
\[a_\nu+(y-b)\mathfrak{P}_\nu(y-b).\]
Denote this root by \(x_\nu\). Then, since \(\Pi'(a_\nu)\) is different from zero and \(a_\nu\) is not one of the essential singular points of the function \(f(x)\), we have for \(\lambda=1, \ldots n\),
\[\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=(x_\nu-a_\nu)^{-m_\nu}\overline{\mathfrak{P}}_\nu(x_\nu-a_\nu)\]
where \(m_\nu\) is zero or a positive integer, depending on whether \(f(x)\) behaves regularly in the neighborhood of \(a_\nu\) or not. Thus if \(m\) is the greatest of the numbers \(m_1\), \(\ldots\) \(m_n\), we have
\[(y-b)^{m}\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\mathfrak{P}^{(\lambda)}(y-b).\]
But if \(b\) has a value for which the equation
\[\varphi(x)=b\]
has fewer than \(n\) distinct roots, let \(a\) be one of them and \(\mu\) the order of the lowest derivative of \(\varphi(x)\) that does not vanish for \(x=a\). Then, if we take \(x\) in the neighborhood of \(a\), we can put the equation
\[\varphi(x)=y\]
in the form
\[\frac{1}{\mu!}\varphi^{(\mu)}(a)\cdot (x-a)^{\mu}+\frac{1}{(\mu+1)!}\varphi^{(\mu+1)}(a)\cdot (x-a)^{\mu+1}+\cdots=y-b\]
and if we put
\[\left[\frac{\mu!(y-b)}{\varphi^{(\mu)}(a)}\right]^{\frac{1}{\mu}}=\eta\]
there is a series of the form
\[a+\eta\mathfrak{P}(\eta)\]
\NFolio{WE86}{32}which, substituted for \(x\), satisfies the equation
\[\varphi(x)=y\]
for sufficiently small values of \((y-b)\). Here we must bear in mind that \(\mathfrak{P}(\eta)\) does not vanish for \(\eta=0\). Thus if we fix one of the \(\mu\) values of \(\eta\) and put
\[\begin{gathered} \varepsilon=e^{\frac{2\pi i}{\mu}}, \\ x_1=a+\eta\mathfrak{P}(\eta), x_2=a+\varepsilon\eta\mathfrak{P}(\varepsilon\eta), \ldots x_\mu=a+\varepsilon^{\mu-1}\eta\mathfrak{P}(\varepsilon^{\mu-1}\eta), \end{gathered}\]
then \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) are the \(\mu\) roots of the equation that take the value \(a\) for \(y=b\). Now the lowest derivative of \(\Pi(x)\) that does not vanish for \(y=b\), \(x=a\) is of order \(\mu\). Hence we have for \(\nu=1, \ldots\mu\)
\[\Pi'(x_\nu)=nx_\nu^{n-1}+(n-1)X_1x_\nu^{n-2}+\cdots+X_{n-1}=(\varepsilon^{\nu-1}\eta)^{\mu-1}\overline{\mathfrak{P}}(\varepsilon^{\nu-1}\eta)\]
where \(\overline{\mathfrak{P}}(\varepsilon^{\nu-1}\eta)\) does not vanish for \(\eta=0\), and if, for values of \(x\) in the neighborhood of the point \(a\), we have
\[f(x)=(x-a)^{-m}[A_0+A_1(x-a)+\cdots]\]
then
\[\sum_{\nu=1}^{\mu}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\eta^{-m\mu-\mu}\cdot\sum_{\nu=1}^{\mu}\varepsilon^{\nu-1}\eta\mathfrak{P}^{(\lambda)}(\varepsilon^{\nu-1}\eta).\]
Now since
\[\sum_{\nu=1}^{\mu}\varepsilon^{(\nu-1)\rho}\]
differs from zero only for integral values of \(\rho\) divisible by \(\mu\), all powers of \(\eta\) whose exponents are not multiples of \(\mu\) must drop out of the series on the right of this equation, and so
\[\sum_{\nu=1}^{\mu}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=(y-b)^{-m}\mathfrak{P}^{(\lambda)}(y-b).\]
Thus if the equation
\[\varphi(x)=b\]
\NFolio{WE86}{33}has \(r\) distinct roots \(a_1\), \(\ldots\) \(a_r\), and \(\mu_\varkappa\), \(m_\varkappa\) have the same meaning for \(a_\varkappa\) as \(\mu\), \(m\) had above for \(a\), we find for sufficiently small values of \((y-b)\)
\[\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\sum_{\varkappa=1}^{r}(y-b)^{-m_\varkappa}\mathfrak{P}_\varkappa^{(\lambda)}(y-b)\]
and hence, if \(m\) now denotes the greatest of the numbers \(m_\varkappa\), just as in the case where no two roots of the equation \(\varphi(x)=b\) are equal,
\[(y-b)^{m}\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\mathfrak{P}^{(\lambda)}(y-b).\]
This proves that the expressions
\[\sum_{\nu=1}^{n}\frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)} \quad (\lambda=1, \ldots n)\]
and therefore also the quantities \(F_0\), \(\ldots\) \(F_{n-1}\), which we may now denote by
\[F_0(y), \ldots F_{n-1}(y),\]
are single-valued functions of the variable \(y\) with the one essential singular point \(\infty\). It follows at the same time that if the function \(f(x)\) has no non-essential singular points --- so that the number \(m\) is always zero --- \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) are all \Sp{entire} functions of \(y\).

By the definition of these functions \(F_\nu(y)\), we now have
\[\sum_{\nu=0}^{n-1}x^{\nu}F_\nu(y)=f(x)\]
whenever, for any finite value of \(y\), the quantity \(x\) satisfies the equation \(\varphi(x)=y\). Thus if \(x'\) stands for any finite value distinct from \(c_2\), \(\ldots\) \(c_n\) and we put \(y=\varphi(x')\), we may take \(x=x'\), and then we have
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x'))x'^{\nu}=f(x')\]
\NFolio{WE86}{34}that is, for every value of \(x\) outside the sequence \((\infty, c_2, \ldots c_n)\) we have the equation
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))x^{\nu}=f(x).\]

We assumed \(c_1\) equal to \(\infty\) because then the values of the quantities \(x_1\), \(\ldots\) \(x_n\) corresponding to a finite value of \(y\) are always finite, so that in proving the preceding theorem we need not examine separately how the functions \(F_\nu(y)\) behave in the neighborhood of the point \(\infty\). But if \(c_1\), \(\ldots\) \(c_n\) are all finite quantities, put
\[x=c_1+\frac{1}{z}\]
and denote by \(\overline{\varphi}(z)\), \(\overline{f}(z)\) the functions into which this transforms \(\varphi(x)\), \(f(x)\). Then we have
\[\overline{\varphi}(z)=k_0'+k_1'z+\frac{k_2'}{z-c_2'}+\cdots+\frac{k_n'}{z-c_n'}\]
where the \((k', c')\) again stand for constants, and \((\infty, c_2', \ldots c_n')\) are the essential singular points of the function \(\overline{f}(z)\). Thus if we now determine the functions \(F_0(y)\), \(\ldots\) \(F_{n-1}(y)\) for the function \(\overline{f}(z)\) just as we did above for \(f(x)\), we have
\[\sum_{\nu=0}^{n-1}F_\nu(\overline{\varphi}(z))z^{\nu}=\overline{f}(z)\]
or
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))\cdot \left(\frac{1}{x-c_1}\right)^{\nu}=f(x).\]

We can therefore always represent the function \(f(x)\) in this form, which passes into the one given earlier when we put \(c_1=\infty\), if \(\varphi(x)\) is any rational function of degree \(n\) that becomes infinite at each of the \(n\) essential singular points of the function we are representing.\Fn{It is easy to give similar expressions for \(f(x)\) in which the quantities \(c_1\), \(\ldots\) \(c_n\) occur symmetrically. But the one just given suffices for the purpose I have immediately in view.}

\NFolio{WE86}{35}\Head{\SecKey{B1-s5}\HeadMark{B1-h348}{5. Single-Valued Functions of x with a Finite Number of Singular Points (Essential or Non-Essential)}5. Single-Valued Functions of \(x\) with a Finite Number of Singular Points (Essential or Non-Essential).}
As is well known, a \Sp{rational} function \(f(x)\) with the (non-essential) singular points \(c_1\), \(\ldots\) \(c_n\) can be represented in the form
\[\sum_{\nu=1}^{n}G_\nu\left(\frac{1}{x-c_\nu}\right)\]
where \(G_1\), \(\ldots\) \(G_n\) are polynomials.

We will now show that we can express \Sp{every single-valued} function \(f(x)\) with a \Sp{finite} number of singular points (essential or non-essential) \((c_1, \ldots c_n)\) in the same form, and in such a way that among the functions
\[G_\nu\left(\frac{1}{x-c_\nu}\right)\]
there are as many transcendental ones as \(f(x)\) has essential singular points.

Suppose first that \(f(x)\) has only essential singular points. Then if we represent \(f(x)\), as explained in the preceding section, in the form
\[\sum_{\nu=0}^{n-1}F_\nu(\varphi(x))\cdot \left(\frac{1}{x-c_1}\right)^{\nu},\]
the functions \(F_\nu(y)\) are, as we have proved, all entire functions of \(y\), so that we have
\[F_\nu(\varphi(x))=\sum_{\lambda=0}^{\infty}(F_{\nu, \lambda}\cdot \varphi^{\lambda}(x))\]
where the \(F_{\nu, \lambda}\) are quantities independent of \(x\).

\NFolio{WE86}{36}Now for all values of \(x\) for which the absolute value of \((x-c_1)\) stays below a certain bound we have
\[\begin{aligned} \varphi(x)&=\frac{1}{x-c_1}\mathfrak{P}(x-c_1), \\ F_\nu(\varphi(x))&=\sum_{\lambda=0}^{\infty}(F_{\nu, \lambda}\cdot (x-c_1)^{-\lambda}\mathfrak{P}^{\lambda}(x-c_1)); \end{aligned}\]
and thus, if we put
\[\mathfrak{P}^{\lambda}(x-c_1)=\sum_{\mu=0}^{\infty}A_{\lambda, \mu}(x-c_1)^{\mu},\]
we have
\[F_\nu(\varphi(x))=\sum_{\lambda=0}^{\infty}\left\{\sum_{\mu=0}^{\infty}F_{\nu, \lambda}\cdot A_{\lambda, \mu}(x-c_1)^{-\lambda+\mu}\right\}.\]

But the double sum on the right of this equation has the property that it still converges if we replace each of its terms by its absolute value. For if the series \(\mathfrak{P}(x-c_1)\) converges when the absolute value of \((x-c_1)\) is less than \(\rho\), we can choose a positive quantity \(g\) so that the absolute value of each coefficient of \(\mathfrak{P}(x-c_1)\) is less than the corresponding coefficient in the expansion of the function
\[\frac{g}{1-\frac{x-c_1}{\rho}}\]
and then, if we put \(|x-c_1|=\xi\) and assume \(\xi<\rho\), we have
\[\sum_{\mu=0}^{\infty}\left|A_{\lambda, \mu}(x-c_1)^{-\lambda+\mu}\right|<g^{\lambda}\xi^{-\lambda}\left(1-\frac{\xi}{\rho}\right)^{-\lambda}\]
and so
\[\sum_{\lambda=0}^{\infty}\sum_{\mu=0}^{\infty}\left|(F_{\nu, \lambda}\cdot A_{\lambda, \mu}(x-c_1)^{-\lambda+\mu})\right|<\sum_{\lambda=0}^{\infty}\left(|F_{\nu, \lambda}|.g^{\lambda}\xi^{-\lambda}\left(1-\frac{\xi}{\rho}\right)^{-\lambda}\right)\]
\NFolio{WE86}{37}from which our assertion follows at once, since for every finite value of \(y\) the sum
\[\sum_{\lambda=0}^{\infty}\left(|F_{\nu,\lambda}|.y^{\lambda}\right)\]
likewise has a finite value.

Thus the double sum by which we have expressed \(F_{\nu}(\varphi(x))\) converges unconditionally, and we may therefore combine into one term all the terms that contain the same power of \((x-c_1)\). Doing this in the expressions for all the functions
\[F_{\nu}(\varphi(x))\]
we find
\[f(x)=\sum_{\varkappa=1}^{\infty}C_{\varkappa}^{(1)}\left(\frac{1}{x-c_1}\right)^{\varkappa}+\mathfrak{P}^{(1)}(x-c_1)\]
for all values of \(x\) for which the absolute value of \((x-c_1)\) is less than \(\rho\).

It follows that the series
\[\sum_{\varkappa=1}^{\infty}C_{\varkappa}^{(1)}\left(\frac{1}{x-c_1}\right)^{\varkappa}\]
converges for arbitrarily large values of \(\frac{1}{x-c_1}\) and so is an \Sp{entire} function of this quantity. Let us denote it by \(G_1\left(\frac{1}{x-c_1}\right)\).

\Sp{We then have}
\[f(x)-G_1\left(\frac{1}{x-c_1}\right)=\mathfrak{P}^{(1)}(x-c_1)\]
that is, \Sp{the difference}
\[f(x)-G_1\left(\frac{1}{x-c_1}\right)\]
\Sp{behaves regularly in the neighborhood of the point \(c_1\).}

\NFolio{WE86}{38}Now let \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) stand for the function that plays the same part for the singular point \(c_{\nu}\) as \(G_1\left(\frac{1}{x-c_1}\right)\) does for the point \(c_1\). Then
\[f(x)-\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
is a single-valued function of \(x\) that behaves regularly in the neighborhood of any point we please. For the function \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) behaves regularly in the neighborhood of every point distinct from \(c_{\nu}\), so that the only singular points the former function could have are \(c_1,\ldots c_n\), and we have just proved that it does not have these either. It follows, as we have already shown in \Go{en-B1-s1}{§ 1}, that it has a constant value, which we may denote by \(C\).

\Sp{Thus we have}
\[f(x)=C+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
\Sp{or again, if we add to the functions \(G_1,\ldots G_n\) constant terms whose sum is equal to \(C\),}
\[f(x)=\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right).\]

Next, suppose that \(f(x)\) has the \(m\) essential singular points \((c_1,\ldots c_m)\) and the \((n-m)\) non-essential ones \((c_{m+1},\ldots c_n)\). Then if \(\nu\) is one of the numbers \((m+1)\ldots n\) and we take \(x\) in the neighborhood of \(c_{\nu}\), we can represent
\[f(x)\text{ in the form }(x-c_{\nu})^{-m_{\nu}}\cdot \left\{C_0^{(\nu)}+C_1^{(\nu)}(x-c_{\nu})+\cdots\right\}.\]
Thus if we put
\[\sum_{\varkappa=0}^{m_{\nu}-1}C_{\varkappa}^{(\nu)}(x-c_{\nu})^{-m_{\nu}+\varkappa}=G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
\[f(x)-\sum_{\nu=m+1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=f_1(x)\]
\NFolio{WE86}{39}then \(f_1(x)\) is a single-valued function with \(m\) essential singular points \((c_1,\ldots c_m)\) but no non-essential ones, and so, by what precedes, we can represent it in the form
\[\sum_{\nu=1}^{m}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right).\]

\Sp{Thus in this case too we have}
\[f(x)=\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
\Sp{with this difference, that now only \(m\) of the functions \(G_{\nu}\) are transcendental.}

This completes the proof of the theorem stated in \Go{en-B1-s1}{§ 1} under \Go{en-B1-i285}{(B, 1)}.\Fn{It hardly needs saying that if we assumed a few theorems beyond the first elements of the theory of functions, we could have derived the expression just found for \(f(x)\) by a shorter route, without the lemma proved in the preceding section. But even apart from the use we have made of it, this lemma gives a general expression for the functions under study, remarkable in its own right, which I was unwilling to pass over.}

\Head{\SecKey{B1-s6}\HeadMark{B1-h362}{6. Single-Valued Functions of x That Have n Essential Singular Points but at Every Other Point Have a Finite Value Different from Zero}6. Single-Valued Functions of \(x\) That Have \(n\) Essential Singular Points but at Every Other Point Have a Finite Value Different from Zero.}
If \(f(x)\) is a function of this kind, then for \(x\) in the neighborhood of any nonsingular point \(a\) we have
\[f(x)=A_0+A_1(x-a)+A_2(x-a)^2+\cdots\]
where \(A_0\) is different from zero. It follows that if \(a\) is not \(\infty\) we have
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\mathfrak{P}(x-a)\]
\NFolio{WE86}{40}whereas if, in the case where the singular points \((c_1,\ldots c_n)\) of \(f(x)\) all lie in the finite part of the plane, we take \(a=\infty\) and must therefore put \(x-a=\frac{1}{x}\), we have
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\frac{1}{x^2}\mathfrak{P}\left(\frac{1}{x}\right).\]
Thus the function
\[\frac{1}{f(x)}\frac{df(x)}{dx}\]
has only the \(n\) singular points \(c_1,\ldots c_n\) and so, as we showed in the preceding section, can be represented in the form
\[C+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
in such a way that none of the functions \(G_{\nu}\) contains a constant term.

If \(c_{\nu}\) is not \(\infty\) and \(k_{\nu}\) is the coefficient of \(\frac{1}{x-c_{\nu}}\) in \(G_{\nu}\), we can put
\[G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\text{ in the form }\frac{k_{\nu}}{x-c_{\nu}}+\frac{d}{dx}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
where \(\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) too is an entire function of \(\frac{1}{x-c_{\nu}}\) without a constant term. Further, in the case where the \(c_{\nu}\) all have finite values, if \(x\) is greater in absolute value than each of these values, we have
\[C+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=C+\frac{1}{x}\sum_{\nu=1}^{n}k_{\nu}+\frac{1}{x^2}\mathfrak{P}\left(\frac{1}{x}\right)\]
so we must have
\[C=0,\quad \sum_{\nu=1}^{n}k_{\nu}=0\]
and we have
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\frac{d}{dx}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)+\sum_{\nu=1}^{n}\frac{k_{\nu}}{x-c_{\nu}}.\]
\NFolio{WE86}{41}If, on the other hand, one of the quantities \(c_{\nu}\) has the value \(\infty\), let \(c_n\) be that one. Then
\[C+G_n\left(\frac{1}{x-c_n}\right)=C+G_n(x)=\frac{d}{dx}\overline{G}_n(x)\]
where we may take \(\overline{G}_n(0)=0\). Thus in this case we have
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\frac{d}{dx}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)+\sum_{\nu=1}^{n-1}\frac{k_{\nu}}{x-c_{\nu}}.\]
Our first task now is to show that in both cases the \(k_{\nu}\) are all \Sp{integers}.

Put
\[x_{\tau}=c_{\lambda}+\rho e^{\tau i}\]
where \(\rho\) is a constant and \(\tau\) a variable real quantity, and \(\lambda\) stands for one of the numbers \(1,\ldots n\) in the first case and one of the numbers \(1,\ldots(n-1)\) in the second. Then if we take \(\rho\) sufficiently small we can in both cases put the sum of the quantities
\[\frac{k_{\nu}dx_{\tau}}{x_{\tau}-c_{\nu}}\]
in the form
\[k_{\lambda}id\tau+d\mathfrak{P}(x_{\tau}-c_{\lambda})\]
and we have
\[\frac{1}{f(x_{\tau})}\frac{df(x_{\tau})}{d\tau}=\frac{d}{d\tau}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x_{\tau}-c_{\nu}}\right)+\frac{d}{d\tau}\mathfrak{P}(x_{\tau}-c_{\lambda})+k_{\lambda}i.\]
It follows, if we put
\[F(x)=e^{\sum\limits_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)+\mathfrak{P}(x-c_{\lambda})}\]
that
\[f(x_{\tau})=\overline{C}F(x_{\tau})\cdot e^{k_{\lambda}\tau i}\]
where \(\overline{C}\) stands for a quantity independent of \(\tau\).

\NFolio{WE86}{42}If in this equation we increase \(\tau\) by \(2\pi\), \(x_{\tau}\) remains unchanged. We must therefore have
\[e^{2k_{\lambda}\pi i}=1\]
and so \(k_{\lambda}\) must be an \Sp{integer}.

If we now put
\[R^{*}(x)=C_0\prod_{\nu=1}^{n-\varepsilon}(x-c_{\nu})^{k_{\nu}}\]
where \(C_0\) is a constant and we are to take \(\varepsilon=0\) or \(1\) according as \(c_n\) has a finite value or not, we have
\[\frac{1}{R^{*}(x)}\frac{dR^{*}(x)}{dx}=\sum_{\nu=1}^{n-\varepsilon}\frac{k_{\nu}}{x-c_{\nu}}\]
\Sp{and a suitable choice of the constant \(C_0\) gives us}
\[f(x)=R^{*}(x)\cdot \prod_{\nu=1}^{n}e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}.\]
Now in the case where the quantities \(c_{\nu}\) all have finite values we have
\[\sum_{\nu=1}^{n}k_{\nu}=0\]
so that for \(x=\infty\) the function \(R^{*}(x)\) is neither zero nor infinite. It is therefore a rational function of \(x\) that has a finite value different from zero at every point other than the singular points of \(f(x)\). For \(n=1\) it reduces to a constant.

Thus every function \(f(x)\) of the kind described above can be expressed in the form already given in \Go{en-B1-s1}{§ 1}.

Conversely, the preceding formulas always represent a function of this kind if we choose the quantities \(c_1,\ldots c_n\) and the function \(\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) arbitrarily, but take the function \(R^{*}(x)\) so that it has the property indicated.

\NFolio{WE86}{43}There is one more point to make here. Suppose we know that both a single-valued function \(f(x)\) itself and \(\frac{1}{f(x)}\) behave regularly in the neighborhood of every point that does not belong to a given sequence of points \((c_1,\ldots c_n)\), while we know nothing of how the function behaves in the neighborhood of any one of these last points. Then, just as above, we find
\[\frac{1}{f(x)}\frac{df(x)}{dx}=\overline{C}+\sum_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=\sum_{\nu=1}^{n-\varepsilon}\frac{k_{\nu}}{x-c_{\nu}}+\frac{d}{dx}\sum_{\nu=1}^{n}\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
\[f(x)=R^{*}(x)\prod_{\nu=1}^{n}e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)},\text{ where }R^{*}(x)=C\prod_{\nu=1}^{n-\varepsilon}(x-c_{\nu})^{k_{\nu}}\]
with the difference that now some or even all of the functions \(\overline{G}_{\nu}\) may be zero.

\Head{\SecKey{B1-s7}\HeadMark{B1-h371}{7. Single-Valued Functions of x with n Essential and Arbitrarily Many Non-Essential Singular Points}7. Single-Valued Functions of \(x\) with \(n\) Essential and Arbitrarily Many Non-Essential Singular Points.}
With the help of the theorems developed in §§ (\Go{en-B1-s2}{2}--\Go{en-B1-s6}{6}) we arrive at the expressions given in the introduction under \Go{en-B1-i285}{(B, 2)} and \Go{en-B1-i286}{(C, 1 and 2)} for a single-valued function \(f(x)\) with a \Sp{finite} number of \Sp{essential} singular points. I have already explained the main steps of the procedure so fully in \Go{en-B1-s1}{§ 1} that little remains to be added.

If the function we are to represent has \Sp{no} zeros, we must replace all the functions denoted by \(G^{(\nu)}\) in the place cited by the number \(1\).

If it has a \Sp{finite} number of zeros, we may assign them to the essential singular points in any way we please. The \(G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)\) will then be rational functions which, taken together, have the same zeros as \(f(x)\). The simplest course in this case is to choose one of the functions \(G^{(\nu)}\) so that its sequence of zeros agrees with that of \(f(x)\), and then replace the others by the number \(1\).

\NFolio{WE86}{44}Finally, if \(f(x)\) has \Sp{infinitely many} zeros, there is at least \Sp{one} essential singular point --- call it \(c_1\) --- in every neighborhood of which there are infinitely many zeros of \(f(x)\). Now let \(c_{\lambda}\) be any one of the other essential singular points, and let \(C_{\lambda}\) stand for the neighborhood of this point in which
\[\left|x-c_{\lambda}\right|\leqq\rho.\]
We can take \(\rho\) so small that \(C_{\lambda}\) contains only the one essential singular point \(c_{\lambda}\) and contains zeros only if there are zeros in every neighborhood of \(c_{\lambda}\). If we also choose \(\rho\) so that no zeros lie on the boundary of \(C_{\lambda}\), and then take \(C_1\) to be the part of the domain of \(x\) left after we remove \(C_2\), \(C_3\), \(\ldots\), we have divided the whole domain into parts \(C_1\), \(C_2\), \(\ldots\) in such a way that we can form, as described in the place cited, functions
\[G^{(1)}\left(\frac{1}{x-c_1}\right),\quad G^{(2)}\left(\frac{1}{x-c_2}\right),\ldots\]
whose zeros are the zeros of \(f(x)\) in \(C_1\), \(C_2\), \(\ldots\) respectively. If in any one of these parts there are no zeros of \(f(x)\), we must replace the corresponding function \(G^{(\nu)}\) by \(1\). It is clear from this that by proceeding as indicated we get the least number of functions \(G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)\) whose zeros, taken together, are identical with the sequence of zeros of the function \(f(x)\).

Next, if \(f(x)\) has \(n\) singular points (essential or non-essential) \((c_1,\ldots c_n)\), as we assumed in \Go{en-B1-s5}{§ 5}, we must again distinguish three cases.

The singular points may all be essential. Then if we put
\[f(x)=\prod_{\nu=1}^{n}G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)\cdot f_1(x)\]
\(f_1(x)\) is a function of the kind assumed in the preceding section, so that, since each of its essential singular \NFolio{WE86}{45}points occurs in the sequence \(c_1,\ldots c_n\), we can represent it in the form
\[R^{*}(x)\prod_{\nu=1}^{n}e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}\]
--- bearing in mind that, by the remark at the end of the section cited, some or even all of the functions \(\overline{G}_{\nu}\) may be zero. Thus if we put
\[G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}=G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
we find
\[f(x)=\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\cdot R^{*}(x).\]

Next, suppose \(f(x)\) has \(m\) essential singular points \((c_1,\ldots c_m)\) and \((n-m)\) non-essential ones \((c_{m+1},\ldots c_n)\). If \(\nu\) is any one of the numbers \(m+1,\ldots n\), let \(m_{\nu}\) be the least positive integer for which
\[(x-c_{\nu})^{m_{\nu}}f(x)\]
takes a finite value at \(x=c_{\nu}\). If we then put
\[G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)=\left(\frac{1}{x-c_{\nu}}\right)^{m_{\nu}},\quad (\nu=m+1,\ldots n)\]
and
\[f(x)=\overline{f}(x)\cdot \prod_{\nu=m+1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
\(\overline{f}(x)\) is a function with the \(m\) essential singular points \((c_1,\ldots c_m)\) but no non-essential ones, and so we can express it in the form
\[\prod_{\nu=1}^{m}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\cdot R^{*}(x).\]

Finally, suppose \(c_1,\ldots c_n\) are all non-essential singular points of the function and \(m_{\nu}\) has the same meaning as above. Then if \NFolio{WE86}{46}none of the quantities \(c_1,\ldots c_n\) has the value \(\infty\), we have
\[f(x)=\frac{G(x)}{(x-c_1)^{m_1}\ldots(x-c_n)^{m_n}}\]
where \(G(x)\) denotes a polynomial of degree at most \((m_1+\cdots+m_n)\) --- whereas if \(c_n=\infty\), we have
\[f(x)=\frac{G(x)}{(x-c_1)^{m_1}\ldots(x-c_{n-1})^{m_{n-1}}}\]
where the degree of \(G(x)\) exceeds that of the denominator by \(m_n\) units. Thus in both cases we can put \(f(x)\) in the form
\[\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
in such a way that \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\) is a polynomial of degree \(m_{\nu}\) in \(\frac{1}{x-c_{\nu}}\).

Thus we can express every single-valued function of \(x\) with \(n\) singular points in the form
\[\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\cdot R^{*}(x)\]
given in \Go{en-B1-s1}{§ 1} under \Go{en-B1-i285}{(B, 2)}. Here we must bear in mind that \(R^{*}(x)\) --- as stated in the place cited --- becomes zero or infinite only at points that are among the \Sp{essential} singular points of the function we are to represent, and also that none of the functions \(G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\), if formed as described, vanishes at any of the points \(c_1,\ldots c_n\) or reduces to a constant. At the same time it is clear that if we choose the functions \(G_{\nu}\), \(R^{*}\) subject to these conditions but otherwise arbitrarily, the preceding formula in turn always represents a single-valued function of \(x\) with \(n\) singular points.

\NFolio{WE86}{47}Now let \(f(x)\) be any single-valued function with the \(n\) \Sp{essential} singular points \((c_1,\ldots c_n)\). Let
\[G_{n+1}\left(\frac{1}{x-c_1}\right),\ldots G_{2n}\left(\frac{1}{x-c_n}\right)\]
stand for the functions that bear the same relation to the function \(\frac{1}{f(x)}\) as
\[G^{(1)}\left(\frac{1}{x-c_1}\right),\ldots G^{(n)}\left(\frac{1}{x-c_n}\right)\]
do to \(f(x)\)\Fn{Bear in mind that in dividing the domain of \(x\) into \(n\) parts, as we must do to define the functions \(G_{n+\nu}\), we must follow the directions given for the function \(f(x)\), so that these parts need not be the same as those we denoted above by \(C_1\), \(C_2\), \(\ldots\).} --- so that their zeros, taken together, are identical with the sequence of zeros of \(\frac{1}{f(x)}\) --- and put
\[f(x)=\prod_{\nu=1}^{n}\left\{\frac{G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)}{G_{n+\nu}\left(\frac{1}{x-c_{\nu}}\right)}\right\}\cdot f_1(x).\]
Then \(f_1(x)\) is again a function of the same kind as the one we denoted by this symbol above. Thus if we substitute for it the expression given above and denote
\[G^{(\nu)}\left(\frac{1}{x-c_{\nu}}\right)\cdot e^{\overline{G}_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}\text{ by }G_{\nu}\left(\frac{1}{x-c_{\nu}}\right),\]
we get
\[f(x)=\frac{\prod\limits_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}{\prod\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_{\nu}}\right)}\cdot R^{*}(x).\]

This is the expression for \(f(x)\) given in \Go{en-B1-s1}{§ 1} under \Go{en-B1-i286}{(C, 2)}.

\NFolio{WE86}{48}The functions \(G_1,\ldots G_{2n}\) in this expression are such that no two of them have a common zero and none of them vanishes at any of the points \(c_1,\ldots c_n\). Further, each factor of the denominator that does not have infinitely many zeros is a rational function, and the corresponding factor of the numerator is then necessarily a transcendental one. We may assume that the number of factors of the denominator different from \(1\) is a minimum. Then if \(f(x)\) has infinitely many non-essential singular points, each of these factors is a function with infinitely many zeros, while in the opposite case the denominator reduces to a rational function of \(x\) with a single singular point --- one of the sequence \(c_1,\ldots c_n\) --- or even to a constant. \(R^{*}(x)\) has the same meaning as in the case considered before.

It is clear at the same time that the preceding expression always represents a single-valued function of \(x\) with the \(n\) essential singular points \((c_1,\ldots c_n)\) if we take the functions
\[G_1\left(\frac{1}{x-c_1}\right),\ldots G_n\left(\frac{1}{x-c_n}\right),\quad G_{n+1}\left(\frac{1}{x-c_1}\right),\ldots G_{2n}\left(\frac{1}{x-c_n}\right),\quad R^{*}(x)\]
to be of the kind indicated but otherwise choose them arbitrarily.

We can express the function \(R^{*}(x)\) in the form
\[\frac{G_1^{*}\left(\frac{1}{x-c_{\lambda}}\right)}{G_2^{*}\left(\frac{1}{x-c_{\lambda}}\right)}\]
where \(c_{\lambda}\) stands for any one of the quantities \(c_1,\ldots c_n\), in such a way that \(G_1^{*}\), \(G_2^{*}\) are polynomials in \(\frac{1}{x-c_{\lambda}}\) with no common divisor.

\Sp{Thus we can also give the most general expression for a single-valued function of \(x\) with the \(n\) essential singular points \(c_1,\ldots c_n\) in the form}
\[\frac{\prod\limits_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)}{\prod\limits_{\nu=1}^{n}G_{n+\nu}\left(\frac{1}{x-c_{\nu}}\right)}\]
\NFolio{WE86}{49}\Sp{where the functions \(G_1,\ldots G_{2n}\) have the same properties as in the preceding expression, with the modification that now a factor of the numerator and the corresponding factor of the denominator may both vanish at some of the points \(c_1,\ldots c_n\).}

It is clear, by the way, that however we choose the functions \(G_1,\ldots G_{2n}\), both expressions always represent a single-valued function of \(x\) whose essential singular points are all in the sequence \(c_1,\ldots c_n\). It is also clear that \(c_{\lambda}\) really is an essential singular point of this function if none of the other quantities \(c_{\nu}\) is equal to it and the quotient
\[\frac{G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}{G_{n+\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}\]
does not reduce to a rational function.

We can now develop the second expression for \(f(x)\) still further in two ways.

If we put
\[f(x)=\frac{f_1(x)}{f_2(x)}\]
\[f_1(x)=\prod_{\nu=1}^{n}G_{\nu}\left(\frac{1}{x-c_{\nu}}\right)\]
\[f_2(x)=\prod_{\nu=1}^{n}G_{\nu+n}\left(\frac{1}{x-c_{\nu}}\right)\]
then \(f_1(x)\), \(f_2(x)\) are functions of \(x\) that behave regularly in the neighborhood of every point distinct from \(c_1,\ldots c_n\) and so by \Go{en-B1-s5}{§ 5} can be represented in the form
\[f_1(x)=A+\sum_{\nu=1}^{n}\sum_{\mu=1}^{\infty}A_{\mu,\nu}(x-c_{\nu})^{-\mu}\]
\[f_2(x)=B+\sum_{\nu=1}^{n}\sum_{\mu=1}^{\infty}B_{\mu,\nu}(x-c_{\nu})^{-\mu},\]
\NFolio{WE86}{50}where the coefficients
\[A,B,A_{\mu,\nu},B_{\mu,\nu}\]
are constants such that the series converge unconditionally for every value of the variable \(x\) distinct from \(c_1,\ldots c_n\). This gives us the expression for \(f(x)\) stated in \Go{en-B1-s1}{§ 1} under \Go{en-B1-i286}{(C, 1)}.

Further, if we apply to the functions \(G_1,\ldots G_{2n}\) the procedure explained in \Go{en-B1-s2}{§ 2} for decomposing a single-valued entire function into primary factors, we get a representation of each of the functions \(f_1(x)\), \(f_2(x)\), unless it is itself a primary function, as a product of primary factors (rational or transcendental), and in such a way that the singular point of each factor is one of the essential singular points of \(f(x)\) and the product, if it consists of infinitely many factors, converges \Sp{unconditionally} and \Sp{uniformly} in every part of the domain of \(x\) that contains none of the points \(c_1,\ldots c_n\) either in its interior or on its boundary.

We have now shown in full how every single-valued function \(f(x)\) with a finite number of essential singular points can be built up by arithmetic operations out of the simplest functions with a single singular point (essential or non-essential).

But it still remains to find out how such a function behaves in the neighborhood of one of its \Sp{essential} singular points.

\Head{\SecKey{B1-s8}\HeadMark{B1-h393}{8. Behavior of the Functions under Study in the Neighborhood of One of Their Essential Singular Points}8. Behavior of the Functions under Study in the Neighborhood of One of Their Essential Singular Points.}
If \(f(x)\) is a single-valued entire function, we know that there are infinitely large values of \(x\) for which the value of \(f(x)\) is likewise infinitely large --- in other words, that if \(a\), \(b\) are two arbitrarily chosen positive quantities, then among the values of \(x\) whose absolute value is greater than \(a\) there are always some for which the absolute value of \(f(x)\) is greater than \(b\).

The same holds for every single-valued function of \(x\) with the one essential singular point \(\infty\). For if we express such a function \NFolio{WE86}{51}in the form
\[\frac{G_1(x)}{G_2(x)}\]
as indicated in \Go{en-B1-s3}{§ 3}, we must distinguish two cases. If the denominator is a transcendental function, it vanishes for infinitely many values of \(x\). Among these there must be infinitely large ones, and in an infinitely small neighborhood of such a value \(f(x)\) has an infinitely large value. But if \(G_2(x)\) is a rational function, we can put
\[\frac{G_1(x)}{G_2(x)}\text{ in the form }\frac{G_3(x)}{G_2(x)}+G_4(x)\]
in such a way that \(G_3(x)\) is a polynomial of lower degree than \(G_2(x)\) and \(G_4(x)\) a transcendental entire function. Since the quotient
\[\frac{G_3(x)}{G_2(x)}\]
is infinitely small for every infinitely large value of the variable, this proves our assertion in this case too.

With this understood, let \(f(x)\) again stand for any single-valued function with a finite number of essential singular points. If \(c\) is any one of these points, then by the preceding section we can express the function in the form
\[\frac{G_1\left(\frac{1}{x-c}\right)}{G_{n+1}\left(\frac{1}{x-c}\right)}\cdot F(x)\]
in such a way that \(F(x)\) behaves regularly in the neighborhood of the point \(c\) but does not vanish for \(x=c\). Thus if \(\rho\), \(R\) are positive quantities, the first of which we may take as small \NFolio{WE86}{52}and the second as large as we please, there are values of \(x\) for which
\[|x-c|<\rho,\quad |f(x)|>R.\]

But now if \(C\) stands for a quantity we may choose arbitrarily, the function
\[\frac{1}{f(x)-C}\]
has the same essential singular points as \(f(x)\). Thus there are also values of \(x\) for which
\[|x-c|<\rho,\quad \left|\frac{1}{f(x)-C}\right|>R,\quad |f(x)-C|<\frac{1}{R}.\]

\Sp{Thus in an infinitely small neighborhood of the point \(c\) the function \(f(x)\) varies so discontinuously that it can come as close as we please to any arbitrarily chosen value, and so has no definite value for \(x=c\). The expressions we have developed for the function show this by ceasing to have any meaning for \(x=c\).}

\selectlanguage{english}\frenchspacing
\UnitStart{B2}{No. 5.2}{5.2. Mittag-Leffler’s theorem (1880)}
\Source{Berlin: Julius Springer, 1886, pp.~53--66}
\PaperTitle{\NFolio{WE86}{55}On a Theorem of Mr. G. Mittag-Leffler in the Theory of Functions.}
\Center{From the Monthly Report of the Royal Academy of Sciences in Berlin for August 1880.}
\noindent \SecKey{B2-s1}In the Reports of the Academy of Sciences in \Sp{Stockholm}\Fn{Öfversigt af Kongl. Wetenskaps-Akademiens Förhandlingar, 1877.\Qm{3}}\Qt{3}{``Survey of the Proceedings of the Royal Academy of Sciences, 1877.''} for 1877, Mr. \Sp{Mittag-Leffler}, following up my investigations on the single-valued analytic functions of one variable published in the Memoirs of our Academy for 1876, developed several theorems that deserve close attention. Of these the following is of particular importance, and I have reason to go into it more closely, for it has enabled me to complete the results of my paper in several essential respects.

``Let there be given

1) an infinite sequence of definite finite quantities
\[a_1,a_2,a_3,\ldots\]
no two of which are equal and which satisfy the condition
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}=\infty,\]
and

2) an infinite sequence of rational functions of one variable \(x\)
\[f_1(x),f_2(x),f_3(x),\ldots\]
of which \(f_{\nu}(x)\) becomes infinite only at the point \((x=a_{\nu})\) and vanishes for \(x=\infty\).

\NFolio{WE86}{56}Then we can always form a single-valued analytic function \(F(x)\) with the one essential singular point \(\infty\) that becomes infinite only at the points \(a_1\), \(a_2\), \(a_3\), \(\ldots\), and in such a way that --- for each given value of \(\nu\) --- the difference
\[F(x)-f_{\nu}(x)\]
has a finite value at the point \((x=a_{\nu})\) and hence in a certain neighborhood of this point we can represent
\[F(x)\text{ in the form }f_{\nu}(x)+\mathfrak{P}(x-a_{\nu}).\]
''

Mr. \Sp{Mittag-Leffler} proves this theorem by showing how to derive from the given functions
\[f_1(x),f_2(x),f_3(x),\ldots\]
a sequence of other rational functions
\[F_1(x),F_2(x),F_3(x),\ldots\]
in such a way that each of the differences
\[F_1(x)-f_1(x),F_2(x)-f_2(x),F_3(x)-f_3(x),\ldots\]
is an entire function of \(x\) or a constant and at the same time the infinite series
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\]
converges uniformly within every region that contains none of the points \(a_1\), \(a_2\), \(a_3\), \(\ldots\). From this we can infer that the series represents a function \(F(x)\) of the kind indicated.

We can, however, give a simpler way of forming the functions \(F_{\nu}(x)\) than the one Mr. \Sp{Mittag-Leffler} explained, and so simplify the proof of the theorem considerably.

Take at will an infinite series of positive quantities
\[\varepsilon_1,\varepsilon_2,\varepsilon_3,\ldots\]
\NFolio{WE86}{57}whose sum has a finite value, and in addition a quantity \(\varepsilon\), likewise positive, that is \(<1\).

Now if for a given value of \(\nu\) we have \(a_{\nu}=0\), take
\[F_{\nu}(x)=f_{\nu}(x).\]
But if \(a_{\nu}\) has a value different from zero, expand \(f_{\nu}(x)\) in a power series
\[\sum_{\mu=0}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\]
which converges for every value of \(x\) satisfying the condition
\[\left|\frac{x}{a_{\nu}}\right|<1.\]
We can then choose an integer \(m_{\nu}\) so that for every value of \(x\) satisfying the condition
\[\left|\frac{x}{a_{\nu}}\right|\leqq\varepsilon\]
the absolute value of
\[\sum_{\mu=m_{\nu}}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\]
is less than \(\varepsilon_{\nu}\).\Fn{Choose a positive quantity \(\varepsilon_0\) less than \(1\) but greater than \(\varepsilon\), and then determine a quantity \(g\) so that for every value of \(x\) whose absolute value is \(\varepsilon_0|a_{\nu}|\) we have
\[\left|A_{\mu}^{(\nu)}x^{\mu}\right|\leqq g.\]
Then we have
\[\left|A_{\mu}^{(\nu)}\right|\leqq g\cdot \left|\varepsilon_0a_{\nu}\right|^{-\mu}\]
and thus, if \(\left|\frac{x}{a_{\nu}}\right|\leqq\varepsilon\),
\[\left|\sum_{\mu=m}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\right|\leqq g\sum_{\mu=m}^{\infty}\left(\frac{\varepsilon}{\varepsilon_0}\right)^{\mu}=\frac{g}{1-\frac{\varepsilon}{\varepsilon_0}}\cdot\left(\frac{\varepsilon}{\varepsilon_0}\right)^{m}.\]
We may therefore take for \(m_{\nu}\) any nonnegative integer \(m\) satisfying the condition \(\frac{g}{1-\frac{\varepsilon}{\varepsilon_0}}\cdot\left(\frac{\varepsilon}{\varepsilon_0}\right)^{m}<\varepsilon_{\nu}\).} Having found this number \(m_{\nu}\), take
\[F_{\nu}(x)=f_{\nu}(x)-\sum_{\mu=0}^{m_{\nu}-1}A_{\mu}^{(\nu)}x^{\mu}\]
\NFolio{WE86}{58}bearing in mind that we must put \(F_{\nu}(x)=f_{\nu}(x)\) if \(m_{\nu}=0\), and that we have
\[F_{\nu}(x)=x^{m_{\nu}}\varphi_{\nu}(x)\]
where \(\varphi_{\nu}(x)\) is a rational function which, like \(f_{\nu}(x)\), becomes infinite only for \(x=a_{\nu}\) and vanishes for \(x=\infty\).

Now let \(x_0\) be any given finite value of \(x\) outside the sequence
\[a_1,a_2,a_3,\ldots\]
and \(\rho\) a positive quantity to be taken so small that among the values of \(x\) for which
\[|x-x_0|\leqq\rho\]
we again find none of the quantities \(a_1\), \(a_2\), \(a_3\), \(\ldots\). Then, given any positive quantity \(\delta\), however small, we can choose an integer \(r\) so that for every one of the values of \(x\) just specified, as soon as \(\nu\geqq r\) we have
\[\left|\frac{x}{a_{\nu}}\right|<\varepsilon,\quad \sum_{\nu=r}^{\infty}\varepsilon_{\nu}<\delta\]
and thus
\[|F_{\nu}(x)|<\varepsilon_{\nu}\]
\[\left|\sum_{\nu=r}^{\infty}F_{\nu}(x)\right|<\delta.\]
The series
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\]
\NFolio{WE86}{59}therefore converges, and converges uniformly, for all values of \(x\) satisfying the condition
\[|x-x_0|\leqq\rho\]
and hence, by a well-known theorem, can also be represented for these values in the form of an ordinary power series in \((x-x_0)\).

Further, let \(a_{\lambda}\) be any one of the quantities \(a_1\), \(a_2\), \(a_3\), \(\ldots\) and take \(\rho\) so small that among the values of \(x\) for which
\[|x-a_{\lambda}|\leqq\rho\]
none of these quantities occurs except \(a_{\lambda}\). Then by what precedes the series
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)-F_{\lambda}(x)\]
converges uniformly for the values of \(x\) in question and can be represented in the form
\[\mathfrak{P}(x-a_{\lambda})\]
so that we have
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)=F_{\lambda}(x)+\mathfrak{P}(x-a_{\lambda})=f_{\lambda}(x)+\mathfrak{P}_1(x-a_{\lambda}).\]
This proves that the series
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\]
represents a function \(F(x)\) of the kind specified in the theorem quoted.

To this I have one more remark to add. If \(G(x)\) is any entire function of \(x\) (rational or transcendental) and we put
\[\overline{F}(x)=F(x)+G(x)\]
then \(\overline{F}(x)\) too is a function of the kind in question. And conversely, if \(F(x)\), \(\overline{F}(x)\) are any two such functions, the difference
\[\overline{F}(x)-F(x)\]
is necessarily an entire function of \(x\).

\NFolio{WE86}{60}\Head{\SecKey{B2-s2}2.}
Now let \(f(x)\) be any given single-valued analytic function of \(x\) with the one essential singular point \(\infty\) that becomes equal to \(\infty\) at any number of other points
\[a_1,a_2,a_3,\ldots\]
which, if their number is infinite, we may assume to be so arranged that
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}=\infty.\]
Then if \(a_{\nu}\) is an \(\infty\)-point of the function \(f(x)\) that must be counted \(l_{\nu}\) times, we can, for the values of \(x\) belonging to a certain neighborhood of this point, represent
\[(x-a_{\nu})^{l_{\nu}}f(x)\text{ in the form }\sum_{\mu=0}^{\infty}C_{\mu}^{(\nu)}(x-a_{\nu})^{\mu}.\]
Thus if we put
\[f_{\nu}(x)=\sum_{\mu=0}^{l_{\nu}-1}C_{\mu}^{(\nu)}(x-a_{\nu})^{-l_{\nu}+\mu}\]
we have
\[f(x)=f_{\nu}(x)+\mathfrak{P}(x-a_{\nu})\]
and \(f_{\nu}(x)\) is a rational function of \(x\) that becomes infinite only for \(x=a_{\nu}\) and vanishes for \(x=\infty\).

If we now derive from the functions
\[f_1(x),f_2(x),f_3(x),\ldots\]
the functions
\[F_1(x),F_2(x),F_3(x),\ldots\]
in the way described in \Go{en-B2-s1}{(1)} --- where, if the number of \(\infty\)-points of \(f(x)\) is finite, we may put \(F_{\nu}(x)=f_{\nu}(x)\) --- then the difference
\[f(x)-\sum_{\nu}F_{\nu}(x)\]
\NFolio{WE86}{61}becomes infinite for no finite value of \(x\), and so we have
\[f(x)=\sum_{\nu}F_{\nu}(x)+G(x)\]
where \(G(x)\) again stands for an entire function of \(x\).

If we put
\[G(x)\text{ in the form }\sum_{\nu}g_{\nu}(x)\]
in such a way that \(g_1(x)\), \(g_2(x)\), \(\ldots\) are entire functions of \(x\) and at the same time rational, we have
\[f(x)=\sum_{\nu}\left(F_{\nu}(x)+g_{\nu}(x)\right).\]

\Sp{Thus we can express every single-valued analytic function \(f(x)\) that has no essential singular point in the finite part of the plane as a sum of rational functions of the variable \(x\) in such a way that each of these functions has just one \(\infty\)-point in the finite part of the plane.}

Until now this was known only for the rational functions and for certain particular transcendental functions of one variable.

\Head{\SecKey{B2-s3}3.}
From the two theorems developed in (\Go{en-B2-s1}{1}, \Go{en-B2-s2}{2}) we easily derive the following.

\SecKey{B2-i420}A. Let there be given

1) a definite quantity \(c\) and an infinite sequence of quantities distinct from \(c\)
\[a_1,a_2,a_3,\ldots\]
no two of which are equal and which satisfy the condition
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}=c,\]
and

2) an infinite sequence of rational functions
\[f_1(x),f_2(x),f_3(x),\ldots\]
\NFolio{WE86}{62}of which \(f_{\nu}(x)\) becomes infinite only at the point \((x=a_{\nu})\) and vanishes for \(x=c\).

Then we can always form a single-valued analytic function \(F(x)\) with the one essential singular point \(c\) that becomes equal to \(\infty\) only at the points \(a_1\), \(a_2\), \(a_3\), \(\ldots\), and in such a way that
\[F(x)-f_{\nu}(x)\]
has a finite value at the point \((x=a_{\nu})\).

This function \(F(x)\) can be represented in the form
\[\sum_{\nu=1}^{\infty}F_{\nu}(x)\]
where \(F_{\nu}(x)\) denotes a rational function that we can express in the form
\[f_{\nu}(x)+G_{\nu}\left(\frac{1}{x-c}\right).\]

\SecKey{B2-i425}B. \Sp{Every single-valued analytic function \(f(x)\) with only one essential singular point \(c\) can be expressed as a sum of rational functions of the variable \(x\) in such a way that each of these functions has at most one \(\infty\)-point distinct from \(c\).}

These theorems follow from those proved in (\Go{en-B2-s1}{1}, \Go{en-B2-s2}{2}) if we put
\[\frac{1}{x-c}=x'\]
and then consider \(f(x)\) as a function of \(x'\).

Theorem B takes its place alongside the theorems developed in \Go{en-B1-s2}{§§ 2}, \Go{en-B1-s3}{3} of my paper cited above.

\NFolio{WE86}{63}\Head{\SecKey{B2-s4}4.}
In the paper just cited I gave (\Go{en-B1-s7}{§ 7}) two general expressions for a single-valued analytic function of one variable \(x\) with \(n\) essential singular points \((c_1,\ldots c_n)\), namely
\[\frac{\sum\limits_{\lambda=1}^{n}G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}{\sum\limits_{\lambda=1}^{n}G_{n+\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}\tag*{1)}\]
\[\EqKey{en-eq-429-2}\frac{\prod\limits_{\lambda=1}^{n}G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}{\prod\limits_{\lambda=1}^{n}G_{n+\lambda}\left(\frac{1}{x-c_{\lambda}}\right)}\cdot R^{*}(x)\tag*{2)}\]
where \(R^{*}(x)\) stands for a rational function of \(x\) that becomes zero or infinite only at the points \(c_1,\ldots c_n\).

If we denote by \(F(x;c)\) a single-valued analytic function of \(x\) with the one essential singular point \(c\), we can put the expression \Go{en-eq-429-2}{(2)} in the form
\[\prod_{\lambda=1}^{n}F_{\lambda}(x;c_{\lambda}).\tag*{2a)}\]

But now the expression
\[\EqKey{en-eq-431-3}\sum_{\lambda=1}^{n}F_{\lambda}(x;c_{\lambda})\tag*{3)}\]
also represents a single-valued function with \(n\) essential singular points \((c_1,\ldots c_n)\). Yet the means used in the paper cited did not suffice to prove that \Sp{every} such function can be expressed in the form \Go{en-eq-431-3}{(3)} just given, as I now propose to show with the help of theorem \Go{en-B2-i420}{(3, A)}.

Let \(f(x)\) be any function of the kind in question. Divide the domain of the variable \(x\) \NFolio{WE86}{64}into \(n\) parts in such a way that one of the points \(c_1,\ldots c_n\) lies in the interior of each part and at the same time \(f(x)\) has a finite value everywhere on the boundary between any two parts. Denote the part in which \(c_{\lambda}\) lies by \(C_{\lambda}\). If now for a given value of \(\lambda\) the part \(C_{\lambda}\) contains infinitely many non-essential singular points of the function under consideration
\[a_1^{(\lambda)},a_2^{(\lambda)},a_3^{(\lambda)},\ldots\]
then we may assume them to be so arranged that
\[\operatorname*{Lim.}_{\nu=\infty}a_{\nu}^{(\lambda)}=c_{\lambda}.\]

Now choose a sequence of rational functions
\[f_1^{(\lambda)}(x),f_2^{(\lambda)}(x),f_3^{(\lambda)}(x),\ldots\]
so that \(f_{\nu}^{(\lambda)}(x)\) becomes infinite only at the point \((x=a_{\nu}^{(\lambda)})\), while the difference
\[f(x)-f_{\nu}^{(\lambda)}(x)\]
has a finite value at that same point, and so that in addition \(f_{\nu}^{(\lambda)}(x)\) vanishes for \(x=c_{\lambda}\). Then by \Go{en-B2-i420}{(3, A)} we can construct a single-valued function \(F^{(\lambda)}(x)\) with the one essential singular point \(c_{\lambda}\) that becomes infinite only at the points \(a_1^{(\lambda)}\), \(a_2^{(\lambda)}\), \(a_3^{(\lambda)}\), \(\ldots\), and in such a way that the difference
\[F^{(\lambda)}(x)-f_{\nu}^{(\lambda)}(x)\]
has a finite value at the point \((x=a_{\nu}^{(\lambda)})\). It follows that the function
\[f(x)-F^{(\lambda)}(x)\]
has no singular point other than \(c_{\lambda}\) in the interior or on the boundary of \(C_{\lambda}\).

If, further, \(C_{\lambda}\) contains only a finite number of non-essential singular points of the function \(f(x)\)
\[a_1^{(\lambda)},a_2^{(\lambda)},\ldots\]
\NFolio{WE86}{65}put
\[F^{(\lambda)}(x)=f_1^{(\lambda)}(x)+f_2^{(\lambda)}(x)+\cdots\]
where the functions \(f_1^{(\lambda)}(x)\), \(f_2^{(\lambda)}(x)\), \(\ldots\) have the same meaning as before. Then \(F^{(\lambda)}(x)\) becomes infinite only at the points \(a_1^{(\lambda)}\), \(a_2^{(\lambda)}\), \(\ldots\), and in this case too the function
\[f(x)-F^{(\lambda)}(x)\]
has no singular point other than \(c_{\lambda}\) in the interior or on the boundary of \(C_{\lambda}\).

Finally, if \(C_{\lambda}\) contains no non-essential singular point of the function \(f(x)\), put
\[F^{(\lambda)}(x)=0.\]
Once we have determined the functions \(F^{(1)}(x),\ldots F^{(n)}(x)\) in this way, the expression
\[f(x)-\sum_{\lambda=1}^{n}F^{(\lambda)}(x)\]
is a single-valued function of \(x\) with no singular points (essential or non-essential) other than \(c_1,\ldots c_n\). Thus (by \Go{en-B1-s5}{§ 5} of the paper cited) we can represent it in the form
\[\sum_{\lambda=1}^{n}G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\]
where \(G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\) denotes an entire function of \(\frac{1}{x-c_{\lambda}}\).

If we now put
\[f_{\lambda}(x;c_{\lambda})=F^{(\lambda)}(x)+G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\]
we have
\[f(x)=\sum_{\lambda=1}^{n}f_{\lambda}(x;c_{\lambda}).\]
\NFolio{WE86}{66}Since the functions \(F^{(\lambda)}(x)\), \(G_{\lambda}\left(\frac{1}{x-c_{\lambda}}\right)\) have no essential singular point in the domain of the variable \(x\) other than \(c_{\lambda}\), the same is true of the function \(f_{\lambda}(x;c_{\lambda})\). But for this function, by the assumption that \(f(x)\) has \(n\) essential singular points, \(c_{\lambda}\) must be such a point.

Observe that no two of the functions
\[f_1(x;c_1),\ldots f_n(x;c_n)\]
have an \(\infty\)-point in common.

In my paper I proved the theorem just established with the help of \Sp{Mittag-Leffler}'s theorem given in \Go{en-B2-s1}{(1)} only in the case where the function \(f(x)\) has either no non-essential singular points or only a finite number of them. (See \Go{en-B1-s5}{§ 5} of the paper cited.)

If we represent each of the functions \(f_{\lambda}(x;c_{\lambda})\) in the form given above \Go{en-B2-i425}{(3, B)}, we get a new general expression for a single-valued analytic function \(f(x)\) with a finite number of essential singular points in the form of an infinite series all of whose terms are rational functions of the variable \(x\). This series converges uniformly for all values of \(x\) belonging to a region that contains none of the singular points of the function \(f(x)\) either in its interior or on its boundary.

\selectlanguage{english}\frenchspacing
\UnitStart{B3}{No. 5.3}{5.3. On the theory of functions (1880)}
\Source{Berlin: Julius Springer, 1886, pp.~67--101}
\PaperTitle{\NFolio{WE86}{69}On the Theory of Functions.}
\Center{From the Monthly Report of the Royal Academy of Sciences in Berlin for August 1880.}
\noindent In what follows I give an account of some investigations on infinite series whose terms are rational functions of one variable. My chief purpose is to bring out clearly certain peculiarities such series may present. These have so far --- to the best of my knowledge --- escaped notice, and it is important for the theory of functions to know them.

\Head{\SecKey{B3-s1}1.}
Let infinitely many rational functions of one variable \(x\) be given in a definite order
\[f_0(x),f_1(x),f_2(x),\ldots.\]
I call the set of all values of \(x\) for which the series
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
has a finite value the region of convergence of this series. If, further, for a given point \(a\) of this region we can choose a positive quantity \(\rho\) so that for the values of \(x\) satisfying the condition
\[|x-a|\leqq\rho\]
\NFolio{WE86}{70}the series converges uniformly\Fn{An infinite series
\[\sum_{\nu=0}^{\infty}f_{\nu}\]
whose terms are functions of any number of variables converges uniformly in a given part (\(\mathrm{B}\)) of its region of convergence if, after choosing an arbitrarily small positive quantity \(\delta\), we can always determine an integer \(m\) so that the absolute value of the sum
\[\sum_{\nu=n}^{\infty}f_{\nu}\]
taken for any value of \(n\) that is \(\geqq m\) and for any system of values of the variables belonging to the region \(\mathrm{B}\), is less than \(\delta\). If the series is to converge unconditionally as well in the same region, that is, to have the same value in every arrangement of its terms, then however we choose \(\delta\) it must always be possible to set aside a finite number of terms of the series so that the sum of any number of the remaining terms is less than \(\delta\) for every system of values of the variables under consideration. This condition is certainly satisfied if there is a series of definite positive quantities
\[g_0,g_1,g_2,\cdots\]
for which we can show that at every point of the region \(\mathrm{B}\) we have
\[|f_{\nu}|\leqq g_{\nu},\quad (\nu=0,\ldots\infty)\]
and that the sum
\[\sum_{\nu=0}^{\infty}g_{\nu}\]
has a finite value. --- It follows at once from the definition just given of uniform convergence, among other things, that if the series under consideration converges uniformly in several parts of its region of convergence, the same holds for the region made up of these parts.}, I will say that the series converges uniformly near the point \(a\). The quantity \(\rho\) then has a least upper bound. If this is \(R\), let us call --- for the series under consideration --- the set of all values of \(x\) for which
\[|x-a|<R\]
the neighborhood of \(a\), and \(R\) its radius. If we take any point in this neighborhood, it is clear that the series converges uniformly near this point too. It follows that the set of all points near which the series converges uniformly is represented in the plane of the variable \(x\) \NFolio{WE86}{71}by a simple\Fn{that is, a surface that passes through no point more than once.} surface, which may, however, consist of several separate pieces.

For suppose there are any points at all of the kind in question, and denote the set of all of them by \(A\). Imagine choosing any one of them, a second at will in the neighborhood of the first, a third in the neighborhood of the second, and so on. The set of all points of \(A\) that we can reach in this way is then a continuum (\(A_1\)) represented in the plane of the quantity \(x\) by a connected piece of that plane. Its boundary may consist of isolated points, of one or more curves, or even of isolated points and curves together. Now there may be points of \(A\) outside \(A_1\). Then there is at least a second continuum (\(A_2\)) of the same kind as \(A_1\), likewise a part of \(A\) and with no point in common with \(A_1\) --- though this does not preclude the boundaries of \(A_1\) and \(A_2\) from coinciding in part or altogether. If there are still points of \(A\) that lie neither in \(A_1\) nor in \(A_2\), there is at least a third continuum (\(A_3\)) of the same kind as \(A_1\), \(A_2\), likewise a part of \(A\) and with no point in common with the first two. And so on.

Now that we have established what shapes the region \(A\) may take, it is easy to show by examples that the various cases indicated actually occur. It suffices here to cite the two series
\[\sum_{\nu=0}^{\infty}x^{\nu},\quad \sum_{\nu=0}^{\infty}\left(\frac{1}{x^{\nu}+x^{-\nu}}\right).\]
For the first, the region \(A\) consists of all values of \(x\) whose absolute value is less than \(1\), and for the other it includes, besides these same values, all those whose absolute value is greater than \(1\). Thus in the first case \(A\) consists of one connected piece, in the other of two such pieces with no point in common. Later we will meet with examples of series of the kind considered here for which the region \(A\) consists of more than two pieces.

We have still to prove the following.

Suppose the series under consideration converges uniformly near every point in the interior or on the boundary of a given \NFolio{WE86}{72}connected region (\(\mathrm{B}\)). Then it converges uniformly in the whole region too.

Let \(a\), \(a'\) be any two points of the region \(A\), of which \(a'\) lies in the neighborhood of \(a\), and let \(R\) be the radius of this neighborhood and \(D=|a'-a|\) the distance between the two points. It follows at once from the definitions that the radius (\(R'\)) of the neighborhood of \(a'\) cannot be less than \(R-D\). Thus if \(D<\frac{1}{2}R\), we have \(R'>\frac{1}{2}R\) and \(a\) lies in the neighborhood of \(a'\). Hence we must have \(R\geqq R'-D\), so that \(R'\) lies between
\[R-D\text{ and }R+D.\]
Thus as the point \(a\) changes its position continuously in \(A\), the corresponding value of \(R\) also changes continuously. It follows further that the greatest lower bound \(R_0\) of the values that \(R\) can take in the region \(B\) is actually attained at least at \Sp{one} point in the interior or on the boundary of this region, and that \(R_0\) is therefore different from zero. We can consequently divide \(B\) into a finite number of parts in such a way that in each part the greatest distance between two points is less than \(R_0\). Each such part then lies entirely in the neighborhood of any point we may choose in it. Thus the series under consideration converges uniformly for the values of \(x\) belonging to that part, and by the remark made above the truth of the theorem follows at once.

A series of the kind in question may converge uniformly near \Sp{every} point in the \Sp{interior} of its region of convergence. In what follows I will study only series of this kind. For if all we know of the series
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
is that in the domain of the variable \(x\) there is a connected region in which the series converges, we cannot even infer from this alone that its value is a continuous function of \(x\) in that same region. But if we make the assumption just stated, we can show \Sp{that in each of the above-defined pieces \((A_1,\ldots)\) of its region of convergence the series \NFolio{WE86}{73}represents in general a single-valued branch of a monogenic analytic function of \(x\), and in special cases such a function in its entirety.}

For this we need a lemma, which I will first state and prove.

\Head{\SecKey{B3-s2}2.}
``Suppose we are given, in a definite order, infinitely many power series in one variable \(x\), containing any number of powers of this quantity with positive and negative integral exponents:
\[P_0(x),P_1(x),P_2(x),\ldots\]
and suppose we can choose two real quantities \(R\), \(R'\), with \(R'>R\), \(R\geqq 0\), so that for the values of \(x\) satisfying the condition
\[R<|x|<R'\]
not only does each of the given series converge, but so does the sum
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)\]
and the latter converges uniformly for all those values of the variable that have the same absolute value. Then, if
\[A_{\mu}^{(\nu)}\]
is the coefficient of \(x^{\mu}\) in \(P_{\nu}(x)\), the sum
\[\sum_{\nu=0}^{\infty}A_{\mu}^{(\nu)}\]
has for every value of \(\mu\) a definite finite value, which we will denote by \(A_{\mu}\), and it can be shown that for every value of \(x\) whose absolute value is greater than \(R\) and less than \(R'\) the series
\[\sum_{\mu}A_{\mu}x^{\mu}\]
\NFolio{WE86}{74}converges and the equation
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)=\sum_{\mu}A_{\mu}x^{\mu}\]
holds.''

Let \(r\) be any fixed positive quantity between \(R\) and \(R'\), and let \(k\) be another, chosen at will. By our assumption about the convergence of the series
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)\]
we can choose a positive integer \(m\) so that for every value of \(x\) whose absolute value is \(r\) and every integer \(n\) that is \(\geqq m\), the absolute value of the sum
\[\sum_{\nu=n}^{\infty}P_{\nu}(x)\]
is less than \(\frac{1}{2}k\), and hence for every number \(n'\) that is \(\geqq n\),
\[\left|\sum_{\nu=n}^{n'}P_{\nu}(x)\right|<k.\]
But we have
\[\sum_{\nu=n}^{n'}P_{\nu}(x)=\sum_{\mu}\left\{\sum_{\nu=n}^{n'}A_{\mu}^{(\nu)}\cdot x^{\mu}\right\}\]
and hence, by a well-known theorem, for every integral value of \(\mu\),
\[\left|\sum_{\nu=n}^{n'}A_{\mu}^{(\nu)}\right|<kr^{-\mu}.\]
Accordingly the sum
\[\sum_{\nu=0}^{\infty}A_{\mu}^{(\nu)}\]
has a definite finite value, which we will denote by \(A_{\mu}\).

Now choose two positive quantities \(r_1\), \(r_2\) so that
\[R<r_1<r<r_2<R'\]
\NFolio{WE86}{75}and we can give the number \(n\) such a value that
\[\left|\sum_{\nu=n}^{n'}A_{\mu}^{(\nu)}\right|\]
is also less than each of the two quantities
\[kr_1^{-\mu},\quad kr_2^{-\mu}.\]
It follows that
\[\left|\sum_{\nu=n}^{\infty}A_{\mu}^{(\nu)}\right|\leqq kr_1^{-\mu}\]
\[\left|\sum_{\nu=n}^{\infty}A_{\mu}^{(\nu)}\right|\leqq kr_2^{-\mu}.\]
Thus if we put
\[\sum_{\nu=0}^{n-1}A_{\mu}^{(\nu)}=A_{\mu}',\quad \sum_{\nu=n}^{\infty}A_{\mu}^{(\nu)}=A_{\mu}''\]
and give the variable \(x\) a value whose absolute value is \(r\), we have
\[\sum_{\mu=-1}^{-\infty}\left|A_{\mu}''x^{\mu}\right|\leqq k\sum_{\mu=-1}^{-\infty}\left(\frac{r}{r_1}\right)^{\mu}\]
\[\sum_{\mu=0}^{+\infty}\left|A_{\mu}''x^{\mu}\right|\leqq k\sum_{\mu=0}^{+\infty}\left(\frac{r}{r_2}\right)^{\mu}\]
and hence
\[\sum_{\mu=-\infty}^{+\infty}\left|A_{\mu}''x^{\mu}\right|\leqq k\left(\frac{r_1}{r-r_1}+\frac{r_2}{r_2-r}\right).\]
The series
\[\sum_{\mu}A_{\mu}''x^{\mu}\]
is therefore unconditionally convergent, and since
\[\sum_{\nu=0}^{n-1}P_{\nu}(x)=\sum_{\mu}A_{\mu}'x^{\mu}\]
\NFolio{WE86}{76}the same holds for the series
\[\sum_{\mu}A_{\mu}x^{\mu}.\]
Further, we have
\[\sum_{\nu=0}^{\infty}P_{\nu}(x)-\sum_{\mu}A_{\mu}x^{\mu}=\sum_{\nu=n}^{\infty}P_{\nu}(x)-\sum_{\mu}A_{\mu}''x^{\mu}\]
and hence
\[\left|\sum_{\nu=0}^{\infty}P_{\nu}(x)-\sum_{\mu}A_{\mu}x^{\mu}\right|\leqq k+k\left(\frac{r_1}{r-r_1}+\frac{r_2}{r_2-r}\right).\]
Now for any fixed value of \(x\) whose absolute value (\(r\)) lies between \(R\) and \(R'\), we can first choose \(r_1\), \(r_2\) to satisfy the condition stated and then choose \(k\) so that
\[k+k\left(\frac{r_1}{r-r_1}+\frac{r_2}{r_2-r}\right)\]
is less than any given quantity. It follows that for every value of \(x\) satisfying the condition
\[R<|x|<R'\]
not only does the series
\[\sum_{\mu}A_{\mu}x^{\mu}\]
converge, but the equation
\[\sum_{\mu}A_{\mu}x^{\mu}=\sum_{\nu=0}^{\infty}P_{\nu}(x)\]
also holds. Q.E.D.

\SecKey{B3-s3}3. Now let
\[F(x)=\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
be any series of the kind described at the end of \Go{en-B3-s1}{§ 1}, and let \(A'\) denote one of the pieces which, as we have just seen, make up the region of convergence of the series.

\NFolio{WE86}{77}If we now choose an arbitrary point \(a_0\) in \(A'\) and restrict the variable \(x\) to the neighborhood of \(a_0\), we can express each of the functions \(f_{\nu}(x)\) and, by the preceding theorem, their sum as well in the form of an ordinary power series in \(x-a_0\), which we will denote by
\[\mathfrak{P}_0(x-a_0)\]
and which I call an ``element'' of the function \(F(x)\).''\Fn{I may add here that by the theorem of the preceding section the coefficient of \((x-a_0)^{\mu}\) is
\[\frac{1}{\mu!}\sum_{\nu=0}^{\infty}\left[\frac{d^{\mu}f_{\nu}(x)}{dx^{\mu}}\right]_{(x=a_0)}.\]
Thus the function \(F(x)\) has derivatives of every order in \(A'\), and
\[\frac{d^{\mu}F(x)}{dx^{\mu}}=\sum_{\nu=0}^{\infty}\frac{d^{\mu}f_{\nu}(x)}{dx^{\mu}}.\]
It is also easy to show that the series on the right of this equation converges uniformly near every point of \(A'\) and so is of the same kind as the given series.}

If we take a second point (\(a_1\)) in the neighborhood of \(a_0\), and \(\mathfrak{P}_1(x-a_1)\) is the corresponding element of \(F(x)\), then for those values of \(x\) that lie in the neighborhoods of both \(a_0\) and \(a_1\) we have
\[\mathfrak{P}_1(x-a_1)=\mathfrak{P}_0(x-a_0),\quad \mathfrak{P}_0(x-a_0)=\sum_{\mu=0}^{\infty}\mathfrak{P}_0^{(\mu)}(a_1-a_0)\frac{(x-a_1)^{\mu}}{\mu!}\]
where
\[\mathfrak{P}_0^{(\mu)}(x-a_0)=\frac{d^{\mu}\mathfrak{P}_0(x-a_0)}{dx^{\mu}}.\]
It follows that the coefficient of \((x-a_1)^{\mu}\) in \(\mathfrak{P}_1(x-a_1)\) must agree with the corresponding coefficient in the expansion of \(\mathfrak{P}_0(x-a_0)\) in powers of \((x-a_1)\).

Now if \(a\) is any point of \(A'\), we can insert between \(a_0\) and \(a\) a sequence of points
\[a_1,a_2,\ldots a_n\]
\NFolio{WE86}{78}such that \(a_1\) lies in the neighborhood of \(a_0\), \(a_2\) in the neighborhood of \(a_1\), and so on, and finally \(a\) in the neighborhood of \(a_n\).

Then if
\[\mathfrak{P}_1(x-a_1),\mathfrak{P}_2(x-a_2),\ldots\mathfrak{P}_n(x-a_n),\mathfrak{P}(x-a)\]
are the elements of the function \(F(x)\) at the points \(a_1\), \(a_2\), \(\ldots\) \(a_n\), \(a\), we have
\[\begin{aligned}\mathfrak{P}_1(x-a_1)&=\sum_{\mu=0}^{\infty}\mathfrak{P}_0^{(\mu)}(a_1-a_0)\frac{(x-a_1)^{\mu}}{\mu!}\\ \mathfrak{P}_2(x-a_2)&=\sum_{\mu=0}^{\infty}\mathfrak{P}_1^{(\mu)}(a_2-a_1)\frac{(x-a_2)^{\mu}}{\mu!}\\ &\text{etc.}\\ \mathfrak{P}(x-a)&=\sum_{\mu=0}^{\infty}\mathfrak{P}_n^{(\mu)}(a-a_n)\frac{(x-a)^{\mu}}{\mu!}.\end{aligned}\]

Thus in the region \(A'\) the elements of the function we are considering are so connected that from \Sp{one} arbitrarily chosen element we can derive every other by a definite process of calculation. For the values of \(x\) belonging to this region the function is therefore completely determined as soon as any one of its elements is given.

If we take the point \(a\) sufficiently near the boundary of \(A'\), the disc of convergence of the series \(\mathfrak{P}(x-a)\) may extend beyond \(A'\). In this case (which is in fact the usual one) there are infinitely many power series \(\mathfrak{P}'(x-a')\) that can be derived from \(\mathfrak{P}_0(x-a_0)\) by the process just described and whose discs of convergence lie wholly or partly outside \(A'\). Applying the same process to these series may in turn give us others whose discs of convergence also contain points of \(A'\) but which at these points have values different from those of \(F(x)\). All these series represent continuations of the function originally defined by the given series \(F(x)\) for the values of \(x\) belonging to the domain \(A'\). In the terminology I introduced in my lectures on the first principles of the general theory of functions, they are all elements of a \Sp{monogenic} analytic function, which may be single-valued or many-valued but which we must regard as completely defined as soon as any one of its elements is given.

\NFolio{WE86}{79}If the region of convergence of the series \(\mathfrak{P}(x-a)\) always lies entirely in \(A'\), however we choose \(a\), the function defined by the expression \(F(x)\) for the region \(A'\) cannot be continued beyond the boundaries of this region. In this case then --- and we will see below that it does occur --- the series, when we restrict the variable \(x\) to the region \(A'\), represents a single-valued monogenic function of \(x\) in its entirety.

Thus we can briefly sum up what we have just discussed as we did at the end of \Go{en-B3-s1}{§ 1}.

This now raises a question of importance for the theory of functions.

Suppose the region of convergence of the series we are considering consists of several pieces \((A_1,A_2,\ldots)\). It is possible that in these pieces the series represents branches of one and the same monogenic function. The question now is whether this is so in every case. If the answer has to be no, as in fact it does, we have proved \Sp{that the concept of a monogenic function of a complex variable does not coincide entirely with the concept of a dependence expressible by (arithmetic) operations on quantities.}\Fn{\Sp{Riemann} stated the contrary (Grundlagen für die allgemeine Theorie der Functionen einer complexen Grösse, § 19, at the end). I may add that a function of a complex argument as \Sp{Riemann} defines it is always a monogenic function as well.} But it then follows that we cannot apply several of the most important theorems of the more recent theory of functions without further qualification to expressions which are functions of a complex variable in the sense of the older analysts (\Sp{Euler}, \Sp{Lagrange} and others)\Fn{If, for example, we are given two expressions
\[\sum_{\nu=0}^{\infty}f_{\nu}(x),\quad \sum_{\nu=0}^{\infty}\overline{f}_{\nu}(x)\]
of the kind considered here and can show that near a certain point interior to the regions of convergence of both there are infinitely many values of \(x\) for which the expressions have equal values, this establishes that the equation
\[\sum_{\nu=0}^{\infty}f_{\nu}(x)=\sum_{\nu=0}^{\infty}\overline{f}_{\nu}(x)\]
holds in a certain connected region of the variable \(x\). But we cannot assert that it holds at every point of the common region of convergence of the two series unless we can show that both expressions are monogenic functions in this region.}.

\NFolio{WE86}{80}Years ago I found --- and mentioned in my lectures --- that the series cited above
\[F(x)=\sum_{\nu=0}^{\infty}\left(\frac{1}{x^{\nu}+x^{-\nu}}\right)\]
whose region of convergence consists of two pieces, represents two different monogenic functions, each in its entirety.

In fact, let \(x_0\) be any value of \(x\) whose absolute value is \(1\). Then we can show --- with the help of theorems furnished by the theory of the linear transformation of the elliptic \(\vartheta\)-functions --- that in every neighborhood of \(x_0\), however small, we can find, both among the values of \(x\) for which \(|x|<1\) and among those for which \(|x|>1\), values for which the absolute value of \(F(x)\) exceeds any quantity we please. It follows at once that in each of the two pieces of its region of convergence the series represents a function that cannot be continued beyond the boundary of the piece.

And yet, though this one example was enough to settle the question, one doubt remained.

The two functions expressed by the series just cited are very simply related, for
\[F(x^{-1})=F(x).\]
So I could hardly help wondering whether in general, when an arithmetic expression \(F(x)\) represents different monogenic functions of the complex variable \(x\) in different parts of its region of validity, there might be some necessary connection between them such that the properties of one determined those of the others as well. If this were so, it would follow that the concept of a monogenic function would have to be extended.

To remove all doubt on this point I set myself the problem of forming an expression
\[F(x)=\sum_{\nu=0}^{\infty}f_{\nu}(x)\]
of the kind assumed here that would satisfy the following conditions. The region of convergence of the series is to consist of \(n\) pieces \NFolio{WE86}{81}\((A_1,A_2,\ldots A_n)\) as defined above, and \(F(x)\) is to be equal to \(F_1(x)\) in \(A_1\), to \(F_2(x)\) in \(A_2\), \(\ldots\) to \(F_n(x)\) in \(A_n\), where \(F_1(x)\), \(F_2(x)\), \(\ldots\) \(F_n(x)\) denote single-valued monogenic functions \Sp{to be chosen at will}, defined throughout the domain of the variable \(x\) with the exception of isolated points.

To solve this problem I first construct an expression of the form indicated which converges uniformly near every point where the real part of \(x\) is different from zero and has the value
\[+1\text{ or }-1\]
according as the real part of \(x\) is positive or negative. Formulas that occur in the theory of elliptic functions lead to such an expression. In the derivation that follows, however, I have deliberately assumed nothing from that theory.

\Head{\SecKey{B3-s4}4.}
Choose two finite nonzero complex quantities \((\omega,\omega')\) so that the real part of the quotient
\[\frac{\omega'}{\omega i}\]
is different from zero, and let \(\nu\), \(\nu'\) range without restriction over the integers. Then, as is well known, the sum
\[\sum'_{\nu,\nu'}\left|2\nu\omega+2\nu'\omega'\right|^{-3}\]
has a finite value if in summing we omit the term in which \(\nu\), \(\nu'\) are both zero\Fn{Here and below the sign (\('\)) attached to the \(\Sigma\) is to indicate that among the possible values of the expression under the summation sign there is one that is \(=\infty\) and must be omitted in summing.}. Hence --- as I showed in \Go{en-B1-s2}{§ 2} of my paper on single-valued functions --- the series
\[\frac{1}{u}+\sum'_{\nu,\nu'}\left\{\frac{1}{u-2\nu\omega-2\nu'\omega'}\left(\frac{u}{2\nu\omega+2\nu'\omega'}\right)^{2}\right\}\]
\NFolio{WE86}{82}which has the same value however its terms are arranged, represents a single-valued analytic function of the variable \(u\) with \(\infty\) as its one essential singular point. Let us denote this function here by
\[\psi(u,\omega,\omega').\]

With the help of the familiar equations
\[\begin{aligned}\pi\operatorname{ctg}u\pi&=\frac{1}{u}+\sum'_{\nu}\left(\frac{1}{u-\nu}+\frac{1}{\nu}\right),\\ \pi(\operatorname{ctg}u\pi-\operatorname{cotg}a\pi)&=\sum_{\nu}\left(\frac{1}{u-\nu}-\frac{1}{a-\nu}\right),\text{ if }a\text{ is not an integer},\\ \left(\frac{\pi}{\sin u\pi}\right)^{2}&=\sum_{\nu}\frac{1}{(u-\nu)^{2}},\\ \frac{\pi^{2}}{3}&=\sum'_{\nu}\frac{1}{\nu^{2}}\end{aligned}\]
we can transform the preceding expression for \(\psi(u,\omega,\omega')\) as follows.

We have
\[\psi(u,\omega,\omega')=\frac{1}{u}+\sum'_{\nu,\nu'}\left(\frac{1}{u-2\nu\omega-2\nu'\omega'}+\frac{1}{2\nu\omega+2\nu'\omega'}+\frac{u}{(2\nu\omega+2\nu'\omega')^{2}}\right).\]
The sum of all the terms of this series in which \(\nu'=0\) is
\[\frac{1}{2\omega}\left\{\frac{2\omega}{u}+\sum'_{\nu}\left(\frac{1}{\frac{u}{2\omega}-\nu}+\frac{1}{\nu}\right)\right\}+\frac{u}{4\omega^{2}}\sum'_{\nu}\frac{1}{\nu^{2}}=\frac{\pi}{2\omega}\operatorname{ctg}\frac{u\pi}{2\omega}+\frac{\pi^{2}}{12\omega^{2}}u.\]
Further, the sum of all the terms in which \(\nu'\) has a fixed nonzero value is
\[\begin{aligned}&\frac{1}{2\omega}\sum_{\nu}\left(\frac{1}{\frac{u-2\nu'\omega'}{2\omega}-\nu}-\frac{1}{-\frac{\nu'\omega'}{\omega}-\nu}\right)+\frac{u}{4\omega^{2}}\sum_{\nu}\left(\frac{1}{\frac{\nu'\omega'}{\omega}+\nu}\right)^{2}\\ &=\frac{\pi}{2\omega}\left(\operatorname{ctg}\frac{u-2\nu'\omega'}{2\omega}\pi+\operatorname{ctg}\frac{\nu'\omega'}{\omega}\pi\right)+\frac{\pi^{2}u}{4\omega^{2}\sin^{2}\left(\frac{\nu'\omega'}{\omega}\pi\right)}.\end{aligned}\]
\NFolio{WE86}{83}Thus we have
\[\begin{aligned} \psi(u, \omega, \omega') = {} & \frac{\pi}{2\omega} \operatorname{ctg} \frac{u\pi}{2\omega} + \frac{\pi}{2\omega} \sum'_{\nu'} \left( \operatorname{ctg} \frac{u-2\nu'\omega'}{2\omega} \pi + \operatorname{ctg} \frac{\nu'\omega'}{\omega} \pi \right) \\ & + \left( \frac{1}{3} + \sum'_{\nu'} \sin^{-2} \left( \frac{\nu'\omega'}{\omega} \pi \right) \right)\cdot \frac{u\pi^{2}}{4\omega^{2}} \end{aligned}\]
or, if we take \(n\) to be a positive integer and put
\[\eta = \frac{\pi^{2}}{\omega} \left( \frac{1}{12} + \frac{1}{2} \sum_{n=1}^{\infty} \sin^{-2} \left( \frac{n\omega'}{\omega} \pi \right) \right)\]
we may also write
\[\psi(u, \omega, \omega') = \frac{\eta u}{\omega} + \frac{\pi}{2\omega} \operatorname{ctg} \frac{u\pi}{2\omega} + \frac{\pi}{2\omega} \sum_{n=1}^{\infty} \left( \operatorname{ctg} \frac{u-2n\omega'}{2\omega} \pi + \operatorname{ctg} \frac{u+2n\omega'}{2\omega} \pi \right).\]
From this equation we find
\[\psi(u+2\omega, \omega, \omega') = \psi(u, \omega, \omega') + 2\eta.\]
Putting \(u=-\omega\) and observing that \(\psi(u, \omega, \omega')\) is an odd function of \(u\) and is not \(=\infty\) for \(u=-\omega\), we get from the last equation
\[\eta = \psi(\omega, \omega, \omega')\]
and so, on putting
\[u = \omega'\]
in the equation before it, we find
\[\begin{aligned} & \omega'\psi(\omega, \omega, \omega') - \omega\psi(\omega', \omega, \omega') \\ & = -\frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{2\omega} + \frac{\pi}{2} \sum_{n=1}^{\infty} \left( \operatorname{ctg} \frac{(2n-1)\omega'}{2\omega} \pi - \operatorname{ctg} \frac{(2n+1)\omega'}{2\omega} \pi \right). \end{aligned}\]
But for any positive integer \(m\) we have
\[-\frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{2\omega} + \frac{\pi}{2} \sum_{n=1}^{m} \left( \operatorname{ctg} \frac{(2n-1)\omega'}{2\omega} \pi - \operatorname{ctg} \frac{(2n+1)\omega'}{2\omega} \pi \right) = -\frac{\pi}{2} \operatorname{ctg} \frac{(2m+1)\omega'}{2\omega} \pi\]
\NFolio{WE86}{84}hence the expression on the right of the preceding equation is equal to the limit approached by
\[-\frac{\pi}{2} \operatorname{ctg} \frac{(2m+1)\omega'}{2\omega} \pi = \frac{e^{\frac{(2m+1)\omega'}{2\omega i}\pi} + e^{-\frac{(2m+1)\omega'}{2\omega i}\pi}}{e^{\frac{(2m+1)\omega'}{2\omega i}\pi} - e^{-\frac{(2m+1)\omega'}{2\omega i}\pi}} \cdot \frac{\pi i}{2}\]
as \(m\) becomes infinitely large. Now this limit has the value
\[\frac{\pi i}{2} \text{ or } -\frac{\pi i}{2}\]
according as the real part of \(\frac{\omega'}{\omega i}\) is positive or negative.

Further, the original expression for \(\psi(u, \omega, \omega')\) does not change if we simultaneously substitute
\[\nu' \text{ for } \nu, \text{ and } -\nu \text{ for } \nu'\]
and so gives the equation
\[\psi(u, \omega, \omega') = \psi(u, \omega', -\omega).\]
We therefore have
\[\omega'\psi(\omega, \omega, \omega') - \omega\psi(\omega', \omega', -\omega) = \pm \frac{\pi i}{2}\]
where the upper or the lower sign applies according as the real part of \(\frac{\omega'}{\omega i}\) is positive or negative.

Further, for any quantity \(c\) we have the equation
\[\psi(u, \omega, \omega') = c\psi(cu, c\omega, c\omega')\]
from which, on putting \(c = \frac{1}{\omega}\), we find
\[\psi(\omega, \omega, \omega') = \frac{1}{\omega} \psi\left(1, 1, \frac{\omega'}{\omega}\right).\]
Similarly
\[\psi(\omega', \omega', -\omega) = \frac{1}{\omega'} \psi\left(1, 1, -\frac{\omega}{\omega'}\right)\]
and so we have
\[\frac{\omega'}{\omega i} \psi\left(1, 1, \frac{\omega'}{\omega}\right) + \frac{\omega i}{\omega'} \psi\left(1, 1, -\frac{\omega}{\omega'}\right) = \pm \frac{\pi}{2}.\]
\NFolio{WE86}{85}If we now put
\[\frac{\omega'}{\omega i} = x\]
so that \(x\) is a complex quantity that can take any value whose real part is different from zero, and put
\[\chi(x) = \frac{2x}{\pi} \psi(1, 1, xi) + \frac{2}{\pi x} \psi\left(1, 1, \frac{i}{x}\right)\]
\Sp{then}
\[\begin{aligned} \chi(x) = \frac{2}{\pi} (x+x^{-1}) & + \frac{2}{\pi} \sum'_{\nu, \nu'} \left( \frac{x}{(1-2\nu-2\nu'xi)(2\nu+2\nu'xi)^{2}} \right) \\ & + \frac{2}{\pi} \sum'_{\nu, \nu'} \left( \frac{x^{-1}}{(1-2\nu-2\nu'x^{-1}i)(2\nu+2\nu'x^{-1}i)^{2}} \right) \end{aligned}\]
\Sp{is an expression in the form of an infinite series all of whose terms are rational functions of \(x\), and has the value}
\[+1 \text{ or } -1\]
\Sp{according as the real part of \(x\) is positive or negative.}

Now in the domain of the quantity \(x\) take a region \((X)\) lying entirely in the finite part of the plane, such that the real part of \(x\) vanishes neither in its interior nor on its boundary. It is then easy to show \Sp{that the preceding series converges unconditionally and uniformly within this region.}

Put
\[w = 2\nu + 2\nu'xi\]
so that
\[\psi(1, 1, xi) = 1 + \sum'_{\nu, \nu'} \frac{1}{(1-w)w^{2}}.\]
Now let \(k\) denote the least possible absolute value of the quantity
\[\varepsilon + \varepsilon'(\xi + \xi'i)i\]
for real values of the variables \(\varepsilon\), \(\varepsilon'\), \(\xi\), \(\xi'\) subject to the conditions that
\[\varepsilon\varepsilon + \varepsilon'\varepsilon' = 1\]
\NFolio{WE86}{86}and that \(\xi+\xi'i\) lie in the interior or on the boundary of \(X\). Then \(k\) is different from zero and we have
\[\begin{aligned} |w| & \geqq 2k\sqrt{\nu\nu+\nu'\nu'} \\ |1-w| & \geqq k\sqrt{(2\nu-1)^{2}+4\nu'\nu'} \end{aligned}\]
for every value of \(x\) not outside the region \(X\). But for every integer \(\nu\) we have
\[(2\nu-1)^{2} \geqq \nu^{2}\]
hence
\[(2\nu-1)^{2}+4\nu'\nu' \geqq \nu\nu+\nu'\nu'\]
and so
\[\left| \frac{1}{(1-w)w^{2}} \right| \leqq \frac{(\nu\nu+\nu'\nu')^{-\frac{3}{2}}}{4k^{3}}.\]
Thus each term of the series representing \(\psi(1, 1, xi)\) is smaller in absolute value than, or at most equal to, the corresponding term of the series
\[1 + \sum'_{\nu, \nu'} \frac{(\nu\nu+\nu'\nu')^{-\frac{3}{2}}}{4k^{3}}\]
which is known to have a finite sum. This proves that the first series converges unconditionally and uniformly for the values of \(x\) belonging to the region \(X\).

But when we take \(x\) in \(X\), the region of the quantity \(\frac{1}{x}\) is likewise such that the real part of \(\frac{1}{x}\) vanishes neither in its interior nor on its boundary. Hence the expression for \(\psi\left(1, 1, \frac{i}{x}\right)\) also converges unconditionally and uniformly for the values of \(x\) belonging to the region in question. The same therefore holds for the series representing \(\chi(x)\).

I may add that since the series \(\psi(1, 1, xi)\) converges unconditionally, we can combine into one term any two terms in which \(\nu\) has the same value and \(\nu'\) opposite values. If \(n\) denotes a positive integer, this gives us
\[\psi(1, 1, xi) = 1 + \sum'_{\nu} \frac{1}{4\nu^{2}(1-2\nu)} + \frac{1}{2} \sum_{n, \nu} \left\{ \frac{(6\nu-1)n^{2}x^{2}-(2\nu-1)\nu^{2}}{(4n^{2}x^{2}+(2\nu-1)^{2})(n^{2}x^{2}+\nu^{2})^{2}} \right\}.\]
\NFolio{WE86}{87}The terms of the series in this new form are rational functions of \(x\) with rational coefficients, and become infinitely large only for values of \(x\) whose real part is zero. We can therefore express \(\chi(x)\) too as a sum of terms of the same kind.

\Head{\SecKey{B3-s5}5.}
Now let \(x'\) be any rational function of \(x\) and put
\[\chi_{1}(x) = \chi(x')\]
so that \(\chi_{1}(x)\) too is a sum of infinitely many rational functions of the variable \(x\). In the plane of the latter quantity the values for which the real part of \(x'\) vanishes are then represented by a real algebraic curve which divides the plane into several pieces in such a way that the real part of \(x'\) is everywhere positive in some and everywhere negative in the others. Thus \(\chi_{1}(x)\) has the value \(+1\) throughout the former and the value \(-1\) throughout the latter.

If, for example, we take
\[x' = \frac{\alpha x+\beta}{\gamma x+\delta}\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are constants whose choice is subject only to the restriction that \(\alpha\delta-\beta\gamma\) must be different from zero, the curve in question is, as we know, a circle\Fn{This holds in general if we count a straight line extending indefinitely in both directions as a circle of infinitely large radius.}, and we can determine \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) so that this circle is a given one and the real part of \(x'\) has a prescribed sign at a given point.

Now let \(F_{1}(x)\), \(F_{2}(x)\) be any two single-valued functions of \(x\) with a finite number of essential singular points. Then if we put
\[\chi_{1}(x) = \chi\left(\frac{\alpha x+\beta}{\gamma x+\delta}\right)\]
\[\mathfrak{F}_{0}(x) = \frac{F_{1}(x)+F_{2}(x)}{2}, \quad \mathfrak{F}_{1}(x) = \frac{F_{1}(x)-F_{2}(x)}{2}\]
\NFolio{WE86}{88}we can transform the expression
\[\mathfrak{F}_{0}(x) + \mathfrak{F}_{1}(x)\chi_{1}(x)\]
into an infinite series whose terms are rational functions of \(x\), and this series represents the function \(F_{1}(x)\) in one of the two parts into which the circle in question divides the domain of the variable \(x\), and the function \(F_{2}(x)\) in the other.

Further, in the plane of the quantity \(x\) choose any number of circles (or straight lines extending indefinitely in both directions) at will:
\[K', K'', \ldots K^{(r)}\]
and determine \(r\) linear functions of \(x\)
\[x', x'', \ldots x^{(r)}\]
so that the real part of \(x^{(\lambda)}\) vanishes on the curve \(K^{(\lambda)}\). These curves then divide the plane into a certain number of pieces in such a way that the real part of each function \(x^{(\lambda)}\) has the same sign throughout any one piece. If now
\[\mathfrak{F}_{0}(x), \mathfrak{F}_{1}(x), \ldots \mathfrak{F}_{r}(x)\]
are single-valued functions of \(x\) with a finite number of essential singular points and we put
\[\chi_{\lambda}(x) = \chi(x^{(\lambda)}), \quad (\lambda = 1, \ldots r)\]
we can likewise transform the expression
\[\mathfrak{F}_{0}(x) + \mathfrak{F}_{1}(x)\chi_{1}(x) + \mathfrak{F}_{2}(x)\chi_{2}(x) + \cdots + \mathfrak{F}_{r}(x)\chi_{r}(x)\]
into an infinite series whose terms are rational functions of \(x\). This series then has the peculiarity that while it represents a branch of a definite monogenic function within each of the pieces into which the plane is divided, it represents branches of different functions in different pieces.

If, for example, \(K'\), \(K''\), \(\ldots\) \(K^{(r)}\) are circles none of which encloses another, they divide the plane into \((r+1)\) pieces. \NFolio{WE86}{89}And if we determine the function \(x^{(\lambda)}\)\Fn{If \(r_{\lambda}\) is the radius of the circle \(K^{(\lambda)}\) and \(a_{\lambda}\) the value of \(x\) at its center, we can put
\[x^{(\lambda)} = \frac{r_{\lambda}-a_{\lambda}+x}{r_{\lambda}+a_{\lambda}-x}\]
} so that its real part is positive at the center of \(K^{(\lambda)}\), the expression
\[F_{r+1}(x) + \frac{1}{2} \sum_{\lambda=1}^{r} \left(1+\chi_{\lambda}(x)\right)\left(F_{\lambda}(x)-F_{r+1}(x)\right)\]
which agrees with the preceding one if by \(F_{1}(x)\), \(F_{2}(x)\), \(\ldots\) \(F_{r+1}(x)\) we again mean single-valued functions with a finite number of essential singular points, gives a series with the peculiarity in question. For when we take \(x\) inside the disc bounded by \(K^{(\lambda)}\), the series is equal to \(F_{\lambda}(x)\), and when \(x\) lies outside all these discs it is equal to \(F_{r+1}(x)\). Thus within each of the \((r+1)\) pieces into which the plane is divided it represents a branch of a function of the kind assumed here, chosen at will.

We get another example if we take the circles \(K'\), \(K''\), \(\ldots\) \(K^{(r)}\) so that each of the first \((r-1)\) is enclosed by the next. They too then divide the plane into \((r+1)\) pieces. For the expression
\[\frac{1}{2}\left(F_{1}(x)+F_{r+1}(x)\right) + \frac{1}{2} \sum_{\lambda=1}^{r} \left(F_{\lambda}(x)-F_{\lambda+1}(x)\right)\chi_{\lambda}(x)\]
then has the property that within each of these pieces it is equal to one of the functions \(F_{1}(x)\), \(F_{2}(x)\), \(\ldots\) \(F_{r+1}(x)\). (A special case is that in which \(r\) parallel straight lines take the place of the \(r\) circles.) Further, if we exclude from the domain of the variable \(x\) all negative values (including \(0\)), there are, as is well known\Fn{See the papers by \Sp{Thomé} on \Sp{Gauss}'s continued fractions and on series in spherical functions in vols. 66 and 67 of \Sp{Borchardt}'s Journal.}, infinite series composed of rational functions of \(x\) which represent one-valued branches of certain many-valued functions, such as \(\log x\), \(x^{m}\) (where \(m\) is an arbitrary constant), and converge uniformly near every point other than those excluded. Now in the expression
\[\mathfrak{F}_{0}(x) + \mathfrak{F}_{1}(x)\chi_{1}(x) + \mathfrak{F}_{2}(x)\chi_{2}(x) + \cdots + \mathfrak{F}_{r}(x)\chi_{r}(x)\]
\NFolio{WE86}{90}\(\mathfrak{F}_{0}(x)\), \(\mathfrak{F}_{1}(x)\), \(\mathfrak{F}_{2}(x)\), \(\ldots\) \(\mathfrak{F}_{r}(x)\) may also be series of this kind. We then get from it a series likewise formed of rational functions which, in each of the pieces into which the curves \(K^{(\lambda)}\) and the interval of negative values divide the domain of \(x\), represents a one-valued branch of a many-valued monogenic function, but in different pieces generally represents branches of different functions.

These examples show clearly enough how we must answer the question raised at the end of \Go{en-B3-s3}{§ 3}:

\Sp{If the region of convergence of a series whose terms are rational functions of a variable \(x\) can be divided into several pieces in such a way that the series converges uniformly near every point in the interior of any such piece, then in each piece it represents a one-valued branch of a monogenic function of \(x\), but in different pieces it need not represent branches of one and the same function.}

\Head{\SecKey{B3-s6}6.}
In my lectures on the elements of the theory of functions I have from the start stressed two theorems at variance with the views generally held, namely:

1) that for a function of a \Sp{real} argument we \Sp{cannot infer} \Sp{from its continuity} that it has \Sp{a definite differential quotient} at even a single point, much less a derivative that is itself continuous, if only on intervals;

2) that a function of a \Sp{complex} argument defined for a bounded region of the argument \Sp{cannot always} be \Sp{continued} beyond the boundaries of this region. In other words, there are monogenic functions of one variable with the peculiarity that, in the plane of the variable, the points at which the function cannot be defined are not merely isolated but also form lines and \Sp{areas}.

Since we have been speaking of functions of a complex variable with the peculiarity mentioned under (2), I should like to take this opportunity to give an example of such a function that is easy to treat.

\NFolio{WE86}{91}Suppose the radius of the disc of convergence of an ordinary power series
\[\sum_{\nu=0}^{\infty} A_{\nu}x^{\nu}\]
is \(1\), but that the series also converges unconditionally and uniformly for all values of \(x\) whose absolute value is \(1\), so that if \(t\) is a real variable,
\[\sum_{\nu=0}^{\infty} A_{\nu}e^{\nu ti}\]
is a continuous function of \(t\).

Take any point \(x_{0}\) in the interior of the disc of convergence of the series and transform the given series into a power series \(\mathfrak{P}(x-x_{0})\). If \(r_{0}\) is the absolute value of \(x_{0}\), the radius of the disc of convergence of the series \(\mathfrak{P}(x-x_{0})\) cannot be less than \(1-r_{0}\), but it may well be greater. In the latter case a stretch of the boundary of the disc of convergence of the given series lies entirely within the disc of convergence of \(\mathfrak{P}(x-x_{0})\), and if we have
\[\frac{x_{0}}{r_{0}} = e^{t_{0}i} \text{ and put } x_{t} = e^{ti},\]
the equation
\[\sum_{\nu=0}^{\infty} A_{\nu}e^{\nu ti} = \mathfrak{P}(x_{t}-x_{0}).\]
holds for all values of \(t\) between two definite limits \((t_{0}-\tau, t_{0}+\tau)\). But \(\mathfrak{P}(x-x_{0})\), considered as a function of \(x\), has derivatives of every order, and so the same holds for \(\mathfrak{P}(x_{t}-x_{0})\), considered as a function of \(t\), for values of this quantity between \(t_{0}-\tau\) and \(t_{0}+\tau\). It follows that if in a particular case we can prove that the function
\[\sum_{\nu=0}^{\infty} A_{\nu}e^{\nu ti}\]
has no interval of the variable \(t\) on which it has derivatives of every order, we must conclude that, however we choose \(x_{0}\), the disc of convergence of the series \(\mathfrak{P}(x-x_{0})\) lies entirely within the disc of convergence of the given series, and hence that the function represented by \NFolio{WE86}{92}the latter cannot be continued beyond its disc of convergence.

Now let \(a\) be an odd positive integer, \(b\) a positive quantity that is \(<1\), and \(a_{\nu}=a^{\nu}\). Then the series
\[\sum_{\nu=0}^{\infty} b^{\nu}x^{a_{\nu}}\]
satisfies the conditions laid down above for the series we were considering. Now I have proved\Fn{Mr. P. \Sp{du Bois-Reymond}, to whom I had sent this proof by letter, published it in vol. 79 of \Sp{Borchardt}'s Journal, p. 30. (I take this opportunity to correct two misprints in the place cited. Line 10 from the top should read ``\(x_{0}\)'' in place of ``\(a_{0}\)'', and line 4 from the bottom ``\Sp{also}'' in place of ``\Sp{not}''.)} that the function
\[\sum_{\nu=0}^{\infty} b^{\nu} \cos a_{\nu}t\]
as soon as \(ab>1+\frac{3}{2}\pi\), has a definite differential quotient for no value of \(t\). Thus if \(ab>1+\frac{3}{2}\pi\) the series
\[\sum_{\nu=0}^{\infty} b^{\nu}x^{a_{\nu}}\]
defines a function that cannot be continued beyond the region of convergence of the series and so exists only for those values of \(x\) whose absolute value does not exceed unity.

It is easy to give countless other power series of the same kind as the preceding one, and even to show that for a region of the variable \(x\) bounded in any way we please there exist functions of this variable which cannot be continued beyond that region. I will not go into this here, however.

In closing I may add that for more complicated arithmetic forms suitable for expressing single-valued monogenic functions of one or more variables or one-valued branches of such functions, we can likewise make investigations analogous to the one carried out here for one of the simplest forms, with similar results.

\NFolio{WE86}{93}\Head{\HeadMark{B3-h501}{Notes. 1. On p. 74, Line 8 from the Bottom}Notes.\NL 1. On p. 74, Line 8 from the Bottom.}
In my lectures I give a very simple proof of the important theorem cited here.

I first consider a power series \(P(x)\) containing only a \Sp{finite} number of terms and hence of the form
\[P(x) = \sum_{\nu=-m}^{\nu=+m} A_{\nu}x^{\nu}\]
where \(m\) denotes a positive integer.

Let \(\xi\) be a fixed quantity whose absolute value is \(1\), chosen subject only to the restriction that \(\xi^{\nu}\), when \(\nu\) is any of the numbers \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm m\), must be different from \(1\). Further, let \(r\) be any positive quantity. Then if we give the variable \(x\) only values whose absolute value is \(r\), there is a finite least upper bound for the absolute value of \(P(x)\), which we will denote by \(G\). We then have, for any positive integer \(l\),
\[\left| \frac{1}{l} \sum_{\lambda=0}^{l-1} P(r\xi^{\lambda}) \right| \leqq G.\]

But we have
\[\begin{aligned} \frac{1}{l} \sum_{\lambda=0}^{l-1} P(r\xi^{\lambda}) & = \sum_{\nu=-m}^{\nu=+m} \sum_{\lambda=0}^{l-1} \left( \frac{1}{l} A_{\nu}r^{\nu}\xi^{\nu\lambda} \right) \\ & = A_{0} + \frac{1}{l} \sum'_{\nu} A_{\nu} \frac{1-\xi^{l\nu}}{1-\xi^{\nu}} r^{\nu}, \end{aligned}\]
where in the summation indicated by the sign \(\sum'\) we are to give \(\nu\) all values from \(-m\) to \(+m\), \Sp{excluding zero}. Now given any positive quantity \(\delta\), however small, we can take \(l\) so large that the absolute value of
\[\frac{1}{l} \sum'_{\nu} A_{\nu} \frac{1-\xi^{l\nu}}{1-\xi^{\nu}} r^{\nu}\]
\NFolio{WE86}{94}becomes less than \(\delta\). We then have
\[|A_{0}| < G+\delta\]
and hence
\[|A_{0}| \leqq G.\]
Now let
\[P(x) = \sum_{\nu=-\infty}^{\nu=+\infty} A_{\nu}x^{\nu}\]
be any power series converging for every value of \(x\) whose absolute value lies between two definite limits \(R\), \(R'\). Then if \(r\) is a positive quantity lying \Sp{between} \(R\) and \(R'\) but otherwise chosen at will, there is again a finite least upper bound for the absolute value of \(P(x)\) when we give the variable \(x\) only values whose absolute value is \(r\). Let us denote it by \(g\). Further, given any positive quantity \(\delta\), however small, we can determine a number \(m\) so that for every value of \(x\) for which \(|x|=r\),
\[\left| \sum_{\nu=-m-1}^{\nu=-\infty} A_{\nu}x^{\nu} \right| < \frac{1}{2}\delta, \quad \left| \sum_{\nu=m+1}^{\nu=\infty} A_{\nu}x^{\nu} \right| < \frac{1}{2}\delta.\]
We then have
\[\left| \sum_{\nu=-m}^{\nu=+m} A_{\nu}x^{\nu} \right| < g+\delta\]
hence, by what we have proved,
\[|A_{0}| < g+\delta\]
and so
\[|A_{0}| \leqq g.\]
If now we replace \(P(x)\) by the series \(x^{-\mu}P(x)\), where \(\mu\) denotes any integer, then \(gr^{-\mu}\) is the least upper bound for the absolute value of \(x^{-\mu}P(x)\) when we give the quantity \(x\) only values whose absolute value is \(r\). Thus we have
\[|A_{\mu}| \leqq gr^{-\mu}\]
as was to be proved.

An analogous theorem holds for power series in several variables and can be proved by just as elementary means as the preceding one.

\NFolio{WE86}{95}\Head{\HeadMark{B3-h507}{2. On p. 81, Line 9 from the Bottom}2. On p. 81, Line 9 from the Bottom.}
Suppose \(\omega\), \(\omega'\) are two complex quantities for which the real part of \(\frac{\omega'}{\omega i}\) is \Sp{positive}, and let \(e_{1}\), \(e_{2}\), \(e_{3}\) denote the values taken by the function \(\wp(u\,|\,\omega,\penalty300  \omega')\) for \(u=\omega\), \(\omega+\omega'\), \(\omega'\), respectively. Then we have\Fn{See the ``Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen, herausgegeben von H. A. \Sp{Schwarz}'', p. 43.}
\[\left(\frac{2\omega}{\pi}\right)^{2}\cdot (e_{1}-e_{3}) = (1+2h+2h^{4}+2h^{9}+\cdots)^{4}\]
where
\[h = e^{-\frac{\omega'\pi}{\omega i}}.\]
If we now choose four integers \(p\), \(q\), \(p'\), \(q'\) satisfying the relation
\[pq'-p'q = 1\]
and put
\[\tilde{\omega} = p\omega+q\omega', \quad \tilde{\omega}' = p'\omega+q'\omega', \quad h_{1} = e^{-\frac{\tilde{\omega}'\pi}{\tilde{\omega}i}}\]
then, if \(p'\), \(q\) are both even and hence \(p\), \(q'\) both odd, we also have
\[\wp(\tilde{\omega}\,|\,\omega, \omega') = e_{1}, \quad \wp(\tilde{\omega}+\tilde{\omega}'\,|\,\omega, \omega') = e_{2}, \quad \wp(\tilde{\omega}'\,|\,\omega, \omega') = e_{3}\]
and the equation
\[\left(\frac{2\tilde{\omega}}{\pi}\right)^{2}\cdot (e_{1}-e_{3}) = (1+2h_{1}+2h_{1}^{4}+2h_{1}^{9}+\cdots)^{4}\]
holds. Thus we have
\[\left(1+2\sum_{\nu=1}^{\infty} h_{1}^{\nu\nu}\right)^{4} = \left(p+q\frac{\omega'}{\omega}\right)^{2} \cdot \left(1+2\sum_{\nu=1}^{\infty} h^{\nu\nu}\right)^{4}.\]
Now if \(t\) is a \Sp{positive} quantity and we put
\[\omega = \frac{1}{2}, \quad \omega' = \frac{1}{2}ti\]
then
\[\operatorname*{Lim.}_{t=\infty} h = \operatorname*{Lim.}_{t=\infty} e^{-t\pi} = 0\]
\[\operatorname*{Lim.}_{t=\infty} h_{1} = \operatorname*{Lim.}_{t=\infty} e^{\frac{p'+q'ti}{p+qti}\pi i} = e^{\frac{q'}{q}\pi i}\]
\NFolio{WE86}{96}so if \(x\) denotes a variable whose absolute value is less than \(1\), it follows from the preceding equation that the absolute value of the sum
\[1+2\sum_{\nu=1}^{\infty} x^{\nu\nu}\]
becomes infinitely large as \(x\) approaches the limiting value
\[e^{\frac{q'}{q}\pi i}\]
along a certain path. Now for any fixed quantity \(x_{0}\) of absolute value \(1\) we can choose the numbers \(p\), \(q\), \(p'\), \(q'\) so that they satisfy the conditions stated and, in addition, make the absolute value of the difference
\[e^{\frac{q'}{q}\pi i}-x_{0}\]
as small as we please. \Sp{Thus in every neighborhood of \(x_{0}\), however small, there are values of the variable \(x\) for which the absolute value of}
\[1+2\sum_{\nu=1}^{\infty} x^{\nu\nu}\]
\Sp{is greater than any positive quantity we please to assign.}

What I said in the text about the expression
\[F(x) = \sum_{\nu=1}^{\infty} \left(\frac{1}{x^{\nu}+x^{-\nu}}\right)\]
now follows at once, since for the values of \(x\) whose absolute value is less than \(1\) the equation
\[1+4F(x) = \left(1+2\sum_{\nu=1}^{\infty} x^{\nu\nu}\right)^{2}\]
holds\Fn{Fund. nov. § 40, Eq. (4.) and § 95, Eq. (6.).}.

I have this further remark to make:

Let \(\tau\) be a quantity whose second coordinate is different from zero, and put
\[x = e^{\tau\pi i}, \quad 1+4F(x) = \varphi(\tau)\]
\NFolio{WE86}{97}then if the second coordinate of \(\tau\) is positive, we have
\[\varphi(\tau) = \vartheta_{3}^{2}(0\,|\,\tau)\]
which gives the relation
\[\varphi(\tau) = \frac{i}{\tau}\varphi\left(-\frac{1}{\tau}\right).\]
If, on the other hand, the second coordinate of \(\tau\) is \Sp{negative}, we have
\[\varphi(\tau) = \varphi(-\tau) = \frac{i}{-\tau}\varphi\left(\frac{1}{\tau}\right)\]
and so
\[\varphi(\tau) = -\frac{i}{\tau}\varphi\left(-\frac{1}{\tau}\right).\]
Thus the expression
\[\frac{i\varphi\left(-\frac{1}{\tau}\right)}{\varphi(\tau)}\]
is equal to \(\tau\) in one part of its region of validity and to \(-\tau\) in the other. It is therefore not a monogenic function of \(\tau\), and consequently \(F(x)\) is not a monogenic function of \(x\) either.

\Head{\HeadMark{B3-h512}{3. On p. 92, Line 9}3. On p. 92, Line 9.}
I reprint here, without change, the proof just cited from vol. 79 of \Sp{Borchardt}'s Journal.

``Let \(x\) be a \Sp{real} variable, \(a\) an \Sp{odd integer}, \(b\) a \Sp{positive} constant \Sp{less} than \(1\), and
\[f(x) = \sum_{n=0}^{\infty} b^{n} \cos(a^{n}x\pi)\]
then \(f(x)\) is a continuous function, and we can show that as soon as the value of the product \(ab\) exceeds a certain bound, \Sp{it has a definite differential quotient at no point.}

\NFolio{WE86}{98}Let \(x_{0}\) be any fixed value of \(x\) and \(m\) any positive integer. Then there is a definite integer \(\alpha_{m}\) for which the difference
\[a^{m}x_{0}-\alpha_{m}\]
which we will denote by \(x_{m+1}\), is \(>-\frac{1}{2}\) but \(\leqq\frac{1}{2}\).

If we then put
\[x' = \frac{\alpha_{m}-1}{a^{m}}, \quad x'' = \frac{\alpha_{m}+1}{a^{m}}\]
we have
\[x'-x_{0} = -\frac{1+x_{m+1}}{a^{m}}, \quad x''-x_{0} = \frac{1-x_{m+1}}{a^{m}}\]
hence
\[x' < x_{0} < x''.\]
But we can take \(m\) so large that \(x'\), \(x''\) both come as close to \(x_{0}\) as we please.

Now
\[\begin{aligned} \frac{f(x')-f(x_{0})}{x'-x_{0}} = {} & \sum_{n=0}^{\infty} \left( b^{n} \cdot \frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_{0}\pi)}{x'-x_{0}} \right) \\ = {} & \sum_{n=0}^{m-1} \left( (ab)^{n} \cdot \frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_{0}\pi)}{a^{n}(x'-x_{0})} \right) \\ & + \sum_{n=0}^{\infty} \left( b^{m+n} \cdot \frac{\cos(a^{m+n}x'\pi)-\cos(a^{m+n}x_{0}\pi)}{x'-x_{0}} \right). \end{aligned}\]
Since
\[\frac{\cos(a^{n}x'\pi)-\cos(a^{n}x_{0}\pi)}{a^{n}(x'-x_{0})} = -\pi \sin\left(a^{n}\frac{x'+x_{0}}{2}\pi\right) \cdot \frac{\sin\left(a^{n}\frac{x'-x_{0}}{2}\pi\right)}{a^{n}\frac{x'-x_{0}}{2}\pi}\]
and the value of
\[\frac{\sin\left(a^{n}\frac{x'-x_{0}}{2}\pi\right)}{a^{n}\frac{x'-x_{0}}{2}\pi}\]
\NFolio{WE86}{99}always lies between \(-1\) and \(+1\), the first part of this expression is smaller in absolute value than
\[\pi \sum_{n=0}^{m-1} (ab)^{n}\]
hence also smaller than
\[\frac{\pi}{ab-1}(ab)^{m}.\]

Further, since \(a\) is an odd number, we have
\[\begin{aligned} & \cos\left(a^{m+n}x'\pi\right) = \cos\left(a^{n}(\alpha_{m}-1)\pi\right) = -(-1)^{\alpha_{m}}, \\ & \cos\left(a^{m+n}x_{0}\pi\right) = \cos\left(a^{n}\alpha_{m}\pi+a^{n}x_{m+1}\pi\right) = (-1)^{\alpha_{m}} \cos\left(a^{n}x_{m+1}\pi\right), \end{aligned}\]
hence
\[\sum_{n=0}^{\infty} b^{m+n} \cdot \left( \frac{\cos(a^{m+n}x'\pi)-\cos(a^{m+n}x_{0}\pi)}{x'-x_{0}} \right) = (-1)^{\alpha_{m}}(ab)^{m} \sum_{n=0}^{\infty} \frac{1+\cos(a^{n}x_{m+1}\pi)}{1+x_{m+1}} b^{n}.\]
All the terms of the sum
\[\sum_{n=0}^{\infty} \frac{1+\cos(a^{n}x_{m+1}\pi)}{1+x_{m+1}} b^{n}\]
are positive, and the first, since \(\cos(x_{m+1}\pi)\) is not negative and \(1+x_{m+1}\) lies between \(\frac{1}{2}\) and \(\frac{3}{2}\), is not less than \(\frac{2}{3}\).

Accordingly we have
\[\frac{f(x')-f(x_{0})}{x'-x_{0}} = (-1)^{\alpha_{m}}(ab)^{m}\cdot \eta\left(\frac{2}{3}+\varepsilon\frac{\pi}{ab-1}\right)\]
where \(\eta\) denotes a positive quantity that is \(>1\), while \(\varepsilon\) lies between \(-1\) and \(+1\).

Similarly we find
\[\frac{f(x'')-f(x_{0})}{x''-x_{0}} = -(-1)^{\alpha_{m}}(ab)^{m}\cdot \eta_{1}\left(\frac{2}{3}+\varepsilon_{1}\frac{\pi}{ab-1}\right)\]
where \(\eta_{1}\), like \(\eta\), is positive and \(>1\), while \(\varepsilon_{1}\) lies between \(-1\) and \(+1\).

\NFolio{WE86}{100}If we now choose \(a\), \(b\) so that \(ab>1+\frac{3}{2}\pi\) and hence
\[\frac{2}{3} > \frac{\pi}{ab-1}\]
then
\[\frac{f(x')-f(x_{0})}{x'-x_{0}}, \quad \frac{f(x'')-f(x_{0})}{x''-x_{0}}\]
always have \Sp{opposite} signs, but as \(m\) increases indefinitely \Sp{both} become \Sp{infinitely large}.

It follows at once that at the point \((x=x_{0})\) the function \(f(x)\) has neither a definite finite nor even a definite infinitely large differential quotient.''

In vol. 13 of the ``Fortschritte der Mathematik'' I find on p. 335, in a review of Mr. \Sp{Wiener's} paper (published in vol. 90 of Borchardt's Journal) on the function \(f(x)\) considered above, the remark that a thorough geometric and analytic study of the function in question had led Mr. \Sp{Wiener} to the conclusion that one could not in every case uphold the assertion that this function has a definite differential quotient at no point. I gather from this that, in the belief that everybody knew what was required for a continuous function to have a \Sp{definite} differential quotient at a given point, I must after all have been too brief at the close of the above proof. I therefore add the following explanations, which, to be sure, most readers will find superfluous.

For a continuous function \(F(x)\) of the real variable \(x\) to have a \Sp{definite finite} differential quotient at a given point \((x=x_{0})\) it is \Sp{necessary} --- though of course not sufficient --- that \Sp{all} the values the quotient
\[\frac{F(x)-F(x_{0})}{x-x_{0}}\]
can take once an upper bound has been fixed for the absolute value of the difference \(x-x_{0}\) lie between finite bounds. This condition is never fulfilled for the function \(f(x)\) I have given, however we choose \(x_{0}\).

\NFolio{WE86}{101}Further, for \(F(x)\) to have a \Sp{definite infinitely large} differential quotient (\(+\infty\) or \(-\infty\)) for \(x=x_{0}\), it must be possible, once any positive quantity \(g\) is given, to fix an upper bound for the absolute value of \(x-x_{0}\) such that every value the quotient \(\frac{F(x)-F(x_{0})}{x-x_{0}}\) can then take lies in the first case between \(g\) and \(+\infty\) and in the second between \(-g\) and \(-\infty\). A necessary condition, then, for the function to have a definite infinitely large differential quotient at the point \((x=x_{0})\) is that the quotient
\[\frac{F(x)-F(x_{0})}{x-x_{0}}\]
have \Sp{the same} sign for all values of \(x\) belonging to a sufficiently small neighborhood of the point \(x_{0}\). As we have seen, the function \(f(x)\) in question never meets this condition either. I must therefore uphold without reservation the theorem \Sp{that the function I have given has a definite differential quotient at no point}. Mr. \Sp{Wiener's} objections to it, by the way, rest on a misunderstanding that is easily cleared up. It is perfectly consistent with the theorem that for certain values \(x_{0}\) we can determine an infinite sequence of values \(x_{1}\), \(x_{2}\), \(x_{3}\), \(\ldots\) such that \(\operatorname*{Lim.}\limits_{n=\infty} x_{n} = x_{0}\) and at the same time
\[\operatorname*{Lim.}_{n=\infty} \frac{f(x_{n})-f(x_{0})}{x_{n}-x_{0}}\]
has a definite value. But to conclude from this that in such a case \(f(x)\) has a \Sp{definite} differential quotient at the point \((x=x_{0})\) is just as inadmissible as it would be, for example, to claim that the function
\[F(x) = x \sin\left(x+\frac{1}{x}\right)\]
has at the point \((x=0)\) a differential quotient equal to zero because on putting \(x_{n}=\frac{1}{n\pi}\) we find
\[\operatorname*{Lim.}_{n=\infty} x_{n} = 0 \text{ and } \operatorname*{Lim.}_{n=\infty} \frac{F(x_{n})}{x_{n}} = 0.\]

\selectlanguage{english}\frenchspacing
\UnitStart{B4}{No. 5.4}{5.4. Theory of functions, supplement (1881)}
\Source{Berlin: Julius Springer, 1886, pp.~102--104}
\PaperTitle{\NFolio{WE86}{102}``On the Theory of Functions.'' Addendum.}
\Center{(From the Monthly Report of the Academy of Sciences of February 21, 1881.)}
In the paper ``\Sp{Zur Functionenlehre}'' which I presented to the Academy on August 12, 1880, I gave (in \Go{en-B3-s4}{§ 4}) an infinite series formed of rational functions of one variable \(x\), with the peculiarity that it has the value
\[+1 \text{ or } -1\]
according as the real part of \(x\) is positive or negative.

Although this series is simple enough in itself and is perfectly suited to the use I made of it in proving the main theorem in \Go{en-B3-s5}{§ 5} of the paper cited, its derivation is rather involved and presupposes several theorems from the theory of trigonometric functions. I was all the more interested, then, to learn recently by letter from Mr. J. \Sp{Tannery}, professor at the Faculté des sciences\Qm{4}\Qt{4}{``Faculty of Sciences''} in Paris and the translator of my paper into French, that there are exceedingly simple series of a similar kind which not only serve the purpose indicated just as well as mine but also have a substantial advantage over it. To construct them and prove their characteristic property we need only the most elementary theorems of the theory of functions.

\NFolio{WE86}{103}Let me quote the following from Mr. \Sp{Tannery's} letter.

``Take an infinite sequence of positive integers
\[m_{0}, m_{1}, m_{2}, \ldots\]
such that
\[\operatorname*{Lim.}_{n=\infty} m_{n} = \infty\]
then
\[\operatorname*{Lim.}_{n=\infty} \frac{1+x^{m_{n}}}{1-x^{m_{n}}} = \left\{\begin{aligned} & +1, \text{ if } |x|<1, \\ & -1, \text{ if } |x|>1. \end{aligned}\right.\]
But we have
\[\begin{aligned} \frac{1+x^{m_{n}}}{1-x^{m_{n}}} & = \frac{1+x^{m_{0}}}{1-x^{m_{0}}} + \sum_{\nu=1}^{n} \left\{ \frac{1+x^{m_{\nu}}}{1-x^{m_{\nu}}} - \frac{1+x^{m_{\nu-1}}}{1-x^{m_{\nu-1}}} \right\} \\ & = \frac{1+x^{m_{0}}}{1-x^{m_{0}}} + \sum_{\nu=1}^{n} \frac{2x^{m_{\nu-1}}(x^{m_{\nu}-m_{\nu-1}}-1)}{(x^{m_{\nu}}-1)(x^{m_{\nu-1}}-1)}; \end{aligned}\]
so if we put
\[\psi(x) = \frac{1+x^{m_{0}}}{1-x^{m_{0}}} + \sum_{\nu=1}^{\infty} \frac{2x^{m_{\nu-1}}(x^{m_{\nu}-m_{\nu-1}}-1)}{(x^{m_{\nu}}-1)(x^{m_{\nu-1}}-1)}\]
the series on the right of this equation converges for every value of \(x\) whose absolute value is different from \(1\), and has the value
\[+1 \text{ or } -1\]
according as the absolute value of \(x\) is less than or greater than \(1\).

If in the preceding expression for \(\psi(x)\) we put
\[m_{\nu} = 2^{\nu}\]
it takes a particularly simple form. We then have
\[\psi(x) = \frac{1+x}{1-x} + \frac{2x}{x^{2}-1} + \frac{2x^{2}}{x^{4}-1} + \frac{2x^{4}}{x^{8}-1} + \cdots \text{.”}\FnM{en6}\]\par\nobreak \FnT{en6}{It was pointed out to me not long ago that a paper by Mr. E. \Sp{Schröder} dating from 1876 (Schloemilch's Zeitschrift für Math. u. Phys., vol. 22, p. 184) contains the formula
\[\frac{1}{x-x^{-1}} + \frac{1}{x^{2}-x^{-2}} + \frac{1}{x^{4}-x^{-4}} + \frac{1}{x^{8}-x^{-8}} + \cdots = \left\{\begin{aligned} & \frac{x}{x-1}, \text{ if } |x|<1, \\ & \frac{1}{x-1}, \text{ if } |x|>1, \end{aligned}\right.\]
from which the property of the function \(\psi(x)\) proved in the text follows at once in the case where \(m_{\nu}=2^{\nu}\).}

\NFolio{WE86}{104}I have the following to add.

It is immediately clear that the series given by Mr. \Sp{Tannery} converges uniformly near every value of \(x\) whose absolute value is different from \(1\).

Further, if \(x'\) is any rational function of \(x\), the values of the latter quantity for which the absolute value of \(x'\) is \(1\) are represented in its plane by an algebraic curve which divides the plane into several pieces in such a way that the absolute value of \(x'\) is less than \(1\) in some pieces and greater than \(1\) in the others. If then we put
\[\psi(x') = \chi_{1}(x)\]
\(\chi_{1}(x)\) is an expression of the same kind as the one I denoted by the same sign at the beginning of \Go{en-B3-s5}{§ 5} of the paper cited. In particular, if we take
\[x' = \frac{1-x}{1+x}\]
we get an expression which, like the one I denoted by \(\chi(x)\), has the value
\[+1 \text{ or } -1\]
according as the real part of \(x\) is positive or negative.

\selectlanguage{english}\frenchspacing
\UnitStart{B5}{No. 5.5}{5.5. Functions of several variables (1879)}
\Source{Berlin: Julius Springer, 1886, pp.~105--164}
\PaperTitle{\NFolio{WE86}{107}Some Theorems on the Theory of Analytic Functions of Several Variables.}
\Head{\SecKey{B5-s1}\HeadMark{B5-h535}{1. Preparation Theorem}1. Preparation Theorem.\Fn{Since 1860 I have repeatedly presented this theorem in my university lectures.}}
If \(F(x, x_{1}, \ldots x_{n})\) is a given function of \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) represented in the form of an ordinary power series, and if it too becomes zero when all these variables vanish, there are always \Sp{infinitely many} systems of values of the quantities \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) belonging to the domain of convergence of the series and satisfying the equation
\[F(x, x_{1}, \ldots x_{n}) = 0.\]

Now in many investigations the problem is to determine all those systems of values in which the absolute value of each quantity does not exceed a bound \(\delta\), to be taken as small as we please.

We can solve this problem as follows.

Let
\[F(x, 0, \ldots 0) \text{ be denoted by } F_{0}(x),\]
and put
\[F(x, x_{1}, \ldots x_{n}) = F_{0}(x)-F_{1}(x, x_{1}, \ldots x_{n})\]
so that \(F_{1}\) becomes zero for every value of \(x\) when \(x_{1}\), \(\ldots\) \(x_{n}\) \NFolio{WE86}{108}all vanish. I will first assume that \(F_{0}(x)\) does not vanish for every value of \(x\). Then we can choose a positive quantity \(\rho\) so that \(F_{0}(x)\) vanishes for no value of \(x\) whose absolute value is \(>0\) but \(\leqq\rho\), and so that at the same time there are values of \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{n}\), all different from zero, for which the series \(F_{1}(\rho, x_{1}, \ldots x_{n})\) converges. If further we choose a second positive quantity \(\rho_{0}\) that is \(>0\) but \(<\rho\), and stipulate that the absolute value of \(x\) is to lie between \(\rho_{0}\) and \(\rho\), while the absolute values of \(x_{1}\), \(\ldots\) \(x_{n}\) are all to remain below a bound \(\rho_{1}\), we can take \(\rho_{1}\) so small that for all systems of values of \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) satisfying these conditions
\[F_{0} \text{ is \Sp{greater} in absolute value than } F_{1}.\]
We then have
\[\begin{aligned} \frac{1}{F(x, x_{1}, \ldots x_{n})} & = \frac{1}{F_{0}} + \frac{F_{1}}{F_{0}^{2}} + \frac{F_{1}^{2}}{F_{0}^{3}} + \cdots = \sum_{\lambda=0}^{\lambda=\infty} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda+1}} \\ \frac{\frac{\partial F}{\partial x}}{F} & = \frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} + \sum_{\lambda=1}^{\lambda=\infty} \frac{F_{1}^{\lambda}\frac{\partial F_{0}}{\partial x}}{F_{0}^{\lambda+1}} - \sum_{\lambda=1}^{\lambda=\infty} \frac{F_{1}^{\lambda-1}\frac{\partial F_{1}}{\partial x}}{F_{0}^{\lambda}} \\ & = \frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} - \sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{\partial}{\partial x} \left( \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}} \right). \end{aligned}\]
But since the greatest absolute value of \(\frac{F_{1}}{F_{0}}\) as \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) range over the values now under consideration is less than \(1\), the series
\[\sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}\]
converges uniformly and hence
\[\frac{\frac{\partial F}{\partial x}}{F} = \frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} - \frac{\partial}{\partial x} \sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}.\]
\NFolio{WE86}{109}Further, if the initial term in the expansion of \(F_{0}(x)\) has the exponent \(m\), we can expand \(\frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}\) in a series of the form
\[\sum_{\mu=0}^{\mu=\infty} G(x_{1}, \ldots x_{n})_{\lambda, \mu} x^{-m\lambda+\mu}\]
where \(G(x_{1}, \ldots x_{n})_{\lambda, \mu}\) denotes an ordinary power series in \(x_{1}\), \(\ldots\) \(x_{n}\). And since the series
\[\sum_{\lambda=1}^{\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}}\]
has the property just mentioned, we can combine all the terms containing the same power of \(x\) into one and so get
\[\sum_{\lambda=1}^{\lambda=\infty} \frac{1}{\lambda} \frac{F_{1}^{\lambda}}{F_{0}^{\lambda}} = \sum_{\nu=-\infty}^{\nu=+\infty} G(x_{1}, \ldots x_{n})_{\nu} x^{\nu}\]
where \(G(x_{1}, \ldots x_{n})_{\nu}\) too denotes an ordinary power series. Further,
\[\frac{\frac{\partial F_{0}}{\partial x}}{F_{0}} = mx^{-1}+G(x)\]
where \(G(x)\) denotes an ordinary power series in \(x\). Thus
\[\frac{\frac{\partial F}{\partial x}}{F} = mx^{-1}+G(x)-\frac{\partial}{\partial x} \sum_{\nu=-\infty}^{\nu=+\infty} G(x_{1}, \ldots x_{n})_{\nu}\cdot x^{\nu}.\]
The first thing we see from this equation is that if we give the quantities \(x_{1}\), \(x_{2}\), \(\ldots\) \(x_{n}\) fixed values all less in absolute value than \(\rho_{1}\), the equation
\[F(x, x_{1}, \ldots x_{n}) = 0\]
is always satisfied by \(m\) values of \(x\) less in absolute value than \(\rho\), provided we count each as many times as its order indicates. (Cf. p. 10.)

\NFolio{WE86}{110}We can show as follows that the indicated region does contain values of \(x\) for which \(F=0\). Suppose that, for given values of \(x_{1}\), \(\ldots\) \(x_{n}\), \(F(x, x_{1}, \ldots x_{n})\) did not vanish for any of the values of \(x\) in question. Then for all values of \(x\) less in absolute value than \(\rho\) we could expand \(\frac{\frac{\partial F}{\partial x}}{F}\) in a series containing only \Sp{positive} integral powers of \(x\), and for the values of \(x\) whose absolute values lie between \(\rho_{0}\) and \(\rho\) this series would have to agree with the preceding one. But this is impossible, since the latter series contains the term \(mx^{-1}\). (As the first derivative of a power series in \(x\) never contains a term with the exponent \(-1\), no other term can cancel the one in question.) --- Suppose now that
\[x', x'', \ldots x^{(r)}\]
are the values of \(x\) in the region indicated that satisfy the equation \(F(x, x_{1}, \ldots x_{n})=0\), each entered in this sequence as many times as its order indicates. Then the difference
\[\frac{\frac{\partial F}{\partial x}}{F} - \frac{1}{x-x'} - \cdots - \frac{1}{x-x^{(r)}}\]
becomes infinitely large for no value of \(x\) less in absolute value than \(\rho\), and we can therefore expand it in a series \(\mathfrak{P}(x)\) containing only positive integral powers of \(x\). Thus for all values of \(x\) less in absolute value than \(\rho\) but greater in absolute value than each of the quantities \(x'\), \(x''\), \(\ldots\) \(x^{(r)}\) and \(\rho_{0}\), we have
\[\frac{\frac{\partial F}{\partial x}}{F} = \mathfrak{P}(x) + \sum_{\nu=0}^{\nu=\infty} s_{\nu}x^{-\nu-1}\]
where
\[s_{\nu} = (x')^{\nu} + \cdots + (x^{(r)})^{\nu}\]
and we also have
\[\frac{\frac{\partial F}{\partial x}}{F} = mx^{-1}+G(x) - \sum_{\nu=-\infty}^{\nu=+\infty} G(x_{1}, \ldots x_{n})_{\nu}\cdot \nu x^{\nu-1}.\]
\NFolio{WE86}{111}Comparing these two expressions for \(\frac{\frac{\partial F}{\partial x}}{F}\) gives
\[s_{0} = m \text{ or } r = m,\]
that is, the number of values of \(x\) in question satisfying the equation \(F(x, x_{1}, \ldots x_{n})=0\) is equal to the degree of the initial term of \(F(x, 0, \ldots 0)\).

Further, if
\[\nu = -l \text{ and } l>0 \text{ are assumed},\]
we find
\[s_{l} = lG(x_{1}, \ldots x_{n})_{-l}.\]
If we therefore put
\[f(x, x_{1}, \ldots x_{n}) = (x-x')\ldots(x-x^{(m)}) = x^{m}+f_{1}x^{m-1}+\cdots+f_{m}\]
so that
\[\frac{\frac{\partial f}{\partial x}}{f} = \frac{1}{x-x'} + \cdots + \frac{1}{x-x^{(m)}}\]
we get, for values of \(x\) greater in absolute value than \(x'\), \(\ldots\) \(x^{(m)}\),
\[\frac{mx^{m-1}+(m-1)f_{1}x^{m-2}+\cdots+f_{m-1}}{x^{m}+f_{1}x^{m-1}+\cdots+f_{m}} = mx^{-1}+s_{1}x^{-2}+s_{2}x^{-3}+\cdots\]
and from this
\[\begin{array}{rl} f_{1} & = -s_{1} \\ 2f_{2} & = -s_{2}-s_{1}f_{1} \\ 3f_{3} & = -s_{3}-s_{2}f_{1}-s_{1}f_{2} \\ \hdotsfor{2} \\ mf_{m} & = -s_{m}-s_{m-1}f_{1}-s_{m-2}f_{2}-\cdots-s_{1}f_{m-1}. \end{array}\]

Thus \(f_{1}\), \(\ldots\) \(f_{m}\) are all power series in \(x_{1}\), \(\ldots\) \(x_{n}\) which certainly converge when all these quantities are \NFolio{WE86}{112}less in absolute value than \(\rho_{1}\). We then find the \(m\) required values of \(x\) by solving the equation
\[x^{m}+f_{1}x^{m-1}+\cdots+f_{m} = 0.\]
Further, comparing the two expressions for \(\frac{\frac{\partial F}{\partial x}}{F}\) gives
\[\mathfrak{P}(x) = G(x) - \sum_{\nu=0}^{\infty} (\nu+1)G(x_{1}, \ldots x_{n})_{\nu+1}\cdot x^{\nu}\]
for all values of \(x\) less in absolute value than \(\rho\).

If therefore we put
\[\begin{aligned} \mathfrak{G}(x, x_{1}, \ldots x_{n}) & = \int\limits_{0} G(x)dx - \sum_{\nu=0}^{\infty} G(x_{1}, \ldots x_{n})_{\nu+1}x^{\nu+1}, \\ \mathfrak{F}(x, x_{1}, \ldots x_{n}) & = e^{\mathfrak{G}(x, x_{1}, \ldots x_{n})}, \end{aligned}\]
then \(\mathfrak{G}\) and \(\mathfrak{F}\) are ordinary power series in \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) which certainly converge when \(|x|<\rho\), \(|x_{1}|<\rho_{1}\), \(\ldots\) \(|x_{n}|<\rho_{1}\). Here \(\mathfrak{F}=1\) when \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) all vanish.

The equation
\[\frac{\frac{\partial F}{\partial x}}{F} = \frac{\frac{\partial f}{\partial x}}{f} + \frac{\frac{\partial \mathfrak{F}}{\partial x}}{\mathfrak{F}}\]
now gives
\[F(x, x_{1}, \ldots x_{n}) = f(x, x_{1}, \ldots x_{n})\cdot C\mathfrak{F}(x, x_{1}, \ldots x_{n})\]
where \(C\) denotes the coefficient of \(x^{m}\) in \(F(x, 0, \ldots 0)\).

Now the coefficients of \(f\), \(\mathfrak{F}\) are independent of the quantities \(\rho\), \(\rho_{1}\) chosen. Hence the preceding equation must hold for all values of \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) for which all three series \(F\), \(f\), \(\mathfrak{F}\) converge.

Let us then choose a quantity \(\delta\) so that, first, all systems of values of \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) in which the absolute value of each quantity does not exceed the bound \(\delta\) belong to the domain of convergence of the three series mentioned and, second, \(\mathfrak{F}(x, x_{1}, \ldots x_{n})\) vanishes for none of them. We then determine which of these systems of values satisfy the equation \(F(x, x_{1}, \ldots x_{n})=0\) by solving the equation \(f(x, x_{1}, \ldots x_{n})=0\) of degree \(m\).

\NFolio{WE86}{113}In all this, as I pointed out, we have assumed that
\[F(x, 0, \ldots 0)\]
is not identically zero. If it is identically zero, we must proceed as follows to solve the problem we set ourselves.

Let \((x, x_{1}, \ldots x_{n})_{\lambda}\) denote the sum of those terms of \(F(x, x_{1}, \ldots x_{n})\) that are of total degree \(\lambda\), and \(\mu\) the least value of \(\lambda\) for which the coefficients of \((x, x_{1}, \ldots x_{n})_{\lambda}\) do not all vanish, so that we have
\[F(x, x_{1}, \ldots x_{n}) = (x, x_{1}, \ldots x_{n})_{\mu}+(x, x_{1}, \ldots x_{n})_{\mu+1}+\cdots.\]
Then in place of \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) introduce the same number of new variables \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) by means of the equations
\[\begin{array}{ll} x & = c_{00}y+c_{01}y_{1}+\cdots+c_{0n}y_{n} \\ x_{1} & = c_{10}y+c_{11}y_{1}+\cdots+c_{1n}y_{n} \\ \hdotsfor{2} \\ x_{n} & = c_{n0}y+c_{n1}y_{1}+\cdots+c_{nn}y_{n}, \end{array}\]
where the quantities \(c_{00}\), \(\ldots\) \(c_{nn}\) denote constants subject only to the restriction that
\[\begin{vmatrix} c_{00}, & \cdots & c_{0n} \\ c_{10}, & \cdots & c_{1n} \\ \hdotsfor{3} \\ c_{n0}, & \cdots & c_{nn} \end{vmatrix}\]
and
\[(c_{00}, c_{10}, \ldots c_{n0})_{\mu}\]
must both be different from zero. This substitution transforms \(F(x, x_{1}, \ldots x_{n})\) into a similar function of \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) which we will denote by \(\overline{F}(y, y_{1}, \ldots y_{n})\). Then we have
\[\overline{F}(y, 0, \ldots 0) = (c_{00}, c_{10}, \ldots c_{n0})_{\mu}y^{\mu}+(c_{00}, c_{10}, \ldots c_{n0})_{\mu+1}y^{\mu+1}+\cdots.\]

Thus the function \(\overline{F}(y, 0, \ldots 0)\) is not identically zero, and its initial term is of order \(\mu\).

By what we have proved we can therefore represent \(\overline{F}(y, y_{1}, \ldots y_{n})\) in the form
\[\overline{F}(y, y_{1}, \ldots y_{n}) = \left(y^{\mu}+y^{\mu-1}\mathfrak{G}_{1}(y_{1}, \ldots y_{n})+\cdots+\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n})\right)\overline{\mathfrak{G}}(y, y_{1}, \ldots y_{n})\]
\NFolio{WE86}{114}where \(\mathfrak{G}_{1}\), \(\ldots\) \(\mathfrak{G}_{\mu}\) denote power series in \(y_{1}\), \(\ldots\) \(y_{n}\) which all become zero when all these variables vanish, while \(\overline{\mathfrak{G}}(y, y_{1}, \ldots y_{n})\) is a power series in \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) which takes a nonzero value when \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) are all set equal to zero. We can now transform the latter series into a power series of the same kind in \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), which we will denote by \(\mathfrak{G}(x, x_{1}, \ldots x_{n})\). Then we have
\[F(x, x_{1}, \ldots x_{n}) = \left(y^{\mu}+y^{\mu-1}\mathfrak{G}_{1}(y_{1}, \ldots y_{n})+\cdots+\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n})\right)\mathfrak{G}(x, x_{1}, \ldots x_{n}).\]

Now we can take \(\delta\) so small that for every system of values of the quantities \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\) in which each is less in absolute value than \(\delta\), two conditions are satisfied. First, \(\mathfrak{G}(x, x_{1}, \ldots x_{n})\) takes a nonzero value and, second, the corresponding system of values of the quantities \(y_{1}\), \(\ldots\) \(y_{n}\) belongs to the common domain of convergence of the series \(\mathfrak{G}_{1}(y_{1}, \ldots y_{n})\), \(\ldots\) \(\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n})\). From this we conclude:

If for every system of values \(y_{1}\), \(\ldots\) \(y_{n}\) belonging to the common domain of convergence of the series \(\mathfrak{G}_{1}\), \(\ldots\) \(\mathfrak{G}_{\mu}\) we determine the \(\mu\) values of \(y\) satisfying the equation
\[y^{\mu}+y^{\mu-1}\mathfrak{G}_{1}(y_{1}, \ldots y_{n})+\cdots+\mathfrak{G}_{\mu}(y_{1}, \ldots y_{n}) = 0\]
and then calculate from the systems of values \(y\), \(y_{1}\), \(\ldots\) \(y_{n}\) so found the corresponding systems of values \(x\), \(x_{1}\), \(\ldots\) \(x_{n}\), the latter will include all those which satisfy the equation \(F(x, x_{1}, \ldots x_{n})=0\) and meet the condition that each quantity be less in absolute value than the stated quantity \(\delta\).

\Head{\SecKey{B5-s2}2.}
A power series \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) is \Sp{divisible} by another \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) if we can find a third series \(\mathfrak{P}_{2}(x_{1}, \ldots x_{n})\) such that
\[\mathfrak{P}_{1}(x_{1}, \ldots x_{n}) = \mathfrak{P}_{0}(x_{1}, \ldots x_{n})\mathfrak{P}_{2}(x_{1}, \ldots x_{n}).\]

If the value of \(\mathfrak{P}_{0}\) at the point \((x_{1}=0, \ldots x_{n}=0)\) differs from zero, there is always a series \(\mathfrak{P}_{2}\) \NFolio{WE86}{115}satisfying the preceding equation. No such series exists, however, if \(\mathfrak{P}_{0}(0, \ldots 0)=0\) while the value of \(\mathfrak{P}_{1}(0, \ldots 0)\) differs from zero. It remains, then, only to see under what conditions \(\mathfrak{P}_{1}\) is divisible by \(\mathfrak{P}_{0}\) when
\[\mathfrak{P}_{0}(0, \ldots 0), \quad \mathfrak{P}_{1}(0, \ldots 0)\]
are both zero.

Introduce (as in \Go{en-B5-s1}{Art. 1}) \(n\) other variables \(t_{1}\), \(\ldots\) \(t_{n}\) in place of \(x_{1}\), \(\ldots\) \(x_{n}\) by putting
\[\begin{array}{ll} x_{1} & = g_{11}t_{1}+\cdots+g_{1n}t_{n} \\ \hdotsfor{2} \\ x_{n} & = g_{n1}t_{1}+\cdots+g_{nn}t_{n} \end{array}\]
and choosing the constants \(g_{11}\), \(g_{12}\), \(\ldots\) \(g_{nn}\) so that, first, \(x_{1}\), \(\ldots\) \(x_{n}\) are independent functions of the quantities \(t_{1}\), \(\ldots\) \(t_{n}\) and, second, neither \(\mathfrak{P}_{0}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) nor \(\mathfrak{P}_{1}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) vanishes for every value of \(t_{1}\). If the highest powers of \(t_{1}\) by which these two functions of \(t_{1}\) are divisible have the exponents \(\mu\), \(\nu\) respectively, we can then, as was shown in \Go{en-B5-s1}{Art. 1}, write
\[\begin{array}{lcccl} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & \text{in} & \text{the} & \text{form} & G_{0}(t_{1}, t_{2}, \ldots t_{n})\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & \text{„} & \text{„} & \text{„} & G_{1}(t_{1}, t_{2}, \ldots t_{n})\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n}) \end{array},\]
where
\[\begin{aligned} G_{0}(t_{1}, t_{2}, \ldots t_{n}) & = t_{1}^{\mu}+\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = t_{1}^{\nu}+\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n}) \end{aligned}.\]
Here \(\overset{0}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{0}{\mathfrak{P}}_{\mu}\), \(\overset{1}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{1}{\mathfrak{P}}_{\nu}\) all vanish at the point \((t_{2}=0, \ldots t_{n}=0)\), while \(\overline{\mathfrak{P}}_{0}(0, \ldots 0)\), \(\overline{\mathfrak{P}}_{1}(0, \ldots 0)\) both have values different from zero.

Now choose a positive quantity \(\delta\) so that the transformations of \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) just given hold for every system of values \((t_{1}, \ldots t_{n})\) satisfying the conditions
\[|t_{1}| \leqq \delta, \ldots |t_{n}| \leqq \delta.\]
\NFolio{WE86}{116}We can then choose a further positive quantity \(\delta_{1}\), smaller than \(\delta\), so that for every system of values \((t_{2}, \ldots t_{n})\) satisfying the conditions
\[|t_{2}| \leqq \delta_{1}, \ldots |t_{n}| \leqq \delta_{1}\]
each of the two equations
\[\begin{aligned} & G_{0}(t_{1}, t_{2}, \ldots t_{n}) = 0, \\ & G_{1}(t_{1}, t_{2}, \ldots t_{n}) = 0 \end{aligned}\]
is satisfied only by values of \(t_{1}\) smaller in absolute value than \(\delta\). If, for any given system of values of \(t_{2}\), \(\ldots\) \(t_{n}\),
\[t_{1}', t_{1}'', \ldots t_{1}^{(m)}\]
are the distinct values of \(t_{1}\) that satisfy one or the other of these equations, or both, we have
\[\frac{G_{1}(t_{1}, t_{2}, \ldots t_{n})}{G_{0}(t_{1}, t_{2}, \ldots t_{n})} = (t_{1}-t_{1}')^{\lambda_{1}} \ldots (t_{1}-t_{1}^{(m)})^{\lambda_{m}}\]
where \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) are integers whose sum is \(\nu-\mu\). If one of these integers is negative, we can give \(t_{1}\) a value such that
\[\left| \frac{G_{1}(t_{1}, t_{2}, \ldots t_{n})}{G_{0}(t_{1}, t_{2}, \ldots t_{n})} \right| > g,\]
where \(g\) denotes any prescribed positive quantity, without having \(G_{0}(t_{1}, t_{2}, \ldots t_{n})=0\). It follows from the equation
\[\frac{\mathfrak{P}_{1}(x_{1}, \ldots x_{n})}{\mathfrak{P}_{0}(x_{1}, \ldots x_{n})} = \frac{G_{1}(t_{1}, t_{2}, \ldots t_{n})}{G_{0}(t_{1}, t_{2}, \ldots t_{n})} \cdot \frac{\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})}\]
that in every neighborhood of the point \((0, 0 \ldots 0)\), however small, there are systems of values \((x_{1}, \ldots x_{n})\) for which the quotient
\[\frac{\mathfrak{P}_{1}(x_{1}, \ldots x_{n})}{\mathfrak{P}_{0}(x_{1}, \ldots x_{n})}\]
\NFolio{WE86}{117}exceeds any prescribed quantity in absolute value. It follows at once that if \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) is to be divisible by \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), each of the numbers \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) must be positive or zero, and hence (assuming for the present that \(t_{2}\), \(\ldots\) \(t_{n}\) have fixed values satisfying the conditions
\[|t_{2}| \leqq \delta_{1}, \ldots |t_{n}| \leqq \delta_{1}\]
and that the absolute value of the variable \(t_{1}\) is no greater than \(\delta\)) \(G_{1}(t_{1}, t_{2}, \ldots t_{n})\) must be divisible by \(G_{0}(t_{1}, t_{2}, \ldots t_{n})\). The first requirement for this is that \(\nu\geqq\mu\).

Now if this condition holds and
\[A_{0}t_{1}^{\mu}+A_{1}t_{1}^{\mu-1}+\cdots+A_{\mu}, \quad B_{0}t_{1}^{\nu}+B_{1}t_{1}^{\nu-1}+\cdots+B_{\nu}\]
are two entire functions of \(t_{1}\) with indeterminate coefficients, we can find two other functions
\[C_{0}t_{1}^{\nu-\mu}+\cdots+C_{\nu-\mu}, \quad D_{1}t_{1}^{\mu-1}+\cdots+ D_{\mu}\]
such that the equation
\[\begin{aligned} & A_{0}^{\nu-\mu+1}(B_{0}t_{1}^{\nu}+\cdots+B_{\nu}) \\ & = (A_{0}t_{1}^{\mu}+\cdots+A_{\mu})(C_{0}t_{1}^{\nu-\mu}+\cdots+C_{\nu-\mu})+D_{1}t_{1}^{\mu-1}+\cdots+D_{\mu} \end{aligned}\]
holds, and
\[C_{0}, \ldots C_{\nu-\mu}, \quad D_{1}, \ldots D_{\mu}\]
are then entire functions of \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\). For given values of \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\) and on the assumption that \(A_{0}\) is nonzero, the necessary and sufficient conditions that
\[B_{0}t_{1}^{\nu}+\cdots+B_{\nu} \text{ have } A_{0}t_{1}^{\mu}+\cdots+A_{\mu} \text{ as a divisor}\]
are then expressed by the \(\mu\) equations
\[D_{1}=0, \ldots D_{\mu}=0.\]

\NFolio{WE86}{118}If we now put
\[\begin{aligned} & A_{0}=1, \quad A_{1}=\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots A_{\mu}=\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ & B_{0}=1, \quad B_{1}=\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots B_{\nu}=\overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n}), \end{aligned}\]
then \(C_{0}\), \(\ldots\) \(C_{\nu-\mu}\), \(D_{1}\), \(\ldots\) \(D_{\mu}\) become power series in \(t_{2}\), \(\ldots\) \(t_{n}\). These series all vanish at the point \((t_{2}=0, \ldots t_{n}=0)\), and we may denote them by
\[\overset{3}{\mathfrak{P}}_{0}(t_{2}, \ldots t_{n}), \ldots \overset{3}{\mathfrak{P}}_{\nu-\mu}(t_{2}, \ldots t_{n}); \quad \overset{4}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}).\]
Now for \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) to be divisible by \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\),
\[\overset{4}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n})\]
must all vanish when
\[|t_{2}| \leqq \delta_{1}, \ldots |t_{n}| \leqq \delta_{1}.\]
But this is possible only if every coefficient in every series is zero.

Suppose now that this condition holds. We have
\[\begin{aligned} G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = G_{0}(t_{1}, t_{2}, \ldots t_{n})\cdot \left(t_{1}^{\nu-\mu}+\cdots+\overset{3}{\mathfrak{P}}_{\nu-\mu}(t_{2}, \ldots t_{n})\right) \\ & = G_{0}(t_{1}, t_{2}, \ldots t_{n})\cdot G_{3}(t_{1}, t_{2}, \ldots t_{n}) \end{aligned}\]
and hence
\[\begin{aligned} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & = G_{0}(t_{1}, t_{2}, \ldots t_{n})\cdot \overline{\mathfrak{P}}_{0}(t_{1}, t_{2}, \ldots t_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & = G_{0}(t_{1}, t_{2}, \ldots t_{n})\cdot G_{3}(t_{1}, t_{2}, \ldots t_{n})\cdot \overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n}) \\ & = \mathfrak{P}_{0}(x_{1}, x_{2}, \ldots x_{n})\cdot G_{3}(t_{1}, t_{2}, \ldots t_{n})\cdot \frac{\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})} \\ & = \mathfrak{P}_{0}(x_{1}, x_{2}, \ldots x_{n})\cdot \overline{\mathfrak{P}}_{2}(t_{1}, t_{2}, \ldots t_{n}). \end{aligned}\]
If we now convert \(\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})\) into a power series in \(x_{1}\), \(\ldots\) \(x_{n}\), we get
\[\mathfrak{P}_{1}(x_{1}, \ldots x_{n}) = \mathfrak{P}_{0}(x_{1}, x_{2}, \ldots x_{n})\mathfrak{P}_{2}(x_{1}, x_{2}, \ldots x_{n}).\]
\NFolio{WE86}{119}We have, then, the following theorem:

Let \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) be two power series in \(x_{1}\), \(\ldots\) \(x_{n}\), both of which vanish at the point \((x_{1}=0, \ldots x_{n}=0)\). Form the two expressions
\[\begin{aligned} & t_{1}^{\mu}+\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ & t_{1}^{\nu}+\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n}), \end{aligned}\]
as described above, and from \(\overset{0}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{0}{\mathfrak{P}}_{\mu}\), \(\overset{1}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{1}{\mathfrak{P}}_{\nu}\) construct the power series
\[\overset{4}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}).\]
The \Sp{necessary} and \Sp{sufficient} condition for \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) to be \Sp{divisible} by \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) is then as follows: in each of the series \(\overset{4}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{4}{\mathfrak{P}}_{\mu}\) \Sp{all the coefficients must be zero.}

But we also see from what precedes that \(\mathfrak{P}_{1}\) fails to be divisible by \(\mathfrak{P}_{0}\) only if one of the numbers denoted by \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) is negative. From this we can conclude:

If we can show that some assignable quantity always exceeds the absolute value of the quotient
\[\frac{\mathfrak{P}_{1}(x_{1}, \ldots x_{n})}{\mathfrak{P}_{0}(x_{1}, \ldots x_{n})}\]
whenever we choose \((x_{1}, \ldots x_{n})\) in a certain neighborhood of the point \((0, \ldots 0)\) so that \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) is nonzero, this is enough to establish that \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) is divisible by \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\).

For otherwise at least one of the numbers \(\lambda_{1}\), \(\ldots\) \(\lambda_{m}\) would have to be negative, and, as we have seen, for any assignable quantity there would be, in every neighborhood of the point \((0, \ldots 0)\), a system of values \((x_{1}, \ldots x_{n})\) for which the absolute value of the quotient in question exceeded that quantity without \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\) being zero. This contradicts the assumption.

Thus whenever we can decide whether or not the quotient \(\frac{\mathfrak{P}_{1}}{\mathfrak{P}_{0}}\) has the indicated property, we are spared the trouble of forming the series \(\overset{4}{\mathfrak{P}}_{1}\), \(\ldots\) \(\overset{4}{\mathfrak{P}}_{\mu}\).

\NFolio{WE86}{120}Let us now examine \Sp{under what conditions two series} \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\), both of which vanish at the point \((0, \ldots 0)\), have \Sp{a common divisor} of the same form that likewise vanishes at the point \((0, \ldots 0)\).

Suppose we have
\[\begin{aligned} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n})\cdot \mathfrak{P}_{3}(x_{1}, \ldots x_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n})\cdot \mathfrak{P}_{4}(x_{1}, \ldots x_{n}), \end{aligned}\]
and let \(\mathfrak{P}_{2}(0, \ldots 0)=0\). Once again transform \(\mathfrak{P}_{0}\), \(\mathfrak{P}_{1}\) into functions of \(t_{1}\), \(\ldots\) \(t_{n}\) in the way indicated. By our assumption about the functions \(\mathfrak{P}_{0}(g_{11}t_{1}, \ldots g_{n1}t_{1})\), \(\mathfrak{P}_{1}(g_{11}t_{1}, \ldots g_{n1}t_{1})\), the function \(\mathfrak{P}_{2}(g_{11}t_{1}, \ldots g_{n1}t_{1})\) cannot vanish for every value of \(t_{1}\) either. If the highest power of \(t_{1}\) by which this function is divisible has the exponent \(\lambda\), we can write
\[\mathfrak{P}_{2}(x_{1}, \ldots x_{n}) \text{ in the form } G_{2}(t_{1}, t_{2}, \ldots t_{n})\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n}),\]
where
\[G_{2}(t_{1}, t_{2}, \ldots t_{n}) = t_{1}^{\lambda}+\overset{2}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\lambda-1}+\cdots+\overset{2}{\mathfrak{P}}_{\lambda}(t_{2}, \ldots t_{n})\]
and \(\overline{\mathfrak{P}}_{2}(0, \ldots 0)\) is nonzero.

\noindent We then have
\[\begin{aligned} G_{0}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})\frac{\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})}\mathfrak{P}_{3}(x_{1}, \ldots x_{n}) = G_{2}(t_{1}, t_{2}, \ldots t_{n})\mathfrak{P}_{5}(t_{1}, \ldots t_{n}) \\ G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})\frac{\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})}\mathfrak{P}_{4}(x_{1}, \ldots x_{n}) = G_{2}(t_{1}, t_{2}, \ldots t_{n})\mathfrak{P}_{6}(t_{1}, \ldots t_{n}). \end{aligned}\]
Thus
\[G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n})\]
are both divisible by \(G_{2}(t_{1}, t_{2}, \ldots t_{n})\).

Now, as we know, if
\[A_{0}, A_{1}, \ldots A_{\mu}, \quad B_{0}, B_{1}, \ldots B_{\nu}\]
\NFolio{WE86}{121}denote indeterminate quantities, we can form from them a sequence of entire functions
\[C, C_{1}, C_{2}, \ldots\]
by means of which we can express the necessary and sufficient conditions for a greatest common divisor of given degree as follows. For given values of \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\) and on the assumption that neither \(A_{0}\) nor \(B_{0}\) is zero, the functions
\[A_{0}t_{1}^{\mu}+\cdots+A_{\mu}, \quad B_{0}t_{1}^{\nu}+\cdots+B_{\nu}\]
have a greatest common divisor of degree \(\lambda\) if and only if \(C_{\lambda}\) is the first of the quantities \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) that differs from zero.

If this condition holds, the greatest common divisor of the two functions takes the form
\[t_{1}^{\lambda}+\frac{C_{\lambda}'}{C_{\lambda}}t_{1}^{\lambda-1}+\cdots+\frac{C_{\lambda}^{(\lambda)}}{C_{\lambda}},\]
where \(C_{\lambda}'\), \(\ldots\) \(C_{\lambda}^{(\lambda)}\) are likewise entire functions of \(A_{0}\), \(\ldots\) \(A_{\mu}\), \(B_{0}\), \(\ldots\) \(B_{\nu}\). If we take
\[\begin{aligned} & A_{0}=1, \quad A_{1}=\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots A_{\mu}=\overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}) \\ & B_{0}=1, \quad B_{1}=\overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots B_{\nu}=\overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n}), \end{aligned}\]
then \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\); \(C_{\lambda}'\), \(C_{\lambda}''\), \(\ldots\) become power series in \(t_{2}\), \(\ldots\) \(t_{n}\), which we may denote by
\[\mathfrak{P}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(1)}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(2)}(t_{2}, \ldots t_{n})\ldots; \mathfrak{P}^{(\lambda, 1)}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(\lambda, 2)}(t_{2}, \ldots t_{n}), \ldots.\]
Now for
\[G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n})\]
considered as functions of \(t_{1}\), to have a common divisor for a given system of values \((t_{2}, \ldots t_{n})\), we must have
\[\mathfrak{P}(t_{2}, \ldots t_{n}) = 0.\]
\NFolio{WE86}{122}Thus, on the assumption we made about the functions \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\), this equation holds whenever we give \(t_{2}\), \(\ldots\) \(t_{n}\) values for which the indicated transformations of \(\mathfrak{P}_{0}\), \(\mathfrak{P}_{1}\) hold. It follows that all the coefficients of the series \(\mathfrak{P}(t_{2}, \ldots t_{n})\) must be zero.

This establishes the \Sp{necessary} condition for \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) to have a common divisor.

Suppose now that for two given power series \(\mathfrak{P}_{0}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{1}(x_{1}, \ldots x_{n})\) we have formed the functions
\[\begin{gathered} G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n}) \\ \mathfrak{P}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(1)}(t_{2}, \ldots t_{n}), \mathfrak{P}^{(2)}(t_{2}, \ldots t_{n}), \ldots \end{gathered}\]
defined above, and that we find all the coefficients of the series \(\mathfrak{P}(t_{2}, \ldots \mathrm{t}_{n})\) to be zero and, further, \(\mathfrak{P}^{(\lambda)}\) to be the first in the sequence of functions \(\mathfrak{P}\), \(\mathfrak{P}^{(1)}\), \(\ldots\) that is not identically zero. Take any fixed system of values \((\tau_{2}, \ldots \tau_{n})\) of the quantities \(t_{2}\), \(\ldots\) \(t_{n}\) in the interior of the common domain of convergence of the series
\[\overset{0}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{0}{\mathfrak{P}}_{\mu}(t_{2}, \ldots t_{n}), \quad \overset{1}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n}), \ldots \overset{1}{\mathfrak{P}}_{\nu}(t_{2}, \ldots t_{n})\]
and impose on these quantities the conditions that
\[|t_{2}| \leqq |\tau_{2}|, \ldots |t_{n}| \leqq |\tau_{n}|\]
and that \(\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})\) be nonzero. Then
\[G_{0}(t_{1}, t_{2}, \ldots t_{n}), \quad G_{1}(t_{1}, t_{2}, \ldots t_{n})\]
considered as functions of \(t_{1}\), have a greatest common divisor of degree \(\lambda\), which we get in the first instance in the form
\[t_{1}^{\lambda}+\frac{\mathfrak{P}^{(\lambda, 1)}(t_{2}, \ldots t_{n})}{\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})}t_{1}^{\lambda-1}+\cdots+\frac{\mathfrak{P}^{(\lambda, \lambda)}(t_{2}, \ldots t_{n})}{\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})}.\]
The values of \(t_{1}\) for which this function vanishes are all among those for which \(G_{0}(t_{1}, t_{2}, \ldots t_{n})=0\). \NFolio{WE86}{123}But each of the latter values is finite, and however we choose \(t_{2}\), \(\ldots\) \(t_{n}\) subject to the given conditions, its absolute value lies below an assignable bound independent of \(t_{2}\), \(\ldots\) \(t_{n}\). The same is therefore true of the fraction
\[\frac{\mathfrak{P}^{(\lambda, \lambda')}(t_{2}, \ldots t_{n})}{\mathfrak{P}^{(\lambda)}(t_{2}, \ldots t_{n})}, \quad (\lambda' = 1, \ldots \lambda),\]
and it follows from what we proved above that the numerator is divisible by the denominator. This proves that we can write the above common divisor of \(G_{0}(t_{1}, t_{2}, \ldots t_{n})\) and \(G_{1}(t_{1}, t_{2}, \ldots t_{n})\) in the form
\[G_{2}(t_{1}, t_{2}, \ldots t_{n}) = t_{1}^{\lambda}+\overset{2}{\mathfrak{P}}_{1}(t_{2}, \ldots t_{n})t_{1}^{\lambda-1}+\cdots+\overset{2}{\mathfrak{P}}_{\lambda}(t_{2}, \ldots t_{n}).\]

If we now again consider \(G_{0}(t_{1}, t_{2}, \ldots t_{n})\), \(G_{1}(t_{1}, t_{2}, \ldots t_{n})\), \(G_{2}(t_{1}, t_{2}, \ldots t_{n})\) as functions of \(t_{1}\) and divide the first two by the third, we get
\[\begin{aligned} G_{0}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})G_{3}(t_{1}, t_{2}, \ldots t_{n}) \\ G_{1}(t_{1}, t_{2}, \ldots t_{n}) & = G_{2}(t_{1}, t_{2}, \ldots t_{n})G_{4}(t_{1}, t_{2}, \ldots t_{n}), \end{aligned}\]
where \(G_{3}\), \(G_{4}\) denote entire functions of \(t_{1}\) whose coefficients are power series in \(t_{2}\), \(\ldots\) \(t_{n}\).

Next multiply the first of these equations by \(\overline{\mathfrak{P}}_{0}(t_{1}, \ldots t_{n})\), the second by \(\overline{\mathfrak{P}}_{1}(t_{1}, \ldots t_{n})\), and then express \(t_{1}\), \(\ldots\) \(t_{n}\) in terms of \(x_{1}\), \(\ldots\) \(x_{n}\). This gives
\[\begin{aligned} \mathfrak{P}_{0}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n})\mathfrak{P}_{3}(x_{1}, \ldots x_{n}) \\ \mathfrak{P}_{1}(x_{1}, \ldots x_{n}) & = \mathfrak{P}_{2}(x_{1}, \ldots x_{n})\mathfrak{P}_{4}(x_{1}, \ldots x_{n}), \end{aligned}\]
where
\[\mathfrak{P}_{2}(x_{1}, \ldots x_{n}) = G_{2}(t_{1}, t_{2}, \ldots t_{n}).\]

We can now prove further that there is no power series in \(x_{1}\), \(\ldots\) \(x_{n}\) which vanishes at the point \((x_{1}=0, \ldots x_{n}=0)\) and by which \(\mathfrak{P}_{3}(x_{1}, \ldots x_{n})\), \(\mathfrak{P}_{4}(x_{1}, \ldots x_{n})\) are both divisible.

\NFolio{WE86}{124}We have
\[\begin{aligned} \mathfrak{P}_3(x_1, \ldots x_n) &= G_3(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, t_2, \ldots t_n) \\ \mathfrak{P}_4(x_1, \ldots x_n) &= G_4(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_1(t_1, t_2, \ldots t_n). \end{aligned}\]
Now if \(\mathfrak{P}_3(x_1, \ldots x_n)\), \(\mathfrak{P}_4(x_1, \ldots x_n)\) were both divisible by a power series in \(x_1\), \(\ldots\) \(x_n\) vanishing at the point \((x_1=0, \ldots x_n=0)\), it would have to be possible, as we showed above, to choose two quantities \(\delta\), \(\delta_1\) so that for every system of values \((t_2, \ldots t_n)\) satisfying the conditions
\[|t_2|\leqq\delta_1, \ldots |t_n|\leqq\delta_1\]
the equations
\[\begin{aligned} G_3(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, \ldots t_n) &= 0, \\ G_4(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_1(t_1, \ldots t_n) &= 0 \end{aligned}\]
would be satisfied by one and the same value of \(t_1\), smaller in absolute value than \(\delta\). For sufficiently small values of \(\delta\), \(\delta_1\) this value of \(t_1\) would therefore have to satisfy the two equations
\[\begin{aligned} G_3(t_1, t_2, \ldots t_n) &= 0, \\ G_4(t_1, t_2, \ldots t_n) &= 0 \end{aligned},\]
and thus for every system of values \((t_2, \ldots t_n)\) satisfying the given conditions
\[G_3(t_1, t_2, \ldots t_n) \text{ and } G_4(t_1, t_2, \ldots t_n)\]
considered as functions of \(t_1\) would have a common divisor, and hence
\[G_0(t_1, t_2, \ldots t_n) \text{ and } G_1(t_1, t_2, \ldots t_n)\]
would have a common divisor of degree greater than \(\lambda\). But this is not the case if we choose \(t_2\), \(\ldots\) \(t_n\) so that \(\mathfrak{P}^{(\lambda)}(t_2, \ldots t_n)\) does not vanish. We must therefore reject the assumption that \(\mathfrak{P}_3(x_1, \ldots x_n)\) and \(\mathfrak{P}_4(x_1, \ldots x_n)\) are both divisible by a power series in \(x_1\), \(\ldots\) \(x_n\) vanishing at the point \((x_1=0, \ldots x_n=0)\).

\NFolio{WE86}{125}We have, then, the following theorem:

The \Sp{necessary} and \Sp{sufficient} condition for two given power series \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) vanishing at the point \((x_1=0, \ldots x_n=0)\) both to be \Sp{divisible} by a third series of the same kind is that all the coefficients of a certain power series in the \(n-1\) variables \(t_2\), \(\ldots\) \(t_n\), formed according to the rule given above, be zero. Further, when this condition holds, we can always express \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) in the form
\[\begin{aligned} \mathfrak{P}_0(x_1, \ldots x_n) &= \mathfrak{P}_2(x_1, \ldots x_n)\ \mathfrak{P}_4(x_1, \ldots x_n) \\ \mathfrak{P}_1(x_1, \ldots x_n) &= \mathfrak{P}_2(x_1, \ldots x_n)\ \mathfrak{P}_5(x_1, \ldots x_n) \end{aligned}\]
in such a way that \(\mathfrak{P}_4(x_1, \ldots x_n)\), \(\mathfrak{P}_5(x_1, \ldots x_n)\) have no common divisor vanishing at the point \((x_1=0, \ldots x_n=0)\).\Fn{It also follows easily from what precedes that every power series in \(x_1\), \(\ldots\) \(x_n\) by which the given series are both divisible must be a divisor of \(\mathfrak{P}_2(x_1, \ldots x_n)\).}

A few more theorems are connected with this one.

I now assume that there is no power series in \(x_1\), \(\ldots\) \(x_n\) vanishing at the point \((0, \ldots 0)\) by which \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) are both divisible, but that \(\mathfrak{P}_0(0, \ldots 0)\) and \(\mathfrak{P}_1(0, \ldots 0)\) are zero. Then in every neighborhood of the point \((0, \ldots 0)\) there are infinitely many systems of values \((x_1, \ldots x_n)\) for which both \(\mathfrak{P}_0(x_1, \ldots x_n)\) and \(\mathfrak{P}_1(x_1, \ldots x_n)\) vanish. For once again express \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\) in terms of the variables \(t_1\), \(t_2\), \(\ldots\) \(t_n\) in the way indicated, determine the function \(\mathfrak{P}(t_2, \ldots t_n)\) and also choose the quantities \(\delta\), \(\delta_1\) as prescribed above. There are then infinitely many systems of values \((t_2, \ldots t_n)\) satisfying the conditions
\[|t_2|\leqq\delta_1, \ldots |t_n|\leqq\delta_1\]
for which
\[\mathfrak{P}(t_2, \ldots t_n) = 0,\]
and for each of these systems of values there is at least one value \NFolio{WE86}{126}of \(t_1\) smaller in absolute value than \(\delta\) that satisfies both equations
\[\begin{aligned} \mathrm{G}_0(t_1, t_2, \ldots t_n) &= 0, \\ G_1(t_1, t_2, \ldots t_n) &= 0 \end{aligned}.\]
What we had to prove follows at once.

In the domain of the quantities \(x_1\), \(\ldots\) \(x_n\) now take any domain about the point \((0, \ldots 0)\) such that for every system of values \((x_1, \ldots x_n)\) belonging to it the equations
\[\begin{aligned} \mathfrak{P}_0(x_1, \ldots x_n) &= G_0(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, \ldots t_n) \\ \mathfrak{P}_1(x_1, \ldots x_n) &= G_1(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_1(t_1, \ldots t_n) \end{aligned}\]
hold and \(\overline{\mathfrak{P}}_0(t_1, \ldots t_n)\), \(\overline{\mathfrak{P}}_1(t_1, \ldots t_n)\) are both nonzero. Let \((c_1, \ldots c_n)\) be any fixed system of values of \(x_1\), \(\ldots\) \(x_n\) in this domain and \((b_1, \ldots b_n)\) the corresponding system of values of \(t_1\), \(\ldots\) \(t_n\), and put
\[\begin{gathered} x_1=c_1+u_1, \ldots x_n=c_n+u_n \\ t_1=b_1+s_1, \ldots t_n=b_n+s_n, \end{gathered}\]
so that we have
\[\begin{gathered} u_1 = g_{11}s_1+\cdots+g_{1n}s_n, \ldots u_n = g_{n1}s_1+\cdots+g_{nn}s_n \\ \mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n) = G_0(b_1+s_1, b_2+s_2, \ldots b_n+s_n)\ \overline{\mathfrak{P}}_0(b_1+s_1, \ldots b_n+s_n) \\ \mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n) = G_1(b_1+s_1, b_2+s_2, \ldots b_n+s_n)\ \overline{\mathfrak{P}}_1(b_1+s_1, \ldots b_n+s_n) \end{gathered}.\]

Now \(\mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n)\), \(\mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n)\), considered as power series in \(u_1\), \(\ldots\) \(u_n\), can have a common divisor vanishing at the point \((u_1=0, \ldots u_n=0)\) only if \(\mathfrak{P}_0(c_1, \ldots c_n)\), \(\mathfrak{P}_1(c_1, \ldots c_n)\) are both zero. Then we also have
\[\begin{aligned} G_0(b_1, b_2, \ldots b_n) &= 0, \\ G_1(b_1, b_2, \ldots b_n) &= 0; \end{aligned}\]
\NFolio{WE86}{127}but we see from the expressions for \(G_0\), \(G_1\) that neither \(G_0(b_1+s_1, b_2, \ldots b_n)\) nor \(G_1(b_1+s_1, b_2, \ldots b_n)\) vanishes for every value of \(s_1\). Thus we can write
\Wide{\small}{3pt}{\[\begin{aligned} G_0(b_1+s_1, b_2+s_2, \ldots b_n+s_n) &\text{ in the form } \left(s_1^{m}+\overset{0}{\mathfrak{P}}(s_2, \ldots s_n)_1 s_1^{m-1}+\cdots+\overset{0}{\mathfrak{P}}(s_2, \ldots s_n)_m\right)\overline{\mathfrak{P}}(s_1, \ldots s_n)_0 \\ G_1(b_1+s_1, b_2+s_2, \ldots b_n+s_n) &\quad \text{„} \quad \text{„} \quad \text{„} \quad \left(s_1^{n}+\overset{1}{\mathfrak{P}}(s_2, \ldots s_n)_1 s_1^{n-1}+\cdots+\overset{1}{\mathfrak{P}}(s_2, \ldots s_n)_n\right)\overline{\mathfrak{P}}(s_1, \ldots s_n)_1 \end{aligned}\]}
in such a way that
\[\begin{aligned} &\overset{0}{\mathfrak{P}}(0, \ldots 0)_1, \ldots \overset{0}{\mathfrak{P}}(0, \ldots 0)_m, \\ &\overset{1}{\mathfrak{P}}(0, \ldots 0)_1, \ldots \overset{1}{\mathfrak{P}}(0, \ldots 0)_n \end{aligned}\]
are all zero, while \(\overline{\mathfrak{P}}(0, \ldots 0)_0\), \(\overline{\mathfrak{P}}(0, \ldots 0)_1\) both have values different from zero.

Suppose now that \(\mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n)\), \(\mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n)\) were both divisible by a third power series in \(u_1\), \(\ldots\) \(u_n\) vanishing at the point \((u_1=0, \ldots u_n=0)\). Then by what precedes, for every system of infinitely small values of \(s_2\), \(\ldots\) \(s_n\) we could find a value of \(s_1\), likewise infinitely small, for which
\[G_0(b_1+s_1, b_2+s_2, \ldots b_n+s_n), \quad G_1(b_1+s_1, b_2+s_2, \ldots b_n+s_n)\]
would both be zero. But then we should have
\[\mathfrak{P}(b_2+s_2, \ldots b_n+s_n) = 0\]
for every system of infinitely small values of \(s_2\), \(\ldots\) \(s_n\). By a well-known theorem this is possible only if
\[\mathfrak{P}(t_2, \ldots t_n)\]
vanishes for every system of values \(t_2\), \(\ldots\) \(t_n\) in the domain of convergence of the series, so that all the coefficients of the series are zero. But on our assumption about the series \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\), the series \(\mathfrak{P}(t_2, \ldots t_n)\) is not identically zero. We have thus proved:

\NFolio{WE86}{128}If the series
\[\mathfrak{P}_0(x_1, \ldots x_n), \quad \mathfrak{P}_1(x_1, \ldots x_n)\]
have no common divisor vanishing at the point \((x_1=0, \ldots x_n=0)\), then
\[\mathfrak{P}_0(c_1+u_1, \ldots c_n+u_n), \quad \mathfrak{P}_1(c_1+u_1, \ldots c_n+u_n),\]
considered as power series in \(u_1\), \(\ldots\) \(u_n\), likewise have no common divisor vanishing at the point \((u_1=0, \ldots u_n=0)\), provided we take the point \((x_1=c_1, \ldots x_n=c_n)\) in a certain neighborhood of the point \((x_1=0, \ldots x_n=0)\) --- the one defined above.

\Head{\SecKey{B5-s3}\HeadMark{B5-h585}{3. On the Theory of Single-Valued Analytic Functions of Any Number of Variables}3.\NL On the Theory of Single-Valued Analytic Functions of Any Number of Variables.}
I say that a single-valued analytic function \(f(x_1, \ldots x_n)\) behaves regularly at a given point \((a_1, \ldots a_n)\) if in some neighborhood of this point it can be represented by a series of the form
\[\begin{gathered} \sum\left\{A_{\nu_1, \ldots \nu_n}(x_1-a_1)^{\nu_1} \ldots (x_n-a_n)^{\nu_n}\right\} \\ (\nu_1, \ldots \nu_n = 0, \ldots \infty) \end{gathered},\]
where \(\nu_1\), \(\ldots\) \(\nu_n\) denote integers and the coefficients \(A_{\nu_1, \ldots \nu_n}\) are understood to be quantities independent of \(x_1\), \(\ldots\) \(x_n\). I then call this series a regular element of the function. Note that some or even all of the quantities \(a_1\), \(\ldots\) \(a_n\) may have the value \(\infty\) if we agree that the sign \(x-\infty\) is to mean the same thing as \(\frac{1}{x}\).

From this definition it follows at once:

If a single-valued analytic function \(f(x_1, \ldots x_n)\) behaves regularly at a given point \((a_1, \ldots a_n)\), it also behaves regularly at every point \((a_1', \ldots a_n')\) in a certain neighborhood of the first.

\NFolio{WE86}{129}For let \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) be the series that represents the function in question in the neighborhood of \((a_1, \ldots a_n)\). If we take any point \((a_1', \ldots a_n')\) in the interior of its domain of convergence, we can derive from it another series \(\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\) such that the equation
\[\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n') = \mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\]
holds for all systems of values \((x_1, \ldots x_n)\) in a certain neighborhood of the point \((a_1', \ldots a_n')\). Thus \(\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\) is also an element of the function \(f(x_1, \ldots x_n)\), and so the function behaves regularly at the point \((a_1', \ldots a_n')\) as well.

Thus all the points at which the function \(f(x_1, \ldots x_n)\) behaves regularly form a continuum of \(2n\) dimensions in the domain of the quantities \(x_1\), \(\ldots\) \(x_n\).

Now this continuum necessarily \Sp{has a boundary}.

For let \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) be any element of the function \(f\), and suppose the point \((a_1, \ldots a_n)\) is finite. Two cases can then arise:

1. If the series \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) converges for every system of finite values of the quantities \(x_1\), \(\ldots\) \(x_n\) and \(\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n')\) is any regular element of the function \(f\), then for every system of finite values of \(x_1\), \(\ldots\) \(x_n\) in the domain of convergence of the series \(\mathfrak{P}_1\) we have the equation
\[\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n') = \mathfrak{P}(x_1-a_1, \ldots x_n-a_n).\]
But this is impossible unless the quantities \(a_1'\), \(\ldots\) \(a_n'\) all have finite values. It follows that in the case under consideration a point \((x_1, \ldots x_n)\) lies in the interior or on the boundary of the continuum in question depending on whether or not the quantities \(x_1\), \(\ldots\) \(x_n\) all have finite values.

2. If all or some of the points on the boundary of the domain of convergence of the series \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) are finite, then, as is shown in the theory of functions, there is at least one among them at which \(f(x_1, \ldots x_n)\) does not behave regularly. Such a point then lies on the boundary of the continuum in question as well.

This settled, I call every point on the boundary of this continuum a \Sp{singular} point of the function in question.

\NFolio{WE86}{130}If \((a_1', \ldots a_n')\) is such a singular point, there may be a power series
\[\mathfrak{P}_0(x_1-a_1', \ldots x_n-a_n')\]
which vanishes for \(x_1=a_1'\), \(\ldots\) \(x_n=a_n'\) and is such that for all systems of values \((x_1, \ldots x_n)\) in a certain neighborhood of the point \((a_1', \ldots a_n')\) we can represent the product
\[\mathfrak{P}_0(x_1-a_1', \ldots x_n-a_n')\ f(x_1, \ldots x_n)\]
in the form
\[\mathfrak{P}_1(x_1-a_1', \ldots x_n-a_n').\]
In this case I call \((a_1', \ldots a_n')\) a \Sp{non-essential} singular point, in every other case an \Sp{essential} singular point.

But if \(n>1\), there are \Sp{two kinds of non-essential singular points, which we must be careful to distinguish.}

If \((a_1, \ldots a_n)\) is any such point, then for sufficiently small values of the differences \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) we can always represent the function \(f(x_1, \ldots x_n)\) in the form
\[\frac{\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)}{\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)}\]
in such a way that \(\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)\), \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) are not both divisible by a third series \(\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\) vanishing at the point \((a_1, \ldots a_n)\).

If then \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) has a value different from zero at the point \((a_1, \ldots a_n)\), for all systems of values \((x_1, \ldots x_n)\) in an infinitely small neighborhood of the point \((a_1, \ldots a_n)\) the value of \(f(x_1, \ldots x_n)\) is infinitely large, and hence
\[f(x_1, \ldots x_n)=\infty \text{ for } (x_1=a_1, \ldots x_n=a_n).\]

If, on the other hand, \(\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)\), \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) both vanish at the point \((a_1, \ldots a_n)\), then by introducing homogeneous linear functions \(t_1\), \(t_2\), \(\ldots\) \(t_n\) of \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) we can (by \Go{en-B5-s1}{Art. 1}) \NFolio{WE86}{131}write
\Wide{\small}{3pt}{\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &\text{ in the form } \left(t_1^{\mu}+\overset{0}{\mathfrak{P}}_1(t_2 \ldots t_n)t_1^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_2 \ldots t_n)\right)\overline{\mathfrak{P}}_0(x_1-a_1, \ldots x_n-a_n) \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &\quad \text{„} \quad \text{„} \quad \text{„} \quad \left(t_1^{\nu}+\overset{1}{\mathfrak{P}}_1(t_2 \ldots t_n)t_1^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_2 \ldots t_n)\right)\overline{\mathfrak{P}}_1(x_1-a_1, \ldots x_n-a_n) \end{aligned}\]}
in many different ways, so that
\[\overset{0}{\mathfrak{P}}_1(t_2, \ldots t_n), \ldots \overset{0}{\mathfrak{P}}_{\mu}(t_2, \ldots t_n), \quad \overset{1}{\mathfrak{P}}_1(t_2, \ldots t_n), \ldots \overset{1}{\mathfrak{P}}_{\nu}(t_2, \ldots t_n)\]
vanish for \(t_2=0\), \(\ldots\) \(t_n=0\), while \(\overline{\mathfrak{P}}_0(0, \ldots 0)\), \(\overline{\mathfrak{P}}_1(0, \ldots 0)\) are both nonzero, and the functions
\[\begin{aligned} &t_1^{\mu}+\overset{0}{\mathfrak{P}}_1(t_2, \ldots t_n)\,t_1^{\mu-1}+\cdots+\overset{0}{\mathfrak{P}}_{\mu}(t_2, \ldots t_n), \\ &t_1^{\nu}+\overset{1}{\mathfrak{P}}_1(t_2, \ldots t_n)\,t_1^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\nu}(t_2, \ldots t_n) \end{aligned}\]
have no common divisor vanishing at the point \((t_1=0, \ldots t_n=0)\). There are then countless systems of infinitely small values \(t_1\), \(t_2\), \(\ldots\) \(t_n\) for which the first of the above functions vanishes but the second does not vanish at the same time. It follows that in every neighborhood of \((a_1, \ldots a_n)\), however small, there are other points \((x_1, \ldots x_n)\) at which \(\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)\) vanishes but \(\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\) does not, so that at every such point \(f(x_1, \ldots x_n)=\infty\). But if \(b\) is any finite quantity we please to choose, the function
\[\frac{1}{f(x_1, \ldots x_n)-b}\]
has the same form in the neighborhood of the point \((a_1, \ldots a_n)\) as \(f(x_1, \ldots x_n)\). Thus in every neighborhood of \((a_1, \ldots a_n)\) there are also points at which
\[\frac{1}{f(x_1, \ldots x_n)-b} = \infty,\]
that is,
\[f(x_1, \ldots x_n) = b.\]
In the case we are now considering, then, \(f(x_1, \ldots x_n)\) \Sp{can take any value we please in an infinitely small neighborhood of the singular point \((a_1, \ldots a_n)\)} and so has no definite value at the point itself.

\NFolio{WE86}{132}One further remark:

The totality of points at which \(f(x_1, \ldots x_n)\) behaves like a rational function --- that is, the totality of nonsingular and non-essential singular points --- forms a continuum of \(2n\) dimensions whose boundary consists of the essential singular points.

If \((a_1, \ldots a_n)\) is any given point in the interior of this continuum and \(f(a_1, \ldots a_n)\) has a definite finite value, then, as we said above, \(f(x_1, \ldots x_n)\) behaves regularly everywhere in a certain neighborhood of the point \((a_1, \ldots a_n)\).

If \(f(a_1, \ldots a_n)=\infty\), then in every neighborhood of the point \((a_1, \ldots a_n)\) that contains no singular point of the function
\[\frac{1}{f(x_1, \ldots x_n)}\]
there are infinitely many points, forming a \((2n-2)\)-fold manifold, at which the function \(f(x_1, \ldots x_n)\) has the value \(\infty\), while at all the other points of this region it behaves regularly.

If, finally, \(f(x_1, \ldots x_n)\) has no definite value at the point \((a_1, \ldots a_n)\), then in every neighborhood of this point there are not only infinitely many other singular points at which \(f(x_1, \ldots x_n)\) has the value \(\infty\) --- as we proved a little while ago --- but also, if \(n>2\), infinitely many points at which \(f(x_1, \ldots x_n)\) has \Sp{no definite} value. We can show the latter as follows:

Let the equation
\[\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n)f(x_1, \ldots x_n) = \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\]
hold for all systems of values \((x_1, \ldots x_n)\) in the neighborhood of \((a_1, \ldots a_n)\), on the assumption, which we are entitled to make, that the power series \(\mathfrak{P}_0\), \(\mathfrak{P}_1\) have no common divisor vanishing at the point \((a_1, \ldots a_n)\). In the common domain of convergence of the two series take a point \((a_1', \ldots a_n')\), for the present quite arbitrarily, and put
\[\begin{gathered} x_1-a_1=\xi_1, \ldots x_n-a_n=\xi_n \\ x_1-a_1'=\xi_1', \ldots x_n-a_n'=\xi_n'. \end{gathered}\]
\NFolio{WE86}{133}Further, let \(c_{\varkappa}\) be the value of \(\xi_{\varkappa}\) for \(x_{\varkappa}=a_{\varkappa}'\), and let \(\eta_{\varkappa}=\xi_{\varkappa}-c_{\varkappa}\). Then \(\xi_{\varkappa}'\), \(\eta_{\varkappa}\) are linear functions of \(x_{\varkappa}\), both of which vanish for \(x_{\varkappa}=a_{\varkappa}'\). Hence we have
\[\eta_{\varkappa} = \frac{h_{\varkappa}\xi_{\varkappa}'}{1+l_{\varkappa}\xi_{\varkappa}'}, \quad \xi_{\varkappa}' = \frac{\eta_{\varkappa}}{h_{\varkappa}-l_{\varkappa}\eta_{\varkappa}} \tag{$\varkappa=1, \ldots n$}\]
where \(h_{\varkappa}\), \(l_{\varkappa}\) denote constants. (If \(a_{\varkappa}\) is not \(=\infty\), then \(h_{\varkappa}=1\), \(l_{\varkappa}=0\).) Now expand
\[\mathfrak{P}_0(c_1+\eta_1, \ldots c_n+\eta_n), \quad \mathfrak{P}_1(c_1+\eta_1, \ldots c_n+\eta_n)\]
in powers of \(\eta_1\), \(\ldots\) \(\eta_n\) and turn the resulting series into power series in \(\xi_1'\), \(\ldots\) \(\xi_n'\), which we may denote by
\[\mathfrak{P}_2(\xi_1', \ldots \xi_n'), \quad \mathfrak{P}_3(\xi_1', \ldots \xi_n').\]
Then for all systems of values \((x_1, \ldots x_n)\) in a certain neighborhood of the point \((a_1', \ldots a_n')\) we have the equations
\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_2(x_1-a_1', \ldots x_n-a_n'), \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_3(x_1-a_1', \ldots x_n-a_n'), \\ \mathfrak{P}_2(x_1-a_1', \ldots x_n-a_n')f(x_1, \ldots x_n) &= \mathfrak{P}_3(x_1-a_1', \ldots x_n-a_n'). \end{aligned}\]
Now choose --- as we can always do by what we proved at the end of \Go{en-B5-s2}{Art. 2} --- \(n\) positive quantities \(C_1\), \(\ldots\) \(C_n\) so that, first, the point \((\xi_1=C_1, \ldots \xi_n=C_n)\) lies in the common domain of convergence of the series \(\mathfrak{P}_0(\xi_1, \ldots \xi_n)\), \(\mathfrak{P}_1(\xi_1, \ldots \xi_n)\) and, second, if we subject \(c_1\), \(\ldots\) \(c_n\) to the conditions
\[|c_1|\leqq C_1, \ldots |c_n|\leqq C_n,\]
then \(\mathfrak{P}_0(c_1+\eta_1, \ldots c_n+\eta_n)\), \(\mathfrak{P}_1(c_1+\eta_1, \ldots c_n+\eta_n)\), considered as power series in \(\eta_1\), \(\ldots\) \(\eta_n\), have no common divisor vanishing at the point \((\eta_1=0, \ldots \eta_n=0)\). Clearly, then, the series \(\mathfrak{P}_2(x_1-a_1', \ldots x_n-a_n')\) and \(\mathfrak{P}_3(x_1-a_1', \ldots x_n-a_n')\) also have no common divisor vanishing at the point \((x_1=a_1', \ldots x_n=a_n')\). Hence by what we proved a little while ago \NFolio{WE86}{134}\(f(x_1, \ldots x_n)\) has no definite value at the point \((a_1', \ldots a_n')\) if \(\mathfrak{P}_2(0, \ldots 0)\), \(\mathfrak{P}_3(0, \ldots 0)\) are both zero. But if \(n>2\) there are, as we showed at the end of \Go{en-B5-s2}{No. 2}, infinitely many systems of values \((c_1, \ldots c_n)\) satisfying the above conditions for which the two equations
\[\mathfrak{P}_0(c_1, \ldots c_n) = 0, \quad \mathfrak{P}_1(c_1, \ldots c_n) = 0\]
hold. Thus to each of these systems of values, which together form a \((2n-4)\)-fold manifold, there corresponds in the domain of the quantities \(x_1\), \(\ldots\) \(x_n\), within the domain defined by the conditions
\[|x_1-a_1|\leqq C_1, \ldots |x_n-a_n|\leqq C_n,\]
a point \((a_1', \ldots a_n')\) at which \(f(x_1, \ldots x_n)\) has \Sp{no definite} value.

This leads to another important observation.

Given any two power series
\[\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n), \quad \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n),\]
let \(\mathfrak{G}\) denote the totality of points \((x_1, \ldots x_n)\) in the interior of their common domain of convergence. For these points we can define a single-valued function \(f(x_1, \ldots x_n)\) as follows:

If \(x_1'\), \(\ldots\) \(x_n'\) is a point of \(\mathfrak{G}\) at which \(\mathfrak{P}_0\), \(\mathfrak{P}_1\) do not both vanish, we put
\[f(x_1', \ldots x_n') = \frac{\mathfrak{P}_1(x_1'-a_1, \ldots x_n'-a_n)}{\mathfrak{P}_0(x_1'-a_1, \ldots x_n'-a_n)}.\]

But if at a point \((x_1', \ldots x_n')\) both \(\mathfrak{P}_1\) and \(\mathfrak{P}_0\) have the value zero, use the method given above to write
\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &\text{ in the form } \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n') \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &\quad \text{„} \quad \text{„} \quad \text{„} \quad \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n'), \end{aligned}\]
in such a way that the series \(\mathfrak{P}_2\), \(\mathfrak{P}_3\) have no common divisor vanishing at the point \((x_1=x_1', \ldots x_n=x_n')\). If then
\[\mathfrak{P}_2(0, \ldots 0), \quad \mathfrak{P}_3(0, \ldots 0)\]
\NFolio{WE86}{135}are not both zero, we put
\[f(x_1', \ldots x_n') = \frac{\mathfrak{P}_3(0, \ldots 0)}{\mathfrak{P}_2(0, \ldots 0)}.\]
If, on the other hand, both
\[\mathfrak{P}_3(0, \ldots 0) = 0 \text{ and } \mathfrak{P}_2(0, \ldots 0) = 0,\]
then \(f(x_1, \ldots x_n)\) is to have no definite value at the point \((x_1', \ldots x_n')\).

We can also put it this way. If \((x_1', \ldots x_n')\) is any given point of \(\mathfrak{G}\), we can always find two power series
\[\mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n'), \quad \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')\]
with no common divisor vanishing at the point \((x_1=x_1', \ldots x_n=x_n')\), such that the equation
\[\mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) = \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')\,\mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n)\]
holds at all points in a certain neighborhood of the point \((x_1', \ldots x_n')\). We are then to put
\[f(x_1', \ldots x_n') = \frac{\mathfrak{P}_3(0, \ldots 0)}{\mathfrak{P}_2(0, \ldots 0)},\]
with the proviso that if \(f(x_1', \ldots x_n')\), so represented, takes the form \(\frac{0}{0}\), we are to assign no definite value to the function \(f\) at the point \((x_1', \ldots x_n')\).

We must now show that the function \(f(x_1, \ldots x_n)\) so defined is a single-valued analytic function in the region \(\mathfrak{G}\), that the points at which according to our definition it has the value \(\infty\) or is indeterminate are non-essential singular points in the sense established above, and that at all other points it behaves regularly.

Let \((x_1', \ldots x_n')\) be any given point of \(\mathfrak{G}\), and suppose we have
\[\begin{aligned} \mathfrak{P}_0(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')\cdot \mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n') \\ \mathfrak{P}_1(x_1-a_1, \ldots x_n-a_n) &= \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')\cdot \mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n'), \end{aligned}\]
\NFolio{WE86}{136}where \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\mathfrak{P}_4\) have the same meaning as above and \(\mathfrak{P}_4\) may reduce to a constant. By what we proved above we can now choose a neighborhood of the point \((x_1', \ldots x_n')\) with the following property. Take any given point \((x_1'', \ldots x_n'')\) of this neighborhood and derive from \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\mathfrak{P}_4\) the three power series \(\overline{\mathfrak{P}}_2\), \(\overline{\mathfrak{P}}_3\), \(\overline{\mathfrak{P}}_4\) in \(x_1-x_1''\), \(\ldots\) \(x_n-x_n''\) for which the equations
\[\begin{aligned} \mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n') &= \overline{\mathfrak{P}}_2(x_1-x_1'', \ldots x_n-x_n'') \\ \mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n') &= \overline{\mathfrak{P}}_3(x_1-x_1'', \ldots x_n-x_n'') \\ \mathfrak{P}_4(x_1-x_1', \ldots x_n-x_n') &= \overline{\mathfrak{P}}_4(x_1-x_1'', \ldots x_n-x_n'') \end{aligned}\]
hold for sufficiently small values of these differences. Then the two series \(\overline{\mathfrak{P}}_2\), \(\overline{\mathfrak{P}}_3\) have no common divisor vanishing at the point \((x_1=x_1'', \ldots x_n=x_n'')\). If now \(f(x_1'', \ldots x_n'')\) has a definite finite value, we have
\[\begin{aligned} f(x_1'', \ldots x_n'') &= \frac{\overline{\mathfrak{P}}_3(0, \ldots 0)}{\overline{\mathfrak{P}}_2(0, \ldots 0)} \\ &= \frac{\mathfrak{P}_3(x_1''-x_1', \ldots x_n''-x_n')}{\mathfrak{P}_2(x_1''-x_1', \ldots x_n''-x_n')} \end{aligned},\]
that is, the equation
\[f(x_1, \ldots x_n) = \frac{\mathfrak{P}_3(x_1-x_1', \ldots x_n-x_n')}{\mathfrak{P}_2(x_1-x_1', \ldots x_n-x_n')}\]
holds in a certain neighborhood of the point \((x_1', \ldots x_n')\) for all points \((x_1, \ldots x_n)\) at which \(f(x_1, \ldots x_n)\) has a definite finite value. Hence if \(\mathfrak{P}_2(0, \ldots 0)\) is \Sp{not} \(=0\), \(f(x_1, \ldots x_n)\) behaves regularly at the point \((x_1', \ldots x_n')\).

If \(\mathfrak{P}_2(0, \ldots 0)=0\), but \(\mathfrak{P}_3(0, \ldots 0)\) does not vanish, then for any prescribed finite quantity we can take the neighborhood of \((x_1', \ldots x_n')\) in question so small that at every point of it the absolute value of \(f(x_1, \ldots x_n)\) exceeds that quantity. Thus we must put \(f(x_1', \ldots x_n')=\infty\), as the expression for \(f(x_1, \ldots x_n)\) indicates.

If, finally, \(\mathfrak{P}_2(0, \ldots 0)\), \(\mathfrak{P}_3(0, \ldots 0)\) are both zero, then, as we showed above, in every neighborhood of \NFolio{WE86}{137}\((x_1', \ldots x_n')\), however small, there are points at which the function \(f(x_1, \ldots x_n)\) takes any prescribed value. Thus it has no definite value at the point \((x_1', \ldots x_n')\) itself.

This proves that the function \(f(x_1, \ldots x_n)\) defined as above behaves everywhere in the domain \(\mathfrak{G}\) like a rational function.

\Head{\SecKey{B5-s4}\HeadMark{B5-h617}{4. On the Theory of Entire Single-Valued Functions of Any Number of Variables}4.\NL On the Theory of Entire Single-Valued Functions of Any Number of Variables.}
It follows from what precedes that a power series \(\mathfrak{P}(x_1, \ldots x_n)\) converging for every system of finite values of the variables \(x_1\), \(\ldots\) \(x_n\) represents a single-valued function \(f(x_1, \ldots x_n)\) that behaves regularly at every point in the finite part of the domain of the quantities \((x_1, \ldots x_n)\).

Conversely, we know that every single-valued function \(f(x_1, \ldots x_n)\) that behaves regularly at all points in the finite part of the domain \((x_1, \ldots x_n)\) can be expressed by a series \(\mathfrak{P}(x_1, \ldots x_n)\) converging for every system of finite values of \(x_1\), \(\ldots\) \(x_n\).

I call such a function \(f(x_1, \ldots x_n)\) an \Sp{entire} function. If the series that represents it has infinitely many terms whose coefficients are nonzero, the function is transcendental.

Further, if we are given two power series \(\mathfrak{P}_0(x_1, \ldots x_n)\), \(\mathfrak{P}_1(x_1, \ldots x_n)\), both converging for every system of finite values of \(x_1\), \(\ldots\) \(x_n\), the quotient
\[\frac{\mathfrak{P}_1(x_1, \ldots x_n)}{\mathfrak{P}_0(x_1, \ldots x_n)}\]
defines, according to the rules laid down in \Go{en-B5-s3}{Art. 3}, a single-valued function \(f(x_1, \ldots x_n)\) characterized by its behaving like a rational function at every point in the finite part of the domain of the quantities \((x_1, \ldots x_n)\).

But conversely, can every single-valued function \(f(x_1, \ldots x_n)\) that behaves everywhere in the finite part like a rational function --- so that for any system \((a_1, \ldots a_n)\) of finite values it can be expressed in a certain neighborhood of the point \((a_1, \ldots a_n)\) as the quotient of two power series \NFolio{WE86}{138}in \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) --- also be represented as the quotient of two power series converging for every system of finite values of \(x_1\), \(\ldots\) \(x_n\)? For functions of several variables this question is still open and seems to present very considerable difficulties.

But there is another question bound up with this one.

Every rational function of \(x_1\), \(\ldots\) \(x_n\) can be represented as the quotient of two entire functions of these variables, and indeed in such a way that the dividend and the divisor have no common divisor. The dividend and the divisor then vanish together only at points at which the function has no definite value. The question thus arises whether, when a function can be represented as the quotient of two entire functions of \(x_1\), \(\ldots\) \(x_n\), at least one of them transcendental, we can also do this in such a way that the quotient takes the form \(\frac{0}{0}\) only for those systems of values of the variables for which the function is indeterminate --- in other words, so that from the values of the dividend and the divisor at a given point we can tell at once whether or not the function has a definite value at this point, and how it behaves in the neighborhood of the point. This question too has so far been settled only for functions of one variable --- and for these the answer is yes.

But in a number of cases where a single-valued function of several variables is defined by analytic conditions, we can settle the questions just raised by means of a theorem which I will now develop in detail.

Let \(f(x_1, \ldots x_n)\) now denote an entire function (transcendental or rational) of the variables \(x_1\), \(\ldots\) \(x_n\). Substitute for these quantities entire linear functions of one variable \(\tau\)
\[x_1=a_1+c_1\tau, \ldots x_n=a_n+c_n\tau\]
and \(f(x_1, \ldots x_n)\) becomes an entire function of \(\tau\) which in general --- that is, if we subject the quantities \(c_1\), \(\ldots\) \(c_n\) to a restriction I will give in a moment --- does not vanish for every value of \(\tau\). For if we expand \(f(x_1, \ldots x_n)\) in powers of \(x_1-a_1\), \(\ldots\) \(x_n-a_n\), it takes the form
\[\sum_{\nu=0}^{\infty}(x_1-a_1, \ldots x_n-a_n)^{\nu}\]
\NFolio{WE86}{139}where \((x_1-a_1, \ldots x_n-a_n)^{\nu}\) denotes a homogeneous entire function of \(x_1-a_1\), \(\ldots\) \(x_n-a_n\). Thus the quantities \(c_1\), \(\ldots\) \(c_n\) need only satisfy the condition that the expressions
\[(c_1, \ldots c_n)^{\nu}\]
are not all zero. On this assumption, let the first term with a nonvanishing coefficient in the expansion of \(f(a_1+c_1\tau, \ldots a_n+c_n\tau)\) in powers of \(\tau\) be of order \(\mu\). Then we have
\[f(a_1+c_1\tau, \ldots a_n+c_n\tau) = C_{\mu}\tau^{\mu}+C_{\mu+1}\tau^{\mu+1}+\cdots\]
where \(C_{\mu}\) is nonzero. It follows that for sufficiently small values of \(\tau\)
\[\frac{d\log f(a_1+c_1\tau, \ldots a_n+c_n\tau)}{d\tau} = \mu\tau^{-1}+\mathfrak{P}(\tau).\]
If then we put
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
where \(f_1(x_1, \ldots x_n)\), \(\ldots\) \(f_n(x_1, \ldots x_n)\) are single-valued functions that behave like rational functions at every point in the finite part of the domain \((x_1, \ldots x_n)\) and satisfy the equations
\[\frac{\partial f_{\alpha}(x_1, \ldots x_n)}{\partial x_{\beta}} = \frac{\partial f_{\beta}(x_1, \ldots x_n)}{\partial x_{\alpha}} \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta&=1, \ldots n \end{aligned}\right),\]
we have
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = \left(\mu\tau^{-1}+\mathfrak{P}(\tau)\right)d\tau\]
on putting
\[x_1=a_1+c_1\tau, \ldots x_n=a_n+c_n\tau,\]
and \(\mu\) is then \Sp{always either zero or a positive integer.}

We can now state the following \Sp{converse} of this theorem:

\noindent Let \(n\) functions
\[f_1(x_1, \ldots x_n), \ldots f_n(x_1, \ldots x_n)\]
\NFolio{WE86}{140}be given which satisfy the following conditions:

1) They are to be single-valued functions with no essential singular points in the finite part of the domain of the quantities \((x_1, \ldots x_n)\).

2) The differential expression
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
must satisfy the conditions of integrability expressed by the equations
\[\frac{\partial f_{\alpha}(x_1, \ldots x_n)}{\partial x_{\beta}} = \frac{\partial f_{\beta}(x_1, \ldots x_n)}{\partial x_{\alpha}} \quad \left(\begin{aligned} \alpha&=1 \ldots n \\ \beta&=1 \ldots n \end{aligned}\right).\]

3) If we substitute for \(x_1\), \(\ldots\) \(x_n\) any entire linear functions of one variable \(\tau\):
\[x_1=a_1+c_1\tau, \ldots x_n=a_n+c_n\tau\]
then for sufficiently small values of \(\tau\)
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} \text{ must take the form } \left(\mu\tau^{-1}+\mathfrak{P}(\tau)\right)d\tau\]
and \(\mu\) must then be either zero or a positive integer, provided that in the representation of
\[\sum_{\alpha=1}^{n}c_{\alpha}f_{\alpha}(x_1, \ldots x_n)\]
in the neighborhood of the point \((a_1, \ldots a_n)\) as the quotient of two power series in \(x_1-a_1\), \(\ldots\) \(x_n-a_n\), the indicated substitutions do not make the divisor identically zero.

\Sp{Then the differential equation}
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
\NFolio{WE86}{141}\Sp{has an entire function \(f(x_1, \ldots x_n)\) as a solution}, and this function is completely determined once we fix the value of any one of its coefficients that the above equation does not force to be zero. We may choose this value as we please.

To prove this theorem I assume first that in a certain neighborhood of the point \((0, \ldots 0)\) we can write each function \(f_{\alpha}\) in the form
\[\begin{aligned} f_{\alpha}(x_1, \ldots x_n) &= \mathfrak{P}_{\alpha}(x_1, \ldots x_n) \\ &= \sum_{\nu=0}^{\infty}(x_1, \ldots x_n)_{\alpha}^{\nu} \end{aligned}.\]
Then by condition (2) we have
\[\frac{\partial(x_1, \ldots x_n)_{\alpha}^{\nu}}{\partial x_{\beta}} = \frac{\partial(x_1, \ldots x_n)_{\beta}^{\nu}}{\partial x_{\alpha}}.\]
If we put
\[(x_1, \ldots x_n)^{\nu+1} = \sum_{\alpha=1}^{n}\frac{1}{\nu+1}(x_1, \ldots x_n)_{\alpha}^{\nu}x_{\alpha}\]
we have
\[d(x_1, \ldots x_n)^{\nu+1} = \sum_{\alpha=1}^{n}\left\{\frac{1}{\nu+1}(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha}\right\}+\frac{1}{\nu+1}\sum_{\alpha=1}^{n}\sum_{\beta=1}^{n}\frac{\partial(x_1, \ldots x_n)_{\alpha}^{\nu}}{\partial x_{\beta}}x_{\alpha}dx_{\beta}.\]
But
\[\begin{aligned} \sum_{\alpha=1}^{n}\sum_{\beta=1}^{n}\frac{\partial(x_1, \ldots x_n)_{\alpha}^{\nu}}{\partial x_{\beta}}x_{\alpha}dx_{\beta} &= \sum_{\alpha=1}^{n}\sum_{\beta=1}^{n}\frac{\partial(x_1, \ldots x_n)_{\beta}^{\nu}}{\partial x_{\alpha}}x_{\alpha}dx_{\beta} \\ &= \sum_{\beta=1}^{n}\nu(x_1, \ldots x_n)_{\beta}^{\nu}dx_{\beta} \\ &= \sum_{\alpha=1}^{n}\nu(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha}, \end{aligned}\]
and hence
\[\begin{gathered} d(x_1, \ldots x_n)^{\nu+1} = \sum_{\alpha=1}^{n}(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha}, \\ \sum_{\alpha=1}^{n}\sum_{\nu=0}^{\infty}(x_1, \ldots x_n)_{\alpha}^{\nu}dx_{\alpha} = d\sum_{\nu=0}^{\infty}(x_1, \ldots x_n)^{\nu+1} \end{gathered}.\]
\NFolio{WE86}{142}Thus if we take \(C\) to be an arbitrary constant and expand the expression
\[Ce^{\sum\limits_{\nu=0}^{\infty}(x_1, \ldots x_n)^{\nu+1}}\]
in powers of \(x_1\), \(\ldots\) \(x_n\), the resulting power series, substituted for \(f(x_1, \ldots x_n)\), satisfies the differential equation in question and certainly converges in the common domain of convergence of the expansions of \(f_1(x_1, \ldots x_n)\), \(\ldots\) \(f_n(x_1, \ldots x_n)\).

Second, I assume that for all systems of values \((x_1, \ldots x_n)\) in a certain neighborhood of the point \((0, \ldots 0)\) we have
\[f_{\alpha}(x_1, \ldots x_n) = \frac{\mathfrak{P}_{\alpha}^{(1)}(x_1, \ldots x_n)}{\mathfrak{P}_{\alpha}^{(0)}(x_1, \ldots x_n)}\]
and here I observe that we need not assume that \(\mathfrak{P}_{\alpha}^{(0)}(x_1, \ldots x_n)\), \(\mathfrak{P}_{\alpha}^{(1)}(x_1, \ldots x_n)\) have no common divisor vanishing at the point \((x_1=0, \ldots x_n=0)\). Now substitute for \(x_1\), \(\ldots\) \(x_n\) homogeneous linear functions of \(n\) other variables \(t_1\), \(\ldots\) \(t_n\)
\[x_{\alpha} = \sum_{\beta=1}^{n}g_{\alpha\beta}t_{\beta}. \tag{$\alpha=1, \ldots n$}\]
This changes the differential
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
into another of the form
\[\sum_{\alpha=1}^{n}\varphi_{\alpha}(t_1, \ldots t_n)dt_{\alpha}\]
for which the conditions of integrability are likewise satisfied. We must choose the constants \(g_{\alpha\beta}\) so that the determinant
\[\begin{vmatrix} g_{11} & g_{12} & \cdots & g_{1n} \\ g_{21} & g_{22} & \cdots & g_{2n} \\ \hdotsfor{4} \\ g_{n1} & g_{n2} & \cdots & g_{nn} \end{vmatrix}\]
\NFolio{WE86}{143}differs from zero and so that when we expand the functions
\[\mathfrak{P}_1^{(0)}(g_{11}t_1, \ldots g_{n1}t_1), \ldots \mathfrak{P}_n^{(0)}(g_{11}t_1, \ldots g_{n1}t_1)\]
in powers of \(t_1\), in each expansion at least one coefficient is nonzero.

We can then write
\[\varphi_{\alpha}(t_1, \ldots t_n) \text{ in the form } \frac{\mathfrak{P}_{\alpha}(t_1, \ldots t_n)}{\mathfrak{P}_0(t_1, \ldots t_n)},\]
and \(\mathfrak{P}_0(t_1, 0, \ldots 0)\) is a power series in \(t_1\) whose coefficients are not all zero. If the initial term of this series is of order \(l\), take a positive quantity \(\delta_1\) such that the point \((t_1=\delta_1, t_2=0, \ldots t_n=0)\) lies inside the common domain of convergence of the series
\[\mathfrak{P}_0(t_1, \ldots t_n), \mathfrak{P}_1(t_1, \ldots t_n), \ldots \mathfrak{P}_n(t_1, \ldots t_n)\]
and the function
\[t_1^{-l}\mathfrak{P}_0(t_1, 0, \ldots 0)\]
has a nonzero value for every value of \(t_1\) whose absolute value is no greater than \(\delta_1\). If we then choose any second positive quantity \(\delta'\) smaller than \(\delta_1\), we can find \(n-1\) others \(\delta_2\), \(\ldots\) \(\delta_n\) such that the point \((t_1=\delta_1, t_2=\delta_2, \ldots t_n=\delta_n)\) lies inside the common domain of convergence of the series \(\mathfrak{P}_0\), \(\mathfrak{P}_1\), \(\ldots\) \(\mathfrak{P}_n\) and for every system of values \((t_1, t_2, \ldots t_n)\) satisfying the conditions
\[\EqKey{en-eq-635-A}\delta_1\geqq|t_1|\geqq\delta', \quad |t_2|\leqq\delta_2, \ldots |t_n|\leqq\delta_n \tag*{A)}\]
we have
\[|\mathfrak{P}_0(t_1, 0, \ldots 0)|>|\mathfrak{P}_0(t_1, t_2, \ldots t_n)-\mathfrak{P}_0(t_1, 0, \ldots 0)|.\]
Then, as we showed in \Go{en-B5-s1}{Art. 1}, for every system of values \((t_2, \ldots t_n)\) satisfying the conditions
\[|t_2|\leqq\delta_2, \ldots |t_n|\leqq\delta_n \tag*{B)}\]
\NFolio{WE86}{144}among those values of \(t_1\) for which \(|t_1|\leqq\delta_1\), at most \(l\) satisfy the equation
\[\mathfrak{P}_0(t_1, t_2, \ldots t_n) = 0,\]
and these are all smaller in absolute value than \(\delta'\). Now let \((t_2', \ldots t_n')\) be any system of fixed values of \(t_2\), \(\ldots\) \(t_n\) satisfying the conditions B), and let the equation
\[\mathfrak{P}_0(t_1, t_2', \ldots t_n') = 0\]
have \(r\) distinct roots
\[t_1', t_1'', \ldots t_1^{(r)}\]
smaller in absolute value than \(\delta'\). If we then put
\[t_1=t_1'+\tau, \quad t_2=t_2', \ldots t_n=t_n'\]
the quantities \(x_1\), \(\ldots\) \(x_n\) become entire linear functions of \(\tau\) satisfying the condition given above (under 3), since
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = \sum_{\alpha=1}^{n}\frac{\mathfrak{P}_{\alpha}(t_1, \ldots t_n)}{\mathfrak{P}_0(t_1, \ldots t_n)}dt_{\alpha}\]
and \(\mathfrak{P}_0(t_1'+\tau, t_2', \ldots t_n')\) does not vanish for every value of \(\tau\). Thus for sufficiently small values of \(\tau\) we get
\[\varphi_1(t_1'+\tau, t_2', \ldots t_n') = \frac{m'}{\tau}+\mathfrak{P}'(\tau)\]
where \(m'\) is an integer \(\geqq 0\), and likewise
\[\varphi_1(t_1''+\tau, t_2', \ldots t_n') = \frac{m''}{\tau}+\mathfrak{P}''(\tau), \ldots \varphi_1(t_1^{(r)}+\tau, t_2', \ldots t_n') = \frac{m^{(r)}}{\tau}+\mathfrak{P}^{(r)}(\tau)\]
where \(m''\), \(\ldots\) \(m^{(r)}\) are also nonnegative integers. It follows that the difference
\[\varphi_1(t_1, t_2', \ldots t_n')-\left(\frac{m'}{t_1-t_1'}+\frac{m''}{t_1-t_1''}+\cdots+\frac{m^{(r)}}{t_1-t_1^{(r)}}\right)\]
\NFolio{WE86}{145}does not become infinitely large for any value of \(t_1\) smaller in absolute value than \(\delta_1\) and can accordingly be represented in the form
\[\mathfrak{P}(t_1).\]
Thus if we put
\[\varphi(t) = (t-t_1')^{m'}(t-t_1'')^{m''} \ldots (t-t_1^{(r)})^{m^{(r)}}\]
we have for every value of \(t_1\) satisfying the condition \(|t_1|<\delta_1\)
\[\varphi_1(t_1, t_2', \ldots t_n') = \frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1}+\mathfrak{P}(t_1).\]
But we can find the function \(\varphi(t)\) without having to determine the quantities \(t_1'\), \(t_1''\), \(\ldots\) \(t_1^{(r)}\) and the corresponding numbers \(m'\), \(m''\), \(\ldots\) \(m^{(r)}\).

If we subject the quantities \(t_1\), \(t_2\), \(\ldots\) \(t_n\) to the conditions
\[\EqKey{en-eq-636-C}|t_1|\leqq\delta_1, |t_2|\leqq\delta_2, \ldots |t_n|\leqq\delta_n, \tag*{C)}\]
we can put \(\mathfrak{P}_0(t_1, t_2, \ldots t_n)\), as indicated above (in \Go{en-B5-s1}{Art. 1}), in the form
\[G_0(t_1, t_2, \ldots t_n)\ \overline{\mathfrak{P}}_0(t_1, \ldots t_n)\]
in such a way that \(\overline{\mathfrak{P}}_0(t_1, \ldots t_n)\) vanishes for no system of values \((t_1, t_2, \ldots t_n)\) satisfying the preceding conditions. The function \(G_0(t_1, t_2, \ldots t_n)\) cannot then become infinitely small when we subject the quantities \(t_1\), \(t_2\), \(\ldots\) \(t_n\) to the conditions \Go{en-eq-635-A}{(A)}. For all systems of values \((t_1, t_2, \ldots t_n)\) satisfying these conditions we can therefore expand
\[\frac{1}{G_0(t_1, t_2, \ldots t_n)}\]
in a uniformly convergent series of the form
\[\sum_{\nu=0}^{\infty}\mathrm{T}_{\nu}t_1^{-l-\nu}\]
\NFolio{WE86}{146}in which the coefficients \(\mathrm{T}_{\nu}\) are ordinary power series in \(t_2\), \(\ldots\) \(t_n\). This series, considered as a power series in \(t_1\), \(t_2\), \(\ldots\) \(t_n\), then converges in every arrangement of its terms as well. The same holds for the ordinary power series in \(t_1\), \(t_2\), \(\ldots\) \(t_n\) into which the quotient
\[\frac{\mathfrak{P}_1(t_1, \ldots t_n)}{\overline{\mathfrak{P}}_0(t_1, \ldots t_n)}\]
can be transformed. Thus for the systems of values \((t_1, \ldots t_n)\) we are now considering, we have the function \(\varphi_1(t_1, \ldots t_n)\) represented by a power series in the quantities \(t_1\), \(t_2\), \(\ldots\) \(t_n\) converging in every arrangement of its terms. It contains infinitely many negative powers of \(t_1\) but no negative powers of \(t_2\), \(\ldots\) \(t_n\) and so can be put in the form
\[\sum_{\mu=0}^{\infty}\mathfrak{P}^{(-\mu-1)}(t_2, \ldots t_n)t_1^{-\mu-1}+\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)t_1^{\nu}.\FnM{en7}\]\par\nobreak \FnT{en7}{We can also get this series by writing (under the assumption \(\delta_1\geqq|t_1|\geqq\delta')\) the function \(\varphi_1(t_1, t_2, \ldots t_n)\) as a power series in \(t_2\), \(\ldots\) \(t_n\) and then expanding its coefficients, all of which have the form
\[\frac{\mathfrak{P}(t_1)}{\mathfrak{P}_0^{\nu}(t_1, 0 \ldots 0)},\]
in ascending powers of \(t_1\).}

But when \(|t_1|\geqq\delta'\) we can also expand
\[\frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = \frac{m'}{t_1-t_1'}+\frac{m''}{t_1-t_1''}+\cdots+\frac{m^{(r)}}{t_1-t_1^{(r)}}\]
in a series of the form
\[\sum_{\mu=0}^{\infty}\mathrm{T}_{\mu+1}'t_1^{-\mu-1},\]
and in particular we then have \(\mathrm{T}_1'=m'+m''+\cdots+m^{(r)}\). Thus we have
\[\varphi_1(t_1, t_2', \ldots t_n')-\frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = \sum_{\mu=0}^{\infty}\left\{\mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n')-\mathrm{T}_{\mu+1}'\right\}t_1^{-\mu-1}+\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2', \ldots t_n')t_1^{\nu}.\]

\NFolio{WE86}{147}Now by what we observed above all the terms of this series containing a negative power of \(t_1\) must vanish. Thus we have
\[\mathrm{T}_{\mu+1}' = \mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n'). \tag{$\mu=0, \ldots \infty$}\]

Hence \(\mathfrak{P}^{(-1)}(t_2, \ldots t_n)\) is an integer for every system of values \((t_2, \ldots t_n)\) under consideration. It follows that \(\mathfrak{P}^{(-1)}(t_2, \ldots t_n)\) reduces to a term independent of \(t_2\), \(\ldots\) \(t_n\). For otherwise \(\mathfrak{P}^{(-1)}(t_2, \ldots t_n)\) would be a continuous function of \(t_2 \ldots t_n\) that could also take values other than integers. Thus the sum \((m'+m''+\cdots+m^{(r)})\) is independent of the system of values \((t_2', \ldots t_n')\) chosen, and we can find it by putting \(t_2'=0\), \(\ldots\) \(t_n'=0\) simultaneously.

Now when we put \(t_2'\), \(\ldots\) \(t_n'\) all equal to zero, we have
\[\begin{gathered} \varphi_1(t_1, 0 \ldots 0) = \sum_{\mu=0}^{\infty}\mathfrak{P}^{(-\mu-1)}(0, \ldots 0)t_1^{-\mu-1}+\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(0, \ldots 0)t_1^{\nu} \\ \frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = (m'+m''+\cdots+m^{(r)})t_1^{-1} \end{gathered},\]
and all the terms containing negative powers of \(t_1\) must drop out of the difference of the expressions on the right of these equations. We see, then, that the expansion of
\[\varphi_1(t_1, 0, \ldots 0)\]
for every value of \(t_1\) whose absolute value is \(\leqq\delta_1\) has the form
\[mt_1^{-1}+\mathfrak{P}(t_1),\]
where \(m\) denotes an integer which is \(\geqq 0\), and that we have
\[m'+m''+\cdots+m^{(r)} = m.\]
Note also that \(m\) is always \(>0\) unless every function \(\mathfrak{P}_{\alpha}^{(1)}(x_1, \ldots x_n)\) is divisible by \(\mathfrak{P}_{\alpha}^{(0)}(x_1, \ldots x_n)\), a case we have already dealt with and must exclude here.

\NFolio{WE86}{148}Now that we have found the degree of the function \(\varphi(t_1)\), let us put
\[\varphi(t_1) = t_1^{m}+F_1't_1^{m-1}+\cdots+F_m'\]
so that for those values of \(t_1\) that satisfy the condition
\[\delta_1\geqq|t_1|\geqq\delta'\]
we have, to begin with,
\Wide{\small}{3pt}{\[\begin{gathered} \frac{1}{\varphi(t_1)}\frac{d\varphi(t_1)}{dt_1} = \sum_{\mu=0}^{\infty}\mathrm{T}_{\mu+1}'t_1^{-\mu-1} = \sum_{\mu=0}^{\infty}\mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n')t_1^{-\mu-1}, \\ mt_1^{m-1}+(m-1)F_1't_1^{m-2}+\cdots+F_{m-1}' = \left(t_1^{m}+F_1't_1^{m-1}+\cdots+F_m'\right)\left\{mt_1^{-1}+\sum_{\mu=1}^{\infty}\mathfrak{P}^{(-\mu-1)}(t_2', \ldots t_n')t_1^{-\mu-1}\right\} \end{gathered}.\]}
This gives the equations
\[\begin{aligned} &F_1'+\mathfrak{P}^{(-2)}(t_2', \ldots t_n') = 0 \\ &2F_2'+F_1'\cdot \mathfrak{P}^{(-2)}(t_2', \ldots t_n')+\mathfrak{P}^{(-3)}(t_2', \ldots t_n') = 0 \\ &3F_3'+F_2'\cdot \mathfrak{P}^{(-2)}(t_2', \ldots t_n')+F_1'\cdot \mathfrak{P}^{(-3)}(t_2', \ldots t_n')+\mathfrak{P}^{(-4)}(t_2', \ldots t_n') = 0 \\ &\hdotsfor{1} \\ &mF_m'+F_{m-1}'\mathfrak{P}^{(-2)}(t_2', \ldots t_n')+F_{m-2}'\mathfrak{P}^{(-3)}(t_2', \ldots t_n')+\cdots+\mathfrak{P}^{(-m-1)}(t_2', \ldots t_n') = 0. \end{aligned}\]

From these equations we can determine the quantities \(F_1'\), \(\ldots\) \(F_m'\). If in the expressions for them we substitute the indeterminate quantities \(t_2\), \(\ldots\) \(t_n\) for \(t_2'\), \(\ldots\) \(t_n'\), denote by
\[F_{\mu}(t_2, \ldots t_n)\]
the power series in \(t_2\), \(\ldots\) \(t_n\) that \(F_{\mu}'\) then becomes, and put
\[\varphi(t_1, t_2, \ldots t_n) = t_1^{m}+F_1(t_2, \ldots t_n)t_1^{m-1}+\cdots+F_m(t_2, \ldots t_n)\]
then what precedes proves that for every system of values \((t_1, t_2, \ldots t_n)\) satisfying the stated conditions we have
\[\varphi_1(t_1, t_2, \ldots t_n)-\frac{\partial\log\varphi(t_1, t_2, \ldots t_n)}{\partial t_1} = \sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)t_1^{\nu}.\]
\NFolio{WE86}{149}But since the series on the right of this equation contains no negative powers of \(t_1\), it converges for every system of values \((t_1, t_2, \ldots t_n)\) satisfying the conditions \Go{en-eq-636-C}{(C)}, and, as we see from the way we formed it, independently of the order of its terms. The same holds for the series
\[F_1(t_2, \ldots t_n), \ldots F_m(t_2, \ldots t_n)\]
thus the above equation holds for every system of values \((t_1, \ldots t_n)\) satisfying the last conditions given.

Now if \(\alpha>1\), we have
\[\begin{gathered} \frac{\partial\varphi_{\alpha}(t_1, \ldots t_n)}{\partial t_1} = \frac{\partial\varphi_1(t_1, \ldots t_n)}{\partial t_{\alpha}} = \frac{\partial^2\log\varphi(t_1, \ldots t_n)}{\partial t_1\partial t_{\alpha}}+\frac{\partial}{\partial t_{\alpha}}\sum_{\nu=0}^{\infty}\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)t_1^{\nu}, \\ \frac{\partial}{\partial t_1}\left\{\varphi_{\alpha}(t_1, \ldots t_n)-\frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}}\right\} = \frac{\partial}{\partial t_1}\sum_{\nu=0}^{\infty}\left\{\frac{t_1^{\nu+1}}{\nu+1}\frac{\partial\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)}{\partial t_{\alpha}}\right\}. \end{gathered}\]
But if we again subject \(t_1\), \(t_2\), \(\ldots\) \(t_n\) to the conditions \Go{en-eq-635-A}{(A)}, we can expand
\[\varphi_{\alpha}(t_1, \ldots t_n) \text{ and } \frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}}\]
in series of the same form as the one we gave above for \(\varphi_1(t_1, \ldots t_n)\). The preceding equation now shows that the difference of these two series contains no terms with a negative power of \(t_1\) and that we have
\[\varphi_{\alpha}(t_1, \ldots t_n)-\frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}} = \mathfrak{P}_{\alpha}^{(0)}(t_2, \ldots t_n)-\varphi_{\alpha}^{(0)}(t_2, \ldots t_n)+\sum_{\nu=0}^{\infty}\frac{t_1^{\nu+1}}{\nu+1}\frac{\partial\mathfrak{P}^{(\nu)}(t_2, \ldots t_n)}{\partial t_{\alpha}},\]
where \(\mathfrak{P}_{\alpha}^{(0)}(t_2, \ldots t_n)\) denotes the sum of the terms independent of \(t_1\) in the expansion of \(\varphi_{\alpha}(t_1, \ldots t_n)\) just mentioned, and \(\varphi_{\alpha}^{(0)}(t_2, \ldots t_n)\) has the same meaning for the function \(\frac{\partial\log\varphi(t_1, \ldots t_n)}{\partial t_{\alpha}}\). Once again it follows from the form of the expressions on the two sides of this equation that the equation holds for every system of values \((t_1, t_2, \ldots t_n)\) satisfying the conditions \Go{en-eq-636-C}{(C)}.

\NFolio{WE86}{150}This proves that we can put
\[\sum_{\alpha=1}^{n}\varphi_{\alpha}(t_1, \ldots t_n)dt_{\alpha}\]
in the form
\[d\log\varphi(t_1, \ldots t_n)+\sum_{\alpha=1}^{n}\mathfrak{P}(t_1, \ldots t_n)_{\alpha} dt_{\alpha}.\]
The expression under the summation sign again satisfies the conditions of integrability and, by what we proved in the first case, can be represented in the form
\[d\log\mathfrak{P}(t_1, \ldots t_n),\]
where we may take \(\mathfrak{P}(0, \ldots 0)=1\). Consequently, if we take \(C\) to be a nonzero but otherwise arbitrary constant and put
\[\psi(t_1, \ldots t_n) = C\varphi(t_1, \ldots t_n)\,\mathfrak{P}(t_1, \ldots t_n)\]
we have
\[\sum_{\alpha=1}^{n}\varphi_{\alpha}(t_1, \ldots t_n)dt_{\alpha} = d\log\psi(t_1, \ldots t_n).\]
If we now express \(t_1\), \(\ldots\) \(t_n\) in terms of \(x_1\), \(\ldots\) \(x_n\) and put
\[\psi(t_1, \ldots t_n) = f(x_1, \ldots x_n)\]
we get
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = d\log f(x_1, \ldots x_n).\]
It follows from the way we derived this equation that it holds for all systems of values \((x_1, \ldots x_n)\) in a certain neighborhood of the point \((0, \ldots 0)\). From the argument we have given we can learn nothing more definite about the domain of convergence of the series for \(f(x_1, \ldots x_n)\), since we assumed only that the functions \(f_{\alpha}(x_1, \ldots x_n)\) were uniquely defined and behaved like rational functions everywhere in a limited neighborhood of the point \((0, \ldots 0)\). Yet the theorem expressed by the preceding equation suffices to prove the theorem stated above for the case \NFolio{WE86}{151}where the functions \(f_{\alpha}(x_1, \ldots x_n)\) behave like rational functions at all points in the finite part of the domain of the quantities \((x_1, \ldots x_n)\).

Let \((a_1, \ldots a_n)\) be a system of fixed finite values of \(x_1\), \(\ldots\) \(x_n\), and suppose that the series \(f(x_1, \ldots x_n)\) derived as described above (in which we now think of the constant \(C\) as having a definite value) converges for every system of values \((x_1, \ldots x_n)\) satisfying the conditions
\[|x_1|<|a_1|, \ldots |x_n|<|a_n|.\]
--- Further, let \((a_1', \ldots a_n')\) be any fixed system of values chosen to satisfy the conditions
\[|a_1'|=|a_1|, \ldots |a_n'|=|a_n|\]
but otherwise arbitrary. Then in a certain neighborhood of the point \((a_1', \ldots a_n')\) we can write
\[f_{\alpha}(x_1, \ldots x_n) \text{ in the form } \frac{\mathfrak{P}_{\alpha}^{(1)}(x_1-a_1', \ldots x_n-a_n')}{\mathfrak{P}_{\alpha}^{(0)}(x_1-a_1', \ldots x_n-a_n')}\]
and by what precedes derive a series
\[\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')\]
that satisfies the equation
\[d\log\mathfrak{P}(x_1-a_1', \ldots x_n-a_n') = \sum_{\alpha}\frac{\mathfrak{P}_{\alpha}^{(1)}(x_1-a_1', \ldots x_n-a_n')}{\mathfrak{P}_{\alpha}^{(0)}(x_1-a_1', \ldots x_n-a_n')}dx_{\alpha}.\]
Let this series converge at all points for which
\[|x_1-a_1'|<\delta, \ldots |x_n-a_n'|<\delta,\]
where \(\delta\) denotes a positive quantity. Now among these points there are some --- indeed they form a continuum of \(2n\) dimensions --- that also satisfy the conditions
\[|x_1|<|a_1|, \ldots |x_n|<|a_n|.\]
\NFolio{WE86}{152}Thus in the region formed by these points we have
\[\begin{aligned} d\log\mathfrak{P}(x_1-a_1', \ldots x_n-a_n') &= \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} \\ d\log f(x_1, \ldots x_n) &= \sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} \\ \frac{d\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')}{\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')} &= \frac{df(x_1, \ldots x_n)}{f(x_1, \ldots x_n)}, \end{aligned}\]
and since the functions \(f(x_1, \ldots x_n)\), \(\mathfrak{P}(x_1-a_1', \ldots x_n-a_n')\) behave regularly at all points in the region in question, it follows that
\[f(x_1, \ldots x_n) = C'\,\mathfrak{P}(x_1-a_1', \ldots x_n-a_n'),\]
where \(C'\) denotes a quantity independent of \(x_1\), \(\ldots\) \(x_n\). Since this holds for every system of values \((a_1', \ldots a_n')\) satisfying the given conditions, it follows (by one of the theorems developed in the theory of functions on the conditions for the convergence of power series) that the series converges also for every system of values \((x_1, \ldots x_n)\) satisfying the conditions
\[|x_1|<|a_1|+\delta, \ldots |x_n|<|a_n|+\delta.\]
It follows at once that the series \(f(x_1, \ldots x_n)\) converges for every system of finite values of \(x_1\), \(\ldots\) \(x_n\) and satisfies the equation
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha} = d\log f(x_1, \ldots x_n).\]

At the same time we see how to determine the constant \(C\) in \(f(x_1, \ldots x_n)\) so as to give a prescribed value to a coefficient of the series that is not bound to be zero whatever the value of \(C\).

It hardly needs saying that in any given case the series \(f(x_1, \ldots x_n)\) need not be expanded in the way described. Once we have established the form and the domain of convergence of the series by what precedes, we can in fact use any method that leads to its coefficients, and the argument loses nothing of its rigor.

\NFolio{WE86}{153}\Head{\SecKey{B5-s5}5.}
To the theorem just developed we may now add another. In some cases it enables us to show that a single-valued function \(f(x_1, \ldots x_n)\) which behaves like a rational function at every point in the finite part of the domain of the quantities \((x_1, \ldots x_n)\) can be represented as the quotient of two entire functions --- transcendental or rational --- of \(x_1\), \(\ldots\) \(x_n\), and in such a way that the dividend and the divisor vanish together only at those points where \(f(x_1, \ldots x_n)\) has no definite value.

Suppose we have expressed a given function \(f(x_1, \ldots x_n)\) as the quotient of two entire functions \(g_1(x_1, \ldots x_n)\), \(g_0(x_1, \ldots x_n)\) in the way indicated above. Then if we put
\[\begin{aligned} \frac{\partial\log g_0(x_1, \ldots x_n)}{\partial x_{\alpha}} &= f_{\alpha}^{(0)}(x_1, \ldots x_n) \\ \frac{\partial\log g_1(x_1, \ldots x_n)}{\partial x_{\alpha}} &= f_{\alpha}^{(1)}(x_1, \ldots x_n) \end{aligned},\]
we have
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}-\sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha},\]
and the functions \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) have the following properties.

1) They are all single-valued functions of \(x_1\), \(\ldots\) \(x_n\) which behave like rational functions at every finite point.

2) The differential expressions
\[\sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}, \quad \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha}\]
both satisfy the conditions of integrability.

3) Every finite singular point of any of the functions \(f_{\alpha}^{(0)}(x_1, \ldots x_n)\) is also a singular point of the function \(f(x_1 \ldots x_n)\). Every finite singular point of any of the functions \(f_{\alpha}^{(1)}(x_1, \ldots x_n)\) is either a zero of \(f(x_1, \ldots x_n)\) or one of the singular points at which this function has no definite value.

\NFolio{WE86}{154}This theorem --- whose proof is obvious --- has the following converse.

Suppose we know that a function \(f(x_1, \ldots x_n)\), however defined, is a single-valued function of the kind we are considering, and suppose we succeed in expressing the differential
\[d\log f(x_1, \ldots x_n)\]
in the form
\[\sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}-\sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha}\]
in such a way that the functions \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) have the properties just given under 1, 2, 3. These functions then have the further property that by the method of \Go{en-B5-s4}{Art. 4} we can determine two entire functions \(g_0(x_1, \ldots x_n)\), \(g_1(x_1, \ldots x_n)\) that satisfy the equations
\[\begin{aligned} d\log g_0(x_1, \ldots x_n) &= \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha} \\ d\log g_1(x_1, \ldots x_n) &= \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_\alpha \end{aligned}. \tag*{A)}\]
We then have
\[f(x_1, \ldots x_n) = C\frac{g_1(x_1, \ldots x_n)}{g_0(x_1, \ldots x_n)} \tag*{B)}\]
where \(C\) denotes a quantity independent of \(x_1\), \(\ldots\) \(x_n\), and \(g_0\), \(g_1\) vanish together only at points \((x_1, \ldots x_n)\) where \(f(x_1, \ldots x_n)\) has no definite value.

Let \((a_1, \ldots a_n)\) be any system of finite values of the quantities \(x_1\), \(\ldots\) \(x_n\). Then by \Go{en-B5-s2}{Art. 2} there is a certain neighborhood \((\mathfrak{C})\) of the point \((a_1 \ldots a_n)\) within which each of the functions \(f\), \(f_1^{(0)}\), \(\ldots\) \(f_n^{(0)}\), \(f_1^{(1)}\), \(\ldots\) \(f_n^{(1)}\) can be represented as the quotient of two power series in \(x_1-a_1\), \(\ldots\) \(x_n-a_n\) in such a way that the dividend and the divisor vanish together only at points \((x_1, \ldots x_n)\) where the function in question has no definite value. If for \(f\), \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) we denote the respective dividends \NFolio{WE86}{155}by \(p\), \(p_{\alpha}'\), \(q_{\alpha}'\) and the respective divisors by \(q\), \(p_{\alpha}\), \(q_{\alpha}\), we have
\[\sum_{\alpha=1}^{n}\left(\frac{1}{p}\frac{\partial p}{\partial x_{\alpha}}-\frac{p_{\alpha}'}{p_{\alpha}}\right)dx_{\alpha} = \sum_{\alpha=1}^{n}\left(\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}}\right)dx_{\alpha}\]
and since the variables \(x_1\), \(\ldots\) \(x_n\) are independent of one another, it follows that
\[\frac{1}{p}\frac{\partial p}{\partial x_{\alpha}}-\frac{p_{\alpha}'}{p_{\alpha}} = \frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}}. \tag{$\alpha=1, 2, \ldots n$}\]

By hypothesis (3), \(q_{\alpha}\) can vanish within the region \((\mathfrak{C})\) only at points \((x_1, \ldots x_n)\) that are also singular points of the function \(\frac{p}{q}\), at which, therefore, \(q=0\). Likewise \(p_{\alpha}\) can vanish only at points where \(p=0\). From this we can conclude that the function
\[\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}}\]
behaves regularly within \((\mathfrak{C})\). For otherwise it would become infinite at infinitely many points within \((\mathfrak{C})\). These would form a \((2n-2)\)-fold manifold and would all be zeros of the function \(q\). Now the points of \((\mathfrak{C})\) at which \(p\), \(q\) \Sp{both} vanish form only a \((2n-4)\)-fold manifold. Hence among the points at which the function became infinite there would have to be some where \(p\), and consequently \(p_{\alpha}\) as well, had a value different from zero --- but this contradicts the equation
\[\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q'_{\alpha}}{q_{\alpha}}=\frac{1}{p}\frac{\partial p}{\partial x_{\alpha}}-\frac{p'_{\alpha}}{p_{\alpha}}.\]
Thus for the systems of values \((x_1, \ldots x_n)\) belonging to the region \((\mathfrak{C})\) we can put
\[\frac{1}{q}\frac{\partial q}{\partial x_{\alpha}}-\frac{q_{\alpha}'}{q_{\alpha}} = \mathfrak{P}_{\alpha}(x_1-a_1, \ldots x_n-a_n)\]
and then we have
\[\begin{aligned} \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha} &= d\log q-\sum_{\alpha=1}^{n}\mathfrak{P}_{\alpha}(x_1-a_1, \ldots x_n-a_n)dx_{\alpha} \\ \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha} &= d\log p-\sum_{\alpha=1}^{n}\mathfrak{P}_{\alpha}(x_1-a_1, \ldots x_n-a_n)dx_{\alpha}. \end{aligned}\]
\NFolio{WE86}{156}Now the differential expression on the right of these equations satisfies the conditions of integrability. We can therefore write it in the form
\[d\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)\]
and we then find
\[\begin{aligned} \sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha} &= d\log\left\{q\cdot e^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)}\right\} = d\log\mathfrak{P}^{(0)}(x_1-a_1, \ldots x_n-a_n) \\ \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha} &= d\log\left\{p\cdot e^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)}\right\} = d\log\mathfrak{P}^{(1)}(x_1-a_1, \ldots x_n-a_n). \end{aligned}\]
Thus the functions \(f_{\alpha}^{(0)}(x_1, \ldots x_n)\), \(f_{\alpha}^{(1)}(x_1, \ldots x_n)\) do indeed have the property that we can determine (by \Go{en-B5-s4}{Art. 4}) two entire functions \(g_0(x_1, \ldots x_n)\), \(g_1(x_1, \ldots x_n)\) for which, with a suitable choice of the constant \(C\), the preceding equations (A, B) hold. In the neighborhood of any given point \((a_1, \ldots a_n)\) we then have
\[\begin{aligned} g_0(x_1, \ldots x_n) &= C_1qe^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)} \\ g_1(x_1, \ldots x_n) &= C_2pe^{-\mathfrak{P}(x_1-a_1, \ldots x_n-a_n)}, \end{aligned}\]
where \(C_1\), \(C_2\) denote constants. Hence \(g_0\), \(g_1\) vanish together at the point \((a_1, \ldots a_n)\) only if \(p\), \(q\) also both vanish there, so that \(f(x_1, \ldots x_n)\) has no definite value for the system of values \((x_1=a_1, \ldots x_n=a_n)\), which was to be proved.

\Head{\HeadMark{B5-h658}{Remarks}Remarks.}
1. We have assumed that we know the function \(f(x_1, \ldots x_n)\) to be single-valued and to behave like a rational function at every finite point. If we do not know this and our problem is to determine the function so as to satisfy the differential equation
\[d\log f(x_1, \ldots x_n) = \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\alpha}-\sum_{\alpha=1}^{n}f_{\alpha}^{(0)}(x_1, \ldots x_n)dx_{\alpha},\]
the only way to solve the problem is to examine whether each of the two differential expressions on the right \NFolio{WE86}{157}of the equation has the properties assumed in \Go{en-B5-s4}{Art. 4} for the expression
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
considered there, and, if this proves to be so and it is thus established that \(f(x_1, \ldots x_n)\) can be represented in the form
\[\frac{g_1(x_1, \ldots x_n)}{g_0(x_1, \ldots x_n)},\]
to ascertain whether the functions \(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\) also satisfy the condition given above under 3.

2. The theorem just developed can easily be generalized as follows.

Suppose we know that a function \(f(x_1, \ldots x_n)\), however defined, behaves like a rational function at every finite point, and that \(d^{m}\log f(x_1, \ldots x_n)\) can be expressed in the form
\[\begin{gathered} d^{m}\log f(x_1, \ldots x_n) = \sum f_{\alpha_1, \ldots \alpha_m}^{(1)}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m}-\sum f_{\alpha_1, \ldots \alpha_m}^{(0)}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m} \\ (\alpha_1, \ldots \alpha_m=1, 2, \ldots n) \end{gathered}\]
in such a way that each of the two differential expressions on the right of the equation satisfies the conditions of integrability and the functions \(f_{\alpha_1, \ldots \alpha_m}^{(0)}\), \(f_{\alpha_1, \ldots \alpha_m}^{(1)}\) have the properties given above under (1, 3). Then \(f(x_1, \ldots x_n)\) can be represented in the form
\[\frac{g_1(x_1, \ldots x_n)}{g_0(x_1, \ldots x_n)},\]
where \(g_0\), \(g_1\) are entire functions of \(x_1\), \(\ldots\) \(x_n\) that vanish together only at points \((x_1, \ldots x_n)\) where \(f(x_1, \ldots x_n)\) has no definite value.

The proof of this theorem is quite analogous to the one given for the case \(m=1\), and all we need to assume is the following lemma, which is easy to derive.

\NFolio{WE86}{158}If a differential expression
\[\sum\mathfrak{P}_{\alpha_1, \ldots \alpha_m}(x_1-a_1, \ldots x_n-a_n)dx_{\alpha_1} \ldots dx_{\alpha_m}\]
satisfies the conditions of integrability, it can be put in the form
\[d^{m}\mathfrak{P}(x_1-a_1, \ldots x_n-a_n).\]

3. The theorem proved in \Go{en-B5-s4}{Art. 4} can also be generalized as follows.

Suppose we are given a differential expression
\[\begin{gathered} \sum f_{\alpha_1, \ldots \alpha_m}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m} \\ (\alpha_1, \ldots \alpha_m=1, 2, \ldots n) \end{gathered}\]
which satisfies the conditions of integrability and in which the functions \(f_{\alpha_1, \ldots \alpha_m}(x_1, \ldots x_n)\) are single-valued functions of the kind we are considering. Suppose further that we can show that when we substitute for \(x_1\), \(\ldots\) \(x_n\) linear functions of one variable \(\tau\) --- subject only to the condition given in \Go{en-B5-s4}{Art. 4} for the case \(m=1\) --- the expression always takes the form
\[\mu d^{m}\log\tau+\mathfrak{P}(\tau)d\tau^{m}\]
for sufficiently small values of \(\tau\), where \(\mu\) is either 0 or a \Sp{positive} integer. Then every function \(f(x_1, \ldots x_n)\) that satisfies the differential equation
\[d^{m}\log f(x_1, \ldots x_n) = \sum_{\alpha}f_{\alpha_1, \ldots \alpha_m}(x_1, \ldots x_n)dx_{\alpha_1} \ldots dx_{\alpha_m}\]
is an entire function of \(x_1\), \(\ldots\) \(x_n\). And once we have found \Sp{one} such function \(f_0(x_1, \ldots x_n)\), we get the general expression for \(f(x_1, \ldots x_n)\) by putting
\[f(x_1, \ldots x_n) = f_0(x_1, \ldots x_n)e^{G(x_1, \ldots x_n)}\]
and taking for \(G(x_1, \ldots x_n)\) a polynomial of degree \((m-1)\) in \(x_1\), \(\ldots\) \(x_n\) with arbitrary coefficients.

\NFolio{WE86}{159}To prove this theorem we must first examine under what conditions a given expression
\[\sum_{\alpha=1}^{n}f_{\alpha}(x_1, \ldots x_n)dx_{\alpha}\]
in which the functions \(f_{\alpha}(x_1, \ldots x_n)\) are single-valued functions of the kind we are considering, is the differential of a function that is itself single-valued --- a question easily settled with the help of the results of the preceding investigations, but one I will not go into here, where my chief purpose is to bring together a number of theorems that I use as lemmas in my lectures on Abelian functions.

\Head{\SecKey{B5-s6}\HeadMark{B5-h667}{6. On n-Fold Periodic Entire Functions of n Variables}6.\NL On \(n\)-Fold Periodic Entire Functions of \(n\) Variables.}
Let an entire function \(f(u_1, \ldots u_n)\) of the \(n\) variables \(u_1\), \(\ldots\) \(u_n\) be \(n\)-fold periodic. That is, there are to be \(n\) systems of \(n\) constants each
\[\begin{array}{llll} 2\omega_{11}, & 2\omega_{12}, & \ldots & 2\omega_{1n} \\ 2\omega_{21}, & 2\omega_{22}, & \ldots & 2\omega_{2n} \\ \hdotsfor{4} \\ 2\omega_{n1}, & 2\omega_{n2}, & \ldots & 2\omega_{nn} \end{array}\]
for which the \(n\) equations
\[f(u_1+2\omega_{1\beta}, \ldots u_{n}+2\omega_{n\beta}) = f(u_1, \ldots u_n) \tag{$\beta=1, 2, \ldots n$}\]
hold for arbitrary values of \(u_1\), \(\ldots\) \(u_n\), and we assume that the determinant
\[\begin{vmatrix} \omega_{11}, & \ldots & \omega_{1n} \\ \hdotsfor{3} \\ \omega_{n1}, & \ldots & \omega_{nn} \end{vmatrix}\]
is different from zero.

If we introduce new variables \(v_1\), \(\ldots\) \(v_n\) in place of \(u_1\), \(\ldots\) \(u_n\) by means of the equations
\[u_{\alpha} = \sum_{\beta=1}^{n}2\omega_{\alpha\beta}v_{\beta} \tag{$\alpha=1, \ldots n$}\]
\NFolio{WE86}{160}and denote by \(\varphi(v_1, v_2, \ldots v_n)\) the function into which this substitution transforms \(f(u_1, \ldots u_n)\), we have
\[\begin{gathered} \varphi(v_1+1, v_2, \ldots v_n) = \varphi(v_1, v_2, \ldots v_n), \\ \varphi(v_1, v_2+1, \ldots v_n) = \varphi(v_1, v_2, \ldots v_n), \\ \hdotsfor{1} \\ \varphi(v_1, v_2, \ldots v_n+1) = \varphi(v_1, v_2, \ldots v_n), \end{gathered}\]
and these equations give us the more general equation
\[\varphi(v_1+m_1, v_2+m_2, \ldots v_n+m_n) = \varphi(v_1, v_2, \ldots v_n)\]
where \(m_1\), \(m_2\), \(\ldots\) \(m_n\) are arbitrary integers.

We are now to prove that \(\varphi(v_1, v_2, \ldots v_n)\) can be represented by an everywhere convergent series of the form
\[\begin{gathered} \sum C_{\nu_1, \nu_2, \ldots \nu_n}e^{2(\nu_1v_1+\nu_2v_2+\cdots+\nu_nv_n)\pi i} \\ (\nu_1, \nu_2, \ldots \nu_n=-\infty\cdots+\infty) \end{gathered}\]
where the \(C_{\nu_1, \nu_2, \ldots \nu_n}\) are quantities independent of \(v_1\), \(v_2\), \(\ldots\) \(v_n\).

It is easy to derive this result from Fourier's theorem extended to functions of several variables. To do so, take \(s_1\), \(\ldots\) \(s_n\), \(t_1\), \(\ldots\) \(t_n\) to be real quantities and put
\[v_{\alpha} = t_{\alpha}+s_{\alpha}i\]
so that \(\varphi(t_1+s_1i, \ldots t_n+s_ni)\), considered as a function of \(t_1\), \(\ldots\) \(t_n\), can be expressed in the form
\[\sum C_{\nu_1, \ldots \nu_n}'e^{2(\nu_1t_1+\cdots+\nu_nt_n)\pi i} \tag{$\nu_1, \ldots \nu_n=-\infty\cdots+\infty$}\]
if we take
\[C_{\nu_1, \ldots \nu_n}' = \int\limits_{0}^{1} \ldots \int\limits_{0}^{1}\varphi(t_1+s_1i, \ldots t_n+s_ni)e^{-2(\nu_1t_1+\cdots+\nu_nt_n)\pi i}dt_1 \ldots dt_n.\]
\NFolio{WE86}{161}Given the properties we have assumed for the function \(\varphi\), it is then easy to prove that the partial derivatives of the quantity
\[C_{\nu_1, \ldots \nu_n}'e^{2(\nu_1s_1+\cdots+\nu_ns_n)\pi},\]
considered as a function of \(s_1\), \(\ldots\) \(s_n\), are all zero, so that this quantity has a value independent of \(s_1\), \(\ldots\) \(s_n\). This gives us both the expression stated for \(\varphi(v_1, \ldots v_n)\) and the value of \(C_{\nu_1, \ldots \nu_n}\), namely
\[C_{\nu_1, \ldots \nu_n} = \int\limits_{0}^{1} \ldots \int\limits_{0}^{1}\varphi(t_1, \ldots t_n)e^{-2(\nu_1t_1+\cdots+\nu_nt_n)\pi i}dt_1 \ldots dt_n.\]

The difficulties that attend a rigorous proof of Fourier's theorem for arbitrary functions of real variables disappear for the function \(\varphi(t_1+s_1i, \ldots t_n+s_ni)\), since its derivatives are continuous functions of \(t_1\), \(\ldots\) \(t_n\).

The expression in question for \(\varphi(v_1, \ldots v_n)\) can, however, also be derived from the fundamental theorems of the theory of ordinary power series. This I will do here.

Let
\[g(v, x_1, \ldots x_r)\]
be an entire function of the \(r+1\) independent variables \(v\), \(x_1\), \(\ldots\) \(x_r\), with period 1 in the variable \(v\), so that for any integer \(m\) we have
\[g(v+m, x_1, \ldots x_r) = g(v, x_1, \ldots x_r).\]
If we now put
\[\begin{aligned} g_0(v, x_1, \ldots x_r) &= \frac{1}{2}g(v, x_1, \ldots x_r)+\frac{1}{2}g(-v, x_1, \ldots x_r), \\ g_1(v, x_1, \ldots x_r) &= \frac{\frac{1}{2}g(v, x_1, \ldots x_r)-\frac{1}{2}g(-v, x_1, \ldots x_r)}{\sin 2v\pi}, \end{aligned}\]
then \(g_0\) and \(g_1\) alike are entire functions of \(v\), \(x_1\), \(\ldots\) \(x_r\). For the denominator of \(g_1\) vanishes only when \(v=\frac{m}{2}\) and \(m\) is an integer. But if we put \(v=\frac{m}{2}+h\), we have
\[\sin 2\left(\frac{m}{2}+h\right)\pi = \pm\sin 2h\pi\]
and \NFolio{WE86}{162}\[\begin{gathered} g\left(-\frac{m}{2}-h, x_1, \ldots x_r\right) = g\left(\frac{m}{2}-h, x_1, \ldots x_r\right), \text{ hence } \\ g\left(\frac{m}{2}+h, x_1, \ldots x_r\right)-g\left(-\frac{m}{2}-h, x_1, \ldots x_r\right) = h\mathfrak{P}(h, x_1, \ldots x_r), \end{gathered}\]
and thus \(g_1(v, x_1, \ldots x_{r})\) has a definite finite value even for \(v=\frac{m}{2}\).

Now let \(s\) be a new quantity free to vary without restriction, and define a function \(G_0(s, x_1, \ldots x_r)\) as follows. To each finite value of \(s\) assign a value of \(v\) satisfying the equation
\[s = \cos 2v\pi\]
and then take
\[G_0(s, x_1, \ldots x_r) = g_0(v, x_1, \ldots x_r)\]
so that for every system of finite values of \(s\), \(x_1\), \(\ldots\) \(x_r\) the value of \(G_0(s, x_1, \ldots x_r)\) is definite and likewise finite. For let \(v'\) be any one of the values of \(v\) that satisfy the equation \(s'=\cos 2v\pi\) for a given value \(s'\) of \(s\). All the others are then given by the formula
\[\pm v'+m\]
where \(m\) denotes an integer. But for all these values of \(v\) the function \(g_0(v, x_1, \ldots x_r)\) has the same value. Further, if we take \(s\) sufficiently close to \(s'\) and put \(h=2\pi(v-v')\), we get from the equation
\[s-s' = -\sin 2v'\pi\cdot \left(h-\frac{h^{3}}{3!}+\cdots\right)-\cos 2v'\pi\left(\frac{h^{2}}{2!}-\frac{h^{4}}{4!}+\cdots\right)\]
if \(\sin 2v'\pi\) is different from zero, a value of \(v-v'\) satisfying it, and if \(\sin 2v'\pi=0\), a value of \((v-v')^{2}\), expressed in either case as a power series in \(s-s'\). Now in the latter case \(v'=\frac{m}{2}\) and hence
\[\begin{aligned} g_0(v, x_1, \ldots x_r) &= \frac{1}{2}g\left(\frac{m}{2}+(v-v'), x_1, \ldots x_r\right)+\frac{1}{2}g\left(-\frac{m}{2}-(v-v'), x_1, \ldots x_r\right) \\ &= \frac{1}{2}g\left(\frac{m}{2}+(v-v'), x_1, \ldots x_r\right)+\frac{1}{2}g\left(\frac{m}{2}-(v-v'), x_1, \ldots x_r\right) \end{aligned}\]
so that the expansion of \(g_0(v, x_1, \ldots x_r)\) in powers of \(v-v'\) contains only even powers of this quantity. Thus in both \NFolio{WE86}{163}cases we can represent \(G_0(s, x_1, \ldots x_r)\) as a power series in \(s-s'\), \(x_1\), \(\ldots\) \(x_r\). This proves that \(G_0(s, x_1, \ldots x_r)\) is an \Sp{entire} function of \(s\), \(x_1\), \(\ldots\) \(x_r\) which becomes \(g_0(v, x_1, \ldots x_r)\) when we put \(s=\cos 2v\pi\).

In the same way we show that there is an entire function \(G_1(s, x_1, \ldots x_r)\) which becomes \(g_1(v, x_1, \ldots x_r)\) when we put \(s=\cos 2v\pi\).

We thus have
\[g(v, x_1, \ldots x_r) = G_0(\cos 2v\pi, x_1, \ldots x_r)+G_1(\cos 2v\pi, x_1, \ldots x_r)\sin 2v\pi.\]

Applying this theorem now to the function \(\varphi(v_1, v_2, \ldots v_n)\), we can first put it in the form
\[G_0(\cos 2v_1\pi, v_2 \ldots v_n)+G_1(\cos 2v_1\pi, v_2, \ldots v_n)\sin 2v_1\pi.\]
The functions \(G_0\), \(G_1\) then have period 1 in each of the arguments \(v_2\), \(\ldots\) \(v_n\), so that we find (for \(\varepsilon=0, 1\))
\[\begin{aligned} G_{\varepsilon}(\cos 2v_1\pi, v_2, \ldots v_n) = {}&G_{\varepsilon, 0}(\cos 2v_1\pi, \cos 2v_2\pi, v_3, \ldots v_n) \\ &+G_{\varepsilon, 1}(\cos 2v_1\pi, \cos 2v_2\pi, v_3, \ldots v_n)\sin 2v_2\pi. \end{aligned}\]
The functions \(G_{\varepsilon, 0}\), \(G_{\varepsilon, 1}\) then have period 1 in each of the arguments \(v_3\), \(\ldots\) \(v_n\), so that we find (for \(\varepsilon=0, 1\), \(\varepsilon_1=0, 1\))
\[\begin{aligned} G_{\varepsilon, \varepsilon_1}(\cos 2v_1\pi, \cos 2v_2\pi, v_3, \ldots v_n) = {}&G_{\varepsilon, \varepsilon_1, 0}(\cos 2v_1\pi, \cos 2v_2\pi, \cos 2v_3\pi, v_4, \ldots v_n) \\ &+G_{\varepsilon, \varepsilon_1, 1}(\cos 2v_1\pi, \cos 2v_2\pi, \cos 2v_3\pi, v_4, \ldots v_n)\sin 2v_3\pi. \end{aligned}\]
Proceeding in this way, we arrive at the result that \(\varphi(v_1, v_2, \ldots v_n)\) can be represented in the form
\[\sum_{\varepsilon=0}^{\varepsilon=1}\sum_{\varepsilon_1=0}^{\varepsilon_1=1}\cdots\sum_{\varepsilon_{n-1}=0}^{\varepsilon_{n-1}=1}G_{\varepsilon, \varepsilon_1, \ldots \varepsilon_{n-1}}(\cos 2v_1\pi, \cos 2v_2\pi, \ldots \cos 2v_n\pi)\sin^{\varepsilon}2v_1\pi\cdot \sin^{\varepsilon_1}2v_2\pi \ldots \sin^{\varepsilon_{n-1}}2v_n\pi\]
where the functions \(G_{\varepsilon, \varepsilon_1, \ldots \varepsilon_{n-1}}\) are all entire functions of the quantities \(\cos 2v_1\pi\), \(\cos 2v_2\pi\), \(\ldots\) \(\cos 2v_n\pi\).

If we next put
\[\begin{gathered} \cos 2v_{\alpha}\pi = \frac{1}{2}e^{2v_{\alpha}\pi i}+\frac{1}{2}e^{-2v_{\alpha}\pi i}, \quad \sin 2v_{\alpha}\pi = \frac{1}{2i}e^{2v_{\alpha}\pi i}-\frac{1}{2i}e^{-2v_{\alpha}\pi i}, \\ (\alpha=1, \ldots n), \end{gathered}\]
\NFolio{WE86}{164}we can turn the preceding expression into an everywhere convergent power series in the \(2n\) quantities
\[e^{2v_1\pi i}, e^{-2v_1\pi i}, \ldots e^{2v_n\pi i}, e^{-2v_n\pi i}\]
and so get
\[\begin{gathered} \varphi(v_1, v_2, \ldots v_n) = \sum A_{\lambda_1, \mu_1, \ldots \lambda_n, \mu_n}e^{2((\lambda_1-\mu_1)v_1+(\lambda_2-\mu_2)v_2+\cdots+(\lambda_n-\mu_n)v_n)\pi i} \\ (\lambda_1, \mu_1, \ldots \lambda_n, \mu_n=0, \ldots \infty) \end{gathered}.\]
Since this series converges uniformly, we can, for any \(n\) given integers \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_n\), combine all the terms of the series in which the differences
\[\lambda_1-\mu_1, \lambda_2-\mu_2, \ldots \lambda_n-\mu_n\]
have the respective values
\[\nu_1, \nu_2, \ldots \nu_n\]
into \Sp{one} term. This gives us the series for \(\varphi(v_1, v_2, \ldots v_n)\) stated above, which likewise converges uniformly.

If we then express \(v_1\), \(v_2\), \(\ldots\) \(v_n\) in terms of the original variables \(u_1\), \(u_2\), \(\ldots\) \(u_n\), we arrive at an expansion of \(f(u_1, u_2, \ldots u_n)\) in which every single term has the same periodicity as the function \(f(u_1, \ldots u_n)\) itself.

Since the series we have found for \(\varphi(v_1, v_2, \ldots v_n)\) converges uniformly, we have, for arbitrary integers \(\mu_1\), \(\ldots\) \(\mu_n\),
\[\begin{gathered} \int\limits_{0}^{1}\cdots\int\limits_{0}^{1}\varphi(v_1, \ldots v_n)e^{-2(\mu_1v_1+\cdots+\mu_nv_n)\pi i}dv_1 \ldots dv_n \\ = \sum C_{\nu_1, \ldots \nu_n}\int\limits_{0}^{1}\cdots\int\limits_{0}^{1}e^{2((\nu_1-\mu_1)v_1+\cdots+(\nu_n-\mu_n)v_n)\pi i}dv_1 \ldots dv_n \\ (\nu_1, \ldots \nu_n=-\infty\cdots+\infty) \end{gathered}\]
from which it follows, in agreement with what we found above, that
\[C_{\mu_1, \ldots \mu_n} = \int\limits_{0}^{1}\cdots\int\limits_{0}^{1}\varphi(v_1, \ldots v_n)e^{-2(\mu_1v_1+\cdots+\mu_nv_n)\pi i}dv_1 \ldots dv_n.\]

\selectlanguage{english}\frenchspacing
\UnitStart{B6}{No. 5.6}{5.6. Periodic functions (1876)}
\Source{Berlin: Julius Springer, 1886, pp.~165--182}
\PaperTitle{\NFolio{WE86}{165}New Proof of a Principal Theorem in the Theory of Periodic Functions of Several Variables.\Fn{Cf. \Sp{Hermite}, Extrait de lettres à C. G. J. \Sp{Jacobi} (Crelle's Journal, vol. 40, p. 310), and \NPar \Sp{Riemann}, Auszug aus einem Schreiben an \Sp{Weierstrass}, ibid., vol. 71, p. 197.}}
\Center{(Monatsberichte der Akademie der Wissenschaften zu Berlin for the year 1876, pp. 680--693.)}
\Head{\SecKey{B6-s1}1.}
A function \(f\) of \(n\) variables \((u_1, u_2, \ldots u_n)\) may be such that for certain systems of constant quantities \((P_1, P_2, \ldots P_n)\) the equation
\[f(u_1+P_1, u_2+P_2, \ldots u_n+P_n) = f(u_1, u_2, \ldots u_n)\]
holds for arbitrary values of \(u_1\), \(u_2\), \(\ldots\) \(u_n\). The function is then called periodic, and each individual system of quantities \((P_1, P_2, \ldots P_n)\) a system of periods of the function.\Fn{This holds whether the function \(f\) is analytic or not. If it is many-valued, the equation states that the totality of the values of \(f\) corresponding to a given system of values \((u_1, u_2, \ldots u_n)\) is identical with the totality of those corresponding to \((u_1+P_1, u_2+P_2, \ldots u_n+P_n)\).}

From this definition we deduce the following theorems.

1) If
\[(P_1', P_2', \ldots P_n')\]
is a system of periods of a function of \(n\) variables, so is
\[(-P_1', -P_2', \cdots -P_n').\]

\NFolio{WE86}{166}2) If
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n'')\]
are any two systems of periods of the function, then
\[(P_1'+P_1'', P_2'+P_2'', \ldots P_n'+P_n'')\]
is also such a system.

3) These two theorems give us the following more general theorem.

Given any \(r\) systems of periods
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n''), \ldots (P_1^{(r)}, P_2^{(r)}, \ldots P_n^{(r)})\]
of the function, we can derive from them as many others \((P_1, P_2, \ldots P_n)\) as we please by choosing \(r\) integers \((m_1, m_2, \ldots m_r)\) arbitrarily and putting (for \(\alpha=1, \ldots n\))
\[P_{\alpha} = \sum_{\beta=1}^{r}m_{\beta}P_{\alpha}^{(\beta)}.\]

4) From the totality of the systems of periods of the function under consideration choose \((\rho+1)\) systems
\[(P_1', P_2', \ldots P_n') \ldots (P_1^{(\rho+1)}, P_2^{(\rho+1)}, \ldots P_n^{(\rho+1)})\]
entirely at will, and let
\[P_{\alpha}^{(\beta)} = p_{\alpha\beta}+ip_{\alpha\beta}'\]
where \(p_{\alpha\beta}\) and \(p_{\alpha\beta}'\) denote real quantities. Then if \(\rho\geqq 2n\), we can always find \((\rho+1)\) real quantities \((\mu_1, \ldots \mu_{\rho+1})\) that satisfy the \(2n\) equations
\[\sum_{\beta=1}^{\rho+1}\mu_{\beta}p_{\alpha\beta} = 0, \quad \sum_{\beta=1}^{\rho+1}\mu_{\beta}p_{\alpha\beta}' = 0 \tag{$\alpha=1, \ldots n$}\]
and are not all zero. This may perhaps still be the case for \(\rho=2n-1\), \(\rho=2n-2\), etc., \NFolio{WE86}{167}but certainly not for \(\varrho=0\). There must therefore be a \Sp{least} value of \(\varrho\) between \(0\) and \(2n+1\) for which it is still possible to satisfy the preceding equations in the way indicated for \Sp{any} \((\varrho+1)\) systems of periods. From now on let us denote this value of \(\varrho\) by \(r\). There must then be collections of \(r\) systems of periods for which, if we take \(\varrho=r-1\), we can satisfy the equations in question only by giving each of the quantities \(\mu_1\), \(\ldots\) \(\mu_r\) the value zero.

Suppose now that
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n''), \ldots (P_1^{(r)}, P_2^{(r)}, \ldots P_n^{(r)})\]
are any \(r\) systems forming such a collection, and \((P_1, P_2, \ldots P_n)\) is an arbitrary system of periods. Then we can determine \((r+1)\) real quantities \(\mu\), \(\mu_1\), \(\ldots\) \(\mu_r\), not all zero, so that the equations
\[\mu P_\alpha+\sum_{\beta=1}^{r}\mu_\beta P_\alpha^{(\beta)}=0 \quad (\alpha=1, \ldots n)\]
hold.

In these equations \(\mu\) must then have a value different from zero. Thus if we put
\[m_\beta=-\frac{\mu_\beta}{\mu} \quad (\beta=1, \ldots r)\]
we get
\[\EqKey{en-eq-692-A}\left\{\begin{aligned} P_1&=\sum_{\beta=1}^{r} m_\beta P_1^{(\beta)}, \\ P_2&=\sum_{\beta=1}^{r} m_\beta P_2^{(\beta)}, \\ \hdotsfor{2} \\ P_n&=\sum_{\beta=1}^{r} m_\beta P_n^{(\beta)}. \end{aligned}\right. \tag{A}\]
At the same time it follows from what we have assumed about the systems \((P_1^{(\beta)}, P_2^{(\beta)}, \ldots P_n^{(\beta)})\) that to a given system of periods \NFolio{WE86}{168}\((P_1, P_2, \ldots P_n)\) there corresponds only \Sp{one} system of real quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) for which the preceding equations hold.

5) Although the function has infinitely many systems of periods, it may still be such that for any bound we choose there are only finitely many systems of periods in which the absolute value of each individual period is at most that bound. In this case the quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) in the preceding equations \Go{en-eq-692-A}{(A)} are always \Sp{rational} numbers.

But then we can always choose the systems of periods
\[(P_1', P_2', \ldots P_n'), (P_1'', P_2'', \ldots P_n''), \ldots (P_1^{(r)}, P_2^{(r)}, \ldots P_n^{(r)})\]
so that for every system of periods \((P_1, P_2, \ldots P_n)\) the quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) are all \Sp{integers}.

This fundamental theorem can be proved as follows.

Let \(\lambda\) be any one of the numbers \(1\), \(2\), \(\ldots\) \(r\). Assuming that the systems of periods
\[(P_1^{(\beta)}, P_2^{(\beta)}, \ldots P_n^{(\beta)}) \quad (\beta=1 \ldots r)\]
have been chosen in accordance with the conditions given under (4), consider those systems of periods \((P_1, P_2, \ldots P_n)\) for which the quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) in equations \Go{en-eq-692-A}{(A)} satisfy the following conditions
\[\begin{aligned} &0<m_\lambda\leqq 1, \\ &0\leqq m_\beta\leqq 1, \text{ if } \beta<\lambda, \\ &0=m_\beta, \text{ if } \beta>\lambda. \end{aligned}\]

There are such systems --- in particular \((P_1^{(\lambda)}, P_2^{(\lambda)}, \ldots P_n^{(\lambda)})\) is one of them --- but there are only finitely many, since the restriction we have imposed on the quantities \(m_\beta\) fixes a bound that the absolute value of each individual period cannot exceed, and among them there must be one for which \(m_\lambda\) has its least value. Let us denote the quantities \(m_1\), \(\ldots\) \(m_\lambda\) belonging to this system by \(m_1^{(\lambda)}\), \(\ldots\) \(m_\lambda^{(\lambda)}\).

\NFolio{WE86}{169}With these provisions, if \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) are real quantities satisfying the conditions
\[0\leqq m_1'<m_1^{(1)}, \quad 0\leqq m_2'<m_2^{(2)} \ldots 0\leqq m_r'<m_r^{(r)}\]
the system
\[\left(\sum_{\beta=1}^{r} m_\beta' P_1^{(\beta)}, \sum_{\beta=1}^{r} m_\beta' P_2^{(\beta)}, \ldots \sum_{\beta=1}^{r} m_\beta' P_n^{(\beta)}\right)\]
is a system of periods only if \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) are all zero.

Now put
\[\EqKey{en-eq-699-B}P_{\alpha\lambda}=\sum_{\beta=1}^{\lambda} m_\beta^{(\lambda)} P_\alpha^{(\beta)}, \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \lambda&=1, \ldots r \end{aligned}\right). \tag{B}\]
Then for \Sp{arbitrary} real quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) we can always write the expression
\[\sum_{\beta=1}^{r} m_\beta P_\alpha^{(\beta)}\]
in the form
\[\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}+\sum_{\beta=1}^{r} m_\beta' P_\alpha^{(\beta)}\]
in such a way that \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) satisfy the conditions just given and at the same time \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) are \Sp{integers}. This is immediately clear from the equations
\[\begin{aligned} m_r&=\nu_r m_r^{(r)}+m_r', \\ m_{r-1}&=\nu_{r-1} m_{r-1}^{(r-1)}+\nu_r m_{r-1}^{(r)}+m_{r-1}', \\ &\text{etc.} \\ m_1&=\nu_1 m_1^{(1)}+\nu_2 m_1^{(2)}+\cdots+\nu_r m_1^{(r)}+m_1' \end{aligned}\]
that have to be satisfied. But if
\[\left(\sum_{\beta=1}^{r} m_\beta P_1^{(\beta)}, \sum_{\beta=1}^{r} m_\beta P_2^{(\beta)}, \ldots \sum_{\beta=1}^{r} m_\beta P_n^{(\beta)}\right)\]
\NFolio{WE86}{170}is a system of periods, then so is
\[\left(\sum_{\beta=1}^{r} m_\beta' P_1^{(\beta)}, \sum_{\beta=1}^{r} m_\beta' P_2^{(\beta)}, \ldots \sum_{\beta=1}^{r} m_\beta' P_n^{(\beta)}\right),\]
and hence \(m_1'\), \(m_2'\), \(\ldots\) \(m_r'\) must all be zero. Thus we have
\[\sum_{\beta=1}^{r} m_\beta P_\alpha^{(\beta)}=\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}\]
and equations \Go{en-eq-692-A}{(A)} become the following
\[\EqKey{en-eq-699-C}\left\{\begin{aligned} P_1&=\sum_{\beta=1}^{r}\nu_\beta P_{1\beta}, \\ P_2&=\sum_{\beta=1}^{r}\nu_\beta P_{2\beta}, \\ \hdotsfor{2} \\ P_n&=\sum_{\beta=1}^{r}\nu_\beta P_{n\beta}. \end{aligned}\right. \tag{C}\]

\Sp{The systems of periods defined by equations \Go{en-eq-699-B}{(B)}}
\[(P_{11}, P_{21}, \ldots P_{n1}), (P_{12}, P_{22}, \ldots P_{n2}), \ldots (P_{1r}, P_{2r}, \ldots P_{nr})\]
\Sp{are therefore such that we can derive all the others from them in the way indicated above under (3).}

In equations \Go{en-eq-699-C}{(C)} now put
\[P_1=P_1^{(\gamma)}, \quad P_2=P_2^{(\gamma)}, \ldots P_n=P_n^{(\gamma)}\]
where \(\gamma\) is any one of the numbers \(1\), \(2\), \(\ldots\) \(r\), and denote the values that \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) then have by
\[\nu_{\gamma 1}, \nu_{\gamma 2}, \ldots \nu_{\gamma r}\]
so that we have \NFolio{WE86}{171}\[P_\alpha^{(\gamma)}=\sum_{\beta=1}^{r}\nu_{\gamma\beta} P_{\alpha\beta} \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \gamma&=1, \ldots r \end{aligned}\right).\]
Then the determinant
\[\begin{vmatrix} \nu_{11}, & \ldots & \nu_{1r} \\ \hdotsfor{3} \\ \nu_{r1}, & \ldots & \nu_{rr} \end{vmatrix}\]
must differ from zero, since otherwise the \(2n\) equations
\[\sum_{\beta=1}^{r}\mu_\beta p_{\alpha\beta}=0, \quad \sum_{\beta=1}^{r}\mu_\beta p_{\alpha\beta}'=0 \quad (\alpha=1, \ldots n)\]
could be satisfied by real values of the quantities \(\mu_\beta\) without all of them having to be zero. Hence for arbitrary integers \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) we can determine \(r\) \Sp{rational} numbers \(m_1\), \(\ldots\) \(m_r\) so that the \(r\) equations
\[\sum_{\gamma=1}^{r} m_\gamma\nu_{\gamma\beta}=\nu_\beta \quad (\beta=1, \ldots r)\]
hold. By equations \Go{en-eq-699-C}{(C)} we then have
\[P_\alpha=\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}=\sum_{\gamma=1}^{r} m_\gamma P_\alpha^{(\gamma)}=\sum_{\beta=1}^{r} m_\beta P_\alpha^{(\beta)} \quad (\alpha=1, \ldots n).\]

Now as we observed above, for each system of periods \((P_1, P_2, \ldots P_n)\) there is only \Sp{one} system of real quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) for which equations \Go{en-eq-692-A}{(A)} hold. This proves that however we choose the \(r\) systems of periods
\[(P_1^{(\beta)}, P_2^{(\beta)}, \ldots P_n^{(\beta)}) \quad (\beta=1, \ldots r)\]
in accordance with the provisions of (4), these quantities are always \Sp{rational} numbers.

6) There is one further remark to make about the preceding theorem.

Suppose that for a periodic function of \(n\) variables the number \(r\) and the quantities \(P_\alpha^{(\beta)}\) have been determined as indicated under (4) \NFolio{WE86}{172}above. If we then take \(m_1\), \(m_2\), \(\ldots\) \(m_r\) to be \Sp{real} quantities and put, as before,
\[\begin{aligned} P_\alpha^{(\beta)}&=p_{\alpha\beta}+ip_{\alpha\beta}', \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta&=1, \ldots r \end{aligned}\right) \\ P_\alpha&=\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}+i\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}', \end{aligned}\]
the expression
\[P=\sum_{\alpha=1}^{n}\left\{\left(\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}\right)^2+\left(\sum_{\beta=1}^{r} m_\beta p_{\alpha\beta}'\right)^2\right\}=\sum_{\alpha=1}^{n}\left|P_\alpha\right|^2\]
always has a positive value when the quantities \(m\) are not all zero. Hence if \(g\) denotes any positive quantity we choose, \(P>g\) as soon as the value of \(\sum\limits_{\beta=1}^{r} m_\beta^2\) exceeds a certain bound. Consequently, among the systems of values \((m_1, m_2, \ldots m_r)\) in which each individual quantity is an integer there are only finitely many for which the absolute values of \(P_1\), \(P_2\), \(\ldots\) \(P_n\) are all less than \(g\). It follows that if in equations \Go{en-eq-692-A}{(A)} we give the quantities \(m_1\), \(m_2\), \(\ldots\) \(m_r\) only integral values, these equations can yield all the systems of periods of the function \Sp{only} if the function satisfies the assumption we made above (at the beginning of this item).

But this assumption is equivalent to assuming \Sp{that the function has no system of infinitely small periods.}

Put
\[P_\alpha=p_\alpha+ip_{n+\alpha}, \quad (\alpha=1, \ldots n)\]
where \(p_\alpha\) and \(p_{n+\alpha}\) denote real quantities, and suppose we can determine a positive quantity \(k\) such that in every system of periods at least one of the quantities \(p_1\), \(p_2\), \(\ldots\) \(p_{2n}\) is greater in absolute value than \(k\).

Then if we choose \(2n\) integers
\[\nu_1, \nu_2, \ldots \nu_{2n}\]
arbitrarily, there can be at most \Sp{one} system of periods in \NFolio{WE86}{173}which the quantities \(p_1\), \(p_2\), \(\ldots\) \(p_{2n}\) satisfy the conditions
\[\nu_\lambda k\leqq p_\lambda<\nu_\lambda k+k \quad (\lambda=1, \ldots 2n).\]
For suppose
\[(p_1'+ip_{n+1}', p_2'+ip_{n+2}', \ldots p_n'+ip_{2n}')\]
is such a system, and \((q_1, q_2, \ldots q_{2n})\) any system of \(2n\) quantities that also satisfy the conditions
\[\nu_\lambda k\leqq q_\lambda<\nu_\lambda k+k \quad (\lambda=1, \ldots 2n).\]
Then if we put
\[q_\lambda=p_\lambda'+k_\lambda\]
the absolute value of \(k_\lambda\) is less than \(k\), and so
\[(k_1+ik_{n+1}, k_2+ik_{n+2}, \ldots k_n+ik_{2n})\]
cannot be a system of periods. It follows that neither can
\[(q_1+iq_{n+1}, q_2+iq_{n+2}, \ldots q_n+iq_{2n}).\]

Now let \(g\) be any positive quantity we choose. There are only finitely many systems of numbers \((\nu_1, \nu_2, \ldots \nu_{2n})\) for which
\[\nu_1 k, \nu_2 k, \ldots \nu_{2n} k\]
all lie between the bounds \(g\), \(-g\). Hence there are also only finitely many systems of periods for which each of the quantities \(p_\lambda\) is less in absolute value than \(g\).

\Head{\SecKey{B6-s2}2.}
I will now assume that the periodic function \(f(u_1, u_2, \ldots u_n)\) under consideration is a \Sp{single-valued analytic} function and shall first show \Sp{that it has a system of infinitely small periods} \NFolio{WE86}{174}\Sp{only if it can be represented as a function of fewer than \(n\) arguments that are entire linear functions of \(u_1\), \(u_2\), \(\ldots\) \(u_n\).}

Let \(v_1\), \(v_2\), \(\ldots\) \(v_m\) be entire linear functions of \(u_1\), \(u_2\), \(\ldots\) \(u_n\), and let \(m<n\). Then we can determine \(n\) quantities \(P_1\), \(P_2\), \(\ldots\) \(P_n\) so that \(v_1\), \(v_2\), \(\ldots\) \(v_m\) do not change when we substitute \(u_1+P_1\), \(u_2+P_2\), \(\ldots\) \(u_n+P_n\) for \(u_1\), \(u_2\), \(\ldots\) \(u_n\). Hence if \(f\) can be expressed as a function of \(v_1\), \(v_2\), \(\ldots\) \(v_m\), we have
\[f(u_1+P_1, u_2+P_2, \ldots u_n+P_n)=f(u_1, u_2, \ldots u_n).\]

But we can choose \((n-m)\) of the quantities \(P\) arbitrarily, and if we give these infinitely small values the others also become infinitely small. Thus \(f(u_1, u_2, \ldots u_n)\) has systems of infinitely small periods.

If we denote \(f\), considered as a function of \(v_1\), \(v_2\), \(\ldots\) \(v_m\), by \(\overline{f}\), we have
\[\frac{\partial f}{\partial u_\alpha}=\sum_{\beta=1}^{m}\frac{\partial\overline{f}}{\partial v_\beta}\frac{\partial v_\beta}{\partial u_\alpha}; \quad (\alpha=1 \ldots n).\]
Thus among the partial derivatives of \(f\), of which we will now denote the \(\alpha\)th by \(f(u_1, u_2, \ldots u_n)_\alpha\), there are \((n-m)\) equations of the form
\[\sum_{\alpha=1}^{n} c_\alpha f(u_1, \ldots u_n)_\alpha=0\]
where \(c_1\), \(c_2\), \(\ldots\) \(c_n\) denote constants that are not all zero.

On the other hand, as is well known, if the function \(f\) does not have the special property of being transformable in the way indicated into a function of fewer than \(n\) arguments, no such relation holds among its derivatives. We can therefore choose \(n\) nonsingular\Fn{\((u_1' u_2', \ldots u_n')\) is a nonsingular system of arguments if \(f(u_1, u_2, \ldots u_n)\) can be expanded in a convergent series in positive integral powers of the differences \(u_1-u_1'\), \(u_2-u_2'\), \(\ldots\) \(u_n-u_n'\), provided their absolute values do not exceed certain bounds.} systems of values of the quantities \(u_1\), \(u_2\), \(\ldots\) \(u_n\)
\[(u_1', u_2', \ldots u_n'), (u_1'', u_2'', \ldots u_n''), \ldots (u_1^{(n)}, u_2^{(n)}, \ldots u_n^{(n)})\]
\NFolio{WE86}{175}so that the determinant
\[\begin{vmatrix} f(u_1', u_2', \ldots u_n')_1, & \ldots & f(u_1', u_2', \ldots u_n')_n \\ f(u_1'', u_2'', \ldots u_n'')_1, & \ldots & f(u_1'', u_2'', \ldots u_n'')_n \\ \hdotsfor{3} \\ f(u_1^{(n)}, u_2^{(n)}, \ldots u_n^{(n)})_1, & \ldots & f(u_1^{(n)}, u_2^{(n)}, \ldots u_n^{(n)})_n \end{vmatrix}\]
has a value different from zero.

Now let \(h_1\), \(h_2\), \(\ldots\) \(h_n\) be variable quantities whose absolute values are not to exceed a bound \(h\). We can then make this bound so small that (for \(\alpha=1, \ldots n\))
\[\begin{aligned} &f(u_1^{(\alpha)}+h_1, u_2^{(\alpha)}+h_2, \ldots u_n^{(\alpha)}+h_n)-f(u_1^{(\alpha)}, u_2^{(\alpha)}, \ldots u_n^{(\alpha)}) \\ &=\sum_{\beta=1}^{n} h_\beta\int\limits_{0}^{1} f(u_1^{(\alpha)}+th_1, u_2^{(\alpha)}+th_2, \ldots u_n^{(\alpha)}+th_n)_\beta\, dt, \end{aligned}\]
and at the same time the determinant of the expressions on the right of these \(n\) equations, considered as linear functions of \(h_1\), \(h_2\), \(\ldots\) \(h_n\), is likewise different from zero, since for infinitely small values of \(h_1\), \(h_2\), \(\ldots\) \(h_n\) it differs infinitely little from the preceding determinant. The differences on the left of the equations are then all zero only if the quantities \(h_1\), \(h_2\), \(\ldots\) \(h_n\) are all zero. It is therefore impossible for every single period in a system of periods of the function \(f\) to be less in absolute value than \(h\). In other words, the function has no system of infinitely small periods.

We thus have the theorem:

``Let a single-valued analytic function of \(n\) variables be periodic without being representable as a function of a smaller number of arguments that are entire linear functions of the original variables, and let \(r\) be the number assigned to it by the definition given above for an arbitrary periodic function. This number therefore has one of the values \(1\), \(2\), \(\ldots\) \(2n\). Then we can always choose \(r\) systems of periods of the function
\[(P_{11}, P_{21}, \ldots P_{n1}), \ldots (P_{1r}, P_{2r}, \ldots P_{nr})\]
\NFolio{WE86}{176}so that the equations
\[P_\alpha=\sum_{\beta=1}^{r}\nu_\beta P_{\alpha\beta}, \quad (\alpha=1, \ldots n)\]
in which \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_r\) denote integers chosen at will, yield \Sp{all} the systems of periods of the function.''

I may add that it is impossible to derive all the other systems of periods from any \((r-1)\) of them, as is immediately clear from the definition we have given of the number \(r\).

On the other hand, we can replace the \(r\) systems
\[(P_{1\beta}, P_{2\beta}, \ldots P_{n\beta})\]
by infinitely many collections of \(r\) others.

For suppose we put
\[\overline{P}_{\alpha\beta}=\sum_{\gamma=1}^{r}\nu_{\beta\gamma}P_{\alpha\gamma}, \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \beta&=1, \ldots r \end{aligned}\right)\]
where the \(\nu_{\beta\gamma}\) denote integers. If we are to be able to derive all the other systems of periods from the \(r\) systems
\[(\overline{P}_{1\beta}, \overline{P}_{2\beta}, \ldots \overline{P}_{n\beta}) \quad (\beta=1, \ldots r)\]
we must have
\[P_{\alpha\gamma}=\sum_{\beta=1}^{r}\nu_{\beta\gamma}'\overline{P}_{\alpha\beta}, \quad \left(\begin{aligned} \alpha&=1, \ldots n \\ \gamma&=1, \ldots r \end{aligned}\right)\]
where the \(\nu_{\beta\gamma}'\) likewise denote integers, and hence
\[P_{\alpha\gamma}=\sum_{\beta=1}^{r}\sum_{\delta=1}^{r}\nu_{\beta\gamma}'\nu_{\beta\delta}P_{\alpha\delta}.\]

But as we see from the definition we have given of the quantities \(P_{\alpha\gamma}\), it is impossible to satisfy the \(n\) equations
\[\sum_{\gamma=1}^{r}\mu_\gamma P_{\alpha\gamma}=0 \quad (\alpha=1, \ldots n)\]
\NFolio{WE86}{177}by real values of \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_r\) unless they are all zero. Consequently we must have
\[\sum_{\beta=1}^{r}\nu_{\beta\gamma}'\nu_{\beta\delta}=\left\{\begin{aligned} &1, \text{ if } \gamma=\delta, \\ &0, \text{ if } \gamma\lessgtr\delta, \end{aligned}\right.\]
It follows that
\[\begin{vmatrix} \nu_{11}, & \ldots & \nu_{1r} \\ \hdotsfor{3} \\ \nu_{r1}, & \ldots & \nu_{rr} \end{vmatrix}\cdot\begin{vmatrix} \nu_{11}', & \ldots & \nu_{1r}' \\ \hdotsfor{3} \\ \nu_{r1}', & \ldots & \nu_{rr}' \end{vmatrix}=1\]
and hence we must choose the numbers \(\nu_{\beta\gamma}\) so that the determinant
\[\begin{vmatrix} \nu_{11}, & \ldots & \nu_{1r} \\ \hdotsfor{3} \\ \nu_{r1}, & \ldots & \nu_{rr} \end{vmatrix}=\pm 1.\]
Conversely, if this condition holds, we can express the quantities \(P_{\alpha\gamma}\) in terms of the \(\overline{P}_{\alpha\beta}\) in such a way that the \(\nu_{\beta\gamma}'\) are integers, and we can therefore derive all the systems of periods \((P_1, P_2, \ldots P_n)\) from the \(r\) systems
\[(\overline{P}_{11}, \overline{P}_{21}, \ldots \overline{P}_{n1}), \ldots (\overline{P}_{1r}, \overline{P}_{2r}, \ldots \overline{P}_{nr})\]
as well.

\Head{\SecKey{B6-s3}3.}
As I will now show, the theorem just proved holds also when \(f(u_1, u_2, \ldots u_n)\) is an \Sp{\(m\)-valued} analytic function.

If we denote the \(m\) values of the function corresponding to the same system of values \((u_1, u_2, \ldots u_n)\) by \(f^{(1)}\), \(f^{(2)}\), \(\ldots\) \(f^{(m)}\), and take \(x\) to be an indeterminate quantity, then the product
\[(x-f^{(1)})(x-f^{(2)})\ldots(x-f^{(m)})\]
\NFolio{WE86}{178}is a \Sp{single-valued} analytic function of \(u_1\), \(u_2\), \(\ldots\) \(u_n\) and a polynomial in \(x\). Thus we can define \(f^{(1)}\), \(f^{(2)}\), \(\ldots\) \(f^{(m)}\) as the roots of an equation of degree \(m\)
\[x^m+f_1(u_1, u_2, \ldots u_n)x^{m-1}+\cdots+f_m(u_1, u_2, \ldots u_n)=0\]
whose coefficients are single-valued functions of \(u_1\), \(u_2\), \(\ldots\) \(u_n\).

Now these functions of \(n\) variables may all be representable as functions of a \Sp{smaller} number of arguments \((v_1, v_2, \ldots v_l)\) that are entire linear functions of \(u_1\), \(u_2\), \(\ldots\) \(u_n\). In this case we can determine \(n\) constants \(c_1\), \(c_2\), \(\ldots\) \(c_n\), not all zero, so that the equations
\[\sum_{\alpha=1}^{n} c_\alpha\frac{\partial v_\beta}{\partial u_\alpha}=0 \quad (\beta=1, \ldots l)\]
are satisfied and hence \(v_1\), \(v_2\), \(\ldots\) \(v_l\) do not change if, taking \(t\) to be an indeterminate quantity, we substitute
\[u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt \text{ for } u_1, u_2, \ldots u_n.\]
Thus the \(m\) equations
\[\EqKey{en-eq-725-A}\begin{gathered} f_\mu(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)=f_\mu(u_1, u_2, \ldots u_n), \\ (\mu=1, \ldots m) \end{gathered} \tag{A}\]
hold, and consequently the \(m\) values of \(f(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)\) are identical with the \(m\) values of \(f(u_1, u_2, \ldots u_n)\).

Thus if \(f_1\), \(\ldots\) \(f_m\) have the properties indicated, the function \(f\) has a system of periods \((c_1t, c_2t, \ldots c_nt)\) in which each individual period has an infinitely small value when we take \(t\) infinitely small.

Equations \Go{en-eq-725-A}{(A)} give us the equations
\[\EqKey{en-eq-727-B}\sum_{\alpha=1}^{n} c_\alpha\frac{\partial f_\mu(u_1, u_2, \ldots u_n)}{\partial u_\alpha}=0, \quad (\mu=1, \ldots m) \tag{B}\]
\NFolio{WE86}{179}which are thus a necessary consequence of the assumption made about the functions \(f_1\), \(\ldots\) \(f_m\).

Conversely, these functions have the property in question if equations \Go{en-eq-727-B}{(B)} hold for some system of constant quantities \(c_1\), \(c_2\), \(\ldots\) \(c_n\) that are not all zero. For then we have
\[\frac{\partial f_\mu(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)}{\partial t}=0\]
so that \(f_\mu(u_1+c_1t, u_2+c_2t, \ldots u_n+c_nt)\) is independent of \(t\) and equations \Go{en-eq-725-A}{(A)} therefore hold. But if in the latter we put
\[t=-\frac{u_\lambda}{c_\lambda}\]
choosing \(\lambda\) so that \(c_\lambda\) is different from zero, we find
\[f_\mu(u_1, u_2, \ldots u_n)=f_\mu(v_1, v_2, \ldots v_n), \quad (\mu=1, \ldots m)\]
where
\[v_\alpha=u_\alpha-\frac{c_\alpha}{c_\lambda}u_\lambda, \quad v_\lambda=0.\]
Now for \(f(u_1, u_2, \ldots u_n)\) to be considered a function of \((n-1)\) arguments expressible linearly in terms of \(u_1\), \(u_2\), \(\ldots\) \(u_n\), it is necessary and sufficient that \(f_1(u_1, u_2, \ldots u_n)\), \(\ldots\) \(f_m(u_1, u_2, \ldots u_n)\) should all be representable as functions of the same \((n-1)\) quantities. If then, as we assume in the theorem we are to prove, \(f(u_1, u_2, \ldots u_n)\) does \Sp{not} have the special property indicated, it is impossible to find any system of constant quantities \((c_1, c_2, \ldots c_n)\), unless every one of them is zero, for which the \(m\) functions
\[\sum_{\alpha=1}^{n} c_\alpha f_\mu(u_1, u_2, \ldots u_n)_\alpha\]
where \(f_\mu(u_1, \ldots u_n)_\alpha\) denotes the first derivative of \(f_\mu(u_1, u_2, \ldots u_n)\) with respect to \(u_\alpha\), are all identically zero. It follows that we can choose \(n\) \NFolio{WE86}{180}nonsingular systems of values
\[(u_1', \ldots u_n'), (u_1'', \ldots u_n''), \ldots (u_1^{(n)}, \ldots u_n^{(n)})\]
and \(n\) integers \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\), each having one of the values \(1\), \(2\), \(\ldots\) \(m\), so that the determinant
\[D=\begin{vmatrix} f_{\mu_1}(u_1', \ldots u_n')_1, & \ldots & f_{\mu_1}(u_1', \ldots u_n')_n \\ f_{\mu_2}(u_1'', \ldots u_n'')_1, & \ldots & f_{\mu_2}(u_1'', \ldots u_n'')_n \\ \hdotsfor{3} \\ f_{\mu_n}(u_1^{(n)}, \ldots u_n^{(n)})_1, & \ldots & f_{\mu_n}(u_1^{(n)}, \ldots u_n^{(n)})_n \end{vmatrix}\]
has a value different from zero.

Let \(s\) be any one of the numbers \(1\), \(2\), \(\ldots\) \(n\) and let \(D_s\) denote the determinant
\[\begin{vmatrix} f_{\mu_1}(u_1', \ldots u_n')_1, & \ldots & f_{\mu_1}(u_1', \ldots u_n')_s \\ \hdotsfor{3} \\ f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_1, & \ldots & f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_s \end{vmatrix}\]
so that
\[D_1=f_{\mu_1}(u_1', \ldots u_n')_1\]
and \(D_n=D\). Then if \(s>1\), we have
\[D_s=D_{s-1}f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_1+D_{s-1}'f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)})_2+\cdots\]
where \(D_{s-1}\), \(D_{s-1}'\), \(\ldots\) depend only on the first \((s-1)\) systems of values \((u_1^{(\alpha)}, \ldots u_n^{(\alpha)})\). Now if we have chosen these and the numbers \(\mu_1\), \(\ldots\) \(\mu_{s-1}\) so that \(D_{s-1}\) is different from zero, then for at least one value of \(\mu\) the expression
\[D_{s-1}f_\mu(u_1, \ldots u_n)_1+D_{s-1}'f_\mu(u_1, \ldots u_n)_2+\cdots\]
is not identically zero. We can therefore choose \(\mu_s\) and
\[(u_1^{(s)}, \ldots u_n^{(s)})\]
\NFolio{WE86}{181}so that \(D_s\) too is different from zero. Since the functions
\[f_\mu(u_1, \ldots u_n)_1\]
are not all zero, we can choose first
\[\mu_1 \text{ and } u_1', u_2', \ldots u_n'\]
then
\[\mu_2 \text{ and } u_1'', u_2'', \ldots u_n''\]
and so on, down to
\[\mu_n \text{ and } u_1^{(n)}, u_2^{(n)}, \ldots u_n^{(n)}\]
in such a way that \(D_1\), \(D_2\), \(\ldots\) \(D_n\) all have values different from zero.

We can then further fix a bound \(h\) such that for all systems of values
\[(h_1, h_2, \ldots h_n)\]
in which each individual quantity is less in absolute value than \(h\), we have
\[\begin{aligned} &f_{\mu_s}(u_1^{(s)}+h_1, \ldots u_n^{(s)}+h_n)-f_{\mu_s}(u_1^{(s)}, \ldots u_n^{(s)}) \\ &=\sum_{\beta=1}^{n} h_\beta\int\limits_{0}^{1} f_{\mu_s}(u_1^{(s)}+th_1, \ldots u_n^{(s)}+th_n)_\beta\, dt, \quad (s=1, \ldots n) \end{aligned}\]
and at the same time the determinant of the expressions on the right of these equations, considered as linear functions of \(h_1\), \(\ldots\) \(h_n\), is likewise different from zero, since for an infinitely small value of \(h\) it differs infinitely little from \(D\). Then the differences on the left of the equations are all zero only if the quantities \(h_1\), \(\ldots\) \(h_n\) are all zero. Thus in a common system of periods of the functions \(f_1(u_1, u_2, \ldots u_n)\), \(\ldots\) \(f_m(u_1, u_2, \ldots u_n)\) it is impossible for every single period to be less in absolute value than \(h\). Now the \(m\) values of \(f(u_1+h_1, u_2+h_2, \ldots u_n+h_n)\) are identical with the \(m\) values of \(f(u_1, u_2, \ldots u_n)\) only if \((h_1, h_2, \ldots h_n)\) is a common \NFolio{WE86}{182}system of periods of the functions \(f_1\), \(\ldots\) \(f_m\). It follows \Sp{that the function \(f(u_1, \ldots u_n)\), unless it has the special property we have discussed, has no system of infinitely small periods, and consequently the theorem stated in \Go{en-B6-s2}{(2)} for a single-valued function remains valid if we change the word ``single-valued'' to ``\(m\)-valued.''}

\ShortRule
\Sp{Note.} 1. It has yet to be determined under what conditions the preceding theorem holds for an analytic function \(f(u_1, u_2, \ldots u_n)\) even when to each system of values of the variables \(u_1\), \(u_2\), \(\ldots\) \(u_n\) there correspond infinitely \Sp{many} values of \(f(u_1, u_2, \ldots u_n)\). But we know that there are functions of this kind for which the theorem does \Sp{not} hold. Years ago Mr. \Sp{Casorati} showed how to give a very simple definition of analytic functions of \Sp{one} argument whose periods cannot be derived from two of them. (Compt. rend. 21. dec. 1863 et 25. janv. 1864).

\Sp{Note.} 2. As we have already remarked, the theorem established in \Go{en-B6-s1}{§ 1} holds for an arbitrary function \(f(u_1, u_2, \ldots u_n)\) (analytic or not). It therefore applies also when this function is defined only for real values of the variables \(u_1\), \(u_2\), \(\ldots\) \(u_n\), so that only \Sp{systems of real periods} come into consideration, in which case, by the definition given, the number \(r\) cannot be greater than \(n\). There is, however, the theorem that a function of \(n\) variables can have systems of infinitely small periods only if it can be represented as a function of fewer than \(n\) arguments that are entire linear functions of the original variables. This I have proved only for single-valued or \(m\)-valued analytic functions. The proof I have given does, however, still apply to a nonanalytic single-valued continuous function of real arguments if the first partial derivatives of the function exist and are themselves continuous functions. But Mr. \Sp{Kronecker} has recently shown that the theorem in question is true and can be proved when all we know of a function of real variables is that it is single-valued and continuous. (Sitzungsberichte der Berliner Akademie, November 20, 1884.)

\selectlanguage{english}\frenchspacing
\UnitStart{B7}{No. 5.7}{5.7. Analytic factorials (1856)}
\Source{Berlin: Julius Springer, 1886, pp.~183--260}
\PaperTitle{\NFolio{WE86}{185}On the Theory of Analytic Factorials.}
\Center{(From \Sp{Crelle}'s Journal für die reine und angewandte Mathematik, vol. 51, pp. 1--60).}
\Head{\HeadMark{B7-h735}{Introduction}Introduction.}
\noindent Let \(u\) and \(x\) be quantities free to vary without restriction, and for the present let \(y\) be a positive integer. Denote by \(f(u, x, y)\) the function of \(u\), \(x\), \(y\) represented by the product
\[\prod_{\nu=0}^{y-1}(u+\nu x).\]
The following equations then hold, some of them stated earlier by \Sp{Vandermonde}\Fn{See the paper Mémoire sur les irrationelles des diff. ordres. (Mém. Par. 1772.) Vandermonde considers only the function \(f(u, -1, y)\) --- which he denotes by \([u]^{y}\) --- to which he reduces \(f(u, x, y)\). Hence he does not give equations \Go{en-eq-736-c}{(c)}, \Go{en-eq-736-d}{(d)} explicitly.} and the full set first given by \Sp{Kramp}\Fn{In a section of the work Analyse des refractions astronomiques et terrestres, 1798.}. In these equations \(y'\) too denotes a positive integer, while \(k\) is a quantity we may choose at will.
\[\EqKey{en-eq-736-a}f(u, x, y+y')=f(u, x, y)f(u+yx, x, y') \tag{a}\]
\[\EqKey{en-eq-736-b}f(u, x, 1)=u \tag{b}\]
\[\EqKey{en-eq-736-c}f(ku, kx, y)=k^{y}f(u, x, y) \tag{c}\]
\[\EqKey{en-eq-736-d}f(u, x, y)=f(u+yx-x, -x, y) \tag{d}\]
\[\EqKey{en-eq-736-e}f(u, 0, y)=u^{y}. \tag{e}\]

The properties of the function in question stated in the first three of these equations are so closely analogous to those expressed by the equations
\[\begin{aligned} u^{y+y'}&=u^{y}u^{y'}, \\ u^{1}&=u \\ (ku)^{y}&=k^{y}u^{y}, \end{aligned}\]
\NFolio{WE86}{186}for the power \(u^{y}\), to which \(f(u, x, y)\) reduces when \(x=0\), that the mathematicians I have named felt justified in assuming the existence of an analytic function \(f(u, x, y)\) which for every positive integral value of \(y\) would be represented by the above product, but which, like the function \(u^{y}\), would have a meaning for \Sp{arbitrary} values of \(y\) and satisfy equations \Go{en-eq-736-a}{(a)} through \Go{en-eq-736-e}{(e)}. For this hypothetical function \Sp{Kramp} proposed the name ``factorial'' and the notation
\[u^{y|x}.\]
He called \(u\) the base, \(x\) the difference, and \(y\) the exponent of the factorial. His attempt, however, to derive a theory of this function from its assumed properties has long been recognized as a complete failure. The function \Sp{Kramp} had in mind when he wrote \(u^{y|x}\) \Sp{does not exist at all}, for equations \Go{en-eq-736-a}{(a)} through \Go{en-eq-736-e}{(e)} are incompatible when \(y\) is not an integer. In his deductions \Sp{Kramp} also made the mistake of inferring from equation \Go{en-eq-736-e}{(e)} that
\[\operatorname*{Lim.}_{x=0} u^{y|x}=u^{y}\]
however \(x\) may approach the limit zero --- an assumption that proves inadmissible, as I will show below (\Go{en-B7-s2}{§ 2}).

Yet untenable as \Sp{Kramp}'s theory of factorials was, other mathematicians took up its fundamental idea, suitably modified, as the starting point for new investigations.

\Sp{Bessel}\Fn{Königsberger Archiv für Naturwissenschaft und Mathematik, 1812, no. 3} sought to avoid the contradictions in which \Sp{Kramp} had entangled himself by using only the first, second, and fourth of the above equations \Go{en-eq-736-a}{(a)} through \Go{en-eq-736-e}{(e)} to define the factorial \(u^{y|x}\),
\[\EqKey{en-eq-739-f}\left\{\begin{aligned} u^{y+y'|x}&=u^{y|x}(u+yx)^{y'|x}, \\ u^{1|x}&=u, \end{aligned}\right. \tag{f}\]
\[\EqKey{en-eq-739-g}u^{y|x}=(u+yx-x)^{y|-x} \tag{g}\]
\NFolio{WE86}{187}and by stipulating in addition, while restricting his investigation to real values of the variables \(u\), \(x\), \(y\), that
\[\EqKey{en-eq-739-h}\operatorname*{Lim.}_{u=+\infty}\frac{u^{y|x}}{u^{y}}=1 \tag{h}\]
with the proviso, which we will retain in what follows, that when \(u\) is positive we assign to the power \(u^{y}\) its real value.

On this basis he found
\[\EqKey{en-eq-740-k}u^{y|x}=\operatorname*{Lim.}_{n=\infty}\left\{(nx)^{y}\prod_{\nu=0}^{n-1}\left(\frac{u+\nu x}{u+yx+\nu x}\right)\right\}, \text{ if } x \text{ \Sp{is positive}} \tag{k}\]
\[\EqKey{en-eq-740-l}u^{y|x}=\operatorname*{Lim.}_{n=\infty}\left\{(-nx)^{y}\prod_{\nu=1}^{n}\left(\frac{u+yx-\nu x}{u-\nu x}\right)\right\}, \text{ if } x \text{ is \Sp{negative}}. \tag{l}\]

Now these formulas do in fact define, for all systems of real values of the quantities \(u\), \(x\), \(y\) (except those in which \(x=0\)), a function \(u^{y|x}\) which has the properties stated in equations \Go{en-eq-739-f}{(f)}, \Go{en-eq-739-g}{(g)} and at the same time --- a point on which \Sp{Bessel} laid stress --- always has a real value.

But there is the following objection to \Sp{Bessel}'s definition of the factorial. The expressions on the right of equations \Go{en-eq-740-k}{(k)}, \Go{en-eq-740-l}{(l)} are both --- provided we exclude the value \(x=0\) from the domain of the variable \(x\) --- analytic functions defined for arbitrary values, complex as well as real, of the variables \(u\), \(x\), \(y\). There is thus something arbitrary about the stipulation that for positive values of \(x\) we are to represent \(u^{y|x}\) by the first expression --- to which we are necessarily led if we start from equations \Go{en-eq-739-f}{(f)}, \Go{en-eq-739-h}{(h)} --- but for negative values of \(x\) by the second, which is an entirely different function. We have as little right to do this as we would, for example, to define \(\log x\) in the usual way for positive values of \(x\) but take \(\log x=\log(-x)\) for negative values.\Fn{Using the terminology introduced in the paper ``Zur Functionenlehre'' I would now put it as follows. The factorial \(u^{y|x}\) defined by \Sp{Bessel} is not a \Sp{monogenic} function of its arguments. The two expressions, one of which is to represent it for positive and the other for negative values of \(x\), are branches of two different analytic functions. (Later note.)} Nor would I know on what principle to proceed in extending \Sp{Bessel}'s definition of \(u^{y|x}\) to complex \NFolio{WE86}{188}values of \(x\). A further drawback is that the above equation \Go{en-eq-736-c}{(c)} holds for \Sp{Bessel}'s factorial only when \(k\) is a positive quantity, although the expressions on both sides of the equation have definite values for negative values of \(k\) as well.

Unlike \Sp{Bessel}, \Sp{Crelle}\Fn{Theorie der analytischen Facultäten, 1824. \NPar Mémoire sur la théorie des puissances, des fonctions angulaires et des facultés analytiques, 1831. (Originally published in vol. 7 of \Sp{Crelle}'s Journal.)} singled out the first three of the above equations \Go{en-eq-736-a}{(a)} through \Go{en-eq-736-e}{(e)} as the fundamental equations from which the whole theory of analytic factorials could be derived. But this is by no means the case. For although, as I will show below (\Go{en-B7-s1}{§ 1}), the equations in question are compatible, \Sp{they are quite insufficient to determine the function \(f(u, x, y)\).}

For let \(f_1(u, x, y)\) be any particular function satisfying the equations in question. Then equations \Go{en-eq-736-a}{(a)}, \Go{en-eq-736-c}{(c)} are also satisfied if we take \(\varphi(u)\) to be an arbitrary function of \(u\) and put
\[f(u, x, y)=\frac{\varphi\left(\frac{u}{x}+y\right)}{\varphi\left(\frac{u}{x}\right)}f_1(u, x, y).\]
Now for \(f(u, x, y)\) to satisfy equation \Go{en-eq-736-b}{(b)} as well, we need only choose the function \(\varphi(u)\) so that
\[\varphi\left(\frac{u}{x}+1\right)=\varphi\left(\frac{u}{x}\right)\]
or, for every value of \(u\),
\[\varphi(u+1)=\varphi(u).\]
Thus for \(\varphi(u)\) we can take, for example, an arbitrary function of \(\cos(2u\pi)\) and \(\sin(2u\pi)\).

\Sp{There are thus infinitely many functions \(f(u, x, y)\) that satisfy equations \Go{en-eq-736-a}{(a)}, \Go{en-eq-736-b}{(b)}, \Go{en-eq-736-c}{(c)}.}

If, then, \Sp{Crelle} derived from these equations alone perfectly definite expressions for a function \(f(u, x, y)\) satisfying them, he must in the process have made mistakes that escaped his notice. I indicate the source of these mistakes in \Go{en-B7-s2}{§ 2} of the paper.

\NFolio{WE86}{189}Of the later treatments of the theory of factorials I will mention also those of \Sp{Ohm}\Fn{\Sp{Crelle}'s Journal, vol. 39.} and \Sp{Öttinger}\Fn{Ibid., vols. 33, 35, 38, 44.}.

\Sp{Ohm}, restricting himself to real values of the quantities \(u\), \(x\), \(y\), defines the factorial \(u^{y|x}\) first for integral values of \(y\) (positive and negative) and then arrives at the expression
\[u^{y|x}=\operatorname{Lim.}\left[(nx)^{y}\frac{u^{n|x}}{(u+yx)^{n|x}}\right] \text{ for } \left\{\begin{aligned} n&=+\infty, \text{ if } x \text{ is \Sp{positive}}, \\ n&=-\infty, \text{ if } x \text{ is \Sp{negative}}. \end{aligned}\right.\]

This definition of \(u^{y|x}\) agrees perfectly with \Sp{Bessel}'s, so nothing more need be said about it.

\Sp{Öttinger}'s attempt to lay the foundations of the theory of factorials must be pronounced just as much a failure as \Sp{Kramp}'s. \Sp{Öttinger} too thought it superfluous to define precisely what was meant by a factorial with a nonintegral exponent, and had no hesitation in attributing to it all the properties it has when the exponent is an indeterminate positive integer. But the most striking thing is this. As \Sp{Kramp} had already shown, we can determine a series of the form
\[u^{y}\left(1+(y)_1\frac{x}{u}+(y)_2\frac{x^{2}}{u^{2}}+(y)_3\frac{x^{3}}{u^{3}}+\cdots\right)\]
where \((y)_1\), \((y)_2\), \((y)_3\), \(\ldots\) are to be polynomials in \(y\), in such a way that for every positive integral value of \(y\) the series is equal to
\[\prod_{0}^{y-1}(u+\nu x).\]
Now \Sp{Öttinger} took this series as an expression for the factorial \(u^{y|x}\) for arbitrary values of \(y\) and made frequent use of it, without suspecting that when \(y\) is not an integer the series \Sp{never} converges (\Go{en-B7-s7}{§ 7} of the paper), so that every result reached with its help must, if not wrong, at any rate be uncertain.

\NFolio{WE86}{190}The preceding remarks show clearly enough that for all the attention it has received, the theory of analytic factorials still suffers from serious defects. To point them out and remove them is the purpose of the present paper.\Fn{I would ask the reader to note that I wrote this paper as long ago as 1854, at the express wish of \Sp{Crelle}, to whom I had communicated my objections to his theory of factorials, after publishing part of its contents as early as 1843 (as a supplement to the annual report of the Progymnasium at \Sp{Deutsch-Crone}). Though in my eyes the theory of analytic factorials has nothing like the importance many mathematicians once attached to it, I have nevertheless had the paper reprinted now because I believe it contains a number of things that may still be of use to beginning mathematicians. I have made no substantial changes. Only the introduction has been reworked, as I thought it advisable to go a little more fully than I had formerly thought necessary into the contents of the works I criticize, which are no longer accessible to everyone.}

\Head{\SecKey{B7-s1}1.}
I begin by determining in its most general form the function \(f(u, x, y)\) of three variables \(u\), \(x\), \(y\) that satisfies the equations
\[\EqKey{en-eq-753-1}f(u, x, y+k)=f(u, x, y)f(u+yx, x, k) \tag{1.}\]
\[\EqKey{en-eq-753-2}f(ku, kx, y)=k^{y}f(u, x, y) \tag{2.}\]
\[\EqKey{en-eq-753-3}f(u, x, 1)=u \tag{3.}\]
proposed by \Sp{Crelle}.

If in the first equation we interchange \(y\) and \(k\), we get
\[f(u, x, y+k)=f(u, x, k)f(u+kx, x, y)\]
and if we substitute \(u-kx\) for \(u\) here,
\[f(u, x, y)=\frac{f(u-kx, x, y+k)}{f(u-kx, x, k)}\]
from this, by putting \(u-kx=wx\) and hence \(k=\frac{u}{x}-w\), we find in turn
\[f(u, x, y)=\frac{f\left(wx, x, \frac{u}{x}+y-w\right)}{f\left(wx, x, \frac{u}{x}-w\right)}\]
\NFolio{WE86}{191}and then, applying the \Sp{second} equation,
\[f(u, x, y)=x^{y}\frac{f\left(w, 1, \frac{u}{x}+y-w\right)}{f\left(w, 1, \frac{u}{x}-w\right)}. \tag{4.}\]

If we now give the arbitrary quantity \(w\) any definite value and put
\[f(w, 1, u-w)=F(u) \tag{5.}\]
we get
\[\EqKey{en-eq-755-6}f(u, x, y)=x^{y}\cdot \frac{F\left(\frac{u}{x}+y\right)}{F\left(\frac{u}{x}\right)}. \tag{6.}\]

\Sp{Conversely}, it is clear that every function \(f(u, x, y)\) determined by this formula for an \Sp{entirely arbitrary} choice of \(F(u)\) satisfies the first two of the above equations. For \Go{en-eq-755-6}{(6)} gives
\[\begin{aligned} f(u, x, y+k)&=x^{y+k}\cdot \frac{F\left(\frac{u}{x}+y+k\right)}{F\left(\frac{u}{x}\right)} \\ &=x^{y}\cdot \frac{F\left(\frac{u}{x}+y\right)}{F\left(\frac{u}{x}\right)}\cdot x^{k}\cdot \frac{F\left(\frac{u+yx}{x}+k\right)}{F\left(\frac{u+yx}{x}\right)} \\ &=f(u, x, y)f(u+yx, x, k), \end{aligned}\]
and further
\[f(ku, kx, y)=(kx)^{y}\cdot \frac{F\left(\frac{u}{x}+y\right)}{F\left(\frac{u}{x}\right)}=k^{y}f(u, x, y).\]

\NFolio{WE86}{192}For the third equation also to be satisfied we must have
\[\begin{gathered} f(u, x, 1)=x\cdot \frac{F\left(\frac{u}{x}+1\right)}{F\left(\frac{u}{x}\right)}=u \text{ or } \\ F\left(\frac{u}{x}+1\right)=\frac{u}{x}\cdot F\left(\frac{u}{x}\right) \end{gathered}.\]
From this, on substituting \(ux\) for \(u\), we get the relation
\[\EqKey{en-eq-757-7}F(u+1)=uF(u). \tag{7.}\]
We see at once that \Sp{one} function satisfying this equation is \Sp{Legendre}'s \(\Gamma(u)\)\Fn{\(\Gamma(u)\) means the same as \Sp{Gauss}'s function \(\Pi(u-1)\).}, and that for the most general expression for \(F(u)\) we must put
\[F(u)=\varphi(u)\Gamma(u)\]
where \(\varphi(u)\) is a \Sp{periodic} function that remains unchanged when \(u\) becomes \(u+1\). But without assuming anything about the theory of the \(\Gamma\)-function, we can proceed as follows.

If \(n\) is a \Sp{positive integer}, it follows from \Go{en-eq-757-7}{(7)} that
\[F(u+n)=u(u+1)(u+2)\ldots(u+n-1)F(u)\]
and from this, on substituting \(n-1\) for \(n\) and \(1\) for \(u\), that
\[\begin{gathered} F(n)=1\cdot 2\ldots(n-1)F(1), \text{ hence } \\ \frac{F(1)}{F(u)}=u\left(1+\frac{1}{1}u\right)\left(1+\frac{1}{2}u\right)\ldots\left(1+\frac{u}{n-1}\right)\cdot\frac{F(n)}{F(u+n)}. \end{gathered}\]

Now from the theorems on the convergence of infinite products that I will bring together below, it follows that as \(n\) increases without bound, a function \(\psi(n)\) of the positive variable \(n\) approaches a definite finite limit if the \NFolio{WE86}{193}value of \(n^{2}\left(\frac{\psi(n)}{\psi(n-1)}-1\right)\) does not become infinitely large for \(n=\infty\). If we now put
\[u(1+u)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)=\psi(n)\]
we have
\[\frac{\psi(n)}{\psi(n-1)}=1+\frac{u}{n-1}\]
and we see that for \(n=\infty\) it is \(n^{-u}\psi(n)\), though not \(\psi(n)\), that takes on a definite finite value. For when \(n\) is sufficiently large,
\[\begin{aligned} \frac{n^{-u}\psi(n)}{(n-1)^{-u}\psi(n-1)}&=\left(1+\frac{u}{n-1}\right)\left(1-\frac{1}{n}\right)^{u}=\left(1+\frac{u}{n-1}\right)\left(1-\frac{u}{n}+\frac{u(u-1)}{1\cdot 2\cdot n^{2}}-\cdots\right) \\ &=1-\frac{u(u+1)}{1\cdot 2\cdot n^{2}}+\cdots \end{aligned}\]
and hence for \(n=\infty\) we have
\[n^{2}\left(\frac{n^{-u}\psi(n)}{(n-1)^{-u}\psi(n-1)}-1\right)=-\frac{1}{2}u(u+1).\]
Further, since
\[n^{-u}=\left(\frac{1}{2}\right)^{u}\left(\frac{2}{3}\right)^{u}\ldots\left(\frac{n-1}{n}\right)^{u}\]
we have
\[n^{-u}\psi(n)=u\cdot \left(\frac{1}{2}\right)^{u}\left(1+\frac{u}{1}\right)\cdot \left(\frac{2}{3}\right)^{u}\left(1+\frac{u}{2}\right)\ldots\left(\frac{n-1}{n}\right)^{u}\left(1+\frac{u}{n-1}\right)\]
and the infinite product
\[u\cdot \prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^{u}\left(1+\frac{u}{\alpha}\right)\right\}\]
has a definite finite value whatever the value of \(u\) (real or imaginary). I should like to propose for it the name ``\Sp{factorielle} of \(u\)'' and the notation \(Fc(u)\), for \NFolio{WE86}{194}it may well be preferable in the theory of factorials to use this function in place of the \(\Gamma\)-function, since its continuity is unbroken for every value of \(u\) and altogether, like the simplest transcendental functions \(e^{u}\), \(\sin u\), \(\cos u\), etc., it has essentially the character of a \Sp{polynomial}, so that, for example, it too can be expanded in an \Sp{everywhere} convergent series in positive integral powers of \(u\).

Now
\[\frac{n^{-(u+1)}(u+1)\left(1+\frac{u+1}{1}\right)\left(1+\frac{u+1}{2}\right)\ldots\left(1+\frac{u+1}{n-1}\right)}{n^{-u}u\left(1+\frac{u}{1}\right)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)}=\frac{1}{u}\cdot\frac{u+n}{n}\]
and hence, on putting \(n=+\infty\),
\[\frac{Fc(u+1)}{Fc(u)}=\frac{1}{u}\]
or
\[Fc(u)=u\cdot Fc(u+1). \tag{8.}\]
Combining this equation with \Go{en-eq-757-7}{(7)} above, we get
\[Fc(u)\cdot F(u)=Fc(u+1)\cdot F(u+1)\]
that is, \(Fc(u)\cdot F(u)\) is a function of \(u\) that does not change when we substitute \(u+1\) for \(u\). Denoting such a function therefore by \(\varphi(u)\), we find
\[F(u)=\frac{\varphi(u)}{Fc(u)}\]
\Sp{and so the most general expression for a function \(f(u, x, y)\) required to satisfy equations \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-2}{(2)}, \Go{en-eq-753-3}{(3)} is given by the formula}
\[\EqKey{en-eq-760-9}f(u, x, y)=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\cdot\frac{\varphi\left(\frac{u}{x}+y\right)}{\varphi\left(\frac{u}{x}\right)} \tag{9.}\]
\NFolio{WE86}{195}where
\[\EqKey{en-eq-760-10}Fc(u)=u\cdot \prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^{u}\left(1+\frac{u}{\alpha}\right)\right\} \tag{10.}\]
\Sp{and \(\varphi(u)\) denotes an arbitrary function of \(u\) for which the relation}
\[\varphi(u+1)=\varphi(u) \tag{11.}\]
\Sp{holds. When \(y\) is an integer, \(\varphi\) drops out of the expression for \(f(u, x, y)\).}

\Head{\SecKey{B7-s2}2.}
We see from the foregoing that to define \(f(u, x, y)\) completely we must \Sp{add a new condition} to the three fundamental equations above, one that determines the function \(\varphi(u)\). But before I look for it I must draw attention to a peculiarity common to all functions satisfying equations \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-2}{(2)}, \Go{en-eq-753-3}{(3)}. \Sp{Neglect of this peculiarity has led to serious errors in several earlier accounts of the theory of factorials.}

One of the ways in which mathematicians have tried to determine \(f(u, x, y)\) is as follows. We have (by \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-3}{(3)})
\[\begin{aligned} f(u, x, y+1)&=f(u, x, y)f(u+yx, x, 1)=(u+yx)\cdot f(u, x, y) \\ f(u, x, y+1)&=f(u, x, 1)f(u+x, x, y)=u\cdot f(u+x, x, y) \end{aligned}\]
and hence
\[f(u, x, y)=\frac{u}{u+yx}\cdot f(u+x, x, y) \tag{12.}\]
from which, on substituting \(u+x\), \(u+2x\), \(u+3x\), etc., for \(u\), we further conclude that
\[\EqKey{en-eq-763-13}f(u, x, y)=\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{(u+yx)(u+yx+x)\ldots(u+yx+(n-1)x)}\cdot f(u+nx, x, y) \tag{13.}\]
where \(n\) denotes a \Sp{positive integer}. If in this formula we now substitute \(u-nx\) for \(u\), we get
\[\EqKey{en-eq-763-14}f(u, x, y)=\frac{(u+yx-x)(u+yx-2x)\ldots(u+yx-nx)}{(u-x)(u-2x)\ldots(u-nx)}\cdot f(u-nx, x, y). \tag{14.}\]
\NFolio{WE86}{196}But we have
\[\EqKey{en-eq-763-15}Fc(u)=\operatorname*{Lim.}_{n=\infty}\left\{n^{-u}\cdot\frac{u(u+1)(u+2)\ldots(u+n-1)}{1\cdot 2\ldots(n-1)}\right\} \tag{15.}\]
and hence, if \(w\) is a quantity we may choose at will,
\[\EqKey{en-eq-763-16}\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{w}{x}\right)}=\operatorname*{Lim.}_{n=\infty}\left\{n^{-\frac{u}{x}+\frac{w}{x}}\cdot\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{w(w+x)(w+2x)\ldots(w+(n-1)x)}\right\} \tag{16.}\]
from which, on substituting \(w-x\) for \(u\), \(u-x\) for \(w\), \(-x\) for \(x\), it follows that
\[\EqKey{en-eq-763-17}\frac{Fc\left(1-\frac{w}{x}\right)}{Fc\left(1-\frac{u}{x}\right)}=\operatorname*{Lim.}_{n=\infty}\left\{n^{\frac{w}{x}-\frac{u}{x}}\cdot\frac{(w-x)(w-2x)\ldots(w-nx)}{(u-x)(u-2x)\ldots(u-nx)}\right\}. \tag{17.}\]
Thus if we put \(w=u+yx\), equations \Go{en-eq-763-13}{(13)}, \Go{en-eq-763-14}{(14)}, \Go{en-eq-763-16}{(16)}, \Go{en-eq-763-17}{(17)} give
\[f(u, x, y)=\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\cdot\operatorname*{Lim.}_{n=\infty}\left\{n^{-y}\cdot f(u+nx, x, y)\right\} \tag{18.}\]
and
\[f(u, x, y)=\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)}\cdot\operatorname*{Lim.}_{n=\infty}\left\{n^{-y}\cdot f(u-nx, x, y)\right\}. \tag{19.}\]

So far we have used only equations \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-3}{(3)}. Since
\[\begin{aligned} f(u+nx, x, y)&=(u+nx)^{y}\cdot f\left(1, \frac{x}{u+nx}, y\right) \\ f(u-nx, x, y)&=(u-nx)^{y}\cdot f\left(1, \frac{x}{u-nx}, y\right), \end{aligned}\]
and
\[\begin{aligned} \operatorname*{Lim.}_{n=\infty}\left\{n^{-y}(u+nx)^{y}\right\}&=x^{y}\cdot \operatorname*{Lim.}_{n=\infty}\left(1+\frac{u}{nx}\right)^{y}=x^{y}, \\ \operatorname*{Lim.}_{n=\infty}\left\{n^{-y}(u-nx)^{y}\right\}&=(-x)^{y}\cdot \operatorname*{Lim.}_{n=\infty}\left(1-\frac{u}{nx}\right)^{y}=(-x)^{y} \end{aligned}\]
\NFolio{WE86}{197}we find further, with the help of the \Sp{second},
\[\EqKey{en-eq-764-20}f(u, x, y)=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\cdot\operatorname*{Lim.}_{n=\infty} f\left(1, \frac{x}{u+nx}, y\right) \tag{20.}\]
and
\[\EqKey{en-eq-764-21}f(u, x, y)=(-x)^{y}\cdot\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)}\cdot\operatorname*{Lim.}_{n=\infty} f\left(1, \frac{x}{u-nx}, y\right). \tag{21.}\]
If we put \(x=0\), equations \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-2}{(2)}, \Go{en-eq-753-3}{(3)}, which then become
\[\begin{gathered} f(u, 0, y+k)=f(u, 0, y)f(u, 0, k) \\ f(ku, 0, y)=k^{y}\cdot f(u, 0, y) \\ f(u, 0, 1)=u \end{gathered}\]
can be satisfied only by taking
\[f(u, 0, y)=u^{y}.\]
If we could infer from this that as \(x\) steadily decreases in absolute value \(f(u, x, y)\) must approach the limit \(u^{y}\) unconditionally, equation \Go{en-eq-764-20}{(20)} would give
\[f(u, x, y)=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)} \tag{22.}\]
which contradicts what we proved a little while ago, that equations \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-2}{(2)}, \Go{en-eq-753-3}{(3)} alone do \Sp{not} determine \(f(u, x, y)\). But there is more. Under the same assumption equation \Go{en-eq-764-21}{(21)} would give
\[f(u, x, y)=(-x)^{y}\cdot\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)} \tag{23.}\]
and we would necessarily have
\[(-x)^{y}\cdot\frac{Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)}=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}.\]
\NFolio{WE86}{198}\[\frac{Fc\left(\frac{u}{x}+y\right)\cdot Fc\left(1-\frac{u}{x}-y\right)}{Fc\left(1-\frac{u}{x}\right)\cdot Fc\left(\frac{u}{x}\right)}=(-1)^{y}\]
an obviously false result, as we see from the mere fact that for \(u=x\) the expression on the left takes the form \(\frac{1}{0}\) whenever \(y\) is not an integer.

Since equations \Go{en-eq-764-20}{(20)}, \Go{en-eq-764-21}{(21)} follow rigorously from equations \Go{en-eq-753-1}{(1)}, \Go{en-eq-753-2}{(2)}, \Go{en-eq-753-3}{(3)}, and the latter are in fact satisfied if we take for \(f(u, x, y)\) any one of the functions given by formula \Go{en-eq-760-9}{(9)}, the contradiction that has come to light can have its source only in the assumption that \(f(1, x, y)\) approaches the limit \(1\) unconditionally as the absolute value of \(x\) becomes infinitely small. This assumption is therefore inadmissible.

But we can also show this directly as follows.

If in formula \Go{en-eq-760-9}{(9)} we take \(w\) to be a positive real quantity, substitute \(wx\) for \(u\), and apply relation \Go{en-eq-753-2}{(2)}, we get
\[\EqKey{en-eq-767-24}f\left(1, \frac{1}{w}, y\right)=1^{y}\cdot\frac{Fc(w)}{w^{y}\cdot Fc(w+y)}\cdot\frac{\varphi(w+y)}{\varphi(w)}. \tag{24.}\]
But if we substitute \(-x\) for \(x\) and then \(wx\) for \(u\), we find
\[f\left(1, -\frac{1}{w}, y\right)=(-1)^{y}\cdot\frac{Fc(-w)}{w^{y}\cdot Fc(-w+y)}\cdot\frac{\varphi(-w+y)}{\varphi(-w)}.\]
Now by formula \Go{en-eq-760-10}{(10)} we have
\[Fc(u)\cdot Fc(-u)=-u\cdot u\prod_{\alpha=1}^{\alpha=+\infty}\left(1-\frac{u^{2}}{\alpha^{2}}\right)=-u\frac{\sin(u\pi)}{\pi}\]
or, since \(Fc(u)=u\cdot Fc(u+1)\),
\[Fc(-u)=-\frac{\sin(u\pi)}{\pi Fc(1+u)} \tag{25.}\]
hence
\[f\left(1, -\frac{1}{w}, y\right)=(-1)^{y}\cdot\frac{Fc(1+w-y)}{w^{y}Fc(1+w)}\cdot\frac{\sin(w\pi)}{\sin(w-y)\pi}\cdot\frac{\varphi(-w+y)}{\varphi(-w)} \tag{26.}\]
\NFolio{WE86}{199}or, if we put
\[(-1)^{u}\frac{\sin(u\pi)}{\varphi(-u)}=\psi(u)\]
so that \(\psi(u)\), just like \(\varphi(u)\), has the property that
\[\psi(u+1)=\psi(u),\]
\[\EqKey{en-eq-767-27}f\left(1, -\frac{1}{w}, y\right)=1^{y}\cdot\frac{Fc(1+w-y)}{w^{y}Fc(1+w)}\cdot\frac{\psi(w)}{\psi(w-y)}. \tag{27.}\]

Further, we have
\[Fc(u)=u(u+1)(u+2)\ldots(u+n-1)\cdot Fc(u+n) \tag{28.}\]
\[Fc(1)=1\cdot 2\cdot 3\ldots(n-1)\cdot Fc(n)\]
if \(n\) denotes a \Sp{positive integer}. By \Go{en-eq-760-10}{(10)}, \(Fc(1)=1\), hence
\[\frac{Fc(n)}{n^{u}Fc(u+n)}\cdot Fc(u)=n^{-u}\cdot\frac{u(u+1)\ldots(u+n-1)}{1\cdot 2\ldots(n-1)}\]
from which, taking \Go{en-eq-763-15}{(15)} into account, we find
\[\EqKey{en-eq-768-29}\operatorname*{Lim.}_{n=\infty}\left\{\frac{Fc(n)}{n^{u}Fc(n+u)}\right\}=1 \tag{29.}\]

Now let \(n\) be the greatest integer that does not exceed \(w\), and let \(w=n+w'\). Then we have
\[\frac{Fc(w)}{w^{u}Fc(w+u)}=\left(\frac{Fc(n)}{n^{u+w'}Fc(n+w'+u)}:\frac{Fc(n)}{n^{w'}Fc(w'+n)}\right)\cdot\left(\frac{w'+n}{n}\right)^{-u}\]
and hence by \Go{en-eq-768-29}{(29)}
\[\EqKey{en-eq-769-30}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{Fc(w)}{w^{u}Fc(w+u)}\right\}=1. \tag{30.}\]
\NFolio{WE86}{200}Likewise, since
\[\frac{Fc(1+w-u)}{w^{u}Fc(1+w)}=\left(1:\frac{Fc(1+w)}{(1+w)^{-u}\cdot Fc(1+w-u)}\right)\cdot\left(\frac{1+w}{w}\right)^{u} \text{ holds}\]
we have
\[\EqKey{en-eq-769-31}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{Fc(1+w-u)}{w^{u}Fc(1+w)}\right\}=1 \tag{31.}\]
and consequently, by \Go{en-eq-767-24}{(24)}, \Go{en-eq-769-30}{(30)} and \Go{en-eq-767-27}{(27)}, \Go{en-eq-769-31}{(31)},
\[\left\{\begin{aligned} \operatorname*{Lim.}_{w=+\infty} f\left(1, \frac{1}{w}, y\right)&=1^{y}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{\varphi(w+y)}{\varphi(w)}\right\}, \\ \operatorname*{Lim.}_{w=+\infty} f\left(1, -\frac{1}{w}, y\right)&=1^{y}\operatorname*{Lim.}_{w=+\infty}\left\{\frac{\psi(w)}{\psi(w-y)}\right\}, \end{aligned}\right. \tag{32.}\]

But \(\frac{\varphi(w+y)}{\varphi(w)}\) and \(\frac{\psi(w)}{\psi(w-y)}\) are both \Sp{periodic} functions of \(w\) and as such cannot approach a definite limit as \(w\) increases without bound unless they happen to reduce to \Sp{constants}. If this is to happen for every value of \(y\), then \(\varphi(u)\) and \(\psi(u)\) must themselves be independent of \(u\). But since
\[\psi(u)=(-1)^{u}\frac{\mathit{sin}(u\pi)}{\varphi(-u)}\]
this is impossible for both at once. Consequently, in no case can the functions
\[f(1, +x, y) \text{ and } f(1, -x, y)\]
\Sp{both} approach a definite limit as \(x\) becomes infinitely small.

\Head{\SecKey{B7-s3}3.}
We see at the same time from what precedes that we can supply the condition still needed to complete the definition of \(f(u, x, y)\) by stipulating that \(f(1, x, y)\) is to approach the limit \(1^{y}\) as \(x\) becomes infinitely small, either through \Sp{positive} or through \Sp{negative} values. \Sp{One} of these assumptions is necessary if we are to maintain the analogy between factorials and powers as far as possible.

\NFolio{WE86}{201}On the \Sp{first} assumption \(\varphi(u)\) must reduce to a constant, and if, with \Sp{Crelle}, we denote the function that \(f(u, x, y)\) then becomes by \((u, +x)^{y}\), we have
\[\EqKey{en-eq-773-33}(u, +x)^{y}=x^{y}\cdot\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}. \tag{33.}\]

Thus \((u, +x)^{y}\) denotes a function of \(u\), \(x\), \(y\) that satisfies the equations
\[\EqKey{en-eq-774-34}\begin{aligned} (u, +x)^{y+k}&=(u, +x)^{y}(u+yx, +x)^{k} \\ (ku, +kx)^{y}&=k^{y}(u, +x)^{y} \\ (u, +x)^{1}&=u \end{aligned} \tag{34.}\]
and at the same time has the property that \((1, +x)^{y}\) approaches the limit \(1^{y}\) as \(x\) decreases indefinitely, always remaining positive.

On the \Sp{second} assumption \(\psi(u)=(-1)^{u}\frac{\sin(u\pi)}{\varphi(-u)}\) must be a constant. We then have
\[f(u, -x, y)=(-x)^{y}\cdot\frac{Fc\left(-\frac{u}{x}\right)}{Fc\left(-\frac{u}{x}+y\right)}\cdot\frac{\varphi\left(-\frac{u}{x}+y\right)}{\varphi\left(-\frac{u}{x}\right)}=x^{y}\cdot\frac{Fc\left(1+\frac{u}{x}-y\right)}{Fc\left(1+\frac{u}{x}\right)}.\]
I will denote this particular expression for \(f(u, -x, y)\) by
\[(u, -x)^{y}.\]
In the expressions \((u, +x)^{y}\), \((u, -x)^{y}\) we must take \Sp{good} care not to regard the symbols \((+)\) and \((-)\) before \(x\) as \Sp{signs} belonging to \(x\). Thus \((u, -x)^{y}\) by no means denotes the function that \((u, +x)^{y}\) becomes when we change \(x\) into \(-x\). We would have to denote that function by
\[(u, +(-x))^{y}.\]
The \((+)\) or \((-)\) before \(x\) is intended, quite in the spirit of the originator of this notation, merely to indicate that \(x\) is to be combined in a certain way with \(u\). In \NFolio{WE86}{202}the simplest case, where \(y\) is a positive integer and
\[(u, +x)^{y}=u(u+x)(u+2x)\ldots(u+(y-1)x)\]
and
\[(u, -x)^{y}=u(u-x)(u-2x)\ldots(u-(y-1)x)\]
the two are indeed combined by \Sp{addition} in the first expression and by \Sp{subtraction} in the other.

Thus
\[\EqKey{en-eq-776-35}(u, -x)^{y}=x^{y}\cdot\frac{Fc\left(1+\frac{u}{x}-y\right)}{Fc\left(1+\frac{u}{x}\right)} \tag{35.}\]
and for \((u, -x)^{y}\) we have the fundamental equations
\[\EqKey{en-eq-776-36}\begin{aligned} (u, -x)^{y+k}&=(u, -x)^{y}(u-yx, -x)^{k}, \\ (ku, -kx)^{y}&=k^{y}(u, -x)^{y}, \\ (u, -x)^{1}&=u, \end{aligned} \tag{36.}\]
to which we must add the stipulation that \((1, -x)^{y}\) approaches the limit \(1^{y}\) as \(x\) decreases indefinitely, always remaining positive.

We have now defined \Sp{two} kinds of factorials quite precisely, since for each we have found an analytic expression that remains valid for all values of \(u\), \(x\), \(y\). It seems advisable to retain \Sp{both} forms
\[(u, +x)^{y} \text{ and } (u, -x)^{y}\]
giving preference to the \Sp{first} when the difference \(x\) is \Sp{positive}, but the \Sp{other} in the opposite case. Incidentally, as we see from \Go{en-eq-773-33}{(33)}, \Go{en-eq-776-35}{(35)}, they are very simply related, for
\[(u, -x)^{y}=(u-(y-1)x, +x)^{y} \tag{37.}\]
and
\[(u, +x)^{y}=(u+(y-1)x, -x)^{y} \tag{38.}\]
\NFolio{WE86}{203}We have further
\[\begin{aligned} (u, +(-x))^{y}&=(-x)^{y}\cdot\frac{Fc\left(-\frac{u}{x}\right)}{Fc\left(-\frac{u}{x}+y\right)} \\ &=(-x)^{y}\cdot\frac{Fc\left(1+\frac{u}{x}-y\right)}{Fc\left(1+\frac{u}{x}\right)}\cdot\frac{\sin\left(\frac{u}{x}\right)\pi}{\sin\left(\frac{u}{x}-y\right)\pi}, \end{aligned}\]
and hence
\[(u, +(-x))^{y}=(-1)^{y}\cdot\frac{\sin\left(\frac{u}{x}\right)\pi}{\sin\left(\frac{u}{x}-y\right)\pi}\cdot(u, -x)^{y} \tag{39.}\]
from which we see that \((u, +(-x))^{y}\) has the same meaning as \((u, -x)^{y}\) only when \(y\) is an \Sp{integer}.

\Sp{Note.} If we work out the formula given in the introduction, which \Sp{Bessel} and \Sp{Ohm} proposed for the function they denote by \(u^{y|x}\), we get
\[\begin{aligned} u^{y|x}&=(u, +x)^{y}, \\ u^{y|-x}&=(u, -x)^{y}, \end{aligned}\]
provided \(x\) is \Sp{positive} in both cases. Thus, as we have already remarked, \(u^{y|x}\) cannot be represented for all values of \(x\) by a single analytic expression --- quite apart from the fact that \(u^{y|x}\) is defined only for \Sp{real} values of \(x\). Further, it is true that by giving different definitions for positive and negative values of \(x\) we ensure that for positive values of \(u\) the equation
\[\operatorname*{Lim.}_{x=0} u^{y|x}=u^{y}\]
holds both when \(x\) is \Sp{positive} and when \(x\) is \Sp{negative}. But this equation no longer holds for negative values of \(u\), and so it does not hold in general.

\NFolio{WE86}{204}\Head{\SecKey{B7-s4}4.}
Our discussion so far has indeed led to an unambiguous definition of
\[(u, +x)^{y} \text{ and } (u, -x)^{y},\]
but it has taken \Sp{four} conditions to define each of these functions. This is \Sp{more} than we need, as one could easily show from the calculations already made.

I will therefore now show how, starting from a \Sp{perfectly general} definition of
\[(u, +x)^{y} \text{ and } (u, -x)^{y}\]
that lays down only \Sp{two} conditions for each of these functions, we can proceed quite systematically to the expressions for them given by formulas \Go{en-eq-773-33}{(33)}, \Go{en-eq-776-35}{(35)}, and at the same time find the fundamental equations \Go{en-eq-774-34}{(34)}, \Go{en-eq-776-36}{(36)}.

Just as the general notion of a \Sp{power} grew out of that of a \Sp{product of equal factors}, so the theory of factorials takes as its starting point a \Sp{product of factors in arithmetic progression}. Now when \(y\) is a \Sp{positive integer} we have agreed to denote the product
\[u(u+x)(u+2x)\ldots(u+(y-1)x)\]
by \((u, +x)^{y}\). Even without inquiring further into the properties of such a product we find, since
\[(u+x, +x)^{y}=\frac{u+yx}{u}\cdot(u, +x)^{y},\]
the difference equation
\[\frac{\Delta(u, +x)^{y}}{(u, +x)^{y}}=\frac{y\Delta u}{u} \tag{40.}\]
if the symbol \(\Delta\) refers to \(u\) and we take \(\Delta u=x\). \NFolio{WE86}{205}Now just as the \Sp{differential equation}
\[\frac{df(u)}{f(u)}=\frac{y\,du}{u}\]
leads to the power \(u^{y}\) with an arbitrary exponent, so we may set ourselves the problem of finding a function of \(u\) that will satisfy the \Sp{difference equation}
\[\EqKey{en-eq-782-41}\frac{\Delta f(u)}{f(u)}=\frac{y\Delta u}{u} \tag{41.}\]
for an arbitrary value of \(y\).

If we put \(\Delta u=x\), the last equation gives
\[\begin{aligned} f(u+x)-f(u)&=\frac{yx}{u}f(u), \\ f(u+x)&=\frac{u+yx}{u}f(u), \\ f(u)&=\frac{u}{u+yx}f(u+x); \end{aligned}\]
and hence, if \(n\) is a \Sp{positive integer},
\[f(u)=\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{(u+yx)(u+yx+x)\ldots(u+(y+n-1)x)}\cdot f(u+nx)\]
or
\[\EqKey{en-eq-783-42}f(u)=\frac{(u, +x)^{n}}{(u+yx, +x)^{n}}\cdot f(u+nx). \tag{42.}\]
When \(y\) is an \Sp{integer}, we may, as we have seen, put \(f(u)=(u, +x)^{y}\). We then have
\[(u+nx, +x)^{y}=(u+nx)^{y}\cdot \left(1+\frac{x}{u+nx}\right)\left(1+\frac{2x}{u+nx}\right)\ldots\left(1+\frac{(y-1)x}{u+nx}\right)\]
and so
\[\operatorname*{Lim.}_{n=\infty}\frac{(u+nx, +x)^{y}}{(u+nx)^{y}}=1.\]
\NFolio{WE86}{206}This suggests putting \(n=\infty\) in equation \Go{en-eq-783-42}{(42)} and writing it as follows:
\[\EqKey{en-eq-783-43}f(u)=\operatorname*{Lim.}_{n=\infty}\left\{(u+nx)^{y}\cdot\frac{(u, +x)^{n}}{(u+yx, +x)^{n}}\right\}\cdot\operatorname*{Lim.}_{n=\infty}\frac{f(u+nx)}{(u+nx)^{y}}. \tag{43.}\]
We must therefore first of all examine more closely what becomes of the expression
\[(u+nx)^{y}\cdot\frac{(u, +x)^{n}}{(u+yx, +x)^{n}}\]
as the positive integer \(n\) increases indefinitely.

To this end I will first insert here a few general theorems on the \Sp{convergence of infinite products}. These, it is true, are for the most part known, as are the related theorems on the convergence of a certain class of infinite series. But if I go into them at some length all the same, I think I may count on being excused, partly because the proofs are quite elementary and may have some novelty of their own, but chiefly because throughout I will extend the inquiry from \Sp{real} values of the quantities that occur to \Sp{complex} (imaginary) values as well.

\Head{\SecKey{B7-s5}\HeadMark{B7-h785}{5. Some Theorems on the Convergence and Divergence of Infinite Products}5.\NL Some Theorems on the Convergence and Divergence of Infinite Products.}
\LineKey{en-eq-786-I}(I.) If the terms of an infinite series
\[u_0, u_1, u_2, \ldots \infty\]
are all real, positive and less than one, and if at the same time the series has a finite sum, then as \(n\) increases indefinitely the products
\[\begin{aligned} P_n&=(1-u_0)(1-u_1)(1-u_2)\ldots(1-u_n) \\ Q_n&=(1+u_0)(1+u_1)(1+u_2)\ldots(1+u_n), \end{aligned}\]
both \Sp{converge}, each to a definite positive limit, the first steadily \Sp{decreasing}, the second steadily \Sp{increasing}.

\NFolio{WE86}{207}It is clear that \(P_n\), \(Q_n\) are always \Sp{positive} and that as \(n\) steadily increases the first quantity steadily \Sp{decreases} and the second \Sp{increases}. To prove the theorem, then, we need only show that \(P_n\) always stays above a certain positive quantity and \(Q_n\) always below a certain positive quantity.

If \(a\), \(b\), \(c\), \(d\ldots\) are real and positive, we have
\[\begin{gathered} (1+a)(1+b)=1+a+b+ab>1+a+b \\ (1+a)(1+b)(1+c)>(1+a+b)(1+c)>1+a+b+c \\ (1+a)(1+b)(1+c)(1+d)>(1+a+b+c)(1+d)>1+a+b+c+d \end{gathered}\]
etc. The same inequalities hold if \(a\), \(b\), \(c\), \(d\ldots\) are all negative but less than \(1\) in absolute value.

Further, if \(E\) is any positive proper fraction, we can take \(m\) so large that the sum
\[u_{m+1}+u_{m+2}+\cdots+u_{m+r}\]
is less than \(E\) for every value of \(r\). With this understood, put \(n=m+r\), where \(m\) and \(r\) are likewise to be positive integers. Then
\[\begin{aligned} \frac{P_{m+r}}{P_m}&=(1-u_{m+1})(1-u_{m+2})\ldots(1-u_{m+r}) \\ &>1-u_{m+1}-u_{m+2}-\cdots-u_{m+r}>1-E, \end{aligned}\]
and so
\[P_n>P_m(1-E), \text{ if } n>m\]
as we had to show.

Further,
\[\frac{1}{Q_n}=\left(1-\frac{u_0}{1+u_0}\right)\left(1-\frac{u_1}{1+u_1}\right)\ldots\left(1-\frac{u_n}{1+u_n}\right)\]
and since, for \(n>m\), \(E\) is also greater than
\[\frac{u_{m+1}}{1+u_{m+1}}+\cdots+\frac{u_n}{1+u_n},\]
\NFolio{WE86}{208}we have
\[\begin{aligned} \frac{1}{Q_n} &> \left(1-\frac{u_0}{1+u_0}\right)\ldots\left(1-\frac{u_m}{1+u_m}\right)(1-E) \\ \frac{1}{Q_n} &> \frac{1}{Q_m}(1-E), \\ Q_n &< \frac{Q_m}{1-E},\text{ if }n>m. \end{aligned}\]

\LineKey{en-eq-791-II}(II.) If, on the other hand, the series
\[u_0, u_1, u_2, \ldots\]
has no finite sum, then as \(n\) increases indefinitely, \(P_n\), always remaining positive and steadily decreasing, will approach the limit zero, while \(Q_n\) increases beyond all bounds.

For
\[Q_n>1+u_0+u_1+\cdots+u_n\]
and the sum \(u_0+u_1+\cdots+u_n\) increases with \(n\) beyond all bounds. Further,
\[\frac{1}{P_n}=\left(1+\frac{u_0}{1-u_0}\right)\left(1+\frac{u_1}{1-u_1}\right)\ldots\left(1+\frac{u_n}{1-u_n}\right)\]
and the series \(\frac{u_0}{1-u_0}\), \(\frac{u_1}{1-u_1}\), etc. likewise has no finite sum. Thus \(\frac{1}{P_n}\) increases indefinitely along with \(n\), and indeed beyond all bounds. It follows that \(P_n\) must steadily decrease and approach the limit zero.

\Sp{Corollary.} If we put
\[P_n=\left(1-\frac{1}{2}\right)\left(1-\frac{1}{3}\right)\ldots\left(1-\frac{1}{n}\right)\]
we have
\[P_n=\frac{1\cdot 2\ldots(n-1)}{2\cdot 3\ldots n}=\frac{1}{n}\]
\NFolio{WE86}{209}and so \(P_n=0\) for \(n=\infty\). It follows that the infinite series
\[\frac{1}{2}, \frac{1}{3}, \frac{1}{4}, \ldots \frac{1}{n}, \ldots\]
can have no finite sum. If, on the other hand, we put
\[P_n=\left(1-\frac{1}{2^2}\right)\left(1-\frac{1}{3^2}\right)\ldots\left(1-\frac{1}{n^2}\right)\]
we have
\[\begin{aligned} P_n&=\frac{1\cdot 3}{2\cdot 2}\cdot\frac{2\cdot 4}{3\cdot 3}\cdots\frac{(n-1)(n+1)}{n\cdot n} \\ &=\frac{1\cdot 2\ldots(n-1)}{2\cdot 3\ldots n}\cdot\frac{3\cdot 4\ldots(n+1)}{2\cdot 3\ldots n}=\frac{n+1}{2n}, \end{aligned}\]
and so \(P_n=\frac{1}{2}\) for \(n=\infty\). Hence the infinite series
\[\frac{1}{4}, \frac{1}{9}, \ldots \frac{1}{n^2}, \ldots\]
will have a finite sum.

(III.) If the terms of the series
\[u_0, u_1, u_2, \ldots\]
are all \Sp{real} and from some term on always have the same sign and remain less than one, then as \(n\) increases indefinitely the product
\[P_n=(1+u_0)(1+u_1)\ldots(1+u_n)\]
will converge to a definite finite limit (different from zero if none of the quantities \(u_0\), \(u_1\), \(\ldots=-1\)), provided the series \(u_0\), \(u_1\), \(\ldots\) has a finite sum.

If, however, the series has no finite sum, we will have
\[P_n=\infty\text{ or }P_n=0\text{ for }n=\infty\]
according as the quantities \(u_0\), \(u_1\), \(\ldots\) are, from some term on, always \Sp{positive} or always \Sp{negative}.

\NFolio{WE86}{210}All this follows at once from the two preceding theorems.

\LineKey{en-eq-797-IV}(IV.) Even when the terms of the infinite series
\[u_0, u_1, u_2, \ldots \infty\]
have \Sp{complex} (imaginary) values and the series has a finite sum \Sp{independent of the order of its terms}, the product
\[P_n=(1+u_0)(1+u_1)\ldots(1+u_n)\]
approaches, as \(n\) increases indefinitely, a definite limit different from zero, unless one of the quantities \(u_0\), \(u_1\), \(\ldots=-1\).

Put \(u_n=v_n+iw_n\) and
\[\begin{gathered} (1+u_0)(1+u_1)\ldots(1+u_n)=p_n+iq_n, \\ \sqrt{p_n^2+q_n^2}=s_n, \end{gathered}\]
taking the positive square root. Then
\[s_n=\sqrt{(1+v_0)^2+w_0^2}\cdot \sqrt{(1+v_1)^2+w_1^2}\ldots\sqrt{(1+v_n)^2+w_n^2}.\]
Now take \(m\) so large that the sum of the absolute values of \(v_n\) and \(w_n\) is less than \(1\) for every value of \(n\) that is \(\geqq m\). We can then put
\[\sqrt{(1+v_n)^2+w_n^2}=1+v_n+\varepsilon_n w_n\]
where \(\varepsilon_n\) has the same sign as \(w_n\) but is less than one in absolute value. If we now denote the absolute value of \(v_n\) by \(v_n'\), then for \(n>m\) the ratio \(\frac{s_n}{s_m}\) lies between the bounds
\[\begin{aligned} &(1-v_{m+1}'-\varepsilon_{m+1}w_{m+1})(1-v_{m+2}'-\varepsilon_{m+2}w_{m+2})\ldots(1-v_n'-\varepsilon_n w_n)\text{ and} \\ &(1+v_{m+1}'+\varepsilon_{m+1}w_{m+1})(1+v_{m+2}'+\varepsilon_{m+2}w_{m+2})\ldots(1+v_n'+\varepsilon_n w_n) \end{aligned}.\]
But by theorem \Go{en-eq-786-I}{(I.)} both products approach definite positive limits as \(n\) increases indefinitely. Hence the value of \NFolio{WE86}{211}\(\frac{s_n}{s_m}\), and so too the value of \(s_n\) or \(\sqrt{p_n^2+q_n^2}\), always stays between two finite bounds, however large \(n\) may become. Thus for each of the quantities \(p_n\), \(q_n\) there must also be a bound that its absolute value cannot exceed.

Now we have
\[\begin{aligned} p_{n+1}+iq_{n+1}&=(1+v_{n+1}+iw_{n+1})(p_n+iq_n)\text{ and} \\ p_{n+1}-p_n&=v_{n+1}p_n-w_{n+1}q_n, \\ q_{n+1}-q_n&=v_{n+1}q_n+w_{n+1}p_n; \end{aligned}\]
hence, putting \(m\), \(m+1\), \(\ldots\) \(m+r-1\) in turn for \(n\), we find
\[\begin{aligned} p_{m+r}-p_m=&+v_{m+1}p_m+v_{m+2}p_{m+1}+\cdots+v_{m+r}p_{m+r-1} \\ &-w_{m+1}q_m-w_{m+2}q_{m+1}-\cdots-w_{m+r}q_{m+r-1} \\ q_{m+r}-q_m=&+v_{m+1}q_m+v_{m+2}q_{m+1}+\cdots+v_{m+r}q_{m+r-1} \\ &+w_{m+1}p_m+w_{m+2}p_{m+1}+\cdots+w_{m+r}p_{m+r-1} \end{aligned}.\]
But each of the series
\[\begin{gathered} v_0, v_1, v_2, \ldots \\ w_0, w_1, w_2, \ldots \end{gathered}\]
has a finite sum independent of the order of its terms, and since the absolute values of \(p_n\), \(q_n\) never exceed certain bounds, however large \(n\) may become, the series
\[\begin{gathered} p_0v_0, p_1v_1, \ldots; p_0w_0, p_1w_1, \ldots \\ q_0v_0, q_1v_1, \ldots; q_0w_0, q_1w_1, \ldots \end{gathered}\]
must likewise have finite sums. Consequently we can take \(m\) so large that for every value of \(r\) the expressions on the right of the above equations, and hence also \(p_{m+r}-p_m\) and \(q_{m+r}-q_m\), are less in absolute value than any given quantity. And this proves that as \(n\) increases indefinitely, \(p_n\), \(q_n\) both remain finite and each converges to a definite limit. Further, it is clear that these limits cannot both be zero, for otherwise \(s_n=\sqrt{p_n^2+q_n^2}\) \NFolio{WE86}{212}too would be \(=0\) for \(n=\infty\), and as we saw just now this is not the case unless one of the quantities \(u_0\), \(u_1\), \(\ldots=-1\). We may leave this case entirely out of account, for then \(P_n\) would be zero for every value of \(n\) from a certain value on.

\SecKey{B7-i800}\LineKey{en-eq-800-V}(V.) One quite often meets with an infinite series whose terms
\[u_0, u_1, u_2, \ldots u_n, \ldots\]
follow such a law that the ratio \(\frac{u_n}{u_{n-1}}\) can be expanded in a series (finite or infinite) of the form
\[1+\frac{a_1}{n}+\frac{a_2}{n^2}+\frac{a_3}{n^3}+\cdots\]
where \(a_1\), \(a_2\), \(a_3\), \(\ldots\) are independent of \(n\) but may otherwise have arbitrary complex values, in the sense that
\[\left.\begin{aligned} &\operatorname{Lim.}n\left(\frac{u_n}{u_{n-1}}-1\right)=a_1 \\ &\operatorname{Lim.}n^2\left(\frac{u_n}{u_{n-1}}-1-\frac{a_1}{n}\right)=a_2 \\ &\operatorname{Lim.}n^3\left(\frac{u_n}{u_{n-1}}-1-\frac{a_1}{n}-\frac{a_2}{n^2}\right)=a_3 \end{aligned}\right\}\text{ for }n=\infty\]
etc.

Suppose in this case that \(a_\mu\) is the first of the quantities \(a_1\), \(a_2\), \(\ldots\) that does not vanish, so that
\[\operatorname*{Lim.}_{n=\infty}n^\mu\left(\frac{u_n}{u_{n-1}}-1\right)=a_\mu,\]
and suppose \Sp{first} that \(\mu>1\). Then as \(n\) increases indefinitely, \(u_n\) will converge to a definite finite limit different from zero. Further, if we denote this limit by \(u\), we can write
\[u_n=u+\frac{v_n}{n^{\mu-1}}\]
\NFolio{WE86}{213}where \(v_n\) is a quantity that remains finite however large \(n\) may become.

If we put
\[\frac{u_n}{u_{n-1}}=1+\frac{k_n}{n^\mu}\]
we get
\[u_n=u_0\left(1+\frac{k_1}{1^\mu}\right)\left(1+\frac{k_2}{2^\mu}\right)\ldots\left(1+\frac{k_n}{n^\mu}\right).\]
But \(\operatorname*{Lim.}\limits_{n=\infty}k_n=a_\mu\), so that \(k_n\) remains finite however large \(n\) may become. It follows that the series
\[\frac{k_1}{1^\mu}, \frac{k_2}{2^\mu}, \ldots, \frac{k_n}{n^\mu}, \ldots \infty\]
has a finite sum independent of the order of its terms, since this is true of the series
\[1, \frac{1}{2^\mu}, \frac{1}{3^\mu}, \ldots, \frac{1}{n^\mu}, \ldots\]
as we have already shown for \(\mu=2\) in the corollary to \Go{en-eq-791-II}{(No. II.)}, and as is therefore also certain for \(\mu>2\). But by \Go{en-eq-797-IV}{(No. IV.)} this proves that \(u_n\) takes a definite finite value different from zero for \(n=\infty\).

In this proof we have, to be sure, assumed that none of the quantities \(u_0\), \(u_1\), \(\ldots\) is zero. But the theorem still holds if all the quantities in the series meet this condition from some \(u_m\) on. For if we put \(n=m+r\), we have
\[\frac{u_{m+r}}{u_{m+r-1}}=1+\frac{a_\mu}{(r+m)^\mu}+\frac{a_{\mu+1}}{(r+m)^{\mu+1}}+\cdots\]
and hence, as soon as \(r>m\),
\[\frac{u_{m+r}}{u_{m+r-1}}=1+\frac{a_\mu}{r^\mu}+\frac{a_{\mu+1}'}{r^{\mu+1}}+\cdots\]
where \(a_\mu\), \(a_{\mu+1}'\), \(\ldots\) are independent of \(r\). Thus \(u_{m+r}\) takes a finite value different from zero for \(r=\infty\).

\NFolio{WE86}{214}Now if
\[\operatorname*{Lim.}_{n=\infty}u_n=u\]
put \(u_n=v_n+iw_n\), \(k_n=g_n+ih_n\). We then have
\[u_n-u_{n-1}=\frac{g_n+ih_n}{n^\mu}(v_{n-1}+iw_{n-1})\]
and hence, if we put \(g_nv_{n-1}-h_nw_{n-1}=p_n\), \(g_nw_{n-1}+h_nv_{n-1}=q_n\),
\[u_n-u_{n+1}=-\frac{p_{n+1}+iq_{n+1}}{(n+1)^\mu}.\]
Now substitute \(n+1\), \(n+2\), \(\ldots\) \(n+r-1\) in turn for \(n\), where \(r\) is any positive integer, and add the resulting equations to the last one. This gives
\[u_n-u_{n+r}=-\frac{p_{n+1}+iq_{n+1}}{(n+1)^\mu}-\cdots-\frac{p_{n+r}+iq_{n+r}}{(n+r)^\mu}\]
or again, if
\[\sigma_{n,r}=\frac{1}{(n+1)^\mu}+\cdots+\frac{1}{(n+r)^\mu}\]
and \(P_{n,r}\) denotes a mean value between the greatest and the least of the quantities \(p_{n+1}\), \(\ldots\) \(p_{n+r}\), and likewise \(Q_{n,r}\) a mean value between the greatest and the least of the quantities \(q_{n+1}\), \(\ldots\) \(q_{n+r}\),
\[u_n-u_{n+r}=-(P_{n,r}+iQ_{n,r})\cdot \sigma_{n,r}.\]
Now let \(r\) increase indefinitely while \(n\) remains constant. Then \(u_{n+r}\) approaches the limit \(u\). Likewise \(\sigma_{n,r}\) approaches a limit which we may denote by \(\sigma_n\), and so \(P_{n,r}\), \(Q_{n,r}\) too must converge to definite limits, say \(P_n\), \(Q_n\). Hence
\[u_n=u-\sigma_n(P_n+iQ_n)\]
and it is clear that \(P_n\), \(Q_n\) remain finite however large \(n\) may become. For this is true of \(g_n\), \(h_n\), \(v_n\), \(w_n\), and hence of \(p_n\), \(q_n\), and \NFolio{WE86}{215}there must therefore be bounds that \(P_{n,r}\) and \(Q_{n,r}\), and consequently \(P_n\), \(Q_n\) too, cannot exceed in absolute value. Further,
\[\begin{aligned} \sigma_n&=\frac{1}{(n+1)^\mu}+\frac{1}{(n+2)^\mu}+\frac{1}{(n+3)^\mu}+\cdots\infty \\ &=\frac{1}{(n+1)^2}\cdot\frac{1}{(n+1)^{\mu-2}}+\frac{1}{(n+2)^2(n+2)^{\mu-2}}+\cdots\infty, \\ &\leqq\left(\frac{1}{(n+1)^2}+\frac{1}{(n+2)^2}+\cdots\right)\cdot\frac{1}{(n+1)^{\mu-2}} \\ &<\left(\frac{1}{n(n+1)}+\frac{1}{(n+1)(n+2)}+\cdots\right)\cdot\frac{1}{n^{\mu-2}}, \\ \text{hence }\quad\sigma_n&<\left(\frac{1}{n}-\frac{1}{n+1}+\frac{1}{n+1}-\frac{1}{n+2}+\cdots\right)\cdot\frac{1}{n^{\mu-2}}, \\ \text{i.e. }\quad\sigma_n&<\frac{1}{n^{\mu-1}}. \end{aligned}\]
We can therefore put \(\sigma_n=\frac{\varepsilon_n}{n^{\mu-1}}\), where \(\varepsilon_n\) is a proper fraction, and if we denote \(\varepsilon_n(P_n+iQ_n)\) by \(-v_n\), we have
\[u_n=u+\frac{v_n}{n^{\mu-1}}\]
and \(v_n\) remains \Sp{finite} however large \(n\) may become.

\LineKey{en-eq-805-VI}(VI.) If, however, \Sp{in the second place}, \(a_1\) is different from zero, we have three cases to distinguish.

(A.) If the real part of \(a_1\) is \Sp{positive}, \(u_n\) becomes infinitely large for \(n=\infty\).

(B.) If the real part of \(a_1\) is \Sp{zero}, \(u_n\) does indeed remain finite however large \(n\) may become, but approaches no definite limit as \(n\) steadily increases.

(C.) If the real part of \(a_1\) is \Sp{negative}, we have \(u_n=0\) for \(n=\infty\).

Let \(a_1=g+hi\) and put
\[\begin{aligned} p_n&=\left(1+\frac{g}{m}\right)\left(1+\frac{g}{m+1}\right)\ldots\left(1+\frac{g}{m+n}\right), \\ q_n&=\left(1+\frac{hi}{m}\right)\left(1+\frac{hi}{m+1}\right)\ldots\left(1+\frac{hi}{m+n}\right) \end{aligned}\]
\NFolio{WE86}{216}where \(m\) is to be a positive integer greater than the absolute values of both \(g\) and \(h\). Then
\[\begin{aligned} \frac{u_n}{p_nq_n}:\frac{u_{n-1}}{p_{n-1}q_{n-1}}&=\frac{u_n}{u_{n-1}}\cdot\frac{p_{n-1}q_{n-1}}{p_nq_n} \\ &=\left(1+\frac{a_1}{n}+\frac{a_2}{n^2}+\cdots\right)\left(1+\frac{g}{n+m}\right)^{-1}\left(1+\frac{hi}{n+m}\right)^{-1} \\ &=\left(1+\frac{a_1}{n}+\cdots\right)\left(1-\frac{g}{n}+\cdots\right)\left(1-\frac{hi}{n}+\cdots\right) \\ &=1+\frac{a_2'}{n^2}+\cdots, \end{aligned}\]
where \(a_2'\) etc. are independent of \(n\). Thus by the preceding theorem \(\frac{u_n}{p_nq_n}\) converges as \(n\) steadily increases to a definite finite limit different from zero, and we may write
\[\begin{aligned} \frac{u_n}{p_nq_n}&=v+\frac{v_n}{n},\text{ hence} \\ u_n&=p_nq_n\cdot\left(v+\frac{v_n}{n}\right) \end{aligned}\]
where \(v\) is independent of \(n\) and \(v_n\) always remains finite.

If we put \(q_n=q_n'+iq_n''\), we have
\[q_n'q_n'+q_n''q_n''=\left(1+\frac{h^2}{m^2}\right)\left(1+\frac{h^2}{(m+1)^2}\right)\cdots\left(1+\frac{h^2}{(m+n)^2}\right)\]
and by \Go{en-eq-786-I}{(No. I.)} this quantity approaches a definite limit different from zero as \(n\) increases indefinitely, since the series
\[\frac{h^2}{m^2}, \frac{h^2}{(m+1)^2}, \ldots\]
has a finite sum. Thus \(q_n'\) and \(q_n''\) too remain finite throughout.

Denoting \(\frac{h}{m+n}\) by \(t_n\), we have
\[q_n'+iq_n''=(1+it_n)(q_{n-1}'+iq_{n-1}'')\]
\NFolio{WE86}{217}and so
\[\begin{aligned} q_n'-q_{n-1}'&=-t_nq_{n-1}'', \\ q_n''-q_{n-1}''&=t_nq_{n-1}'. \end{aligned}\]
If in these equations we substitute \(n\), \(n+1\), \(\ldots\), \(n+r\) in turn for \(n\) and add the resulting equations, we get
\[\begin{aligned} q_{n+r}'-q_{n-1}'&=-(t_n+t_{n+1}+\cdots+t_{n+r})q_{n,r}'' \\ q_{n+r}''-q_{n-1}''&=(t_n+t_{n+1}+\cdots+t_{n+r})q_{n,r}'; \end{aligned}\]
here \(q_{n,r}'\) is a mean value of the quantities \(q_{n-1}'\), \(q_n'\), \(\ldots\) \(q_{n+r-1}'\), and \(q_{n,r}''\) a mean value of the quantities \(q_{n-1}''\), \(q_n''\), \(\ldots\) \(q_{n+r-1}''\). Now the quantities on the left of these equations always remain finite, while the sum
\[t_n+t_{n+1}+\cdots+t_{n+r}=\frac{h}{m+n}+\frac{h}{m+n+1}+\cdots+\frac{h}{m+n+r}\]
increases beyond all bounds as \(r\) increases and \(n\) remains constant. Hence \(q_{n,r}'\), \(q_{n,r}''\) must both approach zero as \(r\) increases indefinitely with \(n\) fixed.

Now take \(n\) so large that the difference between any two successive terms of the sequence \(q_{n-1}'\), \(q_n'\), \(q_{n+1}'\), \(\ldots\) is less in absolute value than an arbitrarily chosen number \(E\), however small. This is possible since
\[q_{n+r}'-q_{n+r-1}'=-t_{n+r}q_{n+r-1}''\]
and we can make \(t_{n+r}\) as small as we please simply by taking \(n\) large enough, while \(q_{n+r-1}''\) always remains finite. Further, take \(r\) so large that the absolute value of \(q_{n,r}'\) too is less than \(E\). If now all the terms of the sequence \(q_{n-1}'\), \(q_n'\), \(\ldots\) \(q_{n+r-1}'\) have the same sign, the absolute value of \(q_{n,r}'\) is greater than the least of their absolute values. Hence the term with this least absolute value must differ from zero by less than \(E\). In the opposite case there must be two terms of different signs, one coming \Sp{immediately} after the other, and since they differ by less than \(E\), each of them must be less than \(E\) in absolute value. We see, then, that if we go on along the sequence \(q_0'\), \(q_1'\), \(\ldots\) starting from \NFolio{WE86}{218}any term whatever, we must always come to one less in absolute value than any quantity we may have given, however small. The same holds for the sequence \(q_0''\), \(q_1''\), \(\ldots\).

But the value of \(q_n'q_n'+q_n''q_n''\) approaches a definite limit \(G\) as \(n\) steadily increases. Hence, if \(E\) is again an arbitrarily small quantity, then wherever we start in the sequence \(q_0\), \(q_1\), \(\ldots\) we must always come to a later term for which the conditions
\[\begin{aligned} G-E<q_n'q_n'+q_n''q_n''&<G+E, \\ q_n''q_n''&<E \end{aligned}\]
are fulfilled. We then have
\[G-2E<q_n'q_n'<G+E\]
that is, however far from the beginning we may be, every term of the sequence \(q_0'\), \(q_1'\), \(\ldots\) must in turn be followed by a term whose absolute value comes arbitrarily close to the limit \(\sqrt{G}\). The same holds for the terms of the sequence \(q_0''\), \(q_1''\), \(\ldots\). We have thus proved that as \(n\) steadily increases, \(q_n\) approaches no definite limit, but its real part and its imaginary part both \Sp{oscillate} between two distinct finite bounds.

For the product \(p_n\) it follows at once from \Go{en-eq-791-II}{(No. II.)} and the fact that the series
\[\frac{g}{m}, \frac{g}{m+1}, \ldots \frac{g}{m+n}, \ldots\]
has no finite sum that
\[\begin{aligned} &\operatorname*{Lim.}_{n=\infty}p_n=\infty,\text{ if }g\text{ is positive and} \\ &\operatorname*{Lim.}_{n=\infty}p_n=0,\text{ if }g\text{ is negative.} \end{aligned}\]

From the formula
\[u_n=\left(v+\frac{v_n}{n}\right)p_nq_n\]
we can now read off the following:

\NFolio{WE86}{219}1. If \(g\) is \Sp{positive}, the absolute value of \(u_n\) becomes infinitely large for \(n=\infty\).

2. If \(g\) is \Sp{negative}, the same absolute value becomes infinitely small for \(n=\infty\).

3. If \(g=\) \Sp{zero}, this absolute value does approach a definite limit as \(n\) steadily increases, but since we then have
\[u_n=vq_n+\frac{v_nq_n}{n}\text{ and }\operatorname*{Lim.}_{n=\infty}\frac{v_nq_n}{n}=0,\]
\(u_n\) itself converges to no definite value but \Sp{oscillates}.

\Sp{Note.} If we assume the theory of \Sp{powers} with arbitrary exponents, as I have purposely avoided doing here, we can prove the preceding theorem much more briefly. For
\[\begin{aligned} \frac{u_n}{n^{g+hi}}:\frac{u_{n-1}}{(n-1)^{g+hi}}=\frac{u_n}{u_{n-1}}\cdot\left(1-\frac{1}{n}\right)^{g+hi}&=\left(1+\frac{g+hi}{n}+\cdots\right)\left(1-\frac{g+hi}{n}+\cdots\right) \\ &=\left(1+\frac{a_2'}{n^2}+\cdots\right), \end{aligned}\]
and hence as \(n\) increases indefinitely, \(\frac{u_n}{n^{g+hi}}\) approaches, by \Go{en-B7-i800}{No. 5}, a definite limit different from zero. Denoting it by \(v\), we can write
\[\frac{u_n}{n^{g+hi}}=v+\frac{v_n}{n}\]
or
\[u_n=n^g\cdot \left(v+\frac{v_n}{n}\right)[\cos(h\log n)+i\sin(h\log n)]\]
where \(v_n\) always remains finite. The theorem we had to prove follows at once from this formula.

\LineKey{en-eq-820-VII}(VII.) If again
\[\frac{u_n}{u_{n-1}}=1+\frac{g+hi}{n}+\frac{a_2}{n^2}+\cdots\]
\NFolio{WE86}{220}we know that the sum
\[\EqKey{en-eq-820-A}u_0+u_1x+u_2x^2+\cdots+u_nx^n\tag{A.}\]
\Sp{converges} to a definite finite limit as \(n\) increases indefinitely whenever the absolute value of \(x\) is \Sp{less} than \(1\), and also that it \Sp{diverges} if this absolute value is \Sp{greater} than \(1\). Both statements also hold, if \(t_n\) denotes the absolute value of \(u_n\) and \(\xi\) that of \(x\), for the sum
\[\EqKey{en-eq-820-B}t_0+t_1\xi+t_2\xi^2+\cdots+t_n\xi^n.\tag{B.}\]

But if the absolute value of \(x\) is \(1\), the following theorems hold.

1) Unless \(x=1\), the sum \Go{en-eq-820-A}{(A)} \Sp{converges} whenever \(g\) is \Sp{negative}, but the sum \Go{en-eq-820-B}{(B)} only if \(g<-1\).

2) If, however, \(x=1\), the series \Go{en-eq-820-A}{(A)} \Sp{converges} --- and \Go{en-eq-820-B}{(B)} converges along with it --- only in the case \(g<-1\). If \(g=-1\) and \(h\lessgtr 0\), it does indeed remain finite however large \(n\) may become, but approaches no definite limit. In every other case it diverges.

3) Both series \Sp{diverge} if \(g\geqq 0\), since then neither \(u_nx^n\) nor \(t_n\xi^n\) becomes infinitely small for \(n=\infty\).

Since the absolute value of \(x\) is to be unity, the sum \Go{en-eq-820-B}{(B)} is equal to
\[t_0+t_1+\cdots+t_n.\]
Further, if
\[\frac{u_n}{u_{n-1}}=1+\frac{g+hi}{n}+\frac{g'+h'i}{n^2}+\cdots\]
we have
\[\begin{aligned} \frac{t_n}{t_{n-1}}&=\sqrt{\left(1+\frac{g}{n}+\frac{g'}{n^2}+\cdots\right)^2+\left(\frac{h}{n}+\frac{h'}{n^2}+\cdots\right)^2} \\ &=1+\frac{g}{n}+\cdots \end{aligned}.\]

\NFolio{WE86}{221}Now let \(m\) be a positive integer greater than the absolute value of \(g\). Put once more
\[p_n=\left(1+\frac{g}{m}\right)\left(1+\frac{g}{m+1}\right)\cdots\left(1+\frac{g}{m+n}\right)\]
and let \(t_n\) take the place of the quantity denoted by \(u_n\) in \Go{en-eq-805-VI}{No. VI}, so that \(q_n=1\). Then by that theorem we can write
\[t_n=\left(t+\frac{t_n'}{n}\right)p_n\]
where \(t\) is independent of \(n\) and \(t_n'\) always remains finite.

Now
\[\begin{gathered} p_n-p_{n-1}=\frac{g}{m+n}\cdot p_{n-1}, \\ (m+n)\cdot p_n-(m+n-1)\cdot p_{n-1}=(g+1)\cdot p_{n-1}; \end{gathered}\]
so if in this equation we substitute \(1\), \(2\), \(\ldots\) \(n\) in turn for \(n\) and combine the resulting equations, we get
\[(m+n)p_n-mp_0=(g+1)(p_0+p_1+\cdots+p_{n-1}).\]
But we see from this equation that unless \(g+1=0\), the necessary and sufficient condition for the sum
\[p_0+p_1+\cdots+p_{n-1}\]
to converge is that \((m+n)p_n\) should approach a definite limit as \(n\) steadily increases. Now since
\[\begin{aligned} \frac{(m+n)p_n}{(m+n-1)p_{n-1}}&=\left(1+\frac{g}{n+m}\right)\left(1-\frac{1}{m+n}\right)^{-1} \\ &=\left(1+\frac{g}{n}+\cdots\right)\left(1+\frac{1}{n}+\cdots\right)=1+\frac{g+1}{n}+\cdots \end{aligned},\]
this can happen only if \(g+1\) is \Sp{negative} (the case \(g+1=0\) being excluded), and then by Art. VI \((m+n)p_n\) becomes infinitely small for \(n=\infty\).

\NFolio{WE86}{222}If \(g+1=0\), we have
\[p_n=\left(1-\frac{1}{m}\right)\left(1-\frac{1}{m+1}\right)\cdots\left(1-\frac{1}{m+n}\right)=\frac{m-1}{m+n}\]
and
\[p_0+p_1+\cdots+p_n=(m-1)\left(\frac{1}{m}+\frac{1}{m+1}+\cdots+\frac{1}{m+n}\right).\]
But this sum diverges (corollary to Art. II). Thus the necessary and sufficient condition for the sum
\[p_0+p_1+\cdots+p_n\]
to converge is that \(g<-1\).

Now
\[t_0+t_1+\cdots+t_n=t_0+t(p_1+\cdots+p_n)+(t_1'p_1)+\frac{1}{2}(t_2'p_2)+\cdots+\frac{1}{n}(t_n'p_n).\]
If therefore \(g<-1\), then \(t_0+t_1+\cdots+t_n\) too will converge, since \((t_1'p_1)+\frac{1}{2}(t_2'p_2)+\cdots+\frac{1}{n}(t_n'p_n)\) converges along with \(p_1+p_2+\cdots+p_n\).

If \(g\geqq-1\) but \(<0\), the second of these last two sums diverges, while the first still converges, since
\[\frac{p_n}{n}:\frac{p_{n-1}}{n-1}=\frac{p_n}{p_{n-1}}\cdot\frac{n-1}{n}=\left(1+\frac{g}{n}+\cdots\right)\left(1-\frac{1}{n}\right)=1+\frac{g-1}{n}+\cdots.\]
Consequently \(t_0+t_1+\cdots+t_n\) too diverges. The same holds if \(g\geqq 0\), since then \(t_n\) does not become infinitely small for \(n=\infty\). We see, then, that the series \Go{en-eq-820-B}{(B)} converges if \(g<-1\) and diverges otherwise.

For the sum \Go{en-eq-820-A}{(A)} to converge it is necessary in the first place that \(\operatorname*{Lim.}\limits_{n=\infty}t_n=0\), so that we must have \(g<0\). With this understood, put
\[\left(1+\frac{g+hi}{m}\right)\left(1+\frac{g+hi}{m+1}\right)\cdots\left(1+\frac{g+hi}{m+n}\right)=P_n.\]
\NFolio{WE86}{223}We then have
\[\begin{aligned} \frac{u_n}{P_n}:\frac{u_{n-1}}{P_{n-1}}=\frac{u_n}{u_{n-1}}\cdot\frac{P_{n-1}}{P_n}&=\left(1+\frac{g+hi}{n}+\frac{a_2}{n^2}+\cdots\right)\left(1+\frac{g+hi}{n+m}\right)^{-1} \\ &=1+\frac{a_2'}{n^2}+\cdots \end{aligned}.\]
Hence we can write (by \Go{en-eq-800-V}{No. V})
\[u_n=P_n\left(v+\frac{w_n}{n}\right)\]
where again \(v\) is independent of \(n\) and \(w_n\) always remains finite. Further, let
\[\begin{aligned} s_n&=u_1x+u_2x^2+\cdots+u_nx^n \\ S_n&=P_1x+P_2x^2+\cdots+P_nx^n \\ S_n'&=w_1P_1x+\frac{1}{2}w_2P_2x^2+\cdots+\frac{1}{n}w_nP_nx^n; \end{aligned}\]
then
\[s_n=vS_n+S_n'.\]
Now
\[\frac{P_n}{n}:\frac{P_{n-1}}{n-1}=\left(1-\frac{1}{n}\right)\left(1+\frac{g+hi}{n}+\cdots\right)=1+\frac{g-1+hi}{n}+\cdots\]
and since \(g-1<-1\), it follows from what we proved above, if \(Q_n\) denotes the absolute value of \(P_n\), that the sum
\[\frac{1}{1}Q_1+\frac{1}{2}Q_2+\cdots+\frac{1}{n}Q_n\]
converges, and hence, since \(x^nw_n\) always remains finite, so does \(S_n'\). It follows that \(s_n\) and \(S_n\) \Sp{converge}, \Sp{oscillate} or \Sp{diverge} together.

But
\[\begin{aligned} (1-x)S_n&=P_1x+(P_2-P_1)x^2+(P_3-P_2)x^3+\cdots+(P_n-P_{n-1})x^n-P_nx^{n+1} \\ &=P_1x+(g+hi)\cdot\left\{\frac{P_1}{m+2}x+\frac{P_2}{m+3}x^2+\cdots+\frac{P_{n-1}}{m+n}x^{n-1}\right\}x-P_nx^{n+1}. \end{aligned}\]
\NFolio{WE86}{224}The sum in braces converges, as one shows in just the same way as for \(S_n'\), and \(\operatorname*{Lim.}\limits_{n=\infty}P_n=0\) since we have taken \(g\) negative. Consequently \((1-x)S_n\) too will converge, and so, unless \(1-x=0\), will \(S_n\).

The sum \Go{en-eq-820-A}{(A)} therefore always converges if \(g<0\) and we do not have \(x=1\).

But if \(x=1\), we have
\[S_n+P_0=P_0+P_1+\cdots+P_n=\frac{(m+n+1)P_{n+1}-m\cdot P_0}{g+hi+1}\]
as follows at once from the formula found above for the sum \(p_0+p_1+\cdots+p_{n-1}\) on substituting \(g+hi\) for \(g\) and \(n+1\) for \(n\). Hence, unless we have both \(g=-1\) and \(h=0\), \(S_n\) will converge if \((m+n+1)P_{n+1}\) approaches a definite limit as \(n\) steadily increases. Since
\[\begin{aligned} \frac{(m+n+1)P_{n+1}}{(m+n)P_n}&=\left(1+\frac{g+hi}{n+1}+\cdots\right)\left(1+\frac{m+1}{n}\right)\left(1+\frac{m}{n}\right)^{-1} \\ &=1+\frac{g+1+hi}{n}+\cdots, \end{aligned}\]
this can happen only if \(g+1<0\), the case \(g+1=0\), \(h=0\) being excluded.

If \(g+1=0\) and \(h=0\), we have already proved above that the sum \(P_0+P_1+\cdots+P_n\) diverges.

Consequently when \(x=1\), the sum \Go{en-eq-820-A}{(A)} converges, along with the sum \Go{en-eq-820-B}{(B)}, only if \(g<-1\).

If \(g=-1\) and \(h\lessgtr 0\), the value of \((m+n+1)P_{n+1}\) does indeed always remain finite (Art. VI.), but approaches no definite limit. The same holds, then, for \(S_n\) and for the sum \Go{en-eq-820-A}{(A)}.

Finally, if \(g>-1\), and hence \(g+1>0\), the value of \((m+n+1)P_{n+1}\) becomes infinitely large for \(n=\infty\). Thus in this case \(S_n\) diverges and so does the sum \Go{en-eq-820-A}{(A)}.

This proves the theorem in all its parts.

\Sp{Note} 1. If for \(u_n\) we substitute the expression \(u_n=\frac{u}{n^{g+hi}}+\frac{v_n}{n^{g+1+hi}}\) given in the note to (Art. VI), it is easy to see that the \NFolio{WE86}{225}sum \Go{en-eq-820-A}{(A)} and the following sum \Sp{converge}, \Sp{oscillate} or \Sp{diverge} together:
\[1+x+\frac{x^2}{2^{g+hi}}+\frac{x^3}{3^{g+hi}}+\cdots+\frac{x^n}{n^{g+hi}}.\]

\Sp{Note} 2. If we give the quantities that occur in theorems \Go{en-eq-800-V}{V} to \Go{en-eq-820-VII}{VII} real values only, these theorems agree in substance with those that \Sp{Gauss} proved in his paper ``Disquisitiones generales circa seriem infinitam''\Qm{5}\Qt{5}{``General investigations on the infinite series''}
\[1+\frac{\alpha\beta}{\gamma}x+\frac{\alpha(\alpha+1)\beta(\beta+1)}{2\cdot \gamma(\gamma+1)}x^2+\cdots.\]
With the extension given here they enable us to decide whether a great many of the infinite series that occur in analysis converge or diverge. That is why I have worked them out at greater length than was strictly necessary for my immediate purpose. They could, by the way, be generalized considerably further without difficulty.

\Head{\SecKey{B7-s6}6.}
I now return to equation \Go{en-eq-783-43}{(43)} of \Go{en-B7-s4}{§ 4}. Since
\[\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx)^y}{(nx)^y}\right\}=1^y\]
and
\[\begin{aligned} \frac{(u,+x)^n}{(u+yx,+x)^n}&=\frac{u(u+x)(u+2x)\ldots(u+(n-1)x)}{(u+yx)(u+yx+x)\ldots(u+(y+n-1)x)} \\ &=\frac{\frac{u}{x}\left(1+\frac{u}{x}\right)\left(1+\frac{u}{2x}\right)\ldots\left(1+\frac{u}{(n-1)x}\right)}{\left(\frac{u+yx}{x}\right)\left(1+\frac{u+yx}{x}\right)\left(1+\frac{u+yx}{2x}\right)\ldots\left(1+\frac{u+yx}{(n-1)x}\right)} \end{aligned},\]
I put
\[n^{-u}u(1+u)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)=F(u,n)\tag{44.}\]
\NFolio{WE86}{226}and give the equation the form
\[\EqKey{en-eq-843-45}f(u)=x^y\operatorname*{Lim.}_{n=\infty}\left\{\frac{F\left(\frac{u}{x},n\right)}{F\left(\frac{u}{x}+y,n\right)}\right\}\operatorname*{Lim.}_{n=\infty}\left\{\frac{f(u+nx)}{(u+nx)^y}\right\}.\tag{45.}\]
Now
\[\begin{aligned} \frac{F(u,n)}{F(u,n-1)}&=\left(\frac{n}{n-1}\right)^{-u}\left(1+\frac{u}{n-1}\right) \\ &=\left(1-\frac{1}{n}\right)^u\left(1+\frac{u}{n-1}\right) \\ &=\left(1-\frac{u}{n}+\frac{u(u-1)}{2n^2}-\cdots\right)\left(1+\frac{u}{n}+\frac{u}{n^2}+\cdots\right) \\ &=1-\frac{u(u-1)}{2n^2}+\cdots, \end{aligned}\]
so by Art. V of \Go{en-B7-s5}{§ 5} the quantity \(F(u,n)\) converges to a definite finite limit as \(n\) increases indefinitely, whatever the value of \(u\). If we denote this limit, which is a function of \(u\), by \(Fc(u)\), we have
\[\EqKey{en-eq-843-46}Fc(u)=\operatorname*{Lim.}_{n=\infty}\left\{n^{-u}u(1+u)\left(1+\frac{u}{2}\right)\ldots\left(1+\frac{u}{n-1}\right)\right\}\tag{46.}\]
or
\[Fc(u)=u\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}.\tag{47.}\]

These formulas also show that \(Fc(u)\) vanishes only when \(u\) is zero or a negative integer.

We thus have
\[\operatorname*{Lim.}_{n=\infty}\frac{F\left(\frac{u}{x},n\right)}{F\left(\frac{u}{x}+y,n\right)}=\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\]
and so by equation \Go{en-eq-843-45}{(45)}, if there really is a function \(f(u)\) that satisfies equation \Go{en-eq-782-41}{(41)}, \(\frac{f(u+nx)}{(u+nx)^y}\) must approach a definite \NFolio{WE86}{227}finite limit as \(n\) steadily increases --- at least unless \(Fc\left(\frac{u}{x}\right)=0\).

Denote this limit, considered as a function of \(u\), by \(\psi(u)\). We must then have
\[\EqKey{en-eq-846-48}\psi(u+x)=\psi(u)\tag{48.}\]
since
\[\operatorname*{Lim.}_{n=\infty}\frac{f(u+nx)}{(u+nx)^y}=\operatorname*{Lim.}_{n=\infty}\frac{f(u+x+nx)}{(u+x+nx)^y}\]
and we find
\[\EqKey{en-eq-846-49}f(u)=x^y\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\psi(u).\tag{49.}\]

Conversely, we can now prove that every function of \(u\) given by this formula satisfies equation \Go{en-eq-782-41}{(41)}, provided only that \(\psi(u)\) has the property expressed by equation \Go{en-eq-846-48}{(48)}.\Fn{Notice that in deriving formula \Go{en-eq-846-49}{(49)} we treated the quantities \(x\), \(y\) as constants. We must therefore consider \(\psi(u)\) as a quantity depending on \(u\) and on \(x\), \(y\), which, as a function of \(u\), satisfies equation \Go{en-eq-846-48}{(48)}.} For
\[uF(u+1,n)=n^{-u-1}\frac{u(u+1)(u+2)\ldots(u+n)}{1\cdot 2\ldots(n-1)}=\frac{u+n}{n}F(u,n)\]
and this gives, for \(n=\infty\),
\[\EqKey{en-eq-847-50}Fc(u)=uFc(u+1).\tag{50.}\]
Hence
\[f(u+x)=x^y\frac{Fc\left(\frac{u}{x}+1\right)}{Fc\left(\frac{u}{x}+y+1\right)}\psi(u+x)=\frac{u+yx}{u}f(u)\]
or
\[\frac{f(u+x)-f(u)}{f(u)}=\frac{yx}{u}\]
which is equation \Go{en-eq-782-41}{(41)}.

\NFolio{WE86}{228}To make a suitable choice of the function \(\psi(u)\), we may now lay down the following requirement. Just as the function \((u,+x)^y\) satisfies the equation
\[\operatorname*{Lim.}_{n=\infty}\frac{(u+nx,+x)^y}{(u+nx)^y}=1^y\]
when \(y\) is an \Sp{integer}, so the function \(f(u)\) is to have for \Sp{every} value of \(y\) the property expressed by the equation
\[\operatorname*{Lim.}_{n=\infty}\frac{f(u+nx)}{(u+nx)^y}=1^y.\]

By what precedes we must then have \(\psi(u)=1^y\), and so we must define \(f(u)\) by the formula
\[\EqKey{en-eq-849-51}f(u)=x^y\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}.\tag{51.}\]

Now we showed (in \Go{en-B7-s2}{§ 2}), by means of the two equations
\[Fc(u)=u(u+1)\ldots(u+n-1)Fc(u+n)\tag{52.}\]
\[\EqKey{en-eq-850-53}Fc(1)=1\tag{53.}\]
which follow from \Go{en-eq-847-50}{(50)} and \Go{en-eq-843-46}{(46)}, that
\[\EqKey{en-eq-850-54}\operatorname*{Lim.}_{n=\infty}\left\{\frac{n^{-u}Fc(n)}{Fc(u+n)}\right\}=1.\tag{54.}\]
Here, as in \Go{en-eq-843-46}{(46)}, we must take
\[n^{-u}=e^{-u\log n}=1-u\log n+\frac{u^2\log^2 n}{1\cdot 2}-\cdots\]
with the proviso that of the different values of \(\log n\) we take the \Sp{real} one, so that \(Fc(u)\) is a \Sp{single-valued} function of \(u\).

\NFolio{WE86}{229}Accordingly, if we now introduce the notation \((u,+x)^y\) for the function \(f(u)\) defined by equation \Go{en-eq-849-51}{(51)}, we have
\[(u+nx,+x)^y=x^y\frac{Fc\left(\frac{u}{x}+n\right)}{Fc\left(\frac{u}{x}+y+n\right)}\]
\[\frac{(u+nx,+x)^y}{(u+nx)^y}=\frac{(nx)^y}{(u+nx)^y}\left\{\frac{n^{-\frac{u}{x}-y}Fc(n)}{Fc\left(\frac{u}{x}+y+n\right)}:\frac{n^{-\frac{u}{x}}Fc(n)}{Fc\left(\frac{u}{x}+n\right)}\right\}\]
and thus for every value of \(y\) we do indeed have
\[\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx,+x)^y}{(u+nx)^y}\right\}=1^y.\tag{55.}\]

There is one more point to notice about the function \(Fc(u)\). Equations \Go{en-eq-847-50}{(50)}, \Go{en-eq-850-53}{(53)}, \Go{en-eq-850-54}{(54)} determine it completely. For from \Go{en-eq-847-50}{(50)} and \Go{en-eq-850-53}{(53)} we have
\[Fc(u)=\frac{u(u+1)\ldots(u+n-1)}{1\cdot 2\ldots(n-1)}\frac{Fc(n+u)}{Fc(n)}\]
and this, with \Go{en-eq-850-54}{(54)}, gives formula \Go{en-eq-843-46}{(46)}.

We have thus arrived at the following results.

I. There is \Sp{one}, and \Sp{only one}, single-valued function \(Fc(u)\) that is defined for all values of the unrestricted variable \(u\), never becomes infinitely large for any finite value of \(u\), and has the properties expressed by the equations
\[\left\{\begin{aligned} &Fc(u)=uFc(u+1), \\ &Fc(1)=1, \\ &\operatorname*{Lim.}_{n=\infty}\left\{\frac{n^{-u}Fc(n)}{Fc(u+n)}\right\}=1 \end{aligned}\right..\tag{56.}\]
It is given by the formula
\[Fc(u)=u\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}.\]

\NFolio{WE86}{230}II. There is \Sp{one}, and \Sp{only one}, function of three unrestricted arguments, the base \(u\), the difference \(x\) and the exponent \(y\), denoted by \((u,+x)^y\), which satisfies the equation
\[\EqKey{en-eq-855-57}\frac{\Delta(u,+x)^y}{(u,+x)^y}=\frac{yx}{u}\tag{57.}\]
where the symbol \(\Delta\) refers to \(u\) and we are to take \(\Delta u=x\), and at the same time has the property expressed by the formula
\[\EqKey{en-eq-855-58}\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx,+x)^y}{(u+nx)^y}\right\}=1^y\tag{58.}\]
where \(n\) denotes \Sp{a positive integer}. Its general expression is
\[\EqKey{en-eq-855-59}(u,+x)^y=x^y\frac{Fc\left(\frac{u}{x}\right)}{Fc\left(\frac{u}{x}+y\right)}\tag{59.}\]
or
\[\EqKey{en-eq-855-60}(u,+x)^y=x^y\frac{u}{u+yx}\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha+1}{\alpha}\right)^y\frac{u+\alpha x}{u+(y+\alpha)x}\right\}.\tag{60.}\]

From formula \Go{en-eq-855-59}{(59)} we then find, as we showed in \Go{en-B7-s1}{§ 1}, the fundamental equations for \((u,+x)^y\)
\[(u,+x)^{y+k}=(u,+x)^y(u+yx,+x)^k\tag{61.}\]
\[(u,+x)^{y-k}=\frac{(u,+x)^y}{(u+(y-k)x,+x)^k}\tag{62.}\]
\[(ku,+kx)^y=k^y(u,+x)^y\tag{63.}\]
\[(u,+x)^1=u\tag{64.}\]
from which we can now derive a number of others, for example
\[(u,+x)^0=1\tag{65.}\]
\[\EqKey{en-eq-856-66}(u,+x)^{-y}=\frac{1}{(u-yx,+x)^y}\tag{66.}\]
\NFolio{WE86}{231}and in particular, when \(y\) is a positive integer,
\[\EqKey{en-eq-856-67}(u,+x)^y=u(u+x)(u+2x)\ldots(u+(y-1)x)\tag{67.}\]
\[(u,+x)^{-y}=\frac{1}{(u-x)(u-2x)\ldots(u-yx)}.\tag{68.}\]
Further, if \(y\), \(v\), \(w\) denote arbitrary quantities,
\[\EqKey{en-eq-856-69}(u,+x)^y=\left(\frac{x}{w}\right)^y\frac{(v,+w)^{\frac{u}{x}-\frac{v}{w}+y}}{(v,+w)^{\frac{u}{x}-\frac{v}{w}}}\tag{69.}\]
etc. (Cf. \Sp{Crelle's} ``Mémoire sur la théorie des puissances, des fonctions angulaires et des facultés analytiques''\Qm{6}\Qt{6}{``Memoir on the theory of powers, angular functions and analytic factorials''}).

I would add that formula \Go{en-eq-783-43}{(43)}, which follows from the defining equation \Go{en-eq-855-57}{(57)}, leads directly, with the aid of the other equation \Go{en-eq-855-58}{(58)}, to the expression for \((u,+x)^y\) in the form of the infinite product \Go{en-eq-855-60}{(60)}. By the theorem (Art. V. \Go{en-B7-s5}{§ 5}) this product certainly converges unless \(\frac{u}{x}+y\) is zero or a \Sp{negative integer}. But if \(\frac{u}{x}+y=-m\) (where \(m\) is a positive integer, zero included), then putting \(v=1\), \(w=1\) in \Go{en-eq-856-69}{(69)} gives
\[(u,+x)^y=\frac{x^y(1,+1)^{-m-1}}{(1,+1)^{-y-m-1}}\]
and since by \Go{en-eq-856-66}{(66)} \((1,+1)^{-m-1}=\infty\), we see that the very nature of the function \((u,+x)^y\) requires the form \(\frac{1}{0}\) that the product \Go{en-eq-855-60}{(60)} takes in this case.

Now that we have found in the way indicated a definition of the factorial \((u,+x)^y\) \Sp{that lays down no more conditions than are needed} and leads at once to a general expression for the function and to its most important properties, we can arrive in much the same way at the other form of factorial \((u,-x)^y\), which, I repeat, is \Sp{not} to be understood as \((u,+(-x))^y\).

\NFolio{WE86}{232}We define it by the two equations
\[\EqKey{en-eq-859-70}\left\{\begin{aligned} &\frac{\Delta(u,-x)^y}{(u,-x)^y}=-\frac{yx}{u}, \\ &\operatorname*{Lim.}_{n=\infty}\left\{\frac{(u+nx,-x)^y}{(u+nx)^y}\right\}=1^y \end{aligned}\right.\tag{70.}\]
where, however, we must now put \(\Delta u=-x\).

The first of these equations then gives
\[\begin{gathered} \frac{(u-x,-x)^y-(u,-x)^y}{(u,-x)^y}=-\frac{yx}{u}, \\ (u-x,-x)^y=\frac{u-yx}{u}(u,-x)^y, \end{gathered}\]
and hence, on substituting \(u+x\) for \(u\),
\[(u,-x)^y=\frac{u+(1-y)x}{u+x}(u+x,-x)^y\]
which leads to the following equation:
\[\begin{aligned} &(u,-x)^y \\ &=\frac{u+(1-y)x}{u+x}\frac{u+(2-y)x}{u+2x}\cdots\frac{u+(n-y)x}{u+nx}(u+nx,-x)^y \\ &=\frac{\left(\frac{u}{x}+1-y\right)\left(1+\frac{\frac{u}{x}+1-y}{1}\right)\left(1+\frac{\frac{u}{x}+1-y}{2}\right)\cdots\left(1+\frac{\frac{u}{x}+1-y}{n-1}\right)}{\left(\frac{u}{x}+1\right)\left(1+\frac{\frac{u}{x}+1}{1}\right)\left(1+\frac{\frac{u}{x}+1}{2}\right)\cdots\left(1+\frac{\frac{u}{x}+1}{n-1}\right)}(u+nx,-x)^y \end{aligned}.\]
If we substitute for \((u+nx,-x)^y\) the expression
\[x^y\frac{(u+nx,-x)^y}{(u+nx)^y}\frac{n^{-\frac{u}{x}+y-1}}{n^{-\frac{u}{x}-1}}\left(\frac{nx}{u+nx}\right)^{-y}\]
\NFolio{WE86}{233}and then put \(n=\infty\), we get, by \Go{en-eq-859-70}{(70)} and \Go{en-eq-843-46}{(46)},
\[\EqKey{en-eq-860-71}(u,-x)^y=x^y\frac{Fc\left(\frac{u}{x}+1-y\right)}{Fc\left(\frac{u}{x}+1\right)}\tag{71.}\]
or again
\[(u,-x)^y=x^y\frac{u+x-yx}{u+x}\prod_{\alpha=1}^{\alpha=+\infty}\left\{\left(\frac{\alpha+1}{\alpha}\right)^y\frac{u+(\alpha+1-y)x}{u+(\alpha+1)x}\right\}.\tag{72.}\]

At the same time we can readily prove from formula \Go{en-eq-860-71}{(71)}, by means of the properties of the function \(Fc(u)\), that the function \((u,-x)^y\) it represents does indeed have the properties expressed by equations \Go{en-eq-859-70}{(70)}.

From \Go{en-eq-860-71}{(71)} we then find the fundamental equations for \((u,-x)^y\)
\[\EqKey{en-eq-862-73}(u,-x)^{y+k}=(u,-x)^y(u-yx,-x)^k\tag{73.}\]
\[\EqKey{en-eq-862-74}(u,-x)^{y-k}=\frac{(u,-x)^y}{(u-(y-k)x,-x)^k}\tag{74.}\]
\[(ku,-kx)^y=k^y(u,-x)^y\tag{75.}\]
\[\EqKey{en-eq-862-76}(u,-x)^1=u\tag{76.}\]
from which we can in turn derive the following:
\[(u,-x)^0=1\tag{77.}\]
\[\EqKey{en-eq-862-78}(u,-x)^{-y}=\frac{1}{(u+yx,-x)^y}\tag{78.}\]
and in particular, if \(y\) is a positive integer,
\[(u,-x)^y=u(u-x)(u-2x)\ldots(u-(y-1)x)\tag{79.}\]
\[(u,-x)^{-y}=\frac{1}{(u+x)(u+2x)\ldots(u+yx)}\tag{80.}\]
\NFolio{WE86}{234}and also, when \(y\), \(v\), \(w\) denote arbitrary quantities,
\[(u,-x)^y=\left(\frac{x}{w}\right)^y\frac{(v,-w)^{\frac{v}{w}-\frac{u}{x}+y}}{(v,-w)^{\frac{v}{w}-\frac{u}{x}}}\tag{81.}\]
etc.\Fn{Notice here that although \((u,-x)^y\) is not equal to \((u,+(-x))^y\), all the equations that follow from (\Go{en-eq-862-73}{73}--\Go{en-eq-862-76}{76}) without the aid of the second equation \Go{en-eq-859-70}{(70)} can nevertheless be found from the corresponding equations for \((u,+x)^y\) by changing \(x\) to \((-x)\).} Further, we have
\[\EqKey{en-eq-862-82}\left\{\begin{aligned} &(u,-x)^y=(u+x-yx,+x)^y=\frac{1}{(u+x,+x)^{-y}} \\ &(u,+x)^y=(u-x+yx,-x)^y=\frac{1}{(u-x,-x)^{-y}}. \end{aligned}\right.\tag{82.}\]
Finally, putting \(u=x=1\) in \Go{en-eq-855-59}{(59)} and substituting \(u-1\) for \(y\), we find
\[\EqKey{en-eq-862-83}Fc(u)=\frac{1}{(1,+1)^{u-1}}\tag{83.}\]
and putting \(u=0\), \(x=1\) in \Go{en-eq-860-71}{(71)} and substituting \(-u+1\) for \(y\),
\[Fc(u)=(0,-1)^{1-u}\tag{84.}\]
so that the \Sp{factorielle} \(Fc(u)\) is itself a \Sp{factorial}.

\Head{\SecKey{B7-s7}7.}
I said above that the function \(Fc(u)\) could be expanded in positive integral powers of \(u\) in a series that converges \Sp{everywhere}, that is, for all real and imaginary values of \(u\). I said also that the series in which we can expand the factorial \((u,+x)^y\) in ascending powers of the difference \(x\) \Sp{never} converges if \(y\) is not an integer. It does not seem to me out of place to go more closely into the grounds for both assertions.

\NFolio{WE86}{235}To this end I bring together a few more theorems on the convergence of infinite series that we will use both here and in what follows.

1) Suppose we have an infinite series of the form
\[\sum a_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots\]
where \(x\), \(y\), \(\ldots\) are variables and \(\alpha\), \(\beta\), \(\ldots\) integers, each of which runs independently of the others through all values from \(0\) to \(+\infty\). Suppose further that when we give \(x\), \(y\), \(\ldots\) certain values \(x_0\), \(y_0\), \(\ldots\), the absolute values of the terms of the series all remain less than some quantity we can specify, however large \(\alpha\), \(\beta\), \(\ldots\) may become. Then the series converges, and converges unconditionally, for all values of \(x\), \(y\), \(\ldots\) whose absolute values are less than \(x_0\), \(y_0\), \(\ldots\) respectively.\Fn{We will call a series \Sp{unconditionally} convergent if it converges for \Sp{any order whatever} of its terms. The necessary and sufficient condition for this is that the series of the absolute values of its terms have a finite sum.}

For if we denote the absolute values of
\[a_{\alpha,\beta,\ldots},\quad x, y, \ldots,\quad x_0, y_0, \ldots\]
by
\[A_{\alpha,\beta,\ldots},\quad \xi, \eta, \ldots,\quad \xi_0, \eta_0, \ldots\]
we can, by hypothesis, specify a (positive) quantity \(G\) greater than
\[A_{\alpha,\beta,\ldots}\xi_0^\alpha\eta_0^\beta\ldots\]
whatever the values of \(\alpha\), \(\beta\), \(\ldots\). Then the absolute value of \(a_{\alpha,\beta,\ldots}\) is less than \(G\xi_0^{-\alpha}\eta_0^{-\beta}\ldots\), so that the absolute value of \(a_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots\) is less than \(G\xi_0^{-\alpha}\eta_0^{-\beta}\ldots\xi^\alpha\eta^\beta\ldots\), and hence the sum of any number of terms of the series in question is less in absolute value than
\[\sum G\xi_0^{-\alpha}\eta_0^{-\beta}\ldots\xi^\alpha\eta^\beta\ldots=\frac{G}{\left(1-\frac{\xi}{\xi_0}\right)\left(1-\frac{\eta}{\eta_0}\right)\ldots}\]
provided \(\xi<\xi_0\), \(\eta<\eta_0\), \(\ldots\). This proves the theorem.

\NFolio{WE86}{236}2) Let the terms of an infinite series
\[\varphi, \varphi', \varphi''\ldots\]
be functions of any number of variables \(x\), \(y\), \(\ldots\). Suppose we can expand these functions in series in positive integral powers of \(x\), \(y\), \(\ldots\). Further, let \(\psi\), \(\psi'\), \(\psi''\), \(\ldots\) denote the series we get from the expansions of \(\varphi\), \(\varphi'\), \(\varphi''\), \(\ldots\) by replacing each coefficient by its absolute value.

If now for certain positive values \(\xi_0\), \(\eta_0\), \(\ldots\) of \(x\), \(y\), \(\ldots\) each of the series \(\psi\), \(\psi'\), \(\psi''\), \(\ldots\) converges separately and so does their sum
\[\psi+\psi'+\psi''+\cdots,\]
then the sum
\[\varphi+\varphi'+\varphi''+\cdots\]
also converges for all values of \(x\), \(y\), \(\ldots\) whose absolute values are no greater than \(\xi_0\), \(\eta_0\), \(\ldots\) respectively. If in the expansions of \(\varphi\), \(\varphi'\), \(\varphi''\), \(\ldots\) we denote the coefficients of \(x^\alpha y^\beta\ldots\) by \(a_{\alpha,\beta,\ldots}\), \(a_{\alpha,\beta,\ldots}'\), \(a_{\alpha,\beta,\ldots}''\), \(\ldots\) respectively and put
\[a_{\alpha,\beta,\ldots}+a_{\alpha,\beta,\ldots}'+a_{\alpha,\beta,\ldots}''+\cdots=A_{\alpha,\beta,\ldots}\]
then each of the quantities \(A_{\alpha,\beta,\ldots}\) has a finite value, and for the values of \(x\), \(y\), \(\ldots\) just mentioned the series
\[\sum A_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots\]
both converges and is equal to the sum
\[\varphi+\varphi'+\varphi''+\cdots.\]

This theorem follows at once from the preceding one and from the very notion of an \Sp{unconditionally} convergent series.

\NFolio{WE86}{237}3) If each of the two series
\[\begin{aligned} \varphi&=\sum a_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots \\ \varphi_1&=\sum b_{\alpha,\beta,\ldots}x^\alpha y^\beta\ldots \end{aligned}\]
converges for all values of \(x\), \(y\), \(\ldots\) whose absolute values are less than \(\xi_0\), \(\eta_0\), \(\ldots\) respectively, it follows from the preceding theorem that the series
\[\begin{aligned} &\sum(a_{\alpha,\beta,\ldots}\pm b_{\alpha,\beta,\ldots})x^\alpha y^\beta\ldots \\ &\sum(a_{\alpha',\beta',\ldots}b_{\alpha'',\beta'',\ldots}x^\alpha y^\beta\ldots),\quad(\alpha'+\alpha''=\alpha, \beta'+\beta''=\beta, \ldots) \end{aligned}\]
also converge for the same values of \(x\), \(y\), \(\ldots\) and represent the sum, the difference and the product of \(\varphi\) and \(\varphi_1\) respectively.

\noindent From this we draw the further conclusion:

4) Let \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) be any number of functions of \(x\), \(y\), \(\ldots\), each of which can be expanded in a series in positive integral powers of these quantities, and let \(F\) be a polynomial in \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\). Then the series we get from \(F\) by substituting those series for \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) and expanding formally in powers of \(x\), \(y\), \(\ldots\) is always \Sp{unconditionally convergent} and its sum equal to \(F\) for all values of \(x\), \(y\), \(\ldots\) for which the expansions of \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) all converge unconditionally.

5) But suppose \(F\) is a function of \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) that can be expanded in an \Sp{infinite} series
\[\sum C_{\alpha,\beta,\gamma,\ldots}\varphi^\alpha\varphi_1^\beta\varphi_2^\gamma\ldots\]
and we substitute for \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) their expansions in series. The following rules then hold for the convergence of the series we get by expanding the one just given in powers of \(x\), \(y\), \(\ldots\).

A) Suppose the original series for \(F\) converges whenever the absolute values of \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) are less than \(\rho\), \(\rho_1\), \(\rho_2\), \(\ldots\) respectively, and let \(\psi\), \(\psi_1\), \(\psi_2\), \(\ldots\) be the series we get from \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) by replacing each coefficient by its absolute value. Further, let \(f(x,y,\ldots)\) be the series we get \NFolio{WE86}{238}from \(F\) by the substitution indicated, and let \(\xi\), \(\eta\), \(\ldots\) be again the absolute values of \(x\), \(y\), \(\ldots\). Then \(f(x,y,\ldots)\) converges and the equation
\[F(\varphi,\varphi_1,\varphi_2,\ldots)=f(x,y,\ldots)\]
holds at any rate for all values of \(x\), \(y\), \(\ldots\) that satisfy the conditions
\[\psi(\xi,\eta,\ldots)<\rho,\quad\psi_1(\xi,\eta,\ldots)<\rho_1,\quad\psi_2(\xi,\eta,\ldots)<\rho_2,\quad\ldots.\]
Thus if the absolute values of \(\varphi(0,0,\ldots)\), \(\varphi_1(0,0,\ldots)\), \(\varphi_2(0,0,\ldots)\), \(\ldots\) are less than \(\rho\), \(\rho_1\), \(\rho_2\), \(\ldots\) respectively, the series \(f(x,y,\ldots)\) will converge at least for all values of \(x\), \(y\), \(\ldots\) whose absolute values do not exceed certain bounds.

B) If the series in which we can expand \(F\) in powers of \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) converges for all values of these quantities, then the series \(f(x,y,\ldots)\) converges and the equation
\[f(x,y,\ldots)=F(\varphi,\varphi_1,\varphi_2,\ldots)\]
holds for all values of \(x\), \(y\), \(\ldots\) for which the expansions of \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) all converge unconditionally.

\Sp{Note.} We must take particular care not to \Sp{reverse} the preceding theorems (2--5) without qualification. Thus, for example, in the last case considered we may not assert that \(f(x,y,\ldots)\) converges \Sp{only} for those values of \(x\), \(y\), \(\ldots\) for which the expansions of \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) all converge. Useful as these theorems prove in many investigations, they therefore by no means give the true criteria by which to decide whether series in positive integral powers of one or more variables converge. We must draw these criteria from another source, as I intend to show on another occasion.

To prove the first of the theorems stated above I now consider the function \(Fc(u)\), at first allowing \(u\) to take only values whose absolute value is less than an arbitrarily chosen positive integer \(m\).

\NFolio{WE86}{239}We have
\[Fc(u)=u\prod_{\alpha=1}^{\alpha=m-1}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}\prod_{\alpha=m}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}.\]
Now if we put
\[\prod_{\alpha=m}^{\alpha=+\infty}\left\{\left(\frac{\alpha}{\alpha+1}\right)^u\left(1+\frac{u}{\alpha}\right)\right\}=\prod_{\alpha=0}^{\alpha=+\infty}\left\{\left(\frac{\alpha+m}{\alpha+m+1}\right)^u\left(1+\frac{u}{\alpha+m}\right)\right\}=\varphi(u,m)\]
then
\[\begin{aligned} \log\varphi(u,m)&=\sum_{\alpha=0}^{\alpha=+\infty}\left\{-u\log\left(1+\frac{1}{\alpha+m}\right)+\log\left(1+\frac{u}{\alpha+m}\right)\right\} \\ &=\sum_{\alpha=0}^{\alpha=+\infty}\left\{\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(-1)^{\mathfrak{a}}(u^{\mathfrak{a}}-u)}{\mathfrak{a}(\alpha+m)^{\mathfrak{a}}}\right\} \end{aligned}.\]
Further, let
\[\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(-1)^{\mathfrak{a}}(u^{\mathfrak{a}}-u)}{\mathfrak{a}(m+\alpha)^{\mathfrak{a}}}=\varphi_\alpha(u)\]
and
\[\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(u^{\mathfrak{a}}+u)}{\mathfrak{a}(m+\alpha)^{\mathfrak{a}}}=\psi_\alpha(u)\]
so that we get \(\psi_\alpha(u)\) from the series \(\varphi_\alpha(u)\) by replacing each coefficient in it by its absolute value. Then by the second of the preceding theorems we will be able to expand
\[\log\varphi(u,m)=\varphi_0(u)+\varphi_1(u)+\cdots+\varphi_n(u)+\cdots\]
in a convergent series in powers of \(u\) if the sum
\[\sum_{\alpha=0}^{\alpha=+\infty}\psi_\alpha(u)=\sum_{\alpha=0}^{\alpha=+\infty}\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{u^{\mathfrak{a}}+u}{\mathfrak{a}(m+\alpha)^{\mathfrak{a}}}\]
has a finite value for every positive value of \(u\) less than \(m\). This is indeed the case.

\NFolio{WE86}{240}For
\[\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{(m+\alpha)^{\mathfrak{a}}}=\frac{1}{m^{\mathfrak{a}}}\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{\left(1+\frac{\alpha}{m}\right)^{\mathfrak{a}}}\]
and if we denote the \((n+1)\)th term of the latter sum by \(t_n\), we have
\[\frac{t_n}{t_{n-1}}=\frac{\left(1+\frac{n-1}{m}\right)^{\mathfrak{a}}}{\left(1+\frac{n}{m}\right)^{\mathfrak{a}}}=\frac{\left(1+\frac{m-1}{n}\right)^{\mathfrak{a}}}{\left(1+\frac{m}{n}\right)^{\mathfrak{a}}}=1-\frac{\mathfrak{a}}{n}+\cdots\]
so that if we put
\[\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{\left(1+\frac{\alpha}{m}\right)^{\mathfrak{a}}}=s_{\mathfrak{a}}\]
then for \(\mathfrak{a}>1\), by (\Go{en-B7-s5}{§ 5}, \Go{en-eq-820-VII}{VII}, 2), \(s_{\mathfrak{a}}\) is a finite quantity that decreases as \(\mathfrak{a}\) increases. Since
\[\sum_{\alpha=0}^{\alpha=+\infty}\psi_\alpha(u)=\sum_{\mathfrak{a}=2}^{\mathfrak{a}=+\infty}\frac{(u^{\mathfrak{a}}+u)s_{\mathfrak{a}}}{\mathfrak{a}m^{\mathfrak{a}}}\]
the assertion follows at once.

Now by the fifth of the above theorems (Art. B.) the second of the two factors into which we have resolved \(Fc(u)\), namely
\[e^{\log\varphi(u,m)},\]
can be expanded in positive integral powers of \(u\) in a series that certainly converges for every value of \(u\) under consideration. The first factor, on the other hand, can be represented by an \Sp{everywhere} convergent series of the same form. Thus by the third of the theorems cited we find for \(Fc(u)\) a series in positive integral powers of \(u\) which converges at any rate when the absolute value of \(u\) is less than \(m\). But the coefficients of this series are independent of \(m\), and as we can take this number as large as we please, the series in question must converge for \Sp{every} finite value of \(u\), as was to be proved.

As for the \Sp{second} of the above theorems, let me first point out the following.

\NFolio{WE86}{241}When \(y\) is a positive integer, we can expand the factorial \((u,+x)^y\) in a finite series of the form
\[u^y\left\{1+(y)_1\frac{x}{u}+(y)_2\frac{x^2}{u^2}+\cdots\right\}\]
where we can express the coefficients \((y)_1\), \((y)_2\), \(\ldots\) as entire functions of \(y\). If we give \(y\) an arbitrary value, the above formula becomes an infinite series. When \(y\) is a negative integer, it is easy to show that this series converges and is again equal to \((u,+x)^y\) for all values of \(u\), \(x\) for which the absolute value of \(\frac{x}{u}\) lies below a certain bound depending on \(y\). Now it has been assumed that the same must hold for nonintegral values of \(y\), and \Sp{Öttinger} in particular has made frequent use of the series in his arguments in the paper cited above (p. 189). But the considerations that follow show that if \(y\) is \Sp{not an integer}, the series \Sp{never} converges, whatever values we give the quantities \(u\), \(x\).

If a series of the form
\[\sum_{\alpha=-\infty}^{\alpha=+\infty}a_\alpha x^\alpha\]
where \(\alpha\) denotes a variable integer, converges for every value of \(x\) whose absolute value lies between two bounds \(a\) and \(b\), then, provided we restrict \(x\) to any region lying entirely \Sp{inside} the domain of convergence of the series, the number of values in that region for which the series takes the value zero is always \Sp{finite}. A rigorous proof of this theorem, which one can use in a number of investigations, can be deduced from the theorems on convergence established above. For brevity I pass over it here.

With this understood, put \(x=1\) in the series above (as we may do without loss of generality), give \(y\) any fixed value and take \(u\) at first to be a \Sp{positive} real quantity. Suppose now the series converges for some \NFolio{WE86}{242}particular value \(u_0\) of \(u\). Then it will converge for every greater value too, and provided we take \(u\) between the bounds \(u_0\) and \(+\infty\) and give the logarithm of \(u\) its real value in determining the power \(u^y\),
\[\varphi(u)=u^y\{1+(y)_1u^{-1}+(y)_2u^{-2}+\cdots\}\]
is a single-valued continuous function of \(u\).

When \(y\) is a \Sp{positive integer}, we have
\[\varphi(u+1)=\frac{u+y}{u}\varphi(u)\]
and so
\[(u+y)\{u^y+(y)_1u^{y-1}+(y)_2u^{y-2}+\cdots\}=u\{(u+1)^y+(y)_1(u+1)^{y-1}+\cdots\}.\]
If, treating \(y\) as an indeterminate quantity, we expand both sides of this equation in series in descending powers of \(u\), the coefficients of one series must equal the corresponding coefficients of the other for all positive integral values of \(y\). It follows that they must be \Sp{identically} equal, since they are all polynomials in \(y\). (In fact, if we carry out the calculation indicated, we arrive at the familiar expressions for \((y)_1\), \((y)_2\), \(\ldots\).) Thus the relation
\[\varphi(u+1)=\frac{u+y}{u}\varphi(u)\]
expressed by the preceding equation must hold whenever both the series in question converge, as under the above assumptions they certainly do if \(u\) is both \(>u_0\) and \(>1\).

This relation gives, if \(n\) denotes any positive integer,
\[\varphi(u)=\frac{u(u+1)\ldots(u+n-1)}{(u+y)(u+y+1)\ldots(u+y+n-1)}\varphi(u+n)\]
\NFolio{WE86}{243}or, if \(F(u,n)\) has the same meaning as at the beginning of \Go{en-B7-s6}{§ 6},
\[\varphi(u)=\frac{F(u,n)}{F(u+y,n)}\frac{\varphi(u+n)}{(u+n)^y}.\]

But
\[\operatorname*{Lim.}_{n=\infty}\frac{\varphi(u+n)}{(u+n)^y}=1\]
and hence (\Go{en-B7-s6}{§ 6}, equation \Go{en-eq-843-46}{46)}
\[\varphi(u)=\frac{Fc(u)}{Fc(u+y)}\]
at least for every value of \(u\) that is both \(>u_0\) and \(>1\).

If we put
\[\varphi_1(u)=1+(y)_1u^{-1}+(y)_2u^{-2}+\cdots\]
it follows from this equation that
\[\begin{gathered} \frac{1}{Fc(u)}\frac{dFc(u)}{du}-\frac{1}{Fc(u+y)}\frac{dFc(u+y)}{du}=\frac{y}{u}+\frac{1}{\varphi_1(u)}\frac{d\varphi_1(u)}{du}, \\ \varphi_1(u)\left(Fc(u+y)\frac{dFc(u)}{du}-Fc(u)\frac{dFc(u+y)}{du}\right)-Fc(u)Fc(u+y)\left(\frac{y}{u}\varphi_1(u)+\frac{d\varphi_1(u)}{du}\right)=0. \end{gathered}\]

Now we can expand the expression on the left of the last equation in a series in integral powers (positive and negative) of \(u\) that certainly converges when the absolute value of \(u\) is greater than \(u_0\). But since the equation holds for every real value of \(u\) between certain bounds, by the lemma cited above the coefficients of this series must all be zero.

It follows \Sp{that the preceding equation holds for every value (real or complex) of \(u\) whose absolute value is greater than \(u_0\).} But this is possible only if \(y\) is an integer. For choose a positive integer \(n\) that is \(>u_0\) and for which \(\varphi_1(-n)\) is different from zero, and put \(u=-n\). The left side of the equation then reduces to
\[\varphi_1(-n)Fc(-n+y)\left(\frac{dFc(u)}{du}\right)_{u=-n}\]
\NFolio{WE86}{244}and this product is always different from zero if \(y\) is not an integer.

Thus if we give \(y\) a nonintegral value, the assumption that the series
\[u^y\{1+(y)_1u^{-1}+(y)_2u^{-2}+\cdots\}\]
converges for any finite value of \(u\) is \Sp{untenable}.

By this I certainly do not mean to say that as \(u\) increases indefinitely the difference between \((u,+1)^y\) and the sum of several of the first terms of the preceding series cannot become smaller than any given quantity. It is clear, however, that we can draw no safe conclusions whatever from the series in question about the factorial \((u,+x)^y\), in particular about its behavior when the ratio \(\frac{x}{u}\) becomes infinitely small, without considering the remainder that we must add to the series as soon as we break it off at any term. But it would probably be quite difficult to find a usable expression for this remainder.

\Head{\SecKey{B7-s8}8.}
I turn now to the expansions of
\[(u+k,+x)^y\text{ and }(u+k,-x)^y\]
and also of
\[\log(u,+x)^y\text{ and }\log(u,-x)^y\]
which \Sp{Crelle} derived in the ``Mémoire'' already mentioned from the expansion formula he gave there as the \Sp{general Taylor} series. In the form in which he gave them there, the correctness of these expansions is beyond question, since they simply recast the functions to be represented by means of \Sp{identities} and in each case the general \(n\)th term is followed by the \Sp{remainder} that completes the expression. But we can use them only insofar as this remainder approaches the limit zero as \(n\) increases indefinitely. In most cases it is hard to tell from the remainder itself whether it does so (it might perhaps be possible to express the remainder in question by a \Sp{definite integral} \NFolio{WE86}{245}that would make it easier to judge its magnitude). For the theorem given for this purpose in the place cited, as the author himself pointed out in a later paper on the same subject, holds only when the series \Sp{breaks off} at some term. But for a series of this form we cannot infer from the mere fact that the sum of the first \(n\) terms approaches a definite finite limit as \(n\) increases indefinitely that this limit is \Sp{equal} to the quantity we want to expand. For suppose that for a particular function \(F(x)\) and for all values of \(x\) and \(x+k\) belonging to a certain continuous region we really do have the equation
\[F(x+k)=F(x)+\sum_{\nu=1}^{\nu=+\infty}\left\{\frac{(k,-\alpha)^\nu}{(1,+1)^\nu}\frac{\Delta^\nu F(x)}{\alpha^\nu}\right\}\]
where \(\alpha\) denotes a constant and we are to take \(\Delta x=\alpha\). Let \(\psi(x)\) be a function satisfying the condition
\[\psi(x+\alpha)=\psi(x)\]
and let
\[F_1(x)=\psi(x)F(x).\]
Then since
\[\Delta^\nu F_1(x)=\psi(x)\Delta^\nu F(x)\]
we have for the values of \(x\) and \(x+k\) in question another convergent series,
\[F_1(x)+\sum_{\nu=1}^{\nu=+\infty}\left\{\frac{(k,-\alpha)^\nu}{(1,+1)^\nu}\frac{\Delta^\nu F_1(x)}{\alpha^\nu}\right\}\]
but it is equal to \(\psi(x)F(x+k)\) and hence equal to \(F_1(x+k)\) only if
\[\psi(x+k)=\psi(x),\]
which for a fixed value of \(x\) cannot hold for all values of \(k\) belonging to a continuous region.

Though the expansion formula in question thus presents some difficulty in most applications, it remains an excellent means of finding series for certain functions \NFolio{WE86}{246}in a natural and direct way. Once we have found them, we can often show without difficulty that they really do represent the quantities we want to expand.

For the function \((u,+x)^y\), if we let the symbol \(\Delta\) refer to \(u\) and put \(\Delta u=x\), we have
\[\Delta(u,+x)^y=yx\frac{(u,+x)^y}{u}.\]
But
\[(u+x,+x)^{y-1}=(u+x,+x)^{-1}(u,+x)^y=\frac{(u,+x)^y}{u}\]
and so
\[\Delta(u,+x)^y=yx(u+x,+x)^{y-1}.\tag{85.}\]
Repeating the same operation several times gives
\[\Delta^n(u,+x)^y=x^n(y,-1)^n(u+nx,+x)^{y-n}.\tag{86.}\]
But
\[(u+nx,+x)^{y-n}=(u+nx,+x)^{-n}(u,+x)^y=\frac{(u,+x)^y}{(u,+x)^n}\]
and so
\[\EqKey{en-eq-897-87}\Delta^n(u,+x)^y=x^n(y,-1)^n\frac{(u,+x)^y}{(u,+x)^n}.\tag{87.}\]

For the function \((u,-x)^y\), if in the first formula \Go{en-eq-859-70}{(70)}
\[\frac{(u-x,-x)^y-(u,-x)^y}{(u,-x)^y}=-\frac{yx}{u}\]
we substitute \(u+x\) for \(u\) and take \(\Delta u=x\), we get
\[\Delta(u,-x)^y=\frac{yx}{u+x}(u+x,-x)^y=yx(u,-x)^{y-1}\]
\NFolio{WE86}{247}and hence further
\[\begin{aligned} \Delta^n(u,-x)^y&=x^n(y,-1)^n(u,-x)^{y-n} \\ &=x^n(y,-1)^n\frac{(u,-x)^y}{(u-yx+x,+x)^n} \end{aligned}.\tag{88.}\]

The expansion formula cited now gives
\[\begin{aligned} &(u+k,+x)^y \\ &=(u,+x)^y\left\{1+\frac{yk}{u}+\frac{y(y-1)}{1\cdot 2}\frac{k(k-x)}{u(u+x)}+\cdots+\frac{(y,-1)^n}{(1,+1)^n}\frac{(k,-x)^n}{(u,+x)^n}\right\}+R_n, \end{aligned}\tag{89.}\]
where \(R_n\) denotes the remainder, whose expression need concern us no further here. When \(y\) is a positive integer the series breaks off at the \((y+1)\)th term and gives the complete expression for \((u+k,+x)^y\). In every other case, however, the number of terms is infinite and we have to inquire

\Sp{first}, under what conditions the series then has a finite sum, and

\Sp{second}, whether this sum really is equal to \((u+k,+x)^y\).

Put (for \(n=0\), \(1\), \(\ldots\) \(+\infty\))
\[\frac{(y,-1)^n}{(1,+1)^n}\cdot\frac{(k,-x)^n}{(u,+x)^n}=t_n.\]
Then
\[\begin{aligned} \frac{t_n}{t_{n-1}}=\frac{y-n+1}{n}\frac{k-nx+x}{u+nx-x}&=\left(1-\frac{y+1}{n}\right)\left(1-\frac{k+x}{nx}\right)\left(1+\frac{u-x}{nx}\right)^{-1} \\ &=1-\frac{y+\frac{u+k}{x}+1}{n}+\cdots \end{aligned}.\]
Hence by the theorem (\Go{en-B7-s5}{§ 5}, \Go{en-eq-820-VII}{VII}, 2) the series \(\sum\limits_{\nu=0}^{\nu=+\infty}t_\nu\) has a finite sum whenever the real part of
\[\frac{u+k}{x}+y\]
is \Sp{positive}.

\NFolio{WE86}{248}Now if we put \(x=1\), we have
\[\frac{(u+k,+1)^y}{(u,+1)^y}=\frac{(u,+1)^{y+k}}{(u,+1)^y(u,+1)^k}.\]
Denoting this expression by \(\varphi(u)\), we find (by equation \Go{en-eq-855-57}{57)}
\[\varphi(u+1)=\frac{(u+y+k)u}{(u+y)(u+k)}\varphi(u)\]
and (by equation \Go{en-eq-855-58}{58)}
\[\operatorname*{Lim.}_{n=+\infty}\varphi(u+n)=1.\]
If therefore we put
\[\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{(y,-1)^\nu(k,-1)^\nu}{(1,+1)^\nu(u,+1)^\nu}\right\}=\varphi_1(u)\]
we have to examine whether, for given values of \(y\), \(k\) and for all values of \(u\) for which the series converges, we likewise have the relation
\[\varphi_1(u+1)=\frac{(u+y+k)u}{(u+y)(u+k)}\varphi_1(u).\]
If so, we have
\[\frac{\varphi_1(u+1)}{\varphi(u+1)}=\frac{\varphi_1(u)}{\varphi(u)}\]
and hence further, for every integral value of \(n\),
\[\frac{\varphi_1(u+n)}{\varphi(u+n)}=\frac{\varphi_1(u)}{\varphi(u)}.\]
Since we also have \(\operatorname*{Lim.}\limits_{n=+\infty}\varphi_1(u+n)=1\), it follows that
\[\varphi_1(u)=\varphi(u)\]
\NFolio{WE86}{249}that is, the equation
\[\EqKey{en-eq-903-90}\begin{aligned} &\frac{(u,+1)^{y+k}}{(u,+1)^y(u,+1)^k} \\ &=1+\frac{yk}{u}+\frac{y(y-1)k(k-1)}{1\cdot 2\cdot u(u+1)}+\frac{y(y-1)(y-2)k(k-1)(k-2)}{1\cdot 2\cdot 3\cdot u(u+1)(u+2)}+\cdots \end{aligned}\tag{90.}\]
holds for all values of \(u\), \(y\), \(k\) for which \(u+y+k\) is a \Sp{positive} quantity or again a \Sp{complex} quantity with \Sp{positive} real part. If we now substitute \(\frac{u}{x}\) for \(u\) and \(\frac{k}{x}\) for \(k\), we see that the equation
\[\EqKey{en-eq-903-91}\begin{aligned} &(u+k,+x)^y \\ &=(u,+x)^y\left\{1+\frac{yk}{u}+\frac{y(y-1)k(k-x)}{1\cdot 2\cdot u(u+x)}+\frac{y(y-1)(y-2)k(k-x)(k-2x)}{1\cdot 2\cdot 3\cdot u(u+x)(u+2x)}+\cdots\right\} \end{aligned}\tag{91.}\]
holds for the indicated values of \(u\), \(x\), \(y\), \(k\) for which the series converges.

Now we can prove the relation in question for \(\varphi_1(u)\) as follows.

If we give \(x\) the value \(1\) in the expression \(t_\nu\) above, we have
\[\varphi_1(u)=\sum_{\nu=0}^{\nu=+\infty}t_\nu\]
and from this equation we get
\[\varphi_1(u+1)=u\sum_{\nu=0}^{\nu=+\infty}\frac{t_\nu}{u+\nu}\]
since \(t_\nu\) becomes \(\frac{u}{u+\nu}t_\nu\) when we substitute \(u+1\) for \(u\). But
\[\begin{aligned} t_{\nu+1}&=\frac{(y-\nu)(k-\nu)}{(\nu+1)(u+\nu)}t_\nu, \\ \frac{t_\nu}{u+\nu}&=\frac{\nu+1}{(y-\nu)(k-\nu)}t_{\nu+1}, \end{aligned}\]
and so
\[\varphi_1(u+1)=\sum_{\nu=0}^{\nu=+\infty}\frac{(\nu+1)ut_{\nu+1}}{(y-\nu)(k-\nu)}=\sum_{\nu=1}^{\nu=+\infty}\frac{\nu ut_\nu}{(y-\nu+1)(k-\nu+1)}=\sum_{\nu=0}^{\nu=+\infty}\frac{\nu ut_\nu}{(y-\nu+1)(k-\nu+1)}\]
\NFolio{WE86}{250}since in the last series the term corresponding to \(\nu=0\) reduces to zero. But
\[\frac{\nu u}{(y-\nu+1)(k-\nu+1)}=\frac{u(y+1)}{(k-y)(y-\nu+1)}+\frac{u(k+1)}{(y-k)(k-\nu+1)}\]
and hence
\[\varphi_1(u+1)=\sum_{\nu=0}^{\nu=+\infty}\frac{u(y+1)t_\nu}{(k-y)(y-\nu+1)}+\sum_{\nu=0}^{\nu=+\infty}\frac{u(k+1)t_\nu}{(y-k)(k-\nu+1)}\]
while further
\[(y-\nu)t_\nu=\frac{(\nu+1)(u+\nu)}{k-\nu}t_{\nu+1}\]
and so
\[\sum_{\nu=0}^{\nu=+\infty}(y-\nu)t_\nu=\sum_{\nu=0}^{\nu=+\infty}\frac{(\nu+1)(u+\nu)t_{\nu+1}}{k-\nu}=\sum_{\nu=0}^{\nu=+\infty}\frac{\nu(u+\nu-1)t_\nu}{k-\nu+1}\]
whence
\[\sum_{\nu=0}^{\nu=+\infty}\left(y-\nu-\frac{\nu(u+\nu-1)}{k-\nu+1}\right)t_\nu=0.\]
But
\[y-\nu-\frac{\nu(u+\nu-1)}{k-\nu+1}=(u+y+k)-\frac{(k+1)(u+k)}{k-\nu+1}\]
and hence
\[\sum_{\nu=0}^{\nu=+\infty}(u+y+k)t_\nu-\sum_{\nu=0}^{\nu=+\infty}\frac{(k+1)(u+k)}{k-\nu+1}t_\nu=0\]
or
\[\sum_{\nu=0}^{\nu=+\infty}\frac{(k+1)t_\nu}{k-\nu+1}=\frac{u+y+k}{u+k}\varphi_1(u).\]
If we interchange \(k\) and \(y\) in this equation, we get further
\[\sum_{\nu=0}^{\nu=+\infty}\frac{(y+1)t_\nu}{y-\nu+1}=\frac{u+y+k}{u+y}\varphi_1(u)\]
\NFolio{WE86}{251}and since
\[\sum_{\nu=0}^{\nu=+\infty}\frac{(k+1)t_\nu}{k-\nu+1}-\sum_{\nu=0}^{\nu=+\infty}\frac{(y+1)t_\nu}{y-\nu+1}=\frac{y-k}{u}\varphi_1(u+1)\]
the two equations together give the relation we had to prove,
\[\varphi_1(u+1)=\frac{u(u+y+k)}{(u+y)(u+k)}\varphi_1(u).\]

Formula \Go{en-eq-903-90}{(90)}, one of the most important in the theory of factorials, occurs, though in a somewhat different form, in the paper by \Sp{Gauss} mentioned above (page 225). I have derived it here without assuming the general relations from which he deduces it there.

We can find the series for \((u+k,-x)^y\) in much the same way, but can derive it still more easily from the preceding series. For by the first formula \Go{en-eq-862-82}{(82)}
\[(u+k,-x)^y=(u+k-(y-1)x,+x)^y\]
and so in \Go{en-eq-903-91}{(91)} we need only change \((u,+x)^y\) to \((u-(y-1)x,+x)^y=(u,-x)^y\) and in the series in braces substitute \(u-(y-1)x\) for \(u\). But now by \Go{en-eq-862-73}{(73)} and \Go{en-eq-862-78}{(78)}
\[\frac{(u,-x)^y}{(u-(y-1)x,+x)^n}=\frac{(u,-x)^y}{(u-yx+nx,-x)^n}=(u,-x)^{y-n}\]
and so we get
\[\begin{aligned} (u+k,-x)^y=(u,-x)^y&+y(u,-x)^{y-1}k+\frac{y(y-1)}{1\cdot 2}(u,-x)^{y-2}k(k-x) \\ &+\frac{y(y-1)(y-2)}{1\cdot 2\cdot 3}(u,-x)^{y-3}k(k-x)(k-2x)+\cdots \end{aligned}.\tag{92.}\]
By what precedes, this series holds for all values of \(u\), \(x\), \(y\), \(k\) for which the real part of \(\frac{u-(y-1)x+k}{x}+y=\frac{u+k}{x}+1\) is \Sp{positive}.

\NFolio{WE86}{252}On the other hand, the equation given by \Sp{Kramp} and others,
\[(u+k,+1)^{y}=\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{(y,-1)^{\nu}}{(1,+1)^{\nu}}(u,+1)^{y-\nu}(k,+1)^{\nu}\right\}\]
which we arrive at by expanding \((u+k,+1)^{y}\) much as we did above but putting \(\Delta u=-1\), is in general \Sp{incorrect}.

For since
\[\begin{aligned}(u,+1)^{y-\nu}(k,+1)^{\nu}&=\frac{(u,+1)^{y}(k,+1)^{\nu}}{(u+y-\nu,+1)^{\nu}}\\&=\frac{(u,+1)^{y}(k,+1)^{\nu}}{(u+y-1,-1)^{\nu}}=\frac{(u,+1)^{y}(-k,-1)^{\nu}}{(1-u-y,+1)^{\nu}}\end{aligned}\]
it follows from equation \Go{en-eq-903-91}{(91)}, on substituting \(1-u-y\) for \(u\) and \(-k\) for \(k\) and putting \(x=1\), that whenever the real part of \(1-u-k\) is \Sp{positive}, the series on the right of the preceding equation has the value
\[\frac{(u,+1)^{y}(1-u-y-k,+1)^{y}}{(1-u-y,+1)^{y}}=\frac{(u,+1)^{y}}{(-u,-1)^{y}}(-u-k,-1)^{y}.\]
But we have\Fn{See the following § }
\[\frac{(u,+1)^{y}}{(-u,-1)^{y}}=\frac{Fc(u)Fc(1-u)}{Fc(u+y)Fc(1-u-y)}=\frac{\sin(u\pi)}{\sin(u+y)\pi}\]
and so in place of the above equation we find the following:
\[\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{(y,-1)^{\nu}}{(1,+1)^{\nu}}(u,+1)^{y-\nu}(k,+1)^{\nu}\right\}=\frac{\sin(u\pi)}{\sin(u+y)\pi}\frac{\sin(u+k+y)\pi}{\sin(u+k)\pi}(u+k,+1)^{y}\tag{93.}\]
as \Sp{Ohm}\Fn{System der Mathematik\Qm{7}, pt. 2, p. 89.}\Qt{7}{``System of Mathematics''} has already pointed out.

Here we have a good illustration of what I said above, that when using the formula
\[F(u+k)=F(u)+\frac{\Delta F(u)}{\Delta u}k+\frac{\Delta^{2}F(u)}{\Delta u^{2}}\frac{k(k-\Delta u)}{2}+\cdots+\frac{\Delta^{n}F(u)}{\Delta u^{n}}\frac{(k,-\Delta u)^{n}}{(1,+1)^{n}}+R_{n}\]
\NFolio{WE86}{253}we may not conclude that \(R_{n}=0\) for \(n=\infty\) simply because the sum of the first \(n\) terms approaches a definite limit as \(n\) steadily increases.

From \Go{en-eq-903-91}{(91)} we find
\[\frac{1}{k}\left(\frac{(u+k,+x)^{y}}{(u,+x)^{y}}-1\right)=\frac{y}{u}+\frac{y(y-1)}{1\cdot 2}\frac{k-x}{u(u+x)}+\frac{y(y-1)(y-2)}{1\cdot 2\cdot 3}\frac{(k-x)(k-2x)}{u(u+x)(u+2x)}+\cdots.\]
If we now suppose the real part of \(\frac{u}{x}+y\) to be \Sp{positive} and let \(k\) become infinitely small, we get
\[\begin{aligned}\frac{\partial\log(u,+x)^{y}}{\partial u}&=\frac{y}{u}-\frac{y(y-1)}{1\cdot 2}\frac{x}{u(u+x)}+\frac{y(y-1)(y-2)}{1\cdot 2\cdot 3}\frac{2x^{2}}{u(u+x)(u+2x)}-\cdots\\&\quad+(-1)^{n-1}\frac{(y,-1)^{n}}{(1,+1)^{n}}\frac{(1,+1)^{n-1}}{(u,+x)^{n}}x^{n-1}+\cdots\\&=\frac{y}{u}-\frac{y(y-1)}{2}\frac{x}{u(u+x)}+\frac{y(y-1)(y-2)}{3}\frac{x^{2}}{u(u+x)(u+2x)}+\cdots\end{aligned}.\tag{94.}\]
But if in formula \Go{en-eq-897-87}{(87)} we substitute \(n-1\) for \(n\) and \(u+x\) for \(u\), we find
\[\Delta^{n-1}(u+x,+x)^{y}=(y,-1)^{n-1}\frac{(u+x,+x)^{y}x^{n-1}}{(u+x,+x)^{n-1}},\text{ for }\Delta u=x\tag{95.}\]
and hence, on putting \(y=-1\),
\[\Delta^{n-1}\left(\frac{1}{u}\right)=(-1)^{n-1}\frac{(1,+1)^{n-1}x^{n-1}}{(u,+x)^{n}},\text{ for }\Delta u=x\tag{96.}\]
consequently
\[\EqKey{en-eq-911-97}\begin{aligned}\frac{\partial\log(u,+x)^{y}}{\partial u}=\frac{y}{u}+\frac{y(y-1)}{1\cdot 2}\Delta\left(\frac{1}{u}\right)+\frac{y(y-1)(y-2)}{1\cdot 2\cdot 3}\Delta^{2}\left(\frac{1}{u}\right)+\cdots&\\+\frac{(y,-1)^{n}}{(1,+1)^{n}}\Delta^{n-1}\left(\frac{1}{u}\right)+\cdots&\end{aligned}.\tag{97.}\]

\NFolio{WE86}{254}Now for given values of \(x\), \(y\) let us restrict \(u\) to values for which both the real part of \(\frac{u}{x}+y\) and the real part of \(\frac{u}{x}\) are positive. Then the expressions on both sides of this equation are continuous functions of \(u\), and on integrating we get
\[\EqKey{en-eq-912-98}\begin{aligned}\log(u,+x)^{y}=y\log u+\frac{y(y-1)}{1\cdot 2}\Delta\log u+\frac{y(y-1)(y-2)}{1\cdot 2\cdot 3}\Delta^{2}\log u+\cdots&\\+\frac{(y,-1)^{n}}{(1,+1)^{n}}\Delta^{n-1}\log u+\cdots,&\end{aligned}\tag{98.}\]
where the values of the logarithms that occur in this equation are to be fixed as follows. Choose the value of \(\log x\) so that \(e^{y\log x}\) equals the power \(x^{y}\) that occurs in the expression \Go{en-eq-855-60}{(60.)} for \((u,+x)^{y}\). Further, if \(w\) is a quantity for which the real part of \(\frac{w}{x}\) has a positive value, put
\[\log w=\log x+\log\left(\frac{w}{x}\right)\]
and give the logarithm of \(\frac{w}{x}\) its principal value.\Fn{If \(\xi\) is positive and \(\eta\) is any real quantity, the principal value of \(\log(\xi+\eta i)\) is \(\frac{1}{2}\log(\xi^{2}+\eta^{2})+i\operatorname{arc.tg}\left(\frac{\eta}{\xi}\right)\), where we are to give the logarithm of \((\xi^{2}+\eta^{2})\) its real value and take the arc between \(-\frac{\pi}{2}\) and \(+\frac{\pi}{2}\).} Then one of the values of \(\log(u,+x)^{y}\) is given by the formula
\[y\log x+\log u-\log(u+xy)+\sum_{\alpha=1}^{\alpha=+\infty}\left\{\log(u+\alpha x)-\log(u+(y+\alpha)x)+y\cdot\log\left(1+\frac{1}{\alpha}\right)\right\}\]
(where we are to give the logarithm of \(1+\frac{1}{\alpha}\) its real value), and equation \Go{en-eq-912-98}{(98)} gives just this value if on the right too we choose, in the way prescribed, the values of the logarithms
\[\log u,\log(u+x),\log(u+2x),\ldots\]
\NFolio{WE86}{255}that make up the terms of the expression on that side.

For, defined in this way, the two sides of the equation in question are continuous functions of \(u\) which by equation \Go{en-eq-911-97}{(97)} can differ only by a quantity independent of \(u\).

Further, if we put \(u=\nu x\), taking \(\nu\) to be a positive integer, the quantities
\[\log(u,+x)^{y}-y\log u,\quad\Delta\log u,\quad\Delta^{2}\log u,\ldots\]
all become infinitely small for an infinitely large value of \(\nu\). The quantity by which the two sides differ must therefore be zero.

Since
\[(u,+x)^{y+\nu}=(u,+x)^{y}(u+yx,+x)^{\nu}=(u,+x)^{\nu}(u+\nu x,+x)^{y}\]
and hence
\[(u,+x)^{y}=\frac{(u,+x)^{\nu}}{(u+yx,+x)^{\nu}}(u+\nu x,+x)^{y}\]
and since we can take the positive integer \(\nu\) so large that the real parts of
\[\frac{u}{x}+\nu\text{ and }\frac{u}{x}+\nu+y\]
are both positive, it follows that formula \Go{en-eq-912-98}{(98)} suffices in all cases for calculating \((u,+x)^{y}\).

Further, from the equation \((u,-x)^{y}=\frac{1}{(u+x,+x)^{-y}}\) we find, when the real parts of
\[\frac{u}{x}+1,\text{ and }\frac{u}{x}+1-y\]
are both \Sp{positive},
\[\EqKey{en-eq-916-99}\begin{aligned}\log(u,-x)^{y}=y\log(u+x)-\frac{y(y+1)}{1\cdot 2}\Delta\log(u+x)+\frac{y(y+1)(y+2)}{1\cdot 2\cdot 3}\Delta^{2}\log(u+x)-\cdots&\\\cdots+(-1)^{n-1}\frac{(y,+1)^{n}}{(1,+1)^{n}}\Delta^{n-1}\log(u+x)+\cdots,&\end{aligned}\tag{99.}\]
where again, as in \Go{en-eq-911-97}{(97)}, we must put \(\Delta u=x\).

\NFolio{WE86}{256}Further we have
\[\begin{aligned}(u,-x)^{y-\nu}&=(u,-x)^{y}(u+yx,-x)^{-\nu}=\frac{(u,-x)^{y}}{(u+yx+x,+x)^{\nu}},\\(u,-x)^{y-\nu}&=(u,-x)^{-\nu}(u+\nu x,-x)^{y}=\frac{(u+\nu x,-x)^{y}}{(u+x,+x)^{\nu}},\end{aligned}\]
and so
\[(u,-x)^{y}=\frac{(u+yx+x,+x)^{\nu}}{(u+x,+x)^{\nu}}(u+\nu x,-x)^{y}\tag{100.}\]
and again in all cases we can take \(\nu\) large enough to use formula \Go{en-eq-916-99}{(99)} in calculating \((u,-x)^{y}\).

\Head{\SecKey{B7-s9}9.}
To give an application of the formulas developed in the preceding section, I will use them to express the \Sp{trigonometric} functions in terms of \Sp{factorials}.

Putting \(\sin u=z\), we have
\[u=z+\frac{1}{2}\frac{z^{3}}{3}+\frac{1\cdot 3}{2\cdot 4}\frac{z^{5}}{5}+\frac{1\cdot 3\cdot 5}{2\cdot 4\cdot 6}\frac{z^{7}}{7}+\cdots\]
for all real values of \(u\) between the limits \(-\frac{1}{2}\pi\) and \(+\frac{1}{2}\pi\), the limits themselves included.

Now let \(m\) be a quite arbitrary (complex) quantity. If we substitute the expression just given for \(u\) in the series
\[1+(mi)u+(mi)^{2}\frac{u^{2}}{1\cdot 2}+(mi)^{3}\frac{u^{3}}{1\cdot 2\cdot 3}+\cdots=e^{mui}\]
and then expand the formula in powers of \(z\), the resulting series, which has the form
\[\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}z^{\alpha}=\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}\sin^{\alpha}u\]
\NFolio{WE86}{257}must by theorem (5, B. of \Go{en-B7-s7}{§ 7}) likewise converge for all those values of \(u\), and the equation
\[e^{mui}=\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}\sin^{\alpha}u\]
must hold.

Having thus established the condition under which this equation holds, we can use any suitable method to find the coefficients \(a_{\alpha}\). For example, since
\[\begin{aligned}\frac{d\sin^{\alpha}u}{du}&=\alpha\sin^{\alpha-1}u\cos u,\\\frac{d^{2}\sin^{\alpha}u}{du^{2}}&=\alpha(\alpha-1)\sin^{\alpha-2}u\cos^{2}u-\alpha\sin^{\alpha}u,\\&=\alpha(\alpha-1)\sin^{\alpha-2}u-\alpha^{2}\sin^{\alpha}u\end{aligned},\]
differentiating the equation twice with respect to \(u\) gives
\[\begin{aligned}-m^{2}e^{mui}&=\sum_{\alpha=0}^{\alpha=+\infty}a_{\alpha}(\alpha(\alpha-1)\sin^{\alpha-2}u-\alpha^{2}\sin^{\alpha}u)\\&=\sum_{\alpha=0}^{\alpha=+\infty}((\alpha+2)(\alpha+1)a_{\alpha+2}\sin^{\alpha}u)-\sum_{\alpha=0}^{\alpha=+\infty}(\alpha^{2}a_{\alpha}\sin^{\alpha}u),\end{aligned}\]
or
\[e^{mui}=\sum_{\alpha=0}^{\alpha=+\infty}\frac{1}{m^{2}}(\alpha^{2}a_{\alpha}-(\alpha+1)(\alpha+2)a_{\alpha+2})\sin^{\alpha}u\]
so that we must have
\[\frac{1}{m^{2}}(\alpha^{2}a_{\alpha}-(\alpha+1)(\alpha+2)a_{\alpha+2})=a_{\alpha},\quad(\alpha=0,1,\cdots+\infty)\]
or
\[a_{\alpha+2}=\frac{\alpha^{2}-m^{2}}{(\alpha+1)(\alpha+2)}a_{\alpha}.\]

\NFolio{WE86}{258}This gives (for \(\nu=0,1,\cdots+\infty\))
\[\begin{aligned}a_{2\nu}&=\frac{\left(\frac{1}{2}m,-1\right)^{\nu}\left(-\frac{1}{2}m,-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{1}{2},+1\right)^{\nu}}\\&=(-1)^{\nu}\frac{(m,-2)^{\nu}(m,+2)^{\nu}}{(2,+2)^{\nu}(1,+2)^{\nu}}\\&=(-1)^{\nu}\frac{(m,-2)^{\nu}(m,+2)^{\nu}}{(1,+1)^{2\nu}},\\a_{2\nu+1}&=\frac{im\left(\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}\left(-\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{3}{2},+1\right)^{\nu}}\\&=(-1)^{\nu}\frac{mi(m-1,-2)^{\nu}(m+1,+2)^{\nu}}{(1,+1)^{2\nu+1}},\end{aligned}\]
for we then have in fact
\[\begin{aligned}\frac{a_{2\nu}}{a_{2\nu-2}}&=-\frac{(m-2(\nu-1))(m+2(\nu-1))}{(2\nu-1)2\nu}=\frac{(2\nu-2)^{2}-m^{2}}{(2\nu-1)2\nu}\\\frac{a_{2\nu+1}}{a_{2\nu-1}}&=-\frac{(m-1-2(\nu-1))(m+1+2(\nu-1))}{2\nu(2\nu+1)}=\frac{(2\nu-1)^{2}-m^{2}}{2\nu(2\nu+1)}\end{aligned}\]
and on substituting the series \(u=\sin u+\cdots\) in the series for \(e^{mui}\) we find \(a_{0}=1\), \(a_{1}=mi\). We have therefore
\[\begin{aligned}\cos mu&=\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{\left(\frac{1}{2}m,-1\right)^{\nu}\left(-\frac{1}{2}m,-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{1}{2},+1\right)^{\nu}}\sin^{2\nu}u\right\}\\&=\sum_{\nu=0}^{\nu=+\infty}\left\{(-1)^{\nu}\frac{(m,-2)^{\nu}(m,+2)^{\nu}}{(1,+1)^{2\nu}}\sin^{2\nu}u\right\}\end{aligned}\tag{101.}\]
\NFolio{WE86}{259}\[\begin{aligned}\sin mu&=m\sum_{\nu=0}^{\nu=+\infty}\left\{\frac{\left(\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}\left(-\frac{1}{2}m-\frac{1}{2},-1\right)^{\nu}}{(1,+1)^{\nu}\left(\frac{3}{2},+1\right)^{\nu}}\sin^{2\nu+1}u\right\}\\&=m\sum_{\nu=0}^{\nu=+\infty}\left\{(-1)^{\nu}\frac{(m-1,-2)^{\nu}(m+1,+2)^{\nu}}{(1,+1)^{2\nu+1}}\sin^{2\nu+1}u\right\}\end{aligned}\tag{102.}\]
for every value of \(m\) and for all real values of \(u\) that lie within or at the ends of the interval from \(-\frac{1}{2}\pi\) to \(+\frac{1}{2}\pi\).

If now we put \(u=\frac{1}{2}\pi\) and substitute \(2m\) for \(m\), then on comparing the resulting expressions for \(\cos m\pi\), \(\sin m\pi\) with formula \Go{en-eq-903-90}{(90)}, in which we put \(u=\frac{1}{2}\), \(y=m\), \(k=-m\) and again \(u=\frac{3}{2}\), \(y=m-\frac{1}{2}\), \(k=-m-\frac{1}{2}\), we get
\[\left\{\begin{aligned}\cos m\pi&=\frac{1}{\left(\frac{1}{2},+1\right)^{+m}\left(\frac{1}{2},+1\right)^{-m}},\\\sin m\pi&=\frac{2m\left(\frac{3}{2},+1\right)^{-1}}{\left(\frac{3}{2},+1\right)^{m-\frac{1}{2}}\left(\frac{3}{2},+1\right)^{-m-\frac{1}{2}}},\end{aligned}\right.\tag{103.}\]
Or, since
\[\begin{aligned}\left(\frac{3}{2},+1\right)^{-1}&=\frac{1}{\frac{3}{2}-1}=2,\\(1,+1)^{m}&=(1,+1)^{\frac{1}{2}}\left(\frac{3}{2},+1\right)^{m-\frac{1}{2}},\\(1,+1)^{-m}&=(1,+1)^{\frac{1}{2}}\left(\frac{3}{2},+1\right)^{-m-\frac{1}{2}}\end{aligned},\]
we have
\[\sin m\pi=\frac{4m(1,+1)^{\frac{1}{2}}(1,+1)^{\frac{1}{2}}}{(1,+1)^{+m}(1,+1)^{-m}}.\tag{104.}\]
\NFolio{WE86}{260}Dividing this equation by \(m\) and then putting \(m=0\), we find
\[\frac{1}{2}\sqrt{\pi}=(1,+1)^{\frac{1}{2}}\tag{105.}\]
and hence
\[\sin m\pi=\frac{m\pi}{(1,+1)^{-m}(1,+1)^{+m}}.\tag{106.}\]

Since (by \Go{en-eq-862-83}{83)}
\[(1,+1)^{m}=\frac{1}{Fc(1+m)}\]
the preceding formulas give
\[\EqKey{en-eq-925-107}\begin{aligned}\sin m\pi&=m\pi Fc(m+1)Fc(1-m)\\&=\pi Fc(m)Fc(1-m),\end{aligned}\tag{107.}\]
\[\sqrt{\pi}=\frac{1}{Fc\left(\frac{1}{2}\right)}\tag{108.}\]
and, since
\[\left(\frac{1}{2},+1\right)^{m}=\frac{Fc\left(\frac{1}{2}\right)}{Fc\left(m+\frac{1}{2}\right)},\]
also
\[\EqKey{en-eq-925-109}\cos m\pi=\pi Fc\left(\frac{1}{2}+m\right)Fc\left(\frac{1}{2}-m\right)\tag{109.}\]
in agreement with \Go{en-eq-925-107}{(107)} if we substitute \(m+\frac{1}{2}\) for \(m\) there.

By the derivation given here all these formulas\Fn{If we take the expressions for \(\sin u\pi\), \(\cos u\pi\) as infinite products for granted, formulas (\Go{en-eq-925-107}{107}, \Go{en-eq-925-109}{109}) follow at once from the expression for \(Fc(u)\).} hold for every real and imaginary value of \(m\).

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Weierstrass wrote these papers in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Functions of a complex variable}
\TermRow{1}{eindeutige Function; eindeutigen Functionen; eindeutig}{single-valued function, single-valued; uniquely}{WE72-71}{2, p.~71. \Go{ref-5}{[5] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-8}{[8] Harkness and Morley}, p.~501 (\emph{one-valued})}
\TermRow{2}{mehrdeutig; mehrdeutige}{many-valued}{WE86-78}{5, p.~78. \Go{ref-8}{[8] Harkness and Morley}, p.~502}
\TermRow{3}{einwerthig; einwerthiger Zweig}{one-valued, one-valued branch}{WE86-89}{5, p.~89. He says \emph{einwerthig} of a branch and \emph{eindeutig} of a function; the two words are kept apart.}
\TermRow{4}{analytische Function; analytischen Functionen}{analytic function}{WE85w-12}{3, p.~12. \Go{ref-13}{[13] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~101}
\TermRow{5}{monogene Function; monogenen Function}{monogenic function}{WE86-78}{5, p.~78. \Go{ref-5}{[5] Forsyth}, p.~25; \Go{ref-8}{[8] Harkness and Morley}, p.~502. The whole that arises from one element by continuation.}
\TermRow{6}{Element}{element}{WE68-311}{1, p.~311. \Go{ref-5}{[5] Forsyth}, p.~22. Of a function: a power series at one point. In the paper of 1868 the entry of a determinant.}
\TermRow{7}{Fortsetzung; Fortsetzungen}{continuation}{WE86-78}{5, p.~78. \Go{ref-8}{[8] Harkness and Morley}, p.~501; \Go{ref-5}{[5] Forsyth}, p.~54}
\TermRow{8}{Zweig}{branch}{WE86-7}{5, p.~7. \Go{ref-8}{[8] Harkness and Morley}, p.~13; \Go{ref-5}{[5] Forsyth}, p.~26}
\TermRow{9}{regulär}{regular}{WE86-1}{5, p.~1. \Go{ref-5}{[5] Forsyth}, p.~52. \emph{Sich regulär verhalten}, to behave regularly: to have finite and continuously changing values near the point.}
\TermRow{10}{rationale Function; rationalen Function}{rational function}{WE85w-5}{3, p.~5. \Go{ref-13}{[13] Whittaker and Watson}, p.~238; \Go{ref-8}{[8] Harkness and Morley}, p.~119}
\TermRow{11}{ganze Function; ganzen Functionen}{entire function; polynomial}{WE68-310}{1, p.~310. \Go{ref-7}{[7] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-13}{[13] Whittaker and Watson}, p.~139 (\emph{integral function}). In the theory of functions an entire function, rational or transcendental. In the papers of 1868 and on Lindemann's theorem always a polynomial.}
\TermRow{12}{ganze rationale Function; rationale ganze Function; ganzen rationalen Functionen}{polynomial}{WE85w-5}{3, p.~5. \Go{ref-13}{[13] Whittaker and Watson}, p.~95; \Go{ref-8}{[8] Harkness and Morley}, p.~101}
\TermRow{13}{transcendente ganze Function; transcendente Function}{transcendental entire function, transcendental function}{WE85w-4}{3, p.~4. \Go{ref-8}{[8] Harkness and Morley}, p.~112 (\emph{transcendental integral function})}
\TermRow{14}{Primfunction; Primfunctionen}{primary function}{WE86-15}{5, p.~15. \Go{ref-5}{[5] Forsyth}, p.~82 (\emph{primary factor}). His word is literally \emph{prime function}: it has one essential singular point and no zero or a single one. In the French translation that he revised (1879) it is \emph{fonction primaire}. Today one says elementary factor.}
\TermRow{15}{Primfactor; Primfactoren}{primary factor}{WE86-26}{5, p.~26. \Go{ref-8}{[8] Harkness and Morley}, p.~502; \Go{ref-5}{[5] Forsyth}, p.~82. The same as a factor of a product.}
\TermRow{16}{wesentliche singuläre Stelle; wesentlichen singulären Stelle}{essential singular point}{WE86-2}{5, p.~2. \Go{ref-8}{[8] Harkness and Morley}, p.~501 (\emph{essential singularity}); \Go{ref-5}{[5] Forsyth}, p.~36 (\emph{essential singularity})}
\TermRow{17}{ausserwesentliche singuläre Stelle; ausserwesentlichen singulären Stellen; ausserwesentlich}{non-essential singular point, non-essential}{WE86-2}{5, p.~2. \Go{ref-8}{[8] Harkness and Morley}, p.~501 (\emph{non-essential singularity}). Now a pole. For functions of several variables there are two kinds; at those of the second kind numerator and denominator vanish together, and today one speaks of points of indeterminacy.}
\TermRow{18}{singuläre Stelle; singulären Stellen}{singular point}{WE85w-18}{3, p.~18. \Go{ref-13}{[13] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~106. He defines it as a point of the boundary of the region of continuity (\Go{en-f-WE86-2}{5, p.~2}).}
\TermRow{19}{Null-Stelle; Null-Stellen; Nullstelle}{zero}{WE86-10}{5, p.~10. \Go{ref-5}{[5] Forsyth}, p.~60; \Go{ref-8}{[8] Harkness and Morley}, p.~26. A new word in 1876; he puts it in quotation marks (\Go{en-f-WE86-10}{5, p.~10}).}
\TermRow{20}{Unendlichkeits-Stelle; Unendlichkeits-Stellen}{infinity}{WE86-155}{5, p.~155. \Go{ref-8}{[8] Harkness and Morley}, p.~502. A point where the function becomes infinite, counted with its multiplicity; also printed as \(\infty\)-\emph{Stelle}.}
\TermRow{21}{Umgebung}{neighborhood}{WE85w-34}{3, p.~34. \Go{ref-7}{[7] Goursat~II}, p.~80; \Go{ref-8}{[8] Harkness and Morley}, p.~503 (\emph{domain}). In \emph{Zur Functionenlehre} he defines it as the largest disc around the point (\Go{en-f-WE86-70}{5, p.~70}).}
\TermRow{22}{in der Nähe}{near}{WE86-69}{5, p.~69. \Go{ref-8}{[8] Harkness and Morley}, p.~502 (\emph{neighbourhood})}
\Subhead{Regions, points, boundaries}
\TermRow{23}{Stelle; Stellen}{point}{WE68-323}{1, p.~323. \Go{ref-8}{[8] Harkness and Morley}, p.~502 (\emph{place}). Also a system of values of several variables.}
\TermRow{24}{Bereich; Bereiches}{region}{WE85w-11}{3, p.~11. \Go{ref-8}{[8] Harkness and Morley}, p.~502}
\TermRow{25}{Theil; Stück; Stücke}{part, piece}{WE68-311}{1, p.~311. A \emph{Stück} is one connected piece of a region.}
\TermRow{26}{Bezirk; Bezirks}{disc; domain}{WE86-1}{5, p.~1. Of one variable the inside of a circle.}
\TermRow{27}{Gebiet; Grössengebiet}{domain}{WE85w-18}{3, p.~18. All values that a variable, or a system of variables, can take.}
\TermRow{28}{Stetigkeitsbereich}{region of continuity}{WE86-1}{5, p.~1. \Go{ref-8}{[8] Harkness and Morley}, p.~503; \Go{ref-5}{[5] Forsyth}, p.~46. The points where the function behaves regularly.}
\TermRow{29}{Geltungsbereich; Geltungsbereichs}{region of validity}{WE86-80}{5, p.~80. Where an expression has a meaning.}
\TermRow{30}{Convergenzbereich; Convergenzbereichs}{region of convergence}{WE86-69}{5, p.~69. \Go{ref-8}{[8] Harkness and Morley}, p.~69. Of a series of rational functions; it can consist of several pieces.}
\TermRow{31}{Convergenzbezirk; Convergenzbezirkes; Convergenzbezirke}{disc of convergence; domain of convergence}{WE86-1}{5, p.~1. \Go{ref-5}{[5] Forsyth}, p.~54 (\emph{circle of convergence}); \Go{ref-8}{[8] Harkness and Morley}, p.~88 (\emph{circle of convergence}). Of a power series: the inside of the circle of convergence, and in several variables the corresponding domain.}
\TermRow{32}{Continuum}{continuum}{WE85w-27}{3, p.~27. A set of points that is open and connected. It is not Cantor's continuum.}
\TermRow{33}{zusammenhangend; zusammenhangendes; zusammenhangenden; zusammenhängend}{connected}{WE86-71}{5, p.~71. \Go{ref-8}{[8] Harkness and Morley}, p.~501}
\TermRow{34}{begrenzt; begrenzter}{with a boundary}{WE86-1}{5, p.~1. Said of a region that is not the whole sphere. It does not mean bounded.}
\TermRow{35}{im Endlichen; im Endlichen liegende; im Endlichen liegenden}{in the finite part, finite}{WE85w-23}{3, p.~23. At a finite distance; \emph{ganz im Endlichen liegend} means bounded.}
\TermRow{36}{Grenze; Begrenzung}{boundary; limit; bound}{WE72-72}{2, p.~72. \Go{ref-13}{[13] Whittaker and Watson}, p.~13}
\TermRow{37}{obere Grenze; untere Grenze; endliche obere Grenze}{least upper bound, greatest lower bound; upper bound}{WE85w-1}{3, p.~1. \Go{ref-8}{[8] Harkness and Morley}, p.~48 (\emph{upper limit}). The exact bound, now supremum and infimum.}
\TermRow{38}{einzelne Stellen; einzelnen Stellen; einzelnen Punkten}{isolated points}{WE72-71}{2, p.~71. \Go{ref-4}{[4] Edgar}, p.~4}
\TermRow{39}{Mannigfaltigkeit}{manifold}{WE86-132}{5, p.~132. \emph{\((2n-2)\)fache Mannigfaltigkeit}: a \((2n-2)\)-fold manifold; the number counts real dimensions.}
\Subhead{Series and products}
\TermRow{40}{Potenzreihe; Potenzreihen}{power series}{WE85w-4}{3, p.~4. \Go{ref-13}{[13] Whittaker and Watson}, p.~31; \Go{ref-8}{[8] Harkness and Morley}, p.~502}
\TermRow{41}{gleichmässig; gleichmässig convergent; gleichförmig}{uniformly, uniformly convergent}{WE85w-1}{3, p.~1. \Go{ref-13}{[13] Whittaker and Watson}, p.~46; \Go{ref-8}{[8] Harkness and Morley}, p.~502}
\TermRow{42}{unbedingt; unbedingt convergent}{unconditionally, unconditionally convergent}{WE85w-6}{3, p.~6. \Go{ref-8}{[8] Harkness and Morley}, p.~503. The sum does not depend on the order of the terms.}
\TermRow{43}{bedingt; bedingt convergent}{conditionally, conditionally convergent}{WE86-14}{5, p.~14. \Go{ref-13}{[13] Whittaker and Watson}, p.~18}
\TermRow{44}{beständig convergirend; beständig convergirende; beständig convergent}{everywhere convergent}{WE85w-4}{3, p.~4. For every finite value of the variable.}
\TermRow{45}{Convergenz; convergent; convergirt; Divergenz}{convergence, convergent, to converge, divergence}{WE85w-35}{3, p.~35. \Go{ref-13}{[13] Whittaker and Watson}, p.~13; \Go{ref-8}{[8] Harkness and Morley}, p.~62}
\TermRow{46}{Reihe; Reihen}{series; sequence}{WE68-310}{1, p.~310. \Go{ref-13}{[13] Whittaker and Watson}, p.~16. He has one word for both.}
\TermRow{47}{Glied; Glieder}{term}{WE68-311}{1, p.~311}
\TermRow{48}{Anfangsglied}{initial term}{WE68-317}{1, p.~317}
\TermRow{49}{Kugelfunctionen; Kugelfunction}{spherical functions}{WE85w-12}{3, p.~12. \Go{ref-13}{[13] Whittaker and Watson}, p.~330 (\emph{spherical harmonics}). \(\mathrm{P}^{(n)}(x)\) are Legendre's polynomials.}
\TermRow{50}{Entwickelung; Entwicklung; entwickeln}{expansion, to expand}{WE85w-12}{3, p.~12. \Go{ref-13}{[13] Whittaker and Watson}, p.~37; \Go{ref-8}{[8] Harkness and Morley}, p.~98}
\TermRow{51}{Aggregat}{aggregate}{WE68-312}{1, p.~312. A sum of products.}
\TermRow{52}{unendliches Product; unendlicher Producte; Producte}{infinite product, product}{WE86-15}{5, p.~15. \Go{ref-13}{[13] Whittaker and Watson}, p.~32}
\TermRow{53}{Hülfssatz}{lemma}{WE68-321}{1, p.~321}
\Subhead{Functions of real variables}
\TermRow{54}{willkürliche Function; willkürlicher Functionen; willkürlich}{arbitrary function, arbitrary}{WE85w-23}{3, p.~23. Fourier's and Dirichlet's word for a function that is not given by one expression.}
\TermRow{55}{stetig; stetige; continuirlich; continuirliche}{continuous}{WE72-72}{2, p.~72. \Go{ref-13}{[13] Whittaker and Watson}, p.~42; \Go{ref-4}{[4] Edgar}, p.~4}
\TermRow{56}{Differentialquotient; Differentialquotienten}{differential quotient}{WE72-71}{2, p.~71. \Go{ref-4}{[4] Edgar}, p.~4. The derivative, seen as a quotient.}
\TermRow{57}{Ableitung; Ableitungen}{derivative}{WE68-311}{1, p.~311. \Go{ref-13}{[13] Whittaker and Watson}, p.~439; \Go{ref-4}{[4] Edgar}, p.~4}
\TermRow{58}{Mittelwerth}{mean value}{WE85w-2}{3, p.~2. \Go{ref-6}{[6] Goursat}, p.~8. A value between the least and the greatest, not an average.}
\TermRow{59}{absoluter Betrag; absoluten Betrage; absolute Betrag}{absolute value}{WE68-314}{1, p.~314. \Go{ref-4}{[4] Edgar}, p.~5; \Go{ref-8}{[8] Harkness and Morley}, p.~501}
\TermRow{60}{Intervall; Intervalle}{interval}{WE72-71}{2, p.~71. \Go{ref-13}{[13] Whittaker and Watson}, p.~42}
\TermRow{61}{unendlich klein; unendlich gross}{infinitely small, infinitely large}{WE85w-4}{3, p.~4. ``Unendlich klein werden'' is his way of saying that something tends to 0.}
\TermRow{62}{beliebig klein}{arbitrarily small}{WE85w-3}{3, p.~3}
\TermRow{63}{Fourier'sche Reihe; Fourier'schen Reihe}{Fourier series}{WE85w-18}{3, p.~18. \Go{ref-13}{[13] Whittaker and Watson}, p.~158}
\TermRow{64}{sich ... anschliesst; anschliesst; anschliessen}{to approximate}{WE85w-7}{3, p.~7. \emph{Sich genau anschliessen}, to follow the function closely.}
\Subhead{Functions of several variables}
\TermRow{65}{Vorbereitungssatz}{preparation theorem}{WE86-107}{5, p.~107. The name of the theorem in every language comes from this heading.}
\TermRow{66}{Werthsystem; Werthsysteme; Werthsystemen}{system of values}{WE85w-28}{3, p.~28}
\TermRow{67}{theilbar; Theiler; Divisor; gemeinschaftlicher Theiler; gemeinschaftlichen Theiler}{divisible, divisor, common divisor}{WE68-311}{1, p.~311. \Go{ref-11}{[11] Reid}, p.~20; \Go{ref-9}{[9] Mathews}, p.~13. Also of power series and of forms.}
\TermRow{68}{Periodensystem; Periodensysteme}{system of periods}{WE86-165}{5, p.~165. The \(n\) quantities that can be added together to the \(n\) variables.}
\TermRow{69}{primitives; primitive Periode; primitiver}{primitive}{WE85w-22}{3, p.~22}
\TermRow{70}{Integrabilitätsbedingungen}{conditions of integrability}{WE86-140}{5, p.~140}
\TermRow{71}{unabhängig; von einander unabhängig}{independent}{WE68-335}{1, p.~335}
\Subhead{Bilinear forms and determinants}
\TermRow{72}{bilineare Form; bilinearen Formen}{bilinear form}{WE68-310}{1, p.~310}
\TermRow{73}{quadratische Form; quadratischen Formen}{quadratic form}{WE68-310}{1, p.~310. \Go{ref-9}{[9] Mathews}, p.~58; \Go{ref-12}{[12] Smith}, p.~212}
\TermRow{74}{Formen-Paar; Formen-Paare}{pair of forms}{WE68-312}{1, p.~312}
\TermRow{75}{Elementar-Theiler; Elementar-Theilern}{elementary divisor}{WE68-311}{1, p.~311. English books about 1900 say invariant-factor, which now means something else.}
\TermRow{76}{Unter-Determinante; Unter-Determinanten; partiellen Determinanten}{minor, partial determinant}{WE68-311}{1, p.~311. \Go{ref-1}{[1] Chrystal}, p.~280. \emph{Partielle Determinante} is his first, longer name.}
\TermRow{77}{Horizontal-Reihe; Vertical-Reihe}{row, column}{WE68-315}{1, p.~315. \Go{ref-1}{[1] Chrystal}, p.~173}
\TermRow{78}{Determinante; Determinanten}{determinant}{WE68-310}{1, p.~310. \Go{ref-10}{[10] Netto, tr. Cole}, p.~153; \Go{ref-1}{[1] Chrystal}, p.~489}
\TermRow{79}{Substitution; Substitutionen; Umgestaltung; Transformation}{substitution, transformation}{WE68-312}{1, p.~312}
\TermRow{80}{Zerfällung}{decomposition}{WE68-312}{1, p.~312. Into factors.}
\TermRow{81}{singulären Falle; singulärer Fall}{singular case}{WE68-310}{1, p.~310. The determinant vanishes identically.}
\TermRow{82}{Partial-Brüche; Partial-Brüchen}{partial fractions}{WE68-315}{1, p.~315. \Go{ref-13}{[13] Whittaker and Watson}, p.~238}
\TermRow{83}{Exponent}{exponent}{WE68-311}{1, p.~311. \Go{ref-11}{[11] Reid}, p.~28}
\Subhead{Algebraic numbers and the number \(\pi\)}
\TermRow{84}{algebraische Zahl; algebraische Zahlen; algebraischen Zahlen}{algebraic number}{WE85b-1067}{4, p.~1067. \Go{ref-11}{[11] Reid}, p.~42; \Go{ref-3}{[3] Dickson~I}, p.~86}
\TermRow{85}{ganze algebraische Zahl; ganze algebraische Zahlen}{algebraic integer}{WE85b-1075}{4, p.~1075. \Go{ref-11}{[11] Reid}, p.~157. He takes the word from Kronecker and explains it.}
\TermRow{86}{transcendente Zahl}{transcendental number}{WE85b-1073}{4, p.~1073}
\TermRow{87}{Ludolph'sche Zahl; Ludolph'schen Zahl}{Ludolph's number}{WE85b-1067}{4, p.~1067. The number \(\pi\), after Ludolph van Ceulen, who calculated it to thirty-five places.}
\TermRow{88}{Quadratur des Kreises}{quadrature of the circle}{WE85b-1067}{4, p.~1067}
\TermRow{89}{Exponentialfunction; Exponentialgrösse; Exponentialgrössen}{exponential function, exponential quantity}{WE85b-1068}{4, p.~1068. \Go{ref-13}{[13] Whittaker and Watson}, p.~580. The \emph{Exponentialgrösse} is the single number \(e^{x}\) with a given argument.}
\TermRow{90}{Zahlcoefficienten; ganzzahlige; ganzzahligen Coefficienten}{numerical coefficients, integral, integral coefficients}{WE85b-1074}{4, p.~1074}
\TermRow{91}{irreductibel; irreductible; irreductiblen}{irreducible}{WE85b-1083}{4, p.~1083. \Go{ref-2}{[2] Dickson, \emph{Equations}}, p.~46; \Go{ref-10}{[10] Netto, tr. Cole}, p.~174}
\TermRow{92}{Discriminante}{discriminant}{WE85b-1079}{4, p.~1079. \Go{ref-11}{[11] Reid}, p.~221}
\Subhead{The analytic factorials}
\TermRow{93}{analytische Facultät; analytischen Facultäten; Facultät; Facultäten}{analytic factorial, factorial}{WE86-III}{5, p.~III. Kramp's word (1799) for a product of factors in arithmetic progression, and for the function that is to stand in its place when the number of factors is not whole.}
\TermRow{94}{Factorielle}{\emph{factorielle}}{WE86-193}{5, p.~193. He proposes this French word for a function of his own, \(Fc(u)=\frac{1}{\Gamma(u)}\).}
\TermRow{95}{Basis; Differenz}{base, difference}{WE86-185}{5, p.~185. The parts of a factorial \(u^{y|x}\): base \(u\), difference \(x\), exponent \(y\).}
\TermRow{96}{Grundgleichungen; Fundamentalgleichung}{fundamental equations}{WE86-188}{5, p.~188}
\TermRow{97}{Differenzen-Gleichung; Differenzengleichung}{difference equation}{WE86-204}{5, p.~204}
\Subhead{Words of general use}
\TermRow{98}{Functionenlehre; Functionentheorie; Theorie der Functionen}{theory of functions}{WE86-III}{5, p.~III. \Go{ref-8}{[8] Harkness and Morley}, p.~18}
\TermRow{99}{Function; Functionen}{function}{WE68-310}{1, p.~310}
\TermRow{100}{Grösse; Grössen; Größe}{quantity}{WE68-336}{1, p.~336. \Go{ref-8}{[8] Harkness and Morley}, p.~17; \Go{ref-4}{[4] Edgar}, p.~6. A number, real or complex.}
\TermRow{101}{Veränderliche; Veränderlichen; Argument}{variable, argument}{WE68-310}{1, p.~310. \Go{ref-13}{[13] Whittaker and Watson}, p.~42}
\TermRow{102}{Satz; Lehrsatz}{theorem}{WE68-312}{1, p.~312}
\TermRow{103}{Beweis; beweisen}{proof, to prove}{WE68-314}{1, p.~314}
\TermRow{104}{Voraussetzung; Annahme}{assumption}{WE68-315}{1, p.~315}
\TermRow{105}{Bedingung}{condition}{WE68-327}{1, p.~327}
\TermRow{106}{Coefficient; Coefficienten; Coëfficienten}{coefficient}{WE68-310}{1, p.~310}
\TermRow{107}{ganze Zahl; ganzen Zahl; ganze Zahlen; ganzen Zahlen}{integer}{WE68-314}{1, p.~314. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{108}{Abhandlung; Abhandlungen}{paper}{WE68-310}{1, p.~310}
\TermRow{109}{Mittheilung}{communication}{WE85b-1067}{4, p.~1067}
\TermRow{110}{im Allgemeinen}{in general}{WE85w-20}{3, p.~20. With the exception of special cases.}
\TermRow{111}{nothwendig und hinreichend; hinreichende; nothwendige}{necessary and sufficient, sufficient, necessary}{WE68-325}{1, p.~325}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. In place of paper~2 the English part gives a link to the translation in G.~A.~Edgar's anthology. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Bilinear and quadratic forms}
\KSym{WE68-310}{1, p.~310}{\(P,\ Q,\ [P,Q]\)}{The brackets denote the determinant of \(pP+qQ\). Its entries are \(pA_{\alpha\beta}+qB_{\alpha\beta}\), with \(p,q\) indeterminate.}
\KSym{WE68-311}{1, p.~311}{\(l,\ l',\ l'',\ \ldots,\ l^{(\varkappa)}\)}{Fix a linear factor \(ap+bq\). The greatest power dividing every minor of order \(n-\varkappa\) has exponent \(l^{(\varkappa)}\). Thus \(l^{(0)}=l\) is the exponent in the determinant itself.}
\KSym{WE68-311}{1, p.~311}{\(e,\ e',\ e'',\ \ldots\)}{The successive differences \(l-l',l'-l'',\ldots\), down to the last positive difference. The powers \((ap+bq)^e,(ap+bq)^{e'},\ldots\) are the elementary divisors for this factor.}
\KSym{WE68-314}{1, p.~314}{\(\varphi,\ \psi,\ S\)}{Weierstrass puts \(\varphi=gP+hQ,\ \psi=g'P+h'Q\). Then \(S\) is the determinant of \(s\varphi-\psi\), with \(p=gs-g'\) and \(q=hs-h'\).}
\KSym{WE68-315}{1, p.~315}{\(S^{(\varkappa)}\)}{Delete the first \(\varkappa\) rows and the first \(\varkappa\) columns of \(S\) and take the determinant that remains. The definition continues on \Go{en-f-WE68-316}{1, p.~316}.}
\Subhead{Real functions and exponential sums}
\KSym{WE72-72}{2, p.~72}{\(a,\ b,\ \alpha_m,\ x_{m+1}\)}{In the cosine series \(a^n\) multiplies the argument \(x\pi\), and \(b^n\) multiplies the cosine. Weierstrass chooses the integer \(\alpha_m\) so that \(x_{m+1}=a^m x_0-\alpha_m\) lies in \((-\tfrac12,\tfrac12]\). See also \Go{en-f-WE86-98}{5, p.~98}.}
\KSym{WE85w-2}{3, p.~2}{\(\omega,\ F(x,k),\ \operatorname{Lim}_{k=0}\)}{Here \(\omega=\int_0^\infty\psi(u)\,du\). In (2) the kernel is \(\psi((u-x)/k)/(2k\omega)\). Its integral against \(f(u)\) is \(F(x,k)\). The limit in (3) is taken as \(k\) tends to zero through positive values.}
\KSym{WE85w-5}{3, p.~5}{\(G_\nu(x),\ f_\nu(x)\)}{The polynomial \(G_\nu\) approximates \(f\) on the interval from \(-a_\nu\) to \(a_\nu\). Taking \(f_0=G_1\) and \(f_\nu=G_{\nu+1}-G_\nu\) gives a series with partial sums \(G_{n+1}\).}
\KSym{WE85b-1075}{4, p.~1075}{\(x^\nu+A_1x^{\nu-1}+\cdots+A_\nu=0\)}{In the note on Kronecker's terminology, a root is an algebraic number if the \(A_i\) are rational, an algebraic integer if the \(A_i\) are integers. The leading coefficient is \(1\) in both cases.}
\KSym{WE85b-1083}{4, p.~1083}{\(N_\varrho,\ X_\varrho\)}{At the end of II the coefficients \(N_\varrho\) of the exponentials are rational. In III the \(X_\varrho\) may be algebraic. The exponents \(x_\varrho\) are distinct algebraic numbers.}
\Subhead{Functions of one complex variable}
\KSym{WE86-1}{5, p.~1}{\(\mathfrak{P}(x\,|\,a),\ \mathfrak{P}(x-a)\)}{A power series in \(x-a\). The vertical stroke calls attention to the center of the circle of convergence. Different occurrences of the sign may stand for different series.}
\KSym{WE86-1}{5, p.~1}{\(x-\infty\)}{Weierstrass gives this sign the meaning \(1/x\). Thus a series about infinity is a series in \(1/x\). He uses the convention for each variable separately on \Go{en-f-WE86-128}{5, p.~128}.}
\KSym{WE86-10}{5, p.~10}{\(a_1,a_2,\ldots,\quad G(x)e^{\overline{G}(x)}\)}{A zero of order \(\mu\) occurs \(\mu\) times in the list. The bar in this formula denotes another entire function, freely chosen. Its exponential leaves the list of zeros unchanged.}
\KSym{WE86-18}{5, p.~18}{\(E(x,m)\)}{\(E(x,0)=1-x\). For \(m>0\) multiply \(1-x\) by \(\exp(x+x^2/2+\cdots+x^m/m)\). The factor for the zero \(a_\nu\ne0\) is \(E(x/a_\nu,m_\nu)\) (\Go{en-f-WE86-24}{5, p.~24}).}
\KSym{WE86-55}{5, p.~55}{\(a_\nu,\ f_\nu(x)\)}{The points \(a_\nu\) are now distinct. Each \(f_\nu\) is rational, has its only pole at \(a_\nu\) and vanishes at infinity. The sought function \(F\) has \(F-f_\nu\) regular at \(a_\nu\) (\Go{en-f-WE86-56}{5, p.~56}).}
\KSym{WE86-70}{5, p.~70}{\(\rho,\ R,\ |x-a|<R\)}{A radius \(\rho\) on which the uniform convergence condition holds can be chosen in many ways. The upper bound \(R\) of these radii fixes the open disc which Weierstrass calls the neighborhood of \(a\) for this series.}
\KSym{WE86-103}{5, p.~103}{\(m_n,\ \psi(x)\)}{In Tannery's letter the \(m_n\) are positive integers tending to infinity. The successive partial sums of \(\psi(x)\) are \((1+x^{m_n})/(1-x^{m_n})\).}
\Subhead{Functions of several variables}
\KSym{WE86-107}{5, p.~107}{\(F_0(x),\ F_1(x,x_1,\ldots,x_n)\)}{\(F_0(x)=F(x,0,\ldots,0)\), and \(F_1=F_0-F\). The minus sign matters in the expansion on \Go{en-f-WE86-108}{5, p.~108}.}
\KSym{WE86-109}{5, p.~109}{\(m\)}{The lowest exponent of \(x\) with nonzero coefficient in \(F_0(x)\), when \(F_0\) does not vanish identically. It gives the degree of the equation on \Go{en-f-WE86-112}{5, p.~112}.}
\KSym{WE86-113}{5, p.~113}{\((x,x_1,\ldots,x_n)_\lambda\)}{The sum of all the terms of total degree \(\lambda\) in \(F\). Weierstrass writes \(\mu\) for the least degree with a nonzero sum.}
\KSym{WE86-130}{5, p.~130}{\(\mathfrak{P}_0,\ \mathfrak{P}_1\)}{In the local quotient for \(f\), the subscript \(0\) marks the denominator and \(1\) the numerator. The two series are taken without a common factor vanishing at the point.}
\KSym{WE86-165}{5, p.~165}{\((P_1,P_2,\ldots,P_n)\)}{One system of periods. The additions \(u_\alpha\mapsto u_\alpha+P_\alpha\) are made together. For a many-valued function the equality concerns the whole set of values.}
\KSym{WE86-167}{5, p.~167}{\(r\)}{The largest number of systems of periods linearly independent over the real numbers. Each system of \(n\) complex numbers supplies \(2n\) real coordinates (\Go{en-f-WE86-166}{5, p.~166}).}
\Subhead{Analytic factorials}
\KSym{WE86-185}{5, p.~185}{\(f(u,x,y),\ [u]^y\)}{For a positive integer \(y\) the factors are \(u,u+x,\ldots,u+(y-1)x\). The note gives Vandermonde's sign \([u]^y\) for the case \(x=-1\).}
\KSym{WE86-186}{5, p.~186}{\(u^{y|x}\)}{Kramp's sign for the proposed extension of this product. \(u\) is the base, \(x\) the difference and \(y\) the exponent. The ordinary power is the case \(x=0\) in (e) on \Go{en-f-WE86-185}{5, p.~185}.}
\KSym{WE86-192}{5, p.~192}{\(\Gamma(u),\ \Pi(u-1)\)}{Legendre's sign and Gauss's sign for the same function. The shift of the argument is part of the correspondence.}
\KSym{WE86-193}{5, p.~193}{\(Fc(u)\)}{The name \emph{factorielle} belongs here to the reciprocal gamma function. Its equation (8) is \(Fc(u)=u\,Fc(u+1)\) (\Go{en-f-WE86-194}{5, p.~194}).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 30 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-WE68-311}{1, p.~311}{\(\ldots(ap+b\Hl{g})^{e^{(r-1)}}\)}{\(\ldots(ap+b\Hl{q})^{e^{(r-1)}}\)}{the letter \(q\), as in the other factors}
\Mis{2}{or-f-WE68-312}{1, p.~312}{\(\displaystyle =\sum_{\gamma}k_{1\gamma}\Hl{v_1}\ldots y_n=\sum_{\gamma}k_{n\gamma}\)}{\(\displaystyle =\sum_{\gamma}k_{1\gamma}\Hl{v_{\gamma}}\ldots y_n=\sum_{\gamma}k_{n\gamma}\)}{so in (16), p.~\Go{en-f-WE68-314}{314}, and (63), p.~\Go{en-f-WE68-326}{326}}
\Mis{3}{or-f-WE68-312}{1, p.~312}{\(\displaystyle k_{1\gamma}v_1\ldots y_n=\sum_{\gamma}k_{n\gamma}\Hl{u_{\gamma}}\)}{\(\displaystyle k_{1\gamma}v_1\ldots y_n=\sum_{\gamma}k_{n\gamma}\Hl{v_{\gamma}}\)}{so in (16), p.~\Go{en-f-WE68-314}{314}, and (63), p.~\Go{en-f-WE68-326}{326}}
\Mis{4}{or-f-WE68-312}{1, p.~312}{\(\Hl{h_{nn}}\)}{\(\Hl{k_{nn}}\)}{so in (12), p.~\Go{en-f-WE68-313}{313}}
\Mis{5}{or-f-WE68-313}{1, p.~313}{\(\ldots(ap+bq)^{\Hl{l^{(r)}}}\)}{\(\ldots(ap+bq)^{\Hl{l^{(r-1)}}}\)}{from (4), p.~\Go{en-f-WE68-311}{311}; \(l^{(r)}=0\)}
\Mis{6}{or-f-WE68-313}{1, p.~313}{\((ap+\Hl{k}q)^{l}\)}{\((ap+\Hl{b}q)^{l}\)}{}
\MisW{7}{or-f-WE68-314}{1, p.~314}{so bestimmt \Hl{worden}, daß durch die}{so bestimmt \Hl{werden}, daß durch die}{}
\Mis{8}{or-f-WE68-316}{1, p.~316}{\(=S''\Hl{S_{\alpha\beta}''}S_{\alpha\beta}'''\)}{\(=S''S_{\alpha\beta}'''\)}{from (28); one factor too many}
\Mis{9}{or-f-WE68-316}{1, p.~316}{\(\displaystyle +\frac{S_{\alpha 2}'\Hl{S_{\beta 2}'}}{S'S''}+\frac{S_{\alpha 3}''S_{3\beta}''}{S''S'''}\)}{\(\displaystyle +\frac{S_{\alpha 2}'\Hl{S_{2\beta}'}}{S'S''}+\frac{S_{\alpha 3}''S_{3\beta}''}{S''S'''}\)}{so in (28)}
\Mis{10}{or-f-WE68-317}{1, p.~317}{\(=\Hl{S_{32}''}\xi_3+S_{34}''\xi_4\ldots\)}{\(=\Hl{S_{33}''}\xi_3+S_{34}''\xi_4\ldots\)}{from (29); \(S_{32}''=0\) by the definition on p.~\Go{en-f-WE68-316}{316}}
\Mis{11}{or-f-WE68-318}{1, p.~318}{\(\displaystyle =\frac{1}{\sqrt{C_{\lambda}}}(\Hl{C_{\varkappa\lambda\nu}}\xi_{\varkappa}\ldots+C_{n\lambda\mu}\)}{\(\displaystyle =\frac{1}{\sqrt{C_{\lambda}}}(\Hl{C_{\varkappa\lambda\mu}}\xi_{\varkappa}\ldots+C_{n\lambda\mu}\)}{the index of \(X_{\lambda\mu}\) is \(\mu\)}
\Mis{12}{or-f-WE68-318}{1, p.~318}{\(X_{\lambda\mu}Y_{\lambda\nu}(\Hl{6}-c_{\lambda})^{\mu+\nu-e_{\lambda}}\)}{\(X_{\lambda\mu}Y_{\lambda\nu}(\Hl{s}-c_{\lambda})^{\mu+\nu-e_{\lambda}}\)}{so in (33)}
\Mis{13}{or-f-WE68-318}{1, p.~318}{nur auf \Hl{diejenige} Werthe von \(\lambda\)}{nur auf \Hl{diejenigen} Werthe von \(\lambda\)}{}
\Mis{14}{or-f-WE68-318}{1, p.~318}{\(\lambda\) ausdehnt, \Hl{füu} welche \(c_{\lambda}=c\)}{\(\lambda\) ausdehnt, \Hl{für} welche \(c_{\lambda}=c\)}{}
\Mis{15}{or-f-WE68-319}{1, p.~319}{\((\Hl{h}=1\ldots\varrho)\)}{\((\Hl{\lambda}=1\ldots\varrho)\)}{\(h\) is a fixed constant; the index is \(\lambda\)}
\Mis{16}{or-f-WE68-320}{1, p.~320}{\(\displaystyle \frac{\partial(gP+hQ)}{\partial \Hl{C_{\lambda\mu}}}=Y_{\lambda\mu}\)}{\(\displaystyle \frac{\partial(gP+hQ)}{\partial \Hl{X_{\lambda\mu}}}=Y_{\lambda\mu}\)}{so in the equation before (48)}
\Mis{17}{or-f-WE68-320}{1, p.~320}{\(\displaystyle \frac{\partial(gP+hQ)}{\partial C_{\lambda\mu}}=\Hl{Y_{\lambda\mu}}\)}{\(\displaystyle \frac{\partial(gP+hQ)}{\partial C_{\lambda\mu}}=\Hl{Y_{\lambda\nu}}\)}{with \(\mu+\nu+1=e_{\lambda}\); so in the equation before (48)}
\Mis{18}{or-f-WE68-320}{1, p.~320}{\(\displaystyle =\frac{\partial(gP+hQ)}{\partial \Hl{Y_{\lambda\mu}}}=\sum_{\beta}\)}{\(\displaystyle =\frac{\partial(gP+hQ)}{\partial \Hl{Y_{\lambda\nu}}}=\sum_{\beta}\)}{so in (46)}
\Mis{19}{or-f-WE68-321}{1, p.~321}{die \Hl{Determiuanten} \([\overline{P}, \overline{Q}]\), \([P, Q]\)}{die \Hl{Determinanten} \([\overline{P}, \overline{Q}]\), \([P, Q]\)}{}
\Mis{20}{or-f-WE68-322}{1, p.~322}{\(k_{r+1}\Hl{x_{r+1}\ldots+k_nx_n}, y_{\beta}'\)}{\(k_{r+1}\Hl{y_{r+1}\ldots+k_ny_n}, y_{\beta}'\)}{from (51)}
\Mis{21}{or-f-WE68-323}{1, p.~323}{\(\xi_{r+1}\ldots\xi_n'=-k_n\Hl{\eta_r+\eta_n}\)}{\(\xi_{r+1}\ldots\xi_n'=-k_n\Hl{\xi_r+\xi_n}\)}{as in the terms before}
\Mis{22}{or-f-WE68-323}{1, p.~323}{\(\displaystyle \sum_{\alpha\beta}\frac{\Hl{S_{\alpha\beta}^{(r)}}}{R^{(r)}}h_{\alpha}k_{\beta}\)}{\(\displaystyle \sum_{\alpha\beta}\frac{\Hl{S_{\alpha\beta}^{(r-1)}}}{R^{(r)}}h_{\alpha}k_{\beta}\)}{from (58), divided by \(R^{(r)}\)}
\Mis{23}{or-f-WE68-325}{1, p.~325}{\(v_1\ldots \Hl{v_{\varrho}}\)}{\(v_1\ldots \Hl{v_n}\)}{\(P'\), \(Q'\) contain \(v_1\ldots v_n\)}
\Mis{24}{or-f-WE68-325}{1, p.~325}{\(X_{1\mu}=\Hl{Y_{1\mu}}\)}{\(X_{1\mu}=\Hl{U_{1\mu}, Y_{1\mu}=V_{1\mu}}\)}{\(P\), \(Q\) go over into (60) when \(X\), \(Y\) are replaced by \(U\), \(V\)}
\Mis{25}{or-f-WE68-325}{1, p.~325}{\(X_{2\mu}=\Hl{Y_{2\mu}}\)}{\(X_{2\mu}=\Hl{U_{2\mu}, Y_{2\mu}=V_{2\mu}}\)}{as in the line before}
\Mis{26}{or-f-WE68-325}{1, p.~325}{\(X_{\varrho\mu}=\Hl{Y_{\varrho\mu}}\)}{\(X_{\varrho\mu}=\Hl{U_{\varrho\mu}, Y_{\varrho\mu}=V_{\varrho\mu}}\)}{as in the lines before}
\Mis{27}{or-f-WE68-327}{1, p.~327}{\(e_1\ldots \Hl{e_r}\)}{\(e_1\ldots \Hl{e_{\varrho}}\)}{so in (66)}
\Mis{28}{or-f-WE68-328}{1, p.~328}{\([P_{\lambda}, Q_{\lambda}]=\prod_{\lambda}(a_{\lambda}p+b_{\lambda}\)}{\([P_{\lambda}, Q_{\lambda}]=\Hl{\pm}\prod_{\lambda}(a_{\lambda}p+b_{\lambda}\)}{The sign \(\pm\) of (68) is missing: a single block with \(e_{\lambda}=2\) gives \(-u^{2}\). The elementary divisors are not affected.}
\Mis{29}{or-f-WE68-329}{1, p.~329}{\(\varrho-\varkappa=\varrho-r+(r-\Hl{k})\)}{\(\varrho-\varkappa=\varrho-r+(r-\Hl{\varkappa})\)}{from the left side}
\Mis{30}{or-f-WE68-330}{1, p.~330}{\(\Hl{\geqq} l^{(\varkappa-1)}+l^{(\varkappa+1)}\)}{\(\Hl{\leqq} l^{(\varkappa-1)}+l^{(\varkappa+1)}\)}{from the line before}
\Mis{31}{or-f-WE68-331}{1, p.~331}{\(\displaystyle \lambda)'\frac{\partial(gP+hQ)}{\Hl{d}y_{\beta}}\)}{\(\displaystyle \lambda)'\frac{\partial(gP+hQ)}{\Hl{\partial}y_{\beta}}\)}{so in (48)}
\Mis{32}{or-f-WE68-331}{1, p.~331}{in der \Hl{\(1\)ten} Potenz enthält, und}{in der \Hl{\(l\)ten} Potenz enthält, und}{the letter, not the figure: \(r=l\) follows}
\Mis{33}{or-f-WE68-331}{1, p.~331}{\([P, Q]\) mindestens \Hl{\(1\)mal} als Factor}{\([P, Q]\) mindestens \Hl{\(l\)mal} als Factor}{the letter, not the figure}
\Mis{34}{or-f-WE68-331}{1, p.~331}{in derselben \Hl{\(1\)mal} als Factor}{in derselben \Hl{\(l\)mal} als Factor}{the letter, not the figure: \(l>1\) follows}
\MisW{35}{or-f-WE68-333}{1, p.~333}{schon im §. \Hl{4} bemerkt worden, wenn}{schon im §. \Hl{3} bemerkt worden, wenn}{the remark stands in §. 3, on p.~\Go{en-f-WE68-326}{326}}
\Mis{36}{or-f-WE68-334}{1, p.~334}{\(u_1\ldots \Hl{u_{\varrho}}\)}{\(u_1\ldots \Hl{u_n}\)}{there are \(n\) quantities \(u\); \(\varrho\) is the number of elementary divisors}
\Mis{37}{or-f-WE68-334}{1, p.~334}{\(\displaystyle x_{\alpha}=\Hl{\sum}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha\)}{\(\displaystyle x_{\alpha}=\Hl{\sum_{\lambda}}\sum_{(\mu=0\ldots e_{\lambda}-1)}(\alpha\)}{the \(\lambda\) under the first sum is missing; so in (81)}
\Mis{38}{or-f-WE68-336}{1, p.~336}{\(\displaystyle =\sum_{\beta}\Hl{(\beta,\alpha)}X_{\beta}\)}{\(\displaystyle =\sum_{\beta}\Hl{(\alpha,\beta)}X_{\beta}\)}{from (81), as in (73): the first index belongs to \(x\), the second to \(X\)}
\Mis{39}{or-f-WE68-336}{1, p.~336}{\(\Hl{(l-1)}\)}{\(\Hl{(n-l+1)}\)}{the order is the number of rows; so on p.~\Go{en-f-WE68-331}{331}, before and after (74)}
\Mis{40}{or-f-WE85w-8}{3, p.~8}{tritt der \Hl{Ubelstand} ein, dass aus}{tritt der \Hl{Übelstand} ein, dass aus}{}
\Mis{41}{or-f-WE85w-12}{3, p.~12}{\(c_{n,0}\mathrm{P}^{(n)}\Hl{x}+c_{n,1}\mathrm{P}^{(n-2)}\)}{\(c_{n,0}\mathrm{P}^{(n)}\Hl{(x)}+c_{n,1}\mathrm{P}^{(n-2)}\)}{}
\Mis{42}{or-f-WE85w-16}{3, p.~16}{\(|\Hl{P^{(\nu)}}(x)|\leqq R^{\nu}\)}{\(|\Hl{\mathrm{P}^{(\nu)}}(x)|\leqq R^{\nu}\)}{italic instead of upright: the spherical function \(\mathrm{P}^{(\nu)}(x)\), as everywhere else}
\MisW{43}{or-f-WE85w-27}{3, p.~27}{\Hl{\(\overline{\chi}(x)\)} sich auf die Einheit reducirt.}{\Hl{\(\overline{\chi}(x,n)\)} sich auf die Einheit reducirt.}{the function defined in (34.)}
\Mis{44}{or-f-WE85w-29}{3, p.~29}{\(-1\leqq u_1\leqq 1,\ldots-1\leqq u_n\Hl{<}1)\)}{\(-1\leqq u_1\leqq 1,\ldots-1\leqq u_n\Hl{\leqq}1)\)}{as for \(u_1\); on p.~\Go{en-f-WE85w-30}{30} the integrals run from \(x_n-\delta\) to \(x_n+\delta\)}
\Mis{45}{or-f-WE85w-35}{3, p.~35}{\(\displaystyle \sum_{\mu=r+1}^{\infty}|f_{\Hl{u}}|<\sum_{\mu=r+1}^{\infty}\)}{\(\displaystyle \sum_{\mu=r+1}^{\infty}|f_{\Hl{\mu}}|<\sum_{\mu=r+1}^{\infty}\)}{the summation letter; so in the formulas before}
\MisW{46}{or-f-WE85w-37}{3, p.~37}{Functionen von \Hl{\(x_1\), \(\ldots\) \(x_n\)} werden, und}{Functionen von \Hl{\(x_1'\), \(\ldots\) \(x_n'\)} werden, und}{the old variables are to be rational functions of the new ones}
\Mis{47}{or-f-WE85b-1069}{4, p.~1069}{\((z)e^{-z})=h_m(z)e^{-z}\)}{\((z)e^{-z})=h_m(z)e^{-z}\Hl{dz}\)}{so in (7) and (9)}
\Mis{48}{or-f-WE85b-1070}{4, p.~1070}{lineare \Hl{Funtionen} der willkürlich}{lineare \Hl{Functionen} der willkürlich}{}
\Mis{49}{or-f-WE85b-1072}{4, p.~1072}{\(\displaystyle \sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,\Hl{n})\)}{\(\displaystyle \sum_{\nu=0}^{n}c_{\nu}g_{\nu}(z,\Hl{m})\)}{so on p.~\Go{en-f-WE85b-1071}{1071}}
\MisW{50}{or-f-WE85b-1073}{4, p.~1073}{wird und sich so \Hl{ausprechen} lässt:}{wird und sich so \Hl{aussprechen} lässt:}{}
\MisW{51}{or-f-WE85b-1073}{4, p.~1073}{ganze Function \Hl{\((n+1)\)} Grades der}{ganze Function \Hl{\((n+1)\) ten} Grades der}{}
\Mis{52}{or-f-WE85b-1073}{4, p.~1073}{\(g_{\nu}(z_{\lambda})|\quad(\lambda,\nu=0,1,\ldots n)\)}{\(\Hl{|}g_{\nu}(z_{\lambda})|\quad(\lambda,\nu=0,1,\ldots n)\)}{the left stroke of the determinant is missing}
\MisW{53}{or-f-WE85b-1077}{4, p.~1077}{I. \Hl{Zunächt} ist der folgende Hülfssatz}{I. \Hl{Zunächst} ist der folgende Hülfssatz}{}
\Mis{54}{or-f-WE85b-1077}{4, p.~1077}{\(\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots x_{\mathfrak{k}}}\)}{\(\ldots A_{\mathfrak{k}}^{(k)}e^{x_{\mathfrak{a}}+x_{\mathfrak{b}}+\ldots\Hl{+} x_{\mathfrak{k}}}\)}{so in the footnote and on p.~\Go{en-f-WE85b-1078}{1078}}
\Mis{55}{or-f-WE85b-1079}{4, p.~1079}{\Hl{positive}}{\Hl{negative}}{by the order on p.~\Go{en-f-WE85b-1078}{1078} \(x_{\mathfrak{a}}-x_{\alpha}\) and the other differences are zero or negative, at least one is negative}
\Mis{56}{or-f-WE85b-1079}{4, p.~1079}{Reihe der \Hl{Grösse} \(C_0\), \(C_1\), \(\ldots\)}{Reihe der \Hl{Grössen} \(C_0\), \(C_1\), \(\ldots\)}{}
\Mis{57}{or-f-WE85b-1079}{4, p.~1079}{\(\Hl{x_{n-1}-x_n}\)}{\(\Hl{x_{r-1}-x_r}\)}{there are \(r\) quantities \(x\); so on p.~\Go{en-f-WE85b-1078}{1078}}
\Mis{58}{or-f-WE85b-1079}{4, p.~1079}{\(P=\prod_{\Hl{n}=1}^{k}X^{(\mathfrak{n})}\)}{\(P=\prod_{\Hl{\mathfrak{n}}=1}^{k}X^{(\mathfrak{n})}\)}{the letter of the index \((\mathfrak{n})\) of \(X\)}
\MisW{59}{or-f-WE85b-1082}{4, p.~1082}{verschwindender \Hl{Determinante} herstellen,}{verschwindender \Hl{Discriminante} herstellen,}{so on p.~\Go{en-f-WE85b-1079}{1079}: „deren Discriminante einen von Null verschiedenen Werth hat``, and in the Werke}
\Mis{60}{or-f-WE85b-1083}{4, p.~1083}{\(G_r(\xi)\) ganze \Hl{Funtionen} von \(\xi\),}{\(G_r(\xi)\) ganze \Hl{Functionen} von \(\xi\),}{}
\Mis{61}{or-f-WE85b-1083}{4, p.~1083}{\(\displaystyle \sum_{\mathfrak{k}=1}^{r}\Hl{G_{\mathfrak{k}}^{(k-1)}}(\xi^{(k-1)}\)}{\(\displaystyle \sum_{\mathfrak{k}=1}^{r}\Hl{G_{\mathfrak{k}}}(\xi^{(k-1)}\)}{the coefficients of the functions \(G\) are rational and the same in every factor; so in the substitution below}
\Mis{62}{or-f-WE85b-1083}{4, p.~1083}{\((\rho=1,2,\ldots \Hl{n})\)}{\((\rho=1,2,\ldots \Hl{r})\)}{each row of (I.) on p.~\Go{en-f-WE85b-1077}{1077} has \(r\) quantities \(A\)}
\MisW{63}{or-f-WE86-19}{5, p.~19}{von \(x\) \Hl{enthalten,} in eine Potenzreihe}{von \(x\) \Hl{enthalten, in ein Glied zusammenzieht,} in eine Potenzreihe}{So after his own list, p.~261.}
\Mis{64}{or-f-WE86-29}{5, p.~29}{\(x_\nu^{n-1}+X_1x_\nu^{n-2}\cdots+X_{n-1}\)}{\(x_\nu^{n-1}+X_1x_\nu^{n-2}\Hl{+}\cdots+X_{n-1}\)}{a sum, as in the other dots of this formula}
\Mis{65}{or-f-WE86-32}{5, p.~32}{\(\displaystyle \varepsilon=\Hl{c^{\frac{2\pi i}{\mu}}}\)}{\(\displaystyle \varepsilon=\Hl{e^{\frac{2\pi i}{\mu}}}\)}{\(\varepsilon\) is a primitive \(\mu\)th root of unity}
\Mis{66}{or-f-WE86-33}{5, p.~33}{\(\displaystyle \frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\sum_{\varkappa=1}^{\Hl{n}}(y\)}{\(\displaystyle \frac{x_\nu^{\lambda-1}f(x_\nu)}{\Pi'(x_\nu)}=\sum_{\varkappa=1}^{\Hl{r}}(y\)}{the sum runs over the \(r\) different roots \(a_1,\ldots a_r\)}
\Mis{67}{or-f-WE86-34}{5, p.~34}{\(\displaystyle (z)=\Hl{k_0}+k_1'z+\frac{k_2'}{z-c_2'}\)}{\(\displaystyle (z)=\Hl{k_0'}+k_1'z+\frac{k_2'}{z-c_2'}\)}{the constant changes too: \(k_0'=k_0+\sum_{\nu=2}^{n}\frac{k_\nu}{c_1-c_\nu}\)}
\Mis{68}{or-f-WE86-34}{5, p.~34}{\(\displaystyle z+\frac{k_2'}{z-c_2'}\cdots+\frac{k_n'}{z-c_n'}\)}{\(\displaystyle z+\frac{k_2'}{z-c_2'}\Hl{+}\cdots+\frac{k_n'}{z-c_n'}\)}{a sum, as in \(\varphi(x)\) on p.~\Go{en-f-WE86-28}{28}}
\Mis{69}{or-f-WE86-34}{5, p.~34}{\(\displaystyle \sum_{\nu=\Hl{1}}^{n-1}F_\nu(\varphi(x))\)}{\(\displaystyle \sum_{\nu=\Hl{0}}^{n-1}F_\nu(\varphi(x))\)}{so in the line before and on p.~\Go{en-f-WE86-28}{28}}
\Mis{70}{or-f-WE86-36}{5, p.~36}{\(\mathfrak{P}(x-\Hl{c})\)}{\(\mathfrak{P}(x-\Hl{c_1})\)}{the series of the line before}
\Mis{71}{or-f-WE86-40}{5, p.~40}{\((c_1,\ldots c_{\Hl{m}})\)}{\((c_1,\ldots c_{\Hl{n}})\)}{the function has \(n\) singular points, as in the heading and below}
\Mis{72}{or-f-WE86-42}{5, p.~42}{und somit \Hl{\(k_{\nu}\)} eine \Sp{ganze} Zahl}{und somit \Hl{\(k_{\lambda}\)} eine \Sp{ganze} Zahl}{from \(e^{2k_\lambda\pi i}=1\)}
\Mis{73}{or-f-WE86-42}{5, p.~42}{\(\displaystyle \Hl{G_{\nu}}\left(\frac{1}{x-c_{\nu}}\right)\)}{\(\displaystyle \Hl{\overline{G}_{\nu}}\left(\frac{1}{x-c_{\nu}}\right)\)}{the exponents in the formula for \(f(x)\) are \(\overline{G}_\nu\); \(G_\nu\) cannot be arbitrary, since \(k_\nu\) must be an integer}
\Mis{74}{or-f-WE86-43}{5, p.~43}{selbst, \Hl{sonderen} auch \(\frac{1}{f(x)}\)}{selbst, \Hl{sondern} auch \(\frac{1}{f(x)}\)}{}
\Mis{75}{or-f-WE86-44}{5, p.~44}{\(\Hl{f}(x)\)}{\(\Hl{f_1}(x)\)}{\(f(x)\) itself has zeros; the quotient \(f_1(x)\) has none}
\Mis{76}{or-f-WE86-45}{5, p.~45}{\((x-\Hl{c})^{m_{\nu}}f(x)\)}{\((x-\Hl{c_{\nu}})^{m_{\nu}}f(x)\)}{„für \(x=c_\nu\)`` in the next line}
\Mis{77}{or-f-WE86-45}{5, p.~45}{wesentlichen \Hl{siugulären} Stellen}{wesentlichen \Hl{singulären} Stellen}{}
\Mis{78}{or-f-WE86-46}{5, p.~46}{singulären Stellen \Hl{dargestellt}.}{singulären Stellen \Hl{darstellt}.}{}
\Mis{79}{or-f-WE86-49}{5, p.~49}{\(\displaystyle =\prod_{\nu=1}^{n}G_{\Hl{\nu+1}}(\frac{1}{x-c_{\nu}}\)}{\(\displaystyle =\prod_{\nu=1}^{n}G_{\Hl{\nu+n}}(\frac{1}{x-c_{\nu}}\)}{So after his own list, p.~261.}
\Mis{80}{or-f-WE86-49}{5, p.~49}{\(\displaystyle \sum_{\nu=1}^{n}\sum_{\mu=1}^{\infty}\Hl{A_{\mu,\nu}}(x\)}{\(\displaystyle \sum_{\nu=1}^{n}\sum_{\mu=1}^{\infty}\Hl{B_{\mu,\nu}}(x\)}{so in the list of the coefficients on p.~\Go{en-f-WE86-50}{50}}
\Mis{81}{or-f-WE86-50}{5, p.~50}{man \Hl{jededer} Functionen \(f_1(x)\),}{man \Hl{jede der} Functionen \(f_1(x)\),}{}
\Mis{82}{or-f-WE86-51}{5, p.~51}{\(\displaystyle \frac{\Hl{\mathrm{G}_3}(x)}{G_2(x)}\)}{\(\displaystyle \frac{\Hl{G_3}(x)}{G_2(x)}\)}{an upright letter in place of the italic one; the same function as in the line before}
\Mis{83}{or-f-WE86-57}{5, p.~57}{ganze Zahl \Hl{\(m\)} so bestimmen, dass}{ganze Zahl \Hl{\(m_{\nu}\)} so bestimmen, dass}{So after his own list, p.~261.}
\Mis{84}{or-f-WE86-57}{5, p.~57}{\(\displaystyle \sum_{\mu=\Hl{m}}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\)}{\(\displaystyle \sum_{\mu=\Hl{m_{\nu}}}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\)}{So after his own list, p.~261.}
\Mis{85}{or-f-WE86-58}{5, p.~58}{\(\displaystyle \left|\sum_{\mu=\Hl{m_{\nu}}}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\right|\leqq g\)}{\(\displaystyle \left|\sum_{\mu=\Hl{m}}^{\infty}A_{\mu}^{(\nu)}x^{\mu}\right|\leqq g\)}{So after his own list, p.~261.}
\Mis{86}{or-f-WE86-58}{5, p.~58}{\(\displaystyle \leqq g\sum_{\mu=\Hl{m_{\nu}}}^{\infty}\left(\frac{\varepsilon}{\varepsilon_0}\right)^{\mu}\)}{\(\displaystyle \leqq g\sum_{\mu=\Hl{m}}^{\infty}\left(\frac{\varepsilon}{\varepsilon_0}\right)^{\mu}\)}{So after his own list, p.~261.}
\Mis{87}{or-f-WE86-58}{5, p.~58}{\(\displaystyle \frac{g}{1-\frac{\varepsilon}{\varepsilon_0}}\cdot\left(\frac{\varepsilon}{\varepsilon_0}\right)^{\Hl{m_{\nu}}}\)}{\(\displaystyle \frac{g}{1-\frac{\varepsilon}{\varepsilon_0}}\cdot\left(\frac{\varepsilon}{\varepsilon_0}\right)^{\Hl{m}}\)}{So after his own list, p.~261.}
\MisW{88}{or-f-WE86-58}{5, p.~58}{\Hl{nun unter den \(m_{\nu}\) den kleinsten Werth mit \(m\) bezeichnen und so wählen},}{\Hl{also für \(m_{\nu}\) jede ganze, nicht negative Zahl \(m\) nehmen, die der Bedingung genügt},}{So after his own list, p.~261.}
\MisW{89}{or-f-WE86-57}{5, p.~57}{Ermittelung dieser Zahl \Hl{\(m\)} nehme man}{Ermittelung dieser Zahl \Hl{\(m_{\nu}\)} nehme man}{So after his own list, p.~261.}
\Mis{90}{or-f-WE86-57}{5, p.~57}{\(\displaystyle -\sum_{\mu=0}^{\Hl{m}-1}A_{\mu}^{(\nu)}x^{\mu}\)}{\(\displaystyle -\sum_{\mu=0}^{\Hl{m_{\nu}}-1}A_{\mu}^{(\nu)}x^{\mu}\)}{So after his own list, p.~261.}
\Mis{91}{or-f-WE86-58}{5, p.~58}{\(\Hl{m}=0\)}{\(\Hl{m_{\nu}}=0\)}{So after his own list, p.~261.}
\Mis{92}{or-f-WE86-58}{5, p.~58}{\(F_{\nu}(x)=x^{\Hl{m}}\varphi_{\nu}(x)\)}{\(F_{\nu}(x)=x^{\Hl{m_{\nu}}}\varphi_{\nu}(x)\)}{So after his own list, p.~261.}
\MisW{93}{or-f-WE86-58}{5, p.~58}{gegebene, beliebig \Hl{kleine} Grösse ist,}{gegebene, beliebig \Hl{kleine positive} Grösse ist,}{So after his own list, p.~261.}
\Mis{94}{or-f-WE86-58}{5, p.~58}{\(\displaystyle \left|\frac{x}{a_{\nu}}\right|\Hl{\leqq\varepsilon}\)}{\(\displaystyle \left|\frac{x}{a_{\nu}}\right|\Hl{<\varepsilon,\quad \sum_{\nu=r}^{\infty}\varepsilon_{\nu}<\delta}\)}{So after his own list, p.~261.}
\Mis{95}{or-f-WE86-60}{5, p.~60}{\((x-a_{\nu})^{\Hl{l}}f(x)\text{ in der Form }\)}{\((x-a_{\nu})^{\Hl{l_{\nu}}}f(x)\text{ in der Form }\)}{So after his own list, p.~261.}
\Mis{96}{or-f-WE86-60}{5, p.~60}{\(\displaystyle x)=\sum_{\mu=0}^{\Hl{l}-1}C_{\mu}^{(\nu)}(x\)}{\(\displaystyle x)=\sum_{\mu=0}^{\Hl{l_{\nu}}-1}C_{\mu}^{(\nu)}(x\)}{So after his own list, p.~261.}
\Mis{97}{or-f-WE86-60}{5, p.~60}{\(\displaystyle \sum_{\mu=0}^{l-1}C_{\mu}^{(\nu)}(x-a_{\nu})^{-\Hl{l}+\mu}\)}{\(\displaystyle \sum_{\mu=0}^{l-1}C_{\mu}^{(\nu)}(x-a_{\nu})^{-\Hl{l_{\nu}}+\mu}\)}{So after his own list, p.~261.}
\Mis{98}{or-f-WE86-60}{5, p.~60}{setzen kann, \Hl{es} wird die Differenz}{setzen kann, \Hl{so} wird die Differenz}{So after his own list, p.~261.}
\Mis{99}{or-f-WE86-62}{5, p.~62}{\(\displaystyle f_{\nu}(x)+G_{\nu}\left(\frac{1}{x-\Hl{c_{\nu}}}\right)\)}{\(\displaystyle f_{\nu}(x)+G_{\nu}\left(\frac{1}{x-\Hl{c}}\right)\)}{\(F(x)\) has the one essential singular point \(c\); below \(x'=\frac{1}{x-c}\)}
\Mis{100}{or-f-WE86-63}{5, p.~63}{\(\displaystyle \sum_{\lambda=1}^{n}F_{\lambda}(x;\Hl{c})\)}{\(\displaystyle \sum_{\lambda=1}^{n}F_{\lambda}(x;\Hl{c_{\lambda}})\)}{so in (2a); the places are \(c_1,\ldots c_n\)}
\Mis{101}{or-f-WE86-64}{5, p.~64}{\(\Hl{F}(x)\)}{\(\Hl{f}(x)\)}{the given function is \(f(x)\), p.~\Go{en-f-WE86-63}{63}}
\Mis{102}{or-f-WE86-64}{5, p.~64}{\(x=\Hl{c}\)}{\(x=\Hl{c_{\lambda}}\)}{theorem (3, A) is applied with \(c=c_{\lambda}\)}
\Mis{103}{or-f-WE86-64}{5, p.~64}{\(\Hl{F}(x)\)}{\(\Hl{f}(x)\)}{the given function is \(f(x)\), p.~\Go{en-f-WE86-63}{63}}
\Mis{104}{or-f-WE86-65}{5, p.~65}{\(\Hl{f_{\lambda}^{(x;c_{\lambda})}}=F^{(\lambda)}(x)\)}{\(\Hl{f_{\lambda}(x;c_{\lambda})}=F^{(\lambda)}(x)\)}{So after his own list, p.~261.}
\Mis{105}{or-f-WE86-65}{5, p.~65}{\(\displaystyle x)=\sum_{\lambda=1}^{n}\Hl{f_{\lambda}^{(x;c_{\lambda})}}\)}{\(\displaystyle x)=\sum_{\lambda=1}^{n}\Hl{f_{\lambda}(x;c_{\lambda})}\)}{So after his own list, p.~261.}
\Mis{106}{or-f-WE86-66}{5, p.~66}{\(\Hl{F}(x)\)}{\(\Hl{f}(x)\)}{the given function is \(f(x)\), p.~\Go{en-f-WE86-63}{63}}
\Mis{107}{or-f-WE86-66}{5, p.~66}{\(\Hl{F}(x)\)}{\(\Hl{f}(x)\)}{the given function is \(f(x)\), p.~\Go{en-f-WE86-63}{63}}
\MisW{108}{or-f-WE86-66}{5, p.~66}{endlichen Anzahl singulärer Stellen in}{endlichen Anzahl \Hl{wesentlicher }singulärer Stellen in}{the non-essential singular points may be infinite in number; so in the Werke}
\Mis{109}{or-f-WE86-71}{5, p.~71}{für die \Hl{anderen} ausser denselben}{für die \Hl{andere} ausser denselben}{So after his own list, p.~261.}
\Mis{110}{or-f-WE86-76}{5, p.~76}{Es sei jetzt}{\Hl{3.}Es sei jetzt}{the number of the section is missing: 2. stands on p.~\Go{en-f-WE86-73}{73}, \Go{en-f-WE86-4}{4}. on p.~\Go{en-f-WE86-81}{81}; p.~\Go{en-f-WE86-77}{77} calls the theorem of 2. that of the preceding §, p.~\Go{en-f-WE86-90}{90} cites § 3}
\MisW{111}{or-f-WE86-80}{5, p.~80}{zwei \Hl{verschieden} monogene Functionen,}{zwei \Hl{verschiedene} monogene Functionen,}{So after his own list, p.~261.}
\Mis{112}{or-f-WE86-81}{5, p.~81}{\(\displaystyle \frac{1}{u-2\nu\omega-2\nu'\omega'}(\frac{\Hl{4}}{2\nu\omega+2\nu'\omega'})^{2}\}\)}{\(\displaystyle \frac{1}{u-2\nu\omega-2\nu'\omega'}(\frac{\Hl{u}}{2\nu\omega+2\nu'\omega'})^{2}\}\)}{from the second form of the series on p.~\Go{en-f-WE86-82}{82}}
\Mis{113}{or-f-WE86-82}{5, p.~82}{\(\displaystyle =\frac{\Hl{1}}{2\omega}(\operatorname{ctg}\frac{u-2\nu'\omega'}{2\omega}\)}{\(\displaystyle =\frac{\Hl{\pi}}{2\omega}(\operatorname{ctg}\frac{u-2\nu'\omega'}{2\omega}\)}{from the second equation on this page; so in the first formula on p.~\Go{en-f-WE86-83}{83}}
\Mis{114}{or-f-WE86-83}{5, p.~83}{\(\displaystyle \frac{\pi}{2\omega} \operatorname{ctg} \frac{u\pi}{\Hl{\omega}} + \frac{\pi}{2\omega}\)}{\(\displaystyle \frac{\pi}{2\omega} \operatorname{ctg} \frac{u\pi}{\Hl{2\omega}} + \frac{\pi}{2\omega}\)}{so on p.~\Go{en-f-WE86-82}{82} in the sum of the terms with \(\nu'=0\)}
\Mis{115}{or-f-WE86-83}{5, p.~83}{\(\displaystyle ( \frac{1}{3} + \Hl{\sum_{\nu'}} \sin^{-2} ( \frac{\nu\omega'}{\omega}\)}{\(\displaystyle ( \frac{1}{3} + \Hl{\sum'_{\nu'}} \sin^{-2} ( \frac{\nu\omega'}{\omega}\)}{\(\nu'=0\) is excluded}
\Mis{116}{or-f-WE86-83}{5, p.~83}{\(\displaystyle + \sum_{\nu'} \sin^{-2} ( \frac{\Hl{\nu}\omega'}{\omega} \pi ) )\)}{\(\displaystyle + \sum_{\nu'} \sin^{-2} ( \frac{\Hl{\nu'}\omega'}{\omega} \pi ) )\)}{the sum runs over \(\nu'\)}
\Mis{117}{or-f-WE86-83}{5, p.~83}{\(\displaystyle \sin^{-2} ( \frac{\nu\omega'}{\omega} \pi ) ) . \frac{u\pi^{2}}{4\Hl{\omega}}\)}{\(\displaystyle \sin^{-2} ( \frac{\nu\omega'}{\omega} \pi ) ) . \frac{u\pi^{2}}{4\Hl{\omega^{2}}}\)}{from the two last formulas on p.~\Go{en-f-WE86-82}{82}}
\Mis{118}{or-f-WE86-83}{5, p.~83}{\(\displaystyle \frac{\eta u}{\omega} + \frac{\Hl{\omega}}{2\omega} \operatorname{ctg} \frac{u\pi}{\omega}\)}{\(\displaystyle \frac{\eta u}{\omega} + \frac{\Hl{\pi}}{2\omega} \operatorname{ctg} \frac{u\pi}{\omega}\)}{So after his own list, p.~261.}
\Mis{119}{or-f-WE86-83}{5, p.~83}{\(\displaystyle \frac{\omega}{2\omega} \operatorname{ctg} \frac{u\pi}{\Hl{\omega}} + \frac{\pi}{2\omega}\)}{\(\displaystyle \frac{\omega}{2\omega} \operatorname{ctg} \frac{u\pi}{\Hl{2\omega}} + \frac{\pi}{2\omega}\)}{so on p.~\Go{en-f-WE86-82}{82} in the sum of the terms with \(\nu'=0\)}
\Mis{120}{or-f-WE86-83}{5, p.~83}{\(u=-\Hl{\omega'}\)}{\(u=-\Hl{\omega}\)}{\(u=-\omega\) is the value that is put in}
\Mis{121}{or-f-WE86-83}{5, p.~83}{\(\displaystyle \frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{\Hl{\omega}} + \frac{\pi}{2} \sum_{n=1}^{\infty}\)}{\(\displaystyle \frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{\Hl{2\omega}} + \frac{\pi}{2} \sum_{n=1}^{\infty}\)}{the formula for \(\psi(u,\omega,\omega')\), corrected, with \(u=\omega'\)}
\Mis{122}{or-f-WE86-83}{5, p.~83}{\(\displaystyle \frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{\Hl{\omega}} + \frac{\pi}{2} \sum_{n=1}^{m}\)}{\(\displaystyle \frac{\pi}{2} \operatorname{ctg} \frac{\omega'\pi}{\Hl{2\omega}} + \frac{\pi}{2} \sum_{n=1}^{m}\)}{it cancels against the first term of the sum, \(n=1\)}
\Mis{123}{or-f-WE86-84}{5, p.~84}{\(\displaystyle \frac{\pi}{2} \operatorname{ctg} \frac{(2m+1)\omega'}{\Hl{\omega}} \pi\)}{\(\displaystyle \frac{\pi}{2} \operatorname{ctg} \frac{(2m+1)\omega'}{\Hl{2\omega}} \pi\)}{so in the last formula on p.~\Go{en-f-WE86-83}{83}}
\Mis{124}{or-f-WE86-84}{5, p.~84}{\(\displaystyle \Hl{\frac{e^{\frac{(2m+1)\omega'}{\omega i}\pi} + e^{-\frac{(2m+1)\omega'}{\omega i}\pi}}{e^{\frac{(2m+1)\omega'}{\omega i}\pi} - e^{-\frac{(2m+1)\omega'}{\omega i}\pi}}}\)}{\(\displaystyle \Hl{\frac{e^{\frac{(2m+1)\omega'}{2\omega i}\pi} + e^{-\frac{(2m+1)\omega'}{2\omega i}\pi}}{e^{\frac{(2m+1)\omega'}{2\omega i}\pi} - e^{-\frac{(2m+1)\omega'}{2\omega i}\pi}}}\)}{\(2\omega i\) for \(\omega i\) in all four exponents, as the cotangent has \(2\omega\) (last formula on p.~\Go{en-f-WE86-83}{83})}
\Mis{125}{or-f-WE86-85}{5, p.~85}{\(\displaystyle = 1 + \Hl{\sum_{\nu, \nu'}} \frac{1}{(1-w)w^{2}}\)}{\(\displaystyle = 1 + \Hl{\sum'_{\nu, \nu'}} \frac{1}{(1-w)w^{2}}\)}{\(\nu=\nu'=0\) is excluded, as in the formula for \(\chi(x)\)}
\Mis{126}{or-f-WE86-86}{5, p.~86}{\(\displaystyle \Hl{\sum_{\nu, \nu'}} \frac{(\nu\nu+\nu'\nu')^{-\frac{3}{2}}}{4k^{3}}\)}{\(\displaystyle \Hl{\sum'_{\nu, \nu'}} \frac{(\nu\nu+\nu'\nu')^{-\frac{3}{2}}}{4k^{3}}\)}{\(\nu=\nu'=0\) is excluded}
\Mis{127}{or-f-WE86-86}{5, p.~86}{\((2\nu-1)^{2}(n^{2}x^{2}+\nu^{2})^{2}\)}{\((2\nu-1)^{2}\Hl{)}(n^{2}x^{2}+\nu^{2})^{2}\)}{the first bracket is not closed; checked by drawing the terms \(\nu'=\pm n\) together}
\MisW{128}{or-f-WE86-88}{5, p.~88}{bestimmt \(r\) lineare \Hl{Function} von \(x\)}{bestimmt \(r\) lineare \Hl{Functionen} von \(x\)}{}
\Mis{129}{or-f-WE86-88}{5, p.~88}{wesentlicher \Hl{singulären} Stellen,}{wesentlicher \Hl{singulärer} Stellen,}{so on pp.~\Go{en-f-WE86-87}{87} and \Go{en-f-WE86-89}{89}}
\Mis{130}{or-f-WE86-88}{5, p.~88}{wird durch \Hl{dieselbe} die Ebene in}{wird durch \Hl{dieselben} die Ebene in}{the circles are meant}
\Mis{131}{or-f-WE86-89}{5, p.~89}{einander \Hl{parallel} gerade Linien}{einander \Hl{parallele} gerade Linien}{}
\Mis{132}{or-f-WE86-93}{5, p.~93}{der Zahlen \Hl{\(0\), }\(\pm 1\), \(\pm 2\), \(\ldots\)}{der Zahlen \(\pm 1\), \(\pm 2\), \(\ldots\)}{\(\xi^{0}=1\) always; below he excludes the zero himself}
\Mis{133}{or-f-WE86-93}{5, p.~93}{\(\displaystyle \sum_{\lambda=0}^{l-1} \left( \frac{1}{l} A_{\nu}r^{\Hl{\nu\lambda}}\xi^{\nu\lambda} \right)\)}{\(\displaystyle \sum_{\lambda=0}^{l-1} \left( \frac{1}{l} A_{\nu}r^{\Hl{\nu}}\xi^{\nu\lambda} \right)\)}{so in the next line}
\MisW{134}{or-f-WE86-94}{5, p.~94}{zwischen zwei \Hl{bestimmte} Grenzen \(R\),}{zwischen zwei \Hl{bestimmten} Grenzen \(R\),}{}
\Mis{135}{or-f-WE86-94}{5, p.~94}{Übrigen \Hl{wilkürlich} anzunehmende}{Übrigen \Hl{willkürlich} anzunehmende}{}
\Mis{136}{or-f-WE86-94}{5, p.~94}{\(\displaystyle \left| \sum_{\nu=m+1}^{\nu=\infty} Ax^{\nu} \right| < \frac{1}{2}\)}{\(\displaystyle \left| \sum_{\nu=m+1}^{\nu=\infty} A_{\nu}x^{\nu} \right| < \frac{1}{2}\)}{as in the sum before}
\Mis{137}{or-f-WE86-95}{5, p.~95}{\(\Hl{p}(u\,|\,\omega, \omega')\)}{\(\Hl{\wp}(u\,|\,\omega, \omega')\)}{So after his own list, p.~261.}
\Mis{138}{or-f-WE86-95}{5, p.~95}{\(\displaystyle = \Hl{\left(2p+2q\frac{\omega'}{\omega}\right)^{4}}\)}{\(\displaystyle = \Hl{\left(p+q\frac{\omega'}{\omega}\right)^{2}}\)}{The quotient of the two equations before is \((\tilde{\omega}/\omega)^{2}\), and \(\tilde{\omega}=p\omega+q\omega'\).}
\Mis{139}{or-f-WE86-97}{5, p.~97}{\(\varphi(\tau) = \vartheta_{\Hl{0}}^{2}(0\,|\,\tau)\)}{\(\varphi(\tau) = \vartheta_{\Hl{3}}^{2}(0\,|\,\tau)\)}{So after his own list, p.~261.}
\Mis{140}{or-f-WE86-104}{5, p.~104}{\(\displaystyle x' = \Hl{\frac{1+x}{1-x}}\)}{\(\displaystyle x' = \Hl{\frac{1-x}{1+x}}\)}{\(\psi(x')=+1\) for \(|x'|<1\) (p.~\Go{en-f-WE86-103}{103}), and \(|x'|<1\) must mean that the real part of \(x\) is positive.}
\Mis{141}{or-f-WE86-115}{5, p.~115}{\(t_{1}^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\Hl{\mu}}(t_{2}, \ldots\)}{\(t_{1}^{\nu-1}+\cdots+\overset{1}{\mathfrak{P}}_{\Hl{\nu}}(t_{2}, \ldots\)}{\(G_{1}\) is of degree \(\nu\); so in the next line}
\Mis{142}{or-f-WE86-117}{5, p.~117}{\(A_{0}t_{\Hl{\nu}}^{\mu}+A_{1}t_{1}^{\mu-1}+\cdots+A_{\mu}\)}{\(A_{0}t_{\Hl{1}}^{\mu}+A_{1}t_{1}^{\mu-1}+\cdots+A_{\mu}\)}{So after his own list, p.~261.}
\Mis{143}{or-f-WE86-117}{5, p.~117}{\(D_{1}t_{1}^{\mu-1}+\cdots D_{\mu}\)}{\(D_{1}t_{1}^{\mu-1}+\cdots\Hl{+} D_{\mu}\)}{so in the next equation}
\Mis{144}{or-f-WE86-118}{5, p.~118}{\(\ldots B_{\nu}=\overset{1}{\mathfrak{P}}_{\nu}(t_{\Hl{1}}, \ldots t_{n})\)}{\(\ldots B_{\nu}=\overset{1}{\mathfrak{P}}_{\nu}(t_{\Hl{2}}, \ldots t_{n})\)}{so on pp.~\Go{en-f-WE86-115}{115} and \Go{en-f-WE86-121}{121}}
\Mis{145}{or-f-WE86-118}{5, p.~118}{\(t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{\Hl{1}}, \ldots t_{n})\)}{\(t_{n}), \ldots \overset{4}{\mathfrak{P}}_{\mu}(t_{\Hl{2}}, \ldots t_{n})\)}{so two lines before}
\Mis{146}{or-f-WE86-119}{5, p.~119}{\(\overset{0}{\mathfrak{P}}_{\Hl{0}}\)}{\(\overset{0}{\mathfrak{P}}_{\Hl{1}}\)}{The series begin with the index 1, as in the two expressions before.}
\Mis{147}{or-f-WE86-120}{5, p.~120}{den Exponenten \Hl{\(\lambda_{1}\)}, so kann man}{den Exponenten \Hl{\(\lambda\)}, so kann man}{So after his own list, p.~261.}
\Mis{148}{or-f-WE86-120}{5, p.~120}{\(\displaystyle \frac{\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{\Hl{0}}(t_{1}, \ldots t_{n})}\)}{\(\displaystyle \frac{\overline{\mathfrak{P}}_{2}(t_{1}, \ldots t_{n})}{\overline{\mathfrak{P}}_{\Hl{1}}(t_{1}, \ldots t_{n})}\)}{\(\mathfrak{P}_{1}=G_{1}\overline{\mathfrak{P}}_{1}\) by p.~\Go{en-f-WE86-115}{115}}
\Mis{149}{or-f-WE86-121}{5, p.~121}{\(\mathfrak{P}^{(\lambda, 2)}(t_{\Hl{1}}, \ldots t_{n})\)}{\(\mathfrak{P}^{(\lambda, 2)}(t_{\Hl{2}}, \ldots t_{n})\)}{These are series of \(t_{2}, \ldots t_{n}\).}
\Mis{150}{or-f-WE86-122}{5, p.~122}{\((\Hl{t_{2}, \ldots t_{n}})\)}{\((\Hl{\tau_{2}, \ldots \tau_{n}})\)}{So after his own list, p.~261.}
\Mis{151}{or-f-WE86-123}{5, p.~123}{\(t_{2}, \ldots t_{n} = t_{1}^{\lambda}+\overset{2}{\mathfrak{P}}_{1}\)}{\(t_{2}, \ldots t_{n}\Hl{)} = t_{1}^{\lambda}+\overset{2}{\mathfrak{P}}_{1}\)}{}
\MisW{152}{or-f-WE86-125}{5, p.~125}{so \Hl{ausdrücken}, dass \(\mathfrak{P}_4(x_1, \ldots x_n)\),}{so \Hl{auszudrücken}, dass \(\mathfrak{P}_4(x_1, \ldots x_n)\),}{depends on „stets möglich``}
\Mis{153}{or-f-WE86-129}{5, p.~129}{\(a_1', \ldots x_n-a_{\Hl{1}}') = \mathfrak{P}(x_1\)}{\(a_1', \ldots x_n-a_{\Hl{n}}') = \mathfrak{P}(x_1\)}{}
\Mis{154}{or-f-WE86-129}{5, p.~129}{wobei \Hl{verausgesetzt} werde, dass}{wobei \Hl{vorausgesetzt} werde, dass}{}
\Mis{155}{or-f-WE86-131}{5, p.~131}{\(t_1^{\nu}+\overset{1}{\mathfrak{P}}_{\Hl{2}}(t_2, \ldots t_n)\,t_1^{\nu-1}\)}{\(t_1^{\nu}+\overset{1}{\mathfrak{P}}_{\Hl{1}}(t_2, \ldots t_n)\,t_1^{\nu-1}\)}{so in the second line of the page}
\Mis{156}{or-f-WE86-133}{5, p.~133}{\(\displaystyle \xi_{\varkappa}' = \frac{\eta_{\varkappa}}{\Hl{k_{\varkappa}}-l_{\varkappa}\eta_{\varkappa}}\)}{\(\displaystyle \xi_{\varkappa}' = \frac{\eta_{\varkappa}}{\Hl{h_{\varkappa}}-l_{\varkappa}\eta_{\varkappa}}\)}{from the equation before}
\Mis{157}{or-f-WE86-133}{5, p.~133}{gemeinschaftlichen \Hl{Theilern}, und}{gemeinschaftlichen \Hl{Theiler}, und}{}
\Mis{158}{or-f-WE86-135}{5, p.~135}{\(\mathfrak{P}_3(x_1-x_1', \ldots x_n-x_{\Hl{1}}')\)}{\(\mathfrak{P}_3(x_1-x_1', \ldots x_n-x_{\Hl{n}}')\)}{}
\MisW{159}{or-f-WE86-140}{5, p.~140}{Substitutionen nicht \Hl{indentisch} gleich Null}{Substitutionen nicht \Hl{identisch} gleich Null}{}
\Mis{160}{or-f-WE86-142}{5, p.~142}{\(\mathfrak{P}_{\alpha}^{(\Hl{1})}(x_1, \ldots x_n)\)}{\(\mathfrak{P}_{\alpha}^{(\Hl{0})}(x_1, \ldots x_n)\)}{Denominator and numerator of \(f_{\alpha}\) are meant; one of the two must have the index (0).}
\Mis{161}{or-f-WE86-144}{5, p.~144}{ganze lineare \Hl{Funtionen} von \(\tau\),}{ganze lineare \Hl{Functionen} von \(\tau\),}{}
\Mis{162}{or-f-WE86-144}{5, p.~144}{\(\displaystyle \frac{m''}{t_1-t_1''}+\cdots+\frac{m^{(r)}}{t_1-\Hl{t^{(r)}}})\)}{\(\displaystyle \frac{m''}{t_1-t_1''}+\cdots+\frac{m^{(r)}}{t_1-\Hl{t_1^{(r)}}})\)}{}
\Mis{163}{or-f-WE86-146}{5, p.~146}{\(\displaystyle \frac{\mathfrak{P}_1(t_1, \ldots t_n)}{\Hl{\mathfrak{P}_0}(t_1, \ldots t_n)}\)}{\(\displaystyle \frac{\mathfrak{P}_1(t_1, \ldots t_n)}{\Hl{\overline{\mathfrak{P}}_0}(t_1, \ldots t_n)}\)}{So after his own list, p.~261.}
\Mis{164}{or-f-WE86-146}{5, p.~146}{\(\delta_1\geqq|t_1|\geqq\delta'\)}{\(\delta_1\geqq|t_1|\geqq\delta'\Hl{)}\)}{closing bracket}
\Mis{165}{or-f-WE86-147}{5, p.~147}{\(\displaystyle \begin{array}{@{}l@{}}t_1^{\nu} \\ \frac{d\varphi(t_1)}{dt_1}\end{array}\)}{\(\displaystyle \begin{array}{@{}l@{}}t_1^{\nu} \\ \Hl{\frac{1}{\varphi(t_1)}}\frac{d\varphi(t_1)}{dt_1}\end{array}\)}{the logarithmic derivative is meant, as on p.~\Go{en-f-WE86-146}{146}; at \(t_2' = \ldots = t_n' = 0\) one has \(\varphi(t_1) = t_1^{m'+\cdots+m^{(r)}}\)}
\Mis{166}{or-f-WE86-150}{5, p.~150}{\(\displaystyle \sum_{\alpha=1}^{n}\mathfrak{P}(t_1, \ldots \Hl{t_1)_n} dt_{\alpha}\)}{\(\displaystyle \sum_{\alpha=1}^{n}\mathfrak{P}(t_1, \ldots \Hl{t_n)_{\alpha}} dt_{\alpha}\)}{the variables run to \(t_n\), and the coefficient of \(dt_{\alpha}\) has the index \(\alpha\) of the sum}
\Mis{167}{or-f-WE86-154}{5, p.~154}{\(\displaystyle \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\Hl{n}}\)}{\(\displaystyle \sum_{\alpha=1}^{n}f_{\alpha}^{(1)}(x_1, \ldots x_n)dx_{\Hl{\alpha}}\)}{the sum runs over \(\alpha\), as in the line above}
\Mis{168}{or-f-WE86-154}{5, p.~154}{\(f\), \Hl{\(f_{\alpha}^{(0)}\), \(f_{\alpha}^{(1)}\)} die Dividenden}{\(f\), \Hl{\(f_{\alpha}^{(1)}\), \(f_{\alpha}^{(0)}\)} die Dividenden}{the formulas of p.~\Go{en-f-WE86-155}{155} need \(f_{\alpha}^{(1)} = p_{\alpha}'/p_{\alpha}\) and \(f_{\alpha}^{(0)} = q_{\alpha}'/q_{\alpha}\)}
\MisW{169}{or-f-WE86-155}{5, p.~155}{so hätte sie \Hl{(nach Art.~3)} innerhalb \((\mathfrak{C})\) \Hl{unendlich viele singuläre Stellen, \ldots\ widersprechen würde.}}{so hätte sie innerhalb \((\mathfrak{C})\) \Hl{unendlich viele Unendlichkeits-Stellen, \ldots}}{His own better wording of this passage, p.~262.}
\Mis{170}{or-f-WE86-155}{5, p.~155}{\(\displaystyle \frac{q_{\alpha}'}{q_{\alpha}} = \mathfrak{P}_{\alpha}(\Hl{x-a_1, \ldots x_n-a_{\alpha}})\)}{\(\displaystyle \frac{q_{\alpha}'}{q_{\alpha}} = \mathfrak{P}_{\alpha}(\Hl{x_1-a_1, \ldots x_n-a_n})\)}{so in the next formula}
\Mis{171}{or-f-WE86-156}{5, p.~156}{\(\mathfrak{P}^{(0)}(x_1-a_1, \ldots \Hl{x_1}-a_n)\)}{\(\mathfrak{P}^{(0)}(x_1-a_1, \ldots \Hl{x_n}-a_n)\)}{as in the line below}
\MisW{172}{or-f-WE86-157}{5, p.~157}{sich \(d^{m}\log f(x_1, \ldots x_n)\) in \Hl{die} Form}{sich \(d^{m}\log f(x_1, \ldots x_n)\) in \Hl{der} Form}{“in der Form \(\ldots\) dergestalt ausdrücken”, as on p.~\Go{en-f-WE86-154}{154}; so in the Werke}
\Mis{173}{or-f-WE86-157}{5, p.~157}{\((\Hl{a_1, \ldots a_m}=1, 2, \ldots n)\)}{\((\Hl{\alpha_1, \ldots \alpha_m}=1, 2, \ldots n)\)}{the indices of the sums are Greek}
\Mis{174}{or-f-WE86-159}{5, p.~159}{\(2\omega_{1\beta}, \ldots \Hl{u_{\alpha}+2\omega_{\alpha\beta}}) = f\)}{\(2\omega_{1\beta}, \ldots \Hl{u_{n}+2\omega_{n\beta}}) = f\)}{So after his own list, p.~261.}
\Mis{175}{or-f-WE86-162}{5, p.~162}{\(g_1(v, x_1, \ldots x_{\Hl{\nu}})\)}{\(g_1(v, x_1, \ldots x_{\Hl{r}})\)}{So after his own list, p.~261.}
\Mis{176}{or-f-WE86-162}{5, p.~162}{endlicher Werthe von \Hl{\(v\)}, \(x_1\), \(\ldots\) \(x_r\)}{endlicher Werthe von \Hl{\(s\)}, \(x_1\), \(\ldots\) \(x_r\)}{\emph{Uncertain.} \(G_0\) is defined as a function of \(s\), and the proof starts from a given value of \(s\); with \(v\) the sentence is not false}
\Mis{177}{or-f-WE86-163}{5, p.~163}{\(+G_{\varepsilon, \varepsilon_1, \Hl{0}}(\cos 2v_1\pi, \cos 2\)}{\(+G_{\varepsilon, \varepsilon_1, \Hl{1}}(\cos 2v_1\pi, \cos 2\)}{the coefficient of the sine, as in the preceding formula}
\Mis{178}{or-f-WE86-168}{5, p.~168}{\((P_1, P_2, \ldots \Hl{P_r})\)}{\((P_1, P_2, \ldots \Hl{P_n})\)}{a system of periods has \(n\) members; \(r\) is the number of the chosen systems}
\Mis{179}{or-f-WE86-169}{5, p.~169}{\(=1, \ldots \Hl{u}\)}{\(=1, \ldots \Hl{n}\)}{\(\alpha\) runs over the \(n\) variables}
\Mis{180}{or-f-WE86-171}{5, p.~171}{\(\displaystyle \sum_{\gamma=1}^{r} m_{\Hl{\beta}}\nu_{\gamma\beta}=\nu_\beta\)}{\(\displaystyle \sum_{\gamma=1}^{r} m_{\Hl{\gamma}}\nu_{\gamma\beta}=\nu_\beta\)}{the sum runs over \(\gamma\); the next formula has \(m_\gamma P_\alpha^{(\gamma)}\)}
\Mis{181}{or-f-WE86-171}{5, p.~171}{\((\beta=1, \ldots \Hl{n})\)}{\((\beta=1, \ldots \Hl{r})\)}{there are \(r\) systems of periods, as on p.~\Go{en-f-WE86-168}{168}}
\Mis{182}{or-f-WE86-172}{5, p.~172}{\(\Hl{P_{\alpha\beta}}\)}{\(\Hl{P_\alpha^{(\beta)}}\)}{so on p.~\Go{en-f-WE86-166}{166}; \(P_{\alpha\beta}\) means something else since (B) on p.~\Go{en-f-WE86-169}{169}, and the next line is (A) with \(P_\alpha^{(\beta)}\)}
\Mis{183}{or-f-WE86-172}{5, p.~172}{\(m_2\), \(\ldots\) \Hl{\(m_n\)} bloss ganzzahlige}{\(m_2\), \(\ldots\) \Hl{\(m_r\)} bloss ganzzahlige}{the equations (A) contain \(m_1, \ldots m_r\)}
\MisW{184}{or-f-WE86-172}{5, p.~172}{Function \Hl{gemachten} Voraussetzung}{Function \Hl{gemachte} Voraussetzung}{}
\Mis{185}{or-f-WE86-173}{5, p.~173}{\((\lambda\Hl{+}1, \ldots 2n)\)}{\((\lambda\Hl{=}1, \ldots 2n)\)}{}
\Mis{186}{or-f-WE86-173}{5, p.~173}{\(q_{n+1}, q_2+iq_{\Hl{n+3}}, \ldots q_n+i\)}{\(q_{n+1}, q_2+iq_{\Hl{n+2}}, \ldots q_n+i\)}{as in the systems of the \(p'\) and \(k\) above}
\Mis{187}{or-f-WE86-173}{5, p.~173}{\(+iq_{n+3}, \ldots q_n+iq_{\Hl{n+1}})\)}{\(+iq_{n+3}, \ldots q_n+iq_{\Hl{2n}})\)}{as in the systems of the \(p'\) and \(k\) above}
\Mis{188}{or-f-WE86-174}{5, p.~174}{\(f(u_1, u_2, \ldots \Hl{n_n})\)}{\(f(u_1, u_2, \ldots \Hl{u_n})\)}{}
\Mis{189}{or-f-WE86-175}{5, p.~175}{\(u_1^{(n)}, u_2^{(n)}, \ldots u_{\Hl{u}}^{(n)})_1\)}{\(u_1^{(n)}, u_2^{(n)}, \ldots u_{\Hl{n}}^{(n)})_1\)}{}
\Mis{190}{or-f-WE86-175}{5, p.~175}{\(u_1^{(n)}, u_2^{(n)}, \ldots \Hl{n_n^{(n)}})_n\)}{\(u_1^{(n)}, u_2^{(n)}, \ldots \Hl{u_n^{(n)}})_n\)}{}
\Mis{191}{or-f-WE86-175}{5, p.~175}{\(+h_n)-f(\Hl{u_1, u_2, \ldots u_n})\)}{\(+h_n)-f(\Hl{u_1^{(\alpha)}, u_2^{(\alpha)}, \ldots u_n^{(\alpha)}})\)}{the difference has to vanish for \(h_1 = \ldots = h_n = 0\); so in the like formula on p.~\Go{en-f-WE86-181}{181}}
\MisW{192}{or-f-WE86-176}{5, p.~176}{\(\nu_1\), \Hl{\(\nu_1\), \(\ldots\) \(\nu_n\)} beliebig anzunehmende}{\(\nu_1\), \Hl{\(\nu_2\), \(\ldots\) \(\nu_r\)} beliebig anzunehmende}{the sum runs from \(\beta = 1\) to \(r\)}
\Mis{193}{or-f-WE86-176}{5, p.~176}{\(\displaystyle \overline{P}_{\alpha\beta}=\sum_{\gamma=1}^{\Hl{r+1}}\nu_{\beta\gamma}P_{\alpha\gamma}\)}{\(\displaystyle \overline{P}_{\alpha\beta}=\sum_{\gamma=1}^{\Hl{r}}\nu_{\beta\gamma}P_{\alpha\gamma}\)}{So after his own list, p.~261.}
\Mis{194}{or-f-WE86-176}{5, p.~176}{\(\Hl{\beta}\)}{\(\Hl{\gamma}\)}{\(\beta\) is the index of the sum; the formula holds for every \(\gamma\)}
\Mis{195}{or-f-WE86-179}{5, p.~179}{\(u_n)=f_\mu(v_1, \Hl{v_1}, \ldots v_n)\)}{\(u_n)=f_\mu(v_1, \Hl{v_2}, \ldots v_n)\)}{}
\Mis{196}{or-f-WE86-180}{5, p.~180}{\(f_{\mu_n}(\Hl{u_n^{(n)}}, \ldots u_n^{(n)})_n\)}{\(f_{\mu_n}(\Hl{u_1^{(n)}}, \ldots u_n^{(n)})_n\)}{as in the first entry of the row}
\Mis{197}{or-f-WE86-181}{5, p.~181}{\((s=1, \ldots \Hl{m})\)}{\((s=1, \ldots \Hl{n})\)}{The determinant has the \(n\) rows \(\mu_1, \ldots \mu_n\) (p.~\Go{en-f-WE86-180}{180}).}
\Mis{198}{or-f-WE86-188}{5, p.~188}{in § \Hl{8} der Abhandlung angegeben.}{in § \Hl{2} der Abhandlung angegeben.}{So after his own list, p.~261.}
\Mis{199}{or-f-WE86-189}{5, p.~189}{\(y\) keine \Hl{positive }ganze Zahl ist,}{\(y\) keine ganze Zahl ist,}{So after his own list, p.~261.}
\Mis{200}{or-f-WE86-190}{5, p.~190}{Wunsch \Sp{Crelle}'s, \Hl{den} ich meine}{Wunsch \Sp{Crelle}'s, \Hl{dem} ich meine}{}
\Mis{201}{or-f-WE86-191}{5, p.~191}{\(f(\Hl{x, u}, y)\)}{\(f(\Hl{u, x}, y)\)}{So in (6) and in the proof that follows.}
\Mis{202}{or-f-WE86-193}{5, p.~193}{\(\displaystyle =\left(1+\frac{u}{\Hl{n}}\right)\left(1-\frac{1}{n}\right)^{u}\)}{\(\displaystyle =\left(1+\frac{u}{\Hl{n-1}}\right)\left(1-\frac{1}{n}\right)^{u}\)}{So after his own list, p.~261.}
\Mis{203}{or-f-WE86-193}{5, p.~193}{\(\displaystyle =(1+\frac{u}{\Hl{n}})(1-\frac{u}{n}\)}{\(\displaystyle =(1+\frac{u}{\Hl{n-1}})(1-\frac{u}{n}\)}{So after his own list, p.~261.}
\MisW{204}{or-f-WE86-195}{5, p.~195}{eingeschlagen. Es ist (gemäss (1), (\Hl{2}))}{eingeschlagen. Es ist (gemäss (1), (\Hl{3}))}{\(f(u, x, 1)=u\) is equation (3); p.~\Go{en-f-WE86-196}{196} says that only (1) and (3) have been used.}
\Mis{205}{or-f-WE86-196}{5, p.~196}{\(\displaystyle \operatorname*{Lim.}_{n=\infty}\{n^{\Hl{-\frac{w}{x}+\frac{u}{x}}}\)}{\(\displaystyle \operatorname*{Lim.}_{n=\infty}\{n^{\Hl{\frac{w}{x}-\frac{u}{x}}}\)}{From (16) with the substitutions named; (19) also needs this sign.}
\Mis{206}{or-f-WE86-198}{5, p.~198}{sobald \(y\) \Hl{eine} ganze Zahl ist.}{sobald \(y\) \Hl{keine} ganze Zahl ist.}{For \(u=x\) the numerator is \(-\frac{\sin(y\pi)}{\pi}\), which vanishes for integral \(y\); the equation is then even correct.}
\Mis{207}{or-f-WE86-199}{5, p.~199}{\(\displaystyle \frac{Fc(n)}{\Hl{n}Fc(u+n)}\cdot Fc\)}{\(\displaystyle \frac{Fc(n)}{\Hl{n^{u}}Fc(u+n)}\cdot Fc\)}{From (28); so in (29).}
\Mis{208}{or-f-WE86-201}{5, p.~201}{\(\displaystyle =(-1)^{\Hl{n}}\frac{\sin(u\pi)}{\varphi(-u)}\)}{\(\displaystyle =(-1)^{\Hl{u}}\frac{\sin(u\pi)}{\varphi(-u)}\)}{So on pp.~\Go{en-f-WE86-199}{199} and \Go{en-f-WE86-200}{200}.}
\Mis{209}{or-f-WE86-203}{5, p.~203}{\(\operatorname*{Lim.}_{x=0} \Hl{n^{y|x}}=n^{y}\)}{\(\operatorname*{Lim.}_{x=0} \Hl{u^{y|x}}=n^{y}\)}{So after his own list, p.~261.}
\Mis{210}{or-f-WE86-203}{5, p.~203}{\(\operatorname*{Lim.}_{x=0} n^{y|x}=\Hl{n^{y}}\)}{\(\operatorname*{Lim.}_{x=0} n^{y|x}=\Hl{u^{y}}\)}{So after his own list, p.~261.}
\Mis{211}{or-f-WE86-204}{5, p.~204}{\((\Hl{n}, +x)^{y}\)}{\((\Hl{u}, +x)^{y}\)}{So in the lines that follow and on p.~\Go{en-f-WE86-202}{202}.}
\Mis{212}{or-f-WE86-207}{5, p.~207}{\((1+a)1+b)(1+c)>(1\)}{\((1+a)\Hl{(}1+b)(1+c)>(1\)}{}
\Mis{213}{or-f-WE86-208}{5, p.~208}{zunimmt, \Hl{indem }\(P_n\), beständig}{zunimmt, \(P_n\), beständig}{So after his own list, p.~261.}
\Mis{214}{or-f-WE86-208}{5, p.~208}{Grenze Null \Hl{nähert}, während \(Q_n\)}{Grenze Null \Hl{nähern}, während \(Q_n\)}{So after his own list, p.~261.}
\Mis{215}{or-f-WE86-210}{5, p.~210}{\((1-\Hl{v_{m+1}}-\varepsilon_{m+1}w_{m+1})\)}{\((1-\Hl{v_{m+1}'}-\varepsilon_{m+1}w_{m+1})\)}{The absolute value is meant, as in the other factors.}
\Mis{216}{or-f-WE86-210}{5, p.~210}{\((1+\Hl{v_{m+1}}+\varepsilon_{m+1}w_{m+1})\)}{\((1+\Hl{v_{m+1}'}+\varepsilon_{m+1}w_{m+1})\)}{The absolute value is meant, as in the other factors.}
\Mis{217}{or-f-WE86-211}{5, p.~211}{welche \Hl{den absoluten} Betrag der}{welche \Hl{der absolute} Betrag der}{So after his own list, p.~261.}
\Mis{218}{or-f-WE86-211}{5, p.~211}{\(\Hl{m+r}\)}{\(\Hl{m+r-1}\)}{The differences on the left end with \(p_{m+r}\), \(q_{m+r}\).}
\Mis{219}{or-f-WE86-211}{5, p.~211}{\(v_{m+2}q_{m+1}+\cdots+v_{m+r}\Hl{q_{m+r}}\)}{\(v_{m+2}q_{m+1}+\cdots+v_{m+r}\Hl{q_{m+r-1}}\)}{From \(q_{n+1}-q_n=v_{n+1}q_n+w_{n+1}p_n\) with \(n=m+r-1\).}
\Mis{220}{or-f-WE86-211}{5, p.~211}{\(w_{m+2}p_{m+1}+\cdots+w_{m+r}\Hl{p_{m+r}}\)}{\(w_{m+2}p_{m+1}+\cdots+w_{m+r}\Hl{p_{m+r-1}}\)}{From \(q_{n+1}-q_n=v_{n+1}q_n+w_{n+1}p_n\) with \(n=m+r-1\).}
\Mis{221}{or-f-WE86-212}{5, p.~212}{\(\displaystyle \operatorname*{Lim.}_{n=\infty}\Hl{u^\mu}(\frac{u_n}{u_{n-1}}\)}{\(\displaystyle \operatorname*{Lim.}_{n=\infty}\Hl{n^\mu}(\frac{u_n}{u_{n-1}}\)}{So in the limits above.}
\Mis{222}{or-f-WE86-213}{5, p.~213}{nach (No. \Hl{III}.) erwiesen, dass}{nach (No. \Hl{IV}.) erwiesen, dass}{The \(k_n\) can be complex; (III.) speaks of real terms of the same sign only.}
\Mis{223}{or-f-WE86-216}{5, p.~216}{\(\Hl{q}=q_n'+iq_n''\)}{\(\Hl{q_n}=q_n'+iq_n''\)}{}
\Mis{224}{or-f-WE86-217}{5, p.~217}{\(t_{n+1}+\cdots+\Hl{t_{n+r-1}})q_{n,r}''\)}{\(t_{n+1}+\cdots+\Hl{t_{n+r}})q_{n,r}''\)}{Sum of the first equation from \(n\) to \(n+r\).}
\Mis{225}{or-f-WE86-217}{5, p.~217}{\(t_{n+1}+\cdots+\Hl{t_{n+r-1}})q_{n,r}'\)}{\(t_{n+1}+\cdots+\Hl{t_{n+r}})q_{n,r}'\)}{Sum of the second equation from \(n\) to \(n+r\).}
\MisW{226}{or-f-WE86-217}{5, p.~217}{\(\displaystyle +\cdots+\Hl{t_{n+r-1}}=\frac{h}{m+n}+\frac{h}{m+n+1}\)}{\(\displaystyle +\cdots+\Hl{t_{n+r}}=\frac{h}{m+n}+\frac{h}{m+n+1}\)}{As in the two equations above, whose sums run from \(n\) to \(n+r\).}
\Mis{227}{or-f-WE86-217}{5, p.~217}{\(\displaystyle \frac{h}{m+n+1}+\cdots+\frac{h}{\Hl{m+n+r+1}}\)}{\(\displaystyle \frac{h}{m+n+1}+\cdots+\frac{h}{\Hl{m+n+r}}\)}{The last term is \(t_{n+r}\), and \(t_n=\frac{h}{m+n}\).}
\MisW{228}{or-f-WE86-218}{5, p.~218}{kommen muss, \Hl{dass} dem absoluten}{kommen muss, \Hl{das} dem absoluten}{So after his own list, p.~261.}
\Mis{229}{or-f-WE86-218}{5, p.~218}{aus (Nr. \Hl{I}.), in Verbindung mit}{aus (Nr. \Hl{II}.), in Verbindung mit}{\emph{Uncertain.} (I.) supposes a finite sum. (II.) treats the divergent series; (III.), which covers both signs, may be meant too.}
\Mis{230}{or-f-WE86-219}{5, p.~219}{\(\displaystyle \text{ und }\operatorname*{Lim.}_{n=\infty}\frac{\Hl{v}q_n}{n}=0\)}{\(\displaystyle \text{ und }\operatorname*{Lim.}_{n=\infty}\frac{\Hl{v_n}q_n}{n}=0\)}{The second term of \(u_n\) is meant.}
\Mis{231}{or-f-WE86-222}{5, p.~222}{\(\displaystyle \left(1-\frac{1}{m+n}\right)=\frac{\Hl{m+1}}{m+n}\)}{\(\displaystyle \left(1-\frac{1}{m+n}\right)=\frac{\Hl{m-1}}{m+n}\)}{The product telescopes; so in the next formula.}
\Mis{232}{or-f-WE86-222}{5, p.~222}{\(\displaystyle +\cdots)(1\Hl{+}\frac{1}{n})=1+\frac{g+1}{n}\)}{\(\displaystyle +\cdots)(1\Hl{-}\frac{1}{n})=1+\frac{g+1}{n}\)}{The factor is \(\frac{n-1}{n}\).}
\Mis{233}{or-f-WE86-222}{5, p.~222}{\(\displaystyle \left(1+\frac{1}{n}\right)=1+\frac{\Hl{g+1}}{n}+\cdots\)}{\(\displaystyle \left(1+\frac{1}{n}\right)=1+\frac{\Hl{g-1}}{n}+\cdots\)}{The factor before it is \(1-\frac{1}{n}\); convergence needs \(g-1<-1\), as on p.~\Go{en-f-WE86-223}{223}.}
\MisW{234}{or-f-WE86-222}{5, p.~222}{\Hl{Im} Convergenz der Summe (A) ist}{\Hl{Zur} Convergenz der Summe (A) ist}{}
\MisW{235}{or-f-WE86-223}{5, p.~223}{\(\displaystyle \left(1+\frac{g+hi}{n}\right)=1+\frac{g-1+hi}{n}\)}{\(\displaystyle \left(1+\frac{g+hi}{n}\Hl{+\cdots}\right)=1+\frac{g-1+hi}{n}\)}{\emph{Uncertain.} The exact factor is \(1+\frac{g+hi}{m+n}\); either the dots are missing, as they stand on p.~\Go{en-f-WE86-222}{222}, or \(m+n\) is meant.}
\Mis{236}{or-f-WE86-223}{5, p.~223}{\(\Hl{S_n''}\)}{\(\Hl{S_n'}\)}{So defined above.}
\Mis{237}{or-f-WE86-224}{5, p.~224}{\(g\Hl{=}0\)}{\(g\Hl{<}0\)}{So in 1), p.~\Go{en-f-WE86-220}{220}. For \(g=0\) the terms do not tend to zero.}
\Mis{238}{or-f-WE86-224}{5, p.~224}{\((m+n+1)P_{\Hl{n-1}}-m.P_0\)}{\((m+n+1)P_{\Hl{n+1}}-m.P_0\)}{From the formula on p.~\Go{en-f-WE86-221}{221} with \(n+1\) for \(n\).}
\Mis{239}{or-f-WE86-227}{5, p.~227}{\((u+1)(u+2)\ldots(u+n)\)}{\(\Hl{u}(u+1)(u+2)\ldots(u+n)\)}{From (44); the last member \(\frac{u+n}{n}F(u,n)\) needs it.}
\Mis{240}{or-f-WE86-228}{5, p.~228}{\(\displaystyle \frac{f(u+nx)}{(u+nx)^y}=1^y\)}{\(\displaystyle \Hl{\operatorname*{Lim.}_{n=\infty}}\frac{f(u+nx)}{(u+nx)^y}=1^y\)}{As in the display before it and in (55) and (58).}
\Mis{241}{or-f-WE86-229}{5, p.~229}{\(\displaystyle \frac{u(u+1)\ldots(u+n-1)}{1.2\ldots(n-1)}\Hl{\frac{Fc(n)}{Fc(n+u)}}\)}{\(\displaystyle \frac{u(u+1)\ldots(u+n-1)}{1.2\ldots(n-1)}\Hl{\frac{Fc(n+u)}{Fc(n)}}\)}{from (52) and (53); only so does (54) give (46)}
\Mis{242}{or-f-WE86-229}{5, p.~229}{\(\displaystyle \Hl{\left.\frac{n^{-u}Fc(n)}{Fc(u+n)}\right\}}\)}{\(\displaystyle \Hl{\left\{\frac{n^{-u}Fc(n)}{Fc(u+n)}\right\}}\)}{The opening brace is missing; compare (54).}
\MisW{243}{or-f-WE86-231}{5, p.~231}{unendlichen Products (\Hl{67}) führt, dessen}{unendlichen Products (\Hl{60}) führt, dessen}{The infinite product is (60).}
\Mis{244}{or-f-WE86-232}{5, p.~232}{\(\displaystyle x)^y=\frac{u+(1-y)x}{\Hl{u}}(u\)}{\(\displaystyle x)^y=\frac{u+(1-y)x}{\Hl{u+x}}(u\)}{With \(u+x\) for \(u\) in the line before.}
\Mis{245}{or-f-WE86-232}{5, p.~232}{\(\displaystyle \cdots\left(1+\frac{\frac{u}{x}+1-y}{\Hl{u}-1}\right)\)}{\(\displaystyle \cdots\left(1+\frac{\frac{u}{x}+1-y}{\Hl{n}-1}\right)\)}{As in the denominator below it.}
\Mis{246}{or-f-WE86-233}{5, p.~233}{\((u-(y-k)x,-x)^{\Hl{y}}\)}{\((u-(y-k)x,-x)^{\Hl{k}}\)}{From (73); compare (62).}
\Mis{247}{or-f-WE86-233}{5, p.~233}{\((u,-\Hl{y})^0=1\)}{\((u,-\Hl{x})^0=1\)}{}
\Mis{248}{or-f-WE86-233}{5, p.~233}{\((u-2x)\ldots(\Hl{n}-(y-1)x)\)}{\((u-2x)\ldots(\Hl{u}-(y-1)x)\)}{}
\Mis{249}{or-f-WE86-234}{5, p.~234}{\(\displaystyle yx,\Hl{+}x)^y=\frac{1}{(u-x,-x)^{+y}}\)}{\(\displaystyle yx,\Hl{-}x)^y=\frac{1}{(u-x,-x)^{+y}}\)}{From (59) and (71).}
\Mis{250}{or-f-WE86-234}{5, p.~234}{\(\displaystyle x)^y=\frac{1}{(u-x,-x)^{\Hl{+}y}}\)}{\(\displaystyle x)^y=\frac{1}{(u-x,-x)^{\Hl{-}y}}\)}{From (59) and (71).}
\MisW{251}{or-f-WE86-235}{5, p.~235}{man eine \Hl{unenliche} Reihe von der}{man eine \Hl{unendliche} Reihe von der}{}
\Mis{252}{or-f-WE86-235}{5, p.~235}{\Hl{hat, }wo \(x\), \(y\), \(\ldots\) veränderliche}{wo \(x\), \(y\), \(\ldots\) veränderliche}{The verb already stands before the formula.}
\Mis{253}{or-f-WE86-238}{5, p.~238}{wenigstens für \Hl{ale} Werthe von \(x\),}{wenigstens für \Hl{alle} Werthe von \(x\),}{}
\Mis{254}{or-f-WE86-239}{5, p.~239}{\(m)=\Hl{\varphi_1(u)+\varphi_2(u)}+\cdots\)}{\(m)=\Hl{\varphi_0(u)+\varphi_1(u)}+\cdots\)}{The sum begins with \(\alpha=0\).}
\Mis{255}{or-f-WE86-247}{5, p.~247}{\(\displaystyle =(1-\frac{y\Hl{-}1}{n})(1-\frac{k+x}{nx}\)}{\(\displaystyle =(1-\frac{y\Hl{+}1}{n})(1-\frac{k+x}{nx}\)}{\(y-n+1=-n\left(1-\frac{y+1}{n}\right)\)}
\Mis{256}{or-f-WE86-247}{5, p.~247}{\(\displaystyle \frac{k+x}{nx})(1+\frac{u\Hl{+}x}{nx})^{-1}\)}{\(\displaystyle \frac{k+x}{nx})(1+\frac{u\Hl{-}x}{nx})^{-1}\)}{\(u+nx-x=nx\left(1+\frac{u-x}{nx}\right)\)}
\Mis{257}{or-f-WE86-247}{5, p.~247}{\(\displaystyle =1-\frac{y+\frac{u+k}{x}\Hl{-}1}{n}+\cdots\)}{\(\displaystyle =1-\frac{y+\frac{u+k}{x}\Hl{+}1}{n}+\cdots\)}{From the first quotient; the condition stated below also needs it.}
\Mis{258}{or-f-WE86-247}{5, p.~247}{5, VII, \Hl{1}) eine endliche Summe,}{5, VII, \Hl{2}) eine endliche Summe,}{\emph{Uncertain.} The series has the argument 1, which is case 2) on p.~\Go{en-f-WE86-220}{220}, as cited on p.~\Go{en-f-WE86-240}{240}. The part of 1) on the series (B) would also do.}
\Mis{259}{or-f-WE86-249}{5, p.~249}{\(1.2.3.u(u+1)(u+\Hl{1})\)}{\(1.2.3.u(u+1)(u+\Hl{2})\)}{Compare (91) with \(x=1\).}
\Mis{260}{or-f-WE86-249}{5, p.~249}{\Hl{postive}}{\Hl{positive}}{}
\Mis{261}{or-f-WE86-250}{5, p.~250}{\(\displaystyle -\frac{\nu(u+\nu-1}{k-\nu+1})t_\nu\)}{\(\displaystyle -\frac{\nu(u+\nu-1\Hl{)}}{k-\nu+1})t_\nu\)}{}
\Mis{262}{or-f-WE86-251}{5, p.~251}{und daher in (\Hl{74}) nur \((u,+x)^y\) in}{und daher in (\Hl{91}) nur \((u,+x)^y\) in}{The series in braces stands in (91); (74) has none.}
\Mis{263}{or-f-WE86-252}{5, p.~252}{\(\displaystyle \frac{(u,+1)^{y}(k,+1)^{\nu}}{(u+y-1,-1)^{\Hl{y}}}\)}{\(\displaystyle \frac{(u,+1)^{y}(k,+1)^{\nu}}{(u+y-1,-1)^{\Hl{\nu}}}\)}{The same product as in the line before, in reversed order.}
\Mis{264}{or-f-WE86-252}{5, p.~252}{\((u,+1)^{y}(-k,\Hl{+}1)^{\nu}\)}{\((u,+1)^{y}(-k,\Hl{-}1)^{\nu}\)}{\((k,+1)^{\nu}=(-1)^{\nu}(-k,-1)^{\nu}\); so also in (91) with \(-k\) for \(k\).}
\Mis{265}{or-f-WE86-252}{5, p.~252}{\(\displaystyle =\frac{(u,+1)^{y}}{(-u,-\Hl{1^{y}}}\)}{\(\displaystyle =\frac{(u,+1)^{y}}{(-u,-\Hl{1)^{y}}}\)}{}
\MisW{266}{or-f-WE86-253}{5, p.~253}{Werthe von \Hl{\(u\)} sich einer bestimmten}{Werthe von \Hl{\(n\)} sich einer bestimmten}{The number of terms \(n\) increases.}
\Mis{267}{or-f-WE86-253}{5, p.~253}{reelle Theil \(\frac{u}{x}+y\) \Sp{positiv}, und}{reelle Theil \Hl{von }\(\frac{u}{x}+y\) \Sp{positiv}, und}{}
\Mis{268}{or-f-WE86-254}{5, p.~254}{\(\displaystyle \frac{(y,-1)}{(1,+1)^{n}}\Delta^{n-1}\)}{\(\displaystyle \frac{(y,-1)^{n}}{(1,+1)^{n}}\Delta^{n-1}\)}{As in (97).}
\Mis{269}{or-f-WE86-254}{5, p.~254}{\(-\log(u+\Hl{(y+\alpha x)})+y\cdot\log\)}{\(-\log(u+\Hl{(y+\alpha)x})+y\cdot\log\)}{From (60).}
\Mis{270}{or-f-WE86-257}{5, p.~257}{\(-1)\sin^{\alpha-2}u\cos^{2}u-\alpha\sin^{\Hl{2}}u\)}{\(-1)\sin^{\alpha-2}u\cos^{2}u-\alpha\sin^{\Hl{\alpha}}u\)}{So in the next line.}
\Mis{271}{or-f-WE86-257}{5, p.~257}{\(\displaystyle =\frac{\alpha^{2}-m^{2}}{(\alpha+1)(\alpha+2)}\)}{\(\displaystyle =\frac{\alpha^{2}-m^{2}}{(\alpha+1)(\alpha+2)}\Hl{a_{\alpha}}\)}{From the equation before it.}
\Mis{272}{or-f-WE86-259}{5, p.~259}{\(\Hl{m}(m-1,-2)^{\nu}(m+1,+2\)}{\((m-1,-2)^{\nu}(m+1,+2\)}{The factor \(m\) already stands before the sum.}
\Mis{273}{or-f-WE86-259}{5, p.~259}{\(\displaystyle k=m-\frac{1}{2}\)}{\(\displaystyle k=\Hl{-}m-\frac{1}{2}\)}{So in the denominator of (103).}
\Mis{274}{or-f-WE86-259}{5, p.~259}{\(\displaystyle =\frac{1}{\frac{3}{2}-\Hl{2}}=2\)}{\(\displaystyle =\frac{1}{\frac{3}{2}-\Hl{1}}=2\)}{From (66) with \(y=1\).}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{The pair of forms}
\KSym{WE68-310}{1, p.~310}{When is the case singular?}{The determinant may vanish for particular values of \(p,q\). Weierstrass sets aside the case in which it vanishes for \emph{every} pair. In the \href{https://archive.org/details/mathematischewer02weieuoft/page/19/mode/1up}{\emph{Werke} II (1895), p.~19, note}, Weierstrass says that he knew Kronecker was studying that case. L.~Kronecker takes it up in the first two sections of \href{https://www.e-rara.ch/download/pdf/5763600.pdf}{\emph{Algebraische Reduction der Schaaren bilinearer Formen}, Berlin \emph{Sitzungsberichte} (1890), 1225--1237, reprinted in his \emph{Werke} III, 2, pp.~139--155}.}
\KSym{WE68-321}{1, p.~321}{Where did the proof go?}{The preceding page asks for one change of variables that makes the chosen minor of each order contain every linear factor of the determinant to the least possible power. The proof here runs to \Go{en-f-WE68-324}{1, p.~324}. In the \href{https://archive.org/details/mathematischewer02weieuoft/page/31/mode/1up}{\emph{Werke} II (1895), p.~31}, Weierstrass says that an oversight in printing left the proof incomplete. He keeps the assertion and refers the reader to G.~Frobenius, \href{https://archive.org/details/sitzungsberichte1894deut/page/31/mode/1up}{\emph{Berlin Sitzungsberichte} (1894), 31--44}. On pp.~31--32 Frobenius explains how an identity of Kronecker gives a direct approach to the difficulty.}
\Subhead{The example of 1872}
\KSym{WE72-71}{2, p.~71}{The paper and the letter}{The opening pages distinguish a failure of differentiability somewhere in every interval from failure at every point. An English translation of the whole paper appears in \href{https://api.pageplace.de/preview/DT0400.9780429691225_A36700312/preview-9780429691225_A36700312.pdf}{G.~A.~Edgar (ed.), \emph{Classics on Fractals} (1993), pp.~3--7}. The proof had circulated separately. P.~du Bois-Reymond prints the example and proof sent to him by Weierstrass in \href{https://doi.org/10.1515/crll.1875.79.21}{\emph{J.~reine angew.\ Math.} 79 (1875), 21--37, at 29--31}. Weierstrass lists two corrections on \Go{en-f-WE86-92}{5, p.~92} and prints the proof again on \Go{en-f-WE86-97}{5, p.~97} through \Go{en-f-WE86-100}{5, p.~100}.}
\KSym{WE72-74}{2, p.~74}{How large must \(ab\) be?}{For \(a\) a positive odd integer, \(0<b<1\) and \(ab>1+3\pi/2\), the two difference quotients have opposite signs and grow without bound in absolute value. G.~H.~Hardy, \href{https://doi.org/10.2307/1989005}{\emph{Trans.\ Amer.\ Math.\ Soc.} 17 (1916), 301--325}, \href{https://people.math.sc.edu/girardi/m555/funkyfunctions/hardy.pdf}{p.~303, Theorems 1.31 and 1.32}, interchanges the letters \(a,b\). In the notation here, \(a>1,\ 0<b<1,\ ab\geqq1\) suffice to exclude a \emph{finite} derivative everywhere, for the sine series as well as the cosine series. Hardy explains why one cannot drop the word \emph{finite} from that conclusion.}
\Subhead{The two papers of 1885}
\KSym{WE85w-1}{3, p.~1}{How many variables?}{The title of the two Berlin communications speaks of one real variable. L\'eonce Laugel's French translation, \emph{J.~math.\ pures appl.} (4) 2 (1886), \href{https://www.numdam.org/item/JMPA_1886_4_2__105_0/}{105--113} and \href{https://www.numdam.org/item/JMPA_1886_4_2__115_0/}{115--138}, follows that text. On p.~127 the extension to several variables is still a plan. The title here is plural, and the extension begins on \Go{en-f-WE85w-27}{3, p.~27} in \S~2 of the \href{https://archive.org/details/mathematischewer03weieuoft/page/27/mode/1up}{\emph{Werke} III (1903)}.}
\KSym{WE85w-5}{3, p.~5}{Where is the polynomial?}{Weierstrass first makes the error in replacing \(f\) by the entire function \(F(x,k')\) smaller than \(g'\) throughout the interval. He then takes enough terms of its power series to make the second error smaller than \(g''\). Bernstein's construction on \([0,1]\) gives the polynomial directly from the values \(f(j/n)\), with weights \(\binom nj x^j(1-x)^{n-j}\) for \(0\leqq j\leqq n\). See A.~Pinkus, \href{https://doi.org/10.1006/jath.2000.3508}{\emph{J.~Approx.\ Theory} 107 (2000), 1--66}, under \href{https://history-of-approximation-theory.com/fpapers/wap.pdf}{``Bernstein'', p.~35 of the author's copy}.}
\KSym{WE85b-1067}{4, p.~1067}{What do sums of exponentials tell us about \(\pi\)?}{F.~Lindemann's \href{https://doi.org/10.1007/BF01446522}{\emph{Ueber die Zahl} \(\pi\), \emph{Math.\ Ann.} 20 (1882), 213--225}, ends on p.~225 with a statement about sums of exponentials. If the exponents are distinct algebraic numbers, a linear combination of their exponentials with algebraic coefficients can vanish only when every coefficient vanishes. Weierstrass concludes the case of rational coefficients on \Go{en-f-WE85b-1083}{4, p.~1083} and treats algebraic ones there and on \Go{en-f-WE85b-1084}{4, p.~1084}. Taking the exponents \(0\) and \(i\pi\) shows where \(1+e^{i\pi}=0\) brings in the question of the circle.}
\Subhead{Paper 3 beside its first printing of 1885}
\KSym{WE85w-1}{3, p.~1}{In 1885, p.~633}{The title of 1885 was \emph{Über die analytische Darstellbarkeit sogenannter willkürlicher Functionen einer reellen Veränderlichen}, in two communications (\emph{Erste Mittheilung}, 9~July; \emph{Zweite Mittheilung}, 30~July).}
\KSym{WE85w-1}{3, p.~1}{In 1885, p.~633}{The first two paragraphs, which state the result, are not in the first printing. It begins with ``Ist \(f(x)\) eine\,\ldots\,''.}
\KSym{WE85w-4}{3, p.~4}{In 1885, p.~636}{In 1885 Weierstrass called the theorem \emph{wie es mir scheint, merkwürdige und fruchtbare}: ``as it seems to me, remarkable and fruitful''.}
\KSym{WE85w-5}{3, p.~5}{In 1885, p.~636}{\(x=\infty\) stood for \(n=\infty\) below this limit.}
\KSym{WE85w-7}{3, p.~7}{In 1885, p.~638}{The lower limit of the last integral was \(\frac{b-x}{a}\).}
\KSym{WE85w-8}{3, p.~8}{In 1885, p.~639}{The factor \(2\) was missing in the denominator: \(\frac{(-1)^{\nu}}{\nu!\,\omega k^{\nu}}\).}
\KSym{WE85w-8}{3, p.~8}{In 1885, p.~639}{Here the first communication ended: \emph{Wie dem angeführten Übelstande abzuhelfen ist, werde ich in einer folgenden Mittheilung zeigen} (``How the drawback mentioned can be remedied I will show in a following communication'').}
\KSym{WE85w-9}{3, p.~9}{In 1885, p.~790}{In these lines \(b_{1}\) stood for \(a_{2}\), one \(du\) was missing, and \(dv\) stood twice for \(du\).}
\KSym{WE85w-10}{3, p.~10}{In 1885, p.~791}{The condition was put on the sum itself and not on its absolute value, and the limits of the two integrals were \(-a_{1}\) and \(a_{2}\).}
\KSym{WE85w-13}{3, p.~13}{In 1885, p.~793}{A sign \(+\) stood between \(\frac{2\nu+1}{2}\) and \(\frac{1}{2k\omega}\), and \(dx'\) was missing in the second line.}
\KSym{WE85w-13}{3, p.~13}{In 1885, p.~793}{In the note the sum began with \(n=1\) and had \(P^{(n)}\) for \(P^{(n-2\nu)}\).}
\KSym{WE85w-14}{3, p.~14}{In 1885, p.~794}{Instead of the two estimates the first printing had mean values: \(C_{\nu}=\frac{1}{2\omega}\int_{-a}^{a}f_{\nu}(ku)\psi(u)du+\frac{1}{2\omega}f_{\nu}(ka\ldots+\infty)\int_{a}^{+\infty}\psi(u)du+\frac{1}{2\omega}f_{\nu}(-\infty\ldots-ka)\int_{-\infty}^{-a}\psi(u)du\). This is right only when \(\psi\) does not change its sign.}
\KSym{WE85w-14}{3, p.~14}{In 1885, p.~794}{\(\delta\) was \emph{eine kleine reelle Grösse}, a small real quantity, without the bound \(k\).}
\KSym{WE85w-15}{3, p.~15}{In 1885, p.~794}{In the difference that is to be small the second sign \(-\) was printed as \(=\).}
\KSym{WE85w-17}{3, p.~17}{In 1885, p.~796}{For \emph{kleiner als \(g\) ist} the first printing had \emph{eine vorgeschriebene Grenze, die beliebig klein angenommen werden kann, nicht überschreitet} (``does not exceed a prescribed bound, which can be taken as small as one likes'').}
\KSym{WE85w-17}{3, p.~17}{In 1885, p.~796}{\(\nu=a\) stood for \(\nu=\infty\) below this limit.}
\KSym{WE85w-17}{3, p.~17}{In 1885, p.~797}{The second \(x_{2}\) was printed as \(x_{1}\).}
\KSym{WE85w-18}{3, p.~18}{In 1885, p.~797}{\(g\) stood for \(g_{\nu}\).}
\KSym{WE85w-18}{3, p.~18}{In 1885, p.~797}{In 1885 this section ended with a plan: \emph{Damit beabsichtige ich in einer folgenden Abhandlung mich zu beschäftigen. Darauf wird dann die Untersuchung auch auf eindeutige Functionen von mehreren reellen Argumenten auszudehnen sein, was für durchweg stetige Functionen keine Schwierigkeit hat} (``This I intend to take up in a following paper. After that the investigation will also have to be extended to single-valued functions of several real arguments, which for functions that are continuous everywhere is not difficult''). The extension is the second part here.}
\KSym{WE85w-19}{3, p.~19}{In 1885, p.~798}{Here and in equation (13.) the exponent of \(e\) had the sign \(-\).}
\KSym{WE85w-21}{3, p.~21}{In 1885, p.~800}{The example was printed as \(f(x)=\sum_{n=-\infty}^{n=+\infty}\frac{1}{n_{2}}\cos\left(\frac{n\pi}{c}x\right)\).}
\KSym{WE85w-21}{3, p.~21}{In 1885, p.~800}{The factor \(2\) in front of this sum was missing.}
\KSym{WE85w-22}{3, p.~22}{In 1885, p.~801}{The first printing had: \emph{Diese Reihe convergirt unbedingt für jeden Werth von \(x\) und gleichmässig in jedem endlichen Intervalle} (``This series converges unconditionally for every value of \(x\), and uniformly in every finite interval'').}
\KSym{WE85w-25}{3, p.~25}{In 1885, p.~804}{The bound was \(\frac{(n+1)^{-m+1}}{2\sqrt{m\log(n+1)}}\cdot(1+[n])\).}
\KSym{WE85w-27}{3, p.~27}{In 1885, p.~805}{The words \emph{welche bei unbegrenzt wachsendem \(n\) unendlich klein wird} (``that becomes infinitely small when \(n\) grows without bound'') were not there.}
\KSym{WE85w-27}{3, p.~27}{In 1885, p.~805}{With this section the first printing ended. The whole second part, on functions of several variables, was added for the \emph{Werke}.}
\Subhead{The book of 1886. One variable}
\KSym{WE86-1}{5, p.~1}{Which definition comes first?}{Weierstrass begins with finite values varying continuously near the point and invokes a theorem to obtain the power series. In the French version the power series itself defines regularity. At the foot of the same page the translator, \'E.~Picard, says that Weierstrass reviewed the translation and altered parts of his text (\href{https://doi.org/10.24033/asens.172}{\emph{Ann.\ sci.\ \'Ecole Norm.\ Sup.} (2) 8 (1879), 111--150, at 111}).}
\KSym{WE86-18}{5, p.~18}{Why multiply by an exponential?}{Weierstrass's \emph{primary function} on \Go{en-f-WE86-15}{5, p.~15} has just one singular point, essential or non-essential, and at most one zero. In \(E(x,m)\) the exponential leaves the zero of \(1-x\) where it was. For \(|x|<1\) the last formula for \(E(x,m)\) shows what the exponential removes from the series in the exponent, namely the terms through degree \(m\). On \Go{en-f-WE86-24}{5, p.~24} the number of terms removed can vary from one zero to the next. H.~Poincar\'e explains the role of the degree of the polynomial in a primary factor in \href{https://doi.org/10.1007/BF02417867}{\emph{Acta Math.} 22 (1899), 1--18, at 6}.}
\KSym{WE86-52}{5, p.~52}{How close to a given value?}{Choose a value \(C\) and a tolerance. However small the neighborhood of the essential singular point, there are points in it where \(f(x)\) comes within that tolerance of \(C\). In \'E.~Picard's French version, \href{https://doi.org/10.24033/asens.172}{\emph{Ann.\ sci.\ \'Ecole Norm.\ Sup.} (2) 8 (1879), 111--150, at 150}, the line before the conclusion says \emph{pour toute valeur}. The German and the English here require the existence of suitable points. For F.~Casorati's publication and Y.~Sokhotskii's thesis, both of 1868, see the \href{https://mathshistory.st-andrews.ac.uk/Biographies/Sokhotsky/}{MacTutor account of Sokhotskii} and \href{https://arxiv.org/abs/1508.02928}{G.~I.~Sinkevich, \emph{Karl Weierstrass' Bicentenary}, p.~18}.}
\KSym{WE86-55}{5, p.~55}{What can one prescribe at a pole?}{In the theorem Weierstrass attributes to Mittag-Leffler one gives both the distinct points \(a_\nu\) tending to infinity and the principal part \(f_\nu\) at each. To make the sum converge, Weierstrass subtracts a polynomial from \(f_\nu\) when \(a_\nu\ne0\) (\Go{en-f-WE86-57}{5, p.~57} and \Go{en-f-WE86-58}{5, p.~58}). This leaves the prescribed part unchanged. See also K.~Weierstrass, \href{https://www.numdam.org/item/BSMA_1881_2_5_1_113_1/}{\emph{Bull.\ sci.\ math.\ astron.} (2) 5 (1881), 113--124, at 114--116}, and H.~Poincar\'e, \href{https://doi.org/10.1007/BF02417867}{\emph{Acta Math.} 22 (1899), 6}, on the relation to prescribed zeros.}
\KSym{WE86-73}{5, p.~73}{One circle or an annulus?}{On this page Weierstrass requires uniform convergence for values of \(x\) with the same absolute value. One may therefore fix a radius between \(R\) and \(R'\) before choosing how far to go in the sum. J.~Tannery's French version of Weierstrass, \href{https://www.numdam.org/item/BSMA_1881_2_5_1_157_0/}{\emph{Bull.\ sci.\ math.\ astron.} (2) 5 (1881), 157--183, at 161}, puts all the values with modulus between the two bounds together. The English here keeps the condition circle by circle.}
\KSym{WE86-79}{5, p.~79}{Can one formula give different functions?}{The question is whether the values given by one series on separate parts of its region of convergence must be branches of a single monogenic function. Weierstrass answers it in the negative. U.~Bottazzini gives the conclusion in English and places it beside Riemann's view (\href{https://arxiv.org/abs/math/0305022}{\emph{Proc.\ ICM} 2002, III, p.~933}). His rendering and the English here both retain the qualification about arithmetic operations.}
\KSym{WE86-102}{5, p.~102}{The translator sends an example}{Weierstrass credits J.~Tannery with the simpler series on \Go{en-f-WE86-103}{5, p.~103}. Its partial sums telescope to \((1+x^{m_n})/(1-x^{m_n})\), which tends to \(1\) inside the unit circle and to \(-1\) outside. The French printing includes the supplement, with Tannery's thanks to Weierstrass for reviewing his translation (\href{https://www.numdam.org/item/BSMA_1881_2_5_1_157_0/}{\emph{Bull.\ sci.\ math.\ astron.} (2) 5 (1881), 181--183, note~2 on 181}).}
\Subhead{The book of 1886. Several variables}
\KSym{WE86-107}{5, p.~107}{Why single out \(x\)?}{Suppose \(F(x,0,\ldots,0)\) has a zero of order \(m\) at the origin. Near the origin the preparation theorem separates a factor that stays nonzero from a monic polynomial of degree \(m\) in \(x\), whose lower coefficients are convergent power series in the other variables vanishing at the origin (\Go{en-f-WE86-111}{5, p.~111} and \Go{en-f-WE86-112}{5, p.~112}). If the chosen restriction vanishes identically, Weierstrass changes the direction on \Go{en-f-WE86-113}{5, p.~113}. For the argument with two variables see A.~R.~Forsyth, \href{https://archive.org/details/cu31924059156012/page/93/mode/1up}{\emph{Lectures Introductory to the Theory of Functions of Two Complex Variables} (Cambridge, 1914), \S\S~61--63}.}
\KSym{WE86-130}{5, p.~130}{Can a non-essential singular point have no definite value?}{Write the function as a quotient of power series with no common factor vanishing at the point. If only the denominator vanishes, the value is infinite. If both vanish, every value occurs arbitrarily close by (\Go{en-f-WE86-131}{5, p.~131}). Compare J.~Molk's French translation of Weierstrass's separate letter to Borchardt, \href{https://www.numdam.org/item/BSMA_1882_2_6_1_111_0/}{\emph{Bull.\ sci.\ math.\ astron.} (2) 6 (1882), 111--120, at 114--115}. For the name \emph{accidental singularity of the second kind} see A.~R.~Forsyth, \href{https://archive.org/details/cu31924059156012/page/121/mode/1up}{\emph{Lectures} (1914), \S~73, p.~121}.}
\KSym{WE86-138}{5, p.~138}{Can one quotient serve everywhere?}{The hypothesis on \Go{en-f-WE86-137}{5, p.~137} gives a quotient of convergent power series near each finite point. Weierstrass asks whether one pair of entire functions will do for all the points, and whether one can choose the pair so that \(0/0\) occurs only where the function has no definite value. H.~Poincar\'e treats two variables in \href{https://doi.org/10.1007/BF02612157}{\emph{Acta Math.} 2 (1883), 97--113}. P.~Cousin gives the result for \(n\) variables, including local irreducibility at every finite point, in \href{https://doi.org/10.1007/BF02402869}{\emph{Acta Math.} 19 (1895), 1--61, Theorem~X and \S~20, pp.~37--38}.}
\KSym{WE86-165}{5, p.~165}{How many periods count as one?}{For a function of two variables a single period in this reckoning is a pair of numbers. For \(n\) variables Weierstrass shows that at most \(2n\) systems suffice to generate all the others by integral combinations, provided the single-valued analytic function cannot be expressed in fewer linear arguments (\Go{en-f-WE86-175}{5, p.~175} and \Go{en-f-WE86-176}{5, p.~176}). A.~R.~Forsyth treats the bound of four independent pairs in \href{https://archive.org/details/cu31924059156012/page/216/mode/1up}{\emph{Lectures} (1914), \S~125, p.~216}.}
\Subhead{The book of 1886. Factorials}
\KSym{WE86-185}{5, p.~185}{Which year belongs to this paper?}{The preface (\Go{en-f-WE86-III}{5, p.~III}) gives 1854. The volume cited at the head of the paper is dated 1856 (\href{https://doi.org/10.1515/crll.1856.51.1}{K.~Weierstrass, \emph{J.~reine angew.\ Math.} 51 (1856), 1--60}). In that same preface Weierstrass singles out the introduction and \S\S~7 and~8 among the places he revised for his book.}
\KSym{WE86-193}{5, p.~193}{Why take the reciprocal?}{The \emph{factorielle} \(Fc(u)\) is \(1/\Gamma(u)\). It is entire, with zeros at \(0,-1,-2,\ldots\), so the points where the gamma function has poles present no interruption in the series discussed on \Go{en-f-WE86-194}{5, p.~194}. See the \href{https://dlmf.nist.gov/5.2}{NIST \emph{Digital Library of Mathematical Functions}, \S~5.2(i)}, and compare the products in \href{https://dlmf.nist.gov/5.8}{(5.8.1)--(5.8.2)}. G.~Iurato gives an English rendering of the proposal to name the function (\href{https://arxiv.org/abs/1410.6450v2}{\emph{The Early Historical Roots of Lee-Yang Theorem}, 2014, p.~28}). For the relation to Euler's functions see also H.~Poincar\'e, \href{https://doi.org/10.1007/BF02417867}{\emph{Acta Math.} 22 (1899), 15}.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-76}{76}, \Go{g-77}{77}, \Go{g-78}{78}}
\GRef{2}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-91}{91}}
\GRef{3}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-84}{84}}
\GRef{4}{Gerald A.~Edgar (ed.), \emph{Classics on Fractals} (Reading, Massachusetts: Addison-Wesley, 1993), with an English translation of the paper of 1872, pp.~3--9.\enspace\href{https://doi.org/10.4324/9780429037214}{\sffamily\footnotesize [Online]}}{\Go{g-38}{38}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-100}{100}}
\GRef{5}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-28}{28}, \Go{g-31}{31}}
\GRef{6}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-58}{58}}
\GRef{7}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-11}{11}, \Go{g-21}{21}}
\GRef{8}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-45}{45}, \Go{g-50}{50}, \Go{g-59}{59}, \Go{g-98}{98}, \Go{g-100}{100}}
\GRef{9}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-67}{67}, \Go{g-73}{73}, \Go{g-107}{107}}
\GRef{10}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-78}{78}, \Go{g-91}{91}}
\GRef{11}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-67}{67}, \Go{g-83}{83}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-92}{92}, \Go{g-107}{107}}
\GRef{12}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-73}{73}}
\GRef{13}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-4}{4}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-18}{18}, \Go{g-36}{36}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-55}{55}, \Go{g-57}{57}, \Go{g-60}{60}, \Go{g-63}{63}, \Go{g-82}{82}, \Go{g-89}{89}, \Go{g-101}{101}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent Four papers precede Karl Weierstrass's \emph{Abhandlungen aus der Functionenlehre}. The first asks when two forms can be carried at once, by the same change of variables, into two other given forms. The next two show how differently continuous functions can behave and how closely one can approximate them all by polynomials on a closed finite interval. The fourth gives a proof of Lindemann's theorems. In the book the seven papers follow the order Weierstrass gave them in 1886. He ends with an early paper on products of equally spaced factors.\par
\Subhead{The author}
\noindent Karl Weierstrass was born in Ostenfelde in Westphalia on 31~October 1815. He taught in schools at Deutsch Krone and Braunsberg before moving to Berlin in 1856. One paper here went straight to his students. In the \Go{en-B0}{preface} he says that in 1879 he had the paper on functions of several variables lithographed for them. He died in Berlin on 19~February 1897. See the \href{https://mathshistory.st-andrews.ac.uk/Biographies/Weierstrass/}{MacTutor biography}.\par
\Subhead{Earlier translations}
\noindent For \Go{en-1}{paper~1}, \href{https://www.sothebys.com/en/auctions/ecatalogue/2017/history-of-science-technology-n09686/lot.55.html}{Sotheby's, New York, sale N09686 (2017), lot~55}, describes two unsigned notebooks attributed to A.~N.~Whitehead and tentatively dated to about 1900. They include an analysis and partial English translation of the 1868 paper and a treatment of Frobenius's proof. The reference is to the catalogue and its extracts.\par\noindent For \Go{en-2}{paper~2}, \href{https://api.pageplace.de/preview/DT0400.9780429691225_A36700312/preview-9780429691225_A36700312.pdf}{G.~A.~Edgar (ed.), \emph{Classics on Fractals} (Addison-Wesley, 1993), pp.~3--7}, gives the paper in English; the link opens the reissue of 2004. The title and the editor's introduction occupy p.~3 and the page facing it. The translation runs from p.~4 to the beginning of p.~7, where the editor's comments resume. We give the German with a link to Edgar's volume in the English part. The proof in the book of 1886 is translated here in its own place, beginning on \Go{en-f-WE86-97}{5, p.~97}. The \href{https://scientics.info/blog/blog-3693/\#sec4}{Japanese translation in \emph{SCIENTICS}, 2~April 2026, \S~4}, like the English on p.~4 of the anthology, distinguishes failure of differentiability at points in every interval from failure at every point.\par\noindent For \Go{en-3}{paper~3}, L\'eonce Laugel translated the two communications in their earlier form. The \Go{after}{notes} explain why his text has no section on several real variables. A.~Pinkus gives the first theorems in English in \href{https://history-of-approximation-theory.com/fpapers/wap.pdf}{\emph{Weierstrass and Approximation Theory}, pp.~8--12 of the author's copy}.\par\noindent For \Go{en-B1}{paper~5.1}, \href{https://doi.org/10.24033/asens.172}{\'E.~Picard's French version of 1879} has a shorter opening. For \Go{en-B2}{paper~5.2} see the \href{https://www.numdam.org/item/BSMA_1881_2_5_1_113_1/}{French translation in the \emph{Bulletin des sciences math\'ematiques et astronomiques} (1881), pp.~113--124}. Its last paragraph on p.~124 specifies \emph{essential} singular points. The English on \Go{en-f-WE86-66}{5, p.~66} gives the same qualification, which drops out of the German print there.\par\noindent For \Go{en-B3}{paper~5.3} and \Go{en-B4}{paper~5.4}, \href{https://www.numdam.org/item/BSMA_1881_2_5_1_157_0/}{J.~Tannery's translation in the same volume, pp.~157--183}, passes from the paper to its supplement. The additional notes on pp.~93--101 of the German book stand between them here. On \Go{en-f-WE86-89}{5, p.~89} each of the first \(r-1\) circles lies inside the next one. On p.~177 in French they all lie inside the last. Picard and Tannery both record that Weierstrass read their translations.\par\noindent U.~Bottazzini renders passages on Riemann's example in \Go{en-2}{paper~2} and on analytic continuation in \Go{en-B3}{paper~5.3} (\href{https://arxiv.org/abs/math/0305022}{\emph{Proc.\ ICM} 2002, III, pp.~931 and 933}). G.~Iurato gives an English passage from \Go{en-B7}{paper~5.7} on the name of the reciprocal gamma function. For an English treatment of parts of \Go{en-B5}{paper~5.5} and \Go{en-B6}{paper~5.6} see A.~R.~Forsyth's \emph{Lectures} (1914). The contents of Garrett Birkhoff's \href{https://toc.library.ethz.ch/objects/pdf03/e01_0-674-82245-5_01.pdf}{\emph{A Source Book in Classical Analysis} (1973)} list two selections from Weierstrass, no.~18 on analytic functions of several variables, from p.~74, and no.~20a on infinite products, from p.~80. The contents alone do not identify the passages selected.\par\noindent We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles.\par
\Subhead{Reading the text}
\noindent The first four papers follow one another in order of date. The book is no.~5. The \Go{list-1}{contents} give the page of each paper in both languages. The heading opens the same paper in the other language. A number in the margin is the page of the print. It opens the corresponding passage in the other language, to within a few words. For the four pages of \Go{en-2}{paper~2} the English links lead to the notice about Edgar's anthology. Weierstrass's references to numbered formulas, sections and theorems are links; those to pages, conditions, cases, a few numbered items inside a section and other works are not.\par
\Subhead{The original text}
\noindent For papers~1 and~4 we follow the \emph{Monatsberichte} of the Berlin Academy (1868), pp.~310--338, and its \emph{Sitzungsberichte} (1885), pp.~1067--1085. For papers~2 and~3 we follow \emph{Mathematische Werke} II (1895), pp.~71--74, and III (1903), pp.~1--37. Paper~2 was read on 18~July 1872. The two communications behind paper~3 are in the \emph{Sitzungsberichte} (1885), pp.~633--639 and 789--805.\par\noindent The text of the book follows Julius Springer's Berlin edition of 1886. We give the preface and the seven papers. The original list of contents and the separate title leaves are omitted. The corrections on pp.~261--262 enter the \Go{misprints}{list of misprints}.\par
\noindent Two AI models independently transcribed 352 printed pages, including the title leaves, contents and corrections. On 314 pages the two readings agreed apart from different ways of writing the same print. The 86 differences on the remaining 38 pages were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of three others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them. What they noted besides concerns only the form of a dash, a comma and the indentation of some paragraphs. \par
\noindent The German keeps the spelling, punctuation and misprints of the print. The \Go{misprints}{list} gives 270 misprints with their corrections and 4 uncertain readings.
\par
\noindent \emph{Limits of the checks.} Both readers may have mistaken a letter, such as \(a\) or \(\alpha\), in the same way. The comparison of their readings would then leave the mistake undetected.\par
\Subhead{The English text}
\noindent The preface and ten papers were AI-translated from the German text of this edition. The model was asked to let the reader hear Weierstrass, who sets out his conditions one by one and often stops to say who showed him a simpler way. It had the \Go{glossary}{glossary} and passages in which Weierstrass explains his terms. A program carried over the formulas and compared the two texts for formulas, page marks and notes. The English was then read beside the German paragraph by paragraph. In the copy given to the readers 32 changes had been made on purpose to alter the sense. The readers found all 32.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent From 29 to 31~December 2026 the following was done. Claude Opus 5.6 at effort low made the first reading in 9 runs and Claude Sonnet 5.6 at effort low the second in 9 runs. Claude Opus 5.6 at effort medium decided the differences in one run. OpenAI GPT-6.2 Sol at reasoning effort max in Codex translated the text in eight parts. OpenAI GPT-6.3 Astra at reasoning effort max in Codex assembled and checked the translation, including the words in seven displays, and compared earlier work. Claude Opus 5.6 at effort medium read the English beside the German in eight runs. Besides finding the changes made on purpose, the readers made 41 suggestions for the English. All 41 were taken up in some form. Claude Opus 5.6 at effort high tested the notes on misprints in 10 runs. Claude Opus 5.6 at effort high investigated earlier work. OpenAI GPT-6.3 Astra at reasoning effort ultra in Codex compared passages with earlier versions and drafted the guide to the notation, the notes and the account of the edition. Another run of Claude Opus 5.6 at effort high checked these texts statement by statement on 30~December. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary and edited the volume.\par\smallskip
\noindent The Internet Archive copies of the \href{https://archive.org/details/monatsberichtede1868knig}{\emph{Monatsberichte} of 1868} and \href{https://archive.org/details/sitzungsberichte1885deutsch}{\emph{Sitzungsberichte} of 1885} come from the Smithsonian Institution. The \emph{Werke}, \href{https://archive.org/details/mathematischewer02weieuoft}{II} and \href{https://archive.org/details/mathematischewer03weieuoft}{III}, and the \href{https://archive.org/details/abhandlungenausd00weieuoft}{\emph{Abhandlungen} of 1886} come from the University of Toronto. The text was newly transcribed and typeset from these copies. No photographs are reproduced here.\par\smallskip
\noindent The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and notes keep their own terms.\par\endgroup

\end{document}